\documentclass[11pt]{article}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{authblk}
\usepackage{booktabs}
\usepackage{comment}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{physics}
\usepackage[labelformat=simple]{subcaption}
\usepackage[normalem]{ulem}
\usepackage{xcolor}

\hypersetup{
  colorlinks,
  linkcolor={red!50!black},
  citecolor={blue!50!black},
  urlcolor={blue!80!black}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\usepackage{dsfont}
\newcommand{\eps}{\epsilon}

\newcommand{\E}{\mathbb{E}}

\renewcommand{\P}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\cA}{\mathcal{A}}

\newcommand{\cE}{\mathcal{E}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\cP}{\mathcal{P}}

\newcommand{\fm}{\mathfrak{m}}

\newcommand{\Cov}{\mathrm{Cov}}
\newcommand{\diam}{\operatorname{diam}}

\newcommand{\dist}{\mathrm{dist}}

\allowdisplaybreaks

\title{Orientational order in the hard-disk gas}
\author{}
\date{}

\usepackage{tikz}
\usetikzlibrary{arrows.meta}

\newcommand{\T}{\mathbb{T}}
\newcommand{\supnorm}[1]{\lVert #1\rVert_\infty}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\id}{I}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\Ent}{\mathrm{Ent}}
\newcommand{\Lab}{\mathrm{Lab}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}

\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\Ieps}{I_{\eps}}
\newcommand{\CP}{C_{\mathrm{P}}}
\newcommand{\CLS}{C_{\mathrm{LS}}}
\newcommand{\Pj}{\mathbf{P}}
\newcommand{\Ej}{\mathbf{E}}
\newcommand{\fin}{\mathrm{fin}}
\newcommand{\HH}{\mathsf{h}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\sym}{\mathrm{sym}}
\newcommand{\cof}{\mathrm{cof}}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\ar}{\mathsf{a}}
\newcommand{\pr}{\mathsf{p}}

\begin{document}

\maketitle

\begin{abstract}
We prove that rotational symmetry is broken in the planar hard-disk gas
at sufficiently large fugacity $z$. We measure orientational order by the
sixth angular Fourier coefficient of near-neighbor bonds per unit area.
In the translation-invariant Gibbs measures we construct, its magnitude
approaches the close-packing density as $z\to\infty$.
The proof adapts the Minlos--Sinai rewriting of the partition function in
Pirogov--Sinai theory to the continuum. We estimate the change in available
volume as the contact distances vary independently. The resulting stiffness
estimate, together with interpolation across an annulus, allows us to compare
partition functions for configurations in a bounded region with different
numbers of disks. The comparison is uniform in the boundary condition,
provided the configuration in the annulus passes certain geometric and
displacement tests.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Hard disks in the plane form the simplest model of a fluid that
crystallizes. In this model, identical disks are placed at random, subject only to
the rule that they must not overlap. In particular, there is no attraction between them; the only competition is between the number of disks and the room
each of them has to move. Even so, computer simulations, beginning with those of Alder and Wainwright~\cite{AW}, show that, at high density, the disks
arrange themselves locally into the triangular close packing.

In two dimensions, however, the resulting crystal is never perfect.
Indeed, small fluctuations of the positions add up over large distances, so a
disk far away is not found near any prescribed lattice site: there is
no long-range positional order~\cite{Ri}. What is expected to survive instead is \textbf{orientational order}. That is, the directions of the bonds between neighboring disks should stay aligned, modulo $\pi/3$, with a single hexagonal orientation throughout the system~\cite{Me,HN,Yo,BK}. We prove this at sufficiently large fugacity (Theorem~\ref{thm:main}).

\subsection{Hard disks and Gibbs measures}\label{sec:int-model}
We begin by defining the model and the Gibbs measures whose existence the main theorem asserts. We describe a collection of unit disks by the set $X\subset\R^2$ of
their centers. Throughout, $X$ is locally finite and is a
\textbf{packing}: $|x-y|\ge2$ for all distinct $x,y\in X$, so that the
disks have disjoint interiors.

Fix $z>0$, the \textbf{fugacity}; it is the large parameter of the paper. For a bounded Borel set
$U\subset\R^2$, let $\Pi_U$ be the Poisson point process of intensity
$z$ on $U$. Given a packing $\eta$ of $\R^2\setminus U$, the
hard-disk law in $U$ with boundary condition $\eta$ is the Poisson
process conditioned to form a packing together with $\eta$:
\begin{equation}\label{eq:DLR}
 \gamma_U(dY\mid\eta)\propto\mathds{1}\{Y\cup\eta\text{ is a packing}\}
 \,d\Pi_U(Y),\qquad\eta=X\setminus U .
\end{equation}
The right-hand side has positive mass, because the empty configuration
$Y=\varnothing$ is always admissible, so it can be normalized. Finally, a probability measure $\mu$ on packings of $\R^2$ is a \textbf{Gibbs measure
at fugacity $z$} if, for every bounded Borel set $U$, the conditional
law of $X\cap U$ given $X\setminus U$ under $\mu$ is
$\gamma_U(\cdot\mid X\setminus U)$. These are the DLR equations. In physical terms, Gibbs measures are the equilibrium states of the infinite system, and the
question is what they look like.

In partition functions, we use the unnormalized measure
$e^{z|U|}\,d\Pi_U$. It has density $z^n/n!$ in the positions of
$n$ points:
\[
 \int f\,e^{z|U|}\,d\Pi_U=\sum_{n\ge0}\frac{z^n}{n!}
 \int_{U^n}f(\{x_1,\dots,x_n\})\,dx_1\cdots dx_n .
\]
Thus, every disk carries a factor $z$, and the partition function of
$U$ with boundary condition $\eta$ is the integral of
$\mathds{1}\{Y\cup\eta\text{ is a packing}\}$ with respect to this measure.

As $z\to\infty$, the factor $z^n$ favors configurations with as many
disks as possible. As is well known, the densest packing of the plane by unit disks is
the triangular packing~\cite{FT}, whose centers form the triangular
lattice $\Lambda$ of Section~\ref{sec:int-result}. Each disk then occupies
the area of its hexagonal Voronoi cell,
\[
 v_*=2\sqrt3 ,
\]
and the number density is $\rho_*=1/v_*$.

At large but finite $z$, however, the disks keep some room to move. Heuristically,
suppose that the centers vibrate about the sites of a triangular
lattice of spacing $2(1+\mu/\log z)$. Each center then moves in a cage of
linear size of order $\mu/\log z$, which contributes about
$2\log\mu-2\log\log z$ to the logarithm of its weight. On the other hand,
the number of disks per unit area is $\rho_*(1-2\mu/\log z+O((\log z)^{-2}))$, which
costs about $2\mu$ per disk in the factor $z^n$. Consequently, maximizing $2\log\mu-2\mu$ gives $\mu\approx1$: the gaps between neighboring disks
are of order $1/\log z$. This heuristic is made precise in Section~\ref{sec:pressure}: the
optimal spacing is $2(1+s/\log z)$ with $s$ close to one, and the pressure is
$(1+o_z(1))\,\log z/v_*$. In particular, area
that is left unused costs a factor of roughly $z^{-1/v_*}$ per unit
area. This is the basic reason why defects are rare.

\subsection{Orientational order and the main result}\label{sec:int-result}
With the model in place, we define the order parameter and state the main result. We identify $\R^2$ with $\mathbb C$. In these coordinates, let $\Lambda=B_0\Z^2$ be the triangular lattice with basis $(2,0)$ and $(1,\sqrt3)$, so that $B_0$
is the matrix with these columns. Each site of $\Lambda$ has six
nearest neighbors, at distance two in the directions $e^{\ii k\pi/3}$,
$k=0,\dots,5$. The angles of the six bonds at a site therefore agree
modulo $\pi/3$, and taking the sixth power of the unit vector of a bond
removes this ambiguity: $(b/|b|)^6=1$ for every nearest-neighbor vector
$b$ of $\Lambda$.

This suggests measuring the local orientation of a packing by the sixth
angular moment of its bonds. To make this precise, fix a smooth function
$\chi:[0,\infty)\to[0,1]$ that equals one near $2$ and is supported in
$(0,2.1)$. Then, for each center $x$ of a packing $X$, put
\begin{equation}\label{int:sixth}
 s_X(x)=\frac16\sum_{y\in X\setminus\{x\}}\chi(|y-x|)
 \Big(\frac{y-x}{|y-x|}\Big)^6 .
\end{equation}
Only neighbors at distance between $2$ and $2.1$ contribute. Note that the smooth cutoff makes $s_X(x)$ depend continuously on the positions; any fixed
choice of $\chi$ with these properties will do. We also write $R_\theta$ for the rotation through angle $\theta$ about the origin, and for its action on configurations and on measures: $R_\theta\mu$ is the law of
$R_\theta X$ when $X$ has law $\mu$. With this notation, the order parameter has three elementary properties:
\begin{enumerate}[label=(\roman*)]
\item $s_\Lambda(x)=1$ for every $x\in\Lambda$;
\item $s_{R_\theta X}(R_\theta x)=e^{6\ii\theta}s_X(x)$;
\item $|s_X(x)|\le1$.
\end{enumerate}
The first two follow from the definition. For (iii), at most six points
of $X\setminus\{x\}$ lie at distance less than $2.1$ from $x$: among
seven such points, two would subtend an angle at most $2\pi/7$ at $x$,
and would then be at distance at most $4.2\sin(\pi/7)<2$ from each
other.

Next, we average the order parameter over space. Let $\mu$ be a translation-invariant probability measure on packings.
Note first that a bounded set contains boundedly many points of a packing, so
$U\mapsto\E_\mu\sum_{x\in X\cap U}s_X(x)$ is a complex measure that is
finite on bounded sets. It is translation invariant, hence a constant
multiple of Lebesgue measure. We therefore write the constant as
$\rho_*M_6(\mu)$:
\begin{equation}\label{int:moment}
 \E_\mu\sum_{x\in X\cap U}s_X(x)=\rho_*M_6(\mu)\,|U|
 \qquad\text{for bounded Borel sets }U\subset\R^2 .
\end{equation}
Thus, $M_6(\mu)$ is the expected sixth moment per unit area, normalized
by the density of the close packing. For example, a perfect crystal would give the value one, by (i). In general, $|M_6(\mu)|\le1$, by (iii) and because the intensity of a
translation-invariant random packing is at most $\rho_*$
(Lemma~\ref{lem:packing}; cf.~\cite{FT}). By (ii),
$M_6(R_\theta\mu)=e^{6\ii\theta}M_6(\mu)$. In particular, $M_6(\mu)=0$
whenever $\mu$ is invariant under all rotations, so a nonzero value of
$M_6$ signals orientational order.

\begin{theorem}\label{thm:main} For every sufficiently large finite $z$, there is a translation-invariant Gibbs measure $\mu_z$ at fugacity $z$ that is also invariant under
the rotation $R_{\pi/3}$ and satisfies, for all unit squares $U$ and
all angles $\theta$,
\[
 \frac1{\rho_*}\E_{R_\theta\mu_z}\sum_{x\in X\cap U}s_X(x)
 =b(z)e^{6\ii\theta},\qquad b(z)>0,\qquad\lim_{z\to\infty} b(z)=1.
\]
Here, $b(z)$ is the largest value of $|M_6(\mu)|$ over all
translation-invariant Gibbs measures $\mu$ at fugacity $z$; in
particular, this maximum is attained. The measures $R_\theta\mu_z$, $0\le\theta<\pi/3$, are pairwise distinct translation-invariant Gibbs measures. \end{theorem}

In the notation of \eqref{int:moment}, the displayed identity says
$M_6(R_\theta\mu_z)=b(z)e^{6\ii\theta}$: at large fugacity, there are
equilibrium states in which the bonds have a preferred
orientation modulo $\pi/3$, and the alignment becomes perfect as
$z\to\infty$. We now comment on the statement.

First, the hard-disk interaction is invariant under all rotations, and so is
the set of Gibbs measures: if $\mu$ is a translation-invariant Gibbs
measure, so is $R_\theta\mu$. Nevertheless, the theorem says that this rotational symmetry is broken spontaneously, down to the sixfold rotations of the
lattice. Indeed, the measure $\mu_z$ is invariant under $R_{\pi/3}$, but not
under $R_\theta$ for $0<\theta<\pi/3$, since
$M_6(R_\theta\mu_z)=b(z)e^{6\ii\theta}\ne b(z)=M_6(\mu_z)$. The same
computation shows that the measures $R_\theta\mu_z$, $0\le\theta<\pi/3$,
are distinct.

Second, since $|M_6|\le1$ for every translation-invariant measure, $b(z)\le1$.
Thus, $b(z)$ is an intrinsic quantity: the largest degree of
orientational order compatible with equilibrium at fugacity $z$. Moreover, the limit $b(z)\to1$ means that, in $\mu_z$, the density tends to $\rho_*$ and
all but a vanishing fraction of the disks have six neighbors within
distance $2.1$, in directions close to a common hexagonal orientation.

Third, translation symmetry is not broken: Richthammer~\cite{Ri} proved that
every Gibbs measure of the hard-disk gas is translation invariant, and
later~\cite{Ri2} that, in a box of side $n$, the mean square displacement
of the disks near the center is at least of order $\log n$, whatever
the boundary condition. This is the rigorous form of the Mermin--Wagner
phenomenon for disks, and it is why Theorem~\ref{thm:main} concerns
orientations rather than positions. The same logarithm appears in the
proof: on a crystalline torus of size $s$, the mean displacement of a
block of disks has second moment of order at most $\log s$
(Lemma~\ref{lem:R1}), as the harmonic approximation predicts.

Finally, we leave open the description of all Gibbs measures, the extremality of
$\mu_z$, the decay of positional correlations, and the behavior at
intermediate fugacities, where a hexatic phase is
expected~\cite{HN,Yo,BK}.

\subsection{Heuristics and previous work}\label{sec:int-previous}
Before turning to the proof, we explain why orientational order is expected and how the theorem relates to earlier work. Heuristically, a crystal without defects behaves at large scales like
an elastic medium. Its displacement field is then close to a massless
Gaussian field. In two dimensions, however, the variance of such a field grows
logarithmically with distance, which destroys positional order. By contrast, the local rotation of the lattice is a derivative of the displacement, and derivatives of a two-dimensional massless field have
bounded variance. Orientational order should therefore persist as long
as topological defects, such as dislocations and disclinations, are
rare. Indeed, Mermin already pointed out that the long-wavelength vibrations of a
crystal do not destroy long-range order in the directions of the
bonds~\cite{Me}.

Making this heuristic rigorous for hard disks requires two things.
First, defects of all sizes must be controlled, uniformly in the
surrounding configuration. Second, one needs estimates for the
displacement field of a crystal whose disks interact only through
hard constraints, which is far from Gaussian. These are the two halves
of the paper.

On the physical side, the KTHNY theory~\cite{KT,HN,Yo} predicts that two-dimensional crystals
melt in two steps. In the solid phase of this picture, positional order is quasi-long-range
and orientational order is long-range; in the intermediate hexatic
phase, positional order is short-range and orientational order is
quasi-long-range. In these terms, Theorem~\ref{thm:main} establishes the long-range orientational order of the solid at large fugacity. Moreover, large-scale simulations of hard disks~\cite{BK} support a two-step scenario, with a
first-order transition between liquid and hexatic.

Rigorous results, by contrast, have so far confirmed mainly the negative half of this
picture. Specifically, positional order is absent: this was shown by Mermin~\cite{Me}
and by Fr\"ohlich and Pfister~\cite{FP} for interactions without a hard
core, and by Richthammer~\cite{Ri,Ri2} for hard disks. On the positive side, spontaneous breaking of rotational symmetry has been proved for models in which the
disks are labeled by the sites of a triangular lattice, so that the
neighbor relation is built in: by Merkl and Rolles~\cite{MR} without
defects, by Heydenreich, Merkl and Rolles~\cite{HMR} with isolated
vacancies, by Ga\'al~\cite{Ga} for a hard-core version of these models,
and by Aumann~\cite{Au} with very general defects, including
dislocations, though with bounds that are not uniform in the size of
the system. For the hard-disk gas itself, however, neighbors, defects and even the number of
disks in a region are determined only by the positions. Our method, accordingly, is an adaptation to this setting of Pirogov--Sinai theory~\cite{PS,Zah},
the standard tool for proving long-range order at low temperature or
high density in lattice systems (see~\cite{HJ} for recent work on
hard-core lattice models at high fugacity).

\subsection{The lattice template: the Minlos--Sinai trick}\label{sec:int-lattice}

Our proof is modeled on one step of Pirogov--Sinai theory~\cite{PS}:
the rewriting of a partition function as the partition function of a
gas of contours. Historically, contour models go back to the work of Minlos and Sinai
on the Ising model~\cite{MS}, and the step below is known as the
Minlos--Sinai trick. We now recall it for lattice models, following
Zahradn\'{\i}k~\cite[Secs.~1.5--1.6]{Zah}; see also
\cite[Chs.~9--10]{Presutti} and \cite[Sec.~5]{HJ}.

To fix ideas, we take as an illustration the nearest-neighbor ferromagnetic Ising model on the square lattice, at zero field. We write $q$ for either spin, call the constant configuration with spin $q$ the \textbf{phase} $q$, and write $e_q$ for its energy per site, assigning half of each bond energy to each endpoint. Distances and connectivity are taken with respect to nearest-neighbor steps.

In this setting, a site is \textbf{correct} if it and its four neighbors have the same spin, and \textbf{incorrect} otherwise. A \textbf{contour} $\Gamma$ specifies the spins on a finite connected component of incorrect sites; this component is its \textbf{support} $\supp\Gamma$. Removing the support leaves one unbounded connected component and finitely many bounded ones. The union of the bounded ones is the \textbf{interior} $\operatorname{int}\Gamma$, and we write $V(\Gamma)=\supp\Gamma\cup\operatorname{int}\Gamma$. In each component of the complement, the layer of sites adjacent to the support consists of correct sites of a single spin. Indeed, following the boundary of the union of the unit squares of the support, on the side facing that component, joins these sites by side or corner steps, and two correct sites touching along a side or at a corner agree, because they are neighbors or have a common neighbor. We call $\Gamma$ a \textbf{$q$-contour} if the layer on its unbounded side has spin $q$. Beyond these layers, other contours can occur.

Contours can be nested, and the \textbf{level} of $\Gamma$ measures the depth of nesting: it is the greatest length $n$ of a chain $\Gamma_1=\Gamma,\Gamma_2,\ldots,\Gamma_n$ with
$\supp\Gamma_{k+1}\subset\operatorname{int}\Gamma_k$ for $k<n$
\cite[p.~563]{Zah}; a contour containing no other contour has level
one. Similarly, the level of a region is the largest level of a contour that it
contains together with its interior, or zero if there is none.

We now define the partition functions involved. For a finite region $\Delta$, the \textbf{diluted} partition function
$Z_q(\Delta)$ is the partition function in $\Delta$ with boundary
condition $q$, restricted to configurations whose contours satisfy
$V(\Gamma)\subset\Delta$ at distance at least two from the complement
of $\Delta$. Similarly, for a $q$-contour $\Gamma$, let $Z(\Gamma)$ be the partition function in $V(\Gamma)$ with $\Gamma$ present, when the
configuration is extended by $q$ outside $V(\Gamma)$.

Every configuration contributing to $Z_q(\Delta)$ has a family
$\mathcal E$ of \textbf{external} contours, those that lie inside no
other contour. Moreover, outside the sets $V(\Gamma)$, $\Gamma\in\mathcal E$, the configuration is $q$, and, by the normalization, each of these sites contributes $e^{-e_q}$. For a fixed family $\mathcal E$, a bond leaving any $V(\Gamma)$ has spin $q$ at both ends. Thus, extending the configuration inside each $V(\Gamma)$ by $q$ gives exactly the same energies on these boundary bonds, and, conversely, the configurations inside the sets $V(\Gamma)$ can be combined independently with the constant configuration $q$ outside. Consequently, grouping configurations according to $\mathcal E$ gives
\begin{equation}\label{int:external}
 Z_q(\Delta)=\sum_{\mathcal E}
 e^{-e_q|\Delta\setminus\bigcup_{\Gamma\in\mathcal E}V(\Gamma)|}
 \prod_{\Gamma\in\mathcal E}Z(\Gamma).
\end{equation}
For each external contour, we multiply and divide by
$e^{-e_q|\supp\Gamma|}Z_q(\operatorname{int}\Gamma)$. This is the
weight of the same region after $\Gamma$ has been erased: $q$ is put on
the support and used as the boundary condition for the interior.
Writing
\begin{equation}\label{int:Psi}
 e^{-\Psi(\Gamma)}=\frac{Z(\Gamma)}
 {e^{-e_q|\supp\Gamma|}\,Z_q(\operatorname{int}\Gamma)} ,
\end{equation}
we obtain from \eqref{int:external}
\begin{equation}\label{int:MS}
 e^{e_q|\Delta|}Z_q(\Delta)=\sum_{\mathcal E}\prod_{\Gamma\in\mathcal E}
 \Big[e^{-\Psi(\Gamma)}\,
 e^{e_q|\operatorname{int}\Gamma|}Z_q(\operatorname{int}\Gamma)\Big].
\end{equation}
The factor $e^{e_q|\operatorname{int}\Gamma|}Z_q(\operatorname{int}\Gamma)$
multiplying the ratio is a normalized partition function of the same
kind as the left-hand side, in a region of smaller level. Applying
\eqref{int:MS} to it, and continuing by induction on the level, gives
\begin{equation}\label{eq:PS}
 Z_q(\Delta)=e^{-e_q|\Delta|}\sum_{\underline\Gamma}
                    \prod_{\Gamma\in\underline\Gamma}e^{-\Psi(\Gamma)} ,
\end{equation}
where the sum runs over families of $q$-contours satisfying the
dilution condition, with supports at pairwise distance at least two.
Here, nested contours and the empty family are included.

Observe that in \eqref{eq:PS}, every contour has the same external phase $q$, and
the only interaction between contours is that their supports must be at
distance at least two. The right-hand side is therefore the partition
function of a \textbf{polymer gas} with activities $e^{-\Psi(\Gamma)}$.
If these activities decay exponentially in the size of the support
with a large rate (a Peierls bound), the cluster expansion controls the
polymer gas, and with it the phase $q$.

Two features of this argument matter for what follows. First, the activity \eqref{int:Psi} is a ratio. It compares the configurations
containing $\Gamma$ with those in which $\Gamma$ has been erased, in
the same region and with the same exterior. Second, the partition functions of the interior that enter this ratio are themselves of the form
\eqref{eq:PS}, in regions of smaller level. This is why bounds on
$\Psi$ are proved by induction on the level. Both features, an activity
defined as a ratio and an induction that controls it, carry over to the
continuum and organize the whole proof.

\subsection{From lattices to disks: a single vacancy}\label{sec:int-vacancy}

For disks, the scheme of Section~\ref{sec:int-lattice} meets three obstacles.
\begin{enumerate}[label=(\alph*)]
\item \emph{There are no predefined sites.} Whether a region looks
like a triangular lattice, and which lattice, has to be inferred from
the positions. The same holds for the sites, the bonds between neighbors and the
defects (Section~\ref{sec:geometry}).
\item \emph{Disks vibrate.} Even in a perfect crystal the disks are
not frozen. Each center moves in a cage of size $O(1/\log z)$, and the
entropy of this motion, about $-2\log\log z$ per disk, is a leading
contribution to the free energy. Erasing a defect therefore cannot mean replacing it by a fixed phase. It means replacing it by a
crystal whose disks are still random.
\item \emph{There is no positional order.} Even when the packing is
nearly triangular near a defect, a disk far from the defect can be
far from the corresponding lattice site. The continuum analogue of the
contour activity \eqref{int:Psi} must therefore be bounded uniformly
in the positions that are kept as boundary condition, not only for a
perfect lattice outside.
\end{enumerate}
In the proof, obstacle (a) is dealt with in Section~\ref{sec:geometry}, and (b) by the
analysis of integrals over displacements in
Section~\ref{sec:displacements}. Finally, for (c), before a defect is erased, we test that the displacements in an annulus around it are close to those
of an affine lattice; this makes it possible to replace the actual
exterior by an ideal one (Sections~\ref{tra:sec}
and~\ref{sec:exchange}).

Before turning to the general construction, we show by an example the form that the activity takes. Suppose, for the moment, that the sites in a bounded region have already been
identified. We also fix a boundary condition $\xi$, consisting of the disks outside the region. Inside the region, we consider two kinds of configurations: those
with one disk per site, whose positions $Y$ have density
$w_0(Y\mid\xi)$ with integral $Z_0(\xi)>0$, and those with exactly one
vacant site, of total weight $Z_1(\xi)$. Next, in both cases, we discard the configuration in the region and draw new positions $Y$ with density
$w_0(\cdot\mid\xi)/Z_0(\xi)$. The resulting unnormalized density of $Y$ is therefore
\begin{equation}\label{int:vacancy}
 (Z_0+Z_1)\frac{w_0(Y\mid\xi)}{Z_0}
   =w_0(Y\mid\xi)\left(1+\frac{Z_1(\xi)}{Z_0(\xi)}\right).
\end{equation}
After the replacement, every configuration is perfect. In other words, the vacancy survives only as the factor $1+Z_1/Z_0$ multiplying the density of the perfect
configurations (Figure~\ref{fig:int-vacancy}). Thus, the ratio $Z_1/Z_0$ plays the role of $e^{-\Psi(\Gamma)}$ in \eqref{int:Psi}: the weight of the
configurations with the defect, divided by the weight of the same
region with the defect erased, for the same boundary condition.
Heuristically, it is of order $z^{-1}$ up to factors polynomial in $\log z$,
because the vacancy leaves an area of about $v_*$ unused
(Section~\ref{sec:int-model}). The task, then, is to prove bounds of this kind uniformly in $\xi$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\def\IntroSp{0.62}\def\IntroRd{0.28}
\foreach \IntroPanel/\IntroXo in {0/0,1/7.6}{%
 \begin{scope}[shift={(\IntroXo,0)}]
 \foreach \i in {-4,...,4}{\foreach \j in {-4,...,4}{%
   \pgfmathsetmacro\px{\IntroSp*(\i+0.5*\j)}%
   \pgfmathsetmacro\py{\IntroSp*0.8660254*\j}%
   \pgfmathsetmacro\rr{sqrt(\px*\px+\py*\py)/\IntroSp}%
   \pgfmathtruncatemacro\inpanel{\rr<3.2 ? 1 : 0}%
   \pgfmathtruncatemacro\inreg{\rr<2.2 ? 1 : 0}%
   \pgfmathtruncatemacro\isvac{(\i==1 && \j==0 && \IntroPanel==0) ? 1 : 0}%
   \ifnum\inpanel=1
     \ifnum\inreg=1
       \ifnum\isvac=0
         \ifnum\IntroPanel=0
           \pgfmathsetmacro\dx{0.035*sin(97*\i+61*\j+13)}%
           \pgfmathsetmacro\dy{0.035*cos(71*\i+43*\j+5)}%
         \else
           \pgfmathsetmacro\dx{0.035*sin(53*\i+89*\j+7)}%
           \pgfmathsetmacro\dy{0.035*cos(37*\i+101*\j+11)}%
         \fi
         \draw[fill=white] (\px+\dx,\py+\dy) circle (\IntroRd);
       \else
         \draw[densely dotted,black!65,thick] (\px,\py) circle (\IntroRd);
       \fi
     \else
       \pgfmathsetmacro\dx{0.035*sin(97*\i+61*\j+13)}%
       \pgfmathsetmacro\dy{0.035*cos(71*\i+43*\j+5)}%
       \draw[fill=gray!40] (\px+\dx,\py+\dy) circle (\IntroRd);
     \fi
   \fi
 }}
 \draw[dashed,thick] (0,0) circle ({2.35*\IntroSp});
 \node at (2.05,1.95) {$\xi$};
 \end{scope}}
\draw[-{Stealth[length=2.5mm]},thick] (2.55,0) -- (5.05,0)
  node[midway,above,font=\small]{replace};
\node[font=\small,align=center] at (0,-2.65)
  {configurations with one vacancy\\ (total weight $Z_1(\xi)$)};
\node[font=\small,align=center] at (7.6,-2.65)
  {one disk per site, density\\
   $w_0(Y\mid\xi)\,\bigl(1+Z_1(\xi)/Z_0(\xi)\bigr)$};
\end{tikzpicture}
\caption{The single-vacancy example. Left: a configuration with one
vacant site (dotted) inside the dashed circle; the shaded disks outside
form the boundary condition $\xi$. Right: after the replacement, the region
contains one disk per site, at positions drawn from
$w_0(\cdot\mid\xi)/Z_0(\xi)$. Doing the same with the perfect
configurations and adding up gives \eqref{int:vacancy}: the vacancy
survives only as the factor $1+Z_1(\xi)/Z_0(\xi)$.}
\label{fig:int-vacancy}
\end{figure}

Two more features of the construction already appear in this example.

First, we replace only when the boundary condition passes certain tests, say
$\xi\in A$. The factor in \eqref{int:vacancy} then becomes
$1+\mathds{1}_A(\xi)Z_1(\xi)/Z_0(\xi)$. For $\xi\notin A$, on the other hand, the configurations with a vacancy are left unchanged and contribute separately. In
particular, the ratio needs to be defined, and estimated, only where
the replacement is made.

Second, when a larger region is replaced later, a disk whose position was
part of $\xi$ may now lie in the interior and be integrated over. As a
function of this position, the indicator $\mathds{1}_A$, and hence the factor
$1+\mathds{1}_AZ_1/Z_0$, can be discontinuous, which is incompatible with
the smooth analysis of the displacement integrals. We therefore expand the product of
such factors, selecting in each one either $1$ or the second term.
On the one hand, selecting $1$ imposes no restriction. On the other hand, whenever the second term is selected, the positions on which it depends are kept fixed until its
contribution has been estimated. In the construction, this is done by \textbf{frozen sets} and replacement restrictions: regions that later
replacements may not change, or may erase only as a whole.

One further difference concerns the induction. In the lattice argument, the induction runs over the level, which counts
nesting. By contrast, for disks, it runs over the \textbf{radius of replacement}:
defects are examined at radii $r_0<r_1<\cdots$ growing geometrically,
and a defect that has not been removed at one radius is examined again
at the next. A single vacancy may thus be considered at several
successive radii even though no further defect is enclosed. Each time
it survives a round it pays a price, and this is how defects accumulate
the decay needed to control their number at larger scales.

In summary, Table~\ref{tab:int-dictionary} collects the correspondence between the
lattice template of Section~\ref{sec:int-lattice} and the construction for
disks.

\begin{table}[tbp]
\centering\small
\begin{tabular}{@{}p{2.9cm}p{5.3cm}p{6.8cm}@{}}
\toprule
 & Lattice models (Section~\ref{sec:int-lattice}) & Hard disks (this paper)\\
\midrule
Sites and bonds & given in advance & read off from the positions
  (Section~\ref{sec:geometry})\\
Reference states & finitely many constant configurations $q$ &
  triangular lattices with spacing $2a_j$, in every orientation, whose
  disks still vibrate\\
Contour & finite connected set of incorrect sites, with its
  configuration & defects (bad centers and frozen sets) inside an enclosure\\
Erasing a contour & put $q$ on its support & refill a circular region with one disk per lattice site, at random positions\\
Induction over & the level (depth of nesting) & the radius $r_i$ of
  replacement (rounds)\\
Contour activity & a number, $e^{-\Psi(\Gamma)}$ in \eqref{int:Psi} & a
  function $A(S)$ of the surrounding configuration\\
Peierls bound & $e^{-\Psi(\Gamma)}$ exponentially small in
  $|\supp\Gamma|$ & a bound for a single replacement, uniform in the
  surrounding configuration\\
Polymer gas & \eqref{eq:PS} & a polymer sum that stays inside the
  integral over positions\\
Choice of phase & stable phases minimize the (truncated) free energy &
  the spacing $2a_j$ maximizes the pressure
  (Section~\ref{sec:pressure}); all orientations are equivalent\\
\bottomrule
\end{tabular}
\caption{A dictionary between the lattice template and the construction
for hard disks.}
\label{tab:int-dictionary}
\end{table}

\subsection{Overview of the proof}\label{sec:int-plan}

The proof follows the lattice argument of Section~\ref{sec:int-lattice}: defects
are removed one at a time, and what has been removed is resummed. However, three things that this argument takes for granted are not available for disks,
and each of them dictates one part of the construction. First, there is no
lattice: sites, bonds and defects have to be read off from the positions of
the disks. Second, even a crystal without any defect fluctuates. Its weight
is the volume of the set of positions that its disks can occupy, an integral
over all of them at once, so the weight of a defect cannot be computed
locally, as the energy of a contour can. Third, the configuration outside a
defect is arbitrary, not one of finitely many phases, and a
replacement must be shown to be favorable whatever it is. As we saw, the single vacancy of Section~\ref{sec:int-vacancy} already shows the form the argument
takes. We now describe how it is carried out in general, following the
difficulties in the order in which they arise.
For orientation, Figure~\ref{fig:int-structure} shows how the sections depend on each other.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,
    inner sep=3pt,text width=3.9cm,minimum height=1.05cm,fill=white,
    execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000}},
  key/.style={box,fill=gray!14},
  arr/.style={-{Stealth[length=2mm]},semithick}]
 \node[box] (s2)  at (0,0)     {Section~\ref{sec:geometry}\\ Geometry: lattice coordinates,\\ bad centers, splitting the constraints};
 \node[box] (s6)  at (5.2,0)   {Section~\ref{sec:displacements}\\ Displacement integrals:\\ functional inequalities, stiffness};
 \node[box] (s34) at (0,-2.0)  {Sections~\ref{sec:twosequences}--\ref{sec:round}\\ Rounds:
   polymer representation, reduction to one replacement};
 \node[box] (s7)  at (5.2,-2.0){Section~\ref{tra:sec}\\ Exchange of configurations\\ across a strip};
 \node[box] (s8)  at (10.4,-2.0){Section~\ref{sec:pressure}\\ Lattice spacing\\ and pressure};
 \node[box] (s5)  at (0,-4.0)  {Section~\ref{sec:obs}\\ Joint law of the tests};
 \node[box] (s9)  at (5.2,-4.0){Section~\ref{sec:exchange}\\ Change of the\\ boundary condition};
 \node[box] (s10) at (10.4,-4.0){Section~\ref{sec:trial}\\ Cost of defects at\\ the mean positions};
 \node[box] (s11) at (10.4,-6.0){Section~\ref{sec:cost}\\ Summing\\ over defects};
 \node[key] (s12) at (5.2,-6.0){Section~\ref{sec:closure}\\ Induction: the single-replacement bound in every round};
 \node[key] (s13) at (5.2,-8.0){Section~\ref{sec:passage}\\ Gibbs measure,\\ Theorem~\ref{thm:main}};
 \draw[arr] (s2) -- (s34);
 \draw[arr] (s34) -- (s5);
 \draw[arr] (s34.west) -- ++(-0.35,0) |- (s12.west);
 \draw[arr] (s5) |- (s12);
 \draw[arr] (s6) -- (s7);
 \draw[arr] (s6) -- (s8);
 \draw[arr] (s7) -- (s8);
 \draw[arr] (s7) -- (s9);
 \draw[arr] (s8) -- (s10);
 \draw[arr] (s9) -- (s12);
 \draw[arr] (s10) -- (s11);
 \draw[arr] (s11) -- (s12);
 \draw[arr] (s12) -- (s13);
\end{tikzpicture}
\caption{Logical structure of the proof. Arrows show the main
dependencies; Sections~\ref{sec:geometry} and~\ref{sec:displacements}
are used throughout. The shaded boxes contain the two results that the
other sections serve: the single-replacement bound in every round, and
Theorem~\ref{thm:main}.}
\label{fig:int-structure}
\end{figure}

We first decide which disks sit in a crystalline environment: a disk passes
if, out to a fixed large distance, its neighbors look like a slightly
deformed piece of the triangular lattice. Disks that fail this test are called \textbf{bad}; they surround the genuine defects, such as vacancies
and dislocations. Two geometric facts make this classification useful
(Section~\ref{sec:geometry}). First, defects waste area: near a bad center, the cells
of the disks cannot all be as small as in the close packing, and since
unused area costs about $\log z/v_*$ per unit area, a bad center is expensive. Second, local order implies global order: by geometric rigidity~\cite{FJM}, a region
in which every disk looks locally crystalline is, as a whole, close to a
rigidly moved piece of lattice. This lets us fix the graph of neighbors and
integrate over the positions of the disks, holding the bad centers and a layer
around them fixed. However, the integration itself creates a second, milder kind of defect. Indeed, the hard-core constraint between two neighbors is an indicator,
which behaves badly under integration, so we split it into a smooth factor,
positive only when the two disks are apart and their relative displacement
is moderate, and a remainder supported on rare configurations: two disks
almost touching, or a bond deviating unusually far from its lattice
position. Bonds on which the remainder is kept are called \textbf{frozen}: the positions on which the remainder depends are held fixed until a later replacement removes it.

Next, we turn to the removal of defects. In the lattice argument, a contour is removed by multiplying and dividing by
the weight of the region without it. For disks, however, there are no contours to remove, so we remove defects by replacements (Sections~\ref{sec:twosequences}
and~\ref{sec:round}). Specifically, around a defect, we look for a large annulus in which
the configuration is a perfect piece of crystal without frozen sets
(Figure~\ref{fig:int-enclosure}). Such an annulus is an \textbf{enclosure} of the defects inside it. To \textbf{erase} an enclosure, we clear the inside of a large circle and refill it with one disk per lattice site, at random positions. Undoing the replacements then expresses the partition function as an integral, over the configuration
after the replacements, of a polymer sum like \eqref{eq:PS}, with the two
differences already seen for the vacancy: the polymer activities depend on
the configuration outside, so the polymer sum stays inside the integral, and
the positions on which a factor depends must be kept fixed until it is
estimated. Moreover, a defect may sit where the crystal is not clean enough for an
annulus to be found, so the search is repeated at geometrically growing
radii, in rounds; the induction runs over the radius instead of the level of
contours. Finally, bad centers are removed by \textbf{physical} replacements, which can
change the graph and the number of disks, and frozen bonds by
\textbf{auxiliary} replacements, which keep the graph and replace positions only.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \fill[blue!7] (0,0) circle (3.1);
 \fill[gray!28] (0,0) circle (1.55);
 \fill[blue!7] (0,0) circle (0.95);
 \fill[white] (0,0) circle (0.5);
 \draw (0,0) circle (0.5);
 \draw (0,0) circle (3.1);
 \draw[densely dashed,thick] (0,0) circle (2.25);
 \foreach \a/\d in {20/0.18,140/0.28,250/0.22,320/0.12,80/0.3}
   \fill[red!75!black] (\a:\d) circle (0.045);
 \draw[gray] (0,0) -- (35:0.5)  node[pos=1.35,black]{$r$};
 \draw[-{Stealth[length=2mm]}] (4.1,2.2) node[right,align=left]
   {annulus $r<|x|<R$: every site occupied,\\ no frozen sets} -- (2.3,1.6);
 \draw[-{Stealth[length=2mm]}] (4.1,1.0) node[right]
   {test band, here $[s/20,\,5.5s]$} -- (1.2,0.55);
 \draw[-{Stealth[length=2mm]}] (4.1,0.0) node[right,align=left]
   {radius $\approx80s$: inside is erased and\\ refilled, one disk per site}
   -- (2.25,-0.15);
 \draw[-{Stealth[length=2mm]}] (4.1,-1.15) node[right]
   {outer radius $R$} -- (2.95,-0.95);
 \draw[-{Stealth[length=2mm]}] (4.1,-2.2) node[right]
   {defects (bad centers or frozen sets) inside radius $r$} -- (0.25,-0.2);
\end{tikzpicture}
\caption{Geometry of a physical enclosure (not to scale: $s=10^5r$ and
$R=4\cdot10^6s$). The tests look at the displacements in the shaded
band; for auxiliary enclosures the band
is $[s/20,88s]$.}
\label{fig:int-enclosure}
\end{figure}

Two features of the rounds come from the need to estimate, later, what the earlier rounds produced. First, a defect that survives a round contributes the probability that its enclosure survived, and these probabilities and their derivatives must stay under control; we therefore let every enclosure survive with a small probability on purpose, so that no survival probability is ever close to zero. Second, before erasing an enclosure, we test that the disks in a band of the annulus are close to an affine lattice. These tests are what later allows the outside world to be replaced by an ideal crystal. Their price is that a physical test is performed on a separate run of the auxiliary procedure, and products of probabilities over independent runs have to be converted into probabilities in a single run (Section~\ref{sec:obs}).

To compare procedures that differ only in a region, we also write the density after several rounds as a function of the final configuration (Proposition~\ref{prop:multiround}). This gives exact identities for removing the physical factors of earlier rounds, for prescribing the boundary of a replaced region (Section~\ref{sec:obs}), and for the exterior of a physical replacement (Section~\ref{sec:exchange}). These identities rest on knowing, at each step, which positions can affect the probability of a replacement, and this is what allows us to integrate out the factors selected in earlier rounds while summing over the possible sets of frozen bonds. In the auxiliary calculation, the two integrals being compared have prescribed boundary positions, and the factors along the boundary are kept in both; in the physical calculation, the two configurations are instead integrated against the same measure outside a curve in their common annulus.

With these features in place, the rounds can be iterated, provided one estimate holds: a Peierls-type bound for one replacement, namely that the configurations with a defect inside the replaced disk weigh much less than the crystalline configurations that replace them, whatever lies outside. Granting it, a cluster expansion turns the polymer sum into small local corrections: a shift of the log fugacity, weak smooth interactions, and probabilities of new frozen sets, which later rounds must remove. In particular, the output has the same form as the input, so the next round can proceed.

Everything therefore rests on this single-replacement bound, and the third
difficulty is now in full view: the two integrals to be compared share an
arbitrary boundary condition, about which we know only that it passed the
tests. Unfortunately, neither integral can be computed directly. Instead, we compare both with the
corresponding integrals for an ideal boundary condition, a perfect crystal
on a torus, by exchanging configurations across an annular strip
(Sections~\ref{tra:sec} and~\ref{sec:exchange}). More precisely, two random configurations are coupled near the strip and blended gradually across it, so that the
result agrees with the first configuration on one side and with the second
on the other. Moreover, the blending is slower where disks nearly touch, so that no
constraint is violated, and the free energy lost is small compared with the
cost of coupling the two configurations on the strip. However, one exchange is not enough, because this coupling cost can be large; a second exchange, across a
nested strip, produces a torus configuration whose relative entropy
controls it. The upshot of the two exchanges is that the cost of the defects relative to the crystal is at most the free-energy cost of placing the old interior, defects
included, inside a perfect crystal, up to a small error. This is where the
uniformity in the boundary condition comes from.

It remains to price defects inside a perfect crystal, and here the second
difficulty, the fluctuations of the crystal, has to be faced. Recall that, with the graph fixed, the weight of the free positions is the exponential of minus an energy, which is a sum of convex wall potentials and of the weak interactions left over from earlier rounds. The walls have flat regions: they vanish unless two disks nearly touch or a bond deviates too far. The interactions can contribute negative curvature, whose size in the metric of the bond stretches is bounded uniformly in the volume. Thus, the energy provides no uniform positive curvature. The hard core nevertheless makes the crystal stiff
(Section~\ref{sec:displacements}). The mechanism is that, with high probability, one can move a few nearby disks so that a given pair comes into contact while all other
constraints stay satisfied, and the sharp curvature of the wall at contact
then spreads to the whole distribution. Combined with the near log-concavity of the measure, optimal transport, the recent $O(1)$ bound on the Kannan--Lov\'asz--Simonovits
constant~\cite{BKL,SZ} and a dimension-free logarithmic Sobolev
inequality~\cite{LS}, this gives Poincar\'e and transport inequalities that
are uniform in the number of disks. Their main consequence is a
stiffness estimate: the logarithm of the free volume is uniformly concave as a function of the average gaps between neighbors (for a single disk between two fixed neighbors this is an elementary computation, Remark~\ref{s6:toy}), so changing the gaps
changes it at a rate given by the mean contact forces, plus a definite
penalty.

The stiffness estimate leaves a term that is linear in the stretches of the bonds, and the lattice spacing is chosen to cancel it
(Section~\ref{sec:pressure}). First, for a crystal without defects, the free energy per site has a limit as a function of the spacing, and finite domains differ
from it only near their boundaries and defects. We then choose the spacing that maximizes the pressure, the log weight per unit area. Intuitively, stretching a bond gives the disks more room to move but uses up area, and, at the optimal
spacing, the two effects balance: the free volume gained by lengthening a
bond is exactly paid for by the area it costs. Consequently, when a configuration is written as mean positions plus fluctuations, the cost of defects inside a crystal has no first-order part (Section~\ref{sec:trial}). What remains, by contrast, is definite:
strain is penalized quadratically, and bad centers and empty space are
penalized directly. This is the free-energy cost of a defect, the analogue
of the energy of a contour.

Two tasks remain: to sum over the defects, and to make the factors improve
from round to round so that the induction closes
(Sections~\ref{sec:cost} and~\ref{sec:closure}). For the first task, the defects surviving to a given round are grouped into components carrying \textbf{costs}, which play
the role of the size of a contour. Moreover, a small component that stays isolated through a round lies inside an enclosure that survived, and the survival pays
for an increase of its cost, so defects that persist through many rounds
accumulate an ever larger cost. Since the number of ways to place defects
grows only polynomially with the scale while their costs grow faster, the
sum over all defects converges, with constants that do not depend on the
round. As a by-product, the free energy of large regions with free boundary
exceeds that of the crystal by an amount that vanishes as the rounds
proceed.

Finally, the Gibbs measures are constructed on tori whose periods are
aligned with the lattice (Section~\ref{sec:passage}). Specifically, the event that, after all rounds, the configuration is a nearly perfect crystal, oriented like the
torus, has weight at least that of the crystal, while by the free-energy
bound the total weight exceeds this only by a factor whose logarithm is
small per unit area. Conditioning on the event therefore costs little
relative entropy per unit area and perturbs the DLR equations only
slightly, so limits along growing tori are Gibbs measures. Moreover, averaging over translations erases positional information but not the orientation, which
is pinned by the torus. Since undoing the replacements affects only a small fraction of the disks, the sixth angular moment stays close to one, and symmetrizing over rotations by multiples of $\pi/3$ gives
Theorem~\ref{thm:main}.

The paper is organized accordingly. Specifically, Sections~\ref{sec:geometry} to~\ref{sec:obs} construct the rounds and reduce the theorem to the
single-replacement bound. Sections~\ref{sec:displacements} to~\ref{sec:cost} then prove that bound, and Sections~\ref{sec:closure}
and~\ref{sec:passage} close the induction and construct the Gibbs measures.

\subsection{Conventions and notation}\label{sec:int-conventions}
We close the introduction by fixing conventions that hold throughout the paper. Throughout, $c,C>0$ denote constants whose values may change from one
occurrence to the next. Similarly, a subscript $z$ indicates that the constant may depend on $z$, and $o_z(1)$ denotes a quantity that tends to zero as
$z\to\infty$. As for units, lengths are measured in units of the disk radius.
By contrast, displacements and deviations of bonds are usually measured in units of
$1/\log z$, the typical size of the gaps in the crystal; correspondingly,
positions are integrated with respect to $(\log z)^2\,dX$ per center.

For reference, Table~\ref{tab:int-parameters} lists the main parameters. They are
chosen in the following order: first the geometric constants (such as
$A'$, $\ell_0$, $C_*$, $P_0>32$ and $p>2000+P_0$); then $\gamma_\ar$
small, with $\gamma_\pr=5\gamma_\ar$; then $\rho$ small; then $\tau$
close to one; then $B$ large; and finally $z$ large.

\begin{table}[!t]
\centering\small
\begin{tabular}{@{}lp{4.6cm}p{5.7cm}l@{}}
\toprule
Symbol & Value & Role & Where\\
\midrule
$z$ & large & fugacity & Section~\ref{sec:int-model}\\
$v_*$, $\rho_*$ & $2\sqrt3$, $1/(2\sqrt3)$ & area per disk and density
  of the close packing & Section~\ref{sec:int-model}\\
$\delta$ & $(\log\log z)^{-A'}$, $A'$ large & tolerance in the neighborhood
  condition & Section~\ref{a:G2}\\
$\ell_0$ & fixed, $>40$, not a lattice distance & range of the
  neighborhood condition & Section~\ref{a:G2}\\
$L$ & $(\log\log z)^{1/40}$ & bound on the deviations $n_d\cdot \zeta_e$ of a
  bond allowed by $r_e$ (units of $1/\log z$) & \eqref{eq:split}\\
$\eps$ & $(\log z)^{-1/64}$ & width of the smoothed contact constraint &
  \eqref{eq:split}\\
$m_i$ & $m_0=L^{1.7}$, $m_{i+1}-m_i=(\tau-1)\min(m_i,\delta^2\log z)$ &
  decay required at round $i$ (``cost'') & Section~\ref{sec:gains}\\
$\tau$ & $1<\tau<1.05$, close to $1$ & growth factor of $m_i$ &
  Section~\ref{sec:twosequences}\\
$\gamma_\ar$, $\gamma_\pr$ & small, $\gamma_\pr=5\gamma_\ar$ & decay
  rates of the two procedures & Section~\ref{sec:gains}\\
$\rho$ & small & sets the threshold $T=\rho m_i$ &
  Section~\ref{sec:twosequences}\\
$B$ & large & ratio of successive radii & Section~\ref{sec:gains}\\
$H$ & first $i$ with $m_i\ge \delta^2\log z$ & first physical round &
  Section~\ref{sec:twosequences}\\
$r_i^\ar$, $r_i^\pr$ & $L^{10000}B^i$, $C_*R_i^\ar$ & inner radii of
  enclosures & Section~\ref{sec:gains}\\
$s$, $R_i^b$ & $10^5r_i^b$, $4\cdot10^6s$ & scale of the tests; outer
  radius of enclosures & Section~\ref{sec:gains}\\
$T$, $\alpha$ & $\rho m_i$, $e^{-T}$ & threshold in \eqref{eq:test};
  minimum survival probability & Section~\ref{sec:gains}\\
$N_0$ & $\lceil L^{0.65}\rceil$ & blocks in the tests have side
  $s_l/N_0$ & Section~\ref{a:X2}\\
$a_j$, $s_j$ & $a_j=1+s_j/\log z$, $s_j\to1$ & the lattice spacing is $2a_j$
  & Section~\ref{sec:pressure}\\
$p_j$ & \eqref{eq:flat} & pressure at round $j$ & Section~\ref{sec:pressure}\\
\bottomrule
\end{tabular}
\caption{Main parameters.}
\label{tab:int-parameters}
\end{table}

Similarly, Table~\ref{tab:int-glossary} lists the terms that recur throughout the
paper, with the place where each is defined.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{2.9cm}p{9.6cm}p{2.6cm}@{}}
\toprule
Term & Meaning & Where\\
\midrule
bond & pair of neighboring centers in the graph given by the lattice coordinates & Section~\ref{tl:sec-split}\\
bad center & center that violates the neighborhood condition & Section~\ref{a:G2}\\
fixed, free site & site whose position is held fixed, or integrated, in
  an integral over displacements & Section~\ref{a:G2}\\
orientation & the rotation $Q_i$ (or $Q_e$) taking lattice to physical coordinates at a site (or bond)
  at site $i$ & Section~\ref{geom:frames}\\
margin & lower margin: distance of a bond from contact, linearized, in
  units of $1/\log z$ ($g_e$, later $c_e+n_b\cdot D_eu$); upper margins: room
  left below the bound $L$ & Sections~\ref{tl:sec-split}, \ref{a:R0}\\
frozen bond & bond on which the term $I_e(1-r_e)$ of \eqref{eq:split}
  is kept & Section~\ref{tl:sec-split}\\
frozen set & a frozen bond, a set covered by a selected walk, or a set
  $V_\beta$; it is erased only as a whole & Section~\ref{a:T3}\\
replacement restriction & ban, through the round of a selected factor $U_\beta$, on replacements that would inspect or change its arguments; later replaced by a frozen set & Section~\ref{round:input}\\
procedure & physical ($b=\pr$; may change the graph and the number of
  disks) or auxiliary ($b=\ar$; fixed graph) & Section~\ref{a:T3}\\
round, time & round $i$ performs all replacements at radius $r_i$
  simultaneously; time $i$ refers to the configuration after rounds
  $0,\dots,i-1$ & Section~\ref{a:T3}\\
enclosure, class & clean annulus around defects; enclosures of the same defects form a class, of which one is tried &
  Section~\ref{sel:procedure}\\
erase, survive & an erased enclosure has the inside of its circle replaced by
  crystal; otherwise the defects it encloses survive the round & Section~\ref{a:T3}\\
coordinate system & map assigning lattice coordinates near a good center; there are twelve, related by the lattice symmetries & Section~\ref{a:G2}\\
test, survival & conditions on the displacements in a band, checked
  before an enclosure is erased; an enclosure survives with probability
  at least $\alpha$ & Sections~\ref{a:X2} and~\ref{ann:tests}\\
protected region & region whose observed positions later replacements may
  not change & Section~\ref{ann:tests}\\
observation & positions read in the band $D_{\rm ins}$ for a physical
  test & Section~\ref{a:O2}\\
walk & sequence of balls covering a connected set; it carries the freezing weight $T_\sigma$ & Sections~\ref{sec:cluster}--\ref{a:S3}\\ density after several rounds & formula~\eqref{eq:multiround}, with the factors of earlier rounds evaluated at the final positions & Section~\ref{sec:multiround}\\ prescribed-boundary procedure & auxiliary procedure on a replaced region whose boundary sites are prescribed from the start & Section~\ref{obs:boundary}\\
cost & decay accumulated by a component of surviving defects &
  Section~\ref{sel:isolated}\\
isolated, attached & a component is isolated if it stays far from all
  others and from the boundary vertex $\partial$; components near the
  boundary are attached to $\partial$ & Section~\ref{sel:isolated},
  Section~\ref{a:K2}\\
\bottomrule
\end{tabular}
\caption{Terms used throughout the paper.}
\label{tab:int-glossary}
\end{table}

\section{The triangular lattice}\label{sec:geometry}

At large fugacity, a typical configuration of hard disks looks, away from a
sparse set of defects, like a slightly deformed piece of the triangular
lattice. This section makes that picture precise and introduces the
variables in which the deformation is described. Note that nothing here is probabilistic: every statement concerns a single configuration.

We first fix notation for the lattice and prove a discrete Korn
inequality (Lemma~\ref{lem:shell}): the \textbf{stretches} of the bonds control the full discrete gradient of a displacement field. This matters because the hard-core constraints only see stretchings, and this lemma is what
later turns them into control of all displacements. We then introduce
a local test, the \textbf{neighborhood condition}, which decides whether
a disk sits in a crystalline environment, and show that the disks
passing it can be labeled by lattice sites (Section~\ref{a:G2}). Disks failing it are called \textbf{bad}; they surround the actual defects of the packing, such as vacancies. Moreover, every bad center forces an excess area of order $\delta$ nearby
(Lemma~\ref{lem:packing}), and this is ultimately why defects are rare.
Around the bad centers, we then single out a layer of \textbf{fixed} sites; all
other sites are \textbf{free}. Next, in Section~\ref{geom:charts}, we extend lattice coordinates to large regions, prove a quantitative rigidity estimate,
and show that moving the free disks changes neither the bonds nor
the neighbor lists, as long as the triangles they span stay close to
rotated lattice triangles. This is what allows us to integrate over
disk positions with the graph of bonds held fixed. Finally, in
Section~\ref{tl:sec-split}, we write each hard-core constraint between bonded
disks as a smooth, log-concave factor plus a remainder. Bonds on which
the remainder is kept are called \textbf{frozen}.

Throughout, $z$ is large, and $c,C$ denote positive constants that do not
depend on $z$; they may depend on the fixed parameters $\ell_0$, $k_0$ and
$A'$ introduced below, which are chosen in this order. In a typical configuration, distances between neighboring centers are close to $2$, and departures from a perfect lattice
are measured against two small lengths. The first is the scale $1/\log z$ of
thermal motion: at fugacity $z$, the gap between neighboring disks is
typically of order $1/\log z$ (the optimal lattice spacing turns out to be
$2a_j$ with $a_j=1+s_j/\log z$ and $s_j\to1$). Accordingly, bond
deviations will be measured in units of $1/\log z$. The second is the tolerance
$\delta=(\log\log z)^{-A'}$ of the neighborhood condition. It is much larger
than the thermal scale, so that thermal displacements do not violate the
condition, while $(\log z)\delta\to\infty$, so that the excess area forced by a
bad center is costly.

\subsection{Notation and a discrete Korn inequality}\label{tl:sec-notation}
We begin with notation for the triangular lattice and with the one inequality about it that the rest of the paper needs: a discrete Korn inequality, which controls all bond increments by their stretches. Recall that $\Lambda=B_0\Z^2$ with basis vectors $(2,0)$ and $(1,\sqrt3)$.
Its nearest-neighbor distance is $2$, so unit disks centered at the points
of $\Lambda$ form the close-packed configuration. Identifying $\R^2$ with
$\mathbb C$, the six shortest nonzero lattice vectors are
\[
 \cS=\{b\in\Lambda:|b|=2\}=\{2e^{\ii k\pi/3}:k=0,\dots,5\},
\]
and for $b\in\cS$ we write $n_b=b/2$ for the corresponding unit vector.
Moreover, the lattice cuts the plane into equilateral \textbf{elementary triangles}
of side $2$ and area $\sqrt3$ with vertices in $\Lambda$. Each lattice site
is a vertex of six of them, and each bond (defined below) is a side of
exactly two. The Voronoi cell of a lattice site is a regular hexagon of
inradius $1$ and area $v_*=2\sqrt3$, the area per disk at close packing.
Its circumradius
\[
 R_\Lambda=2/\sqrt3
\]
is the \textbf{covering radius} of $\Lambda$: every point of the plane lies
within distance $R_\Lambda$ of a lattice site. It is also the circumradius
of the elementary triangles (see Figure~\ref{tl:fig-lattice}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95]
 \def\h{1.7320508}
 \fill[gray!15] (0,0)--(2,0)--(1,\h)--cycle;
 \foreach \j in {-2,...,2}{\foreach \i in {-5,...,5}{
   \pgfmathsetmacro{\x}{2*\i+\j}\pgfmathsetmacro{\y}{\h*\j}
   \ifdim \x pt<4.5pt \ifdim \x pt>-4.5pt
    \fill (\x,\y) circle (1.6pt);
   \fi\fi}}
 \draw[thick,blue!70!black] (30:1.1547)--(90:1.1547)--(150:1.1547)--(210:1.1547)--(270:1.1547)--(330:1.1547)--cycle;
 \draw[dashed] (0,0) circle (1.1547);
 \foreach \a in {0,60,...,300}{\draw[->,thick,red!70!black] (0,0)--(\a:1.9);}
 \node[red!70!black,below right=-1pt] at (2,0) {$(2,0)$};
 \node[red!70!black,right] at (1.05,\h) {$(1,\sqrt3)$};
 \node[red!70!black,left] at (-1.05,\h) {$(-1,\sqrt3)$};
 \node at (1.42,0.42) {$T$};
 \draw[<-] (-0.97,-0.6)--(-4.5,-0.87) node[left,align=right]{Voronoi cell,\\ area $v_*=2\sqrt3$};
 \draw[<-] (0.82,-0.82)--(4.5,-0.87) node[right,align=left]{circle of radius\\ $R_\Lambda=2/\sqrt3$};
\end{tikzpicture}
\caption{The lattice $\Lambda$ near the origin: the six vectors of $\cS$
(red), an elementary triangle $T$ (shaded), the hexagonal Voronoi cell of
the origin (blue) and the circle of radius $R_\Lambda$ (dashed), which
passes through the vertices of the hexagon.}
\label{tl:fig-lattice}
\end{figure}

A \textbf{bond} is an unordered pair $\{i,j\}$ of lattice sites with
$j-i\in\cS$. For bookkeeping, we fix an orientation of each bond once and for all and write
$e=(i,i+b)$ with $b\in\cS$. Reversing this orientation replaces $b$ by $-b$,
and all formulas below are invariant under this change. For a function $u$
on the sites with values in $\R^2$ (a \textbf{displacement field}), put
\[
 D_eu=u_{i+b}-u_i .
\]
On a lattice torus $\Lambda/\Gamma$, where $\Gamma\subset\Lambda$ is a
sublattice of rank two, sites, bonds and triangles are the $\Gamma$-orbits
of those of $\Lambda$, and $D_e$ is defined in the same way.
If the endpoints of $e$ are moved by $\lambda u_i$ and $\lambda u_{i+b}$,
the length of the bond changes by $\lambda\,n_b\cdot D_eu+O(\lambda^2)$. Accordingly, we call $n_b\cdot D_eu$ the \textbf{stretch} of the bond; the rest of $D_eu$
rotates the bond to first order.

Two elementary facts about the lattice are used repeatedly.
We begin with the directions of the bonds. The three lines $\R b$, $b\in\cS$, meet at angles
$\pi/3$. For a unit vector $w$, the condition $|b\cdot w|<1$ says that the
line $\R b$ makes an angle larger than $\pi/3$ with $\R w$. The lines with
this property form an open interval of directions of length $\pi/3$, which
contains at most one of the three lines $\R b$. Hence, at most one pair
$\pm b$ satisfies $|b\cdot w|<1$ (in particular, at most one satisfies
$|b\cdot w|<1/2$). Consequently, every $v\ne0$ admits two linearly
independent $b,b'\in\cS$ with $b\cdot v\ge|v|$ and $b'\cdot v\ge|v|$.

Next, we record the symmetries. The group $\cP$ of orthogonal maps preserving
$\Lambda$ has twelve elements: the six rotations by multiples of $\pi/3$
and the reflections in the three lines $\R b$ and in the three lines
$\R(\ii b)$, $b\in\cS$. In particular, for each $b\in\cS$, the reflection in
the line $\R b$ is a symmetry of $\Lambda$ fixing $b$. This is used later
to show that certain derivatives attached to a bond are parallel to
$n_b$.

\begin{lemma}\label{lem:shell}
Let $u$ be an $\R^2$-valued function on the sites of a lattice torus
$\Lambda/\Gamma$, or a finitely supported $\R^2$-valued function on
$\Lambda$. Then, with both sums over all bonds,
\begin{equation}\label{tl:korn}
 \sum_e|D_eu|^2\le 4\sum_e|n_b\cdot D_eu|^2 .
\end{equation}
More precisely, let $A_T$ be the gradient, on the elementary triangle $T$,
of the continuous function that equals $u$ at the sites and is affine on
every elementary triangle. Then,
\begin{equation}\label{tl:korn-id}
 \sum_e|D_eu|^2+6\sum_T(\tr A_T)^2=4\sum_e|n_b\cdot D_eu|^2 .
\end{equation}
\end{lemma}

Informally, the lemma says that bonds cannot rotate collectively without being
stretched somewhere: on a torus, or with zero boundary values, the only
displacement fields that preserve all bond lengths to first order are the
constants. It is a discrete version of Korn's inequality
$\|\nabla u\|_2^2\le2\|\sym\nabla u\|_2^2$ for periodic or compactly
supported $u$, and \eqref{tl:korn-id} is the counterpart of the identity
$\|\nabla u\|_2^2+\|\operatorname{div}u\|_2^2=2\|\sym\nabla u\|_2^2$.
By \eqref{tl:korn-id}, equality holds in \eqref{tl:korn} exactly when the
interpolation of $u$ is divergence free, and the constant $4$ cannot be
improved: if $u_x=v(x/R)$ for a smooth, compactly supported, divergence-free
field $v$, then the traces are $O(R^{-2})$ on $O(R^2)$ triangles while
$\sum_e|D_eu|^2$ stays bounded below as $R\to\infty$. Note that only the existence of some constant independent of $u$ and $\Gamma$ is used later.

Moreover, the proof is local: it uses inequalities on single triangles and the
cancellation, edge by edge, of the terms of $\sum_T\det A_T$. This is what
allows the lemma to be extended to fields that vanish at fixed sites and
are expressed in slowly varying local coordinates.

\begin{proof}
For a $2\times2$ matrix $A$ put $m=\frac12\tr A$ and let $p,q$ be defined by
$\sym A=\left(\begin{smallmatrix}m+p&q\\ q&m-p\end{smallmatrix}\right)$.
We use three elementary identities. First, if
$A=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)$ then
$4(p^2+q^2)=(a-d)^2+(b+c)^2=|A|^2-2\det A$, where $|\cdot|$ is the
Frobenius norm. Second and third, if $n_1,n_2,n_3$ are unit vectors at
angles $\theta,\theta+\pi/3,\theta+2\pi/3$, then
\begin{equation}\label{tl:three}
 \sum_{k=1}^3n_kn_k^T=\tfrac32\,\id,\qquad
 \sum_{k=1}^3(n_k^TAn_k)^2=3m^2+\tfrac32(p^2+q^2).
\end{equation}
Both follow from $n^TAn=m+p\cos2\phi+q\sin2\phi$ for $n=(\cos\phi,\sin\phi)$
(and the analogous formula for $nn^T$), since the three angles $2\phi$ are
equally spaced, so that $\sum\cos2\phi_k=\sum\sin2\phi_k=\sum\cos2\phi_k\sin2\phi_k=0$
and $\sum\cos^22\phi_k=\sum\sin^22\phi_k=\frac32$.

We extend $u$ to the continuous function that is affine on each elementary triangle $T$, with gradient $A_T$. If the bond $e$ is a side of $T$, then $D_eu=A_Tb=2A_Tn_b$, and the three sides of $T$ have directions as in
\eqref{tl:three}. Writing $m_T,p_T,q_T$ for the quantities attached to
$A_T$, \eqref{tl:three} gives
\[
 \sum_{e\subset T}|D_eu|^2=6|A_T|^2=24(p_T^2+q_T^2)+12\det A_T,\qquad
 \sum_{e\subset T}|n_b\cdot D_eu|^2=12m_T^2+6(p_T^2+q_T^2).
\]
Every bond is a side of exactly two triangles, so summing over all
triangles and dividing by two,
\[
 \sum_e|D_eu|^2=12\sum_T(p_T^2+q_T^2)+6\sum_T\det A_T,\qquad
 \sum_e|n_b\cdot D_eu|^2=6\sum_Tm_T^2+3\sum_T(p_T^2+q_T^2).
\]
Since $24m_T^2=6(\tr A_T)^2$, the identity \eqref{tl:korn-id} follows once
we show that $\sum_T\det A_T=0$, a discrete form of the fact that $\det\nabla u$ integrates to zero. To see this, note that the number $\sqrt3\det A_T$ is the signed area of the image triangle $u(T)$. By the shoelace formula, it equals
$\frac12\sum\det(u_i,u_j)$, summed over the three sides $(i,j)$ of $T$
traversed counterclockwise. Each bond is traversed once in each direction
by the two triangles containing it, so these terms cancel in the sum over
all triangles. Finally, on a torus, the sum is finite; for finitely supported $u$, only finitely many terms are nonzero.
\end{proof}

\subsection{Recognizing crystalline neighborhoods}\label{a:G2}

The first task is to decide, from the positions alone, which centers sit in a crystalline environment. To this end, let $X$ be a packing: a locally finite set of centers with pairwise
distances at least $2$, in the plane or in a rhombus. On a torus, all
notions below are applied to the periodic extension of the configuration to the plane (the periods are assumed large compared with $\ell_0$). Fix
\[
 \delta=(\log\log z)^{-A'}\ \text{ with $A'$ large},\qquad
 \ell_0>40\ \text{ with }\ \ell_0\ne|x|\ \text{ for all }x\in\Lambda .
\]
Since the set of lattice distances is discrete, $\ell_0$ is at a positive
distance $\kappa_0$ from it, and all errors of order $\delta$ below
(including errors $C\delta$ with $C$ depending on $\ell_0$) are small
compared with $\kappa_0$. Thus, small perturbations never move a lattice
site across the circle of radius $\ell_0$. The bound $\ell_0>40$ only
serves to make the neighborhoods large compared with the distances $2$,
$2R_\Lambda$ and $4$ that appear below.

\label{tl:def-nbhd}
We can now state the local test. A center $p\in X$ \textbf{satisfies the neighborhood condition} if there are
an isometry $\Phi$ of $\R^2$ with $\Phi(0)=p$ and a bijection
\[
 \beta:\Lambda\cap B_{\ell_0}(0)\to X\cap B_{\ell_0}(p)
 \qquad\text{with}\qquad|\beta(x)-\Phi(x)|\le\delta\quad\text{for all }x .
\]
Such a $\beta$ is a \textbf{coordinate system} at $p$, and $x$ is the \textbf{lattice coordinate} of the center $\beta(x)$; it is \textbf{positively oriented} if $\Phi$ preserves orientation.
Centers satisfying the condition are called \textbf{good}. The others fail the condition and are called \textbf{bad}; their number is
denoted by $D$.

Thus, within distance $\ell_0$, the configuration seen from $p$ is a copy
of the lattice seen from the origin, up to a rigid motion and errors at
most $\delta$. Note that the test uses only the centers within distance $\ell_0$ of $p$, that is, the list of pairs of centers at distance less than $\ell_0$
together with their positions. Moreover, necessarily $\beta(0)=p$: if $p=\beta(x)$,
then $|x|=|\Phi(x)-\Phi(0)|=|\beta(x)-\Phi(x)|\le\delta$, so $x=0$.

\begin{remark}\label{tl:rem-vacancy}
A bad center is not itself a defect but a center that sees a defect. For example, suppose that one site of a perfect lattice is vacant. Then, every center whose ball of radius $\ell_0$ contains the vacant site fails the condition, since its
ball contains one center too few. Hence, a single vacancy produces a disk of
radius about $\ell_0$ containing of order $\ell_0^2$ bad centers, surrounded by
good centers (see Figure~\ref{tl:fig-vacancy}). In the same way, any defect makes
all centers within distance about $\ell_0$ fail.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.5]
 \def\h{0.8660254}
 \begin{scope}
  \clip (-7.2,-4.3) rectangle (7.2,4.3);
  \fill[gray!18] (0,0) circle (3.9);
  \fill[gray!50] (0,0) circle (2.45);
  \foreach \j in {-5,...,5}{\foreach \i in {-10,...,10}{
    \pgfmathtruncatemacro{\z}{abs(\i)+abs(\j)}
    \ifnum\z>0 \fill ({\i+0.5*\j},{\h*\j}) circle (2.2pt); \fi}}
 \end{scope}
 \node[red!70!black] at (0,0) {\large$\times$};
 \draw (-7.2,-4.3) rectangle (7.2,4.3);
 \draw[<-] (0.9,2.0)--(8.2,2.8) node[right]{bad centers};
 \draw[<-] (3.4,1.2)--(8.2,1.3) node[right]{fixed good centers};
 \draw[<-,red!70!black] (0.3,-0.1)--(8.2,-0.2) node[right]{vacant site};
 \draw[<-] (5.6,-2.6)--(8.2,-1.7) node[right]{free centers};
\end{tikzpicture}
\caption{Schematic, not to scale: the classification of the centers near a
single vacancy ($\times$) in an otherwise perfect lattice. Every center
within distance about $\ell_0$ of the vacancy fails the neighborhood
condition (dark); the good centers within $k_0$ steps of a bad center are fixed
(light; Section~\ref{tl:def-fixed}); all other centers are free. In
reality $\ell_0>40$, so the dark disk contains thousands of centers.}
\label{tl:fig-vacancy}
\end{figure}

As the next lemma shows, coordinate systems at a good center are unique up to the twelve lattice symmetries, and coordinate systems at neighboring good centers fit together. This is what allows lattice coordinates to be carried from one center to the next.

\begin{lemma}\label{tl:lem-charts}
Let $p$ be good, with coordinate system $\beta$ and isometry $\Phi$.
\begin{enumerate}[label=(\roman*)]
\item The centers $\beta(b)$, $b\in\cS$, are exactly the centers at distance
at most $2+\delta$ from $p$; every center other than $p$ and these six is at
distance at least $2\sqrt3-\delta$ from $p$. We call them the six
\textbf{lattice neighbors} of $p$.
\item The coordinate systems at $p$ are exactly the maps $\beta\circ P$, $P\in\cP$. Thus,
there are twelve of them, and a coordinate system is determined by the lattice neighbor
that receives the coordinate $(2,0)$ together with the orientation.
\item Let $q=\beta(x_q)$, $x_q\in\cS$, be a good lattice neighbor of $p$, with
coordinate system $\beta_q$. There is a lattice isometry $\Pi(x)=P(x-x_q)$, $P\in\cP$,
such that $\beta=\beta_q\circ\Pi$ at every lattice site $x$ with
$|x|<\ell_0$ and $|x-x_q|<\ell_0$. If both coordinate systems are positively oriented,
$P$ is a rotation, and the rotation parts of $\Phi$ and $\Phi_q$ agree modulo
$\pi/3$ up to an error $O(\delta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $x\in\Lambda\cap B_{\ell_0}(0)$ we have
$\big||\beta(x)-p|-|x|\big|\le\delta$. Since lattice neighbors of the origin have $|x|=2$, all other nonzero lattice sites have $|x|\ge2\sqrt3$, and centers outside $B_{\ell_0}(p)$ are farther than $40$, the claim follows.

(ii) Each $\beta\circ P$ is a coordinate system, with isometry $\Phi\circ P$. Conversely,
let $\beta'$ be a coordinate system with isometry $\Phi'$. Then, the map $O=\Phi^{-1}\Phi'$ is orthogonal, and, for every $x$, the lattice site $y=\beta^{-1}\beta'(x)$
satisfies $|Ox-y|\le2\delta$. Applied to $x\in\cS$, this shows that $O$ is
within $O(\delta)$ of some $P\in\cP$, hence $|Ox-Px|\le C\ell_0\delta<1/2$ for
$|x|<\ell_0$. Then, $y$ is the lattice site nearest to $Px$, that is, $y=Px$, so
$\beta'=\beta\circ P$.

(iii) The same argument applies to the isometry $\Phi_q^{-1}\Phi$. Indeed, points $x$ of the overlap have $|x-x_q|\le\ell_0-\kappa_0$, so $\beta(x)$ lies within
$\ell_0$ of $q$ and equals $\beta_q(y)$ for some $y$, and then
$|\Phi_q^{-1}\Phi(x)-y|\le2\delta$; also $\Phi_q^{-1}\Phi(x_q)$ is within
$2\delta$ of $0$. Finally, the overlap contains the non-collinear points $0$, $x_q$
and their two common lattice neighbors, so $\Phi_q^{-1}\Phi$ is within
$C\ell_0\delta$ of a lattice isometry $\Pi$ of the stated form on the
overlap, and $y=\Pi(x)$ as before.
\end{proof}

By Lemma~\ref{tl:lem-charts}(i), for good centers $p$ and $q$ the following are equivalent: $q$ is a
lattice neighbor of $p$; $|p-q|\le2+\delta$; $p$ is a lattice neighbor of $q$.
Such a pair is a \textbf{bond}, and the bonds form the \textbf{bond graph} of $X$.
By contrast, two good centers that are not bonded are at distance at least
$2\sqrt3-\delta$, far from contact. Thus, among good centers, only bonded
pairs can come close to violating exclusion; this is why later only the
hard-core constraints across bonds are represented in the integrand
(Lemma~\ref{tl:lem-preserve}(d)), while exclusion is checked directly for
pairs involving a bad center. We also join each good center to its six lattice neighbors, good or not; this gives the \textbf{step graph}, whose edges between good centers are the bonds. By (iii), coordinate systems at bonded good centers differ by
lattice isometries, so lattice coordinates can be transported along paths
in the step graph: following an edge means taking a lattice step $b\in\cS$
in the transported coordinates.

To transport coordinates, only the six nearest neighbors of each center
matter. We isolate this weaker property, which is also what
Lemma~\ref{lem:packing} produces.

\label{tl:def-hex}
Precisely, let $0<\chi\le1/10$. A center $q$ is \textbf{$\chi$-hexagonal} if there are an
isometry $\Psi$ of $\R^2$ with $\Psi(0)=q$, called a \textbf{hexagon isometry}
at $q$, and centers $y_b$, $b\in\cS$, with $|y_b-\Psi(b)|\le\chi$. The
centers $y_b$ are the \textbf{hexagon vertices} of $q$. Finally, a \textbf{step} goes from a $\chi$-hexagonal center to one of its hexagon vertices.

For example, a good center is $\delta$-hexagonal: the isometry of a coordinate system is a hexagon
isometry, and the hexagon vertices are the lattice neighbors. In particular, for good centers, steps are the edges of the step graph.

\begin{lemma}\label{tl:lem-hex}
Let $q$ be $\chi$-hexagonal. Its hexagon vertices are distinct, and they
are exactly the centers $\xi\ne q$ with $|\xi-q|<2R_\Lambda$. If $\Psi,\Psi'$ are
hexagon isometries at $q$, then $|\Psi'(x)-\Psi(Px)|\le C\chi|x|$ for some
$P\in\cP$ and all $x$.
\end{lemma}

\begin{proof}
Distinct $b,b'\in\cS$ have $|\Psi(b)-\Psi(b')|\ge2$, so
$|y_b-y_{b'}|\ge2-2\chi>0$, and $|y_b-q|\le2+\chi<2R_\Lambda$. Conversely,
let $\xi\ne q$ be a center with $l=|\xi-q|<2R_\Lambda$; then $l\ge2$. Moreover, the six directions $\Psi(b)-q$ are spaced by $\pi/3$, so one of them makes an angle
$\phi\le\pi/6$ with $\xi-q$, and
\[
 |\xi-\Psi(b)|^2=l^2+4-4l\cos\phi\le l^2-2\sqrt3\,l+4=(l-\sqrt3)^2+1\le\tfrac43 ,
\]
because $|l-\sqrt3|\le2R_\Lambda-\sqrt3=1/\sqrt3$. Hence,
$|\xi-y_b|\le R_\Lambda+\chi<2$, which forces $\xi=y_b$. Finally, for the last claim, $O=\Psi^{-1}\Psi'$ is orthogonal and maps each $b\in\cS$ to within $2\chi$ of
an element of $\cS$, because $\Psi'(b)$ and some $\Psi(b')$ lie within $\chi$
of the same hexagon vertex. As in the proof of Lemma~\ref{tl:lem-charts}(ii),
$O$ is within $C\chi$ of some $P\in\cP$, and $\Psi'(x)=\Psi(Ox)$.
\end{proof}

Consequently, hexagon vertices can be followed from center to center. The next lemma shows that this reproduces a piece of the lattice, with errors that grow only quadratically in the number of steps.

\begin{lemma}\label{tl:lem-extend}
There are absolute constants $c_0,C>0$ with the following property. Let
$K\ge1$ and $0<\chi\le c_0K^{-2}$. Let $p$ be a center such that every center
reached from $p$ by fewer than $K$ steps is $\chi$-hexagonal, and fix a
hexagon isometry $\Phi$ at $p$. Then, there are a set $H\subset\Lambda$ and an
injective map $\beta:H\to X$ with $\beta(0)=p$ such that:
\begin{enumerate}[label=(\alph*)]
\item $H$ contains every lattice site at lattice graph distance at most $K$
from $0$, in particular every $x$ with $|x|\le\sqrt3K$;
\item $|\beta(x)-\Phi(x)|\le CK^2\chi$ for all $x\in H$;
\item if $x,x+b\in H$ with $b\in\cS$ and $x$ at graph distance less than $K$
from $0$, then $\beta(x+b)$ is a hexagon vertex of $\beta(x)$;
\item every center at distance less than $\sqrt3K-2$ from $p$ equals
$\beta(x)$ for some $x\in H$ with $|x|<\sqrt3K$.
\end{enumerate}
\end{lemma}

Thus, as long as all centers met are hexagonal, following steps is like
walking on the lattice: errors accumulate only along bounded paths, the
separation of the disks forces paths with the same lattice
displacement to reach the same disk, and the covering radius rules out
additional disks.

\begin{proof}
\emph{Transport along a path.} Let $p=q_0,q_1,\dots,q_k$, $k\le K$, be a path
of steps. Along such a path, we construct isometries $\Phi_0=\Phi,\Phi_1,\dots$ and lattice coordinates
$x_0=0,x_1,\dots$ in $\Lambda$ such that $\Phi_m(x_m)=q_m$ and, if $m<K$, every
hexagon vertex of $q_m$ lies within $\chi$ of $\Phi_m(x_m+b)$ for exactly one $b\in\cS$; we give that vertex the lattice coordinate $x_m+b$. For $m=0$, this holds by definition.
Given $\Phi_m$, the center $q_{m+1}$ is a hexagon vertex of $q_m$; let
$x_{m+1}=x_m+b_0$ be its lattice coordinate. If $m+1<K$, the center $q_{m+1}$ is
$\chi$-hexagonal. To construct $\Phi_{m+1}$, let $b_1,b_2\in\cS$ be the two vectors for which
$x_m+b_1$ and $x_m+b_2$ are the common lattice neighbors of $x_m$ and
$x_{m+1}$, and let $y_1,y_2$ be the hexagon vertices of $q_m$ with these
lattice coordinates. Moreover, the centers $q_m,y_1,y_2$ lie within $2+3\chi<2R_\Lambda$ of
$q_{m+1}$, so, by Lemma~\ref{tl:lem-hex}, they are hexagon vertices of
$q_{m+1}$. We choose a hexagon isometry $\Psi$ at $q_{m+1}$ and let $\Pi$ be the
lattice isometry with $\Pi(x_{m+1})=0$ that maps $x_m,x_m+b_1,x_m+b_2$ to the
points of $\cS$ near which $\Psi$ places $q_m,y_1,y_2$. It exists because both
triples consist of a lattice neighbor of the center and the two neighbors
adjacent to it. We then set $\Phi_{m+1}=\Psi\circ\Pi$. Then, $\Phi_{m+1}$ and $\Phi_m$
differ by at most $2\chi$ at the three points $x_m,x_{m+1},x_m+b_1$, which
form an equilateral triangle of side $2$. Two isometries that are this close
at such points satisfy
\begin{equation}\label{tl:drift}
 |\Phi_{m+1}(\xi)-\Phi_m(\xi)|\le C\chi(1+|\xi-x_m|)\qquad\text{for all }\xi .
\end{equation} If the path has length $K$, we put $\Phi_K(\xi)=\Phi_{K-1}(\xi)+q_K-\Phi_{K-1}(x_K)$; the added vector has length at most $\chi$, by the choice of $x_K$ at $q_{K-1}$, so \eqref{tl:drift} also holds at the last step. We begin with (b). Summing \eqref{tl:drift} along the path and using
$|x_k-x_m|\le2(k-m)$ gives $|q_k-\Phi(x_k)|=|\Phi_k(x_k)-\Phi(x_k)|\le
C\chi\sum_{m<k}(1+2(k-m))\le CK^2\chi$.

Next, we define $\beta$. Let $H$ be the set of lattice coordinates of centers reached
from $p$ by at most $K$ steps. If two such paths end with the same lattice coordinate
$x$, their endpoints lie within $2CK^2\chi<2$ of each other by (b) and
therefore coincide, since distinct centers are at least $2$ apart. If they
end with lattice coordinates $x\ne x'$, the endpoints are at distance at least
$|\Phi(x)-\Phi(x')|-2CK^2\chi\ge2-2CK^2\chi>0$, so they are distinct. Hence,
$\beta(x)$, the endpoint of any path with final lattice coordinate $x$, is well defined
and injective, and (b) holds for it.

We now prove (a) and (c). From a center reached in fewer than $K$ steps with lattice coordinate $x$, one more step reaches each of its six hexagon vertices,
with lattice coordinates $x+b$, $b\in\cS$. Thus, $H$ contains all lattice sites at graph
distance at most $K$ from $0$, which form a hexagon of inradius $\sqrt3K$,
and (c) holds.

Finally, we prove (d). If $y\in X$ satisfies $|y-p|<\sqrt3K-2$, the point
$\Phi^{-1}(y)$ lies within $R_\Lambda$ of a lattice site $x$, and
$|x|<\sqrt3K-2+R_\Lambda<\sqrt3K$, so $x\in H$. Then,
$|y-\beta(x)|\le R_\Lambda+CK^2\chi<2$, which forces $y=\beta(x)$.
\end{proof}

If $p$ is good and no bad center lies within $K$ steps of $p$ in the step
graph, the lemma applies with $\chi=\delta$ and with $\Phi$ the isometry of a
coordinate system $\beta_p$. By (b) and the separation of the centers, the map $\beta$
of the lemma agrees with $\beta_p$ wherever both are defined; so $\beta$
extends the coordinate system, with errors $CK^2\delta$. Note that Lemma~\ref{tl:lem-charts}(iii) is the special case of a single step.

\begin{remark}\label{tl:rem-approx}
Lemmas~\ref{tl:lem-hex} and \ref{tl:lem-extend} use the separation of the
centers only through inequalities such as $R_\Lambda+\chi<2$ and
$R_\Lambda+CK^2\chi<2$, and in the bound $l\ge2$. With the same proofs, they remain valid for configurations whose pairwise distances are only at least
$7/4$. This is needed for configurations in which exclusion holds only up
to small errors, such as interpolated configurations with separation
$2-CL/\log z$.
\end{remark}

We now turn from coordinates to area. The next lemma converts a failure of the neighborhood condition into a
quantitative amount of wasted area. To state it, for a center $p$, let $W_p$ be its Voronoi cell intersected with the closed disk of radius $R_\Lambda$ about
$p$ (the \textbf{clipped Voronoi cell}). These clipped cells of distinct centers have disjoint interiors, and, for the lattice, $W_p$ is the hexagonal Voronoi
cell, of area $v_*$ (see Figure~\ref{tl:fig-lattice}).

\begin{lemma}\label{lem:packing}
For every center $p$ of a packing, $|W_p|=v_*+u_p$ with $u_p\ge0$. Moreover:
\begin{enumerate}[label=(\roman*)]
\item there are fixed $\eta,c>0$ such that
$u_p\ge c\sum_{x\in X:\,2<|p-x|<2+\eta}\big(|p-x|-2\big)$;
\item there are $c_1,C_1>0$, depending only on $\ell_0$, such that if $p$
fails the neighborhood condition, then
$\sum_{q\in X\cap B_{C_1}(p)}u_q\ge c_1\delta$.
\end{enumerate}
\end{lemma}

Informally, part (i) says that every neighbor not in contact wastes area in proportion
to its gap. Similarly, part (ii) says that a bad center wastes at least $c_1\delta$ in a
ball of bounded radius around it. Since the clipped cells are disjoint, a
configuration with $D$ bad centers occupies an area exceeding $v_*$ times the
number of disks by at least $c\delta D$. At pressure about $\log z/v_*$, this
costs a factor of roughly $z^{-c\delta D}$. Incidentally, the bound $u_p\ge0$ alone also shows that the density of a packing is at most $1/v_*$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.25]
 \def\R{1.1547}
 \begin{scope}
  \foreach \a in {0,60,...,300}{
   \fill[gray!35] (\a-30:\R) arc[start angle=\a-30,end angle=\a+30,radius=\R]--cycle;
   \fill (\a:2) circle (1.3pt);}
  \draw (0,0) circle (\R);
  \fill (0,0) circle (1.3pt) node[below left=-1pt]{$p$};
  \node at (0,-2.45) {perfect lattice: $u_p=0$};
 \end{scope}
 \begin{scope}[xshift=5.2cm]
  \pgfmathsetmacro{\th}{acos(2.25/(2*\R))}
  \fill[red!25] (-30:\R) arc[start angle=-30,end angle=30,radius=\R]--cycle;
  \foreach \a in {60,120,...,300}{
   \fill[gray!35] (\a-30:\R) arc[start angle=\a-30,end angle=\a+30,radius=\R]--cycle;
   \fill (\a:2) circle (1.3pt);}
  \fill[gray!35] (-\th:\R) arc[start angle=-\th,end angle=\th,radius=\R]--cycle;
  \draw (0,0) circle (\R);
  \fill (0,0) circle (1.3pt) node[below left=-1pt]{$p$};
  \fill (2.25,0) circle (1.3pt) node[right]{$x$};
  \draw[densely dotted] (0,0)--(2.25,0);
  \draw[thin] (0,0)--(\th:\R);
  \draw[thin] (0.42,0) arc[start angle=0,end angle=\th,radius=0.42];
  \node at (0.62,0.13) {\scriptsize$\theta$};
  \draw[<-] (1.0,0.47)--(1.9,1.05) node[right,align=left,font=\small]{area\\ gained};
  \node at (0,-2.45) {neighbor at distance $l>2$};
 \end{scope}
\end{tikzpicture}
\caption{Proof of Lemma~\ref{lem:packing}. The clipped cell is the disk of
radius $R_\Lambda$ minus the circular segments (gray) cut off by the
bisectors with the neighbors. Left: for the lattice the six segments have
half-angle $\alpha=\pi/6$ and the cell is the hexagon. Right: moving one
neighbor out to distance $l$ shrinks its segment to half-angle
$\theta=\arccos(l/2R_\Lambda)<\alpha$ and enlarges the cell (red).}
\label{tl:fig-cell}
\end{figure}

\begin{proof}
We first describe the cell $W_p$ as a disk minus circular segments (see Figure~\ref{tl:fig-cell}).
Let $B$ be the closed disk of radius $R_\Lambda$ about $p$. A neighbor $x$ at distance $l$ affects $W_p$ only if its bisector meets $B$, that is, if
$l<2R_\Lambda$. It then removes from $B$ the circular segment
$\{\xi\in B:|\xi-x|<|\xi-p|\}$, whose half-angle $\theta$ at $p$ satisfies
$\cos\theta=l/(2R_\Lambda)$ and whose area is
$A(\theta)=R_\Lambda^2(\theta-\sin\theta\cos\theta)$. Since $l\ge2$, we have
$\theta\le\alpha:=\pi/6$. Moreover, segments of different neighbors have disjoint interiors: a point $\xi$ in two of them, cut off by $x$ and $y$, would satisfy
$|\xi-x|,|\xi-y|<|\xi-p|<R_\Lambda$. But then, of the three centers $p,x,y$ in the disk of radius $|\xi-p|$ about $\xi$, two subtend an angle at most $2\pi/3$ at $\xi$, and
are therefore at distance less than $\sqrt3\,|\xi-p|<\sqrt3R_\Lambda=2$, which
is impossible. Consequently, $W_p$ is $B$ minus a union of segments with
disjoint interiors, the arcs they cut from $\partial B$ have disjoint
interiors, and
\begin{equation}\label{tl:area}
 |W_p|=\pi R_\Lambda^2-\sum_xA(\theta_x),\qquad\sum_x\theta_x\le\pi,
 \qquad0\le\theta_x\le\alpha .
\end{equation}
For the lattice, six segments with $\theta=\alpha$ give
$\pi R_\Lambda^2-6A(\alpha)=v_*$. Hence, $u_p=6A(\alpha)-\sum_xA(\theta_x)$.

We begin with an elementary inequality: the function $g(\theta)=A(\theta)/\theta$ is increasing and convex on $(0,\alpha]$, with $g(0+)=0$, so
$g(\theta)\le(\theta/\alpha)g(\alpha)$. Therefore,
$g(\alpha)\theta-A(\theta)\ge\frac{g(\alpha)}{\alpha}\theta(\alpha-\theta)$, and
since $6A(\alpha)=g(\alpha)\pi$,
\begin{equation}\label{tl:up}
 u_p=g(\alpha)\Big(\pi-\sum_x\theta_x\Big)+\sum_x\big(g(\alpha)\theta_x-A(\theta_x)\big)
 \ge g(\alpha)\Big(\pi-\sum_x\theta_x\Big)
 +\frac{g(\alpha)}{\alpha}\sum_x\theta_x(\alpha-\theta_x).
\end{equation}
Both terms are nonnegative, so $u_p\ge0$. (Convexity of $g$ follows from
$g(\theta)=R_\Lambda^2(1-\frac{\sin2\theta}{2\theta})$ and the concavity of
$y\mapsto\sin y/y$ on $[0,\pi/3]$.)

(i) Along $l\in[2,2R_\Lambda)$, we have $d\theta/dl=-1/(2R_\Lambda\sin\theta)$
and $\sin\theta\le\frac12$, so $\alpha-\theta\ge\frac{\sqrt3}2(l-2)$. Moreover, for $l<2+\eta$ with $\eta$ small, also $\theta>\alpha/2$, so
$\theta(\alpha-\theta)\ge c(l-2)$. Keeping only these terms in \eqref{tl:up} therefore gives (i).

(ii) Let $c_1$ be small and $C_1$ large, to be chosen depending on $\ell_0$.
We argue by contraposition: suppose that $u_q\le c_1\delta$ for every center $q\in B_{C_1}(p)$; we show
that $p$ satisfies the neighborhood condition. This proves (ii), since the
$u_q$ are nonnegative.

We first show that every $q\in B_{C_1}(p)$ is $Cc_1\delta$-hexagonal. To see this, note that the centers within $2R_\Lambda$ of $q$ are boundedly many. By \eqref{tl:up},
$\pi-\sum_x\theta_x\le Cc_1\delta$, and each $x$ has
$\min(\theta_x,\alpha-\theta_x)\le Cc_1\delta$. If $k$ is the number of $x$ with $\theta_x\ge\alpha/2$, then $|k\alpha-\pi|\le Cc_1\delta$, which forces $k=6$. By the proof of (i), these six neighbors are at distance
$2+O(c_1\delta)$ from $q$. Their arcs on $\partial B$ have disjoint
interiors and lengths $2\theta_x\ge\pi/3-Cc_1\delta$, so the gaps between
them add up to $O(c_1\delta)$, and consecutive directions differ by
$\pi/3+O(c_1\delta)$. Hence, the six neighbors lie within $Cc_1\delta$ of the
vertices of a regular hexagon of side $2$ centered at $q$.

Next, we extend the hexagons to a coordinate system. To this end, let $K=\lceil\ell_0\rceil+3$, so that
$\sqrt3K-2>\ell_0+1$, and take $C_1\ge3K$. Then, centers reached from $p$ by fewer than $K$ steps lie within distance $3K$ of $p$, so they are
$Cc_1\delta$-hexagonal by what we just showed. Consequently, Lemma~\ref{tl:lem-extend} gives an isometry $\Phi$ with $\Phi(0)=p$ and an injective map $\beta$ with
$|\beta(x)-\Phi(x)|\le CK^2c_1\delta$ for $|x|\le\sqrt3K$, whose image contains
every center within $\ell_0+1$ of $p$. Finally, we choose $c_1$ with $CK^2c_1\le1$, so
that the errors are at most $\delta<\kappa_0$. If $x\in\Lambda$ and $|x|<\ell_0$,
then $|x|\le\ell_0-\kappa_0$, so $\beta(x)\in B_{\ell_0}(p)$. Conversely, a
center $y\in B_{\ell_0}(p)$ equals $\beta(x)$ with $|x|<\ell_0+\kappa_0$, hence
$|x|<\ell_0$, because no lattice distance lies in $[\ell_0,\ell_0+\kappa_0)$.
Hence, $\beta$ restricts to a bijection
$\Lambda\cap B_{\ell_0}(0)\to X\cap B_{\ell_0}(p)$ with errors at most
$\delta$, and $p$ satisfies the neighborhood condition.
\end{proof}

In the integrals over disk positions, centers near bad centers are held
fixed (we condition on their positions),
and only the remaining centers are integration variables. To make this precise, fix an integer $k_0\ge2$, large depending on $\ell_0$; how large depends on the widths
needed later.

\label{tl:def-fixed}
A center is \textbf{fixed} if it is joined to a bad center by a path of at most
$k_0$ edges of the step graph. Thus, bad centers are fixed, and so is every
center reachable from a bad center in at most $k_0$ steps, where a step may also
go from a good center to a failing lattice neighbor. All other centers are
\textbf{free}.

The fixed set has the following properties, which are all that later sections use.

\begin{lemma}\label{tl:lem-fixed}
\begin{enumerate}[label=(\alph*)]
\item There are at most $CD$ fixed centers, with $C$ depending on $k_0$.
\item For every $w>0$, there is $k(w)$ such that, if $k_0\ge k(w)$, every
center within distance $w$ of a bad center is fixed. For a packing in a rhombus
with free boundary, every center within distance $w$ of the boundary of the
rhombus is fixed as well.
\item Every nonempty finite packing has at least one bad center.
\item If $i$ is free and $j$ is a fixed neighbor of $i$ in the step graph,
then $j$ is good and has a fixed lattice neighbor $k$ that is one step closer
to the bad centers.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Edges of the step graph have length at most $2+\delta$, so fixed centers
lie within distance $3k_0$ of a bad center, and a disk of radius $3k_0$ contains
$O(k_0^2)$ centers.

(b) Suppose that no bad center lies within $k$ steps of $p$. Then, every center
reached from $p$ in at most $k$ steps is good, and by
Lemma~\ref{tl:lem-extend}(d), with $\chi=\delta$, all centers within
distance $\sqrt3k-2$ of $p$ are reached in this way, so none of them is a
bad center. By Lemma~\ref{tl:lem-extend}(a),(b), every point of the disk of
radius $\sqrt3k-R_\Lambda$ about $p$ lies within $R_\Lambda+Ck^2\delta<1.2$ of a
center. If $p$ were within distance
$\sqrt3k-5$ of the boundary of a rhombus, let $y_0$ be the nearest boundary
point and $\nu$ the outward normal of the side containing it; the rhombus
lies in the half-plane $\{\xi:(\xi-y_0)\cdot\nu\le0\}$. Some center would lie
within $1.2$ of $y_0+2\nu$, hence outside the rhombus, which is impossible.
It therefore suffices to choose $k(w)$ with $\sqrt3k(w)>w+5$.

(c) Let $p$ be an extreme point of the convex hull of $X$, with a supporting
line whose outward normal is $\nu$. If $p$ were good, one of its six lattice
neighbors would lie within $\delta$ of $p+2n$ for a unit vector $n$ with
$n\cdot\nu\ge\cos(\pi/6)$, hence beyond the supporting line, which is impossible. Thus, $p$ is bad.

(d) If $j$ failed, $i$ would be within one step of a bad center and therefore fixed. Hence, $j$ is good. Its step distance to the bad centers is at most $k_0$
because $j$ is fixed, and at least $k_0$ because $i$ is free; so it equals
$k_0$. Moreover, the next vertex $k$ on a shortest path from $j$ to the bad centers is at
distance $k_0-1\ge1$, so $k$ is a good fixed center and a lattice neighbor of
$j$.
\end{proof}

Thus, if $D$ centers fail the condition, only $O(D)$ positions are
conditioned on; by choosing $k_0$ large, the fixed set contains a layer of
any prescribed fixed width around the bad centers and along a free boundary;
and wherever the free region touches the fixed set, it touches it in at
least two adjacent fixed sites. The last property matters because an
infinitesimal rigid motion that vanishes at two distinct points vanishes
identically, so fixing two adjacent sites removes rotations as well as
translations.

\subsection{Lattice coordinates on large regions}\label{geom:charts}\label{sec:est}

So far, the coordinate systems of Section~\ref{a:G2} live on balls of fixed radius. Later, however, we need lattice coordinates on regions as large as the system, together with
estimates of how far the configuration is from a perfect lattice on such
regions. This subsection provides three tools: a quantitative rigidity
estimate, based on the geometric rigidity theorem of
Friesecke, James and M\"uller; the preservation of the bond graph when the
free disks move (Lemma~\ref{tl:lem-preserve}), based on a
winding-number argument; and the continuation of lattice coordinates.

\subsubsection{Interpolation and rigidity}\label{tl:sec-placements}
The first tool is geometric rigidity: a configuration whose triangles are all nearly equilateral is, on a large region, close to a single rigid motion of the lattice. To state it, we interpolate the configuration affinely on its triangles. We begin with some terminology. A \textbf{physical triangle} is a triple of pairwise bonded good centers. If
both endpoints of a bond and their two common lattice neighbors are good,
the bond is a side of exactly two physical triangles. This holds for every
bond with a free endpoint, because the lattice neighbors of a free site are
good. Moreover, a coordinate system identifies physical triangles with elementary triangles of
$\Lambda$. For definiteness, we use positively oriented coordinate systems throughout this subsection.
Given a coordinate system $\beta$ (extended as in Lemma~\ref{tl:lem-extend} or by the
continuation of Section~\ref{tl:sec-continuation}), the \textbf{interpolation} $Z$ is the map defined on the union of the elementary triangles whose vertices are
mapped to physical triangles, equal to $\beta$ at the vertices and affine on
each triangle. If $Q$ is the rotation from lattice to physical coordinates
nearest to $\nabla Z$ on some triangle, then changing coordinates by
$v\mapsto Uv$ with $U\in\cP$ a rotation replaces $Z$ by $Z\circ U^{-1}$ and
$Q$ by $QU^{-1}$. On a torus, a bond is represented by one specific vector
$D_eX$, a difference of positions of chosen translates of its endpoints. The \textbf{periodic image} of the bond records which translate is used. It is fixed once and for
all, so that $D_eX$ is defined when the disks move.

Next, for a scale factor $a$ with $|a-1|\le C\delta$, put
\[
 e_Z=\dist(\nabla Z,aSO(2)),
\]
the deviation of $\nabla Z$ from scaled rotations, a function that is constant on each triangle.
For the interpolation of the actual configuration, $e_Z\le C\delta$, since each physical triangle is within
$\delta$, vertex by vertex, of a congruent copy of an elementary triangle
(use the coordinate system at one of its vertices). Later, $a=a_j=1+s_j/\log z$ will be the lattice spacing parameter.

\begin{theorem}[{Geometric rigidity \cite[Theorem~3.1]{FJM}}]\label{tl:thm-FJM}
Let $G\subset\R^2$ be a bounded connected Lipschitz domain. There is a
constant $C(G)$ such that every $v\in W^{1,2}(G;\R^2)$ admits a rotation
$Q\in SO(2)$ with
\[
 \|\nabla v-Q\|_{L^2(G)}\le C(G)\,\|\dist(\nabla v,SO(2))\|_{L^2(G)} .
\]
$C(G)$ is invariant under dilations and can be chosen uniformly for a family
of domains that are bi-Lipschitz images of a fixed domain with controlled
Lipschitz constants.
\end{theorem}

Applied to $v=Z/a$, this gives $\|\nabla Z-aQ\|_2\le C\|e_Z\|_2$. In words, pointwise information, namely that $\nabla Z$ is close to \emph{some} rotation at every point, yields closeness to a \emph{single} rotation on the whole domain.

\begin{lemma}\label{tl:lem-metric}
Let $G$ be a disk, an annulus or a sector of fixed shape (a dilate of a
fixed reference domain) and of diameter $r\ge1$. Let $F$ be either the interpolation $Z$, with $G$ a region in lattice coordinates on which $Z$ is
defined, or its inverse $Z^{-1}$, with $G$ a region in physical coordinates
on which the inverse is defined and single-valued. Suppose that
$\dist(\nabla Z,SO(2))\le C_1\delta$ on the triangles involved (this is $e_Z$
with $a=1$; since $|a-1|\le C\delta$, this is no loss). Then, there is a rigid
motion $T$ such that
\begin{equation}\label{geom:metric}
 \sup_G|F-T|\le C\delta r,\qquad
 \big||F(x)-F(y)|-|x-y|\big|\le C\delta|x-y|\quad(x,y\in G).
\end{equation}
\end{lemma}

Hence, on such a region, the configuration is a rigidly moved copy of the
lattice, up to errors $C\delta r$, and all distances are preserved up to a
factor $1+O(\delta)$. Note that the first error grows with $r$, and this cannot be avoided: a lattice uniformly stretched by a factor $1+\delta/C$ satisfies
the neighborhood condition everywhere, but, on a disk of radius $r\gg1/\delta$,
it is farther than one lattice spacing from every rigid copy of $\Lambda$.
This is why lattice coordinates on large regions are obtained by
continuation (Section~\ref{tl:sec-continuation}) rather than by comparison with a
single copy of the lattice.

\begin{proof}
Since $\nabla(Z^{-1})=(\nabla Z)^{-1}\circ Z^{-1}$ and the inverse of a matrix
within $C\delta$ of a rotation is within $C'\delta$ of its inverse, both choices of $F$ satisfy $\dist(\nabla F,SO(2))\le C\delta$, and both are Lipschitz.

Consider first disks and sectors. Such a $G$ is the image of the unit square under a
bi-Lipschitz map $\Psi$ with fixed constants, scaled by $r$. For a subsquare $S$ of side $\sigma$, write $G_S=r\Psi(S)$, a region of size $h\asymp\sigma r$.
By Theorem~\ref{tl:thm-FJM} (uniform over these shapes), there is a rotation
$Q_S$ with $\|\nabla F-Q_S\|_{L^2(G_S)}^2\le C\delta^2|G_S|$, and the
Poincar\'e inequality gives a rigid motion $T_S$ with mean square error
$|G_S|^{-1}\|F-T_S\|_{L^2(G_S)}^2\le C\delta^2h^2$. If $S'\subset S$ is a
dyadic child of $S$, both $T_S$ and $T_{S'}$ approximate $F$ on $G_{S'}$, so
the affine map $T_S-T_{S'}$ is at most $C\delta h$ on $G_S$. For $x\in G$, we take the dyadic squares $S_0\supset S_1\supset\cdots$ containing
$\Psi^{-1}(x/r)$. Then, $T_{S_k}(x)\to F(x)$ because $F-T_{S_k}$ is Lipschitz
with bounded constant and has small mean on the shrinking regions
$G_{S_k}$, and summing the geometric series of errors gives
$|F(x)-T_{S_0}(x)|\le C\delta r$. This is the first bound, with $T=T_{S_0}$.
For the second bound, we choose a subsquare of side comparable to $|x-y|/r$
containing $\Psi^{-1}(x/r)$ and $\Psi^{-1}(y/r)$ and repeat the argument
inside it. This gives a rigid motion $T'$ with
$|F(\xi)-T'(\xi)|\le C\delta|x-y|$ for $\xi=x,y$, while $|T'(x)-T'(y)|=|x-y|$.

Finally, for an annulus, we cover it by a fixed number of overlapping sectors of
fixed shape and apply the above in each. The rigid motions of overlapping sectors agree up to $C\delta r$ on the overlaps, which have size comparable
to $r$. Consequently, comparing along a chain of sectors from a fixed one gives the first
bound with a single $T$. For the second bound, if $|x-y|\le cr$, the points lie in a common sector; otherwise
$\big||F(x)-F(y)|-|x-y|\big|\le2\sup|F-T|\le C\delta r\le C'\delta|x-y|$.
\end{proof}

\subsubsection{The bond graph is preserved when free disks move}\label{tl:sec-preserve}

The bond graph, the neighbor lists and the classification into fixed and
free sites are functions of the configuration. In the integrals over
positions, we fix them, together with the positions of the fixed sites and
the periodic images, and integrate over the positions of the free sites. For
this to work, every configuration in the
domain of integration must have the prescribed neighbor lists. Moreover,
the only hard-core constraints that can be violated must be those across
bonds, since only these are represented in the integrand by
\eqref{eq:split}. The following lemma provides both.

To state it, let $\mathcal T$ be the set of physical triangles of $X$, oriented
counterclockwise. A vertex of $\mathcal T$ is \textbf{interior} if all six
triangles around it in its coordinate system belong to $\mathcal T$; free sites are
interior vertices. If $k_0$ is large enough (depending on $\ell_0$),
$\mathcal T$ contains all triangles within lattice distance $\ell_0+10$ of
any free site, in the coordinate system at that site. Thus, a layer of fixed
triangles, wider than the neighborhoods inspected around free sites,
separates the free sites from the bad centers.

\begin{lemma}\label{tl:lem-preserve}
Let $k_0$ be large enough, depending on $\ell_0$. Let $X'$ be obtained from
$X$ by moving the free centers, keeping the fixed centers and, on a torus,
the periodic images. For $\tau\in\mathcal T$, let $\tau'$ be the triangle with the
same vertices at their positions in $X'$. Assume the following hypothesis, which we call \textbf{(H)}: every $\tau'$ is the image of
an elementary triangle under an affine map whose gradient is within
$C_1\delta$ of $SO(2)$, the vertices corresponding as in $\tau$.
Let $U$ be the union of the triangles of $\mathcal T$. Then, with constants
depending on $C_1$ and $\ell_0$:
\begin{enumerate}[label=(\alph*)]
\item the triangles $\tau'$ have pairwise disjoint interiors, and their union
is $U$;
\item every center of $X'$ lying in $U$ is a vertex of $\mathcal T$; a
non-interior vertex lies on $\partial U$; and an interior vertex $v$ lies in
a triangle $\tau'$ only if $v$ is a vertex of $\tau$. In particular, no center
lies in the interior of a triangle $\tau'$;
\item for every free site $i$, the centers of $X'$ within distance $\ell_0$ of
$X'_i$ are the same as for $X$ and carry the same lattice coordinates. Hence,
the neighbor lists are unchanged, the bonds containing a free site are
exactly the pairs of centers of $X'$ containing it at distance at most
$2+C\delta$, and the neighborhood condition holds at the free sites of $X'$
with tolerance $C\delta$, with the same coordinate systems;
\item $X'$ is a packing if and only if $|D_eX'|\ge2$ for every bond $e$ with a
free endpoint;
\item the set of points at distance greater than $4$ from all centers is the
same for $X$ and $X'$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first record two facts about $X$. (1)~The triangles of $\mathcal T$ have
disjoint interiors: two of them whose interiors meet have all their
vertices in the coordinate system at one of their vertices, where they correspond to
distinct elementary triangles, and the perturbation by at most $\delta$
does not create overlaps. (2)~Every point of a triangle of $\mathcal T$ (or
of a triangle $\tau'$, by (H)) is within its circumradius $R_\Lambda+C\delta$
of one of its vertices. Since $R_\Lambda+C\delta<2$, a center of the packing
$X$ that lies in $U$ is a vertex of $\mathcal T$, and, near a center $v$, the
only triangles of $\mathcal T$ are those containing $v$.

(a) We first treat an infinite planar packing. On each triangle $\tau$ of $\mathcal T$, we define $F$ as the affine map taking the vertices of $\tau$ to their new positions, and we set $F$ equal to the identity off $U$. Adjacent maps agree along common edges, since they agree at the common vertices. An edge lying in a single triangle of $\mathcal T$ is \textbf{exposed}. Its endpoints are fixed, since bonds with a free endpoint lie in two triangles, and every free site is an interior vertex of $\mathcal T$; hence, these prescriptions also agree on the boundary of $U$. By local finiteness, $F$ is therefore locally Lipschitz. On each triangle, its gradient is the new affine gradient times the inverse of the old one, so $\dist(\nabla F,SO(2))\le C\delta$ almost everywhere. The disk argument in the proof of Lemma~\ref{tl:lem-metric} uses only this estimate and Lipschitz continuity on each disk; applied on disks containing any given pair $x,y$, it gives
\[
 (1-C\delta)|x-y|\le|F(x)-F(y)|\le(1+C\delta)|x-y| .
\]
Thus, $F$ is injective with closed image. The image is also open, by invariance of domain, so it is the whole plane. Since $F$ fixes the complement of $U$, it maps $U$ onto itself. As $F$ is injective and maps each $\tau$ onto $\tau'$, the triangles $\tau'$ have disjoint interiors and their union is $F(U)=U$, which proves (a) in this case.

Consider next a finite planar packing. By (H), each $\tau'$ is nondegenerate and positively oriented. For $y$ off the edges of all triangles $\tau$ and $\tau'$, let $m(y)$ and $m'(y)$ be the
numbers of triangles $\tau$, respectively $\tau'$, that contain $y$. Recall that the boundary of a positively oriented triangle winds once around its interior
points and zero times around exterior points, so $m'(y)$ is the winding
number around $y$ of the $1$-cycle $\sum_\tau\partial\tau'$. In this sum, each edge lying in two triangles of $\mathcal T$ appears twice with opposite
orientations and cancels. The remaining edges are exposed, so both of their endpoints are fixed. Thus, the cycle is the same for $X$ and $X'$, and
$m'(y)=m(y)$. By fact~(1), $m=\mathds{1}_U$ almost everywhere, hence so is $m'$:
the triangles $\tau'$ have disjoint interiors, and their union agrees with
$U$ up to a null set. Both sets are finite unions of nondegenerate closed
triangles, hence closures of their interiors, so they are equal.

On a torus, the argument needs one more remark, because the count $m'$ must be taken in the prescribed periodic images rather than near a chosen initial placement. In these images, the distributional derivative of the sum of the indicators of the open image triangles is unchanged, since the contributions of common sides cancel and all exposed sides are fixed; hence, the difference of the two sums is constant on the torus. This constant is zero because the two sums have the same integral. To see this, we interpolate linearly between the two placements in the periodic images. The derivative of the sum of the signed areas is the sum, over the triangle edges, of the normal fluxes of the affine velocities; these fluxes cancel in pairs, including across periods, and vanish on exposed edges. This is an identity for determinants, so it holds even through degenerate intermediate triangles. Since both endpoint placements have positively oriented triangles, at both ends the sum of the signed areas equals the integral of the sum of the indicators. Hence, $m'=m$ on the torus.

(b) Centers that are not vertices of $\mathcal T$ are fixed, and, by fact~(2),
they lie outside $U$, for $X$ and hence for $X'$. Moreover, a non-interior vertex $v$ is fixed, since free sites are interior. At most five triangles of $\mathcal T$ contain it, with angles near $\pi/3$ at $X_v$, and, by fact~(2),
no other triangle of $\mathcal T$ comes near $X_v$; so a sector at $X_v$ is
not covered and $X'_v=X_v\in\partial U$. Now, let $v$ be interior. Its six moved
triangles have angles at $X'_v$ within $C\delta$ of $\pi/3$, and consecutive
ones share an edge; their angles therefore add up to $2\pi$, and the six
triangles cover a neighborhood $N$ of $X'_v$. If $X'_v\in\tau'$ for a triangle
$\tau$ not containing $v$, then the interior of $\tau'$ meets $N$ in a
nonempty open set, which meets the interior of one of the six moved
triangles around $v$, contradicting (a). Finally, the last assertion follows, since $U^\circ$ contains the interiors of the $\tau'$.

(c) Fix a free site $i$ and let $P$ be the set of triangles of $\mathcal T$
within lattice distance $\ell_0+10$ of $i$ in the coordinate system at $i$, and $Z'$ the
affine interpolation of $X'$ on $P$. Affine maps on adjacent triangles agree on the common edge; since both gradients are within $C_1\delta$ of $SO(2)$,
they differ by $O(\delta)$. Moreover, any two triangles of $P$ are joined by a chain of
$O(\ell_0)$ adjacent ones, so $\nabla Z'$ is within $C\delta$ of a single
rotation $Q'$ on $P$. Consequently, for $|y-X'_i|<\ell_0+5$, the map
$x\mapsto x-Q'^{-1}(Z'(x)-y)$ has Lipschitz constant $C\delta<1/2$ and maps
the lattice disk of radius $\ell_0+6$ about $i$ into itself. Its fixed point
solves $Z'(x)=y$. Thus, the moved triangles of $P$ cover the disk
$B=B_{\ell_0+5}(X'_i)$, and in particular $B\subset U^\circ$. By (b), every
center of $X'$ in $B$ is an interior vertex $v$ of $\mathcal T$, and since
$X'_v$ lies in a moved triangle of $P$, the center $v$ is a vertex of $P$:
$v$ has lattice coordinate $x$ in the coordinate system at $i$, and
$|X'_v-X'_i|=|Z'(x)-Z'(0)|=|x|+O(\delta)$. Since $\ell_0$ is not a lattice
distance, the centers within $\ell_0$ of $X'_i$ are exactly the vertices of
$P$ with $|x|<\ell_0$, as for $X$. Finally, the remaining assertions follow, because pairs of fixed centers do not move.

(d) Pairs of fixed centers do not move and satisfied exclusion in $X$.
Moreover, pairs farther apart than $\ell_0$ are irrelevant. Finally, a pair containing a free center at distance less than $\ell_0$ is, by (c), at lattice distance $2$
(a bond) or at least $2\sqrt3$, and, in the second case, its physical distance
is at least $2\sqrt3-C\delta>2$.

(e) By fact~(2), every point of $U$ is within distance $R_\Lambda+C\delta<4$ of
a center, for $X$ and for $X'$. By the proof of (c), the disk of radius $4$
about each free center lies in $U$, for $X$ and for $X'$. Hence, a point outside
$U$ is farther than $4$ from all free centers in both configurations, and its
distances to the fixed centers are the same.
\end{proof}

In the integrals over displacements, hypothesis (H) is supplied by the constraints. Indeed, suppose that the orientations $Q_i$ of Section~\ref{tl:sec-split} differ by $O(\delta)$ between neighboring sites. Then, on a bond carrying the factor $r_e$ of \eqref{eq:split}, $r_e>0$ forces the bond vector to lie within $2L/(\sqrt3\log z)$ of $Q_eb$, so every triangle whose three bonds carry this factor satisfies (H), since $L/\log z\ll\delta$. Frozen bonds, on the other hand, are handled by conditioning on their increments. Note also that only the free sites are re-examined in (c): the graph is prescribed in the integrals, and the neighborhood conditions at the fixed sites are not recomputed.

In an exact integral on a prescribed graph, however, we must keep every indicator that specifies this graph, and we now say which ones these are. At a listed good site $p$ with its specified coordinate system $\beta_p$, we require an orthogonal matrix $O$, with the prescribed sign of the determinant, such that
\[
 \max_{x\in\Lambda,\ |x|<\ell_0}|\beta_p(x)-p-Ox|\le\delta ;
\]
the matrix $O$ may vary with the positions. Applied to the vertices of each elementary triangle, this condition gives (H) with the original orientation. Together with the bond exclusions, these tests suffice, for the following reasons. At the original positions, the coordinates, their overlaps and the signs are known. By (a)--(c), no unlisted site can enter such a list under a motion satisfying (H); for a list based at a fixed site, this also follows, by applying (c) at the moving member of any pair and using the symmetry of distances. The lists of bad sites, and all the positions entering them, are fixed, by Lemma~\ref{tl:lem-fixed}(b) with $k_0$ chosen large enough. Finally, once the listed tests hold, the prescribed signs and nearest neighbors give the same coordinate identifications, by Lemma~\ref{tl:lem-charts}. When we later enlarge the domain for a variational upper bound, we say explicitly which indicators are discarded. Note that the estimate with tolerance $C\delta$ in (c) would not suffice to discard these indicators, even for a placement satisfying (H): they must be kept, both in identities and in lower bounds on normalizations.

Similarly, the step graph used to determine the fixed sites is unchanged. Indeed, at a bond with a free endpoint, the original test at that endpoint identifies all six nearest neighbors within distance $2+\delta$ and excludes every other center from this distance, while all other pairs have both positions fixed. We apply this argument to placements satisfying the listed tests; at a mean position, by contrast, we need only Lemma~\ref{tl:lem-preserve}, with its larger tolerance.

\subsubsection{Replacing the configuration inside a circle; paths in the bond graph}\label{tl:sec-replace}

The same reasoning applies when the configuration inside a circle is
replaced, as happens in a replacement. Specifically, suppose that in some lattice coordinates, all sites of an annulus are occupied. Then, we choose a circle in the annulus whose radius is not a lattice distance, so that
lattice sites are at positive distance from it. Next, we retain the configuration outside the circle, insert a new one inside, and keep, on each side, a layer
of sites wider than the neighborhoods of radius $\ell_0$. In this situation, only centers within distance about $\ell_0$ of the circle can have neighbor lists that
involve both retained and new centers, so it suffices to check the neighbor
lists, neighborhood conditions and exclusions in this layer. By
\eqref{geom:metric}, the image of the circle is a closed curve within
$C\delta r$ of a round circle, which separates the two sides. Hence, the
winding-number argument of Lemma~\ref{tl:lem-preserve} applies to each side
separately, with the bounded side contained in the convex hull of the
vertices that determine it.

 In the regions considered
here (lattice disks, annuli and sectors of fixed shape, all of whose sites
are occupied), any two sites are joined by a path in the bond graph whose length is
at most a constant times the distance between their positions. To construct one, we step inward if an endpoint is near the boundary, approximate the straight segment between the endpoints by lattice sites, with a detour along the shorter inner arc if the segment crosses the hole of an annulus, and connect successive sites by boundedly many lattice steps. By
\eqref{geom:metric}, lattice and physical distances are comparable, so the
length is controlled by the physical distance.

\subsubsection{Continuation of lattice coordinates}\label{tl:sec-continuation}
Finally, we show that the local coordinate systems fit together into lattice coordinates on whole regions free of bad centers, and that a lattice neighborhood can be incomplete only near the fixed sites. To continue coordinates, consider a connected region whose points are all at distance at least
$\ell_0+5$ from the bad centers. If a point $y$ of the region lies within
distance $4$ of a center $p$, then all centers within $\ell_0$ of $p$ are
good, and, as in the proof of Lemma~\ref{tl:lem-preserve}(c), the triangles
of the coordinate system at $p$ cover the disk of radius $30$ about $y$. Moreover, every point of these triangles is within $R_\Lambda+C\delta<4$ of a center. Hence, the set of
points of the region within distance $4$ of a center is relatively open. It
is also closed, so it is either the whole region or empty. Thus, away from
bad centers, a connected region is either completely covered by the crystal or completely vacant.

On the covered part, the inverse lattice coordinates (the map from physical
points to lattice coordinates) are defined locally on the neighborhood of each good
center, and, on overlapping neighborhoods, they differ by lattice isometries
(Lemma~\ref{tl:lem-charts}(iii)). They can therefore be continued along
paths, like an analytic function. Moreover, on a simply connected region, the continuation is single-valued, by the usual monodromy argument, which subdivides a homotopy between two paths into pieces, each lying in a single neighborhood.

Next, for a free site $i$, let $d_i$ be its graph distance to the set of fixed
sites (on a complete torus, its distance to a designated point). This is comparable to the physical distance $\rho_i$
from $X_i$ to the nearest fixed site $f$. Indeed, $\rho_i\le(2+\delta)d_i$,
since steps have length at most $2+\delta$. Conversely, a free site at
distance $\rho\ge3$ from $f$ has a lattice neighbor in a direction within
$\pi/6$ of the direction of $f$, and stepping to it decreases the distance to
$f$ by at least $1$; at distance less than $3$, the site $f$ is itself a
lattice neighbor, by Lemma~\ref{tl:lem-charts}(i). Iterating through free
sites until a fixed site is reached gives $d_i\le\rho_i+1$.

For large $d_i$, the physical disk of radius $cd_i$ about $X_i$ contains no
fixed site and, because the region has bounded aspect ratio, does not wrap
around a torus. Since it is connected, avoids the bad centers and contains the center $X_i$, it is covered by the crystal, the inverse
coordinates are single-valued on it, and, by \eqref{geom:metric} and a degree
argument, its image contains a lattice disk of comparable radius about $i$.
Consequently:
\begin{itemize}
\item a lattice neighborhood of radius $r$ about a site can be incomplete only
if the site lies within distance $C(1+r)$ of a fixed site;
\item by packing, this concerns at most $O((1+r)^2D)$ sites when $D$ centers
fail the neighborhood condition.
\end{itemize}
Here and below, rhombi and tori have bounded aspect ratio.

If a nonempty torus has no fixed sites, then all centers are good and
\eqref{geom:metric} holds on disks of every size in the periodic extension. This
makes the inverse coordinates a bi-Lipschitz map of the plane, which is
necessarily onto. Moreover, the physical periods act in lattice coordinates by
orientation-preserving lattice isometries without fixed points, and these are
translations. Hence, the bond graph is a lattice torus $\Lambda/\Gamma$.

It follows that every component of free sites is adjacent to a fixed site
unless the whole graph is a lattice torus. Indeed, a component of free sites
without fixed neighbors contains all lattice neighbors of its sites. In a rhombus, this contradicts the argument of Lemma~\ref{tl:lem-fixed}(c),
applied to an extreme point of the component. On a torus, on the other hand, the union of its triangles is closed, and it is open because every site of the component is
an interior vertex, surrounded by its six triangles. Therefore, it is the whole
torus, there are no other centers, and, in particular, no fixed sites.

\subsection{Splitting the contact constraints}\label{tl:sec-split}
The geometric preparations are now complete. It remains to put the hard-core constraint into a form suitable for integration over displacements, which is the starting point of Section~\ref{sec:displacements}. In the integrals below, we fix the bond graph and, on a torus, the periodic images used to represent the moving positions $X_i$. By
Lemma~\ref{tl:lem-preserve}, as long as hypothesis (H) holds, the neighbor
lists are preserved as the disks move, and the only hard-core
constraints that can be violated are those across bonds. By
Section~\ref{tl:sec-continuation}, each component of free sites is adjacent to a
fixed site unless the graph is a lattice torus. 

To write the constraints, let $Q_i$ and $Q_e$ be orthogonal matrices taking lattice coordinates to
physical coordinates at the site $i$ and at the bond $e$; we call them the \textbf{orientations} of $i$ and of $e$. They follow the local orientation of the crystal and are chosen once and for all, before
the expansion below. Specifically, in common lattice coordinates, $Q_e$ is the midpoint of
the shorter arc joining the orientations at the two endpoints of $e$. Moreover, a reflection of the lattice coordinates changes both endpoint matrices by the
same reflection. The matrix $Q_i$ is also used to express the displacement
of the disk at $i$ in local orthonormal coordinates. For $e=(i,i+b)$, let $D_eX$ be the bond vector (computed with the periodic image on a torus) and set
\begin{equation}\label{tl:ze}
 \zeta_e=(\log z)\big(Q_e^TD_eX-b\big),\qquad g_e=n_b\cdot \zeta_e,\qquad
 I_e=\mathds{1}\big\{g_e\ge-|\zeta_e|^2/(4\log z)\big\}.
\end{equation}
Thus, $\zeta_e$ is the deviation of the bond vector, seen in lattice coordinates,
from the lattice vector $b$, in units of $1/\log z$. Since
$|D_eX|^2=|b+\zeta_e/(\log z)|^2=4+4g_e/\log z+|\zeta_e|^2/(\log z)^2$, the indicator $I_e$ is exactly
the hard-core constraint $|D_eX|\ge2$. Equivalently, $I_e=1$ if and only if
$|\zeta_e+(\log z)b|\ge2\log z$: in the variable $\zeta_e$, the forbidden set is a disk of radius
$2\log z$, tangent at the origin to the line $g_e=0$ and contained in the
half-plane $g_e<0$. To first order, $g_e/\log z$ is the gap between the two
disks, so $g_e$ is the gap in units of $1/\log z$. For example, with $Q_e=\id$
and positions $X_i=\vartheta+(1+\mu/\log z)i+u_i/\log z$ (a lattice of spacing
$2(1+\mu/\log z)$, translated by $\vartheta$, with displacements $u_i$ in units of
$1/\log z$), we get $\zeta_e=\mu b+D_eu$.

However, the constraint $I_e$ is not convenient for integration: the allowed set
$\{|\zeta_e+(\log z)b|\ge2\log z\}$ is the exterior of a disk and is not convex. Moreover,
nothing in $I_e$ prevents a large relative displacement across the bond. We
therefore introduce a smooth factor that imposes the linearized
(half-plane) constraint $g_e>0$, which is slightly stricter than $I_e$, and
also caps the deviation. Fix
\[
 L=(\log\log z)^{1/40},\qquad \eps=(\log z)^{-1/64},
\]
and let $\phi$ be the distribution function of the probability density
proportional to $e^{-1/x-1/(1-x)}$ on $(0,1)$. Thus, $\phi$ is smooth,
$\phi=0$ on $(-\infty,0]$, $\phi=1$ on $[1,\infty)$, and
$\phi(x)\asymp x^2e^{-1/x}$ as $x\downarrow0$. Next, for each bond, we consider the six projections $\ell_\alpha(\zeta)=n_d\cdot\zeta$, indexed by $\alpha=(e,d)$ with $d\in\cS$, and we expand the hard-core indicator using the exact identity
\begin{equation}\label{eq:split}
 I_e=r_e+I_e(1-r_e),\qquad
 r_e=\phi(g_e/\eps)\prod_{d\in\cS}\phi\big(2-2n_d\cdot \zeta_e/L\big).
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.05]
 \def\Ro{2.3094}\def\Ri{1.1547}
 \begin{scope}
  \clip (0,-3) rectangle (3,3);
  \fill[blue!12] (30:\Ro)--(90:\Ro)--(150:\Ro)--(210:\Ro)--(270:\Ro)--(330:\Ro)--cycle;
 \end{scope}
 \begin{scope}
  \clip (0.25,-3) rectangle (3,3);
  \fill[blue!35] (30:\Ri)--(90:\Ri)--(150:\Ri)--(210:\Ri)--(270:\Ri)--(330:\Ri)--cycle;
 \end{scope}
 \fill[orange!45] (0,-2.3094)--(0.25,-2.165)--(0.25,2.165)--(0,2.3094)--cycle;
 \draw[thick] (30:\Ro)--(90:\Ro)--(150:\Ro)--(210:\Ro)--(270:\Ro)--(330:\Ro)--cycle;
 \draw (30:\Ri)--(90:\Ri)--(150:\Ri)--(210:\Ri)--(270:\Ri)--(330:\Ri)--cycle;
 \draw[very thick] (0,-2.6)--(0,2.6) node[above]{$g_e=0$};
 \draw[dashed] (0.25,-2.3)--(0.25,2.3);
 \node[right] at (0.25,2.45) {\small$g_e=\eps$};
 \draw[red!70!black,thick,domain=-2.4:2.4,smooth,variable=\y] plot ({-\y*\y/3.2},\y);
 \node[red!70!black,align=right,font=\small,left] at (-2.2,1.75) {exclusion\\ boundary};
 \draw[->,red!70!black] (-2.2,1.75)--(-0.82,1.62);
 \draw[->,thick] (-3.3,0)--(3.4,0) node[right]{$n_b$};
 \draw[|<->|] (0,-2.85)--(2,-2.85) node[midway,below]{\small$L$};
 \draw[|<->|] (0,-1.42)--(1,-1.42) node[midway,below]{\small$L/2$};
 \node[font=\small] at (1.47,-0.78) {$0<r_e<1$};
 \node[font=\scriptsize] at (0.635,0.3) {$r_e=1$};
 \node[font=\small] at (-1.45,-0.45) {$r_e=0$};
\end{tikzpicture}
\caption{The factor $r_e$ as a function of the scaled bond deviation $\zeta_e$
(not to scale; the bond direction $n_b$ points right). The outer hexagon
$\{n_d\cdot \zeta<L\ \forall d\in\cS\}$ has inradius $L$, the inner one inradius
$L/2$. The factor is positive on the right half of the outer hexagon (light
and dark blue, orange) and equals one on the dark region. The hard-core
constraint $I_e=1$ holds to the right of the red curve, an arc of the
circle $|\zeta+(\log z)b|=2\log z$, which is tangent to the line $g_e=0$ at the origin.
Hence, $r_e>0$ implies $I_e=1$. On the orange strip, the disks are within
$\eps/\log z$ of contact.}
\label{tl:fig-split}
\end{figure}

For illustration, Figure~\ref{tl:fig-split} shows the factor $r_e$. Specifically, the first factor in $r_e$ vanishes for $g_e\le0$ and equals one for
$g_e\ge\eps$. Each of the six other factors equals one when
$n_d\cdot \zeta_e\le L/2$ and vanishes when $n_d\cdot \zeta_e\ge L$. Hence:
\begin{itemize}
\item $0\le r_e\le I_e$. Indeed, $r_e\le1$, and $r_e>0$ forces $g_e>0$, hence $I_e=1$. Consequently, both terms of \eqref{eq:split} are nonnegative.
\item $r_e>0$ implies $|\zeta_e|\le2L/\sqrt3$, the circumradius of the hexagon
$\{n_d\cdot \zeta<L\ \forall d\}$. Thus, the smooth factor also bounds the
relative displacement across the bond by $2L/(\sqrt3\,\log z)$.
\item $r_e$ is a log-concave function of the positions. Indeed, $\zeta_e$ is
affine in the positions once $Q_e$ is fixed. Moreover, the density $e^{-1/x-1/(1-x)}$ is log-concave, so its distribution function $\phi$ is log-concave
\cite{Prekopa}, and products of log-concave functions of affine arguments
are log-concave. Equivalently, the wall potentials $V(s)=-\log\phi(s/\eps)$
and $C_\alpha(r)=-\log\phi(2-2r/L)$ are convex. This convexity is used
throughout the analysis of the displacement integrals.
\item The second term $I_e(1-r_e)$ is nonzero only in two exceptional situations: either the disks are within about $\eps/\log z$ of contact ($g_e<\eps$),
or the deviation is large in some lattice direction ($n_d\cdot \zeta_e>L/2$).
Both events turn out to be rare under the displacement measures.
\end{itemize}

Multiplying \eqref{eq:split} over the bonds and expanding the product writes
the hard-core indicator as a sum over sets of bonds. Accordingly, a bond is \textbf{frozen} if the second term $I_e(1-r_e)$ is retained for it; as explained in the introduction, the positions entering this term are then held fixed until a later replacement estimates it. Thus, in the integrals over displacements below, every free bond carries $r_e$ (it is not frozen) unless
stated otherwise. On an unfrozen bond, in particular, the \textbf{lower margin} $g_e$ and the
six \textbf{upper margins} $L-n_d\cdot \zeta_e$ are positive. Whenever we impose a
lower bound on the margins, we impose it on each of these seven
quantities.

Finally, we write $E_p$ for the bonds with two fixed endpoints and $E_f$ for those with
at least one free endpoint. Note that only the bonds in $E_f$ are expanded by \eqref{eq:split}. For bonds in $E_p$, by contrast, the positions of both endpoints are fixed, so their constraints are checked directly.

\section{The two replacement procedures}\label{sec:twosequences}

The single vacancy of Section~\ref{sec:int-vacancy} suggests how defects are to be
removed: surround a defect by clean crystal, replace the configuration inside
by a crystal, and resum. Doing this for all defects at once requires some
organization. First, a defect can be surrounded by clean crystal only at a radius
that depends on its surroundings, so the replacements are made in rounds of
growing radius. Second, there are two kinds of defects, removed by two different procedures. Third, each round leaves behind factors in the density that the
later rounds must be able to estimate.

This section sets up the framework in which the rest of the proof takes place. It introduces the two kinds of replacement used to remove defects,
organizes them into rounds of increasing radius, fixes the parameters
that govern the rounds, and states the induction hypothesis, namely a
description of the density of the configuration at the start of each
round. Apart from definitions, the only proofs are two elementary estimates on the parameters. A single round is then constructed in detail in Section~\ref{sec:round}, and the induction is closed in
Section~\ref{sec:closure}.

\subsection{The idea of the construction}\label{sec:idea}

In the lattice setting, the Minlos--Sinai trick recalled in the
introduction removes an external contour by multiplying and dividing by
the partition function of the same region in the external phase. The
resulting ratio is the contour weight, and induction on the level of
contours gives~\eqref{eq:PS}. For hard disks, however, there is no lattice fixed in advance. Instead, the lattice sites have to be read off from the disks themselves, and far from a defect the disks may be displaced
considerably from any fixed lattice. We therefore carry out the
comparison by a sequence of random operations on configurations, which
we call \textbf{replacements}.

Concretely, a replacement erases the configuration in a disk around a defect and puts
in its place a configuration close to the triangular lattice. The new configuration is drawn from an explicit density that depends only on the
configuration retained outside the disk, and whether a candidate disk is
replaced at all is decided at random after a test. With this
arrangement, if the configuration before a round of replacements has a
known unnormalized density, then the density of the configuration
after the round can be computed. In that computation, the erased configurations enter only through ratios of the form
\[
 \frac{\text{weight of the erased configurations with a defect in the disk}}
      {\text{weight of the configurations put in their place}}\,,
\]
which play the role of the contour weights $e^{-\Psi(\Gamma)}$
in~\eqref{eq:PS}. For instance, in the single-vacancy example of the introduction, this ratio is $\mathds{1}_A(\xi)Z_1(\xi)/Z_0(\xi)$, where $\xi\in A$ means that the
replacement is made. In general, the central estimate of the paper says that such a ratio is small, uniformly in the configuration retained outside the
disk, and that the smallness improves from round to round. Because the
bound is uniform, the sum over the possible sets of replaced disks has
the form of a polymer gas with small activities. This is the analogue
of~\eqref{eq:PS}, and a cluster expansion applies to it.

Next, replacements are organized in \textbf{rounds} $i=0,1,2,\dots$ of
geometrically increasing radius. In round $i$, we only remove defects that
are surrounded, between radii $r_i$ and $R_i$, by an annulus in which the
packing is a perfect lattice configuration. Moreover, a defect that is not removed in round $i$, either because no such annulus exists yet or because the
replacement survived, is considered again in later rounds at larger
radii. Accordingly, the induction runs over the round index and replaces the induction over the level of contours that leads to~\eqref{eq:PS}. Unlike the level,
the round index does not count nesting: a single vacancy may be
considered at several successive radii even though no further defect is
enclosed.

As already mentioned, there are two kinds of defects, and each is removed by its own procedure.

First, \textbf{physical defects} are the centers failing the neighborhood condition of~Section~\ref{a:G2}, for instance the neighbors of a vacancy, and the frozen sets left by earlier physical rounds. If a disk surrounded by a perfect lattice annulus contains no physical defect, then the lattice coordinates of the annulus can be continued throughout the disk, and the packing there is a triangular-lattice configuration without frozen sets (Section~\ref{geom:charts}). The \textbf{physical procedure} removes these defects; it is the procedure we are ultimately interested in.

Second, even where the packing is a perfect lattice configuration, the integral over the positions of the disks is not yet in a form that can be estimated. Indeed, on a fixed graph of bonds, the hard-core constraint is a product of indicators $I_e$, one for each bond. The estimates for integrals over displacements, on the other hand, require every free bond to carry the smooth factor $r_e$ of~\eqref{eq:split}. This factor is log-concave in the displacements and bounds the relative displacement across the bond. To reconcile the two, the exact identity $I_e=r_e+I_e(1-r_e)$ of~\eqref{eq:split} is expanded by choosing one of the two summands at each bond, and a bond at which the second summand is chosen is called \textbf{frozen}. The resulting frozen bonds, together with further frozen sets created by earlier rounds, are the \textbf{auxiliary defects}. The \textbf{auxiliary procedure} removes them, by replacing positions on a fixed graph.

The physical procedure relies on the auxiliary one in two ways. First,
the tests of physical replacements are performed on samples
produced by the auxiliary procedure. Second, to prove
the central estimate for a physical replacement of round $j$, the
physical integral is evaluated by running the auxiliary rounds
$0,\dots,j-1$. This converts it into integrals over displacements on a
fixed graph, which are estimated in
Sections~\ref{sec:displacements}--\ref{sec:trial}.

\subsection{Rounds and replacements}\label{a:T3}
We now make the construction precise, beginning with the structure of a round. Rounds are indexed by $i=0,1,2,\dots$, and \textbf{time $i$} refers to the
moment before round $i$. In particular, round $i$ carries out all of its replacements simultaneously and turns the configuration at time $i$ into the
configuration at time $i+1$. Here and below the configuration includes,
besides the positions of the centers, the discrete data accumulated so
far: the graph of bonds with its lattice coordinates and lists of
neighbors (Section~\ref{sec:geometry}), the surviving frozen sets, and, in the
auxiliary procedure, the replacement restrictions of~Section~\ref{round:input}.
Throughout, a superscript $b\in\{\pr,\ar\}$ distinguishes the physical and the
auxiliary procedure; it is omitted when the procedure is clear from the
context. The auxiliary procedure starts at round $0$, the physical
procedure at the round $H$ defined after~\eqref{eq:masses}.

Fix a round $i$ of procedure $b$, and write $r=r_i^b$ and $R=R_i^b$. In
lattice coordinates about a point, the annulus of inner radius $r$ and
outer radius $R$ is called \textbf{clean} if all of its lattice sites
are occupied by centers satisfying the neighborhood condition and it
contains no frozen sets. An \textbf{enclosure} of round $i$ is a choice of one of the twelve coordinate systems, which differ by the lattice symmetries, and of a point $v$ serving
as the origin, such that the annulus about $v$ is clean and the disk
it surrounds contains a defect of the relevant kind:
\begin{itemize}
\item for a \textbf{physical} enclosure, the lattice coordinates of the
annulus cannot be continued to a triangular-lattice configuration without frozen sets throughout the disk;
\item for an \textbf{auxiliary} enclosure, the lattice coordinates can be
continued throughout the disk, and the disk contains a frozen set.
\end{itemize}
Here, the point $v$ is the \textbf{center} of the enclosure; it need not be
occupied by a disk. In practice, enclosures are found as follows: each disk satisfying the neighborhood
condition is assigned, in each of the twelve coordinate systems, to a
prescribed lattice site at distance about $R/10$ from the origin, and the
resulting coordinates are continued along paths of length $O(R)$.
In general, several enclosures, for instance with different starting disks or coordinate systems, may surround the same defects. Enclosures of the same set of defects form a \textbf{class}, and only one enclosure per class is
ever tried. Moreover, enclosures in different classes turn out to have centers
more than $.94R$ apart.

With these notions, a round of procedure $b$ consists of the following steps, which are made
precise in the next section.
\begin{enumerate}
\item \emph{Selection.} In each class, one enclosure is selected uniformly at random, independently for different classes.
\item \emph{Test.} The selected enclosure is erased with probability
$(1-\alpha)\bar\chi$ and survives otherwise. Here, $\alpha=e^{-T}$ is the minimum survival probability~\eqref{eq:alpha}, and $\bar\chi\in[0,1]$ is determined by
tests on the displacements in a band inside the annulus. On erasure, the tests guarantee that the configuration in the band is
close to an affine lattice, which is what the comparison of boundary
conditions requires. The two procedures test different positions: an auxiliary test examines the current positions. A physical test, by contrast, examines positions produced by the auxiliary procedure started from the current physical
configuration; the physical configuration itself is not changed by the
test.
\item \emph{Replacement.} Let $s=10^5r$. For each erased enclosure,
everything inside a circle of radius slightly larger than $80s$ is
erased, disks as well as frozen sets, except the disks at lattice sites
$x$ with $|x|\ge80s$. In its place, exactly one unfrozen disk is put
at each lattice site $x$ with $|x|<80s$, at positions drawn from an
explicit density that depends only on the retained configuration. Distinct replacements are far apart and are carried out simultaneously.
\item \emph{New density.} The density of the new configuration is
computed from that of the old one. Specifically, the old configurations inside the replaced disks are integrated out; they enter only through ratios
$A(I)$, which compare their
weight with that of the new configurations. Meanwhile, the surviving classes contribute their survival probabilities. Finally, a cluster expansion converts the ratios into the new factors listed in~Section~\ref{round:input}.
\end{enumerate}
In this sense, the integral that defines the partition function is
performed in stages: in round $i$, the variables inside the disks replaced
in that round are integrated out, and the result is recorded in the
density at time $i+1$. Note that a physical replacement may change both the graph of bonds and the number of disks. An auxiliary replacement, by contrast, keeps the graph fixed and changes only positions. Inside the replaced disk, every bond then carries the factor $r_e$; in particular, the frozen bonds there,
which carried the second summand $I_e(1-r_e)$ of~\eqref{eq:split}, now
carry $r_e$.

We now describe frozen sets in general. A \textbf{frozen set} is a connected set of sites, or a single bond, which later
rounds treat as a defect. Such sets arise when an expansion of the density selects a term that depends on the configuration in a particular place.
In order to estimate that term later, the configuration there must be
kept as it is until the term is integrated out; this is the device of the
single-vacancy example in the introduction. Specifically, there are three kinds of frozen sets:
\begin{enumerate}[label=(\alph*)]
\item a \textbf{frozen bond}, at which the second summand
of~\eqref{eq:split} was selected (auxiliary procedure);
\item a set $D_\sigma$ covered by a walk $\sigma$ of balls, selected in
an earlier round with the odds $T_\sigma$ of~\ref{H:frozen} below (both
procedures);
\item a set $V_\beta$ around a factor $U_\beta$ of an earlier physical
round that was selected in the expansion described
in~Section~\ref{round:input} (auxiliary procedure).
\end{enumerate}
In each case, a frozen set retains the factors of the density on its set, and its set
contains all paths that were followed when checking the enclosures from
whose weights it arose. Since a clean annulus contains no frozen sets and
frozen sets are connected, every frozen set lies either inside the disk of an enclosure
or outside its annulus. Moreover, a frozen set is removed only as a whole, namely when a replacement encloses the entire frozen set.

For a replacement, the \textbf{boundary condition} consists of everything that is retained: the positions of the retained centers, their lattice
coordinates and lists of neighbors, and the arguments of earlier factors
that have been fixed. Crucially, the estimates for a single replacement are required to hold uniformly in the boundary condition.

To analyze round $i$ we suppose that all earlier rounds have been carried
out. All estimates for round $i$ are then conditional on the factors that
the earlier rounds have produced, which are described
in~Section~\ref{round:input}. In particular, at the first round, there are no earlier factors.

The same construction is applied to packings on a torus and to finite
packings in a rhombus $\Omega$ with free boundary condition. For the rhombus, we write $Z_\Omega^{\fr}$ for the integral of the hard-core indicator over
configurations in $\Omega$ with respect to the unnormalized measure
of~\eqref{eq:DLR}, with no disks outside $\Omega$. The two settings play different roles: the rhombi give an upper bound on the pressure, and the torus is used to construct the
Gibbs measure.

\subsection{Required gains and radii}\label{sec:gains}

The aim of round $i$ in procedure $b$ is the bound~\eqref{eq:single}: the
total weight of the erased configurations with a defect is at most
$e^{-.90\gamma_b m_i}$ times the weight of the configurations after
replacement, uniformly in the boundary condition. Here, $\gamma_\ar>0$ is
a small constant fixed at the end of the argument, and
\[
 \gamma_\pr=5\gamma_\ar .
\]
The number $m_i$, defined in~\eqref{eq:masses} below, measures the gain
required at round $i$. It must grow with $i$. When the defects are
summed, each step of a defect at scale $R_i$ can be placed in a number
of ways that grows like a power of $R_i$, and the gain has to pay for
this; this is why $m_i$ must dominate $\log R_i$
(Lemma~\ref{lem:scales}). Later, in the summation, $m_i$ appears as a \textbf{cost}: defects carry costs, and, near each of its sites, a defect
present at time $i$ has cost at least $m_i$ unless it is attached to
the boundary.

The physical rate is larger by a fixed factor for the following reason: a selected physical factor $U_\beta$ is small, of the size allowed by the
physical rate (see~\ref{H:physical}), but it is later converted into an
auxiliary frozen set $V_\beta$, which must then be paid for at the auxiliary
rate and with a larger cost. Consequently, the physical factor can cover this cost only if the physical rate exceeds the auxiliary one by a sufficient fixed
factor; $\gamma_\pr=5\gamma_\ar$ is enough.

Next, every selected enclosure survives with probability at least
\begin{equation}\label{eq:alpha}
 \alpha=e^{-T},\qquad T=\rho m_i ,
\end{equation}
where $\rho>0$ is a small constant.
Equivalently, the erasure probability has the form $(1-\alpha)\bar\chi$ with $0\le\bar\chi\le1$.
This lower bound is needed because the density after round $i$ contains the
survival probabilities of the surviving classes. Since these are at least
$\alpha$, their logarithms are at most $T$ in absolute value, and their
logarithmic derivatives can be controlled.

The minimum survival probability also determines what a defect gains by surviving. If the tests of a class
succeed, its survival probability is exactly $\alpha$, so a defect that survives round $i$ because its class survives carries the factor $e^{-T}$. If
the tests fail, the failure has a cost of its own, also of order $m_i$,
because the thresholds of the tests are expressed in terms of $T$ and
$m_i$. In either case,
survival yields a gain of order $m_i$, which pays for the increase of the
cost of the defect described in Remark~\ref{rem:masses}(ii). (The same $T$ also appears as a threshold in the tests of Section~\ref{ann:tests}.)

Next, we fix the radii. In round $i$ of procedure $b$, we look for defects within radius $r_i^b$
and require a clean annulus out to radius $R_i^b$. Precisely, we put \begin{equation}\label{eq:radii}
 r_i^\ar=L^{10000}B^i,\qquad r_i^\pr=C_*R_i^\ar,\qquad
 s=10^5r_i^b,\qquad R_i^b=4\cdot10^6s ,
\end{equation}
so that $R_i^b=C_Rr_i^b$ with $C_R=4\cdot10^{11}$. Here, the length $s$ is the scale of the tests and of the replaced disk, whose radius is about $80s$; the clean annulus $[r_i^b,R_i^b]=[10^{-5}s,\,4\cdot10^6s]$ leaves ample room around both. Only the orders of magnitude of these ratios matter: they are chosen so that the regions used by one enclosure are nested with room to spare.
In both procedures, the radii grow geometrically, by the large factor $B$
per round. Since $r_i^b\ge L^{10000}$, every fixed power $L^C$ is at most
$(r_i^b)^{C/10000}$, so fixed powers of $L$ are small powers of the radii.
Moreover, the constant $C_*$ is chosen large enough to contain the auxiliary
replacements needed inside a physical annulus; the ratio
$R_i^\pr/R_i^\ar=C_*C_R$ is then a fixed constant. For brevity, we write $r_i,R_i$ without superscript for the procedure under consideration. Inside an
auxiliary calculation, radii always refer to the auxiliary procedure
(Section~\ref{round:input}).

Finally, the required gains are defined recursively by
\begin{equation}\label{eq:masses}
 m_0=L^{1.7},\qquad m_{i+1}-m_i=\Delta_i=(\tau-1)\min(m_i,\delta^2\log z),
\end{equation}
where $1<\tau<1.05$. Let $H$ be the first index with $m_H\ge \delta^2\log z$.
As long as $m_i<\delta^2\log z$, we have $m_{i+1}=\tau m_i$, and afterwards the
increment is constant. Hence,
\begin{equation}\label{eq:mexplicit}
 m_i=\tau^im_0\quad(i\le H),\qquad
 m_i=m_H+(i-H)(\tau-1)\delta^2\log z\quad(i\ge H),
\end{equation}
and, for large $z$, $\delta^2\log z\le m_H<\tau \delta^2\log z$ and
$H\le1+\log\log z/\log\tau$. Thus, $m_i$ grows geometrically until it reaches
the threshold $\delta^2\log z$, and linearly afterwards, whereas the radii
grow geometrically throughout. Accordingly, the auxiliary procedure starts at round $0$ and the physical procedure at round $H$.

\begin{remark}\label{rem:masses}
\begin{enumerate}[label=(\roman*)]
\item \emph{Initial costs.} Defects receive initial costs: $m_0$ for
each of a family of disjoint balls of radius $L$ around frozen bonds,
and $m_H$ for each center failing the neighborhood condition. Both are
paid for out of the actual costs of the defects: a gain of order $m_0$
per ball, and a gain of order $\delta\log z$ per failing center, which is
much larger than $\gamma_\pr m_H<\gamma_\pr\tau \delta^2\log z$.
\item \emph{Growth.} A component of defects that stays isolated in round
$i$, away from other defects and from the boundary and with diameter at
most $r_i/200$, accumulates cost $\Delta_i$. It must have been enclosed by an enclosure of round $i$ that survived (in the physical procedure, up
to the two exceptions in (iii)), and the survival pays for the gain:
each surviving class contributes at least $c\rho m_i$ to the negative log
weight, and $\tau$ is chosen so close to one that this exceeds
$2\gamma_\pr\Delta_i$.
\item \emph{The cap $\delta^2\log z$.} In the physical procedure, an isolated
defect may survive round $i$ without being in a surviving class, through one of two geometric exceptions: an empty band, which contributes at least
$cR_i^2$ to the vacant area, or a nonzero translation between two coordinate systems, which contributes at least $c\log z/\delta$ to the
strain energy. Importantly, neither contribution grows with $m_i$. Because
$\Delta_i\le(\tau-1)\delta^2\log z$, the costs accumulated through exceptions
are paid for by a small fraction of these costs.
\item \emph{Start of the physical procedure.} Some errors in the
physical estimates are of order $(\log z)^{2/3}$ per defect, up to factors
$L^C\log s$. They are negligible compared with $m_i$ once
$m_i\ge \delta^2\log z$, that is, for $i\ge H$ (last assertion of
Lemma~\ref{lem:scales}), but not for small $i$, when $m_i$ is only a
power of $\log\log z$. This is why the physical procedure starts at round
$H$; before that, only the auxiliary procedure is run.
\end{enumerate}
\end{remark}

As for the constants, they are fixed in the following order: first the geometric
constants (such as $C_R$, $C_*$, the constants $C_p$, $C_{\rm prop}$
of~Section~\ref{round:input}, and the exponents $P_0,p$ of the tests); then
$\gamma_\ar$, small, and with it $\gamma_\pr=5\gamma_\ar$; then $\rho$,
small; then $\tau\in(1,1.05)$, close to one; then $B$, large; and finally
$z$, large. Accordingly, $o_z(1)$ denotes a quantity that tends to zero as
$z\to\infty$ when all other constants are fixed. For reference, the parameters are collected in Table~\ref{tab:int-parameters} of the introduction.

\subsection{Two estimates on the parameters}\label{sec:paramest}

We now verify two elementary estimates on the parameters. The first lemma compares the required gain with the radius and with the
other quantities that the gain has to absorb.

\begin{lemma}\label{lem:scales}
Let $N_0=\lceil L^{.65}\rceil$, and let $s$ be a length comparable to
$r_i^b$, that is, $c_1r_i^b\le s\le c_1^{-1}r_i^b$ for a fixed $c_1>0$.
Then, uniformly in $i$,
\begin{equation}\label{eq:numeric}
 m_i\le Cs^{.005},\qquad N_0^2\log s+L(1+\log N_0)=o_z(m_i).
\end{equation}
Moreover, if $i\ge H$, then $(\log z)^{2/3}L^C\log s=o_z(m_i)$ for every fixed $C$.
\end{lemma}

Thus, the gain required at round $i$ is at most a small power of the
radius, but it dominates the logarithm of the radius, even after
multiplication by $N_0^2$; once the physical procedure has started, it
even dominates $(\log z)^{2/3}L^C\log s$. In practice, the lemma is used to absorb counting factors, such as numbers of roundings, shifts and translation cells,
into the gain.

\begin{proof}
Throughout the proof, the constants may depend on all parameters other
than $z$ (in particular on $\tau$, $B$, $C_*$ and $c_1$), and $z$ is
taken large; in particular $\log L\ge1$.

We begin with the bound $m_i\le Cs^{.005}$. Since $\min(m_i,\delta^2\log z)\le m_i$,
\eqref{eq:masses} gives $m_{i+1}\le\tau m_i$ and hence
$m_i\le\tau^iL^{1.7}$. Since $B$ is chosen after $\tau$, we may assume
$\tau\le B^{.005}$. As $r_i^\pr>r_i^\ar$,
\[
 s^{.005}\ge c_1^{.005}(r_i^\ar)^{.005}=c_1^{.005}L^{50}B^{.005i}
 \ge c_1^{.005}L^{1.7}\tau^i\ge c_1^{.005}m_i .
\]

Next, we bound the logarithms of the radii. By~\eqref{eq:radii},
$r_i^b\le C_*C_RL^{10000}B^i$, and therefore
\begin{equation}\label{eq:logs}
 \log s\le C(\log L+i).
\end{equation}

We then prove the second bound for $i<H$. By~\eqref{eq:mexplicit}, $m_i=\tau^iL^{1.7}$ for $i\le H$. Using $N_0^2\le4L^{1.3}$
and~\eqref{eq:logs},
\[
 \frac{N_0^2\log s}{m_i}\le\frac{CL^{1.3}(\log L+i)}{\tau^iL^{1.7}}
 \le CL^{-.4}\Big(\log L+\sup_{k\ge0}k\tau^{-k}\Big)\longrightarrow0 .
\]

For $i\ge H$, we prove the second bound and the last assertion together. Since
$\tau^{H-1}L^{1.7}<\delta^2\log z\le \log z$, we have $H\le C\log\log z$. Hence, for
$i\ge H$,~\eqref{eq:logs} gives
\[
 \log s\le C\big(\log L+H+(i-H)\big)\le C\log\log z\,(1+i-H).
\]
On the other hand, \eqref{eq:mexplicit} gives
$m_i\ge (\log z)\delta^2(1+(\tau-1)(i-H))\ge(\tau-1)(\log z)\delta^2(1+i-H)$. Dividing the two bounds, we obtain \[ \frac{\log s}{m_i}\le\frac{C\log\log z}{\delta^2\log z}
 =C\,\frac{(\log\log z)^{1+2A'}}{\log z}\qquad(i\ge H),
\]
so that
\[
 \frac{N_0^2\log s}{m_i}\le\frac{CL^{1.3}(\log\log z)^{1+2A'}}{\log z}\to0,\qquad
 \frac{(\log z)^{2/3}L^C\log s}{m_i}\le\frac{CL^C(\log\log z)^{1+2A'}}{(\log z)^{1/3}}\to0 .
\]

It remains to bound the term $L(1+\log N_0)$. Since $\log N_0\le\log L+1$ and
$m_i\ge m_0=L^{1.7}$, we have $L(1+\log N_0)/m_i\le CL^{-.7}\log L\to0$
for every $i$.
\end{proof}

Finally, since errors will repeatedly be summed over later radii, we record that such sums are dominated by their first term.

\begin{lemma}\label{lem:sumrounds}
For all fixed $c,C>0$ there is $C'$ such that, for $z$ large enough and
all $i$,
\begin{equation}\label{eq:tail}
 \sum_{l\ge i}(2+R_l)^Ce^{-cm_l}\le C'e^{-cm_i/2}.
\end{equation}
\end{lemma}

\begin{proof}
Since $R_l=C_Rr_l$ is comparable to $r_l$, Lemma~\ref{lem:scales} with
$s=R_l$ (and $N_0\ge1$) gives $\log(2+R_l)=o_z(m_l)$, uniformly in $l$.
Hence, for $z$ large, $(2+R_l)^C\le e^{cm_l/4}$ for all $l$, and the sum
is at most $\sum_{l\ge i}e^{-3cm_l/4}$. Since $m_l\ge m_0$ and
$\delta^2\log z\ge m_0$, every increment satisfies $\Delta_l\ge(\tau-1)m_0$,
so $m_l\ge m_i+(l-i)(\tau-1)m_0$. As $m_0=L^{1.7}\to\infty$, for $z$
large
\[
 \sum_{l\ge i}e^{-3cm_l/4}\le e^{-3cm_i/4}\sum_{k\ge0}e^{-3ck(\tau-1)m_0/4}
 \le2e^{-3cm_i/4}\le2e^{-cm_i/2}. \qedhere
\]
\end{proof}

\subsection{The density at the start of a round}\label{round:input}

As explained above, the proof is an induction over the round index $j$. Specifically, suppose that~\eqref{eq:single} holds, in its integral form, for every round $i<j$
of each procedure that has begun; the integral form bounds the integral
in~\eqref{eq:single} by $e^{-.90\gamma_bm_i}Z_{0,v}$ independently of the
new positions. Then:
\begin{enumerate}[label=(\alph*)]
\item the density at time $j$ has the structure~\ref{H:activity}--\ref{H:physical}
described below, as the analysis of a single round in
Section~\ref{sec:round} shows, and the spacing in~\ref{H:spacing} is
determined by the factors of the rounds $i<j$;
\item using only this structure,
Sections~\ref{sec:obs}--\ref{sec:closure} prove~\eqref{eq:single} for
the replacements of round $j$.
\end{enumerate}
At $j=0$, there are no earlier rounds, and only the fugacity and the contact constraints are present.

We now describe this density. Fix a round $i$. At time $i$, that is, at the start of round $i$, the
unnormalized density in procedure $b$ has the following structure. Here,
$l$ ranges over the earlier rounds of the same procedure.
\begin{enumerate}[label=(\roman*)]
\item\label{H:spacing} \emph{Spacing.} Both procedures use the lattice
spacing $2a_i$, where $a_i=1+s_i/\log z$ and $s_i$ is close to one. This spacing fixes the reference lattice with respect to which displacements
are measured, for instance in the tests. It is chosen by maximizing a
pressure computed from the factors of the earlier rounds
(Section~\ref{sec:pressure}), so that the linear change of the
free energy cancels the pressure times the change of area. Note, however, that the construction of a single round works for any spacing of this form.
\item\label{H:activity} \emph{Fugacity and contact constraints.} We use
counting measure for the discrete variables and the measure $(\log z)^2\,dX$ for
each center, with a factor $1/n!$ for $n$ unordered centers. Each center
then carries the log fugacity $\log z-2\log\log z$, shifted by the log-fugacity shifts
$\Delta\lambda$ of the earlier rounds. These shifts are negative, and
their total is $o_z(1)$. Moreover, the density contains the hard-core constraints. In the auxiliary procedure, the constraints on free bonds are expanded as in~\eqref{eq:split}: each
free bond carries $r_e$ or, if it is frozen, $I_e(1-r_e)$.
\item\label{H:survival} \emph{Survival probabilities.} Each earlier round $l$ contributes the product $\cL$ of the survival probabilities $d_\cA$ of the classes $\cA$ of its enclosures, evaluated, in the density at a later time, at the configuration $h_l$ of Section~\ref{sec:multiround}, which uses the final positions. In effect, there is
one factor for each class that survived in round $l$. Each $d_\cA$
is at least $\alpha=e^{-\rho m_l}$.
\item\label{H:local} \emph{Local factors.} Each earlier round $l$
contributes single-site factors $e^{-W[v]+E[v]}$, one for each site $v$,
with $|W[v]|\le e^{-.85\gamma_bm_l}$ and $|E[v]|\le2e^{-.85\gamma_bm_l}$. In the auxiliary procedure, these bounds include the first two derivatives in the orientations, and for $W[v]$ also in the positions;
in integrals over displacements, $W[v]$ appears as an interaction $W_T$, where $T$ is the set of sites on which it depends. Moreover, the factors of~\ref{H:survival} and~\ref{H:local} from round $l$ depend only
on the configuration within graph distance $CR_l$ of the site or enclosure
to which they are attached.
\item\label{H:frozen} \emph{Frozen sets covering several sites.} Besides the
frozen bonds of~\ref{H:activity}, round $l$ may have produced frozen sets
$D_\sigma$ covering several sites. Such a frozen set is indexed by a walk
$\sigma$, and its size $k=|\sigma|\ge2$ is the number of balls of radius
$CR_l$ used to cover it, counted with repetitions. These balls are ordered along the walk, and successive centers are at distance at most $CR_l$.
Conditionally on the configuration, the frozen sets are selected independently,
and the ratio of the probabilities of selecting and of omitting $D_\sigma$
is $T_\sigma$, where
\[
 \alpha_k\le T_\sigma\le4\alpha_k,\qquad \alpha_k=\exp(-.87\gamma_bkm_l).
\]
In the auxiliary procedure, the first two derivatives of $\log T_\sigma$
with respect to the rotations, in units of $1/\log z$, have norm at most
$e^{-.005\gamma_bkm_l}$. As explained in~Section~\ref{a:T3}, a frozen set retains the
factors on its set and is removed only as a whole.
\item\label{H:physical} \emph{Physical single-site factors.} In the
physical procedure, the factor $e^{-W[v]}$ of~\ref{H:local} from a
physical round $l$ is written as $1+U_\beta$, where $\beta$ specifies the
site $v$ and the round $l$. Thus, $0\le U_\beta\le e^{-.85\gamma_\pr m_l}$,
and each site carries at most one such factor per physical round. Moreover, the factor $U_\beta$ depends only on the configuration in a connected set
$D_\beta$ of diameter at most $C_pR_l^\ar$, where $C_p$ is a large
constant that accounts for the fixed ratio $R_l^\pr/R_l^\ar$.
\end{enumerate}
In the density at a later time, each factor in~\ref{H:survival}--\ref{H:physical} is evaluated at the configuration $h_l$ of Section~\ref{sec:multiround}: the final positions, graph and frozen bonds, the surviving walks selected before round $l$, and the surviving selected physical factors with the restriction or frozen set in force in round $l$. The earlier random positions need not equal the final ones; the past is integrated out in formula~\eqref{eq:multiround}.

\begin{remark}\label{rem:constants}
The exponents $.87$ and $.85$ in \ref{H:local}--\ref{H:physical} are
slightly smaller than the exponent $.90$ of the central estimate. Each
step in the analysis of a round (absorbing the survival probabilities,
bounding derivatives, the cluster expansion, and the conversion of
cluster weights into frozen sets) loses a small fixed fraction of the
exponent, and the numbers are chosen so that these losses fit between
$.90$ and $.85$. Since every round starts again from $.90$, the losses
do not accumulate from round to round.
\end{remark}

\begin{figure}[t]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(150,58)
\put(0,38){\makebox(0,0)[l]{auxiliary}}
\put(0,12){\makebox(0,0)[l]{physical}}
\put(24,38){\vector(1,0){126}}
\put(62,12){\vector(1,0){88}}
\multiput(28,38)(10,0){3}{\circle*{1.3}}
\put(68,38){\circle*{1.3}}
\put(88,38){\circle*{1.3}}
\put(98,38){\circle*{1.3}}
\put(128,38){\circle*{1.3}}
\put(28,40.5){\makebox(0,0)[b]{$0$}}
\put(38,40.5){\makebox(0,0)[b]{$1$}}
\put(48,40.5){\makebox(0,0)[b]{$2$}}
\put(58,40.5){\makebox(0,0)[b]{$\cdots$}}
\put(68,40.5){\makebox(0,0)[b]{$H$}}
\put(78,40.5){\makebox(0,0)[b]{$\cdots$}}
\put(88,40.5){\makebox(0,0)[b]{$i$}}
\put(98,40.5){\makebox(0,0)[b]{$i{+}1$}}
\put(113,40.5){\makebox(0,0)[b]{$\cdots$}}
\put(128,40.5){\makebox(0,0)[b]{$j$}}
\put(68,12){\circle*{1.3}}
\put(88,12){\circle*{1.3}}
\put(98,12){\circle*{1.3}}
\put(128,12){\circle*{1.3}}
\put(138,12){\circle*{1.3}}
\put(68,9.5){\makebox(0,0)[t]{$H$}}
\put(78,9.5){\makebox(0,0)[t]{$\cdots$}}
\put(88,9.5){\makebox(0,0)[t]{$i$}}
\put(98,9.5){\makebox(0,0)[t]{$i{+}1$}}
\put(113,9.5){\makebox(0,0)[t]{$\cdots$}}
\put(128,9.5){\makebox(0,0)[t]{$j$}}
\put(138,9.5){\makebox(0,0)[t]{$j{+}1$}}
\put(28,46){\makebox(100,0)[b]{$\overbrace{\hspace{100mm}}^{\mbox{\footnotesize
 auxiliary rounds $0,\dots,j-1$, run from the physical configuration}}$}}
\put(128,35.5){\vector(0,-1){21}}
\put(130,25){\makebox(0,0)[l]{\parbox{19mm}{\footnotesize\raggedright
 tests of physical round $j$}}}
\put(93,14.5){\vector(0,1){21}}
\put(91,25){\makebox(0,0)[r]{\parbox{27mm}{\footnotesize\raggedleft
 factors $1+U_\beta$ of physical round $i<j$}}}
\end{picture}
\caption{The order of the two procedures. Dots mark times; round $i$ is
the step from time $i$ to time $i+1$. The auxiliary procedure starts at
round $0$, the physical procedure at round $H$. The tests of physical
round $j$ examine a sample of the auxiliary procedure at time $j$,
obtained by running the auxiliary rounds $0,\dots,j-1$ from the physical
configuration. That calculation uses the factors $1+U_\beta$ of the
physical rounds $i<j$. If the summand $U_\beta$ is selected, auxiliary
replacements inspecting $D_\beta$ are forbidden through auxiliary
round~$i$, and $V_\beta$ becomes an auxiliary frozen set at time $i+1$.}
\label{fig:timeline}
\end{figure}

To evaluate the physical integral at round $j$, that is, to
prove the central estimate for a physical replacement of round $j$, and also
to perform the physical tests of round $j$, we run the auxiliary rounds
$0,1,\dots,j-1$, starting from the physical configuration and using the
factors from the physical rounds $i<j$. In this auxiliary calculation, all
radii refer to the auxiliary procedure; thus $R_i$ means $R_i^\ar$.

However, the factors $1+U_\beta$ of~\ref{H:physical} cannot be included among the
smooth interactions $W_T$ of the displacement integrals. Those require
bounds on the first two derivatives of the interactions, and none are
available for $U_\beta$: the cluster
expansion in the physical procedure is carried out without derivatives,
and $U_\beta$ need not even depend continuously on the positions, just
like the indicator in the single-vacancy example of the introduction.
As in that example, we expand these factors, and the positions entering a
selected term are kept fixed while it is estimated.

Conditionally on the positions, each factor in~\eqref{eq:split} and each
factor $1+U_\beta$ is expanded by selecting one of its two summands,
independently of the other factors, with probability proportional to the
value of the summand. For a factor $1+U_\beta$ of physical round $i$:
\begin{itemize}
\item If the summand $1$ is selected, the factor disappears. In that case, no restriction is imposed, and the earlier integrals over regions without frozen sets
are unchanged.
\item If the summand $U_\beta$ is selected, its arguments must not change until it is estimated. Consequently, through round $i$, every auxiliary replacement that would inspect or change its arguments is forbidden, including the part to be erased, even if the numerical test uses only an annulus; we call this a \textbf{replacement restriction}. (The erasure probability of an enclosure whose tests meet a
replacement restriction is set to zero.) At time $i+1$, after the walks of round $i$ have been drawn, the restriction is replaced by a frozen set on the
$C_{\rm prop}R_i$-neighborhood $V_\beta$ of $D_\beta$, where
$C_{\rm prop}$ is a large constant. From then on, $V_\beta$ is a frozen set like any other: it is removed only by an auxiliary replacement that encloses
all of it, and that replacement integrates out $U_\beta$ together with
the old configuration.
\end{itemize}

Besides the restrictions coming from selected factors, an auxiliary calculation may impose restrictions of its own, which are fixed in advance. Specifically, the prescribed coordinates and the \textbf{forbidden sets}, that is, the sets of sites where replacements are forbidden, are fixed before the calculation starts. The prescribed coordinates stay fixed, and a site that becomes forbidden at time $i$ stays forbidden from round $i$ to the end of the calculation. Three kinds of forbidden sets occur. First, an observation made at time $i$ forbids its region $D_{\rm ins}$ from then on, whatever the outcome of the observation. Second, a factor whose full neighborhood $V_\beta$ is not available is called a \textbf{boundary factor}; at a genuine boundary, the available part of $V_\beta$ of a boundary factor of physical round $i$ is forbidden from time $i+1$ on. Third, in the comparison of Section~\ref{a:O3}, the sites at radius at least $70s$ are forbidden from time zero. Note that forbidding replacements does not freeze positions: the initially free positions are still integrated. In particular, a restriction that begins only at time $i+1$ cannot preserve an initial factor through time $i$; therefore, for any such unexpanded factor, we take out its bound before the first change of its arguments, that is, before the auxiliary calculation is performed.

Let us summarize how the restrictions coming from the selected summands $U_\beta$ evolve in time. Such a restriction lives on $D_\beta$ through round $i=i(\beta)$; immediately after the walk draws of round $i$, the larger set $V_\beta\supset D_\beta$ is frozen, and the restriction is lifted. From then on, a later replacement that erases $V_\beta$ integrates out the whole selection. Note also that the selections of a later physical round whose restrictions are still in effect are retained in the calculation, even if their conversion time lies beyond its end.

Unexpanded boundary factors are handled in one of two ways. Usually, we take out of an upper estimate the bound $\exp(e^{-.85\gamma_\pr m_i})$ for such a factor $1+U_\beta$, and its logarithm is accounted for in the boundary cost $W_\partial$ of Section~\ref{a:K3}. Alternatively, if the arguments of the factor can move, the exact factor at time zero can be retained as a multiplier and averaged over the past given the final variables; if all its arguments are preserved from time zero, it may even be evaluated directly at the final positions. We use this last option for the factors crossing the outer rim in the physical comparison of Section~\ref{a:O3}. At a genuine boundary, the restriction just described is imposed for every unavailable index, whereas in the interior all eligible indices are retained, even when the corresponding weight can vanish. Finally, a restriction added for a comparison enters the construction of its kernels from the outset; in particular, the original test of the current enclosure is never recomputed with a newly prescribed boundary.

Here, the constant $C_{\rm prop}$ is chosen so that the influence of the
restriction through round $i$ stays inside $V_\beta$: the auxiliary
procedures with and without the restriction can be coupled so that they
agree outside $V_\beta$ and near its boundary. This is what later allows
the selected factors to be removed, each of them contributing a factor
of order $e^{-.85\gamma_\pr m_i}$.

Since $B$ is chosen after $C_p$, $C_{\rm prop}$ and the other constants
$C$ in the ranges above, we have
\begin{equation}\label{eq:separation}
 \sum_{l<i}CR_l<\frac{r_i}{1000}.
\end{equation}
Indeed, $R_l=C_Rr_l$ and $r_l=B^{l-i}r_i$, so the sum is at most
$CC_Rr_i/(B-1)$. These ranges are summed because dependence propagates from
round to round: the factors of round $l$ are computed from a
configuration produced by the earlier rounds, and a physical test of
round $l$ even examines a sample produced by all auxiliary rounds before
$l$. Consequently, by~\eqref{eq:separation}, every survival probability and local factor produced before round $i$ depends on the configuration only within
distance $r_i/1000$ of the site or enclosure to which it is attached,
which is negligible at the scale of round $i$. Frozen sets, by
contrast, can be arbitrarily large; they are kept apart from the
replacements of round $i$ by the requirement that the annulus be clean.

Finally, a physical test at round $i$ examines a sample of the auxiliary
procedure through time $i$, that is, the result of the auxiliary rounds
$0,\dots,i-1$, and these use only the factors of the physical rounds
before $i$. Thus, no test needs the outcome of its own round
(Figure~\ref{fig:timeline}). As for the output, the factors produced by a round, namely the survival probabilities, the local factors, the frozen sets with their
odds and the log-fugacity shifts, are computed in Section~\ref{sec:round}.
Until then, the list~\ref{H:spacing}--\ref{H:physical} is a hypothesis
about the input of a round.

\section{One round of replacements}\label{sec:round}

In this section, we fix a procedure $b\in\{\ar,\pr\}$ (auxiliary or
physical) and a round $i$, and we describe the replacements made in that
round. The outcome of the round is the hard-disk analogue of the Pirogov--Sinai
representation \eqref{eq:PS}, together with the bounds needed to repeat
the construction in the next round. For orientation, Figure~\ref{fig:round} shows the logical steps of a round, and Figure~\ref{fig:radii} the radii that
occur.

Recall the single-vacancy example of the introduction. If the configurations
in a region with one vacancy have weight $Z_1$ and the fully occupied ones have
weight $Z_0$, then replacing every configuration of either kind by a fully
occupied one drawn from the normalized fully occupied weight produces the factor
$1+Z_1/Z_0$. A round implements this idea for all defects of a given size at
once.

To this end, around each defect, we look for a large annulus, with inner radius $r$ and outer radius $R$, on which the configuration is a perfect piece of triangular lattice, with no frozen sets. Such an annulus is an \textbf{enclosure}. As before, enclosures of the same defects form a \textbf{class}, and one enclosure is selected at random from each class (Section~\ref{sel:procedure}).

Next, the selected enclosure is erased only if the disks in a band of the annulus pass certain tests, which say that they are close to an affine lattice; this is the regularity needed later to compare partition functions. Moreover, even when the tests pass, the enclosure survives with a small probability fixed in advance. This keeps every survival probability away from zero, which is needed to control their logarithms (Sections~\ref{a:X2}--\ref{ann:tests}).

If the enclosure is erased, everything inside a circle of radius slightly larger than $80s$, where $s=10^5r$, is erased except the disks at lattice sites $x$ with $|x|\ge80s$, and the erased disks are replaced by exactly one disk per lattice site $x$ with $|x|<80s$, with positions drawn from a normalized density (Sections~\ref{sel:procedure} and~\ref{a:C3}).

Inverting this map writes the density of the new configuration as its own weight, times the survival probabilities of the classes still present, times a polymer sum over the sets of replaced centers, as in \eqref{eq:PS}. Moreover, the polymer activities are small provided a Peierls-type bound holds for a single replacement (Proposition~\ref{prop:reverse}; Sections~\ref{a:C3}--\ref{sec:sumconn}).

Finally, the logarithm of the polymer sum is expanded. Single-site terms become local factors (the factors $1+U_\beta$ of Section~\ref{round:input}, or the interactions $W_T$ of the displacement integrals). Terms involving several sites, by contrast, are turned into probabilities of placing new frozen sets, which later rounds must remove (Lemma~\ref{lem:prefix}; Sections~\ref{sec:derivs}--\ref{a:S3}).

Throughout this section, $G$ and $H$ denote the configurations before and after
the replacements of the round, including the surviving frozen sets. We also suppress the indices $i,b$ and write
\[
 r=r_i^b,\qquad R=R_i^b,\qquad m=m_i,\qquad \gamma=\gamma_b,\qquad
 s=10^5r,\qquad R=4\cdot10^6s ,
\]
so that $R=4\cdot10^{11}r$ (see Section~\ref{a:T3}). Recall that the number $m=m_i$ is the gain required at round $i$: it grows geometrically in $i$ up to $\delta^2\log z$ and
linearly afterwards (Section~\ref{a:T3}). As before, we put $T=\rho m$ and $\alpha=e^{-T}$. For discrete variables, we use counting measure. Each center is
integrated against $(\log z)^2\,dX$, where $X$ is its physical position, with a factor
$1/n!$ for $n$ unordered centers; equivalently, positions are measured in units
of $1/\log z$. In these coordinates, the fugacity $z$ per unit area becomes
$z/(\log z)^2$ per center, so the initial log fugacity is $\log z-2\log\log z$.

As for terminology, a \textbf{defect} is a center failing the neighborhood condition of
Section~\ref{a:G2}, or a frozen set (Section~\ref{round:input}); a missing disk produces bad centers nearby, so it need not be listed
separately. As in the rest of the paper, a \textbf{center} is the center of a disk, and we often identify a disk with its center. We also speak of the center of an enclosure, a point of the plane defined
in Section~\ref{sel:procedure}, and of the center $v\in I$ of a replaced region, which
we identify with the new disk at the lattice origin of its enclosure; thus $I$
is a set of disks of the new configuration. Moreover, we write $[u,v]$ for the closed annulus of radii $u$ and $v$ about the center under discussion; whether lattice or physical radii are meant will
always be stated. On a torus, we work in the periodic extension to the plane and take the periods
large compared with the radii of the rounds being considered.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,rounded corners=2pt,text width=11.2cm,inner sep=4pt,font=\small,anchor=north},
  lab/.style={font=\scriptsize,anchor=west,text width=2.6cm}]
\node[box] (a) at (0,0)     {Configuration before the round, with the density left by the earlier rounds: fugacity, constraints, factors and frozen sets.};
\node[box] (b) at ([yshift=-5mm]a.south) {Enclosures: a starting disk and a coordinate system give an annulus $[r,R]$ that is clean and encloses a defect. Enclosures of the same defects form a class.};
\node[box] (c) at ([yshift=-5mm]b.south) {Select one enclosure per class at random; erase it if the displacements in a band pass the tests, except for a small built-in survival probability.};
\node[box] (d) at ([yshift=-5mm]c.south) {Refill each erased interior with one disk per lattice site, at random positions. Result: the configuration after the round.};
\node[box] (e) at ([yshift=-5mm]d.south) {Reverse: the new density contains a polymer sum over the replaced regions; the polymers are small if a single replacement obeys a Peierls bound.};
\node[box] (f) at ([yshift=-5mm]e.south) {Cluster expansion: the logarithm of the polymer sum is a sum of small local terms.};
\node[box] (g) at ([yshift=-5mm]f.south) {Single-site terms become local factors; multi-site terms become probabilities of new frozen sets. This is the density for the next round.};
\foreach \u/\v in {a/b,b/c,c/d,d/e,e/f,f/g} \draw[->,>=stealth] (\u.south) -- (\v.north);
\node[lab] at ([xshift=2mm]a.east) {input};
\node[lab] at ([xshift=2mm]b.east) {Section~\ref{sel:procedure}};
\node[lab] at ([xshift=2mm]c.east) {Sections~\ref{a:X2} and~\ref{ann:tests}};
\node[lab] at ([xshift=2mm]d.east) {Sections~\ref{sel:procedure} and~\ref{a:C3}};
\node[lab] at ([xshift=2mm]e.east) {Sections~\ref{a:C3}--\ref{sec:sumconn}};
\node[lab] at ([xshift=2mm]f.east) {Sections~\ref{sec:derivs} and~\ref{sec:cluster}};
\node[lab] at ([xshift=2mm]g.east) {Section~\ref{a:S3}, Lemma~\ref{lem:prefix}};
\end{tikzpicture}
\caption{The steps of one round.}\label{fig:round}
\end{figure}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.9cm,y=0.55cm,font=\scriptsize,every node/.style={fill=white,inner sep=1.2pt}]
\foreach \k/\t in {0/{0},1/{r},2/{s/80},3/{s/40},4/{s/20},5/{s},6/{4.8s},7/{5.4s},8/{5.5s},9/{8s},10/{12s},11/{80s},12/{88s},13/{200s},14/{0.1R},15/{R/2},16/{R}}{
  \draw[densely dotted,gray] (\k,0.4) -- (\k,-10.6);
  \node[anchor=south] at (\k,0.4) {$\t$};}
\draw[->,>=stealth] (0,0.4) -- (16.7,0.4);
\draw[line width=3.2pt] (0,-0.4) -- (1,-0.4);  \node[anchor=west] at (1.1,-0.4) {enclosed defects (within $1.05r$ of the center)};
\draw[line width=3.2pt,gray] (1,-1.4) -- (16,-1.4);
\node[anchor=south] at (11.5,-1.3) {annulus: fully occupied, no frozen sets (through $R/2$ in Section~\ref{a:T2})};
\draw[line width=3.2pt] (0,-2.6) -- (11,-2.6);  \node[anchor=west] at (11.1,-2.6) {replaced disk};
\draw[line width=3.2pt] (0,-3.6) -- (13,-3.6);  \node[anchor=west] at (13.1,-3.6) {changes confined};
\draw[line width=3.2pt] (4,-4.8) -- (12,-4.8);  \node[anchor=west] at (12.1,-4.8) {test band $D$, auxiliary};
\draw[line width=3.2pt] (4,-5.8) -- (8,-5.8);   \node[anchor=west] at (8.1,-5.8) {test band $D$, physical; contains all $\mathcal Q_l$};
\draw[line width=3.2pt] (3,-6.8) -- (9,-6.8);   \node[anchor=west] at (9.1,-6.8) {$D_{\rm ins}$: observed (physical)};
\draw[line width=3.2pt] (2,-7.8) -- (10,-7.8);  \node[anchor=west] at (10.1,-7.8) {$D_{\rm det}$: determining (physical)};
\draw[line width=3.2pt] (6,-8.8) -- (7,-8.8);   \node[anchor=west] at (7.1,-8.8) {interpolation (Lemma~\ref{ann:success})};
\fill (14,-9.9) circle (3.5pt); \node[anchor=west] at (14.15,-9.9) {starting disk};
\end{tikzpicture}
\caption{Radii used in one round, for an enclosure centered at the origin.
The horizontal axis is not to scale: only the order matters, and successive
frozen radii differ by large factors. Since $r$ is much larger than every
fixed length, the gaps between consecutive bands are very large in absolute terms.}\label{fig:radii}
\end{figure}

\subsection{Regions for replacement}\label{sel:procedure}

We first describe how enclosures are found: starting from a disk, we read off lattice coordinates around a candidate center and check that the surrounding annulus is a perfect piece of crystal. To begin, fix once and for all a lattice site $x_0\in\Lambda$ with $.099R\le|x_0|\le.101R$.
Next, we take any disk satisfying the neighborhood condition and call it the \textbf{starting disk}. By definition, the neighborhood condition gives lattice coordinates near it, determined up to the twelve lattice symmetries $\cP$ (Section~\ref{a:G2});
choosing one of these twelve coordinate systems fixes them, and we translate them
so that the starting disk receives the coordinate $x_0$. The resulting pair (starting disk, coordinate system) is a \textbf{candidate}. It determines the annulus $[r,R]$
about the lattice origin of these coordinates (Figure~\ref{fig:enclosure}).

Note that the candidate is anchored at a disk at distance about $R/10$ from the
center, rather than at the center itself, because the center may be vacant or
may be a defect. Moreover, $x_0$ lies well inside the annulus, since $r=10^{-11}R/4$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.05]
\fill[black!8] (0,0) circle (1.05);
\fill[white] (0,0) circle (0.62);
\foreach \i in {-15,...,15}{\foreach \j in {-15,...,15}{%
  \pgfmathsetmacro\xx{0.2*(\i+0.5*\j)}%
  \pgfmathsetmacro\yy{0.2*0.8660254*\j}%
  \pgfmathsetmacro\rr{sqrt(\xx*\xx+\yy*\yy)}%
  \ifdim\rr pt>0.42pt\relax\ifdim\rr pt<2.85pt\relax\fill (\xx,\yy) circle (0.65pt);\fi\fi}}
\foreach \p in {(0.05,0.12),(-0.18,0.05),(0.16,-0.17),(-0.06,-0.2),(0.22,0.14)} \fill \p circle (0.65pt);
\foreach \p in {(-0.1,0.18),(0.12,-0.02)} \node[red!75!black,font=\scriptsize] at \p {$\times$};
\draw (0,0) circle (0.38);
\draw (0,0) circle (2.9);
\draw[gray] (0,0) circle (0.62) (0,0) circle (1.05);
\draw[densely dashed,thick] (0,0) circle (1.4);
\fill[blue!70!black] (1.9,0.55) circle (2.2pt);
\draw[->,>=stealth] (0,0) -- (-2.05,-2.05) node[pos=0.55,fill=white,inner sep=1pt,font=\scriptsize] {$R$};
\draw[->,>=stealth] (0,0) -- (0,-0.38) node[below,fill=white,inner sep=0.6pt,font=\scriptsize] {$r$};
\node[font=\scriptsize,anchor=west] at (3.2,1.9) {annulus $[r,R]$: fully occupied, no frozen sets};
\node[font=\scriptsize,anchor=west] at (3.2,1.3) {starting disk, at lattice position $x_0$, $|x_0|\approx R/10$};
\draw[->,>=stealth,thin] (3.15,1.3) -- (2.02,0.6);
\node[font=\scriptsize,anchor=west] at (3.2,0.55) {replaced disk, radius $\approx80s$};
\draw[->,>=stealth,thin] (3.15,0.55) -- (1.42,0.25);
\node[font=\scriptsize,anchor=west] at (3.2,-0.15) {test band $D$};
\draw[->,>=stealth,thin] (3.15,-0.15) -- (0.98,0.12);
\node[font=\scriptsize,anchor=west] at (3.2,-0.85) {enclosed defects, within $1.05r$ of the center};
\draw[->,>=stealth,thin] (3.15,-0.85) -- (0.2,-0.06);
\end{tikzpicture}
\caption{Schematic of an enclosure (not to scale: in reality
$r:80s:.1R:R=1:8\cdot10^6:4\cdot10^{10}:4\cdot10^{11}$). Defects ($\times$) lie
inside the small disk; the annulus out to radius $R$ is a perfect piece of triangular lattice, with no frozen sets. The starting disk anchors the lattice coordinates.
Everything inside the dashed circle is replaced if the enclosure is erased, and
the test band lies between the gray circles.}\label{fig:enclosure}
\end{figure}

Next, we describe how the coordinates are checked, beginning at the starting disk. We first determine the annulus, using only paths that stay in it, and then check whether the coordinates extend to the whole disk. For each of these two searches, we choose a spanning tree of shortest paths from the starting site in the relevant set of lattice addresses, breaking ties by a fixed ordering of the six lattice directions; by Section~\ref{geom:charts}, its depth is $O(R)$. We continue the numbering along the tree, and we check injectivity as well as every required site, bond and change of coordinates, including those off the tree, keeping the prescribed periodic images. This suffices: by induction on the number of bonds of a path, agreement on the tree and on all other bonds is equivalent to agreement under continuation along all paths. For the annulus, we compare only paths in the annulus, so that a failure in the hole does not invalidate the annulus. The sites and bonds visited in this way are said to be \textbf{inspected}.

A search uses only the graph, never the positions directly: it reads the neighbor list at each visited site, including the answers for missing bonds. In particular, a direction leading from a good disk to a bad disk carries no bond in the graph of Section~\ref{a:G2}; its failure is read at the good endpoint, so the search need not step into a different component, and the same convention applies to an unsuccessful search. Here, the graph includes the local coordinate identifications, the good or bad status of each disk and the prescribed periodic images, and a search does not recompute it from the positions. The tests that a changed graph must pass at an actual join are separate; they are described below.

We can now say which candidates are enclosures. A candidate is an \textbf{enclosure} in the physical procedure if
\begin{enumerate}[label=(\roman*)] \item every lattice site of the annulus $[r,R]$ is occupied, consistently with
the coordinates, and no frozen set meets the annulus; and
\item the coordinates cannot be extended to a triangular lattice configuration \emph{without frozen sets} on the whole disk $|x|\le R$.
\end{enumerate}
In the auxiliary procedure, by contrast, a candidate is an enclosure if (i) holds, the
coordinates extend throughout the disk, and a frozen set is present in its interior.

Here, a frozen set is a frozen bond, a set covered by a walk, or a set $V_\beta$, as in
Section~\ref{round:input}. In the auxiliary procedure, the graph is fixed and, since the coordinates extend throughout the disk, every disk inside the circle sits at a lattice site; the only defects that an
auxiliary enclosure can enclose are therefore frozen sets.

Next, we locate the center. The rigidity estimate \eqref{geom:metric}, applied on the annulus, shows that
the inverse lattice coordinates on $[r,R]$ differ from a rigid motion by at most
$C\delta R$. Since $R/r$ is a fixed number and $\delta=(\log\log z)^{-A'}\to0$, this
is less than $.005r$ for large $z$. Accordingly, we define the physical \textbf{center} of the enclosure to be the mean physical position of the disks at the lattice sites
of $[1.4r,1.5r]$. By the symmetry of this set of sites, the center lies within
$.005r$ of the image of the lattice origin under the rigid motion. Hence:
\begin{equation}\label{eq:covered}
\begin{minipage}{0.86\linewidth}
the physical annulus $[1.05r,.96R]$ about the center is covered by the image of
the lattice annulus $[r,R]$, which is clean; in particular
it contains no defect.
\end{minipage}
\end{equation}
If the inner disk contained no defect, the inverse lattice coordinates would
extend over the whole disk, by the continuation argument of Section~\ref{geom:charts}
(the disk is simply connected; for a rhombus with free boundary, it lies in the
rhombus, by convexity). Thus, condition (ii) holds precisely when there is a
defect inside the inner disk. Finally, we call the defects in the physical disk of radius
$1.05r$ about the center the defects \textbf{enclosed} by the enclosure. By
\eqref{eq:covered}, these are the only defects within distance $.96R$ of the
center, and they form a nonempty set for every enclosure.

Next, enclosures are grouped into \textbf{classes} according to the set of defects they
enclose.

\begin{claim}\label{sel:claim}
If the centers of two enclosures are less than $.94R$ apart, then the
two enclosures enclose the same set of defects, and their centers are less than
$2.1r$ apart. Consequently, enclosures in distinct classes have centers at least
$.94R$ apart.
\end{claim}

\begin{proof}
Let $c,c'$ be the centers and let $x$ be a defect enclosed by the first
enclosure, so $|x-c|<1.05r$. Then, $|x-c'|<.94R+1.05r<.96R$. By
\eqref{eq:covered} for the second enclosure, $x$ cannot lie in the annulus
$[1.05r,.96R]$ about $c'$, so $|x-c'|<1.05r$, that is, the second enclosure also
encloses $x$. By symmetry, the two sets of enclosed defects coincide. Since
they are nonempty, choosing a common defect $x$ gives
$|c-c'|\le|c-x|+|x-c'|<2.1r$.
\end{proof}

Moreover, the classes are determined by the bond graph and the frozen sets alone. To decide whether two enclosures belong to the same class, we compare a site at lattice radius
in $[20r,21r]$ of the first enclosure with the sites at lattice radii in
$[15r,26r]$ of the second. If the enclosures are in the same class, their centers
are within $2.1r$ by the claim, so this site appears in the second enclosure at
lattice radius between $20r-2.2r$ and $21r+2.2r$. Conversely, if it appears there
with lattice radius in $[15r,26r]$, the centers are less than $48r<.94R$ apart, and the claim puts the enclosures in the same class. Accordingly, for a given enclosure, the other members of its class are listed by trying the identifications of the site in $[20r,21r]$ with the possible lattice addresses in $[15r,26r]$ and the twelve coordinate systems, following paths to their starting disks and testing these candidates, with duplicates of the same pair of starting disk and coordinate system removed. By the criterion just given, this list is exhaustive. Note that each candidate is compared once with the original member; there is no chain of comparisons with successively found candidates.

Next, we describe the replacement itself. An enclosure specifies the region to be replaced and its coordinate system. For
each class $\cA$, we select one enclosure uniformly at random, independently for
different classes. The selected enclosure is then erased or not according
to the tests of Section~\ref{ann:tests}. Note that only one enclosure per class is tried because
the enclosures of a class replace overlapping regions. This uniform choice contributes a factor $1/|\cA|$ to the reversed density \eqref{eq:AI}; it is compensated by the twelve coordinate systems, since $|\cA|\ge12$
(Proposition~\ref{prop:reverse}).

Let a selected enclosure be given; we work in its lattice coordinates.
\begin{itemize}
\item Disks at lattice sites with $|x|\ge80s$ are \textbf{retained}.
\item The retained disks at lattice sites with $80s\le|x|\le80s+r/10$ are
used to locate the physical image of the circle $|x|=\varrho$. Here, and in the inverse integral, $\varrho$ is not a lattice distance, so that no lattice site lies on the circle; moreover, $\varrho$ exceeds $80s$ by a fixed amount larger than $10(\ell_0+10)$, and $\varrho+10(\ell_0+10)<80s+r/10$. The image of the circle under affine interpolation, including every triangle needed at the circle, is determined by retained positions.
\item All disks inside this curve other than the retained disks are removed, including connected
components that are not joined to the annulus by bonds, and so are all frozen sets
inside it.
\item One unfrozen disk is placed at each lattice site with $|x|<80s$.
Their positions are drawn as described in Section~\ref{a:C3}.
\end{itemize}
Since the enclosed defects lie within $1.05r$ of the center and $80s=8\cdot10^6r$,
the replaced disk contains all of them. In the auxiliary procedure, the old configuration inside the circle already has one disk per lattice site, because the coordinates extend throughout the disk; the replacement therefore keeps the graph, draws new positions, and replaces the frozen bonds (which carried the second term $I_e(1-r_e)$ of
\eqref{eq:split}) by bonds carrying $r_e$. In the physical procedure, by contrast, the graph and the number of disks may change.

On the occupied annulus, \eqref{geom:metric} shows that the interpolation is injective and that the images of concentric circles spaced by $h$ are at distance at least $(1-C\delta)h$. The larger image surrounds the smaller one, by the rigid approximation on the full annulus for widely separated circles and by continuity for intermediate circles, and the image between two such curves is the whole region between them, by injectivity and openness. No additional center lies there, since a point in a triangle is within $2/\sqrt3+O(\delta)<2$ of a vertex. We use these assertions away from the ends of the annulus, with the triangles at each circle included; in particular, the covered annulus in \eqref{eq:covered} is unaffected by rounding the ends by a fixed amount.

In either direction, the lattice sites just indicated are retained even when they lie on the bounded side of the curve, and all remaining centers on that side are interior variables, including whole components disconnected from the annulus. For the physical integrals, we require all the old tests or all the new tests, as appropriate, on the interior and across the join, including every test at a retained site with a changed argument, together with the matching of the common layer on both sides. In the old integral, we also keep the hard constraints and the classifications in the enclosed part, where there need be no lattice coordinates. This prescription is local: intermediate circles in the common layer separate the interior from the sites beyond that layer by more than $\ell_0+4$, and no additional center can enter the covered part. Moreover, the bounded region lies in the convex hull of the retained vertices determining the curve, hence inside a convex box when working in a box; on a torus, we use a single lift. Therefore, these tests give precisely the packing and its prescribed lists after joining, except that, in the auxiliary procedure, the changed bonds carry the smooth factor $r_e$ instead of the hard-core indicator. Note that the tests at radius $80s$ for the physical positions are part of these requirements; they do not follow from the successful physical displacement test, which concerns the band up to $5.5s$.

\subsection{Tests on displacements}\label{a:X2}

This subsection sets up a geometric structure (a family of nested square
annuli, together with a set of ``shifts'') and three conditions on a
displacement field defined on it. This structure is used twice: in the
test of an enclosure, and later, when configurations are exchanged
across the strips between successive annuli. We therefore describe it at a
\textbf{general length} $R$; in this subsection only, $R$ is a free parameter and
not the outer radius of an enclosure. For the tests of an enclosure, the general length is taken
equal to $s$; the whole structure then lies in $[s/20,5.5s]$, deep inside the clean annulus $[r,R]$ of the enclosure.

Throughout, we use lattice coordinates $B_0n$, $n\in\Z^2$, and the sup norm $\supnorm n$ of
the coefficient vector. Since $\sqrt3\supnorm n\le|B_0n|\le2\sqrt3\supnorm n$, in
particular $\supnorm n\le|B_0n|\le4\supnorm n$, sup-norm radii and Euclidean radii are
comparable.

We now define the annuli. Let $c>0$ be a sufficiently small fixed constant, let $J=13\lceil\log_2R\rceil$,
and put $s_l=cR/(1+l)^2$ for $1\le l\le J$. Let
\[
 \mathcal Q_0=\{n:\ R/3\le\supnorm n\le2R/3\},
\]
and for $l\ge1$ obtain $\mathcal Q_l$ from $\mathcal Q_{l-1}$ by moving its
inner boundary inward and its outer boundary outward by $4s_l$. Thus,
$\mathcal Q_l\setminus\mathcal Q_{l-1}$ consists of two square strips of width
$4s_l$, one on each side (Figure~\ref{fig:annuli}). Since
$4\sum_ls_l<3cR$, all these annuli have sup-norm radii in $[R/4,3R/4]$ when $c$
is small.

Next, for each integer $1\le k\le\lfloor R^{.1}\rfloor$, \textbf{shift} $k$ is obtained
by adding $100k$ to all boundary radii of all the annuli $\mathcal Q_l$ and
rounding to half-integers, so that no lattice site lies on a boundary. After the shifts, all boundary radii remain in $[R/10,R]$. For the tests at length $s$, this means that every square annulus, for every shift, lies in the Euclidean annulus
$[s/20,5.5s]$.

We say that a bond \textbf{crosses} a boundary if its endpoints lie on opposite sides of it.
For a fixed $l$, boundaries of different shifts are at sup-distance at least
about $100$ from each other; for different $l$, they are at distance at least
$4s_J-100R^{.1}$, and $s_J=cR/(1+J)^2\gg R^{.1}$. Hence, the bonds crossing the boundaries of different shifts have disjoint neighborhoods of radius $40$. This radius is all that is needed later: the independent endpoint motions used in Section~\ref{ann:failure} move one endpoint per bond and affect only the bonds within distance $4$ of it.

The purpose of the shifts is that the margin condition (ii) below has to hold
for only \emph{one} shift. Its failure therefore requires a small margin at a
crossing bond for every one of about $R^{.1}$ shifts, at places with disjoint
neighborhoods, which is very unlikely.

We can now state the conditions. Fix $P_0>32$ and $p>2000+P_0$, and let $x=(x_i)$ be a displacement field, in units of
$1/\log z$ and expressed in common physical axes. We require:
\begin{enumerate}[label=(\roman*)]
\item (site bound) $|x_i|\le CR^{.04}$ at every site of the largest annulus
$\mathcal Q_J$;
\item (crossing margins) for at least one shift, every bond crossing one of
the boundaries of that shift has all of its margins (the lower margin $g_e$ and
the six upper margins $L-n_d\cdot \zeta_e$, see the paragraph after
\eqref{eq:split}) at least $cR^{-P_0}$;
\item (block averages) the inequality \eqref{eq:test} below, for every list of
blocks.
\end{enumerate}
Condition (iii) is needed because a bound at individual sites does not prevent a coherent displacement of many disks. To control averages, we divide each strip of $\mathcal Q_l\setminus\mathcal Q_{l-1}$, along the extensions of the sides of its
squares, into rectangles (four corner squares and four side rectangles), and we divide these into nearly square blocks of side comparable to $h=s_l/N_0$, where
$N_0=\lceil L^{.65}\rceil$ is the integer of Lemma~\ref{lem:scales}. For each shift, we group these blocks into $O((1+l)^4)$ lists of at most $N_0^2$ blocks. For a block $B$, let $|B|$ be its number of sites and $x_B$ the average of $x$ over
$B$. Condition (iii) then requires that on each list
\begin{equation}\label{eq:test}
 R^{-2}\sum_B|B|\,|x_B|^2\le T=\rho m_i .
\end{equation}
The threshold is tied to the required gain $m_i$ of the round, so that a failure of
\eqref{eq:test} costs at least of order $T$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1]
\fill[black!7] (-2.95,-2.95) rectangle (2.95,2.95);
\fill[white]   (-0.55,-0.55) rectangle (0.55,0.55);
\fill[black!14] (-2.75,-2.75) rectangle (2.75,2.75);
\fill[white]   (-0.75,-0.75) rectangle (0.75,0.75);
\fill[black!22] (-2.45,-2.45) rectangle (2.45,2.45);
\fill[white]   (-1.05,-1.05) rectangle (1.05,1.05);
\fill[black!32] (-2,-2) rectangle (2,2);
\fill[white]   (-1.5,-1.5) rectangle (1.5,1.5);
\foreach \a in {0.55,0.75,1.05,1.5,2,2.45,2.75,2.95} \draw (-\a,-\a) rectangle (\a,\a);
\draw[densely dashed] (-2,2) -- (-2,2.45) (2,2) -- (2,2.45);
\foreach \x in {-1.775,-1.55,-1.325,-1.1,-0.875,-0.65,-0.425,-0.2} \draw[very thin] (\x,2) -- (\x,2.45);
\draw[very thin] (-2,2.225) -- (-0.2,2.225);
\draw[dashed] (-2.15,-2.15) rectangle (2.15,2.15);
\node[font=\scriptsize,anchor=west] (q0) at (3.4,1.8) {$\mathcal Q_0$: sup radii $R/3$ to $2R/3$};
\draw[->,>=stealth,thin] (q0.west) -- (1.75,1.75);
\node[font=\scriptsize,anchor=west] (q1) at (3.4,2.55) {strip of $\mathcal Q_1\setminus\mathcal Q_0$, width $4s_1$};
\draw[->,>=stealth,thin] (q1.west) -- (2.2,2.25);
\node[font=\scriptsize,anchor=west] (bl) at (3.4,3.25) {blocks of side about $h=s_l/N_0$};
\draw[->,>=stealth,thin] (bl.west) -- (-0.5,2.35);
\node[font=\scriptsize,anchor=west] (q2) at (3.4,0.9) {inner strips of $\mathcal Q_1,\mathcal Q_2,\mathcal Q_3$};
\draw[->,>=stealth,thin] (q2.west) -- (1.2,0.9);
\node[font=\scriptsize,anchor=west] (sh) at (3.4,0.1) {a boundary moved by a shift ($+100k$)};
\draw[->,>=stealth,thin] (sh.west) -- (2.15,0.1);
\node[font=\scriptsize,anchor=west] at (3.4,-0.7) {dashed: extended sides cut strips into rectangles};
\end{tikzpicture}
\caption{The square annuli of Section~\ref{a:X2} (schematic). The widths $4s_l$
decrease like $(1+l)^{-2}$, and there are $J+1\approx13\log_2R$ annuli.}\label{fig:annuli}
\end{figure}

\subsection{Erasure probabilities}\label{ann:tests}
With enclosures and tests defined, we can say when a selected enclosure is erased. We return to the radii $r,s,R$ of the enclosure. In both procedures, the selected enclosure is erased with probability $(1-\alpha)\bar\chi$, where
$\alpha=e^{-T}$, $T=\rho m$, is a fixed number and
$\bar\chi\in[0,1]$ is defined below from the outcome of tests. Every selected
enclosure therefore survives with probability at least $\alpha$. This keeps all
survival probabilities away from zero, which is used twice: to bound the ratio
$D_I$ of survival probabilities (Section~\ref{a:C4}), and to control their
logarithmic derivatives (Section~\ref{sec:derivs}). On the other hand, $\alpha$ is
small, so a class whose tests are likely to pass still survives only with
small probability. Such small survival probabilities are what pays for the growth of the costs $m_i$ of the defects that survive a round. Note that the index $\alpha=(e,d)$ of the projections in \eqref{eq:split} plays no role in the tests and is suppressed.

In the auxiliary procedure, the test uses the current positions, on the fixed
graph. In the physical procedure, by contrast, it uses positions obtained by running the
auxiliary procedure with the physical positions as the initial configuration
(described below); the physical positions themselves are not changed by the
test. Moreover, the physical integral at a later round $j$ is itself evaluated by
running the auxiliary rounds $0,\dots,j-1$. As a result, testing on an auxiliary sample allows us to treat the physical tests of earlier rounds as observations of
that single auxiliary process, and so to integrate the outcomes of many tests
at once. In both procedures, $Q$ denotes an orthogonal matrix taking the chosen
coordinate system to physical coordinates. In the auxiliary procedure, $Q$ is given (it is the rotation at the origin of the enclosure); in the physical
procedure, it is integrated over.

Specifically, the test examines the \textbf{band}
\[
 D=[s/20,88s]\ \text{(auxiliary)},\qquad D=[s/20,5.5s]\ \text{(physical)},
\]
in lattice coordinates (Figure~\ref{fig:radii}). To measure displacements, fix a retained site $o$ just beyond radius $80s$. For the tested positions $X$, we then put
\begin{equation}\label{eq:uv}
 u_x=(\log z)\big[Q^T(X_x-X_o)-a_i(x-o)\big],\qquad v_x=u_x-\bar u_D ,
\end{equation}
where $\bar u_D$ is the average of $u$ over the sites of $D$. Thus, $u_x$ is the
scaled deviation of $X_x$ from the affine lattice $y\mapsto X_o+a_iQ(y-o)$ of
spacing $2a_i$ and orientation $Q$ passing through the retained disk at
$o$, and $v$ removes the average deviation over the band. In particular, the retained position $X_o$ cancels from $v$.

Next, we apply the conditions of Section~\ref{a:X2} at length $s$ to the field $v$, but with
thresholds stricter than in Section~\ref{a:X2}, to leave room for the smoothing and
rounding done later. Precisely, the test \textbf{fails} in each of the following cases:
\begin{enumerate}
\item (sites and blocks) $|v_x|^2>s^{.08}/2$ at some site of $D$, or the left
side of \eqref{eq:test} exceeds $T/2$ for one of the prescribed lists of blocks;
\item (margins) for \emph{every} shift, some bond crossing one of the boundaries
of the square annuli has a margin $\le2s^{-P_0}$; or, in the auxiliary procedure
only, some margin inside $D$ is $\le16\alpha$;
\item (frozen sets; physical procedure only) the auxiliary sample has a frozen set in the
observed region $D_{\rm ins}$ defined below.
\end{enumerate}
Compared with Section~\ref{a:X2}, the thresholds here are stricter: the site bound $|v_x|\le s^{.04}/\sqrt2$ is
stronger than $CR^{.04}$, the block bound $T/2$ is stronger than $T$, and the
margin bound $2s^{-P_0}$ is stronger than $cR^{-P_0}$ (with $R=s$).

For the physical test, the \textbf{observed region} is $D_{\rm ins}=[s/40,8s]$ and
the auxiliary calculation is arranged to depend only on the \textbf{determining
region} $D_{\rm det}=[s/80,12s]$; note $D\subset D_{\rm ins}\subset D_{\rm det}$.
In the test, frozen sets are examined first, and positions are examined only if the observed
region has no frozen sets.

Each physical test of round $i$ uses its own auxiliary sample, produced by running the auxiliary rounds $l=0,\dots,i-1$ with the constant orientation $Q$ on $D_{\rm det}$ and with the factors of the rounds strictly before $i$; we put $S=D_{\rm ins}$. To keep the observation local, in each of these rounds $l<i$, all draws of walks of size $k>2^{i-l}$ are forced to leave their sets unfrozen. Nothing else changes: the functions $A_l$ and $\Phi_\sigma$ computed earlier, and the normalizations of later replacements, stay as they were. Equivalently, for this observation, one may force absence only for those draws that meet the deterministic neighborhood specified below.

We now show that a physical test depends only on the initial data in its determining region $D_{\rm det}$. In proving this for round $i$, we assume the one-round formulas, with their range bounds, at every earlier round. Recall how the random choices are made. The initial bond summands are chosen at time zero, from the initial positions and the prescribed orientations. A physical index of a round $a<i$ also uses its independent coin at time zero; its whole set $D_\beta$ is used to evaluate its weight, and $V_\beta$ for its scheduled insertion. We take $D_\beta$ large enough to contain every possible query of its physical single-site integral, including a failed search; after $C_p$ is increased, a graph ball of radius $C_pR^\ar_a/2$ suffices. Where the required complete disk is missing, the bulk value $U_\beta$ is zero.

Similarly, in an auxiliary round $l$, the class choices, the erasure tests and the changes affecting a site require data and randomness only within distance $CR^\ar_l$. To make this literally true, we give each pair of a starting disk and a coordinate system an independent continuous priority, an independent uniform variable for the erasure and independent random variables for the draw of the positions; in each class, the member of minimal priority is used, together with its variables. The minimum selects a member uniformly, and different classes use disjoint variables. The law \eqref{eq:draw} is sampled in its prescribed coordinates, for example by successive one-dimensional conditional distribution functions applied to independent uniform variables, with a common choice on null sets. The draw uses the retained coordinates at the join and the earlier factors involving a new variable. No surviving frozen set lies there, and no earlier surviving restriction can reach there, since such a restriction would still be in effect or would be contained in a surviving frozen set. Thus, the only earlier terms that depend on positions and involve a new variable are the regular short factors, and all exterior factors cancel. Moreover, the admissibility tests in the new disk use the prescribed lists and the retained layer, and the old positions in an enclosed frozen set are never needed, neither for the decision nor for the new draw. Finally, in a permitted erasure, the full sets erased are contained in the changed region, so their earlier indicators can be cleared there without searching elsewhere, while the unchanged variables keep their earlier indicators.

We can now trace the observation backwards in time. For a sufficiently large fixed $C$, we put
\[
 S_l=\Big\{x:\dist(x,S)\le C\sum_{a=l}^{i-1}2^{i-a}R^\ar_a\Big\},\qquad S_i=S ,
\]
and we show, by backward induction on $l$, that the observation is determined by the data on $S_l$ at time $l$. Suppose that it is determined by the data on $S_{l+1}$ at time $l+1$. Every unsuppressed walk of round $l$ meeting $S_{l+1}$ has its root, its searches and its arguments within $C_12^{i-l}R^\ar_l$ of this set, so one can enumerate all its possible roots there and all the walks up to the stated size; the roots of longer walks need not be enumerated, since their status on the set is prescribed. The replacement step of round $l$ adds at most $C_2R^\ar_l$, and the two enlargements fit in $S_l$. The recursion stops at the initial draws when it reaches an initial contact choice or a query of $D_\beta$ or of its conversion to $V_\beta$; for $i(\beta)<i$, such a query adds at most $C(1+C_p+C_{\rm prop})R^\ar_{i-1}+O(1)$, including the determination of the position arguments of its probability. Finally,
\[
 \sum_{l<i}2^{i-l}R^\ar_l\le4R^\ar_{i-1}\qquad(B\ge4),
\]
and for $i=0$ there are only the initial bond choices. Consequently, the enlarged observation, with all these arguments, lies in $D_{\rm det}$, because of the gap between the annuli. This proves that the test uses only the initial positions, graph and rules on $D_{\rm det}$, with the orientation $Q$ there. Specifically, the test first looks for frozen sets on $D_{\rm ins}$ and, if there are none, reads the displacement and margin tests on $D$; the reference position $X_o$ cancels upon subtracting the average. In particular, one can realize the test by prescribing an outer and an inner layer of $D_{\rm det}$, away from all these queries, and using only the earlier physical factors available there; how the configuration is completed outside the queries plays no role.

Consequently, two physical configurations whose initial data agree on $D_{\rm det}$ give the same value of $p_Q$, for each $Q$, where $p_Q$ denotes the probability, over the random choices of this auxiliary procedure, that none of the three failure events occurs. When recording a translation cell, we use in addition the original retained position $X_o$, even though it cancels from the test itself. This causes no difficulty: every auxiliary displacement in round $l$ has physical size at most $CR^\ar_l$, since a changed site remains inside the retained curve, so even the total extra displacement of an anchor in a simulated copy is bounded by $C\sum_{l<i}R^\ar_l\ll s$, and the physical cell count of Lemma~\ref{ann:success}(a) holds with the same order of magnitude.

With this notation, the erasure factor of a physical enclosure is
\[
 \bar\chi=\min\Big(1,\ \pi (\log z)s\int p_Q\,dQ\Big),\qquad G_v=1,
\]
where $Q$ is uniformly distributed on the component of $O(2)$ prescribed by the coordinate system. Note that an arc of length $2/(s\log z)$ has normalized measure $1/(\pi s\log z)$, so
$\pi (\log z)s\int p_Q\,dQ$ is at least the average of $p_Q$ over any such arc.
Consequently, $1-\bar\chi$ is at most the average failure probability $1-p_Q$
over any arc of length $2/(s\log z)$. Thus, although the correct orientation is not
known in advance, the enclosure is erased with probability close to $1-\alpha$
as soon as the test is likely to pass for all rotations in \emph{some} short
arc. Moreover, the length of the arc matches the precision of the tests: rotating by an angle of
order $1/(s\log z)$ moves the disks at distance of order $s$ by order $1/\log z$, that
is, by order one in the scaled units of \eqref{eq:uv}. Finally, the factor $\pi s\log z$ costs only $e^{o_z(m)}$ (Lemma~\ref{ann:success}).

In the auxiliary procedure, $Q$ is the rotation at the origin of the enclosure, and the bond orientations $Q_e$ follow the midpoint convention stated after \eqref{eq:split}. In both procedures, an enclosure that would act where it is not allowed to is never erased, but it stays in its class. In a physical round, we set $\bar\chi=0$ if the regions used by the tests meet fixed sites or a replacement restriction. In an auxiliary round, the class is formed first, before any restriction is taken into account; then we set $\bar\chi=0$ unless the whole candidate disk through radius $R$, including the region to be changed, together with all the sites inspected for this candidate and the fixed width needed for its lists and its boundary tests, avoids the fixed sites and the restrictions in effect. Setting $\bar\chi=0$ in this way makes the erasure probability zero but leaves the cardinality of the class unchanged. The numerical tests and the change at the candidate use a smaller region, and, in the enlargement used to prove \eqref{eq:single}, this exclusion is kept through radius $3R/4$. Note also that the tests for this candidate are distinct from the separate checks of its competitors, which determine the cardinality of the class and are subject to their own restrictions. Finally, the hard constraints on all changed arguments are always imposed.

Apart from these exclusions, $\bar\chi$ is a \emph{smooth} function of the tested quantities, because derivatives of the activities will be needed (Section~\ref{sec:derivs}). It is built as follows.
\begin{itemize}
\item Each indicator of success in cases 1 and 2 is replaced by a smooth
function, equal to one at the thresholds above and to zero at weaker
thresholds:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
tested quantity & factor $=1$ if & factor $=0$ if\\
\midrule
$|v_x|^2$ at a site of $D$ & $\le s^{.08}/2$ & $\ge s^{.08}$\\
left side of \eqref{eq:test} for a list & $\le T/2$ & $\ge3T/4$\\
a margin of a crossing bond & $\ge2s^{-P_0}$ & $\le s^{-P_0}$\\
a margin inside $D$ & $\ge16\alpha$ & $\le12\alpha$\\
\bottomrule
\end{tabular}
\end{center}
These functions are rescaled copies of the function $\phi$ defined
before \eqref{eq:split}; in the site and block tests, they are applied to squared norms. For
instance, one may use
$\phi(2-2|v_x|^2/s^{.08})$ for the site bound and $\phi((g-12\alpha)/(4\alpha))$
for a margin $g$ inside $D$.
\item A factor requires small variation of the orientations: at each site $x$ within radius $3R/4$, it decreases from one to zero as $(\log z)|Q_x-Q|$ increases from $r^{-1000}$ to $2r^{-1000}$.
\item Factors for tests that must hold simultaneously are multiplied, and the
alternative over shifts is combined as $1-\prod_k(1-f_k)$, where $f_k$ is the
smoothed weight of success for shift $k$.
\end{itemize}
Finally, the new positions of an auxiliary replacement centered at $v$ receive
the factor
\[
 G_v=\prod_e\phi\big(4g_e/\alpha-1\big),
\]
the product running over the bonds crossing radius $80s$, that is, the bonds
joining new disks to retained ones. It equals one if all these bonds have
lower margin $g_e\ge\alpha/2$, and vanishes unless all of them have
$g_e>\alpha/4$. It keeps the margins of the bonds crossing radius $80s$ bounded below, which is needed
for the derivative bounds of Section~\ref{sec:derivs}.

The two procedures thus differ mainly in what they act on and in how their
tests are run. Specifically, the physical procedure acts on hard-disk configurations and can change the graph and the number of disks; the auxiliary procedure
acts on displacement integrals on a fixed graph. Moreover, a physical enclosure is tested on an auxiliary sample started from the physical positions, with the
rotation integrated over a component of $\mathrm O(2)$; an auxiliary enclosure
is tested on the current positions, with the rotation at the origin. Finally, the remaining differences, namely the bands, the extra failure cases, the factors
$\bar\chi$ and $G_v$, and the fate of the single-site terms, are noted where they arise.

Next, we introduce protection. A region is \textbf{protected} when subsequent replacements are forbidden from
changing the positions observed in it. This protection is used later to integrate the outcomes of tests made at different rounds. Here, we record the separation property behind it.

\begin{claim}\label{sel:claim2}
Within one procedure, consider the enclosures that survived earlier rounds whose
enclosed defects are still present, together with the enclosures erased in the
current round. For any two of them, with lengths $s$ and $s'$, the enlarged bands
$[s/160,96s]$ and $[s'/160,96s']$ about their centers are at distance at least
$c\max(s,s')$ from each other. In particular, neighborhoods of radius
$O(R^\ar_{i-1})$ of the sites of $D_{\rm ins}$ lie inside $D_{\rm det}$ and avoid
earlier protected regions and fixed sites.
\end{claim}

\begin{proof}
Two enclosures of the same round belong to distinct classes, so their centers are
at least $.94R$ apart by the claim in Section~\ref{sel:procedure}, while the enlarged
bands have radius $96s\ll R$.

Next, at unequal scales $s'<s$, we have $s'\le s/B$, since the radii grow by the factor
$B$ per round. The earlier enclosure survived, and its defects are still present, so, at
the later round, they cannot lie in the later annulus, which is clean. This remains true when the later annulus is only required to extend to
$R/2$, as in Section~\ref{a:T2}: the argument that gave \eqref{eq:covered} then shows
that the physical annulus $[1.05r,.48R]$ about the later center contains no
defect. Thus, the surviving defects lie within $1.05r$ of the later center or
farther than $.48R$ from it. Moreover, the earlier enlarged band lies within $Cs'\le Cs/B$
of these defects. In the first case, it is therefore within $1.05r+Cs/B<s/320$ of
the later center, for $B$ large; in the second, it is farther than
$.48R-Cs/B\gg96s$. Hence, in both cases, the two enlarged bands are at distance at least
$cs$.

Finally, for the last assertion, note that $R^\ar_{i-1}\ll s/80$, so the neighborhoods of
$D_{\rm ins}=[s/40,8s]$ lie in $D_{\rm det}=[s/80,12s]$; earlier observed regions
lie inside the corresponding enlarged bands, which are separated from the current
one; and fixed sites lie within a bounded number of steps of bad centers
(Section~\ref{a:G2}), which by \eqref{eq:covered} lie within $1.05r$ of the center or
farther than $.96R$ from it. For the first round, there are no earlier rounds, and the enlargement is zero.
\end{proof}

\subsection{The Minlos--Sinai ratio}\label{a:C3}

We now undo the replacements of a round, as in the single-vacancy example of the introduction. For the moment, we assume that whenever an enclosure can be erased, the
normalizing integral $Z_{0,v}$ of the new positions in \eqref{eq:draw} below is
positive, up to a null set of retained configurations; this lets us normalize
the law of the new positions. As we will see, the bound for one replacement in Section~\ref{a:T2} also gives this positivity (see the discussion after \eqref{eq:single}).

To set up notation, let $I$ be the set of centers of the replaced regions (one for each erased class). For $v\in I$, let $X_v$ and $Y_v$ be the configurations in the region
centered at $v$ before and after the replacement, where $X_v$ includes all
erased variables (positions, graph data and frozen sets). These regions are labeled by the retained starting disks of their enclosures.

Next, we account for the factorials. The density of $n$ unordered centers carries a factor $1/n!$. Distributing the disks among the regions $v\in I$ and the set of retained disks by the
multinomial formula leaves one factorial for each region and one for the
retained disks. In a new region, moreover, the disks are in bijection with the lattice sites $|x|<80s$, and summing over the assignments of disks to sites
cancels the factorial of that region. Both local integrals are specified by the retained layer, the lattice origin and the numbered starting disk. In particular, $v$ can designate the address zero even before we know whether any admissible choice of $Y_v$ exists, and the integral form of the bound of Section~\ref{a:T2}, which does not divide by $Z_{0,v}$, is required for such data as well; in the inverse map applied to an actual output, $v$ is a disk of $H$. Every factor of the density that changes
in the replacement is then assigned to the region in which the change occurs.
This gives
\begin{equation}\label{eq:common}
 \varpi(G)=\varpi_{\rm ext}\prod_{v\in I}w_{1,v}(X_v),\qquad
 \varpi(H)=\varpi_{\rm ext}\prod_{v\in I}w_{0,v}(Y_v).
\end{equation}
Here $\varpi_{\rm ext}$ collects the factors that involve neither erased nor new
variables, and $w_{1,v}$, $w_{0,v}$ collect the factors that involve the old,
respectively new, variables of the region $v$. Both $w$'s also depend on the
retained configuration near the region.

We prove the factorization \eqref{eq:common} by induction over the rounds. The issue is to decide, for each factor produced by an earlier round, whether it belongs to the exterior part $\varpi_{\rm ext}$ or to one of the local parts, and for this we need to know how far a factor can look. Accordingly, we give each earlier small factor a \textbf{possible range}: a set containing all the queries that can decide its value, including the decision that its value is one. A factor is put into $w_{1,v}$ and $w_{0,v}$ as soon as its arguments can change in the region of $v$; this includes factors rooted on the retained side, together with their support tests, and for roots on the numbered annulus we use the same enlarged range on both sides of the join. Three observations show that this allocation is consistent. First, the earlier ranges add up to less than $r/1000$, so no small factor can reach two changed regions. Second, a survival factor of an earlier round needs a defect within its range when it is evaluated; that defect is still present, so the factor is either internal to a changed region or unchanged. Third, while the restriction of a selected physical factor is in force, we check for intersection with $D_\beta$ the entire proposed change and all the sites inspected for this candidate, including the layer of fixed width needed for its lists and its boundary tests (Section~\ref{ann:tests}), as the replacement restriction of Section~\ref{round:input} requires. Hence, a permitted change misses $D_\beta$ and leaves all the arguments of $U_\beta$ untouched. After the conversion, the frozen set $V_\beta$ contains $D_\beta$, and with it all these arguments.

Next, consider an index $\beta$ of physical round $i$. Such an index cannot be integrated out in an auxiliary round $l\le i$, but it does no harm there, for one of three reasons. If it is selected and a move inspects its set, the move is forbidden; if it is selected and no move inspects its set, its weight is unchanged and cancels from the local formula; and if it is absent, its weight is one. Since every inner restoration uses strictly earlier rounds, the same conclusion holds simultaneously in all earlier formulas. In particular, adjoining later indices that are absent in a given neighborhood leaves the earlier kernels there unchanged. Moreover, a selected index whose fate is still pending needs only the answers to the local queries of the restrictions; there is no need to search for its root, which may be far away. Once the index is converted, $D_\beta\subset V_\beta$, and its entire weight is restored together with the set, whose possible diameter $(C_p+2C_{\rm prop})R^\ar_i$ is charged for the first time at a round $l\ge i+1$. Here, $D_\beta$ is a graph ball covering all the possible queries of the physical bulk term, including those that fail, and $U_\beta=0$ when the required lattice disk is missing.

Similarly, every selected earlier walk includes all the graph balls used in computing its weight, and their connected union cannot pass from the enclosed region to the outside without meeting the clean annulus; the same holds for the sets $V_\beta$ and for frozen bonds. For an erased walk, its entire weight and its sequence of indices are taken into the old integral; in enumerating the possible erased walks, a choice is stopped and excluded as soon as its required set meets the annulus, whatever the remaining length. An exterior walk keeps its indices and its weight: the first changed answer in a traversal, or in computing that weight, would lie at a changed list or its boundary layer, and even a newly available shorter route would have a first changed incidence there, which is not accessible from that walk's set. This argument applies to the earlier evaluations in chronological order, and an omitted walk needs only its constant per root. Thus, the exterior product is common and uses no test of whether the boundary condition admits an interior, and the two integrations have the same retained measure. Equation \eqref{eq:common} follows, and the measures of the simultaneous local integrations factor over the components described in Section~\ref{a:C4}.

For definiteness, a factor rooted outside the changed disk is included in the local product whenever its full possible range meets the changed disk; this applies even when the factor turns out to be one. A root that is created or removed by the replacement belongs to its own disk. For short factors whose range reaches a join, the annulus there is numbered on both sides, so this convention gives the same allocation for every admissible choice of the interior. In particular, all crossing bond factors are kept, and the tests involving an interior center and retained centers belong to the local product. Thus, the new product in \eqref{eq:common} depends on the retained data and the new variables alone, and the law \eqref{eq:draw} uses the same $Z_{0,v}$ for every old interior with those retained data.

Conditional on the retained variables, the new interiors $Y_v$, $v\in I$, are
drawn independently, with densities
\begin{equation}\label{eq:draw}
 G_v(Y)\,w_{0,v}(Y)/Z_{0,v},\qquad Z_{0,v}=\int G_v w_{0,v}\,dY .
\end{equation}
Each replacement affects $O(R^2)$ disks and leaves a triangular lattice configuration without frozen sets on the disk of radius $R/2$ about $v$. This follows from
the separation of the replaced regions and from the fact that the rigid motions
describing the old annulus and the new configuration agree to within
$O(\delta R)$ on $[160s,240s]$.

Conversely, suppose we are given the new configuration $H$, a set $I$ of proposed centers and coordinate systems $\boldsymbol a=(a_v)_{v\in I}$. At a proposed center $v\in H$, we continue the proposed coordinate system $a_v$ from $v$, at address zero, to the disk of lattice radius $R/2$. We require a single-valued numbering of a complete disk, all required bonds and lists, one disk at each address and no frozen set meeting this disk, using the data just before the new walks of the present round are drawn; in particular, the site at $x_0$ must be a retained site. We also require the same periodic images and prescribed data, and that the sites to be replaced and the prescribed inspections avoid all restrictions in force. In the auxiliary procedure, the graph is fixed, and distances are compared in any one packing realizing this graph; for a local calculation on a complete lattice disk, its lattice coordinates may be used.

Next, a pair is excluded if one proposed vertex belongs to the other's numbered disk of radius $R/4$; such a pair is joined in the graph of Section~\ref{a:C4}, and the other proposed vertices are more than $.24R$ apart, by \eqref{geom:metric} and coverage. For each remaining $v$, we retain the sites at radius at least $80s$, including those on the bounded side of the curve of Section~\ref{sel:procedure}, which uses only retained coordinates, and we record the new variables $Y_v$ at the sites of radius less than $80s$. The region inside the curve, its retained layer and all sites where the lists can change lie within $.01R$ of $v$.

To reconstruct the old configuration, we insert in place of $Y_v$, for the physical integral, an unordered configuration $X_v$ of all the other disks on the bounded side, including every component disconnected from the annulus; for the auxiliary integral, we use the prescribed sites. The inserted data include all erased lists, with their indices and times. On these data, we check the original support conditions inside and across the join, including the original neighborhood tolerance wherever the graph was determined by it. Moreover, for the individual insertion we require the old annulus through radius $R/2$, a defect in its interior and the correct retained numbering, and, for an auxiliary insertion, the full prescribed disk. A selected frozen set on the old list must be erased as a whole, whereas the surviving lists and all their arguments are preserved, and all index choices are kept, even at arguments of zero weight.

Next, we restore the $X_v$ simultaneously, producing a configuration $G$, and we check the original candidates from their retained starting disks through $R$: they must be enclosures in distinct classes and meet the specified restrictions. With the original curves, removing exactly the old data indicated by these candidates and putting back the recorded $Y_v$ must reproduce $H$ with its lists and numberings. Let $J_I=J_I(H,\boldsymbol a,X)\in\{0,1\}$ indicate that all these conditions hold. They do not test the numerical values of the erasure probabilities; in particular, a frozen set in a proposed new disk disqualifies the inverse even when its root lies outside.

Moreover, every forward replacement passes these checks. Indeed, by \eqref{geom:metric} on the common annulus $[160s,240s]$, the old center lies within $C\delta R$ of its new disk at address zero, and, by Claim~\ref{sel:claim}, no other replacement changes the disk through $R/2$. The continued coordinate system at the new disk recovers the starting disk and its coordinate system, and continuation in the other direction recovers the new disk. Conversely, the inverse checks give the forward choice, including the class actually used and all erased variables, the unsuccessful trials having been summed out. This proves the bijection for the remaining variables. It remains to check that the change of variables preserves the measures. On this joint space, it merely permutes the retained, old and new positions. At fixed distinguished regions, with $n_*$ retained disks and $n_v$ old disks in the region $v$, the number of allocations of the original names is $n!/(n_*!\prod_vn_v!)$, so we keep the factors $1/n_*!$ and $1/n_v!$, or, equivalently, sum over numberings with these weights. The regions are distinguished by their distinct retained starting disks, and each new address is specified, so assigning the new names cancels the new factorial. On the auxiliary graph, product measure is used throughout. Note that this argument includes the sums over coordinate systems; no quotient by rotations occurs.

Recall that a class $\cA$ selects $a\in\cA$ with probability $1/|\cA|$ and erases it with probability $(1-\alpha)\bar\chi_a$. It therefore survives with probability
\[
 d_\cA=1-(1-\alpha)\frac1{|\cA|}\sum_{a\in\cA}\bar\chi_a\ \ \ge\alpha .
\]
For a configuration $K$ write $\cL(K)=\prod_\cA d_\cA(K)$, the product over all
classes of $K$, and put
\[
 D_I=\frac{\prod_{\cA\ \text{surviving}}d_\cA(G)}{\cL(H)} .
\]

To derive \eqref{eq:AI}, observe that the joint density of the configuration $G$, the erased enclosures and the new
interiors $Y=(Y_v)$ produced by the forward construction is
\begin{equation}\label{eq:forward}
 \varpi(G)\prod_{\cA\ \text{surviving}}d_\cA(G)\,
 \prod_{v\in I}\frac{(1-\alpha)\bar\chi_{a_v}(G)}{|\cA_v|}\,
 \prod_{v\in I}\frac{G_v(Y_v)\,w_{0,v}(Y_v)}{Z_{0,v}} .
\end{equation}
By \eqref{eq:common}, $\varpi(G)\prod_vw_{0,v}(Y_v)=\varpi(H)\prod_vw_{1,v}(X_v)$:
as in the single-vacancy example, $w_{0,v}$ cancels between the density of $G$ and
the replacement density. Moreover, $\prod_{\text{surviving}}d_\cA(G)=\cL(H)D_I$.
Then, changing variables to $(H,I,\boldsymbol a,X)$, which on $\{J_I=1\}$ only
relabels the same variables, summing over $\boldsymbol a$ and integrating over
$X$, we find that the joint density of $(H,I)$ is $\varpi(H)\cL(H)A(I)$, where
\begin{equation}\label{eq:AI}
 A(I)=\sum_{\boldsymbol a}\int J_ID_I\prod_{v\in I}
 \left[\frac{(1-\alpha)\bar\chi_{a_v}(G)\,G_v(Y_v)\,w_{1,v}(X_v)}
 {|\cA_v|\,Z_{0,v}}\,dX_v\right].
\end{equation}
For $I=\varnothing$ we have $G=H$ and $D_\varnothing=1$, so $A(\varnothing)=1$.

Two points in this derivation deserve comment. First, we never divide: in deriving \eqref{eq:forward}--\eqref{eq:AI}, we multiply \eqref{eq:common} by the local factors of the other side, which gives the identity $\varpi(G)\prod_vw_{0,v}(Y_v)=\varpi(H)\prod_vw_{1,v}(X_v)$ already noted, and there is no division by a graph indicator or by an old weight; the displayed survival probabilities are used to evaluate the density at every argument. Second, the normalization $Z_{0,v}$ may vanish. In sampling, survival is forced when $Z_{0,v}=0$, and the corresponding reverse contribution is set to zero. In the auxiliary procedure, this never matters, since Lemma~\ref{ann:success}(b) gives positivity on the support of erasure. For a physical replacement, we first establish the integral form of the bound of Section~\ref{a:T2}, which does not divide by $Z_{0,v}$; for each fixed boundary with $Z_{0,v}=0$, it gives zero mass to the old attempts there. Multiplying by the other nonnegative factors, integrating and summing over the choices by Tonelli's theorem then shows that the two survival conventions induce the same measure. For this reason, the mass identities at round $i$ are used only once the integral inequality at round $i$ is known, and in proving the latter only the completed rounds $l<i$ are available. More explicitly, the event that some attempted erasure has zero normalization is bounded by summing over single distinguished candidates, with all other decisions summed out; for such a candidate, its factor $1/|\cA|$ is at most one, and the old integral is bounded by the left side of that integral form, with the same retained variables. This proves the null-set assertion before any simultaneous change of variables. Finally, for $Z_{0,v}>0$, the joint factor of the chosen candidate is exactly $(1-\alpha)\bar\chi_{a_v}G_vw_{0,v}/(|\cA_v|Z_{0,v})$, and summing over the other choices gives their survival factors, so the preceding bijection and product identity give \eqref{eq:AI}, with the full $D_I$.

In this representation, the quantity $A(I)$ is the analogue of the contour weight $e^{-\Psi(\Gamma)}$ in \eqref{eq:PS}: the weight of the old configurations in the replaced regions, divided by the normalization of the new ones.

\subsection{Dependence on the retained configuration}\label{a:C4}

We now show that $A(I)$ factors over the connected components of $I$ in a
suitable graph, and we bound the ratio $D_I$.

To formalize locality, the \textbf{polymer graph} on $H$ joins two vertices (disks) by an edge if they are connected by a path
of at most $C'R$ bonds, where $C'$ is a large constant. By packing, every closed
neighborhood in this graph has at most $H_*=\lceil CR^2\rceil$ vertices.

First, we show that the checks are local, that is, the outcome of the checks at one replaced center does not depend on what happens at the others. We begin with the separation checks, which we make for each center individually. Whatever subset of the other insertions has been carried out, the changes are confined to the disjoint neighborhoods of radius $.01R$ described above, and so are all the newly present defects. Consequently, no starting disk of an enclosure in any of these configurations lies in a changed neighborhood. Indeed, such a disk would need an enclosed defect at distance between $.09R$ and $.11R$ from it; however, the new defects in that neighborhood are too close to it, the other inserted defects are too far away, and the original disk through radius $R/2$ was clean. The same argument applies at each designated starting disk.

Next, we consider the inspections. Let us follow any inspection from a retained starting disk, including an inspection in the direct search for competitors. Each excursion of the inspection through an inserted region, between two retained endpoints, can be replaced by a path in the complete disk in $H$; by Section~\ref{geom:charts}, its length is at most a constant times the original length, since each old step has bounded length and the endpoints have the same positions. If the inspection ends in the region, we stop it at the retained layer and join $v$ there in $O(R)$ steps; a changed final answer is accounted for by stopping at its last retained list. Moreover, an inserted component with no connection to the layer can enter only through the integral at its own center. Consequently, if an inspection can give a different answer, we follow it to the first point of disagreement, and, in $H$, the responsible center is within $CR$ bonds of the starting disk. This reasoning applies to every subset of insertions, whether or not the final tests through radius $R$ succeed. Hence, for $C'$ large, all centers that can affect a given starting disk are pairwise adjacent in the polymer graph, and the test for the coincidence of two designated classes is local, by the direct comparison. It follows that $J_I=1$ exactly when the checks succeed separately on every component. For the converse direction, we put in all components whose individual checks succeed. Every check at a designated starting disk then sees exactly what it saw with its own component inserted, since it sees its own proposed center; moreover, the joins have disjoint neighborhoods, and the old variables at a join have the same admissibility tests. Therefore, the forward operations recover the given configuration simultaneously. Finally, a failed preliminary check of a pair of proposed centers involves only one component.

It remains to factor the ratio $D_I$ of survival probabilities. To this end, we distribute $\log D_I$ among the retained starting disks with their coordinate systems. In the numerator, a noncandidate, a failed structural search or a member of an erased class is given share zero; any other candidate of a class $\cA$ is given $\log d_\cA/|\cA|$. The same is done in the denominator, which has no erased classes. The difference of the two shares at a starting disk then involves only one component, and it is zero if that component has no affected starting disk. Summing, we obtain $\log D_I$ as the sum of the corresponding single-component logarithms. For the bound, note that all denominator classes that can contribute a decrease have centers within $O(R)$ of some $v\in I$, and distinct ones are at least $.94R$ apart, so there are at most $C_0|I|$ of them. Since the numerator shares are nonpositive and each whole denominator class contributes at most $-\log\alpha$, we obtain
\[
 D_I\le\alpha^{-C_0|I|}.
\]
Finally, on $\{J_I=1\}$, the old centers are at least $.94R$ apart, and the individual conditions through $R/2$, as well as the tests and restrictions needed through $3R/4$, are unchanged by the other insertions. Therefore, dropping the full search and the competition in the joint domain gives the product enlargement of Section~\ref{a:T2}. In particular, the restoration variables for distinct components of $I$ have product measure, and every remaining factor uses a single component, so $A(I)$ is the product of the corresponding activities; if a preliminary condition fails, the resulting zero occurs in the component containing the failed condition.

\subsection{One replacement}\label{a:T2}

By Section~\ref{a:C4}, to bound $A(I)$ it suffices to bound the contribution of each center separately. For this purpose, we enlarge the domain of the old configurations at a single center $v$ to a domain $\mathcal D_v$ that no longer refers to the other centers. The domain $\mathcal D_v$ retains the defect, the old boundary requirements, the matching layer, the clean annulus through radius $R/2$ and all numerical tests; in an auxiliary calculation, it also keeps the prescribed graph, the orientation test and the exclusion of restrictions through radius $3R/4$. On the other hand, it discards the comparison with other candidates. This enlargement is legitimate for three reasons: in the auxiliary upper bound, the numerical test with the shorter exclusion majorizes the actual test; in the physical calculation, the whole determining region ends at $12s$; and the stronger separation on $\{J_I=1\}$ puts the other changed disks outside these requirements (the radius $R$ in the search defining $J_I$ and the weakened radius $R/2$ in $\mathcal D_v$ are used at distinct steps). Since $J_I=1$ implies $X_v\in\mathcal D_v$ for every $v\in I$, it suffices to prove, for fixed $H$ and $a_v$,
\begin{equation}\label{eq:single}
 \frac{G_v(Y_v)}{Z_{0,v}}\int_{\mathcal D_v}(1-\alpha)\bar\chi_{a_v}(X)\,w_{1,v}(X)\,dX
 \le e^{-.90\gamma m}.
\end{equation}

Heuristically, \eqref{eq:single} is a Peierls condition: the old configurations
in the region, which contain a defect and pass the tests, have total weight
smaller by the factor $e^{-.90\gamma m}$ than the normalization of the
defect-free configurations that replace them. Its proof occupies
Sections~\ref{sec:displacements}--\ref{sec:closure}.

In fact, we prove the following stronger \textbf{integral form} of \eqref{eq:single}, which does not divide by $Z_{0,v}$:
\[
 \int_{\mathcal D_v}(1-\alpha)\bar\chi_{a_v}(X)\,w_{1,v}(X)\,dX\le e^{-.90\gamma m}Z_{0,v}
\]
for every retained configuration, independently of $Y_v$. Since $0\le G_v\le1$, it implies \eqref{eq:single} when $Z_{0,v}>0$. If $Z_{0,v}=0$, the integral vanishes as well; by Tonelli's theorem applied to \eqref{eq:common}, we may then let the enclosure survive and set the ratio equal to zero, which justifies the positivity assumption of Section~\ref{a:C3}. From now on, we assume the integral form at the current round. When it is proved at round $j$, in Section~\ref{sec:closure}, the consequences derived below are used only for rounds $i<j$.

In the proof of the integral form, the integral is split, for each fixed rotation $Q$, according to the first
successful shift and a rounded translation. The next lemma records the geometric
facts that make this decomposition useful.

\begin{lemma}\label{ann:success}
Let a selected enclosure be erased (for a smoothed test: let the tested
positions lie in the support of its weight). Fix the rotation $Q_0=Q$ and the
first shift whose test succeeds (has positive weight). Let $u_0$ be the point of
the mesh $s^{-1}\Z^2$ nearest to $\bar u_D$, and let
\[
 P_{\rm aff}(x)=X_o+Q\big[a_i(x-o)+u_0/\log z\big]
\]
be the corresponding affine lattice. Then:
\begin{enumerate}[label=(\alph*)]
\item the scaled displacement of the tested positions from $P_{\rm aff}$
satisfies the conditions of Section~\ref{a:X2} at length $s$, for the chosen shift;
the number of possible translation cells $u_0$ is at most $C(Ls^2)^2$ in the
auxiliary procedure and $C(s^2\log z)^2$ in the physical procedure, and the logarithm
of this number is $o_z(m_i)$, even after adding $\log(\pi s\log z)$ in the physical
case;
\item in the auxiliary procedure, the new positions have positive weight on a
product of small balls; in particular $Z_{0,v}>0$;
\item in the physical procedure, the positions used in the test can be continued
across the outer part of the annulus to an affine lattice with periodic boundary
conditions.
\end{enumerate}
\end{lemma}

\begin{proof}
We begin with (a), the affine lattice and the translation cells. By \eqref{eq:uv}, the
scaled displacement of $X_x$ from $P_{\rm aff}(x)$ is
$(\log z)Q^T(X_x-P_{\rm aff}(x))=u_x-u_0=v_x+(\bar u_D-u_0)$, which differs from $v_x$
by $O(1/s)$. This changes the site bound by a negligible amount, and it changes
the square root of the left side of \eqref{eq:test} by $O(1/s)$, which is
negligible compared with $\sqrt T$. Moreover, the margins depend only on differences of positions and are unchanged. Since the thresholds of Section~\ref{ann:tests} (or the
zeros of the smoothed factors) are stricter than those of Section~\ref{a:X2}, the
conditions of Section~\ref{a:X2} hold.

To count the cells, note that, in the auxiliary procedure, all bonds in the band are unfrozen, since the band lies in the clean annulus of the enclosure. Each of them carries
$r_e$, so $|\zeta_e|\le2L/\sqrt3$, and the orientation factor gives $(\log z)|Q_e-Q|\le Cr^{-1000}$. The increment of $u$ along such a bond is therefore
\[
 (\log z)\big(Q^TQ_e-I\big)b+Q^TQ_e\zeta_e-s_ib=O(L).
\]
Following lattice paths of length $O(s)$ from $o$ gives $|\bar u_D|\le CLs$, and
the mesh $s^{-1}\Z^2$ has at most $C(Ls^2)^2$ points in this disk. In the physical procedure, by contrast, each increment of $u$ is $O(\log z)$, so $|\bar u_D|\le Cs\log z$ and
there are at most $C(s^2\log z)^2$ cells. By \eqref{eq:numeric},
$\log(Ls^2)=o_z(m_i)$; for physical rounds ($i\ge H$), the last assertion of
Lemma~\ref{lem:scales} also gives $\log(s\log z)=o_z(m_i)$. (In early auxiliary rounds, $\log\log z$ is \emph{not} $o_z(m_i)$, since $m_0=L^{1.7}$; this is why the auxiliary count must avoid~$\log z$.)

Part (b) is proved by interpolation.\label{sel:feasible} Note that the old configuration cannot simply be reused for the new positions: near the enclosed frozen sets, its margins may be arbitrarily small,
and frozen bonds may even violate the constraints carried by unfrozen bonds. The affine lattice, on the other hand, has margins of order one, and the old configuration has margins at
least $12\alpha$ on the band. We therefore join the two across an annulus inside
the band. Specifically, on the annulus $[4.8s,5.4s]$, we interpolate between the tested positions and
$P_{\rm aff}$, putting $X^\theta_x=(1-\theta_x)X_x+\theta_xP_{\rm aff}(x)$. Here, in the auxiliary procedure, the fraction $\theta$ is a function of the radius such that $\log(\theta+\alpha)$ is linear in the radius, with $\theta$ increasing from $0$ to $1$ inward; the physical procedure uses the different interpolation described in (c). Outside the
annulus, we use the tested positions on the side where $\theta=0$ and
$P_{\rm aff}$ on the side where $\theta=1$. In the auxiliary procedure, this gives a candidate for the new positions: $P_{\rm aff}$ inside radius $4.8s$, the old
positions between $5.4s$ and the circle of radius $80s$.

For a bond $(x,y)$, let $\theta_*=\min(\theta_x,\theta_y)$. A direct computation gives
\[
 X^\theta_y-X^\theta_x=(1-\theta_*)(X_y-X_x)+\theta_*\big(P_{\rm aff}(y)-P_{\rm aff}(x)\big)+E,
 \quad |E|\le|\theta_x-\theta_y|\max_{p\in\{x,y\}}|X_p-P_{\rm aff}(p)| .
\]
By (a) and the site bound, $(\log z)|X_p-P_{\rm aff}(p)|\le Cs^{.04}$. Since
$\log(\theta+\alpha)$ changes by at most $\log((1+\alpha)/\alpha)\le T+1$ over an
interval of length $.6s$, we have $|\theta_x-\theta_y|\le C(1+T)(\theta_*+\alpha)/s$
for neighbors. Hence, in scaled increments,
\[
 (\log z)|E|\le Cs^{-.96}(1+T)(\theta_*+\alpha),
\]
which is $o(\theta_*+\alpha)$ because $T=\rho m\le Cs^{.005}$ by
\eqref{eq:numeric}. Consequently, the increments remain $Qb+O(L/\log z)$, which preserves the neighbor lists and keeps the separation at least $2-CL/\log z$. 

In the auxiliary procedure, on the closed support of erasure, every margin in $D$ is at least $12\alpha$, while the margins of the affine lattice are at least a constant $c$: its bond increments are $\zeta_e=s_ib+O(r^{-1000})$, by the bound on the variation of the orientations, and $s_i$ is close to one. Since margins are affine in $\zeta_e$, the interpolated configuration has margins at least
\[
 12\alpha(1-\theta_*)+c\theta_*-o(\theta_*+\alpha)>4\alpha .
\]
The bonds crossing radius $80s$ lie where $\theta=0$ and keep their old margins, which are at least $12\alpha\ge\alpha/2$, so $G_v=1$ there.

It remains to check that the new positions also satisfy the original lists and the original tolerance $\delta$, so that they are admissible. For an auxiliary replacement with positive erasure weight, we have more information. In the new disk, all bonds with a changed endpoint carry $r_e$, and the same holds in the retained layer up to radius $88s$, by the absence of frozen sets and the test excluding fixed sites there. In common coordinates, the orientation test and \eqref{eq:split} therefore give
\[
 |D_eX-Qb|\le C(L+r^{-1000})/\log z=o(\delta),
\]
and this holds also on the old side throughout the band $D$, and for the closed upper bounds. Each relative position in a list of the new disk, or in a list crossing the join on either side, is obtained along at most $C(\ell_0)$ steps in the region of this estimate, so its error is less than $\delta/2$ for large $z$. Hence, the fixed positive gap at radius $\ell_0$ preserves the lists, and the lower margins give exclusion. In the old interior, on the other hand, there is no such estimate (a frozen bond there gives no small-increment estimate), and we impose all the listed tests with tolerance $\delta$, including their signs, together with all hard constraints. Altogether, these conditions imply (H) on every triangle, so Lemma~\ref{tl:lem-preserve} applies. Since no bad site, fixed coordinate, periodic image or prescribed incidence changes under an auxiliary replacement, this proves the original lists and tolerance for every new position of positive weight in the draw, including the open set used next. (The physical test ends at $5.5s$ and gives no such estimate near $80s$; in the physical procedure, the actual graph indicators are therefore retained in $w_{0,v}$.) Consequently, each new position can vary in a small cube without any margin falling below $2\alpha$ and with $G_v=1$, which proves (b).

For (c), we consider the auxiliary positions used in the test. There are no frozen sets in $D_{\rm ins}$ (otherwise case 3 applies), so every bond there carries $r_e$, and following paths in the bond graph in $D_{\rm ins}$ gives
$|X-P_{\rm aff}|\le CsL/\log z$. By \eqref{geom:metric}, the center of the enclosure is
within $C\delta R$ of $P_{\rm aff}(0)$. This places the enclosed bad centers, fixed
sites, covering centers and earlier tests within
$1.05r+O(\delta R+R/B)<s/160$ of $P_{\rm aff}(0)$. Finally, we continue the configuration by a physical interpolation; the interpolation of (b) cannot be used, since the physical test has no lower bound $12\alpha$ throughout its band. We use the shift that passes the unsmoothed crossing test and leave the configuration unchanged through the outer boundary of $\mathcal Q_J$ of that shift. Immediately outside this boundary, we put $\theta_0=s^{-P_0-1}$ and take the fraction of $P_{\rm aff}$ equal to $\theta_0$ up to radius $4.8s$; between $4.8s$ and $5.4s$, we interpolate $\log\theta$ linearly from $\log\theta_0$ to zero; and we use $P_{\rm aff}$ farther out. The square boundary and this strip lie, with room to spare, in $D$. All bonds used for the change carry the unfrozen summand and have the same orientation $Q$ in these coordinates, and the affine lower and upper margins are bounded below by a fixed positive constant. At the first jump, every crossing margin is at least $2s^{-P_0}$ before the change, and its change is at most $C\theta_0s^{.04}=o(s^{-P_0})$. In the region of constant fraction, the margins are convex combinations. In the final transition, for a bond whose endpoint fractions have minimum $\theta_*$, the scaled error from the unequal fractions is at most $C\theta_*s^{-.96}\log s=o(\theta_*)$, while the affine contribution alone gives at least $c\theta_*$ on such a bond. This proves the strict positivity of the margins throughout the changed part. The increments there are $Qb+O(L/\log z)$, so the original lists and tolerance follow as in (b), and the inner graph is unchanged. We then continue the resulting configuration periodically, with periods $a_iQn\Lambda$ for a large integer $n\asymp s$; the prescribed affine extension gives the periodic continuation and the admissible reference for the orientation construction. If there
are no bad centers, the inverse lattice coordinates agree with $P_{\rm aff}^{-1}$
throughout the connected affine exterior, and the graph is the complete lattice
torus $\Lambda/n\Lambda$.
\end{proof}

\subsection{The sum over connected sets}\label{sec:sumconn}

We can now state the analogue, for one round of replacements, of the polymer representation \eqref{eq:PS} of lattice models.

\begin{proposition}\label{prop:reverse}
Suppose that the bound \eqref{eq:single} holds for this round, and that
$C_0\rho\le.005\gamma$, with $C_0$ from Section~\ref{a:C4}. Then,
$A(I)\le e^{-.895\gamma m|I|}$. Moreover, the analogue of \eqref{eq:PS} is
\begin{equation}\label{eq:gas}
 Z=\int\varpi(G)\,dG
 =\int\varpi(H)\cL(H)\sum_{\mathcal F}\prod_{S\in\mathcal F}A(S)\,dH ,
\end{equation}
where the sum is over families $\mathcal F$ of disjoint connected sets of the
polymer graph with no edges between distinct sets (including the empty family).
\end{proposition}

Thus, the partition function before the round is an integral, over the
configuration after the round, of a gas of polymers, the connected sets of
replaced centers, each of which is exponentially unlikely in its size. The
only difference from \eqref{eq:PS} is that the activities $A(S)$ depend on
the configuration $H$ after the round, so the polymer sum stays inside the
integral.

\begin{proof}
Each class has at least twelve members: the twelve lattice symmetries fixing the
center map an enclosure to twelve enclosures with distinct pairs (starting disk, coordinate system), the same annulus and hence the same enclosed
defects. Moreover, for a fixed center $v$, there are twelve coordinate systems $a_v$, and
$1/|\cA_v|\le1/12$ whatever the restored configuration, so the sum over $a_v$ in
\eqref{eq:AI} costs at most a factor one. Next, in \eqref{eq:AI}, we bound $D_I\le\alpha^{-C_0|I|}$ (Section~\ref{a:C4}), replace $J_I$ by the product of the indicators of
$X_v\in\mathcal D_v$, and apply \eqref{eq:single} at each $v$. This gives
\[
 A(I)\le\alpha^{-C_0|I|}e^{-.90\gamma m|I|}=e^{(C_0\rho-.90\gamma)m|I|}
 \le e^{-.895\gamma m|I|}.
\]
For \eqref{eq:gas}, recall from Section~\ref{a:C3} that the joint density of $(H,I)$ is
$\varpi(H)\cL(H)A(I)$, and that the forward construction preserves total mass.
By Section~\ref{a:C4}, $A(I)=\prod_SA(S)$ over the connected components $S$ of $I$.
Finally, grouping the sets $I$ by their components, and using $A(\varnothing)=1$, gives
$\sum_IA(I)=\sum_{\mathcal F}\prod_{S\in\mathcal F}A(S)$.
\end{proof}

In comparison with \eqref{eq:PS}, the polymers here are connected sets $S$ of replaced
centers, their activities $A(S)$ play the role of $e^{-\Psi(\Gamma)}$, two
polymers are compatible when they are disjoint and non-adjacent, and the weight
$\varpi(H)\cL(H)$, in which every class of $H$ carries its survival probability,
plays the role of the ground-state factor $e^{-e_q|\Delta|}$.

\subsection{Derivatives of the ratio}\label{sec:derivs}
Before the polymer sum can be expanded, we need bounds on the derivatives of its activities. In an auxiliary round, the activities $A(S)$ depend on the retained
configuration: on the orientations, which are parameters chosen before the
contact factors \eqref{eq:split} are expanded, and, for
single-site sets in a clean region, on the retained positions. Moreover, the cluster expansion of Section~\ref{sec:cluster} turns $A$ into interactions $W_T$ that enter the
energy of the displacement integrals, where $C^2$ bounds are required. The next lemma supplies them.

\begin{lemma}\label{lem:diff}
Consider an auxiliary round under the hypotheses of
Proposition~\ref{prop:reverse}. Assume the integral bound of Section~\ref{a:T2} for
all retained positions passing the tests, and assume $8\rho<.001\gamma$. Then, for
every connected set $I$ of size $k$,
\[
 \|\partial^\nu A(I)\|\le e^{-.885\gamma km},\qquad \nu=1,2.
\]
Here, $\partial$ denotes differentiation with respect to the rotation
coordinates $Q\exp(K/\log z)$, $K^T=-K$, of the orientations; norms are Euclidean
operator norms; and positive factors common to numerator and denominator are
canceled first. The orientation bound for general $I$ holds on the support of the given graph and selected factors, with the positive common factors canceled. For single-site sets, the bound also holds for derivatives with respect to the independent arguments and the retained positions, in units of $1/\log z$, for the term computed in a complete lattice disk of radius $CR$ without frozen sets, fixed sites or restrictions, where $C$ contains every query of Section~\ref{a:C4}; this term is used for $W[v]$ in Section~\ref{a:S3}.
\end{lemma}

\begin{proof}\label{sel:smooth}\label{sel:new}
We first consider the term computed in the complete disk. In this calculation, no class in the output has an affected starting disk, since such a class would need a defect in the complete disk. Upon restoring one old region, any affected enclosure must enclose a restored defect: the distance of its starting disk from $v$ is $O(R)$, and the only defects in this enlarged neighborhood are the restored ones, within $1.05r$ of the designated center, so Claim~\ref{sel:claim} puts the enclosure in the designated class. Thus, for this calculation, $D_{\{v\}}=1$. For all general activities, including those of a single site, the full ratio of Section~\ref{a:C4} is retained.

In this complete disk, the new positions occur, after cancellation, only through $G_v(Y)$, which we evaluate on the independent crossing increments; no actual $Y$ needs to have these increments. The retained positions enter through the old test and the two integrals, precisely through the terms reaching into the old or the ideal disk, crossing bonds included. The earlier factors in these integrals read retained sites only within $r/1000$ of radius $80s$, and no earlier survival probability, exceptional single-site correction or selected walk in these two integrals sees the join: the old defects are in the core, the new configuration has none, and the annulus is clear, so the terms crossing the join are the ordinary smooth factors. Moreover, the combinatorial count of classes involves no retained position. Consequently, the retained positions in $D$ suffice; outside $D$, only the prescribed lattice data and the orientations needed for the tests are kept.

For the complete disk, we take axes in which $Q_v=\id$, using $H_v=0$. For $x\ne v$ with $|x|\le3R/4$, we allow independent matrix arguments $H_x$, equal on actual configurations to $(\log z)(Q_v^TQ_x-\id)$. For $|H_x|<2$, we take the orthogonal polar factor of $\id+H_x/\log z$ for the relative orientation, and we multiply by smooth cutoffs equal to one for $|H_x|\le1$ and to zero near $|H_x|=2$, extending by zero. These cutoffs preserve the values at compatible arguments, since the orientation test requires $|H_x|\le2r^{-1000}$ wherever an erasure contributes. The scaled positions in the retained part $80s\le|x|\le88s$ of the band are recovered relative to $o$ along a fixed lattice spanning tree, by summing $Q_e((\log z)b+\zeta_e)$, and the $\zeta_e$ on this tree are taken as independent arguments. The recovered positions are used for every bond in the band, including those off the tree. For the crossing factor $G_v$ only, we take as independent arguments the increments $\zeta_e$ of the bonds crossing radius $80s$ in the \emph{new} configuration; the crossing increments in $Z_{0,v}$ and in the integral over the old configurations are computed from their own integrated and retained positions. We also use, on the tree arguments, a smooth cutoff equal to one for $|\zeta_e|\le2L$ and to zero for $|\zeta_e|\ge3L$. At any contributing value, these increments already satisfy $|\zeta_e|\le2L/\sqrt3$, so no value is lost, and the differentiated reconstruction costs at most a polynomial.

On the support of the numerator, all retained bonds needed near radius $80s$ satisfy $|D_eX-Qb|\le C(L+r^{-1000})/\log z$ and have margins at least $12\alpha$. To check that the local test suffices even if no global placement has been prescribed, we interpolate on the lattice disk through radius $83s$, using the complete triangles available through $84s$. The listed tests are imposed, with their chosen orientations, in the old interior, so each triangle there is within $C\delta$ in gradient of a rotation; the same follows in the band from the increments, and in the entire new disk in the denominator. The distance estimate \eqref{geom:metric} on this single disk makes the interpolation one-to-one and puts every pair at lattice distance at least $2\sqrt3$ at physical distance greater than two. Because $\ell_0$ is separated from the lattice distances, all pairs with one endpoint inside radius $80s$ have their prescribed status relative to $\ell_0$ within this disk, and no further positions enter these local tests. This proves the original tolerance for reconstructed data. Beyond the retained layer just described, the annulus searches for the bulk expression use complete lattice lists, the prescribed orientations and the absence of obstructions; they impose no requirement of a numerical extension of the reconstructed positions. In the comparison with prescribed positions, the same lists and the same tests with a changed argument are used on both sides, and moves requiring unavailable data are suppressed; the margin test out to $88s$ is still evaluated on the supplied positions. Note that these statements are pointwise, for fixed data; in \eqref{eq:fixcompare}, they compare the supports separately for each given interior.

To extend the ratio to all arguments, we use the quotient wherever the ideal integral is positive and set the term to zero where it vanishes. This extension creates no singularity at a zero of the denominator. Indeed, consider a limit of arguments that have a contributing old configuration. By the finite box bound and compactness, the limit satisfies the closed erasure bounds with some old positions on the band. Since the interpolation of Lemma~\ref{ann:success}(b) needs only the positions on the band, these positions give cubes of positive ideal weight at the limit and in a neighborhood of it, whether or not the old lists converge. Thus, the denominator is positive in a neighborhood of the closed support used in the quotient, while at all remaining points the activity vanishes locally. For general activities, we apply this argument to each of the finitely many choices of sites and coordinate systems, and separately at each of the disjoint disks. Moreover, the integral bound of Section~\ref{a:T2} applies to the reconstructed boundary as in Proposition~\ref{prop:fixcompare}, because that calculation needs only the retained lattice through radius $84s$, while the old test uses the reconstruction through $88s$. Finally, the independent crossing arguments of $G_v$ need no normalization for this bound, since $0\le G_v\le1$.

Next, we record an estimate for differentiating integrals. Throughout the proof, $P$ denotes a polynomial in $2+i+R+L+m+\log(2+\log z)$, not
necessarily the same at each occurrence; thus $\log P=o_z(m)$. Consider $0\le f\le1$ with
\begin{equation}\label{sel:flat}
 \|\partial^\nu f\|\le\Gamma^\nu f\,(1+|\log f|)^{2\nu},\qquad \nu=1,2,
\end{equation}
where the derivatives vanish at the zeros of $f$. We record four facts.
\begin{enumerate}[label=(\roman*)]
\item \emph{Products.} If $f_1,f_2$ satisfy \eqref{sel:flat} with constants
$\Gamma_1,\Gamma_2$, then $f_1f_2$ satisfies it with $\Gamma_1+\Gamma_2$. (Expand
the derivatives of the product and use $|\log f_j|\le|\log(f_1f_2)|$.)
\item \emph{Integrals.} Let $F=\int fe^h\,d\lambda$ for a fixed measure $\lambda$,
with $\int_{f>0}e^h\,d\lambda\le e^M$, $M\ge0$, and $\|\partial^\nu h\|\le\Theta^\nu$.
Then,
\[
 \|\partial^\nu F\|\le CF\big[\Gamma(1+M+|\log F|)^2+\Theta\big]^\nu .
\]
Indeed, differentiating under the integral, $\|\partial^\nu F\|$ is at most
$CF$ times the expectation of $[\Gamma(1+|\log f|)^2+\Theta]^\nu$ under the
normalized measure $fe^h\,d\lambda/F$. Under this measure,
$\P(-\log f\ge x)\le e^{-x}\int_{f>0}e^h\,d\lambda/F\le\min(1,e^{M-x}/F)$.
Integrating this tail bound then controls the moment of order $2\nu$ of
$1+|\log f|$ by $C(1+M+|\log F|)^{2\nu}$. Finally, at the zeros of $f$, both derivatives vanish.
\item \emph{Alternatives.} An expression $\sum_jf_j\prod_{l<j}(1-f_l)$, such as
$1-\prod_k(1-f_k)$, satisfies \eqref{sel:flat} with $\Gamma$ multiplied by a
polynomial factor, provided the $f_j$ and the $1-f_l$ satisfy \eqref{sel:flat}.
(Each term is a product as in (i). Moreover, the function $x(1+|\log x|)^{2\nu}$ is increasing on $(0,e^{-3}]$ and bounded on $[0,1]$, so each term is bounded by the
right side of \eqref{sel:flat} for the sum, up to a constant; the number of terms
is polynomial.)
\item \emph{The basic cutoff.} The functions $\phi$ and $1-\phi$ satisfy
\eqref{sel:flat} with $\Gamma=C$, because $\phi(x)\asymp x^2e^{-1/x}$ near zero,
with $\phi'(x)\asymp e^{-1/x}$, $\phi''(x)\asymp x^{-2}e^{-1/x}$ and
$|\log\phi(x)|\asymp1/x$, and $\phi(1-x)=1-\phi(x)$. By the chain rule, a copy
$\phi(q)$ composed with a smooth function $q$ satisfies \eqref{sel:flat} with
$\Gamma=C\max(\|\partial q\|,\|\partial^2q\|^{1/2})$; for a rescaled copy, this is
the inverse width of the transition times the size of the derivatives of the
tested quantity.
\end{enumerate}

We now apply this estimate to the factors in the integrand. For the numerator and the denominator of the ratio, we first cancel the site
constants and integrate positions relative to one retained site per disk. Next, the interior hard constraints, the neighbor lists and the erased physical factors
are invariant under translations and rotations, so we absorb them into the
measure $\lambda$. Finally, the tests across the joining regions have the local bounds
provided by the interpolation in Lemma~\ref{ann:success}.

We begin with the contact and erasure factors, including $G_v$. Apart from the contact factors $\phi(g_e/\eps)$, treated
separately below, these satisfy \eqref{sel:flat} with $\Gamma=k^CP/\alpha$. The
widths of their transitions are $4\alpha$ and $\alpha/4$ (for the margin tests and
$G_v$) or polynomial in $1/s$ and $1/r$ (for the other tests), so the inverse
widths are at most $P/\alpha$; and the derivatives of the tested quantities are at
most $P$. For derivatives in the orientations, the scaled positions
are $O((\log z)R)$ and the tree increments are bounded, but each derivative of a
rotation matrix $Q\exp(K/\log z)$ with respect to $K$ carries a factor $O(1/\log z)$, which
compensates. The contact factor $\phi(g_e/\eps)$, however, has width
$\eps=(\log z)^{-1/64}$, and $1/\eps$ is \emph{not} bounded by $P/\alpha$ in early rounds,
where $m$ is only a small power of $\log\log z$. It is handled as follows. In
\eqref{eq:split}, the derivatives vanish unless $|\zeta_e|\le CL$. There, because
$n_b\cdot Kb=0$ for skew $K$, the first and second
rotation derivatives of $g_e$ are $O(L/\log z)$ and $O(1/\log z)$; this absorbs the factor
$1/\eps$ coming from $\phi(g_e/\eps)$. Moreover, derivatives in the positions occur only at the bonds crossing radius $80s$. There, the $12\alpha$ test on $X$ and the factor $G_v$ on $Y$ give $g_e>\alpha/4$, so either $g_e\ge\eps$ and $\phi(g_e/\eps)=1$, or
$1/\eps<4/\alpha$.

Next, we treat the factors of earlier rounds. For the exponentials of
earlier rounds, the frozen sets and the ratios of survival probabilities, the bounds of that estimate hold
with $M=kP$ and $\Theta=kP/\alpha$. Moreover, the inspection paths confine the $kP$ coordinates involved to boxes of diameter $C(\log z)P$, with at most $e^{kP}$ choices of
edges and selected physical factors. Survival probabilities are at least $\alpha$, and they satisfy \eqref{sel:flat} because they are averages of failure
probabilities. Finally, for each root, the sum of $4\alpha_{|\sigma|}$ over walks and the
absolute logarithmic derivatives of the $T_\sigma$ total at most
\[
 \sum_{l<i,\ n\ge2}(CR_l)^{Cn}Ce^{-.005\gamma_\ar nm_l}\le P .
\]

It remains to bound the normalizations $Z_{0,v}$. By the interpolation in
Lemma~\ref{ann:success}, cubes of scaled radius $c\alpha$ around the constructed
configuration have all margins larger than $2\alpha$, even near the closed support
of erasure. There, $G_v=1$, and each contact factor costs $O(L/\alpha)$ in the
logarithm. Hence, $|\log Z_{0,v}|\le P\alpha^{-1}$, and part (ii) of that estimate, with
$\Gamma=P/\alpha$, $M=P$ and $|\log Z_{0,v}|\le P/\alpha$, bounds the logarithmic
derivatives of $Z_{0,v}$ by $P\alpha^{-3\nu}$. Consequently, including the $k$ denominators in $h$ gives $M=kP\alpha^{-1}$ and $\Theta=kP\alpha^{-3}$.

Together with the summability of the frozen sets, these bounds give a locally dominating integrable function, which justifies differentiating under the integral; here, the contact factors that are required to be positive are kept in $f$. It remains to check that the measure is indeed fixed, that is, that the differentiated arguments enter only through the integrand. For the numerator, the integrated positions relative to a retained origin are kept fixed in physical axes; in the general activity, the retained positions are held fixed while the prescribed orientations are varied. In the complete disk, only the smooth crossing and bulk factors and the present test can require a derivative in the retained positions, since the original support tests strictly inside and the erased physical factors do not depend on these arguments. At a test of the graph involving both sides, the closed bounds on the increments on the clean layer imply the original tolerance with room to spare, so the indicator is constant on the relevant support. The same reasoning applies to the denominator.

In using \eqref{sel:flat} for contact factors, we include \emph{both} $r_e$ and $1-r_e$, and we expand the complement by the first failed cutoff, taking the six upper ones first; the term involving the lower cutoff then carries all six upper factors. Where an upper cutoff is identically zero, the derivatives of both summands vanish, and elsewhere the six upper inequalities give $|\zeta_e|\le CL$, also on the closure. For rotation derivatives of the lower margin, skew symmetry then gives the extra factor $1/\log z$ required to absorb $1/\eps$. Derivatives in the independent position arguments of the old and the ideal integrals can affect uncanceled contact factors only at the join, where the old cutoff and the new $G_v$ give the claimed bound; if $g_e$ is below the required threshold, the product being differentiated vanishes, with vanishing derivatives also at the cutoff. Each earlier or current survival factor is a mixture of $\alpha_l$ and smooth failures, so its logarithmic derivatives are bounded by $P\alpha^{-\nu}$, by \eqref{sel:flat}, since $|\log d_\cA|\le T$.

To differentiate under the integral sign, we need a single finite measure for the entire sum over the earlier walk lists, and we construct it as follows. For a walk of size $n$ from round $l$, we charge $4\exp(-.87\gamma_\ar nm_l)$ to the measure on its presence and one to its absence, independently for the possible indices with roots in the replaced disks; the logarithm of the mass per root is bounded by the sum of the charges for presence. The quotient of $T_\sigma$ by this charge is kept in the integrand, and the sum of its absolute first and second logarithmic derivatives over any selected list is bounded by
\[
 CkP\sum_{l<i}\sum_{n\ge2}(CR_l)^{Cn}e^{-.005\gamma_\ar nm_l}\le kP,
\]
after the polynomial $P$ is increased. A physical factor selected at round $a$ can be swallowed only when $a<i$, so the logarithm of the number of possible lists of those factors is also at most $kP$. The common site constants are suppressed, and the remaining box volumes cost $kP$ in the logarithm, since the scaled diameter is $O(P\log z)$ per disk. This supplies the finite measure needed above.

Where an earlier expression requires an edge summand to be positive, that summand is retained in the integrand if it is an integrated variable; if it is a common exterior summand, we work on its positive sector. In the extended calculation, all such exterior summands needed in earlier formulas are positive at the rim near contributing arguments, by the band tests. At a zero of a retained factor of the integrand, its first two derivatives tend to zero, by \eqref{sel:flat}, while the other normalized functions and their first two derivatives have uniform bounds there, by the preceding estimates and the induction. Thus, the zero extension of the product is $C^2$, by integrating on line segments up to the first zero, first for its values and then for its first derivatives. The bounds with the fixed measure also justify differentiation under the integral, and the estimate of the denominator on the neighborhood constructed above completes the argument. Consequently, applying the estimate for differentiating integrals along lines shows that the extension of $A$ by zero is $C^2$, and
\[
 \|\partial^\nu A\|\le k^CP\alpha^{-6}A\,(1+|\log A|)^4 .
\]
By Proposition~\ref{prop:reverse}, $A\le e^{-.895\gamma km}$. Since
$x(1+|\log x|)^4$ is increasing for small $x$, and since $\alpha^{-6}=e^{6\rho m}$
with $6\rho<.001\gamma$ while $k^CP(1+\gamma km)^4=e^{o_z(km)}$, we obtain
$\|\partial^\nu A\|\le e^{-.885\gamma km}$.

Finally, we average the complete-disk formula over the twelve changes of lattice axes, transporting all arguments with them, and we use its translates at all roots. This averaging does not change the values at compatible arguments. Indeed, a change of lattice coordinates permutes the list of candidates with all their coordinate systems, as well as the choices of walk indices; the physical test uses Haar measure on the corresponding component; and the shifts in a given coordinate system and the ordering of directions in the starting coordinate system are unchanged under this relabeling. This argument applies inductively to the earlier formulas. In particular, inversion about the midpoint of two sites interchanges the ordered pairs and acts by trivial conjugation on the matrix arguments, as needed in Section~\ref{s10:proof}. The polynomial losses in differentiating the tree, the cutoffs, the averaging and the logarithm fit the passage from $.885$ to $.85$ in Section~\ref{a:S3}.
\end{proof}

\subsection{Cluster expansion}\label{sec:cluster}

The polymer sum of Proposition~\ref{prop:reverse} is now expanded. To count connected sets we encode them by walks. For each root $v$ and each coordinate system, a \textbf{walk} $\sigma$ of size
$|\sigma|=k$ is a sequence of $2(k-1)$ neighbor indices in $[1,H_*]$. Here, an index at a vertex selects one of its neighbors in the polymer graph. In the breadth-first search for these neighbors, we use the bond graph to depth $C'R$ and transport the numbering along the first path reaching each site, resolving ties by the order of the lattice directions; the vertices found are ordered by their order of discovery. The search is restarted at each vertex of the walk, with its numbering inherited at the first arrival and kept on revisits. An index beyond the list means a step staying in place. A bad disk has no neighbors in this search and carries twelve formal numberings. These rules use no positions and no random choices at a fixed graph. In particular, every sequence of indices is a walk, whatever the graph.

Conversely, every connected set $S\ni v$ with $|S|=k$ is the vertex set of some walk of size $k$ from $v$, obtained by traversing a spanning tree of $S$ depth first, using each edge twice, which takes $2(k-1)$ steps. Hence, there are at most $H_*^{2(k-1)}$ connected sets
of size $k$ containing $v$.

Next, in \eqref{eq:gas}, the families containing $v$ in one of their sets contribute at
most $\sum_{S\ni v}A(S)$ times the contribution of the families avoiding $v$; indeed, removing the set containing $v$ leaves a family that avoids $v$. Hence, the
conditional odds of $v\in I$ given $H$ are at most
\[
 \sum_{S\ni v}A(S)\le\sum_{k\ge1}H_*^{2(k-1)}e^{-.895\gamma mk}\le2e^{-.895\gamma m},
\]
since $\log H_*=O(\log R)=o_z(m)$ by \eqref{eq:numeric}.

For the cluster expansion, we use the norm
\[
 |f|_*=|f|+\|\partial f\|+\tfrac12\|\partial^2f\|,
\]
where $f$, $\partial f$ and $\partial^2f$ are evaluated at the same arguments; in
the physical procedure, the derivative terms are omitted. This norm is
submultiplicative: expanding $\partial(fg)$ and $\partial^2(fg)$ by the Leibniz
rule shows that every term of $|fg|_*$ appears in the expansion of
$|f|_*|g|_*$. By Lemma~\ref{lem:diff}, $|A(S)|_*\le3e^{-.885\gamma m|S|}$, and
therefore, since $\log H_*=o_z(m)$,
\begin{equation}\label{eq:KPsum}
 \sup_v\sum_{S\ni v}|A(S)|_*\,e^{(.88\gamma m+1)|S|}
 \le\sum_{k\ge1}3e^kH_*^{2(k-1)}e^{-.005\gamma mk}\le1/H_* .
\end{equation}

Recall that, when it converges,
\[
 \log\sum_{\mathcal F}\prod_{S\in\mathcal F}A(S)=\sum_{\mathcal X}\varphi^T(\mathcal X)\prod_{S\in\mathcal X}A(S),
\]
where $\mathcal X$ runs over \textbf{clusters}, that is, finite families of polymers, with
repetitions allowed, whose incompatibility graph is connected, and $\varphi^T(\mathcal X)$
are the Ursell coefficients. Here, two polymers are incompatible when they
intersect or are adjacent. As usual, we use the enhanced activities
$\tilde w(S)=|A(S)|_*e^{.88\gamma m|S|}$ and $a(S)=|S|$.

We first check that the Koteck\'y--Preiss criterion holds. Indeed, every polymer incompatible with $S$ contains one of the at most $H_*|S|$ vertices in or adjacent to $S$, so by
\eqref{eq:KPsum}
\[
 \sum_{S'\ \text{incompatible with}\ S}\tilde w(S')\,e^{a(S')}\le H_*|S|\cdot\frac1{H_*}=a(S).
\]

Under this criterion, the clusters containing a given polymer
$S'$ have total absolute weight
$\sum_{\mathcal X\ni S'}|\varphi^T(\mathcal X)|\prod_{S\in\mathcal X}\tilde w(S)\le\tilde w(S')e^{a(S')}$
\cite[Theorem~2.1, (2.28)]{BFP}. Summing over $S'\ni v$ and using
\eqref{eq:KPsum} once more, the clusters through a vertex $v$ have total absolute
weight at most $1/H_*$, computed with the activities $\tilde w$.

It remains to bound the terms $\Phi_S$. Since $|\cdot|_*$ is submultiplicative, the cluster expansion converges in this norm. Let $\Phi_S$ be the sum of the terms
$\varphi^T(\mathcal X)\prod_{S'\in\mathcal X}A(S')$ over the clusters whose polymers have union
equal to the connected set $S$. For such a cluster, $\sum_{S'\in\mathcal X}|S'|\ge|S|$, so replacing $|A(S')|_*$ by $\tilde w(S')$ gains at
least the factor $e^{.88\gamma m|S|}$. Taking any $v\in S$, we obtain
\[
 \log\sum_{\mathcal F}\prod_{S\in\mathcal F}A(S)=\sum_S\Phi_S,\qquad
 |\Phi_S|_*\le e^{-.88\gamma m|S|}\cdot\frac1{H_*}\le e^{-.88\gamma m|S|}.
\]

\subsection{Positive weights}\label{a:S3}

The terms $\Phi_S$ produced by the cluster expansion can have either sign. To reinterpret them as probabilities of
placing frozen sets, which later rounds will remove, we redistribute them among walks
and make them positive by a small shift of the log fugacity.

We begin with the redistribution. Let $|S|=k\ge2$. To decide whether a walk of size $k$ receives a share, we follow it, including the attempted steps with missing indices. If its set $S$ of visited vertices has cardinality different from $k$, it receives share zero. Otherwise, we compare it only with the walks from the same root and coordinate system that stay in $S$, stopping a competitor as soon as it leaves $S$, since leaving $S$ precludes equality of the visited sets. The search for the first walk thus reads only bounded searches from vertices of $S$, terminal lists included. A traversal of a spanning tree supplies at least one such walk for every connected $S$ of size $k$. Hence, giving the first walk, for each root $v\in S$ and each of the twelve coordinate systems, the share $\Phi_\sigma=\Phi_S/(12k)$, and all other walks $\Phi_\sigma=0$, distributes $\Phi_S$ exactly once: $\sum_{|S|\ge2}\Phi_S=\sum_\sigma\Phi_\sigma$.

Next, let $D_\sigma$ be the union of the closed bond balls of radius $CR$ about \emph{all} visited vertices, with $C$ large enough for the searches and for all inverse integrals used below, with room for the terminal lists. This union is determined for every walk, even for one that receives share zero. Successive vertices are within $C'R$, so the union is connected, contains its search paths, and is covered by $k$ balls of radius $(C+C')R$ about the vertices visited at the even steps $0,2,\dots,2(k-1)$, with repetitions; this is why the size index of a frozen set counts balls. The balls themselves are obtained by querying lists at distances strictly less than their integer radius, and no query of an unknown site beyond a missing bond is required. In particular, these sets are fixed by the graph, including at prescribed roots. Every root has exactly $12H_*^{2(k-1)}$ walks, every walk appears in \eqref{eq:coin} below, and the unselected contribution $e^{-2\alpha_k}$ reads no lists at all.

Moreover, every cluster contributing to $\Phi_S$ uses only the activities of subsets of $S$ and their incidences, and the preceding bounds put all these queries in $D_\sigma$ for the walks whose visited set is $S$; by absolute convergence, the same holds for the sum over repeated polymers. Note that a walk given share zero by the combinatorial assignment requires no evaluation of activities at all, whereas a walk receiving a share may still have numerical value zero. The single-site formula has the claimed range as well. Together, these facts prove the induction for the selected walks and the short factors, once the range of the physical test has been checked; that check uses only earlier auxiliary rounds. Let us also record the order in which the constants are chosen: first the constants in the one-round bounds, allowing $r/1000$ for all earlier ranges, then $C_p$ and $C_{\rm prop}$, and finally $B$. This order is consistent because a current restriction is read at the site queried, so the one-round bound does not depend on the size of $C_{\rm prop}$.

To use these terms as probabilities of frozen sets, we make the weights positive. Note that only walks of size $k\ge2$ are used from now on. Put
\begin{equation}\label{eq:coin}
 \alpha_k=e^{-.87\gamma km},\qquad T_\sigma=e^{2\alpha_k+\Phi_\sigma}-1,\qquad
 \Delta\lambda=-2\sum_{\sigma\ {\rm per\ root}}\alpha_{|\sigma|},
\end{equation}
so that $e^{\Phi_\sigma}=e^{-2\alpha_{|\sigma|}}(1+T_\sigma)$. Since
$|\Phi_\sigma|_*\le e^{-.88\gamma km}=\alpha_ke^{-.01\gamma km}$, the exponent
$2\alpha_k+\Phi_\sigma$ lies in $[\alpha_k,3\alpha_k]$, so
\[
 \alpha_k\le T_\sigma\le4\alpha_k,
\]
and the first two derivatives of $\log T_\sigma$ have norm
$O(e^{-.01\gamma km})$, hence at most $e^{-.005\gamma km}$. (The derivatives of
$\log T_\sigma$ are those of $\Phi_\sigma$ divided by quantities of order
$\alpha_k$, plus a product of two first derivatives divided by order $\alpha_k^2$.) Every sequence of indices is a walk, so each
root carries exactly $12H_*^{2(k-1)}$ walks of size $k$, and the sum defining
$\Delta\lambda$ runs over the walks of size $k\ge2$ from a fixed root. Hence,
$\Delta\lambda$ is a constant, independent of the configuration, with
$|\Delta\lambda|\le CH_*^2e^{-1.74\gamma m}$, and
$\prod_\sigma e^{-2\alpha_{|\sigma|}}=e^{M\Delta\lambda}$, where $M$ is the number
of vertices.

Next, consider the single-site terms. The only clusters with union $\{v\}$ consist of repetitions of the polymer $\{v\}$,
so $\Phi_{\{v\}}=\log(1+A(\{v\}))$. We split
\[
 \Phi_{\{v\}}=-W[v]+E[v],
\]
where $-W[v]$ is the same logarithm evaluated in the complete lattice disk of
radius $CR$ about $v$, without frozen sets, fixed sites or replacement restrictions,
computed from the configuration of $H$ in that disk. By convention, we set $W[v]=0$ when sites or bonds are missing in this disk; for physical replacements, we take empty space beyond
the disk, and, at auxiliary obstructions, we use the extension constructed in the
proof of Lemma~\ref{lem:diff}. Thus, $W[v]$ is a \textbf{bulk} term that depends only on the configuration near $v$, and $E[v]$ is a correction that vanishes unless defects or boundaries are nearby.

More precisely, for the physical term we take the complete numbered disk with the prescribed positions, check the physical lists and exclusions throughout the region needed by the calculation, and put $U_\beta=0$ if the required complete region is missing or violates the constraints; extra layers are allowed for the original tests. A disk taken from an actual configuration, which satisfies all the constraints, can be used with empty space outside the retained layers, and any failures produced at the outer edge are out of range. For the auxiliary term, we use the extension of Lemma~\ref{lem:diff}. In either case, a discrepancy from the actual value requires a defect, a boundary, a missing list or a restriction in the enlarged region; a varying prescribed orientation alone creates no discrepancy, since both calculations use the same orientation test.

For a bulk auxiliary term of round $l$, we use the ordinary physical factors of rounds $H\le a<l$ that are available on the complete disk. Appending the factors of rounds $a\ge l$ to the calculation leaves this value unchanged. Indeed, a selection at such an index is protected through the whole round $l$ and cannot occur among the selections integrated out in a restoration; in the output without frozen sets, and in each earlier inverse calculation that reaches its arguments, the unselected summand is one; and the selections retained farther out cancel. Applying the same argument in decreasing order of the earlier indices shows that the value does not depend on the number of future physical rounds supplied to the auxiliary calculation, which is needed when the older terms of the two pressures are compared in Section~\ref{sec:pressure}. At a genuine omitted boundary factor, the restrictions of Section~\ref{round:input} are kept from the insertion time on; away from these neighborhoods, the numerical computation is identical to the bulk computation. Writing $U=e^{-W}-1$, which is the
activity of $\{v\}$ in the complete disk, we have
\[
 0\le U\le e^{-.85\gamma m},\qquad |W|\le e^{-.85\gamma m},\qquad |E|\le2e^{-.85\gamma m},
\]
including the first two derivatives in the orientations (auxiliary procedure) and,
for $W$, in the positions.

The two procedures use these terms differently. In a physical round, the factor $e^{-W[v]}=1+U$ is precisely the factor $1+U_\beta$ of Section~\ref{round:input}, with
$\beta$ specifying $v$ and the round; the term $E[v]$ uses the same extension. In an auxiliary integral over displacements, by contrast, we write $W_T$ for $W[v]$, where $T$ is
the set of sites on which it depends, including the paths along which its
arguments are computed; occurrences of the same set are summed separately.

\begin{lemma}\label{lem:prefix}
Conditional on $H$, freeze each $D_\sigma$ independently with probability
$T_\sigma/(1+T_\sigma)$. Let $F$ denote the set of selected walks and $M$ the
number of vertices. The joint density of $(H,F)$ is
\[
 \varpi(H)\cL(H)\,e^{M\Delta\lambda+\sum_v(-W[v]+E[v])}\prod_{\sigma\in F}T_\sigma .
\]
Iterating this formula gives the density after several rounds, in which the factors of earlier rounds are evaluated at the final positions (Section~\ref{sec:multiround}). The bound on the odds of $v\in I$
continues to hold conditionally on $H$, $F$ and later draws.
\end{lemma}

\begin{proof}
By Section~\ref{sec:cluster} and the definitions above,
\[
 \sum_{\mathcal F}\prod_{S\in\mathcal F}A(S)=\exp\Big(\sum_v\Phi_{\{v\}}+\sum_\sigma\Phi_\sigma\Big)
 =e^{\sum_v(-W[v]+E[v])}\,e^{M\Delta\lambda}\prod_\sigma(1+T_\sigma).
\]
The product converges because $\sum_\sigma T_\sigma<\infty$, and
$\prod_\sigma(1+T_\sigma)=\sum_F\prod_{\sigma\in F}T_\sigma$, the sum running over
finite sets $F$ of walks. When this is inserted into \eqref{eq:gas}, the factor
$\prod_\sigma(1+T_\sigma)$ cancels the denominators of the independent freezing
probabilities $T_\sigma/(1+T_\sigma)$, which gives the stated density. Finally, conditional on $H$, the new frozen sets and all later draws are independent of $I$, which proves
the assertion about the odds.
\end{proof}

In summary, Lemma~\ref{lem:prefix} provides the factors described in Section~\ref{round:input} for
the next round: the survival probabilities $\cL(H)$ of the classes of $H$, the
single-site factors $e^{-W[v]+E[v]}$ (with $e^{-W[v]}=1+U_\beta$ in physical
rounds), the log-fugacity shift $\Delta\lambda$ per vertex, and the frozen sets $D_\sigma$,
$\sigma\in F$, with odds $T_\sigma$ satisfying $\alpha_k\le T_\sigma\le4\alpha_k$. With no preceding rounds, all these products are empty. Thus, to prove the bound
\eqref{eq:single} at a given radius, we may use these formulas for all smaller
radii in the same procedure. For the physical integral at index $j$, we also need
the auxiliary procedure through $j-1$.

\subsection{The density after several rounds}\label{sec:multiround}
Lemma~\ref{lem:prefix} describes one round. To compare procedures that differ only in a region, we need the density after several rounds as a function of the final data, together with the conditional law of the past. This subsection derives both.

We work in finite volume. The graph, the periodic images, the fixed positions, the orientations, the deterministic replacement restrictions and the times at which observations are protected are prescribed; in the auxiliary procedure, all of them are specified before the random choices. We use counting measure for discrete data and $(\log z)^2dX_x$ at each free site, with the factorial of Section~\ref{a:C3} for unordered centers; on a numbered lattice, the assignments of centers cancel that factorial. Prescribed positions carry no integration, and the constants of prescribed sites are treated in the same way on the two sides of every identity.

In the auxiliary procedure, the free bonds are expanded by \eqref{eq:split}, with independent choices at time zero, and each available factor $1+U_\beta$ is expanded in the same way, with unnormalized weights $1$ and $U_\beta$. For a selected factor of physical round $i$, every replacement that would inspect or change its arguments is forbidden through round $i$, the part to be erased included. At time $i+1$, after the walks of round $i$ have been drawn, the restriction is replaced by the frozen set $V_\beta$, and from then on a replacement can remove the factor only by integrating it out together with the whole set. The same order is used in defining the single-site terms, the walks and the observations, and all deterministic restrictions enter both the forward and the reverse formulas.

Let $h$ denote the positions and discrete data at time $j$: the frozen bonds, the selected walks still present with their rounds of selection, and the surviving selections of physical factors, including those still subject to a restriction. For $l<j$, let $h_l$ be obtained from $h$ as follows: keep the positions, the graph and the frozen bonds of $h$; keep precisely the surviving walks selected in rounds before $l$; and, for each surviving selected physical factor $\beta$ of round $i(\beta)$, use its restriction if $l\le i(\beta)$ and its frozen set otherwise, applying the deterministic rules in force in round $l$. Thus, $h_l$ uses the \emph{final} positions, which need not be the positions at round $l$ of any realized history. Write $F_l(h)$ for the surviving walks selected in round $l$, and $\varpi_0$ for the initial density on these data before any walk is drawn.

\begin{proposition}\label{prop:multiround}
The density at time $j$ is
\begin{equation}\label{eq:multiround}
 \varpi_j(h)=\varpi_0(h_0)\prod_{l<j}\Big\{\cL_l(h_l)\,e^{M\Delta\lambda_l}\prod_x\big[1+A_l(\{x\};h_l)\big]\prod_{\sigma\in F_l(h)}T_{l,\sigma}(h_l)\Big\},
\end{equation}
where $M$ is the number of roots of the graph on which the bracket is evaluated, $1+A_l(\{x\};\cdot)=e^{-W[x]+E[x]}$ is the single-site factor of round $l$ at $x$, and the empty product is used for $j=0$. The initial factors comprise the support of the graph, the fugacities, the hard constraints, the chosen summands of \eqref{eq:split} and the weights $U_\beta$ of the surviving selections; no probability of nonselection is left over from $1+U_\beta$, and a contact indicator already expanded in \eqref{eq:split} is counted once. For the physical rounds, \eqref{eq:multiround} uses their own graph, hard constraints, roots and walks, without expanding their single-site factors until the auxiliary calculation begins.
\end{proposition}

\begin{proof}
We use the entire density at time $l$ as $\varpi$ in \eqref{eq:forward}--\eqref{eq:gas}. For a specified set $I$ of erasures, \eqref{eq:forward} gives $\varpi(G)\prod_vw_{0,v}(Y_v)=\varpi(H)\prod_vw_{1,v}(X_v)$. Consequently, all factors of the old density that disappear are in the integrals defining $A_l(I;H)$. These integrals sum over the erased bond lists, the walks erased with their sets, and every earlier selected physical factor erased with its set, including sets created on one side of a proposed artificial boundary and subsequently erased on both sides; at this point, no artificial boundary has been imposed. The factor outside these integrals is $\varpi(H)\cL_l(H)$; in particular, the whole earlier density is evaluated at $H$. For $I=\varnothing$, the integral is one. Summing over $I$, using the expansion over connected sets, and selecting the walks as in Lemma~\ref{lem:prefix} multiplies the earlier density by the bracket in \eqref{eq:multiround}. A selection whose restriction expires at this step changes its representation deterministically, with no additional weight; reading this operation backwards undoes just that change and deletes the walks of this step. Iterating proves \eqref{eq:multiround}. The constants in the bracket come from the enumeration of all walks, including those that stay in place: an unselected walk contributes $e^{-2\alpha_k}$ and a selected one $e^{-2\alpha_k}T_{l,\sigma}$, and the product of the common factors over all walks is $e^{M\Delta\lambda_l}$. Finally, one may first sum the nonnegative integrals and then use the absolute convergence of Section~\ref{sec:cluster} for the expansion of their sum.
\end{proof}

The conditional law of the past is as follows. Let $dB_l(H;I,\mathbf a,X)$ be the integrand of \eqref{eq:AI}, including $J_ID_I$, the counting measures and the integrations, with mass one at $I=\varnothing$. Given the output of round $l$ before its new walks are drawn, the conditional distribution of the erased data is
\begin{equation}\label{eq:pastlaw}
 \frac{dB_l(H;I,\mathbf a,X)}{\sum_{I'}A_l(I';H)} .
\end{equation}
The new walks depend only on $H$, so they do not change \eqref{eq:pastlaw}. Restoring the old configuration and repeating \eqref{eq:pastlaw} on it, down to time zero, gives the conditional distribution of the past, up to the draws of unsuccessful choices, which can be included with their conditional laws. By contrast, the successive evaluations at $h_l$ in \eqref{eq:multiround} integrate the past out. In particular, an initial multiplier $b$ outside $\varpi$ becomes $\E[b\mid h]$; it can be replaced by $b(h)$ only if its arguments have been preserved, and, for $0\le b\le1$, the conditional expectation is at most one.

\subsubsection{Dependence of the densities on the retained variables}\label{sec:locality}
Formula~\eqref{eq:multiround} is used below to compare procedures that differ only in a region. For this, each factor in it must be determined by data within a fixed range. We now prove this, by induction over the rounds.

\begin{proposition}\label{prop:locality} Suppose that the coordinates and restrictions are prescribed as in Section~\ref{round:input}. At a round $l$ for which the preceding rounds are complete, a class, its survival probability and the integral for one proposed restoration, including its normalizing integral, are determined by the specified lists, local restrictions and numerical data within distance $CR_l$ of their respective starting disks or centers. In a physical test, the initial data on $D_{\mathrm{det}}$ are used. For a selected walk, the determining set is the entire $D_\sigma$. The given data at each site include its membership in the frozen union and in the restrictions at every earlier evaluation. (A list giving only the roots of the walks would not suffice, since supplying these indicators would then require a preliminary search of unbounded range.) These assertions include the data deciding that a factor is one or that an insertion is impossible. The formulas for the single-site term of Lemma~\ref{lem:diff} use the independent arguments indicated there. After the integral estimate for round $l$ has been proved, the identities of Sections~\ref{a:C3}--\ref{sec:multiround} apply through that round.

\end{proposition}

\begin{proof} At time zero, all tests on lists and all bond factors are local, so it remains to supply, at later times, the indicators of membership in frozen sets and restrictions. The finite list of selected walks at any later time supplies these indicators, by recording all sites of each set in every evaluation in which the set is present; this introduces no new summation. (In a physical test, the backward calculation of Section~\ref{ann:tests} supplies these indicators directly where they are needed.) For the induction, we record at each site the indicators of membership in the surviving frozen sets and in the restrictions in force, separately at each earlier evaluation $h_a$. A selected physical index supplies its restriction through its own round and its frozen indicator thereafter. In a reverse calculation, a set erased by the proposed restoration is absent from the corresponding new evaluations, and its old indicators are restored in their entirety. Finally, a constant for an absent choice requires no distant query.

Suppose the assertions have been proved through $l-1$. The annulus search, extension and direct comparison in Section~\ref{sel:procedure} and the argument of Section~\ref{a:C4} include all competitors and failed searches within $CR_l$. For the auxiliary test, we use the current positions in $D$, the prescribed orientations through $3R_l/4$ and the local restrictions. Moreover, whether an auxiliary class currently exists depends only on the graph and the frozen union. In the physical procedure, Section~\ref{ann:tests} gives the range of the probability by going backwards through auxiliary rounds strictly before $l$.

Next, consider the activity at one site, for which we use the inverse construction just proved. Consider two configurations whose data agree on a retained neighborhood containing the entire fixed range of the search, the possible changed starting disks and their competitors. In the two integrations, we identify the variables by their prescribed addresses or, in the physical case, by the same unordered lists in the bounded component of the same curve, and we use the same sequences of indices for the old walks, discarding them at the first forbidden encounter with the annulus. By \eqref{eq:separation} and the common-factor argument, all previous factors that meet the change then use the identified data, and the crossing constraints, the domain indicators and the measures, including the old factorials, agree. Consequently, the integrals defining the contribution of $w_1$ and the normalization $Z_0$ are identified individually, with zero integrals allowed. Together with the component argument, this gives the asserted ranges for the next single-site factor and for each walk on its full set. As for the constants, they can be chosen first for the present searches, allowing $r_l/1000$ for the previous ranges, then enlarged for the selected physical factors and their determining regions, and finally $B$ can be increased to satisfy \eqref{eq:separation}. Note that a selected physical factor cannot enter a restoration integral before its conversion to a frozen set; before that, only its local restriction is read. This completes the induction on the ranges, which uses the integral inequality only for completed rounds.

We also need all these rules to be measurable, so that conditional distributions make sense, and this holds at every stage. Indeed, the finite graph lists, paths, orderings and periodic images can be enumerated; a local fit is tested by minimizing over a compact set of orthogonal matrices; and membership inside the retained curve can be tested by a winding number. Moreover, the finite surviving subsets of the countable list of indices form a countable collection, and the integrals are Borel functions, being integrals of nonnegative Borel functions and absolutely convergent sums of these. This supplies fixed versions of all the functions involved before any conditional distribution is used.

The densities must also be specified at fixed values of the retained coordinates, and we do so as follows. In every formula, we use the integrals over the lists and positions in question, with the support indicators included. A factor that does not depend on the region of integration is assigned before the integration; if it is assigned to the outside, it is omitted from both inner expressions. In this way, we never divide by a possibly vanishing exterior density. For a vanishing new normalization, we use the convention stated after \eqref{eq:single}, keeping the displayed expression for $d_{\mathcal A}$ in the density, as justified by the integral estimate at that round; for an auxiliary replacement, Lemma~\ref{ann:success}(b) even gives positivity on the support of erasure.

For the auxiliary procedure, the support of \eqref{eq:multiround} can be read off directly. We fix the graph, the positions and a finite list of surviving choices with their times, and we check the initial support with exactly these surviving bond summands and selected physical factors, together with the deterministic rules and the admissibility of each walk index. Subject to these checks, the density before observations are imposed is positive wherever the initial factors are positive, because $d_{\mathcal A}\ge\alpha_l$, $1+A_l(\{x\})\ge1$ and every available walk has positive odds. In probabilistic terms, the specified data can be reached: one may keep the given positions throughout, decline every erasure and select exactly the specified walks in the specified rounds, with each selected physical factor becoming its prescribed frozen set at its scheduled time. Each such choice of a finite list has positive conditional probability, since $\sum_\sigma T_{l,\sigma}<\infty$ and $\prod_\sigma(1+T_{l,\sigma})^{-1}>0$. Conversely, a zero of an initial factor in this evaluation makes \eqref{eq:multiround} zero. The additional observations and restrictions of the final integral are imposed separately; in particular, a restriction at the final time on a surviving set does not exclude histories in which that set was selected and later erased.

Here and below, an equality of densities at prescribed coordinates means an equality of these functions; at a zero of a common support indicator, both products are zero. We make no claim about the uniqueness of a regular conditional probability at such data.

Finally, when the numerical data agree on the entire range just established, we identify the old coordinates by the same relabeling and use the identity on the retained coordinates, so that the supports and measures on that side of the comparison agree. At a prescribed boundary, different rules in its strip keep their own local integrals. For two different graphs separated at a common annulus, the exterior factors agree, and all conditions involving both sides remain in the corresponding inner integral; in particular, whether one interior is feasible has no bearing on whether the other is assigned integral zero. This completes the induction.
\end{proof}

\section{Joint distribution of the tests}\label{sec:obs}\label{sel:obs}
Section~\ref{sec:round} constructed one round of replacements, including the tests that decide whether an enclosure is erased. Before the resulting integrals can be estimated, the tests of the physical procedure must be brought into a form suited to the estimates of the following sections, and this section does so. Whether a physical enclosure is erased is decided by a randomized test. To
evaluate the test of an enclosure at physical round $i$, one runs a
separate copy of the auxiliary procedure through time $i$, started from
the current physical configuration, and inspects what that copy
produces in a region $D_{\rm ins}$ around the enclosure. Moreover, different enclosures use independent copies.

Consequently, the weights carried by the physical procedure contain
\emph{products} of probabilities, each taken over a different auxiliary
run: one for each earlier surviving class whose defects are still present,
and one for the erasure of the current enclosure. The estimates for
integrals over displacements, on the other hand, concern a
\emph{single} law. We therefore replace the product of separate
probabilities by one probability in a single run of the auxiliary
procedure in which all the tests are observed at once; this costs only a
factor close to one per test (Lemma~\ref{lem:observations}). However, the joint run carries the physical single-site factors of all earlier physical
rounds, and when one of them is selected in the expansion, it freezes
the positions near its site. Accordingly, Proposition~\ref{cor:descend} removes these factors one round at a time, replacing each by a frozen set and keeping its
smallness as a gain. Finally, Section~\ref{obs:boundary} records the
analogous comparison needed when an auxiliary replacement is estimated
with the sites on its boundary held fixed.

Three facts make the tests nearly independent within a single run.
First, apart from the large frozen sets produced by the cluster expansion, each
round acts only locally, within a distance comparable to its radius.
Second, large frozen sets are rare, and the probability of placing one hardly depends
on the configuration, so suppressing them, or forcing two runs to agree
on them, changes probabilities very little. Third, once they are suppressed, information travels only a short distance compared with the separation
of the tests that occur together.

Throughout this section, distances are graph distances in auxiliary
coordinates, and $R_l$ denotes the \emph{auxiliary} radius $R^\ar_l$.
Moreover, physical lengths at round $l$ are fixed multiples of $R_l$, since
$R^\pr_l=C_RC_*R^\ar_l$.

\subsection{Preliminaries}\label{obs:notation}

We recall the facts about the two procedures that are used in this
section.

Each procedure runs in rounds, and round $l$ performs all its replacements simultaneously. \textbf{Time $l$} denotes the state before round $l$, so round $l$ leads from time $l$ to time $l+1$; ``through round $i$'' means during rounds $0,\dots,i$, while a run ``through time $j$'' consists of rounds $0,\dots,j-1$. The radii satisfy $R_{l+1}=BR_l$, where $B$ is chosen large after all geometric constants, and the gains satisfy $m_{l+1}\le\tau m_l$, with $1<\tau<1.05$, and $\log R_l=o_z(m_l)$, by \eqref{eq:numeric}. Consequently, sums of polynomially weighted exponentials over later rounds are controlled by \eqref{eq:tail}.

Next, recall that a frozen set is a set of sites on which the configuration and the associated
factors are kept fixed until the whole set is enclosed by a replacement. Only then is the frozen set erased, together with its factor.
As before, there are three kinds. \begin{itemize}
\item \emph{Frozen bonds}: bonds at which the second term $I_e(1-r_e)$ of
\eqref{eq:split} was selected.
\item \emph{Frozen walk sets}: sets $D_\sigma$ produced in round $l$ by the
cluster expansion (Section~\ref{a:S3}). Here, $\sigma$ is a walk of size
$k=|\sigma|\ge2$, and $D_\sigma$ is a union of balls of radius $CR_l$
covered by $k$ such balls, so $\diam D_\sigma=O(kR_l)$. Given the
configuration, each $D_\sigma$ is frozen independently, with odds
$T_\sigma$ (probability $T_\sigma/(1+T_\sigma)$).
\item \emph{Frozen neighborhoods of physical factors}: the sets $V_\beta$ described below.
\end{itemize}

By \eqref{eq:coin}, $T_\sigma=e^{2\alpha_k+\Phi_\sigma}-1$ with
$\alpha_k=e^{-.87\gamma_bkm_l}$ and
$|\Phi_\sigma|\le e^{-.01\gamma_bkm_l}\alpha_k$. Writing
$e^x-1=x\,e^{O(x)}$ for small $x$, and noting that $\alpha_k$ is much
smaller than $e^{-.01\gamma_bkm_l}$, we get
\begin{equation}\label{obs:odds}
 \Big|\log\frac{T_\sigma}{2\alpha_k}\Big|\le C e^{-.01\gamma_bkm_l},
\end{equation}
uniformly in the configuration. Thus, the odds of a frozen walk set hardly
depend on the configuration. This is the purpose of the shift by
$2\alpha_k$ in \eqref{eq:coin}, and it is the key input to
Lemma~\ref{obs:compare}.

The cluster expansion of round $l$ also produces terms $W[v]$ and $E[v]$
attached to sites, with $|W[v]|,|E[v]|/2\le e^{-.85\gamma_bm_l}$
(Section~\ref{a:S3}). In this section, the letter $E$ refers only to these
terms.

Next, for each site and each physical round $i$, there is at most one factor
$1+U_\beta$, where $\beta$ records the site and the round. It satisfies
$0\le U_\beta\le e^{-.85\gamma_\pr m_i}$ and depends only on the
configuration on a connected set $D_\beta$ of diameter at most $C_pR_i$
(Section~\ref{round:input}). In the auxiliary procedure used at physical
time $j$, each factor of a round $i<j$ is expanded: the summand
$U_\beta$ is selected with probability $U_\beta/(1+U_\beta)$, and
otherwise the summand $1$. If $U_\beta$ is selected, then
\begin{itemize}
\item through round $i$, no auxiliary replacement may inspect $D_\beta$
(a \textbf{replacement restriction}), and
\item at time $i+1$ the $C_{\rm prop}R_i$-neighborhood $V_\beta$ of
$D_\beta$ becomes a frozen set.
\end{itemize}
We say that the factor \textbf{survives} at a given time if $U_\beta$ was
selected and $V_\beta$ has not been erased by then. Finally, fix a constant $C_V$ such that $V_\beta$, and hence $D_\beta\subset V_\beta$, lies in the
ball of radius $C_VR_i$ about the site of $\beta$, and put $C'=10C_V$.

Next, we recall the tests. A physical enclosure $v$ at physical round $i_v$ has a length $s$
(a fixed multiple of $R_{i_v}$) and two annuli about its center
(Section~\ref{ann:tests}):
\[
 D_{\rm ins}(v)=[s/40,8s]\ \subset\ D_{\rm det}(v)=[s/80,12s].
\]
Its \textbf{test procedure} is the auxiliary procedure through time
$i_v$, started from the physical configuration. It uses the physical
factors of rounds $i<i_v$ near $D_{\rm ins}(v)$ and a constant orientation $Q_v$ on $D_{\rm det}(v)$. In each round $l<i_v$, it never freezes sets $D_\sigma$ for a walk of size $|\sigma|>2^{i_v-l}$ that could
affect the observation. Then, at time $i_v$, the test fails in case~3 if a
frozen set meets $D_{\rm ins}(v)$. Otherwise, cases~1 and~2 are decided by the
positions in $D_{\rm ins}(v)$. Finally, we use two facts from Section~\ref{ann:tests}.
\begin{enumerate}[label=(\alph*)]
\item\label{obs:S1} \emph{Separation.} For any two tests that occur together
(earlier surviving enclosures whose defects are retained, and the
current one), the enlarged bands $[s/160,96s]$ are at distance at least
$c\max(s,s')$.
\item\label{obs:S2} \emph{Room inside $D_{\rm det}$.} For $B$ large, the
$C(1+C_p+C_{\rm prop})R_{i_v-1}$-neighborhood of $D_{\rm ins}(v)$ lies
inside $D_{\rm det}(v)$ and avoids earlier protected regions and fixed
sites.
\end{enumerate}
As before, a region is \textbf{protected} from time $i$ on if no replacement at a
round $\ge i$ may change the positions observed there.

\subsection{Coupling the random choices}\label{a:O1}

This subsection provides the tool used in the rest of the section: a
way to run two versions of the auxiliary procedure side by side so that
they agree away from a prescribed region, together with a bound on what
this costs.

To this end, we realize all random choices of the auxiliary procedure through
independent random variables attached to fixed indices.
\begin{itemize}
\item For each round and each pair of a starting disk and a coordinate system (Section~\ref{sel:procedure}): an independent continuous priority, all with the same distribution, and independent uniforms for the erasure and for the new positions. The variables of the member of least priority in its class are used. In two calculations that are compared below, identical variables are used at every common index, except for the changes made explicitly.
\item For each round and each walk $\sigma$: the coin that decides
whether $D_\sigma$ is frozen. It is attached to the root of $\sigma$.
\item For each free bond: the choice of the summand in the expansion of \eqref{eq:split}, made at time zero and attached to the bond. It determines the initial frozen bonds. \item For each physical factor $\beta$: a single coin, drawn at the
start and attached to the site of $\beta$, that selects the summand.
This one variable determines both the replacement restriction through
round $i$ and the frozen set $V_\beta$ at time $i+1$.
\end{itemize}
Besides these variables, a run depends on deterministic \textbf{data}:
the initial configuration and graph, the orientations used in \eqref{eq:split} (chosen before any auxiliary replacement), the physical
factors, and the rules in force,
such as the suppression of certain frozen walk sets or the protection of
observed regions. Two runs that use the same variable at every index they share are said to be \textbf{coupled by shared randomness}.

\begin{lemma}\label{obs:local}
Consider round $l$ before its frozen walk sets are drawn. Its outcome near a
site (which enclosures are erased, the new positions, and the erased
frozen sets) is determined by the following objects within graph distance
$CR_l$ of the site: the graph, the union of the frozen sets, the positions
outside the frozen sets, the replacement restrictions, the interactions
inherited from earlier rounds, and the random variables attached there.
Here, the local data include the indicators of membership of each site in the frozen sets and in the restrictions at all earlier evaluations, the current union of the frozen sets, the current restrictions, and the local data for computing the new density.  Moreover, if $B$ is large after $C_p$ and $C_{\rm prop}$, then
$\sum_{l'<l}C(1+C_p+C_{\rm prop})R_{l'}<r_l/1000$.
\end{lemma}

\begin{proof}
An enclosure of round $l$ examines an annulus of outer radius $R_l$ and
inspection paths of length $O(R_l)$. Moreover, the annulus must contain no frozen sets, and the test uses a band inside it (Section~\ref{sel:procedure},
Section~\ref{ann:tests}). Next, a replacement changes positions only within distance $O(R_l)$ of its center, and it erases everything it
encloses, including frozen sets and their factors. In particular, positions
inside frozen sets are never examined. Finally, among the frozen sets $V_\beta$, only those of physical rounds $i<l$ exist during round $l$, and their diameters are
$O(R_i)=O(R_{l-1})$. The last assertion follows from $\sum_{l'<l}R_{l'}\le2R_{l-1}=2R_l/B$ and $R_l=C_Rr_l$, and it is the range bound used in Section~\ref{a:C3}. \end{proof} Two remarks on this lemma are used later. First, to clear the indicators of an erased set, it suffices to know which sites the change clears (if the identities of the individual erased sets are needed, their indices are kept as well); since a clean annulus separates the entire erased set, the indicators inside it can be cleared without examining the set elsewhere. Second, on a permitted auxiliary replacement, the new region has only unfrozen bonds, and the new weight in \eqref{eq:draw} is computed without any old interior positions; the backward calculation of Section~\ref{ann:tests} gives the range of its random choices. This concerns the choice of the new positions only; it does not apply to the old integral in \eqref{eq:AI}, which integrates over the erased positions.

Thus, the only nonlocal ingredient is the frozen walk sets, whose sets
$D_\sigma$ can be large. The next two lemmas show that, near a given region, we may suppress the long frozen walk sets, or copy them from another
run, at a negligible cost, and that once this is done, differences
between two runs spread only a short distance.

\label{obs:longdef}
To make this precise, let $i\ge0$ and let $\cU$ be a set of sites. We say that a walk $\sigma$ drawn in round $l$ is \textbf{$(\cU,i)$-long} if
\[
 |\sigma|>2^{(i-l)_+}\qquad\text{and}\qquad D_\sigma\cap\cU\ne\varnothing .
\]
Thus, for $l\ge i$, every frozen walk set meeting $\cU$ is long, while for
$l<i$ only those of size greater than $2^{i-l}$ are. Below, $\cU$ will
always lie in a ball of radius $CR_i$, or be a union of such balls.

Such long draws are rare. The next lemma shows that suppressing them, or forcing two runs to agree on them, changes probabilities very little.

\begin{lemma}\label{obs:compare}
Let $(\cU_1,i_1),\dots,(\cU_n,i_n)$ be such that each $\cU_\nu$ lies in
a ball of radius $CR_{i_\nu}$. Call a draw \textbf{long} if it is
$(\cU_\nu,i_\nu)$-long for some $\nu$.
\begin{enumerate}[label=(\roman*)]
\item Run the auxiliary procedure together with a second run on the same graph, coupled, conditionally on the pasts of both runs, by a coupling of the two prescribed next-step kernels, in which each walk $\sigma$ is frozen with conditional probability $T'_\sigma/(1+T'_\sigma)$, where
$T'_\sigma=0$ or $T'_\sigma$ satisfies \eqref{obs:odds}. Modify the
first run at some of its long draws: at each of them, possibly
depending on the pasts of both runs, either
\begin{enumerate}[label=(\alph*)]
\item force $D_\sigma$ not to be frozen, or
\item give $D_\sigma$ the same status as in the second run.
\end{enumerate}
If $\P$ and $\P'$ are the laws of the first run before and after the
modification, then for every set $\cE$ of histories of the first run
\[
 \P'(\cE)\le\exp\Big(C\sum_{\nu=1}^ne^{-cm_{i_\nu}}\Big)\,\P(\cE).
\]
\item For each $\nu$, the sum of $|E[v]|+|W[v]|$ over rounds
$l\ge i_\nu$ and sites $v$ within distance $CR_l$ of $\cU_\nu$, and the
sum of $|\Phi_\sigma|$ over walks of rounds $l\ge i_\nu$ whose sets
meet $\cU_\nu$, are at most $Ce^{-cm_{i_\nu}}$.
\end{enumerate}
The constants do not depend on the sets, the rounds, the data, or the
choices made in (a) and (b).
\end{lemma}

\begin{proof}
Consider first a single long draw, of a walk $\sigma$ of
size $k=|\sigma|$ in round $l$. Given its past, the first run frozen sets
$D_\sigma$ with probability $\pi=T_\sigma/(1+T_\sigma)$. Given the pasts
of both runs, the modified first run frozen sets it with probability $\pi'=0$
under (a), and $\pi'=T'_\sigma/(1+T'_\sigma)$ under (b). Moreover, we have $T_\sigma,T'_\sigma\le4\alpha_k$, and
$|\log(T'_\sigma/T_\sigma)|\le2Ce^{-.01\gamma_bkm_l}$ when
$T'_\sigma\ne0$, by \eqref{obs:odds}. The identities $\pi'/\pi=(T'_\sigma/T_\sigma)(1+T_\sigma)/(1+T'_\sigma)$ and
$(1-\pi')/(1-\pi)=(1+T_\sigma)/(1+T'_\sigma)$ then give
\[
 \pi'\le e^{\eta_{k,l}}\,\pi,\qquad 1-\pi'\le e^{\eta_{k,l}}(1-\pi),
 \qquad \eta_{k,l}=Ce^{-ckm_l},\quad c=.01\gamma_b .
\]
Hence, each outcome of the modified draw has at most $e^{\eta_{k,l}}$ times
its unmodified conditional probability.

Next, we count the long draws. To this end, fix $\nu$ and write $(\cU,i)=(\cU_\nu,i_\nu)$.
Then, a walk of size $k$ in round $l$ whose set meets $\cU$ has its root
within distance $CkR_l$ of $\cU$. By packing, there are
$O((R_i+kR_l)^2)$ such roots, twelve coordinate systems, and at most
$H_*^{2(k-1)}$ walks per root, where $H_*=\lceil CR_l^2\rceil$
(Section~\ref{a:C4} and the cluster expansion following
Lemma~\ref{lem:diff}). Therefore, the number $N_{k,l}$ of these walks satisfies
\[
 N_{k,l}\le C(2+R_i+kR_l)^C(CR_l)^{Ck}.
\]
For a long draw, $\log N_{k,l}\le ckm_l/2$ once $z$ is large. Indeed,
$\log R_l=o_z(m_l)$ by \eqref{eq:numeric}. When $l<i$, the condition
$k>2^{i-l}$ gives $i-l<\log_2k$, hence
$\log R_i=\log R_l+(i-l)\log B\le\log R_l+\log B\,\log_2k=o_z(km_l)$.

By the bound for a single draw and the count, the long draws for
$(\cU,i)$ contribute in total at most
\[
 \sum_l\ \sum_{k>2^{(i-l)_+}}N_{k,l}\,\eta_{k,l}
 \le C\sum_l\ \sum_{k>2^{(i-l)_+}}e^{-ckm_l/2}
\]
to the exponent. For $l<i$, the inner sum is at most
$Ce^{-c2^{i-l}m_l/2}$. Since $m_i\le\tau^{i-l}m_l$, we have
$2^{i-l}m_l\ge(2/\tau)^{i-l}m_i$ with $2/\tau>1.9$, so the sum over
$l<i$ is $O(e^{-cm_i/2})$. For $l\ge i$, on the other hand, we have $k\ge2$, and the sum is at most $C\sum_{l\ge i}(2+R_l)^Ce^{-cm_l}=O(e^{-cm_i/2})$ by
\eqref{eq:tail}. Summing over $\nu$ and renaming $c$ gives
$C\sum_\nu e^{-cm_{i_\nu}}$.

To prove (i), we order the draws chronologically. Let
$h_n$ be the history of the first run after $n$ draws and $h'_n$ that
of the second run at that moment, and let $K$ and $K'$ be the kernels of
the next draw of the first run before and after the modification. By the bound for a single draw, $K'(x\mid h_n,h'_n)\le e^{\eta_n}K(x\mid h_n)$, where
$\eta_n=\eta_{k,l}$ if the draw is modified and $\eta_n=0$ otherwise.
Integrating over the history of the second run,
\[
 \P'(h_n,x)=\int K'(x\mid h_n,h'_n)\,\P'(h_n,dh'_n)
 \le e^{\eta_n}K(x\mid h_n)\,\P'(h_n),
\]
so by induction $\P'(h_N)\le e^{\sum_n\eta_n}\P(h_N)$. Finally, the exponent is bounded by the summation above. Two technical points remain. First, the argument holds for any finite number of draws: the decision to force or copy a draw is made from the pasts alone, and all unmodified draws keep their prescribed conditional marginal given the joint past, so the bounds hold conditionally. For the countably many draws of a single round, we apply the bound first on cylinders of an enumerated finite initial segment, using the summable bound for the whole round; the monotone class theorem then gives the same domination of kernels on the full product $\sigma$-algebra, and we iterate over the finitely many rounds. Second, the bound for a single draw uses that the odds in the unmodified first run are positive, which matters for a copied draw that may be selected. For a forced absence, by contrast, the ratio is $1/(1-\pi)=1+T_\sigma$, where $\pi$ is the ordinary probability of selecting the walk, even when the second draw is forced absent; and if the first draw was already deterministically absent, the cost is one.

We now prove (ii). When $l\ge i$, there are $O(R_l^2)$ sites within
distance $CR_l$ of $\cU$, and both $|E[v]|$ and $|W[v]|$ are at most $2e^{-.85\gamma_bm_l}$ by Section~\ref{a:S3}. By \eqref{eq:tail}, their sum over $l\ge i$ is
$O(e^{-cm_i})$. Moreover, there are at most $N_{k,l}$ walks of size $k$ meeting $\cU$, and $|\Phi_\sigma|\le e^{-.01\gamma_bkm_l}\alpha_k$, so their
contribution is smaller still.
\end{proof}

Once the long draws are suppressed, a difference between two runs spreads only a bounded distance per round, as we now show.

\begin{lemma}\label{obs:propagate}
Fix $i$ and a set $\cU$, and put
\[
 \varrho_{i'}=C_\varrho\sum_{l<i'}2^{i-l}R_l\quad(0\le i'\le i),
 \qquad\text{so that }\varrho_0=0\text{ and }
 \varrho_i\le4C_\varrho R_{i-1}\text{ for }B\ge4,
\]
where $C_\varrho$ is a large constant.
\begin{enumerate}[label=(\roman*)]
\item Consider two runs on the same graph, coupled by shared
randomness and made to agree at their $(\cU,i)$-long draws (by (a) in
both, or by (b) in one of them). Suppose that their initial
configurations agree outside a set $A$, that their rules differ only
for enclosures that inspect $A$, and that the $\varrho_i$-neighborhood
of $A$ lies in $\cU$. Then, at each time $i'\le i$, the two runs agree
outside the $\varrho_{i'}$-neighborhood of $A$.
Here, agreement outside $A$ includes the initial discrete choices, the earlier indicators, the responses to the local restrictions and all scheduled insertions up to the time of comparison; if these can differ on a larger prescribed set, that set is included in $A$. Agreement refers to positions, set membership and the identities of the sets present; the numerical weight of a set that extends back into the region of disagreement need not agree. (In Proposition~\ref{cor:descend}, the initial positions are identical; through round $i$, the two runs differ only in the restrictions made by the selected indices being removed, which lie on $\bigcup_{\beta\in G}D_\beta$; and at time $i+1$, the same sets $V_\beta$ are inserted in both.) \item Let $S$ be a set whose $\varrho_i$-neighborhood $S^+$ lies in $\cU$, and consider a run in which the $(\cU,i)$-long draws of
rounds $l<i$ are forced to leave their sets unfrozen. Then, the state of the run on
$S$ at time $i$ is a function of the initial configuration and rules on
$S^+$, of the selection coins of the physical factors whose sets
$D_\beta$ or $V_\beta$ meet $S^+$, and of the other random variables
attached in $S^+$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), we argue by induction on the time. Let $A_l$ be the
$\varrho_l$-neighborhood of $A$, and suppose that, at time $l<i'$, the
runs agree outside $A_l$. Then, a class of enclosures of round $l$ at distance more than $CR_l$ from $A_l$ sees the same objects in both runs
(Lemma~\ref{obs:local}) and uses the same random variables, so it has
the same outcome. Moreover, the effect of any class is confined to distance
$CR_l$ from it. Hence, after the replacements of round $l$, the runs
agree outside the $2CR_l$-neighborhood $A'_l$ of $A_l$. We next consider the frozen walk sets of round $l$. On the one hand, a walk whose set misses $A'_l$ has the same
freezing probability and the same coin in both runs. On the other hand, a walk whose set meets $A'_l\subset\cU$ is either long, and then has the same status in
both runs, or satisfies $|\sigma|\le2^{i-l}$, and then
$\diam D_\sigma\le C2^{i-l}R_l$. Hence, at time $l+1$, the runs agree outside
the $(\varrho_l+2CR_l+C2^{i-l}R_l)$-neighborhood of $A$, which lies in
$A_{l+1}$ because $C_\varrho$ is large. Finally,
\[
 \sum_{l<i}2^{i-l}R_l=R_i\sum_{n\ge1}(2/B)^n\le\frac{4R_i}{B}=4R_{i-1}
 \qquad(B\ge4).
\]
For (ii), we argue backwards in time. To this end, let $S_l$ be the $(\varrho_i-\varrho_l)$-neighborhood of $S$, so that $S_i=S$ and
$S_0=S^+$. By the observations just made, the enclosures and frozen walk sets
of round $l$ that can affect the state on $S_{l+1}$ see only the state
on $S_l$ at time $l$, the rules there, and the random variables
attached there. This uses that long walks meeting $S_{l+1}\subset\cU$
are not frozen and that
$\varrho_{l+1}-\varrho_l=C_\varrho2^{i-l}R_l\ge2CR_l+C2^{i-l}R_l$.
Finally, the state at time $0$ on $S^+$ consists of the initial configuration
together with the restrictions and frozen sets of the physical factors acting
there.
\end{proof}

\begin{figure}[!t]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(160,62)
\small
\thinlines
\put(40,6){\vector(1,0){118}}
\multiput(42,5)(28,0){2}{\line(0,1){2}}
\put(42,1){\makebox(0,0){$0$}}
\put(70,1){\makebox(0,0){$i_v$}}
\put(98,5){\line(0,1){2}}\put(98,1){\makebox(0,0){$i$}}
\put(112,5){\line(0,1){2}}\put(112,1){\makebox(0,0){$i+1$}}
\put(150,5){\line(0,1){2}}\put(150,1){\makebox(0,0){$j$}}
\put(158,9){\makebox(0,0)[r]{\footnotesize time}}
\put(0,54){\makebox(0,0)[l]{test procedure of $v$}}
\thicklines
\put(42,54){\line(1,0){28}}
\put(70,54){\circle*{1.6}}
\put(72,54){\makebox(0,0)[l]{\footnotesize observe $\omega_v$}}
\put(56,57){\makebox(0,0){\footnotesize rounds $<i_v$}}
\thinlines
\put(0,42){\makebox(0,0)[l]{joint run}}
\thicklines
\put(42,42){\line(1,0){108}}
\put(70,42){\circle*{1.6}}
\thinlines
\put(71,44.5){\makebox(0,0)[l]{\footnotesize $D_{\rm ins}(v)$ protected from here on}}
\multiput(71,40)(3,0){27}{\line(1,0){1.5}}
\put(0,28){\makebox(0,0)[l]{$U_\beta$ selected (round $i$)}}
\thicklines
\put(42,28){\line(1,0){70}}
\thinlines
\put(77,30.5){\makebox(0,0){\footnotesize no replacement may inspect $D_\beta$}}
\put(112,26){\framebox(38,4){\footnotesize $V_\beta$ is a frozen set}}
\put(0,15){\makebox(0,0)[l]{after Prop.~\ref{cor:descend}}}
\multiput(42,15)(3,0){24}{\line(1,0){1.5}}
\put(77,17.5){\makebox(0,0){\footnotesize no restriction; weight $1$ instead of $U_\beta$}}
\put(112,13){\framebox(38,4){\footnotesize $V_\beta$ is a frozen set}}
\end{picture}
\caption{Timing of the objects in Sections~\ref{a:O2}--\ref{obs:descend}, on
the auxiliary time axis. The test procedure of $v$ stops at time
$i_v$; the joint run continues to time $j$ and protects $D_{\rm ins}(v)$
after observing it. A physical factor of round $i$ whose summand
$U_\beta$ is selected forbids replacements near $D_\beta$ during rounds
$0,\dots,i$ and becomes the frozen set $V_\beta$ at time $i+1$. When
$i\ge i_v$ (as drawn) its restriction overlaps the test period, which
is why such factors are excluded near $D_{\rm det}(v)$ by the event
$\cN$. Proposition~\ref{cor:descend} replaces the restriction by nothing
and keeps the frozen set.}
\label{obs:fig}
\end{figure}

\subsection{Observations in a single auxiliary run}\label{a:O2}

We can now replace the separate runs used by the tests with a single run. Fix the \textbf{initial data} $\cX$: a physical configuration with its graph, periodic images, positions, surviving physical frozen sets and physical factors,
together with the orientations used in \eqref{eq:split}. All runs below
start from $\cX$. Moreover, fix physical tests $v_1,\dots,v_q$ that are pairwise separated in the sense of fact~\ref{obs:S1}, and an auxiliary time
$j\ge\max_v i_v$.

\label{obs:defs}We need the following notions.
\begin{enumerate}[label=(\roman*)]
\item \emph{Observation.} In a run of the auxiliary procedure, the
observation $\omega_v$ of a test $v$ is made at time $i_v$. If some frozen set
meets $D_{\rm ins}(v)$ at that time, $\omega_v=\mathsf{frozen}$.
Otherwise, $\omega_v$ is the list of positions in $D_{\rm ins}(v)$.
In particular, whether $v$ fails, and in which of the cases~1--3 of
Section~\ref{ann:tests}, is a function of $\omega_v$ and $Q_v$.
\item \emph{Test law.} $\P_v$ denotes the law of $\omega_v$ under
the test procedure of $v$ (Section~\ref{obs:notation}). By definition, the
$q$ tests use independent copies, so their joint law is the product
$\bigotimes_v\P_v$.
\item \emph{Joint run.} The joint run is a single run of the
auxiliary procedure through time $j$, started from $\cX$. It uses the
physical factors of all physical rounds $i<j$, and on each $D_{\rm det}(v)$ the orientation $Q_v$. It records $\omega_v$ at time
$i_v$, and from then on it protects $D_{\rm ins}(v)$: no later
replacement may change the positions there. Note that frozen sets appearing in $D_{\rm ins}(v)$ after time $i_v$ do not enter $\omega_v$. Protection starts at time $i_v$ whatever $\omega_v$ records, also when it records only the presence of a frozen set; in that case, the frozen set found there persists to time $j$, because erasing it would require erasing an enclosure that contains it, which would change positions in $D_{\rm ins}(v)$. Moreover, no frozen bond is created after the first round: frozen bonds arise only from the expansion of \eqref{eq:split}, which is made before the first round, replacements only remove them, and the new bonds created by a replacement carry $r_e$. Hence, if $\omega_v$ finds no frozen set, no frozen bond is incident to a site of $D_{\rm ins}(v)$ at time $j$. The frozen walk sets and the sets $V_\beta$ created after time $i_v$ may cover observed sites, but they impose no equality constraint on positions. We write
$\P_{\rm J}$ for its law.
\item \emph{Forbidden factors and the absence event.} A physical
factor $\beta$ of round $i$ is \textbf{forbidden} for $v$ if
$i_v\le i<j$ and its site lies within distance $C'R_i$ of
$D_{\rm det}(v)$. Let $\cN$ be the event that no factor forbidden for any of the tests survives at time $j$.
\end{enumerate}

The reason for (iv) is that the test procedure of $v$ uses only the
physical factors of rounds $i<i_v$, whereas the joint run uses those of
all rounds $i<j$. However, a factor of a round $i\ge i_v$ whose summand $U_\beta$ is selected imposes a restriction through round $i$, which overlaps the
period $[0,i_v]$ in which the test is computed. Near $D_{\rm det}(v)$,
such factors must therefore be excluded. For illustration, Figure~\ref{obs:fig} shows the timing.

\begin{lemma}\label{lem:observations}
In the setting above, for every measurable set $\cE$ of $q$-tuples of
observations,
\[
 \Big(\bigotimes_{v}\P_v\Big)(\cE)\ \le\ e^{o_z(1)q}\;
 \P_{\rm J}\big((\omega_v)_v\in\cE,\ \cN\big).
\]
The term $o_z(1)$ is uniform in $\cX$, in the tests and in $j$.
\end{lemma}

Informally, the product of the separate test laws is bounded, up to
$e^{o_z(1)}$ per test, by the law of the same observations in one
auxiliary run, restricted to the absence of forbidden physical factors
at the final time.

In outline, imposing the absences costs little because the factors $U_\beta$ are
small. Similarly, suppressing the long frozen walk sets near each test costs little by
Lemma~\ref{obs:compare}. After both changes, each observation is a
function of random variables attached inside its own region
$D_{\rm det}(v)$, and these regions are disjoint.

\begin{proof}
We first impose the absences at the initial time. Specifically, let $\cN_0$ be the event that no factor forbidden for any test is selected. Since a factor that is not selected cannot survive, we have $\cN_0\subset\cN$. Moreover, the selections are independent coins, hence
\[
 \P_{\rm J}(\cN_0)=\prod_{\beta\ \rm forbidden}(1+U_\beta)^{-1}
 \ge\exp\Big(-\sum_{\beta\ \rm forbidden}U_\beta\Big).
\]
For one test, the factors of round $i$ forbidden for it have their
sites within $C'R_i+O(s)$ of its center, so there are $O(R_i^2)$ of
them, each with $U_\beta\le e^{-.85\gamma_\pr m_i}$. By \eqref{eq:tail},
their total over $i\ge i_v$ is $O(e^{-cm_{i_v}})$. Hence,
$\P_{\rm J}(\cN_0)\ge e^{-o_z(1)q}$.

Next, we suppress the long draws. For each test $v$, let $\cU_v$ be the $\varrho_{i_v}$-neighborhood of $D_{\rm ins}(v)$, where
$\varrho_{i_v}=O(R_{i_v-1})$ is as in Lemma~\ref{obs:propagate} for
$i=i_v$. It lies in a ball of radius $CR_{i_v}$, and inside
$D_{\rm det}(v)$ by fact~\ref{obs:S2}. Let $\widetilde\P_{\rm J}$ be the law of the joint run in which, for every $v$, the $(\cU_v,i_v)$-long draws of
rounds $l<i_v$ are forced to leave their sets unfrozen. By
Lemma~\ref{obs:compare}(i) with the pairs $(\cU_v,i_v)$,
\[
 \widetilde\P_{\rm J}\le\exp\Big(C\sum_ve^{-cm_{i_v}}\Big)\,\P_{\rm J}
 \le e^{o_z(1)q}\,\P_{\rm J}.
\]
The modification does not involve the coins of the physical factors, so
$\widetilde\P_{\rm J}(\cN_0)=\P_{\rm J}(\cN_0)$.

After these two changes, each observation depends only on local variables. To see this, we work under $\widetilde\P_{\rm J}$ and fix a test $v$. By
Lemma~\ref{obs:propagate}(ii) with $S=D_{\rm ins}(v)$ and $\cU=\cU_v$,
the observation $\omega_v$ is a function of the initial configuration
and rules on $\cU_v$, of the selection coins of the physical factors
whose sets meet $\cU_v$, and of the other random variables attached in
$\cU_v$. We examine these in turn.
\begin{itemize}
\item \emph{Rules.} The orientation on $\cU_v$ is $Q_v$, as in the test
procedure. Moreover, no protection acts on $\cU_v$ before time $i_v$: regions
observed earlier are far away by facts~\ref{obs:S1} and~\ref{obs:S2}, and later protections
begin after time $i_v$. Finally, a draw of a round $l<i_v$ that is suppressed for another test $w$ and meets $\cU_v$ is also suppressed in the test
procedure of $v$. Indeed, by fact~\ref{obs:S1}, its set has diameter at least
$c\,s_v$, whereas walks that are not $(\cU_v,i_v)$-long have diameter
$O(2^{i_v-l}R_l)=O(R_{i_v-1})$.
\item \emph{Factors of rounds $i<i_v$.} Such a factor whose set meets
$\cU_v$ has its site within $O((1+C_p+C_{\rm prop})R_{i_v-1})$ of
$D_{\rm ins}(v)$, hence in $D_{\rm det}(v)$ by fact~\ref{obs:S2}. It is not forbidden for any test. Indeed, it is not forbidden for $v$, because $i<i_v$, and if it were forbidden for another test $w$, then $D_{\rm det}(w)$ would
lie within $(C'+C_V)R_i\le2C'R_{i_v-1}$ of $D_{\rm det}(v)$, which
contradicts fact~\ref{obs:S1} for $B$ large.
\item \emph{Factors of rounds $i\ge i_v$.} Such a factor whose set
meets $\cU_v$ has its site within $C_VR_i<C'R_i$ of $D_{\rm det}(v)$,
so it is forbidden for $v$. On $\cN_0$, however, it is not selected.
\end{itemize}
Let $\xi_v$ be the family of random variables attached in $D_{\rm det}(v)$, excluding the coins of forbidden factors. We have thus shown that there is a fixed function $\Omega_v$ such that
$\omega_v=\Omega_v(\xi_v)$ on $\cN_0$. Moreover, the test procedure of $v$ has the same rules on $\cU_v$ and uses only the physical factors of rounds
$i<i_v$, so under its law $\omega_v=\Omega_v(\xi_v)$ as well, with
$\xi_v$ distributed in the same way.

These local variables are independent. Indeed, the regions $D_{\rm det}(v)$ are pairwise disjoint by fact~\ref{obs:S1}, so the families $\xi_v$ are disjoint. They are
therefore independent of each other and of the coins of the forbidden
factors, which decide $\cN_0$. By the locality just proved, \[
 \widetilde\P_{\rm J}\big((\omega_v)_v\in\cE,\ \cN_0\big)
 =\P_{\rm J}(\cN_0)\,\Big(\bigotimes_v\P_v\Big)(\cE).
\]

Combining the cost of the absences, the cost of suppressing the long draws and the independence,
\[
 \Big(\bigotimes_v\P_v\Big)(\cE)
 =\frac{\widetilde\P_{\rm J}((\omega_v)_v\in\cE,\,\cN_0)}{\P_{\rm J}(\cN_0)}
 \le e^{o_z(1)q}\,\P_{\rm J}\big((\omega_v)_v\in\cE,\ \cN_0\big)
 \le e^{o_z(1)q}\,\P_{\rm J}\big((\omega_v)_v\in\cE,\ \cN\big).
\]
The last step uses $\cN_0\subset\cN$: requiring the absences only at
the final time weakens the restriction.

Two features of this argument are worth making explicit, since they are where the joint run could have differed from the separate test procedures. The first is the suppression itself. For the test $v$, the joint run suppresses exactly the draws that the test procedure of $v$ suppresses, namely those of rounds $l<i_v$ whose walks have size $k>2^{i_v-l}$ and whose sets meet $\cU_v$. A draw that one observation needs and another observation suppresses would have to reach across the gap between the two regions, and its size then already exceeds the threshold of the first observation; therefore, suppressing it changes nothing that the first observation sees. The second feature is the physical factors. Those of earlier rounds that enter an observation are selected with the same probabilities in the joint run as in the separate procedures, whereas those of later rounds that could reach the observed region are absent on $\cN_0$. For this reason, conditionally on $\cN_0$, the observations have exactly their separate laws, and they are functions of disjoint families of random variables. Finally, Lemma~\ref{obs:compare} is applied only once, to the joint suppression for all tests together, so the cost is a sum over the tests and no factor proportional to the size of the whole graph appears.

It remains to justify two facts used above. First, consider a test at time $h$. After the long draws are suppressed, the positions and earlier frozen sets that it needs lie in the $O(R^\ar_{h-1})$-neighborhood of $D_{\mathrm{ins}}$, and the full set $V_\beta$ of an earlier index whose data can enter lies in a further $C(1+C_p+C_{\mathrm{prop}})R^\ar_{h-1}$-neighborhood. These neighborhoods lie in $D_{\mathrm{det}}$, away from the fixed sites and from the genuine free boundary, by Claim~\ref{sel:claim2}: indeed, a fixed site is within bounded distance of a bad center, and the image of the enclosing occupied annulus keeps the test away from a free boundary. Consequently, no earlier index can be omitted there because its $V_\beta$ is unavailable. Later indices cause no trouble either: a restriction due to a missing later index cannot have begun before the observation, and any present later selection that could be felt is excluded on $\cN_0$. For a physical replacement, the current determining region ends at $12s$, and the earlier ones lie within $s/160$, by Claim~\ref{sel:claim2} and the retention of the enclosed defects; all of them are out of reach of the outer suppression at $70s$. Finally, the cut at $\Gamma$ is made only at time $j$ and creates no restriction, and at $h=0$ there are no earlier rounds.

Second, the separations of fact~\ref{obs:S1} hold also across different scales. For this, we use the same realization of the physical graph for all the physical classes. If $i<h$, a retained defect of the earlier class lies within $1.05r^\pr_h$ of the later center or farther than $.48R^\pr_h$ from it, while the earlier enlarged band lies within $Cs^\pr_i$ of that defect, where $s^\pr_i=10^5r^\pr_i$ and $Cs^\pr_i\le Cs^\pr_h/B$. This leaves a gap of at least $cs^\pr_h$ between the bands, even allowing for all the candidate centers of each class, and graph distances satisfy the same lower bound up to a constant, since each bond has bounded length. Moreover, the vertex sets remain disjoint as the positions subsequently move. For the auxiliary classes, we use the analogous argument on the two evaluations of \eqref{eq:multiround} after the descent: the frozen sites in the former evaluation are still present in the latter, and both use the same graph and positions. Note that this argument gives disjointness within each procedure; disjointness between the two procedures is not needed.
\end{proof}

The lemma is applied as follows. Each retained survival probability is at most $e^{-T}$ plus the
probability, under its test law, that the test fails in one of the
cases~1--3, after averaging over enclosures and rotations. Similarly, the current erasure probability is at most $\pi s\log z$ times an average over
rotations of a test probability. Expanding the product of these bounds then gives a sum of products of test probabilities, and
Lemma~\ref{lem:observations} bounds each product by $e^{o_z(1)q}$ times
the probability of the intersection of the corresponding events in one
joint run, at fixed initial data $\cX$. Integrating over $\cX$ with its
physical weight then gives an integral over a single auxiliary
procedure. Note that protection plays no role in the proof of the lemma; it
ensures that the observed positions are still present at time $j$, so
that the test events can be read off the final configuration.

\subsection{Removing the physical factors}\label{obs:descend}
The single run constructed above still carries the physical single-site factors of earlier rounds, which the estimates of Section~\ref{sec:displacements} cannot accommodate. This subsection removes them, round by round. After Lemma~\ref{lem:observations}, the integrals to be estimated have the
form
\begin{equation}\label{obs:integral}
 \cI=\int w(\cX)\,\E_{\rm J}^{\cX}[\Psi]\,d\cX ,
\end{equation}
where $w$ is the physical weight of the initial data,
$\E_{\rm J}^{\cX}$ is the expectation over the joint run started from
$\cX$, and $\Psi\ge0$ is a multiplier, for instance a product of
indicators of test events and of the absence event $\cN$. However, the weight $w$ contains the factors $1+U_\beta$. When they are expanded as in
Section~\ref{obs:notation}, the selection probability $U_\beta/(1+U_\beta)$
combines with the factor $1+U_\beta$, so each selected factor
contributes exactly $U_\beta$ to the integrand.

This identity does not follow from Lemma~\ref{lem:prefix} alone, which only evolves its specified input density. Before \eqref{eq:multiround} is applied, the physical numerator is prepared as described in Section~\ref{a:O3}: the physical survival probabilities are bounded or expanded, the bounds for selected physical walks and for exceptional physical single-site factors are taken out, and every remaining initial multiplier whose arguments may change is replaced by its conditional expectation given the final variables, by \eqref{eq:pastlaw}, or dropped for an upper bound. The density to which \eqref{eq:multiround} is then applied consists of the graph and the hard constraints, the split bond factors, the site constants and the physical bulk factors. With it, $\cI$ is the integral of $\Psi$ against the weight at auxiliary time $j$ given by \eqref{eq:multiround}: the initial weight multiplied by the factors that the auxiliary rounds produce, evaluated at the configurations $h_l$, namely the survival probabilities, the single-site factors $e^{-W[v]+E[v]}$, the constants $e^{M\Delta\lambda}$, and the odds $T_\sigma$ of the selected walks. Recall that $e^{\Phi_\sigma}=e^{-2\alpha_{|\sigma|}}(1+T_\sigma)$.

The selected physical factors are now removed round by round, in decreasing order of the physical round $i<j$. To this end, we sum over the surviving selected physical factors in \eqref{eq:multiround} in decreasing order of their round, and we remove only the selections under consideration in the interior; selections in a prescribed exterior are left untouched. Fix $i$, and assume that the selections of all rounds greater than $i$ have already been treated. We decompose $\cI$ according to the set $G$ of surviving interior selections of round $i$, and let $\cI_{\rm old}(G)$ be the corresponding part. Write $V=\bigcup_{\beta\in G}V_\beta$, and define $\cI_{\rm new}(G)$ from $\cI_{\rm old}(G)$ by the following changes.
\begin{enumerate}[label=(\roman*)]
\item\label{obs:N1} The weights $U_\beta$, $\beta\in G$, are omitted, together with their replacement restrictions through round $i$.
\item\label{obs:N2} The sets $V_\beta$, $\beta\in G$, are inserted deterministically as frozen sets at time $i+1$.
\item\label{obs:N3} On the later factors of \eqref{eq:multiround}: for each round $l>i$, the single-site factor at each root whose possible range meets $V$ is replaced by $e^{-W_l[x]}$, using the smooth bulk extension of $W$, and the odds of each surviving walk with $D_\sigma\cap V\ne\varnothing$ are replaced by $e^{2\alpha_{|\sigma|}}-1$. Each such correction is made only once.
\end{enumerate}
The later survival factors are evaluated with the inserted sets present from time $i+1$. The new integral is defined by \eqref{eq:multiround} with these changes; the later transition probabilities are never used to sample from the modified product. When protected observations enter the multiplier, it includes the absence indicator $\mathds{1}_\cN$ of Lemma~\ref{lem:observations}.

\begin{proposition}\label{cor:descend}
Let $\Psi\ge0$ be a multiplier of the above form that depends only on the prescribed data, the protected observations, the specified absences and the exterior data, which agree in the proof below. Then, after summing over the bond and walk lists and integrating over the positions that may differ,
\begin{equation}\label{eq:activation}
 \sum_d\cI_{\rm old}(G,d,\Psi)\ \le\ \exp\big\{C|G|e^{-cm_i}-.85\gamma_\pr m_i|G|\big\}\,\sum_{d'}\cI_{\rm new}(G,d',\Psi),
\end{equation}
where $d$ and $d'$ range over the auxiliary descriptions that may change. Note that no forest of the new frozen bonds has been fixed at this stage.
\end{proposition}
The comparison is stated after summing over the auxiliary descriptions, and this is necessary: a multiplier that asks whether a specified internal frozen bond survives may differ between the two integrals, as the proof shows. Accordingly, the comparison must be made before the new auxiliary description and its forest of frozen bonds are fixed (Section~\ref{sec:closure}).

\begin{proof}
We separate the product in \eqref{eq:multiround} just after round $i$. At fixed lists of the later surviving walks and of the higher selections already treated, we integrate the factors through round $i$ first, with the remaining product as a function of the variables of this integral; the positions in this integral are the final positions. More explicitly, let $d\eta_{i+1}$ be the ordinary unnormalized distribution through round $i$ on the prescribed sector of selections, and let $R(h)$ be the product of the later brackets in \eqref{eq:multiround}, with the indicated changes for higher rounds. Then, by \eqref{eq:multiround}, the integral at a fixed later list is $\int R(h)\Psi(h)\,d\eta_{i+1}$, where $h$ is obtained by adjoining that later list to the output of the shorter integral, without moving any position. This is a product of densities evaluated at common arguments; it is not a conditional distribution of the shorter forward run given a future list. For higher selections already removed, there is no earlier restriction and no earlier weight: their prescribed sets enter the remaining factors only at their specified times, and their former initial coin is restricted to the summand one, whose unnormalized weight is one. A higher selection left in the exterior is retained with its usual rules.

This separation is valid even if factors selected at time zero were erased in rounds $l>i$: their contributions are already in the integrals $A_l$ and in the functions computed from them, and we do not change these defining integrals. In the density through round $i$, a selection of round $i$ cannot have been erased. Hence, in the part under consideration, the selected interior factors of round $i$ in the shorter integral are exactly those in $G$, and the complementary factors have weight one. The shorter integral can therefore be generated by the ordinary forward choices through round $i$, restricted to this selection at time zero. In the new integral, we take the summand one for these factors instead and insert the prescribed sets after round $i$. At common initial positions, the old weight equals the new weight multiplied by $\prod_{\beta\in G}U_\beta\le\exp(-.85\gamma_\pr m_i|G|)$. This is an inequality of unnormalized measures; there is no division by a zero $U_\beta$.

Next, we couple the two shorter runs, with the same initial frozen bond choices and the same other selections, copying the old outcomes of the long walk draws meeting the $O(R_i)$-neighborhoods of the sets $V_\beta$, through round $i$ only, as in Lemma~\ref{obs:compare}(i). The modified law of the new run is at most $e^{C|G|e^{-cm_i}}$ times its unmodified law. By Lemma~\ref{obs:propagate}, the differences spread by $O(R_{i-1})$ through time $i$; in round $i$, every walk meeting the affected neighborhood is long, and the replacements spread the differences by at most $CR_i$. The choice of $C_{\rm prop}$ leaves agreement outside $V$ and in its inner collar. A frozen set meeting that complement cannot disappear in just one run through a change confined inside the collar, since an erasure takes the whole set, and a differing short draw lies wholly inside $V$. At time $i+1$, both integrals contain all the prescribed sets $V_\beta$. Thus, the unions of frozen sets agree; the lists inside $V$ can differ.

We now compare the remaining products, using the same later lists on both sides. At each $l>i$, the union still agrees, since the same later sets have been added to these evaluations of \eqref{eq:multiround}, and the restrictions still in force agree. Every class, its cardinality and its survival probability are the same: a test of an auxiliary class uses positions only in its clean band, which misses $V$ whenever the class exists, and the orientation tests depend on prescribed data. The factors $e^{M\Delta\lambda_l}$ agree, the single-site factors outside the $CR_l$-neighborhood of $V$ agree, and the selected walk factors agree when $D_\sigma$ misses $V$. On the remaining factors, the absolute change of the logarithm is at most
\[
 C\sum_{l>i}\Big(\#\{x:\dist(x,V)\le CR_l\}\,e^{-.85\gamma_\ar m_l}+\sum_{\sigma:\,D_\sigma\cap V\ne\varnothing}e^{-.01\gamma_\ar|\sigma|m_l}\Big)\ \le\ C|G|e^{-cm_i}.
\]
For the first term, we compare the old $-W+E$ with the new $-W$, using the uniform bounds on both functions, also when the old $E$ was already removed. For the second, we compare each old selected weight with $e^{2\alpha_{|\sigma|}}-1$, using the bound on $\log(T_\sigma/(2\alpha_{|\sigma|}))$ and the count $N_{k,l}$ of Lemma~\ref{obs:compare}; the second sum may include every walk of the indicated size. We take the union before estimating, so intersecting sets $V_\beta$ incur no additional charge. These estimates use the local formulas, in which the unchanged factors have already canceled, as in \eqref{eq:forward}. Moreover, all later single-site corrections and walk odds that could query a removed weight have been replaced, so the new product is defined even where the removed $U_\beta$ would vanish, and no quotient by that weight is used. Finally, a reverse move that is incompatible with a retained set has $J_I=0$.

It remains to check that the multiplier agrees. For a protected observation at time $i_v$, we read only the frozen sets already present at time $i_v$: if it found a frozen set, that set could disappear only by changing a protected site; if it found none, the recorded positions have been preserved; and later walks are ignored in reading the observation. If $i<i_v$, the two evaluations have the same union of frozen sets at time $i_v$, and an observation of positions misses $V$. If $i\ge i_v$, a member of $G$ forbidden for this observation gives zero old mass on the absence event; otherwise, the separation $C'=10C_V$ keeps the changed region away from the observation through its recording time. A forbidden selection of a lower round $a<i$ for this observation is also outside the changed region, since $(C'+C_V)R_a\ll(C'-C_V)R_i$. Absences of higher rounds have already been imposed on the surviving lists, and the same-round condition is imposed on $G$. This proves agreement for the multipliers considered; it would fail for the indicator of the survival of a specified internal bond.

In terms of full histories, at the first erasure meeting a component of $V$, the erasure must take every $V_\beta$ that it meets, since the erased region is separated from its complement by a clean annulus and these sets are connected. This propagates along overlaps, so at least one specified selection is absent at time $j$, and such a history does not belong to the summand with this $G$; in \eqref{eq:multiround}, its integrated weight belongs to a different summand. No continued agreement after this erasure is asserted, and no division by a conditional probability of survival is needed.

Finally, we write $R_{\rm old}$ and $R_{\rm new}$ for the later products. For the coupling through time $i+1$, the comparison just proved reads $R_{\rm old}\Psi_{\rm old}\le e^{C|G|e^{-cm_i}}R_{\rm new}\Psi_{\rm new}$. We integrate with respect to this coupling, bound its new marginal from above against the nonnegative integrand, and multiply by the common initial summands and by the bound for $\prod_{\beta\in G}U_\beta$. After summing over the later lists and increasing $C$, this gives \eqref{eq:activation}. Moreover, for the next round, the factors through that round again have exactly the form \eqref{eq:multiround}: the selections already treated at higher rounds are absent at time zero and are inserted only at their specified times. This lets us descend to the next round, and the assertion follows. Note that the remaining exterior choices may either be summed or kept as arguments of a nonnegative multiplier, and that the internal bond lists and their forest may be fixed only at the end of this descent.

Let us also make the structure of the descent explicit. Through round $i$, each of the two integrals has its own ordinary kernels, with the corresponding initial summands, and the coupling compares them only after summation over the lists that can differ. For a surviving selection removed at this step, the new earlier summand is one, and its set $V_\beta$ first occurs in the later product at time $i+1$; in particular, once the descent is complete, no survival factor contains a restriction through round $i$ coming from such a selection. Consequently, at the next step of the descent, the earlier part of the product is again an ordinary density, with the summands of the higher treated selections equal to one: the substitutions at index $i$ apply only to rounds $l>i$, and the higher sets have no earlier insertions. Finally, a selection that has already been integrated out occurs only inside the defining integrals and cannot impose a separate restriction on the surviving list.

For one auxiliary replacement, the multiplier also contains the current erasure and its part, and we must check that these are preserved. It suffices to compare configurations of positive old weight. For these, every surviving set $V_\beta$ being removed lies inside radius $r^\ar_j$, up to the bounded lattice rounding, since each such set is connected and the old annulus is clean. The positions in the coupling differ only inside the union of these sets, and the union of frozen sites agrees after the insertion. Hence, the condition on the enclosure is unchanged, and its numerical tests, which begin at radius $s/20\gg r^\ar_j$, see the same positions. The part and the strip multiplier are therefore preserved as well. In the physical calculation, the situation is simpler: the affected sets lie inside radius $s/40$, and the exterior data at $\Gamma$ agree.

It remains to treat the later product. There, we use the changes of part~(iii) on the union of the inserted sets that are already in effect at the evaluation in question, and we read a surviving walk through its entire set. A coefficient whose possible range misses this union sees the same data throughout its defining integrals, so it does not change. If instead its range meets the union, then replacing it as in part~(iii) costs only the amount already estimated, even if a weight selected earlier vanishes in the new coordinates. Finally, the later survival factors are identical in the two products, because the unions agree and the clean bands of these factors miss the changes. Note that we have used no equality between the two earlier lists inside the inserted sets; in particular, the coupled runs are never conditioned on their future survival.
\end{proof}

The change~\ref{obs:N3} acts only on the remaining product for $l>i$. In it, the unselected and selected weights of a walk with $a=\alpha_{|\sigma|}$ are $e^{-2a}$ and $e^{-2a}T_\sigma$. Setting $\Phi_\sigma=0$ leaves the first unchanged and multiplies the second by $(e^{2a}-1)/T_\sigma$, whose logarithm satisfies the second estimate above, while removing $E$ multiplies by $e^{-E}$. Each modified factor is counted once, and all previously integrated activities are left unchanged.

We also note the scope of the proposition, as it is used in Section~\ref{sec:closure}: it does not cover a multiplier that records arbitrary original physical positions inside $V$, nor a requirement on an internal auxiliary forest. The physical data that may be kept are fixed graph data, fixed coordinates, and other quantities proved unchanged or bounded before this step. Moreover, the auxiliary survival probabilities $\cL$ are kept intact through the comparison, as is also required when the argument is used for the upper bound on the pressure.

\subsection{Comparison at a prescribed boundary}\label{obs:boundary}
To prove \eqref{eq:single} for an auxiliary replacement at round $j$, one integrates the old configurations inside the replaced region with the configuration outside held fixed. The density $w_{1,v}$ of these configurations was, however, produced by the actual procedure, in which the sites near the boundary of the region were free to move in earlier rounds. This subsection relates it, by an exact identity, to a procedure in which these sites are prescribed from the start.

Consider one auxiliary replacement in round $j$. Write $K=\{x:|x|<80s\}$ in the prescribed lattice coordinates, and fix the retained data at time $j$. We work on the support of the old erasure and on the admissible new configurations for the same replacement. In particular, the old and new configurations have the prescribed lists and no surviving frozen set in a neighborhood of $\partial K$; all surviving interior sets of the old configuration are near the enclosed defects; and no pending restriction meets a required inspection or a changed argument, since otherwise the old erasure is zero. We compare \emph{unnormalized} conditional weights, with the same factors independent of $K$ removed as in \eqref{eq:forward}.

We now define the comparison procedure, in which the sites near $\partial K$ are prescribed. It runs on a finite graph extending to radius $90s$. We prescribe the coordinates in the outer layer, retain the lists required for all tests near the join, and disallow any change that would require unavailable data; the prescribed sites keep their status as roots of walks. We use all initial contacts with an endpoint in $K$, and we keep all the actual support tests with variable arguments. A physical factor of a round $i<j$ with $V_\beta\subset K$ is included, with its usual choices, if it is available in the original calculation. An index that is omitted only because $V_\beta$ crosses the artificial rim, on the other hand, receives the unselected summand one, and changes meeting $V_\beta$ are forbidden from time $i+1$ on. This is legitimate, since we are comparing two explicitly defined products: in the actual product, such a selection, if present at time $j$, would meet the clean annulus, and its possible earlier erasure remains included in the actual activities. A genuine unexpanded factor is treated by its own rule, and a selection that is still pending is prescribed wherever it acts, so its arguments cannot meet the proposed change. Finally, we keep the same fixed restrictions wherever they apply, and we require the absence of extra surviving sets on the prescribed layer only at time $j$.

Moreover, this additional boundary is used only by the rounds $l<j$; the current erasure is evaluated with the original rules, so, in particular, the current test may use prescribed positions. In the two inner products, we keep the constants of the roots in $K$, and we include every exterior single-site root whose possible arguments meet $K$. An extra prescribed root outside $K$ with no possible interior argument then contributes only an exterior constant to the full comparison density, on the event under consideration. To make this bookkeeping exact, every walk from such a root keeps its full list of indices, including the indices for which it stays at the root. We call the resulting procedure the \textbf{prescribed-boundary procedure}, and we write $w_1^{\rm fix}$ and $w_0^{\rm fix}$ for its inner densities before and after the replacement.

Next, the two reference measures on $K$ are identical: $\prod_{x\in K}(\log z)^2dX_x$, together with counting measure for the surviving internal bond choices, the surviving walks with their times, and the selected physical factors. (A frozen set crossing $\partial K$ has only one admissible final status, namely absence.) There is no integration over retained positions and no other ordering of the sites, and in the ideal integral there are no surviving internal frozen sets. Any exterior constants removed to form the actual $w_{b,v}$ are removed also in defining $w_b^{\rm fix}$, $b=1,0$. One convenient convention keeps the initial site constants and the constant per root of each earlier round for precisely the sites of $K$ in both inner densities. For example, if the comparison graph has $n$ additional prescribed roots, then $e^{n\sum_{l<j}\Delta\lambda_l}$ is removed from its full product as an exterior constant, together with any initial site constants assigned to those roots; conditioning on their coordinates creates no volume element.

To be explicit about the remaining factors, we keep in each inner product the single-site roots whose possible arguments meet $K$; roots just outside $K$ are included if their arguments can reach $K$. The same enlarged geometric range is used on both graphs, including a factor equal to one if a move is disallowed. Factors depending only on prescribed variables can equivalently be retained on both sides of \eqref{eq:forward}, with the reciprocal adjustment of $\varpi_{\rm ext}$. Let $B_l$ be the roots, in this convention, within $CR_l$ of $\partial K$, with $C$ enlarged to include the earlier ranges, and write $A_l^{\rm act}$ and $A_l^{\rm fix}$ for the single-site terms obtained from \eqref{eq:AI} with the two sets of rules.

\begin{proposition}\label{prop:fixcompare}
On the supports just described,
\begin{equation}\label{eq:fixcompare}
 w_{b,v}(h)=M_b(h)\,w_b^{\rm fix}(h),\qquad M_b(h)=\prod_{l<j}\prod_{x\in B_l}\frac{1+A_l^{\rm act}(\{x\};h_l)}{1+A_l^{\rm fix}(\{x\};h_l)},\qquad b=1,0 .
\end{equation}
If different numbers of root constants are kept, the product is multiplied by $\exp\{\sum_{l<j}(M_l^{\rm act}-M_l^{\rm fix})\Delta\lambda_l\}$ and the corresponding ratio of initial site constants, where $M_l$ counts the roots kept in the inner products; this extra constant is the same for $b=1$ and $b=0$.
\end{proposition}

\begin{proof} We compare the final lists for a fixed $b$ in the two calculations, keeping the same positions and using the same numbered bonds, surviving selections and surviving walks in $K$. On the common support, all crossing bonds have the summand $r_e$, and a surviving interior walk is confined to the core. To see that such a walk has the same index and weight on the two graphs, we follow its searches in order, including the neighbor lists and stopping decisions. A first discrepancy would require reaching the layer where the data differ, and the path to that layer would belong to $D_\sigma$; this is impossible, since the entire connected set misses the clean annulus. The same argument in the opposite direction excludes extra interior walks, and, applied to $V_\beta$, it shows that the surviving selected physical factors agree. Thus, this identification is a bijection of the interior lists, with their counting measures. Moreover, the graph, all crossing support tests, the initial bond factors and the weights of the surviving selections agree as functions of the same positions, and the support calculation in Proposition~\ref{prop:locality} shows that no extra requirement on an earlier history remains. We perform this comparison separately for $b=1$ and $b=0$.

Next, consider an earlier evaluation $h_l$. Every set frozen at that time is still represented at time $j$, so the strip near $\partial K$ contains no witness for an auxiliary class of round $l$, even when the full search for competing enclosures is taken into account. Consequently, no nontrivial factor of $\mathcal L_l$ occurs in the strip. Farther inside, the classes and their tests agree in the two products, and every surviving walk carries the same odds, by the identification just made. As for the unselected indices, including those of walks that would cross the rim, they have already contributed their constants per root; we assign these constants, together with the initial constants, to the sites of $K$ in both products.

It remains to compare the single-site factors $1+A_l(\{x\};h_l)$, where we include the roots on the retained side whose possible arguments can meet $K$. Away from $B_l$, the two expressions use identical local data: the same lists in each old integral, the same $J_I$ and $D_I$, the same crossing factors and the same integral for the new normalization. Near the boundary, only the treatment of physical indices could differ, and it does not. Indeed, an omitted physical index of round $i\ge l$ cannot be removed in round $l$, and it has no surviving restriction near this boundary; an omitted index of round $i<l$, together with the additional restriction at its conversion, has range $O(R_i)$ and fits within the allowance in $B_l$. Thus, the quotient of the two products of single-site factors consists exactly of the terms displayed in \eqref{eq:fixcompare}. Since its denominators are at least one, this proves the identity, including common zeros, with the stated adjustment for a different allocation of root constants.
\end{proof}

By \eqref{eq:separation}, the entire multiplier uses only the strip $80s-s/2<|x|<80s+s/2$ and common prescribed data. The changes permitted in Proposition~\ref{cor:descend}, including the changes in the later product, miss it. Each of its two single-site products in that strip is determined by the same rule on the old and ideal sides when the positions there are identified. In the first exchange, the strip is inherited by $X'$ from $X$. Consequently, under the construction of the exchange,
\begin{equation}\label{eq:rimequal}
 M_1(X)=M_0(X'),
\end{equation}
or, equivalently, the two expected logarithms coincide, by the equality of the strip marginals. Alternatively, one may multiply the strip factors back into the prescribed-boundary density before the exchange; this recovers the actual factors there, which are bulk factors, since the enlarged neighborhoods are clean and unrestricted. Either way, we keep the entire strip weight in the two actual energies, and it costs nothing in the logarithmic comparison.

Finally, we treat the reconstructed positions, which enter the bulk single-site term of Lemma~\ref{lem:diff}. For that term, we reconstruct the retained positions on $80s\le |x|\le88s$ along the specified tree, fixing the common translation at $o$, and we evaluate each margin on the retained bonds from the reconstructed endpoints, including the bonds off the tree. The independent arguments of $G_v(Y)$ supply only the outer multiplier in \eqref{eq:single}, whereas in the integral $Z_{0,v}$, the crossing factors are calculated from the integrated positions and the reconstructed boundary condition. We must check that these reconstructed data behave like genuine ones. On the closed support of the old test, all margins on the band are at least $12\alpha$, and the bound on the orientations and the upper margins give increments $Qb+O((L+r^{-1000})/\log z)$ on its bonds. Along the bounded paths used in the original neighborhood condition, the accumulated error is therefore $o(\delta)$, so the lists and all local support checks at the join hold with the original tolerance. For the prescribed calculation, we use the graph through $84s$, while still keeping the entire band for the current test. This is enough for three reasons: the local factors in the actual strip need positions only through $80s+s/2$, by \eqref{eq:separation}; the current bulk survival quotient is one, by the complete $CR$ hypothesis; and the remaining inspections farther out read the given lattice and orientations. Consequently, all inner integrals are defined using these data alone, and the preceding calculation applies without change. Moreover, Lemma~\ref{ann:success}(b) supplies a positive denominator on this support, and outside the support the old erasure integrand is zero, so no continuation to a packing with a prescribed remote boundary is required. Note that these statements concern the value estimates at fixed arguments; the differentiability of the extension is addressed in Lemma~\ref{lem:diff}.

As a check, we verify the identity \eqref{eq:fixcompare} directly in the simplest case, with one earlier round, $j=1$. Then, no physical index can yet have been converted or erased, since $H>1$; in a calculation made for a later physical round, there may already be prescribed pending selections, but their restrictions are kept on both sides and their surviving weights are common exterior factors. The two calculations differ in one respect: the actual formula includes, in the sum over all $I$, a round-zero erasure crossing the new artificial boundary, which the prescribed calculation forbids. We now show that, after \eqref{eq:coin}, this difference remains only in the single-site factors in $B_0$, exactly as in \eqref{eq:fixcompare}. For $q\in\{{\rm act},{\rm fix}\}$, let $M^q$ be the number of roots of the full graph of the calculation $q$, $\varpi_0^q$ its initial density at the final positions and the surviving initial choices, and $F_0^q$ its surviving walks of round zero. The one-round formula reads
\[
\begin{aligned}
 \varpi_1^q(h)&=\varpi_0^q(h_0)\,\cL_0^q(h_0)\Big[\sum_IA_0^q(I;h_0)\Big]\prod_{\sigma\in F_0^q}\frac{T^q_{0,\sigma}}{1+T^q_{0,\sigma}}\prod_{\sigma\notin F_0^q}\frac1{1+T^q_{0,\sigma}}\\
 &=\varpi_0^q(h_0)\,\cL_0^q(h_0)\,e^{M^q\Delta\lambda_0}\prod_x\big(1+A_0^q(\{x\};h_0)\big)\prod_{\sigma\in F_0^q}T^q_{0,\sigma}(h_0).
\end{aligned}
\]
After the exterior product on the second line is removed, as in \eqref{eq:forward}, the remaining initial factors agree, including the crossing summands, and the exponential of the roots becomes $e^{|K|\Delta\lambda_0}$ on both sides. (A partial sum over only those $I$ that do not cross the artificial boundary would be wrong: in the actual sum, a round-zero erasure of a frozen bond at the rim is included, with its full integral, in $A_0^{\rm act}$.) After the exterior factors have been removed, the survival products agree, the interior part of $F_0^q$ is confined to the core for $b=1$ and is empty for $b=0$, and all its odds agree. Hence, the quotient consists exactly of the single-site ratios at $B_0$. At $j=0$, the product in \eqref{eq:fixcompare} is empty.

\section{Uniform estimates for integrals over displacements}\label{sec:displacements}

In the following sections, partition functions are compared by
integrating over the positions of the disks while
the graph of bonds (which disk touches which, and along which lattice vector) is kept fixed. After rescaling by $\log z$, such an integral
is an integral over a displacement field $u=(u_i)$ on the free
sites of the graph, against a weight $e^{-H_P(u)}$. Here, the energy $H_P$ has three parts:
\begin{enumerate}[label=(\alph*)]
\item for each bond, a smoothed hard-core constraint (the \textbf{lower
  wall}), which vanishes identically unless the bond is within
  $\eps=(\log z)^{-1/64}$ of contact (in units of $1/\log z$);
\item for each bond, six \textbf{upper walls} that keep the relative
  displacement of its endpoints in a hexagon of size
  $L=(\log\log z)^{1/40}$;
\item small many-body interactions $W_T$ left over from the cluster
  expansions of the earlier rounds of replacements.
\end{enumerate}
The energy depends on parameters $P$: the allowed bond lengths $c_e$,
the positions $q_\alpha$ of the upper walls, and offsets in the
arguments of the $W_T$. The main object of study, then, is the logarithm $F(P)$ of the integral, normalized so that the mean displacement vanishes, together with the probability measure $\mu_P$ that realizes it. We call $F(P)$ the \textbf{free energy}; as is common in mathematical physics, we omit the minus sign. Physically,
$F(P)$ is the logarithm of the free volume available to the disks when
their mean positions are prescribed.

Apart from the small terms $W_T$, the energy is convex, but in a very
degenerate way: each lower wall is exactly zero except in a window of
width $\eps$, and each upper wall is exactly zero except near distance
$L$. Where all walls are flat, only the interactions contribute to the Hessian. Thus, there is no uniform positive lower bound on the Hessian from which to deduce the required estimates: the classical tools that turn such a bound into quantitative estimates (Bakry--\'Emery, Brascamp--Lieb) give nothing that is uniform in the number of disks, which is arbitrary. Our main results are the
following.

First, fluctuations of the displacements are controlled by fluctuations of the bond stretches, uniformly in the number of disks: $\mu_P$ satisfies a Poincar\'e inequality with an absolute constant and a transport--entropy inequality with a constant of order $L$. Moreover, gaps between neighbors are rarely small, even jointly for many bonds, and the upper walls are rarely active (Theorem~\ref{reg:main}).

Second, on a complete torus, the mean displacement of a block of disks fluctuates only logarithmically in the ratio of the size of the torus to that of the block, as for a massless Gaussian field (Lemma~\ref{lem:R1}).

Third, for each allowed bond length $c_e$, the derivative $\partial_{c_e}F$, a contact force, is bounded above and below by positive constants. In the notation of Section~\ref{a:R0}, it equals $\E[-V'(s_e)]$, which averages the density of the gap obtained by deleting the lower wall of $e$ while retaining the original normalization, with weight $\eps^{-1}\phi'(s/\eps)$ on $[0,\eps]$ (Remark~\ref{s6:contactdensity}). Moreover, $F$ is uniformly concave in the allowed bond lengths (Section~\ref{a:R3}).

Finally, the concavity persists for large changes: when the allowed bond lengths are changed by arbitrary amounts, $F$ falls below its tangent plane by a penalty that is quadratic in small changes and linear in large ones. This is what later shows that defects cost free energy (Proposition~\ref{s6:global}).

\begin{remark}\label{s6:toy}
The contact force and the stiffness can be seen in the simplest example. Specifically, let a single disk move on a segment between two fixed neighbors, its
position $u$ (in units of $1/\log z$) being constrained by $c+u\ge0$ and
$c'-u\ge0$, where $c,c'>0$ are the allowed gaps. Its free volume is $c+c'$,
and the log free volume $F(c,c')=\log(c+c')$ satisfies
\[
 \partial_cF=\frac1{c+c'},\qquad \partial_c^2F=-\frac1{(c+c')^2}.
\]
Since the margin $c+u$ is uniform on $[0,c+c']$, the first identity says
that the rate at which the free volume grows with an allowed gap is the
probability density of finding the bond at contact. The second says that
$F$ is concave, with curvature of order one as long as the free length
$c+c'$ is of order one. Notably, neither fact comes from the interior of the segment,
where the energy is flat: both come from the walls. In a crystal, similarly, the free length of a bond is of order one in units of $1/\log z$
(Section~\ref{sec:int-model}), and Section~\ref{a:R3} shows that the same two facts
hold uniformly in the number of disks: the derivative of $F$ in an
allowed gap is bounded above and below, and $F$ is uniformly concave,
although every disk is now constrained by six moving neighbors.
\end{remark}

In general, the stiffness comes from the hard core, but only through rare events.
To see how, fix a bond. Then, with probability close to one, one can move a bounded cluster of nearby disks so that the two disks of the bond touch while
every other constraint stays strictly satisfied. Near contact, the wall is very sharply curved, and these motions carry its curvature to the
whole distribution: a function is controlled by its derivatives along
the motions together with its values near contact. Combined with
Bochner's formula, a Gaussian localization and the recent
dimension-free bound on the Kannan--Lov\'asz--Simonovits constant of
log-concave measures, this gives the Poincar\'e inequality. Moreover, a similar argument, applied to an extremal function, gives the logarithmic Sobolev
inequality, and with it the transport inequality.

Technically, the proof is a \textbf{bootstrap}: we assume a priori that the
logarithmic Sobolev constant is at most $L^{3/2}$, prove that it is in
fact $O(L)$, and then remove the assumption by deforming the measure
continuously from a uniformly convex one.

\subsection{The setting}\label{a:R0}\label{sec:R}

We begin by recalling the setting. The graph comes from Section~\ref{sec:geometry}. Its sites are
disks to which lattice coordinates have been assigned, and its bonds
are pairs of nearest neighbors. Each bond $e=(i,j)$ carries a lattice vector $b=b(e)\in\cS=\{b\in\Lambda:|b|=2\}$, and $n_b=b/2$ is the unit
vector along it. Some sites are \textbf{fixed} (their positions belong to
the boundary condition); the others are \textbf{free}. As before, we write $E_f$ for the bonds with at least one free endpoint; bonds with two fixed
endpoints play no role in this section. As in
Section~\ref{sec:geometry}, $Q_i$ and $Q_e$ are the orientations, the rotations taking lattice coordinates to physical coordinates at the site $i$ and at the
bond $e$ ($Q_e$ is the midpoint of the shorter arc joining $Q_i$ and
$Q_j$).

The integration variable is the scaled displacement $u_i\in\R^2$ of each
free site, expressed in the local lattice coordinates: the physical displacement of
site $i$ is $(\log z)^{-1}Q_iu_i$. By convention, we set $u_i=0$ at fixed sites. The increment of $u$ across a bond, written in the local orientation $Q_e$ of the bond, is
\begin{equation}\label{s6:increment}
 D_eu=Q_e^T(Q_ju_j-Q_iu_i)\in\R^2,\qquad e=(i,j)\in E_f .
\end{equation}
(For physical positions, $D_eX=X_j-X_i$ always denotes the ordinary
difference.) The reference measure is Lebesgue measure in the free
coordinates; if there are no fixed sites (a complete torus), we impose
$\sum_iQ_iu_i=0$ to remove translations. Note that the changes of variables $u_i\mapsto Q_iu_i$ preserve these measures.

Recall from \eqref{eq:split} the scaled bond vector
$\zeta_e=(\log z)(Q_e^TD_eX-b)$. If the positions are $X_i=Y_i+(\log z)^{-1}Q_iu_i$
around prescribed mean positions $Y$, then $\zeta_e=d_e+D_eu$ with
$d_e=(\log z)(Q_e^TD_eY-b)$ fixed. For example, for $Q_e=\id$ and the
dilated lattice $Y_i=\vartheta+(1+\mu/\log z)i$ one gets $d_e=\mu b$. In these variables, the factor $r_e$ of \eqref{eq:split} depends on $\zeta_e$ only through
\begin{align*}
 s_e&=c_e+n_b\cdot D_eu &&\text{(the \textbf{lower margin}; }c_e=n_b\cdot d_e\text{)},\\
 q_\alpha+\ell_\alpha(D_eu)&,\quad \alpha=(e,d),\ d\in\cS
 &&\text{(the \textbf{upper arguments}; }\ell_\alpha(\zeta)=n_d\cdot\zeta,\ q_\alpha=\ell_\alpha(d_e)\text{)}.
\end{align*}
The quantities $L-q_\alpha-\ell_\alpha(D_eu)$ are the \textbf{upper
margins}.

The lower margin has a direct physical meaning: it is the gap between the
two disks, in units of $1/\log z$. Indeed, $Q_e^TD_eX=b+\zeta_e/\log z$ and $s_e=n_b\cdot
\zeta_e$, so $|D_eX|^2=4+4s_e/\log z+|\zeta_e|^2/(\log z)^2$, and therefore
\[
 |X_j-X_i|-2=\frac{s_e}{\log z}+O\Big(\frac{L^2}{(\log z)^2}\Big)\qquad\text{when }|\zeta_e|\le CL.
\]
In particular, positivity of the lower margin implies the hard-core
constraint $|D_eX|\ge2$ for this bond (Section~\ref{sec:geometry}).
The upper margins, by contrast, confine $\zeta_e$ to a hexagon of inradius $L$, that is,
the bond vector may deviate from its lattice value by at most about
$L/\log z$. These upper constraints are artificial: they come from the
splitting \eqref{eq:split}, and larger deviations are accounted for
separately, by frozen bonds. To compare different
mean positions one must be able to move the lower and the upper bounds
independently; this is why $c_e$ and $q_\alpha$ are treated below as
independent parameters. We also write
\[
 B_eu=n_b\cdot D_eu,\qquad\text{so that}\qquad s_e=c_e+B_eu .
\]
To first order, $B_eu$ is the change in the length of the bond $e$; it is the stretch of $e$ defined in Section~\ref{sec:geometry}.

To define the walls, let $\phi$ be the distribution function of the density proportional to
$e^{-1/x-1/(1-x)}$ on $(0,1)$; thus $\phi$ is smooth, $\phi=0$ on
$(-\infty,0]$ and $\phi=1$ on $[1,\infty)$. Put
\begin{equation}\label{s6:walls}
 V(s)=-\log\phi(s/\eps),\qquad C_\alpha(r)=-\log\phi(2-2r/L).
\end{equation}
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
 & lower wall $V(s)$, $s=$ lower margin & upper wall $C_\alpha(r)$, $r=$ upper argument\\
\midrule
$=+\infty$ & for $s\le0$ & for $r\ge L$\\
$=0$ & for $s\ge\eps$ & for $r\le L/2$\\
shape & convex, decreasing & convex, increasing\\
curvature & $V''\asymp\eps^{-2}$ on $\Ieps=[\eps/3,\eps/2]$ & $C_\alpha''\lesssim L^{-2}$ away from $r=L$\\
\bottomrule
\end{tabular}
\end{center}
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=3.9cm,y=0.55cm,font=\small]
  \fill[gray!30] (-0.22,0) rectangle (0,5.4);
  \node[font=\footnotesize,align=center] at (-0.11,3.2) {$+\infty$};
  \fill[blue!12] (1/3,0) rectangle (1/2,5.4);
  \draw[->] (-0.25,0) -- (1.45,0) node[below left=1pt] {$s$};
  \draw[->] (0,0) -- (0,5.8) node[left] {$V(s)$};
  \draw[very thick] plot coordinates {(0.2000,4.7773) (0.2067,4.5663) (0.2133,4.3674) (0.2200,4.1797) (0.2267,4.0021) (0.2333,3.8339) (0.2400,3.6743) (0.2467,3.5227) (0.2533,3.3785) (0.2600,3.2412) (0.2667,3.1102) (0.2733,2.9852) (0.2800,2.8658) (0.2867,2.7516) (0.2933,2.6422) (0.3000,2.5375) (0.3000,2.5375) (0.3143,2.3272) (0.3286,2.1345) (0.3429,1.9573) (0.3571,1.7940) (0.3714,1.6432) (0.3857,1.5036) (0.4000,1.3743) (0.4143,1.2543) (0.4286,1.1429) (0.4429,1.0393) (0.4571,0.9431) (0.4714,0.8536) (0.4857,0.7704) (0.5000,0.6931) (0.5143,0.6214) (0.5286,0.5549) (0.5429,0.4934) (0.5571,0.4365) (0.5714,0.3840) (0.5857,0.3359) (0.6000,0.2917) (0.6143,0.2514) (0.6286,0.2149) (0.6429,0.1819) (0.6571,0.1523) (0.6714,0.1259) (0.6857,0.1027) (0.7000,0.0824) (0.7143,0.0649) (0.7286,0.0500) (0.7429,0.0376) (0.7571,0.0275) (0.7714,0.0194) (0.7857,0.0131) (0.8000,0.0085) (0.8143,0.0051) (0.8286,0.0029) (0.8429,0.0015) (0.8571,0.0007) (0.8714,0.0003) (0.8857,0.0001) (0.9000,0.0000) (0.9143,0.0000) (0.9286,0.0000) (0.9429,0.0000) (0.9571,0.0000) (0.9714,-0.0000) (0.9857,0.0000) (1.0000,-0.0000) (1.0,0)} -- (1.4,0);
  \draw[->,thick] (0.215,5.0) -- (0.205,5.6);
  \foreach \x/\l in {0/0,1/\varepsilon} \draw (\x,0.12) -- (\x,-0.12) node[below] {$\l$};
  \draw (1/3,0.12) -- (1/3,-0.12); \draw (1/2,0.12) -- (1/2,-0.12);
  \node[below,font=\footnotesize] at (0.4167,-0.15) {$I_\varepsilon$};
  \node[align=left,font=\footnotesize,anchor=west] at (0.62,3.6) {lower wall:\\ steep near contact,\\ zero for $s\ge\varepsilon$};
\end{tikzpicture}\hspace{1.2em}%
\begin{tikzpicture}[x=5.0cm,y=0.55cm,font=\small]
  \fill[gray!30] (1,0) rectangle (1.14,5.4);
  \node[font=\footnotesize] at (1.07,3.2) {$+\infty$};
  \draw[->] (-0.03,0) -- (1.18,0) node[below left=1pt] {$r$};
  \draw[->] (0,0) -- (0,5.8) node[left] {$C_\alpha(r)$};
  \draw[very thick] (0,0) -- plot coordinates {(0.5,0) (0.5000,-0.0000) (0.5071,0.0000) (0.5143,-0.0000) (0.5214,0.0000) (0.5286,0.0000) (0.5357,0.0000) (0.5429,0.0000) (0.5500,0.0000) (0.5572,0.0001) (0.5643,0.0003) (0.5715,0.0007) (0.5786,0.0015) (0.5857,0.0029) (0.5928,0.0051) (0.6000,0.0085) (0.6072,0.0131) (0.6143,0.0194) (0.6215,0.0275) (0.6285,0.0376) (0.6357,0.0500) (0.6428,0.0649) (0.6500,0.0824) (0.6572,0.1027) (0.6643,0.1259) (0.6714,0.1523) (0.6785,0.1819) (0.6857,0.2149) (0.6928,0.2514) (0.7000,0.2917) (0.7071,0.3359) (0.7143,0.3840) (0.7214,0.4365) (0.7286,0.4934) (0.7357,0.5549) (0.7429,0.6214) (0.7500,0.6931) (0.7571,0.7704) (0.7643,0.8536) (0.7714,0.9431) (0.7785,1.0393) (0.7857,1.1429) (0.7929,1.2543) (0.8000,1.3743) (0.8072,1.5036) (0.8143,1.6432) (0.8215,1.7940) (0.8286,1.9573) (0.8357,2.1345) (0.8428,2.3272) (0.8500,2.5375) (0.8500,2.5375) (0.8534,2.6422) (0.8567,2.7516) (0.8600,2.8658) (0.8634,2.9852) (0.8667,3.1102) (0.8700,3.2412) (0.8733,3.3785) (0.8767,3.5227) (0.8800,3.6743) (0.8833,3.8339) (0.8866,4.0021) (0.8900,4.1797) (0.8933,4.3674) (0.8966,4.5663) (0.9000,4.7773)};
  \draw[->,thick] (0.892,5.0) -- (0.897,5.6);
  \foreach \x/\l in {0/0,0.5/{L/2},1/L} \draw (\x,0.12) -- (\x,-0.12) node[below] {$\l$};
  \node[align=left,font=\footnotesize,anchor=west] at (0.06,3.6) {upper wall:\\ zero for $r\le L/2$};
\end{tikzpicture}
\caption{The two walls of \eqref{s6:walls}, computed from the definition
of $\phi$. Left: the lower wall $V$ as a function of the lower margin $s$
(the scaled gap between two disks). It is infinite for $s\le0$, vanishes
identically for $s\ge\eps$, and is strongly curved on the window
$\Ieps=[\eps/3,\eps/2]$ (shaded), where $V''$ is between about $27\eps^{-2}$
and $73\eps^{-2}$. Right: an upper wall $C_\alpha$ as a function of the upper
argument $r$; it vanishes for $r\le L/2$ and blows up at $r=L$. Both are
convex (Lemma~\ref{s6:convex}). The vertical scale is cut off at $5$.}
\label{s6:fig:walls}
\end{figure}

For illustration, the walls are shown in Figure~\ref{s6:fig:walls}. Their convexity is proved in Lemma~\ref{s6:convex}. Near the singular end, the walls blow up like
$V(s)\approx\eps/s$; precisely,
$\phi(x)\sim x^2\phi'(x)$ as $x\downarrow0$, which gives
\begin{equation}\label{s6:Vderiv}
 |V^{(j)}(s)|\le C\eps^{-j}(1+V(s))^{2j},\qquad j=1,2,
\end{equation}
and, for $r<L$ and $j=1,2$, rescaling \eqref{s6:Vderiv} by \eqref{s6:walls} gives \[ |C_\alpha^{(j)}(r)|\le C_jL^{-j}\big(1+C_\alpha(r)\big)^{2j}\,\mathds{1}_{\{C_\alpha(r)>0\}} . \] (The derivatives cannot be bounded by a multiple of $C_\alpha$ itself: since $C_\alpha$ vanishes up to $r=L/2$, a bound $|C'_\alpha|\le KC_\alpha$ would force $C_\alpha$ to vanish beyond $L/2$ as well, by Gronwall's lemma.)

In addition, the cluster expansion of the earlier auxiliary rounds
(Section~\ref{a:S3}) produces terms $W_T$ indexed by connected sets $T$ of
sites. Each $W_T$ is a function of finitely many \textbf{arguments}: vectors
of the form $p+D_eu$ (bond increments) and matrices such as the relative
rotations $(\log z)(Q_v^TQ_i-\id)$ in the proof of Lemma~\ref{lem:diff}. For flexibility, we give every argument its own offset parameter, so that, for instance, the
relative rotations can be varied independently of the bond increments.
Moreover, we fix $C^2$ extensions of the $W_T$ to all values of their arguments,
such that $W_T$ and its first two derivatives are bounded by a number
$w_T\ge0$. Counting multiplicities, and including in $T$ the graph paths
along which the arguments are computed, these bounds satisfy, for all
fixed $a,b>0$,
\begin{equation}\label{eq:small}
 \sup_i\sum_{T\ni i}(1+\diam T)^a\sqrt{w_T}=o_z\big((\log\log z)^{-b}\big).
\end{equation}
Since $L=(\log\log z)^{1/40}$, it follows that local sums of the $w_T$ with any
fixed polynomial weight are bounded by a single number
\[
 \omega=o_z(L^{-m})\qquad\text{for every fixed }m .
\]
In particular, each first derivative of $\sum_TW_T$ with respect to the variables at one site is bounded by $\omega$, and its Hessian is bounded by $\omega$ in operator norm (in the metric introduced in Section~\ref{s6:main}), by summing squares with \eqref{eq:small}. The full gradient need not be small: with many small components, it can be of order $\sqrt N$ times the local bound. Only the local bounds and the bound on the Hessian are used below.

\begin{remark}\label{s6:smallremark}
In the proof of Lemma~\ref{lem:diff}, each term coming from round $l$
of the auxiliary procedure is bounded by $Ce^{-.85\gamma_\ar m_l}$. Moreover, the number of paths, possible centers and repeated arguments at one site is
bounded by a fixed power of the radius $R_l$, so the summation estimate
\eqref{eq:tail} gives \eqref{eq:small}.
\end{remark}

In summary, the parameters $P$ consist of the lower offsets $c_e$ ($e\in E_f$), the
upper offsets $q_\alpha$, and the offsets $p$ of all arguments of all
$W_T$. The energy is
\begin{equation}\label{s6:energy}
 H_P(u)=\sum_{e\in E_f}V\big(c_e+B_eu\big)
 +\sum_\alpha C_\alpha\big(q_\alpha+\ell_\alpha(D_eu)\big)+\sum_TW_T .
\end{equation}

Next, for a probability density $\nu$ with finite entropy
$\HH(\nu)=-\int\nu\log\nu$, finite second moment and finite expected
energy, put
\[
 \Phi_H(\nu)=\HH(\nu)-\E_\nu H
 \qquad(\text{entropy minus expected energy}).
\]
When the energy is clear from the context, we write $\Phi(\nu)$. (For
discrete variables, entropy is taken with respect to counting measure.)
The relative entropy is $\cD(\nu\mid\mu)=\int\log(d\nu/d\mu)\,d\nu$.

\begin{lemma}\label{s6:variational}
Let $\mu_h$ be the probability measure with density proportional to $e^{h\cdot u-H}$, and let $Z(h)=\int e^{h\cdot u-H(u)}\,du$ be its normalizing constant. Then, for every $\nu$ as above,
\begin{equation}\label{s6:gibbs}
 \log Z(h)=\Phi_H(\nu)+h\cdot\E_\nu u+\cD(\nu\mid\mu_h).
\end{equation}
Suppose the domain of integration is bounded and $e^{-H}$ is bounded below
by a positive constant near $u=0$. Then, $h\mapsto\log Z(h)$ has a unique
minimizer $h_*$, the measure $\mu=\mu_{h_*}$ is \textbf{centered}
($\E_\mu u=0$), and
\begin{equation}\label{eq:center}
 F(P)=\min_h\log\int e^{h\cdot u-H_P}\,du
     =\max_{\E_\nu u=0}\Phi_{H_P}(\nu).
\end{equation}
\end{lemma}

\begin{proof}
Identity \eqref{s6:gibbs} follows by writing out
$\cD(\nu\mid\mu_h)=-\HH(\nu)-h\cdot\E_\nu u+\E_\nu H+\log Z(h)$.
Moreover, the function $\log Z$ is convex: its gradient is $\E_{\mu_h}u$ and its
Hessian is the covariance matrix of $\mu_h$, which is positive definite
because $\mu_h$ charges a neighborhood of $0$. It is coercive: if
$e^{-H}\ge c$ on a ball $B_\rho(0)$, then the part of the ball where
$h\cdot u\ge\rho|h|/2$ has a fixed positive volume, so
$\log Z(h)\ge\rho|h|/2-C$. Hence, there is a unique minimizer $h_*$, and
$\nabla\log Z(h_*)=\E_{\mu}u=0$. If $\E_\nu u=0$, then \eqref{s6:gibbs}
gives $\log Z(h)\ge\Phi(\nu)$ for every $h$, with equality for $h=h_*$
and $\nu=\mu$.
\end{proof}

We call $h_*$ the \textbf{centering field} and $\mu_P$ (or $\mu$, when $P$ is fixed)
the \textbf{centered law}. As noted at the start of this section, $F(P)$ is the logarithm of the free volume available to the disks when their mean positions are prescribed; physically, $h_*$ is the Lagrange multiplier of the constraint
$\E u=0$: the external forces, one per disk, that are needed to hold
the disks at those mean positions. Finally, upper bounds for $F$ on unbounded domains can be proved first for bounded restrictions and then passed to the limit
(exhaustion).

\subsection{An estimate for differences from the mean}\label{geom:kernel}

We next record an elementary potential estimate, which is used repeatedly. Here, $D_ev=v(j)-v(i)$ is the ordinary difference
across a bond, and $v$ is extended affinely to each lattice triangle.

\begin{lemma}\label{s6:kernel}
Let $S$ be a square in lattice coordinates, or a rectangle of bounded aspect ratio in those coordinates, with integer corners and diameter comparable to $s\ge1$. We use the closed parallelogram spanned by its sites, including all its elementary triangles, and we let $\bar v$ be its area average; for a rectangular block, we use the rectangle spanned by its sites, and where the side length is specified only up to constants, we round outwards to lattice lines. For every lattice site $x\in S$,
\begin{equation}\label{s6:kernelbound}
 |v(x)-\bar v|\le C\int_S\frac{|\nabla v(y)|}{|x-y|}\,dy
 \le C\sum_{e\subset S}K(x,e)\,|D_ev|,\qquad
 K(x,e)=\frac1{1+\dist(x,e)} .
\end{equation}
More precisely, $v(x)-\bar v=\sum_e k_{x,e}\cdot D_ev$ is a linear
function of the differences, with coefficients $|k_{x,e}|\le CK(x,e)$.
The kernel satisfies
\begin{equation}\label{s6:rows}
 \sum_eK(x,e)\le Cs,\qquad \sum_xK(x,e)\le Cs,\qquad
 \sum_eK(x,e)^2\le C(1+\log s).
\end{equation}
The same bounds hold with $v$ extended by zero across fixed vertices.
They also hold on a bounded chain of squares of side comparable to $s$, each
overlapping the next in at least $cs^2$ sites, with $\bar v$ replaced by
the average over any set containing a fixed positive fraction of the
sites.
\end{lemma}

\begin{proof}
For $\xi\in S$, $v(x)-v(\xi)=-\int_0^{|\xi-x|}\nabla v(x+r\theta)\cdot\theta\,dr$
with $\theta=(\xi-x)/|\xi-x|$. Averaging over $\xi\in S$ and passing to polar
coordinates around $x$ (each ray has length $O(s)$) gives the first
inequality, and shows that $v(x)-\bar v$ is a linear functional of
$\nabla v$ (cf.~\cite[Lemma~7.16]{GT}). Moreover, on each triangle, $\nabla v$ is a linear function of the differences along two of its
edges, and $\int_\triangle|x-y|^{-1}dy\le C/(1+\dist(x,\triangle))$
since $|x-y|^{-1}$ is integrable in the plane. This gives the second
inequality and the bound on $k_{x,e}$. Finally, for \eqref{s6:rows}, note that there are $O(1+r)$ bonds at distance between $r$ and $r+1$ from $x$, so
the row sum is $\sum_{r\le Cs}(1+r)/(1+r)=O(s)$ and the sum of squares
is $\sum_{r\le Cs}(1+r)^{-1}=O(1+\log s)$; the column sums are
identical.

As for a chain of squares, it suffices to compare the means $\bar v_1,\bar v_2$
of two consecutive squares, which overlap in a set $O$ of at least $cs^2$
sites. Indeed, averaging the bounds $|v(x)-\bar v_m|\le C\sum_eK(x,e)|D_ev|$
($m=1,2$) over $x\in O$ and using the column sums,
\[
 |\bar v_1-\bar v_2|\le\frac C{|O|}\sum_e\Big(\sum_{x\in O}K(x,e)\Big)|D_ev|
 \le\frac Cs\sum_e|D_ev| .
\]
Every site $x$ and bond $e$ of the chain are at distance $O(s)$, so
$K(x,e)\ge c/s$, and the right side is at most $C\sum_eK(x,e)|D_ev|$ for
every $x$. Summing over the boundedly many links of the chain gives the
bound relative to the mean of any square, and the same argument (with $O$
replaced by the given set) handles the average over any set containing a fixed fraction of the sites. \end{proof} The lemma remains valid after a bi-Lipschitz change of coordinates with bounded constants. Indeed, if the domain, the triangulation and the values of $v$ are transported together by such a map, we pull the average back to $S$. The resulting density is bounded by $C/|S|$, so the same integration along rays gives the bound on the coefficients; the gradient norms, area elements and distances change by bounded factors, which gives \eqref{s6:kernelbound} and \eqref{s6:rows} on the image.

\subsection{The main theorem: variance and transport}\label{s6:main}
With the setting in place, we can state the main result of this section: the centered law is as well behaved as a Gaussian with bounded covariance, up to a factor $L$ in the transport inequality. Throughout, we allow an additional quadratic term $u^*Au/2$ in the energy, with
$0\le A\le C$, so as to include Gaussian penalties. Put
\begin{equation}\label{s6:coords}
 y=Ju=(Bu,\,A^{1/2}u),\qquad \cY=\operatorname{ran}J,\qquad K=J^*J=B^*B+A .
\end{equation}
Thus, $y$ lists the stretches $y_e=B_eu$ of all bonds, followed by the
block $A^{1/2}u$; we call the latter the \textbf{last block}. In these coordinates, the lower margin of $e$ is the affine function $s_e=c_e+y_e$ of $y$. Accordingly, all gradients, Hessians and transport distances below are taken in the Euclidean metric
of $y$, and laws of $u$ are identified with laws on $\cY$ via $J$.

We make the following hypotheses.
\begin{enumerate}[label=(\roman*)]
\item\label{s6:H1} \emph{Coercivity.} The map $D:u\mapsto(D_eu)_e$ is
  injective and $|Du|\le C|Bu|$: full increments are controlled by
  stretches. In particular, $J$ is injective and $|Du|\le C|y|$. (On the
  triangular lattice this is Lemma~\ref{lem:shell}; for the
  coordinates used in Sections~\ref{tra:sec}--\ref{sec:trial}, it is
  Lemma~\ref{str:korn}.)
\item\label{s6:H2} \emph{Locally flat coordinates.} Around each free
  site there is a lattice ball of large radius on which, in suitable
  orthonormal site coordinates, $D_eu=(\id+O(\delta))(u_j-u_i)$, where
  $\delta L=o(1)$. Here, displacements are extended by zero across fixed sites, and on complete tori translations are projected out. (This is
  provided by the lattice coordinates of Section~\ref{geom:charts}; there
  $\delta=(\log\log z)^{-A'}$ with $A'$ large, while $L=(\log\log z)^{1/40}$.)
\item\label{s6:H3} \emph{Small interactions.} \eqref{eq:small} holds
  (see Remark~\ref{s6:smallremark}).
\item\label{s6:H4} \emph{Parameter range.} $|c_e-2|\le c_*$ for a small
  constant $c_*$, and $|q_\alpha|\le L/4$. (In Section~\ref{sec:pressure}, the parameters are $c_e=2\mu$ with $\mu$ close to one, and
  $|q_\alpha|\le2\mu$.)
\end{enumerate}
Throughout, $c,C$ denote constants that do not depend on $z$, on the
graph or its size, or on the boundary condition; ``for large $z$'' also
means that the radii of the balls in hypothesis \ref{s6:H2} are large.

\begin{theorem}\label{reg:main}
Assume hypotheses \ref{s6:H1}--\ref{s6:H4}, and let $\mu$ be the centered law,
viewed as a law on $\cY$. For large $z$:
\begin{enumerate}[label=(\alph*)]
\item \emph{Poincar\'e and transport inequalities.} For smooth $f$ and
  every probability measure $\nu$ on $\cY$,
  \begin{equation}\label{reg:func}
   \Var_\mu f\le C\,\E_\mu|\nabla_yf|^2,\qquad
   W_2^2(\mu,\nu)\le CL\,\cD(\nu\mid\mu),
  \end{equation}
  where $W_2^2(\mu,\nu)$ is the minimal mean squared distance over
  couplings of $\mu$ and $\nu$.
\item \emph{Small margins.} For $0<r<1$,
  \[
   \P(s_e<r)\le C\sqrt r,\qquad
   \P\Big(1-\frac{q_\alpha+\ell_\alpha(D_eu)}L<r\Big)\le Ce^{-c/r}.
  \]
  If $n$ bonds each have a free endpoint that is not an endpoint of any
  of the other $n-1$ bonds (for instance, $n$ disjoint bonds), the
  probability that each of them satisfies one of these two events is at
  most $(Cr^c)^n$.
\item \emph{Moments of the walls.} For $j=1,2$,
  \[
   \big\|V^{(j)}(s_e)\big\|_{L^4(\mu)}\le C\eps^{-2},\qquad
   \big\|C_\alpha^{(j)}\big(q_\alpha+\ell_\alpha(D_eu)\big)\big\|_{L^4(\mu)}\le Ce^{-cL}.
  \]
  The same bounds hold for the derivatives evaluated at any point of the
  segment between two arguments of the same potential, when the two
  arguments are coupled in any way and each is distributed according to
  a centered law to which the theorem applies.
\end{enumerate}
\end{theorem}

The theorem thus says that the centered law is as well behaved as a
uniformly log-concave measure in the bond stretches, although the walls are
flat almost everywhere: fluctuations are controlled by the stretches with
constants that do not depend on the number of disks, and a margin is
rarely small, even jointly for many bonds.

\begin{remark}\label{s6:whyL}
The transport inequality follows, by the Otto--Villani theorem, from a
logarithmic Sobolev inequality, whose constant is shown below to be
$O(L)$; the Poincar\'e constant is $O(1)$. This difference reflects the shape of the distribution of a gap. In the simplest model, a single gap
$s\ge0$ with a hard wall at $0$ and prescribed mean $c$ (see Remark~\ref{s6:contactdensity}), the law of maximal entropy is exponential with mean
$c$. An exponential variable satisfies a Poincar\'e inequality, with
constant $4c^2$, but no log-Sobolev inequality: a log-Sobolev inequality
with constant $\CLS$ forces Gaussian tails,
$\P(s-\E s\ge r)\le e^{-r^2/(2\CLS)}$ (Herbst's argument). If the gap is
truncated at $L$, as the upper walls do here, a log-Sobolev inequality
holds again, but comparing the exponential tail $\P(s\ge c+r)\approx e^{-1-r/c}$
with the Gaussian bound for $r$ up to $L$ shows that its constant is at
least of order $L$ (and the one-dimensional criterion of Bobkov and
G\"otze shows that it is also at most of order $L$). In the two-dimensional system, the margins have tails that are at most
exponential, with rate $\lambda_e$ (Lemma~\ref{s6:firstderiv}). The
one-dimensional model therefore suggests that the factor $L$ in
\eqref{reg:func} is the true behavior rather than an artifact of the
proof.
\end{remark}

The proof occupies Sections~\ref{s6:prelim}--\ref{s6:variations}. Throughout the proof, we assume that there is at least one free site, and we write $\CP\le\CLS$ for the optimal
Poincar\'e and logarithmic Sobolev constants of $\mu$ in the metric of
$y$, with the normalization
\[
 \Var_\mu f\le\CP\,\E|\nabla f|^2,\qquad
 \Ent_\mu(f^2)=\E\Big[f^2\log\frac{f^2}{\E f^2}\Big]\le2\CLS\,\E|\nabla f|^2 .
\]
We first prove $\CP\le C$ and $\CLS\le CL$ under the \textbf{bootstrap
hypothesis}
\[
 \textbf{(BH)}\qquad \CLS\le L^{3/2},
\]
and then remove (BH) by a continuity argument (Section~\ref{s6:lsi}). This hypothesis is used only to make the following quantities small:
\begin{equation}\label{s6:small}
 \omega\CLS=o(1),\qquad \CLS/L^2=o(1),\qquad \kappa\CLS^3=o(1)\ \text{ for }\kappa=L^{-6}.
\end{equation}
The steps are:
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Section & Step & Output\\
\midrule
\ref{s6:prelim} & convexity; transport inequality; midpoint inequality & \eqref{reg:ot}, tail bounds\\
 & margins and site forces; several short intervals & Lemma~\ref{s6:sites}, \eqref{reg:tiny}\\
\ref{s6:contact} & moving one bond to contact & inequality \eqref{reg:trace}\\
\ref{s6:poincare} & Bochner identity, Gaussian localization, KLS & $\CP\le C$\\
\ref{s6:lsi} & extremal function and transport; continuity & $\CLS\le CL$, (BH) removed\\
\ref{s6:variations} & consequences & Theorem~\ref{reg:main}(b,c), derivatives of $F$\\
\bottomrule
\end{tabular}
\end{center}

Moreover, several steps (existence of eigenfunctions and extremals, Bochner's
identity) are carried out on bounded smooth convex domains and then passed
to the limit. The constraint set $\{$all lower and upper margins $>0\}$ is convex, being an intersection of half-spaces in $y$. If there are $N_{\rm c}$ such inequalities, let
\[
 \Omega^{(m)}=\Big\{\textstyle\sum_k 1/(\text{margin}_k)\le m\Big\},
 \qquad m\ge N_{\rm c}/d,
\]
which are smooth convex sublevel sets increasing to the constraint set;
note that $\{\text{all margins}\ge d\}\subset\Omega^{(m)}$. On each
$\Omega^{(m)}$, we recenter the restricted measure by a field as in
Lemma~\ref{s6:variational}. Moreover, we choose $d=o(\eps)$ so small that the
probability that some margin is below $2d$ is at most $e^{-L}$; this
holds uniformly in $m$ (and after adding $\tau|y|^2/2$, $0\le\tau\le1$,
as in Section~\ref{s6:lsi}) by bounded convergence and the coercivity in
Lemma~\ref{s6:variational}. Accordingly, the motions of Section~\ref{s6:contact} are only started outside this exceptional set, so they never leave $\Omega^{(m)}$.
Finally, the passage to the limit $m\to\infty$ is discussed at the end of
Section~\ref{s6:lsi}.

\subsection{First consequences of convexity}\label{s6:prelim}

Everything in this section rests on the convexity of the walls, which we record first.

\begin{lemma}\label{s6:convex}
$V$ and $C_\alpha$ are convex. Consequently, $-\log$ of the density of
$\mu$ is the sum of a convex function (walls, quadratic term, linear
field) and $\sum_TW_T$, whose Hessian is at least $-\omega$ in the metric
of $y$.
\end{lemma}

\begin{proof}
$-\log\phi'(x)=1/x+1/(1-x)+{\rm const}$ is convex on $(0,1)$, so $\phi'$
is log-concave. Moreover, the distribution function of a log-concave density is log-concave (Pr\'ekopa \cite{Prekopa}), so $-\log\phi$ is convex, and $V$
and $C_\alpha$ are compositions of $-\log\phi$ with affine maps. Finally, the bound on $\sum_TW_T$ was noted after \eqref{eq:small}.
\end{proof}

Convexity enters most of the proofs through the following inequality, which compares the entropy and the energy of a law with those of the reference measure along an optimal transport map.

\begin{lemma}\label{s6:ot}
Let $\nu$ be a probability measure on the approximating domain with
$\cD_0=\cD(\nu\mid\mu)<\infty$. Let $p_\mu$ be the density of $\mu$, let
$\cT$ be the optimal (Brenier) transport map from $\mu$ to $\nu$, and put
$U=\cT-y$ and $N=D_{\rm ac}\cT-\id$, where $D_{\rm ac}\cT$ and $D^s\cT$ are
the absolutely continuous and singular parts of the distributional
derivative of $\cT$. Then, $\E|U|^2\le2\CLS\cD_0$ \cite{OV,GL}, and with
$\Delta_V=V(\cT)-V(y)-\nabla V(y)\cdot U\ge0$ the convexity remainder of
each convex term $V$ of the energy (walls and quadratic term),
\begin{equation}\label{reg:ot}
 \E\tr\big[N-\log(\id+N)\big]+\int p_\mu\,d\tr D^s\cT+\sum_V\E\Delta_V
 \le\cD_0+\tfrac{\omega}2\E|U|^2 .
\end{equation}
\end{lemma}

\begin{proof}
The bound $\E|U|^2=W_2^2(\mu,\nu)\le2\CLS\cD_0$ is the Otto--Villani
theorem. By the Monge--Amp\`ere change of variables \cite{AG,McCann},
\[
 \cD_0=\E_\mu\log\frac{p_\mu(y)}{p_\mu(\cT(y))\det(\id+N(y))} .
\]
Write $-\log p_\mu=\sum_VV+\sum_TW_T-h_*\cdot u+{\rm const}$. Next, expanding each convex $V$ to first order around $y$ with remainder $\Delta_V$, and
using that the Hessian of $\sum W_T$ is at least $-\omega$,
\[
 \log\frac{p_\mu(y)}{p_\mu(\cT y)}\ge-\nabla\log p_\mu(y)\cdot U+\sum_V\Delta_V-\tfrac\omega2|U|^2 .
\]
We claim that \[
 \E[-\nabla\log p_\mu\cdot U]=\int-\nabla p_\mu\cdot U\,dy\ \ge\ \int
 p_\mu\,d\operatorname{div}U,\qquad \operatorname{div}U=\tr N+\tr D^s\cT
 \ \text{(as measures)}.
\]
This is an integration by parts on the convex domain $\Omega$ in which
the boundary term has a sign. To justify it, let
$\chi_k=\min(1,k\dist(y,\partial\Omega))$. Then,
$\int\chi_k(-\nabla p_\mu)\cdot U=\int p_\mu\chi_k\,d\operatorname{div}U
+\int p_\mu\nabla\chi_k\cdot U$. Moreover, the gradient $\nabla\chi_k$ vanishes off the strip $\{\dist(y,\partial\Omega)<1/k\}$, and on it
$\nabla\chi_k\cdot U\ge-1$: if $n$ is the outer normal at the boundary
point nearest to $y$, then $\nabla\chi_k=-kn$, and since the target
$\cT(y)$ lies in the convex set $\Omega$, $n\cdot(\cT(y)-y)\le\dist(y,\partial\Omega)<1/k$.
In addition, the measure of the strip tends to zero as $k\to\infty$. Since $D\cT\ge0$ as a matrix-valued measure, $\operatorname{div}U\ge-\dim\cY$, and monotone convergence gives the claim. Finally, $\log\det(\id+N)=\tr\log(\id+N)$,
since $\id+N$ is symmetric and nonnegative. Combining these facts gives
\eqref{reg:ot}.
\end{proof}

Note that all three terms on the left of \eqref{reg:ot} are nonnegative:
$x-\log(1+x)\ge0$, $D^s\cT\ge0$, and $\Delta_V\ge0$. Moreover, under (BH), $\omega\E|U|^2/2\le\omega\CLS\cD_0=o(\cD_0)$, so \eqref{reg:ot} says that
each of them is $O(\cD_0)$. This is the form in which it is used.

\begin{lemma}\label{s6:midpoint}
For compact sets $\mathsf A,\mathsf B$ of positive measure,
\[
 \mu\big(\tfrac12(\mathsf A+\mathsf B)\big)\ge\big(\mu(\mathsf A)\mu(\mathsf B)\big)^{(1+\omega\CLS)/2}.
\]
\end{lemma}

\begin{proof}
Let $\mu_{\mathsf A},\mu_{\mathsf B}$ be $\mu$ conditioned on $\mathsf
A,\mathsf B$, and let $\rho$ be the midpoint of the optimal transport
interpolation between them; $\rho$ is supported on
$\frac12(\mathsf A+\mathsf B)$. Since the potential of $\mu$ has Hessian
$\ge-\omega$, relative entropy is $(-\omega)$-convex along this
interpolation \cite{McCann}:
\[
 \cD(\rho\mid\mu)\le\tfrac12\big[\cD(\mu_{\mathsf A}\mid\mu)+\cD(\mu_{\mathsf B}\mid\mu)\big]
 +\tfrac\omega8W_2^2(\mu_{\mathsf A},\mu_{\mathsf B}).
\]
Here, $\cD(\mu_{\mathsf A}\mid\mu)=-\log\mu(\mathsf A)$, and by the
triangle inequality through $\mu$ and the Otto--Villani bound,
$W_2^2(\mu_{\mathsf A},\mu_{\mathsf B})\le4\CLS(-\log\mu(\mathsf
A)-\log\mu(\mathsf B))$. Finally, a measure supported on a set $S$ has relative entropy at least $-\log\mu(S)$; combining these facts gives the claim.
\end{proof}

A first consequence is that linear functionals and the margins have light tails.

\begin{corollary}\label{s6:tails}
Let $X$ be an affine function of $y$ and $\theta(r)=\P(|X|\ge r)$. If
$\theta(1)\le1/32$, then $\theta(2r+1)\le2\,\theta(r)^{3/2}$ for every
$r\ge0$. Consequently, $\theta(r)\le C\exp(-cr^{0.58})$, and all fixed
moments of $X$ are bounded.
\end{corollary}

\begin{proof}
Let $\theta_\pm(r)=\P(\pm X\ge r)$, so $\theta=\theta_++\theta_-$. We apply Lemma~\ref{s6:midpoint} with $\mathsf A=\{X\ge2r+1\}$ and $\mathsf
B=\{|X|\le1\}$. Since $X$ is affine, $X\ge r$ on $\frac12(\mathsf
A+\mathsf B)$, so $\theta_+(r)\ge(\theta_+(2r+1)\mu(\mathsf
B))^{(1+\omega\CLS)/2}$. As $\omega\CLS\le1/3$, the exponent satisfies
$2/(1+\omega\CLS)\ge3/2$, and since $\mu(\mathsf B)\ge31/32$,
\[
 \theta_+(2r+1)\le\tfrac{32}{31}\,\theta_+(r)^{3/2}.
\]
The same holds for $\theta_-$. Adding these bounds, and using $a^{3/2}+b^{3/2}\le(a+b)^{3/2}$,
gives $\theta(2r+1)\le\frac{32}{31}\theta(r)^{3/2}\le2\theta(r)^{3/2}$.
As for the decay, put $r_0=1$, $r_{k+1}=2r_k+1$ (so $r_k=2^{k+1}-1$) and
$a_k=\log(1/\theta(r_k))$. Then, $a_0\ge\log32$ and $a_{k+1}\ge\frac32a_k-\log2$,
so $a_k\ge c(3/2)^k$; that is, $\theta(r_k)\le\exp(-c(3/2)^k)=\exp(-c'r_k^{\log_2(3/2)})$
with $\log_2(3/2)>0.58$. Finally, monotonicity of $\theta$ fills in the values between the $r_k$.
\end{proof}

Next, we show that the walls at a single site are rarely active, and that the centering field is bounded.

\begin{lemma}\label{s6:sites}
Assume (BH).
\begin{enumerate}[label=(\alph*)]
\item Each lower margin $s_e$ has bounded moments, and
  $\P(s_e<r)\to0$ as $r\downarrow0$, uniformly in $e$ and in the size of
  the graph.
\item For every $\eta>0$, there is $c(\eta)>0$ such that, with probability
  at least $1-\eta$, all lower margins of bonds incident to a given site
  exceed $c(\eta)$ and all its upper arguments are at most $3L/8$.
\item Let $\Gamma_i=(h_*-Au)_i$ be the \textbf{force} at the free site $i$.
  Then, $\Gamma_i$ has bounded moments, and $|(h_*)_i|\le C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\mu$ is centered and $s_e=c_e+y_e$ is affine,
$\E s_e=c_e\approx2$. As $s_e\ge0$, Markov's inequality gives
$\P(s_e\ge32c_e)\le1/32$, so Corollary~\ref{s6:tails} applies to
$X=s_e/(32c_e)$ and bounds all moments. For the lower tail, let $\theta(r)=\P(s_e\ge r)$. Then, we apply Lemma~\ref{s6:midpoint} with $\mathsf A=\{s_e\ge2r\}$ and $\mathsf B$ the whole domain; since
$s_e\ge0$ on the domain, $s_e\ge r$ on $\frac12(\mathsf A+\mathsf B)$, so $\theta(2r)\le\theta(r)^{3/2}$. Consequently, \[ c_e=\E s_e=\int_0^\infty\theta(x)\,dx
 \le r\Big(1+\sum_{k\ge0}2^k\theta(r)^{(3/2)^k}\Big).
\]
If $\theta(r)\le1-\eta$, the sum is bounded by a constant depending on
$\eta$, which contradicts $c_e\approx2$ when $r$ is small. Hence,
$\theta(r)\to1$, that is, $\P(s_e<r)\to0$, uniformly.

(b) The lower margins follow from (a). For the upper arguments $q_\alpha+\ell_\alpha(D_eu)$, recall that $|q_\alpha|\le L/4$, and that $\E|D_eu|^2\le C\CP\le C\CLS=o(L^2)$, by hypothesis \ref{s6:H1}, the Poincar\'e inequality and \eqref{s6:small}; Chebyshev's inequality therefore gives
$|\ell_\alpha(D_eu)|\le L/8$ with high probability.

(c) On the event in (b) with $\eta=1/64$, all walls incident to $i$ are flat (equal to zero) along translations of site $i$ by a small fixed distance $a$: the lower margins stay above $c(\eta)-Ca\ge\eps$ and the upper arguments stay below $L/2$. On the further event that all margins exceed $2d$, which fails with probability at most $e^{-L}$ by the choice of $d$, the translated points stay in the approximating domain. Then, along such a translation in direction $w$, the logarithm of the density changes by $a\,\Gamma_i\cdot w+O(a^2)+O(a\omega)$
(the centering field, the quadratic term, and the $W_T$). Choosing $w$ among the four
coordinate directions so that $\Gamma_i\cdot w\ge|\Gamma_i|/2$, the
translated set has probability at least $e^{ca|\Gamma_i|-C}$ times that
of the original set. Since probabilities are at most one,
$\P(|\Gamma_i|\ge r)\le1/64+e^{-L}+4e^{-cr+C}$. Finally, Corollary~\ref{s6:tails}, applied to each component of $\Gamma_i/r_0$, a scalar affine function, for a suitable $r_0$, bounds all moments, and $|(h_*)_i|=|\E\Gamma_i|\le C$ because $\E u=0$. (On a complete torus, the translation is followed by the projection removing
the mean.)
\end{proof}

The following estimate bounds the probability that several margins are small at the same time. It is the main input to the construction, in the next subsection, of motions that bring a bond into contact.

\begin{lemma}\label{s6:tiny}
Assume (BH). Let $S$ be a set of bonds such that each $e\in S$ has a free
endpoint $i_e$ that is not an endpoint of any other bond of $S$, and let
$I_e$ ($e\in S$) be intervals. Then,
\begin{equation}\label{reg:tiny}
 \P\big(s_e\in I_e\ \text{for all }e\in S\big)\le\prod_{e\in S}\big(C|I_e|\big)^{1/2}.
\end{equation}
\end{lemma}

The idea of the proof is to condition $\mu$ on the event in \eqref{reg:tiny} and to transport $\mu$ to
the conditioned law. Then, along the direction that moves only the site $i_e$, the transport map must squeeze a stretch of typical length one into the
interval $I_e$, so the corresponding diagonal entry of its Jacobian is
about $|I_e|$. The log-Jacobian term in \eqref{reg:ot} then costs about
$\log(1/|I_e|)$ per bond, and \eqref{reg:ot} says that the total cost is
at most the relative entropy $-\log\P(\text{event})$.

\begin{proof}
We may assume $C|I_e|\le1$ for all $e$ and that the event $\mathfrak E$ in
\eqref{reg:tiny} has positive probability. Next, let $\nu=\mu(\cdot\mid\mathfrak E)$, so that $\cD_0=\cD(\nu\mid\mu)=-\log\mu(\mathfrak E)$.

We first choose coordinates adapted to $S$. For $e\in S$, let $v_e$ be the displacement that moves only the site $i_e$,
by a bounded vector chosen so that $B_ev_e=1$. By the assumption on $S$,
$B_{e'}v_e=0$ for $e'\in S\setminus\{e\}$. We then put $w_e=Jv_e$. Since the
selected stretches $y\mapsto(y_e)_{e\in S}$ map $w_e$ to the unit vector
$\delta_e$, every $y\in\cY$ decomposes uniquely as
$y=\sum_{e\in S}y_e\,w_e+k$ with $k$ in the kernel of this map. We use $\xi=((y_e)_{e\in S},k)$ as linear coordinates, with an orthonormal basis
on the kernel. The fields $v_e$ are supported near $i_e$ and their supports overlap boundedly, so the matrix $V$ with columns $v_e$ satisfies $\|V\|\le C$. (The vectors $w_e=Jv_e$ themselves need not have bounded support, since $A^{1/2}$ need not be local.) Projecting away translations is contractive and $\|J\|\le C$, so $(JV)(JV)^*\preceq C\id$; with the bounded right inverse, $y\mapsto\xi$ is therefore bi-Lipschitz with constants independent of the size of the graph. In these coordinates, a translation along the $\xi_e$-axis is a motion of the single site $i_e$, and it
changes $s_e$ at unit rate and no other selected margin.

In these coordinates, we transport $\mu$ to the conditioned law. Precisely, let $\cT$ be the optimal transport map from $\mu$ to $\nu$ for the
quadratic cost in the coordinates $\xi$. Because the metrics are
uniformly equivalent, $\mu$ is still $(-C\omega)$-convex and has
log-Sobolev constant $\le C\CLS$ in the $\xi$ metric, so
Lemma~\ref{s6:ot} holds in these coordinates with $\omega$ replaced by
$C\omega$, and gives
\begin{equation}\label{s6:tiny1}
 \E\tr[N-\log(\id+N)]\le(1+C\omega\CLS)\cD_0 .
\end{equation}

The transport map is monotone along the axes: $\cT=\nabla\varphi$ with $\varphi$ convex, so on almost every line parallel
to the $\xi_e$-axis, the coordinate $\cT_e$ is nondecreasing, and it takes
values in $I_e-c_e$ because $\nu$ is supported in $\{s_e\in\bar
I_e\}$. By Alexandrov's theorem and Fubini, the a.e.\ derivative
$(D_{\rm ac}\cT)_{ee}=\partial_{\xi_e}\cT_e\ge0$ therefore integrates to
at most $|I_e|$ along almost every such line.

Averaging over small translations turns this into a bound in expectation. By Lemma~\ref{s6:sites}, the set $G_e^0$ of points at which all margins
at $i_e$ (including $s_e$) exceed a fixed constant, all upper arguments at $i_e$ are at most $3L/8$, $|\Gamma_{i_e}|$ is bounded and all margins exceed $2d$ has probability at least $7/8$: the first three conditions fail with probability at most $1/16$ by Lemma~\ref{s6:sites}, and the last fails with probability at most $e^{-L}\le1/16$. Moreover, for $y\in G_e^0$ and $0\le \tau\le \tau_0$ ($\tau_0$
small and fixed), the walls at $i_e$ remain flat along $y+\tau w_e$, so
$p_\mu(y)\le C\,p_\mu(y+\tau w_e)$. Hence, with $f=(D_{\rm ac}\cT)_{ee}$,
\[
 \int_{G_e^0}f\,p_\mu\,d\xi
 \le\frac C{\tau_0}\int_0^{\tau_0}\!\!\int f(\xi)\,p_\mu(\xi+\tau\delta_e)\,d\xi\,d\tau
 =\frac C{\tau_0}\int p_\mu(\xi)\int_0^{\tau_0}f(\xi-\tau\delta_e)\,d\tau\,d\xi
 \le\frac{C|I_e|}{\tau_0},
\]
using the monotonicity along the axes in the last inequality.

It remains to combine these bounds by Hadamard's and Jensen's inequalities. To this end, let $\psi_0(x)=x-1-\log x\ge0$. Recall that, for a symmetric nonnegative matrix, Hadamard's inequality $\det\le\prod(\text{diagonal entries})$ gives
$\tr[N-\log(\id+N)]\ge\sum_{e\in S}\psi_0\big((\id+N)_{ee}\big)$. Moreover, on $G_e^0$, the conditional mean of $(\id+N)_{ee}$ is at most
$C|I_e|/\mu(G_e^0)\le C'|I_e|$ by the averaging over translations. Since $\psi_0$ is convex and
decreasing on $(0,1]$, Jensen's inequality gives
$\E\psi_0((\id+N)_{ee})\ge\frac78\big(\log\frac1{C'|I_e|}-1\big)$.
Inserting this into \eqref{s6:tiny1}, we obtain
\[
 \tfrac78\sum_{e\in S}\log\frac1{eC'|I_e|}\le(1+C\omega\CLS)\cD_0
 =-(1+C\omega\CLS)\log\mu(\mathfrak E).
\]
Since $\frac78/(1+C\omega\CLS)\ge\frac12$, this is \eqref{reg:tiny}.
\end{proof}

\subsection{Moving a bond to contact}\label{s6:contact}
We now come to the mechanism that makes the crystal stiff. Each lower wall is flat except in a window of width $\eps$ near contact,
so it contributes curvature only through configurations in which the bond
is (nearly) in contact. The key observation, however, is that such configurations are accessible: with probability close to one, a bond can be brought to
contact by moving a bounded number of nearby disks, without
disturbing any other constraint. Throughout, we write
\[
 \Ieps=[\eps/3,\eps/2],\qquad\text{on which}\qquad V''\ge c\eps^{-2},\quad
 -V'\ge c\eps^{-1},\quad V\le C .
\]

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.66,font=\small,>=stealth]
  \fill[gray!22] plot[smooth cycle,tension=0.8] coordinates {(3.200,0.000) (2.405,1.100) (1.950,2.511) (0.500,2.350) (-0.475,1.689) (-1.795,1.325) (-2.550,0.000) (-1.492,-1.150) (-0.775,-2.208) (0.500,-2.050) (1.925,-2.468) (2.622,-1.225)};
  \draw[gray!70] plot[smooth cycle,tension=0.8] coordinates {(3.200,0.000) (2.405,1.100) (1.950,2.511) (0.500,2.350) (-0.475,1.689) (-1.795,1.325) (-2.550,0.000) (-1.492,-1.150) (-0.775,-2.208) (0.500,-2.050) (1.925,-2.468) (2.622,-1.225)};
  \draw[gray!45,line width=0.3pt] (-4.500,-4.330) -- (-3.500,-4.330);
  \draw[gray!45,line width=0.3pt] (-4.500,-4.330) -- (-4.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-4.500,-4.330) -- (-5.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-3.500,-4.330) -- (-2.500,-4.330);
  \draw[gray!45,line width=0.3pt] (-3.500,-4.330) -- (-3.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-3.500,-4.330) -- (-4.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-2.500,-4.330) -- (-1.500,-4.330);
  \draw[gray!45,line width=0.3pt] (-2.500,-4.330) -- (-2.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-2.500,-4.330) -- (-3.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-1.500,-4.330) -- (-0.500,-4.330);
  \draw[gray!45,line width=0.3pt] (-1.500,-4.330) -- (-1.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-1.500,-4.330) -- (-2.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-0.500,-4.330) -- (0.500,-4.330);
  \draw[gray!45,line width=0.3pt] (-0.500,-4.330) -- (0.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-0.500,-4.330) -- (-1.000,-3.464);
  \draw[gray!45,line width=0.3pt] (0.500,-4.330) -- (1.500,-4.330);
  \draw[gray!45,line width=0.3pt] (0.500,-4.330) -- (1.000,-3.464);
  \draw[gray!45,line width=0.3pt] (0.500,-4.330) -- (0.000,-3.464);
  \draw[gray!45,line width=0.3pt] (1.500,-4.330) -- (2.500,-4.330);
  \draw[gray!45,line width=0.3pt] (1.500,-4.330) -- (2.000,-3.464);
  \draw[gray!45,line width=0.3pt] (1.500,-4.330) -- (1.000,-3.464);
  \draw[gray!45,line width=0.3pt] (2.500,-4.330) -- (3.500,-4.330);
  \draw[gray!45,line width=0.3pt] (2.500,-4.330) -- (3.000,-3.464);
  \draw[gray!45,line width=0.3pt] (2.500,-4.330) -- (2.000,-3.464);
  \draw[gray!45,line width=0.3pt] (3.500,-4.330) -- (4.500,-4.330);
  \draw[gray!45,line width=0.3pt] (3.500,-4.330) -- (4.000,-3.464);
  \draw[gray!45,line width=0.3pt] (3.500,-4.330) -- (3.000,-3.464);
  \draw[gray!45,line width=0.3pt] (4.500,-4.330) -- (5.500,-4.330);
  \draw[gray!45,line width=0.3pt] (4.500,-4.330) -- (5.000,-3.464);
  \draw[gray!45,line width=0.3pt] (4.500,-4.330) -- (4.000,-3.464);
  \draw[gray!45,line width=0.3pt] (5.500,-4.330) -- (6.000,-3.464);
  \draw[gray!45,line width=0.3pt] (5.500,-4.330) -- (5.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-5.000,-3.464) -- (-4.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-5.000,-3.464) -- (-4.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-4.000,-3.464) -- (-3.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-4.000,-3.464) -- (-3.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-4.000,-3.464) -- (-4.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-3.000,-3.464) -- (-2.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-3.000,-3.464) -- (-2.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-3.000,-3.464) -- (-3.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-2.000,-3.464) -- (-1.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-2.000,-3.464) -- (-1.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-2.000,-3.464) -- (-2.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-1.000,-3.464) -- (0.000,-3.464);
  \draw[gray!45,line width=0.3pt] (-1.000,-3.464) -- (-0.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-1.000,-3.464) -- (-1.500,-2.598);
  \draw[gray!45,line width=0.3pt] (0.000,-3.464) -- (1.000,-3.464);
  \draw[gray!45,line width=0.3pt] (0.000,-3.464) -- (0.500,-2.598);
  \draw[gray!45,line width=0.3pt] (0.000,-3.464) -- (-0.500,-2.598);
  \draw[gray!45,line width=0.3pt] (1.000,-3.464) -- (2.000,-3.464);
  \draw[gray!45,line width=0.3pt] (1.000,-3.464) -- (1.500,-2.598);
  \draw[gray!45,line width=0.3pt] (1.000,-3.464) -- (0.500,-2.598);
  \draw[gray!45,line width=0.3pt] (2.000,-3.464) -- (3.000,-3.464);
  \draw[gray!45,line width=0.3pt] (2.000,-3.464) -- (2.500,-2.598);
  \draw[gray!45,line width=0.3pt] (2.000,-3.464) -- (1.500,-2.598);
  \draw[gray!45,line width=0.3pt] (3.000,-3.464) -- (4.000,-3.464);
  \draw[gray!45,line width=0.3pt] (3.000,-3.464) -- (3.500,-2.598);
  \draw[gray!45,line width=0.3pt] (3.000,-3.464) -- (2.500,-2.598);
  \draw[gray!45,line width=0.3pt] (4.000,-3.464) -- (5.000,-3.464);
  \draw[gray!45,line width=0.3pt] (4.000,-3.464) -- (4.500,-2.598);
  \draw[gray!45,line width=0.3pt] (4.000,-3.464) -- (3.500,-2.598);
  \draw[gray!45,line width=0.3pt] (5.000,-3.464) -- (6.000,-3.464);
  \draw[gray!45,line width=0.3pt] (5.000,-3.464) -- (5.500,-2.598);
  \draw[gray!45,line width=0.3pt] (5.000,-3.464) -- (4.500,-2.598);
  \draw[gray!45,line width=0.3pt] (6.000,-3.464) -- (5.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-4.500,-2.598) -- (-3.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-4.500,-2.598) -- (-4.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-4.500,-2.598) -- (-5.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-3.500,-2.598) -- (-2.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-3.500,-2.598) -- (-3.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-3.500,-2.598) -- (-4.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-2.500,-2.598) -- (-1.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-2.500,-2.598) -- (-2.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-2.500,-2.598) -- (-3.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-1.500,-2.598) -- (-0.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-1.500,-2.598) -- (-1.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-1.500,-2.598) -- (-2.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-0.500,-2.598) -- (0.500,-2.598);
  \draw[gray!45,line width=0.3pt] (-0.500,-2.598) -- (0.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-0.500,-2.598) -- (-1.000,-1.732);
  \draw[gray!45,line width=0.3pt] (0.500,-2.598) -- (1.500,-2.598);
  \draw[gray!45,line width=0.3pt] (0.500,-2.598) -- (1.000,-1.732);
  \draw[gray!45,line width=0.3pt] (0.500,-2.598) -- (0.000,-1.732);
  \draw[gray!45,line width=0.3pt] (1.500,-2.598) -- (2.500,-2.598);
  \draw[gray!45,line width=0.3pt] (1.500,-2.598) -- (2.000,-1.732);
  \draw[gray!45,line width=0.3pt] (1.500,-2.598) -- (1.000,-1.732);
  \draw[gray!45,line width=0.3pt] (2.500,-2.598) -- (3.500,-2.598);
  \draw[gray!45,line width=0.3pt] (2.500,-2.598) -- (3.000,-1.732);
  \draw[gray!45,line width=0.3pt] (2.500,-2.598) -- (2.000,-1.732);
  \draw[gray!45,line width=0.3pt] (3.500,-2.598) -- (4.500,-2.598);
  \draw[gray!45,line width=0.3pt] (3.500,-2.598) -- (4.000,-1.732);
  \draw[gray!45,line width=0.3pt] (3.500,-2.598) -- (3.000,-1.732);
  \draw[gray!45,line width=0.3pt] (4.500,-2.598) -- (5.500,-2.598);
  \draw[gray!45,line width=0.3pt] (4.500,-2.598) -- (5.000,-1.732);
  \draw[gray!45,line width=0.3pt] (4.500,-2.598) -- (4.000,-1.732);
  \draw[gray!45,line width=0.3pt] (5.500,-2.598) -- (6.000,-1.732);
  \draw[gray!45,line width=0.3pt] (5.500,-2.598) -- (5.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-5.000,-1.732) -- (-4.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-5.000,-1.732) -- (-4.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-4.000,-1.732) -- (-3.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-4.000,-1.732) -- (-3.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-4.000,-1.732) -- (-4.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-3.000,-1.732) -- (-2.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-3.000,-1.732) -- (-2.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-3.000,-1.732) -- (-3.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-2.000,-1.732) -- (-1.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-2.000,-1.732) -- (-1.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-2.000,-1.732) -- (-2.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-1.000,-1.732) -- (0.000,-1.732);
  \draw[gray!45,line width=0.3pt] (-1.000,-1.732) -- (-0.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-1.000,-1.732) -- (-1.500,-0.866);
  \draw[gray!45,line width=0.3pt] (0.000,-1.732) -- (1.000,-1.732);
  \draw[gray!45,line width=0.3pt] (0.000,-1.732) -- (0.500,-0.866);
  \draw[gray!45,line width=0.3pt] (0.000,-1.732) -- (-0.500,-0.866);
  \draw[gray!45,line width=0.3pt] (1.000,-1.732) -- (2.000,-1.732);
  \draw[gray!45,line width=0.3pt] (1.000,-1.732) -- (1.500,-0.866);
  \draw[gray!45,line width=0.3pt] (1.000,-1.732) -- (0.500,-0.866);
  \draw[gray!45,line width=0.3pt] (2.000,-1.732) -- (3.000,-1.732);
  \draw[gray!45,line width=0.3pt] (2.000,-1.732) -- (2.500,-0.866);
  \draw[gray!45,line width=0.3pt] (2.000,-1.732) -- (1.500,-0.866);
  \draw[gray!45,line width=0.3pt] (3.000,-1.732) -- (4.000,-1.732);
  \draw[gray!45,line width=0.3pt] (3.000,-1.732) -- (3.500,-0.866);
  \draw[gray!45,line width=0.3pt] (3.000,-1.732) -- (2.500,-0.866);
  \draw[gray!45,line width=0.3pt] (4.000,-1.732) -- (5.000,-1.732);
  \draw[gray!45,line width=0.3pt] (4.000,-1.732) -- (4.500,-0.866);
  \draw[gray!45,line width=0.3pt] (4.000,-1.732) -- (3.500,-0.866);
  \draw[gray!45,line width=0.3pt] (5.000,-1.732) -- (6.000,-1.732);
  \draw[gray!45,line width=0.3pt] (5.000,-1.732) -- (5.500,-0.866);
  \draw[gray!45,line width=0.3pt] (5.000,-1.732) -- (4.500,-0.866);
  \draw[gray!45,line width=0.3pt] (6.000,-1.732) -- (5.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-4.500,-0.866) -- (-3.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-4.500,-0.866) -- (-4.000,0.000);
  \draw[gray!45,line width=0.3pt] (-4.500,-0.866) -- (-5.000,0.000);
  \draw[gray!45,line width=0.3pt] (-3.500,-0.866) -- (-2.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-3.500,-0.866) -- (-3.000,0.000);
  \draw[gray!45,line width=0.3pt] (-3.500,-0.866) -- (-4.000,0.000);
  \draw[gray!45,line width=0.3pt] (-2.500,-0.866) -- (-1.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-2.500,-0.866) -- (-2.000,0.000);
  \draw[gray!45,line width=0.3pt] (-2.500,-0.866) -- (-3.000,0.000);
  \draw[gray!45,line width=0.3pt] (-1.500,-0.866) -- (-0.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-1.500,-0.866) -- (-1.000,0.000);
  \draw[gray!45,line width=0.3pt] (-1.500,-0.866) -- (-2.000,0.000);
  \draw[gray!45,line width=0.3pt] (-0.500,-0.866) -- (0.500,-0.866);
  \draw[gray!45,line width=0.3pt] (-0.500,-0.866) -- (0.000,0.000);
  \draw[gray!45,line width=0.3pt] (-0.500,-0.866) -- (-1.000,0.000);
  \draw[gray!45,line width=0.3pt] (0.500,-0.866) -- (1.500,-0.866);
  \draw[gray!45,line width=0.3pt] (0.500,-0.866) -- (1.000,0.000);
  \draw[gray!45,line width=0.3pt] (0.500,-0.866) -- (0.000,0.000);
  \draw[gray!45,line width=0.3pt] (1.500,-0.866) -- (2.500,-0.866);
  \draw[gray!45,line width=0.3pt] (1.500,-0.866) -- (2.000,0.000);
  \draw[gray!45,line width=0.3pt] (1.500,-0.866) -- (1.000,0.000);
  \draw[gray!45,line width=0.3pt] (2.500,-0.866) -- (3.500,-0.866);
  \draw[gray!45,line width=0.3pt] (2.500,-0.866) -- (3.000,0.000);
  \draw[gray!45,line width=0.3pt] (2.500,-0.866) -- (2.000,0.000);
  \draw[gray!45,line width=0.3pt] (3.500,-0.866) -- (4.500,-0.866);
  \draw[gray!45,line width=0.3pt] (3.500,-0.866) -- (4.000,0.000);
  \draw[gray!45,line width=0.3pt] (3.500,-0.866) -- (3.000,0.000);
  \draw[gray!45,line width=0.3pt] (4.500,-0.866) -- (5.500,-0.866);
  \draw[gray!45,line width=0.3pt] (4.500,-0.866) -- (5.000,0.000);
  \draw[gray!45,line width=0.3pt] (4.500,-0.866) -- (4.000,0.000);
  \draw[gray!45,line width=0.3pt] (5.500,-0.866) -- (6.000,0.000);
  \draw[gray!45,line width=0.3pt] (5.500,-0.866) -- (5.000,0.000);
  \draw[gray!45,line width=0.3pt] (-5.000,0.000) -- (-4.000,0.000);
  \draw[gray!45,line width=0.3pt] (-5.000,0.000) -- (-4.500,0.866);
  \draw[gray!45,line width=0.3pt] (-4.000,0.000) -- (-3.000,0.000);
  \draw[gray!45,line width=0.3pt] (-4.000,0.000) -- (-3.500,0.866);
  \draw[gray!45,line width=0.3pt] (-4.000,0.000) -- (-4.500,0.866);
  \draw[gray!45,line width=0.3pt] (-3.000,0.000) -- (-2.000,0.000);
  \draw[gray!45,line width=0.3pt] (-3.000,0.000) -- (-2.500,0.866);
  \draw[gray!45,line width=0.3pt] (-3.000,0.000) -- (-3.500,0.866);
  \draw[gray!45,line width=0.3pt] (-2.000,0.000) -- (-1.000,0.000);
  \draw[gray!45,line width=0.3pt] (-2.000,0.000) -- (-1.500,0.866);
  \draw[gray!45,line width=0.3pt] (-2.000,0.000) -- (-2.500,0.866);
  \draw[gray!45,line width=0.3pt] (-1.000,0.000) -- (0.000,0.000);
  \draw[gray!45,line width=0.3pt] (-1.000,0.000) -- (-0.500,0.866);
  \draw[gray!45,line width=0.3pt] (-1.000,0.000) -- (-1.500,0.866);
  \draw[gray!45,line width=0.3pt] (0.000,0.000) -- (1.000,0.000);
  \draw[gray!45,line width=0.3pt] (0.000,0.000) -- (0.500,0.866);
  \draw[gray!45,line width=0.3pt] (0.000,0.000) -- (-0.500,0.866);
  \draw[gray!45,line width=0.3pt] (1.000,0.000) -- (2.000,0.000);
  \draw[gray!45,line width=0.3pt] (1.000,0.000) -- (1.500,0.866);
  \draw[gray!45,line width=0.3pt] (1.000,0.000) -- (0.500,0.866);
  \draw[gray!45,line width=0.3pt] (2.000,0.000) -- (3.000,0.000);
  \draw[gray!45,line width=0.3pt] (2.000,0.000) -- (2.500,0.866);
  \draw[gray!45,line width=0.3pt] (2.000,0.000) -- (1.500,0.866);
  \draw[gray!45,line width=0.3pt] (3.000,0.000) -- (4.000,0.000);
  \draw[gray!45,line width=0.3pt] (3.000,0.000) -- (3.500,0.866);
  \draw[gray!45,line width=0.3pt] (3.000,0.000) -- (2.500,0.866);
  \draw[gray!45,line width=0.3pt] (4.000,0.000) -- (5.000,0.000);
  \draw[gray!45,line width=0.3pt] (4.000,0.000) -- (4.500,0.866);
  \draw[gray!45,line width=0.3pt] (4.000,0.000) -- (3.500,0.866);
  \draw[gray!45,line width=0.3pt] (5.000,0.000) -- (6.000,0.000);
  \draw[gray!45,line width=0.3pt] (5.000,0.000) -- (5.500,0.866);
  \draw[gray!45,line width=0.3pt] (5.000,0.000) -- (4.500,0.866);
  \draw[gray!45,line width=0.3pt] (6.000,0.000) -- (5.500,0.866);
  \draw[gray!45,line width=0.3pt] (-4.500,0.866) -- (-3.500,0.866);
  \draw[gray!45,line width=0.3pt] (-4.500,0.866) -- (-4.000,1.732);
  \draw[gray!45,line width=0.3pt] (-4.500,0.866) -- (-5.000,1.732);
  \draw[gray!45,line width=0.3pt] (-3.500,0.866) -- (-2.500,0.866);
  \draw[gray!45,line width=0.3pt] (-3.500,0.866) -- (-3.000,1.732);
  \draw[gray!45,line width=0.3pt] (-3.500,0.866) -- (-4.000,1.732);
  \draw[gray!45,line width=0.3pt] (-2.500,0.866) -- (-1.500,0.866);
  \draw[gray!45,line width=0.3pt] (-2.500,0.866) -- (-2.000,1.732);
  \draw[gray!45,line width=0.3pt] (-2.500,0.866) -- (-3.000,1.732);
  \draw[gray!45,line width=0.3pt] (-1.500,0.866) -- (-0.500,0.866);
  \draw[gray!45,line width=0.3pt] (-1.500,0.866) -- (-1.000,1.732);
  \draw[gray!45,line width=0.3pt] (-1.500,0.866) -- (-2.000,1.732);
  \draw[gray!45,line width=0.3pt] (-0.500,0.866) -- (0.500,0.866);
  \draw[gray!45,line width=0.3pt] (-0.500,0.866) -- (0.000,1.732);
  \draw[gray!45,line width=0.3pt] (-0.500,0.866) -- (-1.000,1.732);
  \draw[gray!45,line width=0.3pt] (0.500,0.866) -- (1.500,0.866);
  \draw[gray!45,line width=0.3pt] (0.500,0.866) -- (1.000,1.732);
  \draw[gray!45,line width=0.3pt] (0.500,0.866) -- (0.000,1.732);
  \draw[gray!45,line width=0.3pt] (1.500,0.866) -- (2.500,0.866);
  \draw[gray!45,line width=0.3pt] (1.500,0.866) -- (2.000,1.732);
  \draw[gray!45,line width=0.3pt] (1.500,0.866) -- (1.000,1.732);
  \draw[gray!45,line width=0.3pt] (2.500,0.866) -- (3.500,0.866);
  \draw[gray!45,line width=0.3pt] (2.500,0.866) -- (3.000,1.732);
  \draw[gray!45,line width=0.3pt] (2.500,0.866) -- (2.000,1.732);
  \draw[gray!45,line width=0.3pt] (3.500,0.866) -- (4.500,0.866);
  \draw[gray!45,line width=0.3pt] (3.500,0.866) -- (4.000,1.732);
  \draw[gray!45,line width=0.3pt] (3.500,0.866) -- (3.000,1.732);
  \draw[gray!45,line width=0.3pt] (4.500,0.866) -- (5.500,0.866);
  \draw[gray!45,line width=0.3pt] (4.500,0.866) -- (5.000,1.732);
  \draw[gray!45,line width=0.3pt] (4.500,0.866) -- (4.000,1.732);
  \draw[gray!45,line width=0.3pt] (5.500,0.866) -- (6.000,1.732);
  \draw[gray!45,line width=0.3pt] (5.500,0.866) -- (5.000,1.732);
  \draw[gray!45,line width=0.3pt] (-5.000,1.732) -- (-4.000,1.732);
  \draw[gray!45,line width=0.3pt] (-5.000,1.732) -- (-4.500,2.598);
  \draw[gray!45,line width=0.3pt] (-4.000,1.732) -- (-3.000,1.732);
  \draw[gray!45,line width=0.3pt] (-4.000,1.732) -- (-3.500,2.598);
  \draw[gray!45,line width=0.3pt] (-4.000,1.732) -- (-4.500,2.598);
  \draw[gray!45,line width=0.3pt] (-3.000,1.732) -- (-2.000,1.732);
  \draw[gray!45,line width=0.3pt] (-3.000,1.732) -- (-2.500,2.598);
  \draw[gray!45,line width=0.3pt] (-3.000,1.732) -- (-3.500,2.598);
  \draw[gray!45,line width=0.3pt] (-2.000,1.732) -- (-1.000,1.732);
  \draw[gray!45,line width=0.3pt] (-2.000,1.732) -- (-1.500,2.598);
  \draw[gray!45,line width=0.3pt] (-2.000,1.732) -- (-2.500,2.598);
  \draw[gray!45,line width=0.3pt] (-1.000,1.732) -- (0.000,1.732);
  \draw[gray!45,line width=0.3pt] (-1.000,1.732) -- (-0.500,2.598);
  \draw[gray!45,line width=0.3pt] (-1.000,1.732) -- (-1.500,2.598);
  \draw[gray!45,line width=0.3pt] (0.000,1.732) -- (1.000,1.732);
  \draw[gray!45,line width=0.3pt] (0.000,1.732) -- (0.500,2.598);
  \draw[gray!45,line width=0.3pt] (0.000,1.732) -- (-0.500,2.598);
  \draw[gray!45,line width=0.3pt] (1.000,1.732) -- (2.000,1.732);
  \draw[gray!45,line width=0.3pt] (1.000,1.732) -- (1.500,2.598);
  \draw[gray!45,line width=0.3pt] (1.000,1.732) -- (0.500,2.598);
  \draw[gray!45,line width=0.3pt] (2.000,1.732) -- (3.000,1.732);
  \draw[gray!45,line width=0.3pt] (2.000,1.732) -- (2.500,2.598);
  \draw[gray!45,line width=0.3pt] (2.000,1.732) -- (1.500,2.598);
  \draw[gray!45,line width=0.3pt] (3.000,1.732) -- (4.000,1.732);
  \draw[gray!45,line width=0.3pt] (3.000,1.732) -- (3.500,2.598);
  \draw[gray!45,line width=0.3pt] (3.000,1.732) -- (2.500,2.598);
  \draw[gray!45,line width=0.3pt] (4.000,1.732) -- (5.000,1.732);
  \draw[gray!45,line width=0.3pt] (4.000,1.732) -- (4.500,2.598);
  \draw[gray!45,line width=0.3pt] (4.000,1.732) -- (3.500,2.598);
  \draw[gray!45,line width=0.3pt] (5.000,1.732) -- (6.000,1.732);
  \draw[gray!45,line width=0.3pt] (5.000,1.732) -- (5.500,2.598);
  \draw[gray!45,line width=0.3pt] (5.000,1.732) -- (4.500,2.598);
  \draw[gray!45,line width=0.3pt] (6.000,1.732) -- (5.500,2.598);
  \draw[gray!45,line width=0.3pt] (-4.500,2.598) -- (-3.500,2.598);
  \draw[gray!45,line width=0.3pt] (-4.500,2.598) -- (-4.000,3.464);
  \draw[gray!45,line width=0.3pt] (-4.500,2.598) -- (-5.000,3.464);
  \draw[gray!45,line width=0.3pt] (-3.500,2.598) -- (-2.500,2.598);
  \draw[gray!45,line width=0.3pt] (-3.500,2.598) -- (-3.000,3.464);
  \draw[gray!45,line width=0.3pt] (-3.500,2.598) -- (-4.000,3.464);
  \draw[gray!45,line width=0.3pt] (-2.500,2.598) -- (-1.500,2.598);
  \draw[gray!45,line width=0.3pt] (-2.500,2.598) -- (-2.000,3.464);
  \draw[gray!45,line width=0.3pt] (-2.500,2.598) -- (-3.000,3.464);
  \draw[gray!45,line width=0.3pt] (-1.500,2.598) -- (-0.500,2.598);
  \draw[gray!45,line width=0.3pt] (-1.500,2.598) -- (-1.000,3.464);
  \draw[gray!45,line width=0.3pt] (-1.500,2.598) -- (-2.000,3.464);
  \draw[gray!45,line width=0.3pt] (-0.500,2.598) -- (0.500,2.598);
  \draw[gray!45,line width=0.3pt] (-0.500,2.598) -- (0.000,3.464);
  \draw[gray!45,line width=0.3pt] (-0.500,2.598) -- (-1.000,3.464);
  \draw[gray!45,line width=0.3pt] (0.500,2.598) -- (1.500,2.598);
  \draw[gray!45,line width=0.3pt] (0.500,2.598) -- (1.000,3.464);
  \draw[gray!45,line width=0.3pt] (0.500,2.598) -- (0.000,3.464);
  \draw[gray!45,line width=0.3pt] (1.500,2.598) -- (2.500,2.598);
  \draw[gray!45,line width=0.3pt] (1.500,2.598) -- (2.000,3.464);
  \draw[gray!45,line width=0.3pt] (1.500,2.598) -- (1.000,3.464);
  \draw[gray!45,line width=0.3pt] (2.500,2.598) -- (3.500,2.598);
  \draw[gray!45,line width=0.3pt] (2.500,2.598) -- (3.000,3.464);
  \draw[gray!45,line width=0.3pt] (2.500,2.598) -- (2.000,3.464);
  \draw[gray!45,line width=0.3pt] (3.500,2.598) -- (4.500,2.598);
  \draw[gray!45,line width=0.3pt] (3.500,2.598) -- (4.000,3.464);
  \draw[gray!45,line width=0.3pt] (3.500,2.598) -- (3.000,3.464);
  \draw[gray!45,line width=0.3pt] (4.500,2.598) -- (5.500,2.598);
  \draw[gray!45,line width=0.3pt] (4.500,2.598) -- (5.000,3.464);
  \draw[gray!45,line width=0.3pt] (4.500,2.598) -- (4.000,3.464);
  \draw[gray!45,line width=0.3pt] (5.500,2.598) -- (6.000,3.464);
  \draw[gray!45,line width=0.3pt] (5.500,2.598) -- (5.000,3.464);
  \draw[gray!45,line width=0.3pt] (-5.000,3.464) -- (-4.000,3.464);
  \draw[gray!45,line width=0.3pt] (-5.000,3.464) -- (-4.500,4.330);
  \draw[gray!45,line width=0.3pt] (-4.000,3.464) -- (-3.000,3.464);
  \draw[gray!45,line width=0.3pt] (-4.000,3.464) -- (-3.500,4.330);
  \draw[gray!45,line width=0.3pt] (-4.000,3.464) -- (-4.500,4.330);
  \draw[gray!45,line width=0.3pt] (-3.000,3.464) -- (-2.000,3.464);
  \draw[gray!45,line width=0.3pt] (-3.000,3.464) -- (-2.500,4.330);
  \draw[gray!45,line width=0.3pt] (-3.000,3.464) -- (-3.500,4.330);
  \draw[gray!45,line width=0.3pt] (-2.000,3.464) -- (-1.000,3.464);
  \draw[gray!45,line width=0.3pt] (-2.000,3.464) -- (-1.500,4.330);
  \draw[gray!45,line width=0.3pt] (-2.000,3.464) -- (-2.500,4.330);
  \draw[gray!45,line width=0.3pt] (-1.000,3.464) -- (0.000,3.464);
  \draw[gray!45,line width=0.3pt] (-1.000,3.464) -- (-0.500,4.330);
  \draw[gray!45,line width=0.3pt] (-1.000,3.464) -- (-1.500,4.330);
  \draw[gray!45,line width=0.3pt] (0.000,3.464) -- (1.000,3.464);
  \draw[gray!45,line width=0.3pt] (0.000,3.464) -- (0.500,4.330);
  \draw[gray!45,line width=0.3pt] (0.000,3.464) -- (-0.500,4.330);
  \draw[gray!45,line width=0.3pt] (1.000,3.464) -- (2.000,3.464);
  \draw[gray!45,line width=0.3pt] (1.000,3.464) -- (1.500,4.330);
  \draw[gray!45,line width=0.3pt] (1.000,3.464) -- (0.500,4.330);
  \draw[gray!45,line width=0.3pt] (2.000,3.464) -- (3.000,3.464);
  \draw[gray!45,line width=0.3pt] (2.000,3.464) -- (2.500,4.330);
  \draw[gray!45,line width=0.3pt] (2.000,3.464) -- (1.500,4.330);
  \draw[gray!45,line width=0.3pt] (3.000,3.464) -- (4.000,3.464);
  \draw[gray!45,line width=0.3pt] (3.000,3.464) -- (3.500,4.330);
  \draw[gray!45,line width=0.3pt] (3.000,3.464) -- (2.500,4.330);
  \draw[gray!45,line width=0.3pt] (4.000,3.464) -- (5.000,3.464);
  \draw[gray!45,line width=0.3pt] (4.000,3.464) -- (4.500,4.330);
  \draw[gray!45,line width=0.3pt] (4.000,3.464) -- (3.500,4.330);
  \draw[gray!45,line width=0.3pt] (5.000,3.464) -- (6.000,3.464);
  \draw[gray!45,line width=0.3pt] (5.000,3.464) -- (5.500,4.330);
  \draw[gray!45,line width=0.3pt] (5.000,3.464) -- (4.500,4.330);
  \draw[gray!45,line width=0.3pt] (6.000,3.464) -- (5.500,4.330);
  \draw[gray!45,line width=0.3pt] (-4.500,4.330) -- (-3.500,4.330);
  \draw[gray!45,line width=0.3pt] (-3.500,4.330) -- (-2.500,4.330);
  \draw[gray!45,line width=0.3pt] (-2.500,4.330) -- (-1.500,4.330);
  \draw[gray!45,line width=0.3pt] (-1.500,4.330) -- (-0.500,4.330);
  \draw[gray!45,line width=0.3pt] (-0.500,4.330) -- (0.500,4.330);
  \draw[gray!45,line width=0.3pt] (0.500,4.330) -- (1.500,4.330);
  \draw[gray!45,line width=0.3pt] (1.500,4.330) -- (2.500,4.330);
  \draw[gray!45,line width=0.3pt] (2.500,4.330) -- (3.500,4.330);
  \draw[gray!45,line width=0.3pt] (3.500,4.330) -- (4.500,4.330);
  \draw[gray!45,line width=0.3pt] (4.500,4.330) -- (5.500,4.330);
  \fill (-4.500,-4.330) circle (0.075);
  \fill (-3.500,-4.330) circle (0.075);
  \fill (-2.500,-4.330) circle (0.075);
  \fill (-1.500,-4.330) circle (0.075);
  \fill (-0.500,-4.330) circle (0.075);
  \fill (0.500,-4.330) circle (0.075);
  \fill (1.500,-4.330) circle (0.075);
  \fill (2.500,-4.330) circle (0.075);
  \fill (3.500,-4.330) circle (0.075);
  \fill (4.500,-4.330) circle (0.075);
  \fill (5.500,-4.330) circle (0.075);
  \fill (-5.000,-3.464) circle (0.075);
  \fill (-4.000,-3.464) circle (0.075);
  \fill (-3.000,-3.464) circle (0.075);
  \fill (-2.000,-3.464) circle (0.075);
  \fill (-1.000,-3.464) circle (0.075);
  \fill (0.000,-3.464) circle (0.075);
  \fill (1.000,-3.464) circle (0.075);
  \fill (2.000,-3.464) circle (0.075);
  \fill (3.000,-3.464) circle (0.075);
  \fill (4.000,-3.464) circle (0.075);
  \fill (5.000,-3.464) circle (0.075);
  \fill (6.000,-3.464) circle (0.075);
  \fill (-4.500,-2.598) circle (0.075);
  \fill (-3.500,-2.598) circle (0.075);
  \fill (-2.500,-2.598) circle (0.075);
  \fill (-1.500,-2.598) circle (0.075);
  \fill (-0.500,-2.598) circle (0.075);
  \fill (0.500,-2.598) circle (0.075);
  \fill (1.500,-2.598) circle (0.075);
  \fill (2.500,-2.598) circle (0.075);
  \fill (3.500,-2.598) circle (0.075);
  \fill (4.500,-2.598) circle (0.075);
  \fill (5.500,-2.598) circle (0.075);
  \fill (-5.000,-1.732) circle (0.075);
  \fill (-4.000,-1.732) circle (0.075);
  \fill (-3.000,-1.732) circle (0.075);
  \fill (-2.000,-1.732) circle (0.075);
  \fill (-1.000,-1.732) circle (0.075);
  \fill (0.000,-1.732) circle (0.075);
  \fill (1.000,-1.732) circle (0.075);
  \fill (2.000,-1.732) circle (0.075);
  \fill (3.000,-1.732) circle (0.075);
  \fill (4.000,-1.732) circle (0.075);
  \fill (5.000,-1.732) circle (0.075);
  \fill (6.000,-1.732) circle (0.075);
  \fill (-4.500,-0.866) circle (0.075);
  \fill (-3.500,-0.866) circle (0.075);
  \fill (-2.500,-0.866) circle (0.075);
  \fill (-1.500,-0.866) circle (0.075);
  \fill (-0.500,-0.866) circle (0.075);
  \fill (0.500,-0.866) circle (0.075);
  \fill (1.500,-0.866) circle (0.075);
  \fill (2.500,-0.866) circle (0.075);
  \fill (3.500,-0.866) circle (0.075);
  \fill (4.500,-0.866) circle (0.075);
  \fill (5.500,-0.866) circle (0.075);
  \fill (-5.000,0.000) circle (0.075);
  \fill (-4.000,0.000) circle (0.075);
  \fill (-3.000,0.000) circle (0.075);
  \fill (-2.000,0.000) circle (0.075);
  \fill (-1.000,0.000) circle (0.075);
  \fill (0.000,0.000) circle (0.075);
  \fill (1.000,0.000) circle (0.075);
  \fill (2.000,0.000) circle (0.075);
  \fill (3.000,0.000) circle (0.075);
  \fill (4.000,0.000) circle (0.075);
  \fill (5.000,0.000) circle (0.075);
  \fill (6.000,0.000) circle (0.075);
  \fill (-4.500,0.866) circle (0.075);
  \fill (-3.500,0.866) circle (0.075);
  \fill (-2.500,0.866) circle (0.075);
  \fill (-1.500,0.866) circle (0.075);
  \fill (-0.500,0.866) circle (0.075);
  \fill (0.500,0.866) circle (0.075);
  \fill (1.500,0.866) circle (0.075);
  \fill (2.500,0.866) circle (0.075);
  \fill (3.500,0.866) circle (0.075);
  \fill (4.500,0.866) circle (0.075);
  \fill (5.500,0.866) circle (0.075);
  \fill (-5.000,1.732) circle (0.075);
  \fill (-4.000,1.732) circle (0.075);
  \fill (-3.000,1.732) circle (0.075);
  \fill (-2.000,1.732) circle (0.075);
  \fill (-1.000,1.732) circle (0.075);
  \fill (0.000,1.732) circle (0.075);
  \fill (1.000,1.732) circle (0.075);
  \fill (2.000,1.732) circle (0.075);
  \fill (3.000,1.732) circle (0.075);
  \fill (4.000,1.732) circle (0.075);
  \fill (5.000,1.732) circle (0.075);
  \fill (6.000,1.732) circle (0.075);
  \fill (-4.500,2.598) circle (0.075);
  \fill (-3.500,2.598) circle (0.075);
  \fill (-2.500,2.598) circle (0.075);
  \fill (-1.500,2.598) circle (0.075);
  \fill (-0.500,2.598) circle (0.075);
  \fill (0.500,2.598) circle (0.075);
  \fill (1.500,2.598) circle (0.075);
  \fill (2.500,2.598) circle (0.075);
  \fill (3.500,2.598) circle (0.075);
  \fill (4.500,2.598) circle (0.075);
  \fill (5.500,2.598) circle (0.075);
  \fill (-5.000,3.464) circle (0.075);
  \fill (-4.000,3.464) circle (0.075);
  \fill (-3.000,3.464) circle (0.075);
  \fill (-2.000,3.464) circle (0.075);
  \fill (-1.000,3.464) circle (0.075);
  \fill (0.000,3.464) circle (0.075);
  \fill (1.000,3.464) circle (0.075);
  \fill (2.000,3.464) circle (0.075);
  \fill (3.000,3.464) circle (0.075);
  \fill (4.000,3.464) circle (0.075);
  \fill (5.000,3.464) circle (0.075);
  \fill (6.000,3.464) circle (0.075);
  \fill (-4.500,4.330) circle (0.075);
  \fill (-3.500,4.330) circle (0.075);
  \fill (-2.500,4.330) circle (0.075);
  \fill (-1.500,4.330) circle (0.075);
  \fill (-0.500,4.330) circle (0.075);
  \fill (0.500,4.330) circle (0.075);
  \fill (1.500,4.330) circle (0.075);
  \fill (2.500,4.330) circle (0.075);
  \fill (3.500,4.330) circle (0.075);
  \fill (4.500,4.330) circle (0.075);
  \fill (5.500,4.330) circle (0.075);
  \draw[dashed,thick] (-0.7,-1.2) rectangle (1.7,1.2);
  \draw[dashed] (-1.9,-2.4) rectangle (2.9,2.4);
  \draw[dashed,thick] (-4.1,-4.6) rectangle (5.1,4.6);
  \node[anchor=south west,font=\footnotesize,fill=white,inner sep=1pt] at (-0.7,1.2) {$\square_{k_0}$};
  \node[anchor=south west,font=\footnotesize,fill=white,inner sep=1pt] at (-1.9,2.4) {$\square_{k}$};
  \node[anchor=south west,font=\footnotesize,fill=white,inner sep=1pt] at (-4.1,4.6) {$\square_{k_1}$};
  \draw[line width=2.2pt] (0,0) -- (1,0);
  \fill (0,0) circle (0.16); \fill (1,0) circle (0.16);
  \draw[->,line width=1.1pt,red!75!black] (-0.95,0.55) -- (-0.22,0.13);
  \draw[->,line width=1.1pt,red!75!black] (1.95,0.55) -- (1.22,0.13);
  \node[font=\footnotesize] at (0.5,-0.45) {$e$};
  \node[font=\footnotesize,fill=gray!22,inner sep=1pt] at (2.2,-1.75) {$\vartheta>0$};
\end{tikzpicture}
\caption{Moving the bond $e$ to contact (Lemma~\ref{s6:motion}),
schematically. The two endpoints of $e$ are pushed toward each other
(arrows) until the disks touch. To ensure that no other constraint is violated, the surrounding disks are moved toward a rigid motion of the local
configuration, with a weight $\vartheta$ that equals $1$ at the endpoints of
$e$ and vanishes outside the shaded region; the disks outside do not
move. The shaded region depends on the configuration. With probability at
least $1-\eta$, it lies inside the square $\square_{k_1}$, whose size
depends only on $\eta$; the dashed squares are the dyadic squares
$\square_k$ of the proof.}
\label{s6:fig:motion}
\end{figure}

For orientation, the construction is illustrated in Figure~\ref{s6:fig:motion}.

\begin{lemma}\label{s6:motion}
Assume (BH) and fix $\eta\in(0,1)$. There are constants $k_1(\eta)$ and
$C_\eta$ such that, for every bond $e\in E_f$, there exist a finite set
$\cV_e^u$ of displacement fields and a set $G_e$ with $\mu(G_e)\ge1-\eta$,
with the following properties.
\begin{enumerate}[label=(\alph*)]
\item Each $v\in\cV_e^u$ is supported on the free sites within lattice
  distance $2^{k_1}$ of $e$, has $|v|\le C_\eta$, and satisfies
  $B_ev=-1$. The number of elements of $\cV_e^u$ is at most $C_\eta$.
\item For every $u$ with $Ju\in G_e$, there is $v\in\cV_e^u$ (a
  \textbf{successful direction}) such that along the motion $u+\tau v$,
  $0\le \tau\le s_e(u)-\eps/3$: the margin $s_e$ decreases at unit rate
  (so the motion passes through $\{s_e\in\Ieps\}$ during a time interval
  of length $\eps/6$); every other lower margin of a bond incident to a site moved by $v$ stays above a constant $c_\eta\ge\eps$, so its wall stays flat; every upper argument of such a bond stays below $L/2$ (the constraints of all other bonds do not change); the total time is at most $C_\eta$; and the motion stays in the approximating domain. On a complete torus, the common translation is projected away afterward.
\item Let $\sigma$ be a probability measure with
  $d\sigma\propto e^{\mathbf r\cdot y-\gamma|y|^2/2}\,d\mu$, where
  $0\le\gamma\le1$ and $|(J^*\mathbf r)_i|\le1$ at the sites moved by
  $\cV_e^u$. For $u\in J^{-1}G_e$ and a successful $v$, the logarithm of
  the density of $\sigma$ changes by at most $C_\eta$ along the motion in
  (b).
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\square_k$ for the lattice square of side $2^k$ centered at an
endpoint of $e$, and interpolate $u$ affinely on lattice triangles. By hypothesis \ref{s6:H2}, inside the large balls of that hypothesis we may compute
with ordinary differences up to errors $O(\delta|D_eu|)=O(\delta L)=o(1)$.

We begin with Korn's inequality on dyadic squares. Indeed, on each triangle, the symmetric part of $\nabla u$ is determined by the
stretches of its three edges up to $O(\delta L)$, and the stretches have
bounded second moments (Lemma~\ref{s6:sites}(a)). Let $\Theta_k$ be the average over $\square_k$ of the skew-symmetric part of $\nabla u$ (an
infinitesimal rotation). Then, Korn's inequality, the linearization of \cite{FJM}, gives
\[
 \E\|\nabla u-\Theta_k\|_{L^2(\square_k)}^2\le C\,4^k .
\]
Comparing $\square_k$ with $\square_{k+1}$ gives
$\E|\Theta_{k+1}-\Theta_k|\le C$. Applying Lemma~\ref{s6:kernel} to
$u-\Theta_kx$, with Cauchy--Schwarz and the bound $C(1+k)$ on the sum of
squares of a row of the kernel, the oscillation of $u-\Theta_kx$ on
$\square_k$ has expectation $O(2^k\sqrt k)$.

Next, we approximate $u$ near $e$ by an infinitesimal rigid motion. To this end, fix an initial index $k_0$ with $e\subset\square_{k_0}$, and let
$\bar u(x)=u_{x_0}+\Theta_{k_0}(x-x_0)$, where $x_0$ is a fixed site of
$\square_{k_0}$ if there is one, and an endpoint of $e$ otherwise. If
$\square_{k_0}$ contains two fixed sites, comparing $u=0$ at both gives
$\E|\Theta_{k_0}|\le C(k_0)$, and we use $\bar u=0$ instead. Summing over scales the increments given by Korn's inequality,
\begin{equation}\label{s6:rigid}
 \E\sup_{\square_k}|u-\bar u|\le C(k_0)\,k\,2^k\qquad(k\ge k_0).
\end{equation}
For now assume that $\bar u$ vanishes at every fixed site that the
construction meets (fixed sites are treated below).

The target configuration is obtained from this rigid motion. Indeed, an infinitesimal rotation does not change stretches, so all stretches of
$\bar u$ are $O(\delta L)$ (we use $|\Theta_{k_0}|\le CL$, which follows
from the upper walls). Starting from $\bar u$, we then move the free endpoints of
$e$ toward each other along the bond by a total amount $c_e$, and rescale
by $1+O(\delta L)$ so that the margin of $e$ becomes exactly zero. We call the result $w$. Because the bonds of the triangular lattice meet at
multiples of $\pi/3$, every other margin of $w$ decreases by at most
$c_e/2+O(\delta L)$, so it remains at least a positive constant.

We interpolate between $u$ and the target with a weight that depends on the configuration. Indeed, a fixed cutoff function would not do here: if a nearby bond $l$ is almost
in contact ($s_l$ small), the weight must change across $l$ by much less
than $s_l$, or the interpolation could close that gap. The weight is
therefore defined through a metric in which such bonds are short. Precisely, we move from $u$ toward $w$ by $u+\vartheta\cdot(w-u)$, where the weight
$\vartheta_x\in[0,1]$ equals $1$ at the free endpoints of $e$ and decreases
linearly to $0$ at distance $1$, for the path metric in which a bond
$l=xy$ between free sites has length
\[
 \frac{b_0\,\varsigma_l}{1+|u_x-\bar u(x)|+|u_y-\bar u(y)|},\qquad
 \varsigma_l=\min(1,s_l),
\]
with $b_0$ a small constant (at fixed sites use the weight of a free
neighbor). Then, the new margin of $l$ is a convex combination of its margins
in $u$ (at least $\varsigma_l$) and in $w$ (at least a constant), plus an
error $(\vartheta_y-\vartheta_x)\,n\cdot(w_y-u_y)$. By the construction of the metric, this error is at most $Cb_0\varsigma_l$. For $b_0$ small, every margin therefore stays at least $c\varsigma_l$ during the motion, and
the margin of $e$ reaches zero.

The weight is supported in a bounded region: we show that the metric distance from $e$ to the complement of $\square_{k_1}$ exceeds one, except on an event of probability at most $\eta/16$. First, except
with probability $Ce^{-c2^k}$, every path crossing from $\square_k$ to
the complement of $\square_{k+1}$ satisfies $\sum_l\varsigma_l\ge c'2^k$.
Indeed, otherwise some simple path of length $n\ge c2^k$ has at least
$n/2$ bonds with $s_l\le Cc'$, hence a matching of $\ge n/4$ such bonds;
by Lemma~\ref{s6:tiny}, this has probability $\le(C\sqrt{c'})^{n/4}$, which
for small $c'$ beats the number $\le4^kC^n$ of paths and subsets. On this
event, with $X_k=(1+\sup_{\square_{k+2}}|u-\bar u|)/(k2^k)$, the metric
length of each crossing of the annulus $\square_{k+1}\setminus\square_k$
is at least $c/(kX_k)$. The distance across the annuli
$k_0\le k<k_1$ is therefore at least
\[
 \sum_k\frac c{kX_k}\ge c\,\frac{\big(\sum_k1/k\big)^2}{\sum_kX_k/k}
\]
by Cauchy--Schwarz. By \eqref{s6:rigid}, $\E X_k\le C(k_0)$, so the
denominator has expectation $\le C(k_0)\sum_k1/k$, while the numerator is
$(\sum_k1/k)^2$. Finally, Markov's inequality and a choice of $k_1$ large make the distance exceed one, except with probability at most $\eta/16$ together with the exceptional crossings (summable in $k$).

Fixed sites require a modification, which we make with radii fixed in advance. We fix up to three increasing deterministic pairs of starting and ending indices, each new starting square being large enough to contain the preceding ending square and its incident neighbors. If a fixed site is met, we use the next pair and choose the rigid motion $\bar u$ with that site fixed; if a second fixed site is met, we use $\bar u=0$. The estimates are imposed simultaneously for the three deterministic pairs. For each pair, the crossing and distance exceptions together are bounded by $\eta/16$, by choosing the starting radius large for the summable crossing error and then the ending radius large for the harmonic sum. We allow $\eta/2$ for the local bounds on the final square and its incident bonds, and $\eta/8$ for the global event that all margins exceed $2d$, taking $d<\eps/6$. The sum of these allowances is $13\eta/16<\eta$. The radius in the local geometric hypothesis is taken large enough for this fixed construction.

Next, we choose a finite set of directions and define the set $G_e$. In the bounded region $\square_{k_1}$, we impose the following bounds: on
the forces $\Gamma$, on the upper arguments (at most $3L/8$), on $s_l$ and $1/s_l$ for every bond $l$ in this region, and on $\sup_{\square_{k_1}}|u-\bar u|$. This region contains at most $C_\eta$ bonds, so by Lemma~\ref{s6:sites},
\eqref{s6:rigid} and Markov's inequality all these bounds (with constants
depending on $\eta$) hold simultaneously with probability at least
$1-\eta/2$. Next, we divide the interpolating motion by $s_e(u)$, so that $B_ev=-1$;
then $|v|\le C_\eta$, the upper arguments change by at most $C_\eta\le L/8$
along the motion, and every other margin stays above
$c\min(1,s_l)\ge c_\eta$. Since along the motion all other margins are bounded below by a
constant, replacing $v$ by a nearby element of a sufficiently fine finite
net of $\{v:B_ev=-1,\ |v|\le C_\eta,\ \supp v\subset\square_{k_1}\}$
preserves these lower bounds. Finally, let $\cV_e^u$ be this net, and let $G_e$ be
the set where all the bounds hold, some element of the net is successful,
and all margins exceed $2d$ (so the motion stays in $\Omega^{(m)}$). The last condition is global, but it fails with probability at most $\eta/8$, by the choice of $d<\eps/6$. Collecting the exceptional probabilities, we obtain $\mu(G_e)\ge1-\eta$. This
proves (a) and (b).

It remains to control the density along the motion. Recall that $\mu$ has density proportional to $\exp(h_*\cdot u-H_P(u)-u^*Au/2)$
and write $\Gamma=h_*-Au$ for the forces. Along $u+\tau v$, the logarithm of the
density of $\sigma$ changes by
\[
 \tau\,(J^*\mathbf r)\cdot v-\gamma\Big(\tau\inner{J^*y}{v}+\frac{\tau^2}2|Jv|^2\Big)
 +\tau\inner{\Gamma}{v}-\frac{\tau^2}2v^*Av-\big[H_P(u+\tau v)-H_P(u)\big].
\]
Each term is bounded by $C_\eta$, since $\tau\le C_\eta$, $|v|\le C_\eta$ and
$v$ is supported on at most $C_\eta$ sites:
$|(J^*\mathbf r)_i|\le1$ at the moved sites by assumption;
$J^*y=Ku=B^*Bu+h_*-\Gamma$ and $\Gamma$ are bounded at the moved sites by the bounds imposed in the definition of $G_e$ and by Lemma~\ref{s6:sites}(c); and in the
change of $H_P$, every wall incident to a moved site, except the lower wall of $e$, stays flat, while the walls away from the moved sites are unchanged, though they may be nonflat; the lower wall of $e$ changes by at most $V(\eps/3)=O(1)$, and $\sum_TW_T$ changes by
$O(\omega)$. This proves (c).
\end{proof}

For the next lemma, let $\cV_e$ be the images under $J$ of the fields in
$\cV_e^u$; these are directions in $\cY$, and, for a function $f$ on $\cY$,
we write $\partial_vf$ for its derivative in the direction $v\in\cV_e$.

\begin{lemma}\label{s6:trace}
Assume (BH), fix $\eta$, and let $\sigma$ and $G_e$ be as in
Lemma~\ref{s6:motion}. For $j=1,2$ and smooth $f$,
\begin{equation}\label{reg:trace}
 \int_{G_e}|f|^j\,d\sigma\le C_\eta\,\E_\sigma\Big[
 \sum_{v\in\cV_e}|\partial_vf|^j+\eps^{-j}\mathds{1}_{\{s_e\in\Ieps\}}|f|^j\Big].
\end{equation}
\end{lemma}

\begin{proof} We partition $G_e$ according to the first successful direction $v$ (in a
fixed order of the net). For $y$ in the piece belonging to $v$ and for
$\tau$ in the interval $\{\tau:s_e(y+\tau v)\in\Ieps\}$, of length $\eps/6$,
\[
 |f(y)|\le|f(y+\tau v)|+\int_0^{T_y}|\partial_vf(y+\theta v)|\,d\theta, \qquad T_y=s_e(y)-\eps/3\le C_\eta . \] Averaging over $\tau$ in this interval and raising to the power $j$ by H\"older's inequality, we get
\[
 |f(y)|^j\le C\,\frac6\eps\int|f(y+\tau v)|^j\mathds{1}_{\{s_e(y+\tau v)\in\Ieps\}}\,d\tau
 +C\int_0^{T_y}|\partial_vf(y+\theta v)|^j\,d\theta .
\]
We integrate against $\sigma$ over the piece. Every intermediate point $y+\theta v$ with $0\le\theta\le T_y$ satisfies $\sigma(y)\le C_\eta\,\sigma(y+\theta v)$ by
Lemma~\ref{s6:motion}(c), translations preserve Lebesgue measure, and all
times are bounded by $C_\eta$. The first term is therefore at most
$C_\eta\eps^{-1}\E_\sigma[\mathds{1}_{\{s_e\in\Ieps\}}|f|^j]$ and the second at
most $C_\eta\E_\sigma|\partial_vf|^j$. Finally, we sum over the pieces, and use
$\eps^{-1}\le\eps^{-j}$.
\end{proof}

To interpret the inequality, take $j=2$. On the good set $G_e$, the value of $f$ is controlled by its
derivatives along the motions of Lemma~\ref{s6:motion} and by its values
in the configurations where $e$ is nearly at contact. In the latter configurations, the measure is very stiff in the direction of the stretch
of $e$, since $V''\gtrsim\eps^{-2}$ there; the inequality transfers this
stiffness to all of $G_e$. Later, it is applied to components of gradients, and the right side is then controlled by Bochner's identity,
whose curvature term contains the curvature $V''(s_e)$ of the wall.

\subsection{The Poincar\'e inequality}\label{s6:poincare}

The aim of this subsection is $\CP\le C$. In the proof, the curvature of the lower walls near contact enters through Bochner's identity; inequality \eqref{reg:trace}
transfers it to the whole distribution; and the Kannan--Lov\'asz--Simonovits
bound handles a measure that has been made uniformly log-concave by a
small Gaussian localization.

\begin{lemma}\label{s6:bochner}
Let $\sigma$ be as in Lemma~\ref{s6:motion}(c), restricted to an
approximating domain, and let $\xi=My$ be linear coordinates on $\cY$
($M$ symmetric positive definite). Let $\cL g=-\Delta_\xi g-\nabla_\xi\log
p_\sigma\cdot\nabla_\xi g$, where $p_\sigma$ is the density of $\sigma$ in
the coordinates $\xi$. For $f\in L^2(\sigma)$ with $\E_\sigma f=0$, let $g$
solve $\cL g=f$ with Neumann boundary condition and $\E_\sigma g=0$, and
put $Z=M^{-1}\nabla_\xi g$, with last block $Z_A$ and stretch components
$Z_e$. Then,
\begin{equation}\label{reg:boch}
 \E_\sigma\Big[|D_\xi^2g|^2+(\gamma-\omega)|Z|^2+|Z_A|^2+\sum_eV''(s_e)Z_e^2\Big]\le\E_\sigma f^2 .
\end{equation}
\end{lemma}

\begin{proof} We differentiate the equation, pair it with $\nabla_\xi g$ and integrate by parts (Bochner's formula). This gives
$\E(\cL g)^2=\E|D_\xi^2g|^2+\E\,\mathrm{Hess}_\xi(-\log p_\sigma)(\nabla_\xi
g,\nabla_\xi g)$ plus a boundary term, which is nonnegative because the
domain is convex and $g$ satisfies the Neumann condition (the boundary
term is the second fundamental form evaluated on $\nabla g$). Moreover, in the coordinates $y$, $\mathrm{Hess}_\xi(\cdot)(\nabla_\xi g,\nabla_\xi
g)=\mathrm{Hess}_y(\cdot)(Z,Z)$. The Hessian in $y$ of $-\log p_\sigma$ contains: $\gamma\id$ from the Gaussian factor; the identity on the last
block from $u^*Au/2=|y_A|^2/2$; $V''(s_e)$ on the $e$-th stretch, since
$s_e=c_e+y_e$; nonnegative terms from the upper walls; at least
$-\omega\id$ from $\sum W_T$; and nothing from linear terms. Finally, approximation extends the identity from smooth to $L^2$ right-hand sides.
\end{proof}

We can now prove the Poincar\'e inequality.

\begin{proposition}\label{s6:Pbound}
Under (BH), $\CP\le C$.
\end{proposition}

The proof rests on the fact that, for a log-concave measure, linear functions are the worst test functions: by the Kannan--Lov\'asz--Simonovits bound, the Poincar\'e
constant is at most an absolute constant times the largest variance of a
linear function. Moreover, variances of linear functions can be computed with
Bochner's identity, and inequality \eqref{reg:trace} brings in the curvature of
the walls near contact, which makes them small. However, two obstacles remain:
$\mu$ is only nearly log-concave (because of the $W_T$), and inequality \eqref{reg:trace} holds only on the good sets $G_e$. Both are handled by a
Gaussian localization. Specifically, conditioning on a noisy observation $\mathbf Y$ of $y$ makes the measure uniformly log-concave, and for a typical $\mathbf Y$
inequality \eqref{reg:trace} is available for all bonds except a few. For those
few bonds, we use a weak metric, and their total contribution is
controlled by an entropy argument.

\begin{proof}
We may assume $\CP\ge1$. Next, put $\kappa=L^{-6}$ and $\gamma=2\kappa$; since
$\kappa>\omega$, the measures $\sigma$ below are log-concave. Moreover, fix a small $\eta>0$ (chosen below), and let $G_e$, $\cV_e$ be given by
Lemma~\ref{s6:motion} applied with $\eta/4$ in place of $\eta$, so that
$\mu(G_e)\ge1-\eta/4$. Accordingly, all constants $C_\eta$ below depend only on $\eta$.

We first prove a Poincar\'e inequality for a localized measure, in a modified metric.
To this end, fix $\mathbf r$ and let $\sigma$ be as in Lemma~\ref{s6:motion}(c) with
$\gamma=2\kappa$. We call a bond $e$ \textbf{selected} if
$|(J^*\mathbf r)_i|\le1$ at all sites moved by $\cV_e$ and
$\sigma(G_e)\ge1-\eta$. Next, let $\Pi$ be the orthogonal projection, in the ambient space of $y$, onto the last block and onto the coordinates $y_e$ of the selected bonds. Since $\Pi$ need not preserve $\cY$, let $P_\cY$ be the orthogonal projection onto $\cY$, and define the symmetric positive definite operator $M$ on $\cY$ by \[ M^2=P_\cY\Pi|_\cY+\kappa\id_\cY,\qquad\text{so that}\qquad |My|^2=|\Pi y|^2+\kappa|y|^2\quad(y\in\cY),\qquad \|\Pi M^{-1}\|\le1 . \] We use the metric $|\xi|=|My|$ on $\cY$.
In $\xi$, which ranges over $\cY$ identified isometrically with a Euclidean space, the measure $\sigma$ is log-concave, so by the Kannan--Lov\'asz--Simonovits bound \cite[Theorem~1.1]{BKL},
\cite[Theorem~6.1]{SZ} its Poincar\'e constant is at most $C_*\Lambda$,
where $\Lambda$ is the largest eigenvalue of its covariance matrix (in
$\xi$) and $C_*$ is an absolute constant. Let $e_1$ be a corresponding unit eigenvector, $f(\xi)=e_1\cdot(\xi-\E_\sigma\xi)$ (so $\Var f=\Lambda$),
and solve $\cL g=f$ as in Lemma~\ref{s6:bochner}. Then, testing the equation with linear functions $a\cdot\xi$ gives $\E_\sigma\nabla_\xi
g=\Cov_\sigma(\xi)e_1=\Lambda e_1$; testing it with $g$ and using the
Poincar\'e inequality for $g$ gives $\E|\nabla_\xi g|^2=\E fg\le
\sqrt\Lambda\sqrt{C_*\Lambda\E|\nabla_\xi g|^2}$. Since $MZ=\nabla_\xi g$,
\begin{equation}\label{s6:P1}
 |\E_\sigma MZ|=\Lambda,\qquad \E_\sigma|MZ|^2\le C_*\Lambda^2 .
\end{equation}

We now bound $|\E MZ|^2=|\Pi\,\E Z|^2+\kappa|\E Z|^2$ from above (this is the identity $|My|^2=|\Pi y|^2+\kappa|y|^2$ for $y\in\cY$). By \eqref{reg:boch} with
$\E f^2=\Lambda$, the last block and the term $\kappa|Z|^2$ are controlled:
$|\E Z_A|^2\le\E|Z_A|^2\le\Lambda$, and
$\kappa|\E Z|^2\le\kappa\E|Z|^2\le(\gamma-\omega)\E|Z|^2\le\Lambda$. For a selected bond, we split $\E Z_e=\E[Z_e\mathds{1}_{G_e}]+\E[Z_e\mathds{1}_{G_e^c}]$, so that
\[
 (\E Z_e)^2\le2\,\E_\sigma[Z_e^2\mathds{1}_{G_e}]+2\,\sigma(G_e^c)\,\E_\sigma Z_e^2 .
\]
For the first term, we use \eqref{reg:trace} with $j=2$:
\[
 \E_\sigma[Z_e^2\mathds{1}_{G_e}]\le C_\eta\E_\sigma\Big[\sum_{v\in\cV_e}|\partial_vZ_e|^2+\eps^{-2}\mathds{1}_{\{s_e\in\Ieps\}}Z_e^2\Big].
\]
On $\Ieps$, $\eps^{-2}\le CV''(s_e)$. For the derivatives, we write $\mathsf A=D_\xi^2g$, a symmetric operator on $\cY$. Then, $\partial_vZ=M^{-1}\mathsf AMv$. For a selected bond, $Z_e$ is the $e$-th coordinate of $\Pi Z$, so $\partial_vZ_e$ is the $e$-th coordinate of $(\Pi M^{-1}\mathsf A)(Mv)$, and $|\partial_vZ_e|\le|\mathsf r_e|\,|Mv|$, where $\mathsf r_e$ is the row of $\Pi M^{-1}\mathsf A$ indexed by $e$. Since $|Mv|\le2|v|\le C_\eta$ and $\cV_e$ has at most $C_\eta$ elements, \[ \sum_{e\ \rm selected}\ \sum_{v\in\cV_e}|\partial_vZ_e|^2\le C_\eta\sum_e|\mathsf r_e|^2\le C_\eta\|\Pi M^{-1}\mathsf A\|_{\rm HS}^2\le C_\eta\|\mathsf A\|_{\rm HS}^2=C_\eta|D_\xi^2g|^2 , \] by $\|\Pi M^{-1}\|\le1$.
By \eqref{reg:boch}, summing the first terms over the selected bonds gives
at most $C_\eta\Lambda$. Meanwhile, the second terms sum to at most
$2\eta\E|\Pi Z|^2\le2\eta\E|MZ|^2\le2\eta C_*\Lambda^2$ by \eqref{s6:P1}.
Altogether,
\[
 \Lambda^2=|\E MZ|^2\le C_\eta\Lambda+2\eta C_*\Lambda^2 .
\]
Choosing $\eta$ with $2\eta C_*\le1/2$, we get $\Lambda\le C$. Hence,
\emph{$\sigma$ satisfies a Poincar\'e inequality with an absolute
constant in the metric $|\xi|$}:
\begin{equation}\label{s6:P1b}
 \Var_\sigma F\le C\,\E_\sigma\inner{\nabla_yF}{(\Pi+\kappa\id)^{-1}\nabla_yF}.
\end{equation}
(Here the dual norm of the metric $|\xi|$ is bounded by its ambient counterpart: for $p\in\cY$, \[ \inner p{M^{-2}p}=\sup_{y\in\cY}\big(2\inner py-|My|^2\big)\le\sup_{y}\big(2\inner py-\inner y{(\Pi+\kappa\id)y}\big)=\inner p{(\Pi+\kappa\id)^{-1}p}, \] where the second supremum is over the ambient space. The operator $(\Pi+\kappa\id)^{-1}$ equals $(1+\kappa)^{-1}\le1$ on the range of
$\Pi$, that is, on the last block and the selected stretches, and $\kappa^{-1}$
on the stretches of the bonds that are not selected.) This metric is weak, since
$\kappa$ is small, exactly in the coordinates that $\Pi$ omits.

Next, we localize $\mu$ by a Gaussian. To this end, let $\mathbf G$ be a standard Gaussian vector on $\cY$ independent of
$y\sim\mu$, and $\mathbf Y=\sqrt{2\kappa}\,y+\mathbf G$. Then, the conditional density of $\mathbf Y$ given $y$ is proportional to
$\exp(-|\mathbf Y-\sqrt{2\kappa}y|^2/2)$, so the conditional law of $y$
given $\mathbf Y$ is
\[
 \sigma_{\mathbf Y}(dy)\propto\mu(dy)\exp\big(\sqrt{2\kappa}\,\mathbf Y\cdot y-\kappa|y|^2\big),
\]
the localized measure $\sigma$ above with $\mathbf r=\sqrt{2\kappa}\,\mathbf Y$
and $\gamma=2\kappa$. For every $F$,
\begin{equation}\label{s6:decomp}
 \Var_\mu F=\E\big[\Var_{\sigma_{\mathbf Y}}F\big]+\Var\big(\E[F\mid\mathbf Y]\big).
\end{equation}
We claim that passing between $y$ and $\mathbf Y$ contracts relative
entropy by the factor $2\kappa\CLS$, in both directions.
\begin{itemize}
\item \emph{From $y$ to $\mathbf Y$.} Let $\nu\ll\mu$. We couple $\nu$ and $\mu$ by the optimal map $\cT$ and add the same Gaussian to both. By joint
  convexity of relative entropy, the law of $\mathbf Y$ under $\nu$ has
  entropy relative to its law under $\mu$ at most
  $\E\,\cD\big(N(\sqrt{2\kappa}\cT y,\id)\mid N(\sqrt{2\kappa}y,\id)\big)=\kappa\E|U|^2\le2\kappa\CLS\,\cD(\nu\mid\mu)$.
\item \emph{From $\mathbf Y$ to $y$.} Let $b(\mathbf Y)>0$ be bounded with
  $\E b=1$, and $q(y)=\E[b\mid y]$, the density with respect to $\mu$ of
  the law of $y$ under $b\,d\P$. Then, Gaussian integration by parts gives
  $\nabla q=\sqrt{2\kappa}\,\E[\mathbf Gb\mid y]$. Conditionally on $y$,
  $b/q$ is a probability density with respect to the law of $\mathbf G$,
  and, for any such density $\rho$, one has $|\E_\rho\mathbf G|^2\le2\cD(\rho\mid N(0,\id))$
  (for example, by Talagrand's inequality); hence
  $|\E[\mathbf Gb\mid y]|^2\le2q\,\E[b\log(b/q)\mid y]$. Applying the
  logarithmic Sobolev inequality of $\mu$ to $\sqrt q$,
  \[
   \Ent_\mu q\le\tfrac{\CLS}2\E\frac{|\nabla q|^2}q
   \le2\kappa\CLS\,\E[b\log(b/q)]=2\kappa\CLS\big(\Ent b-\Ent_\mu q\big),
  \]
  so $\Ent_\mu q\le2\kappa\CLS\Ent b$. Finally, general $b$ follow by truncation.
\end{itemize}
Applying the first contraction to $d\nu/d\mu=1+sF$ with $\E_\mu F=0$ and
letting $s\to0$ (both relative entropies are $\frac{s^2}2$ times a
variance, to leading order) gives
\begin{equation}\label{s6:varcontr}
 \Var\big(\E[F\mid\mathbf Y]\big)\le2\kappa\CLS\Var_\mu F .
\end{equation}

The bonds omitted from the selection are rare. To quantify this, let $\cA_e$ be the event, depending on $\mathbf Y$, that the bond $e$ is
not selected for $\mathbf r=\sqrt{2\kappa}\,\mathbf Y$. We claim that
\begin{equation}\label{s6:omit}
 \P(\cA_e)\le C_\eta e^{-2\vartheta},\qquad \vartheta=\frac{c_\eta}{\kappa\CLS}.
\end{equation}
There are two reasons for omission.
\begin{itemize}
\item \emph{$|(J^*\mathbf r)_i|>1$ at some moved site.} Here,
  $J^*\mathbf r=2\kappa J^*y+\sqrt{2\kappa}J^*\mathbf G$ with $J^*y=Ku$. The component $(J^*\mathbf G)_i$ is a centered Gaussian of bounded variance,
  so $\sqrt{2\kappa}|(J^*\mathbf G)_i|>\frac12$ has probability at most
  $Ce^{-c/\kappa}$. Similarly, the component $(J^*y)_i$ is a centered linear function
  of $y$ with bounded gradient; by the logarithmic Sobolev inequality
  applied to $e^{\theta\cdot y/2}$ (Herbst's argument),
  $\log\E e^{x\cdot y}\le\CLS|x|^2/2$, so $2\kappa|(J^*y)_i|>\frac12$ has
  probability at most $Ce^{-c/(\kappa^2\CLS)}$. Moreover, the number of moved sites is at most $C_\eta$, and both bounds are at most
  $e^{-c/(\kappa\CLS)}$ because $\CLS\ge\CP\ge1$ and $\kappa\le1$.
\item \emph{$\sigma_{\mathbf Y}(G_e)<1-\eta$.} Let $\mathcal B$ be this
  event and $\nu_{\mathcal B}=\E[\sigma_{\mathbf Y}\mid\mathcal B]$ the law
  of $y$ given $\mathcal B$. Then, $\nu_{\mathcal B}(G_e)<1-\eta$ while
  $\mu(G_e)\ge1-\eta/4$, so by Pinsker's inequality
  $\cD(\nu_{\mathcal B}\mid\mu)\ge2(3\eta/4)^2$. By the contraction from
  $\mathbf Y$ to $y$ (with $b=\mathds{1}_{\mathcal B}/\P(\mathcal B)$), this is
  at most $2\kappa\CLS\log(1/\P(\mathcal B))$. Hence,
  $\P(\mathcal B)\le e^{-c_\eta/(\kappa\CLS)}$.
\end{itemize}

We can now conclude. On a fixed approximating domain, the spectrum of $\cL$ is discrete, so we may let $F$ be an eigenfunction for the smallest nonzero eigenvalue $1/\CP$,
normalized by $\Var F=1$, so that $\E|\nabla F|^2=1/\CP$. Next, we insert \eqref{s6:P1b} (for each $\mathbf Y$) and \eqref{s6:varcontr} into
\eqref{s6:decomp}. Since $(\Pi+\kappa\id)^{-1}\le\id$ on the range of $\Pi$
and $=\kappa^{-1}$ on the stretches of the omitted bonds,
\begin{equation}\label{s6:P2}
 1-2\kappa\CLS\le\frac C\CP+\frac C\kappa\sum_e\E\big[(\nabla F)_e^2\mathds{1}_{\cA_e}\big].
\end{equation}
To bound the last sum we use the entropy inequality
$\E[\Phi\psi]\le\E[\Phi]\log\E e^{\psi}+\Ent(\Phi)$, valid for
$\Phi\ge0$ and any $\psi$. We apply it to $\Phi=\E[(\nabla F)_e^2\mid\mathbf
Y]$ and $\psi=\vartheta\mathds{1}_{\cA_e}$. By \eqref{s6:omit},
$\log\E e^\psi\le e^\vartheta\P(\cA_e)\le C_\eta e^{-\vartheta}$. By the
contraction from $y$ to $\mathbf Y$ and the logarithmic Sobolev inequality
applied to $(\nabla F)_e$, $\Ent(\Phi)\le2\kappa\CLS\Ent_\mu((\nabla
F)_e^2)\le4\kappa\CLS^2\E|\nabla(\nabla F)_e|^2$. Therefore,
\[
 \E\big[(\nabla F)_e^2\mathds{1}_{\cA_e}\big]\le\frac1\vartheta\Big(C_\eta e^{-\vartheta}\,\E(\nabla F)_e^2
 +4\kappa\CLS^2\,\E|\nabla(\nabla F)_e|^2\Big).
\]
Summing over $e$, and using $\sum_e\E(\nabla F)_e^2\le1/\CP$,
$\sum_e\E|\nabla(\nabla F)_e|^2\le\E|D^2F|^2$ and $1/(\kappa\vartheta)=\CLS/c_\eta$,
the last term of \eqref{s6:P2} is at most
\[
 C_\eta\Big(\CLS\,e^{-\vartheta}\,\frac1\CP+\kappa\CLS^3\,\E|D^2F|^2\Big).
\]
Bochner's identity for the eigenfunction gives
$\E|D^2F|^2\le\CP^{-2}+\omega/\CP\le2$. Finally, under (BH), $\vartheta\ge c_\eta L^6/L^{3/2}$, so $\CLS e^{-\vartheta}=o(1)$, and
$\kappa\CLS^3\le L^{-3/2}$, $2\kappa\CLS\le2L^{-9/2}$. Hence,
$1-o(1)\le C/\CP+o(1)$, that is, $\CP\le C$.
\end{proof}

\subsection{The logarithmic Sobolev inequality}\label{s6:lsi}
With the Poincar\'e inequality in hand, we turn to the logarithmic Sobolev constant; the bound $\CLS\le CL$ proved here closes the bootstrap. We follow the strategy of \cite{LS}. The idea is to test the
log-Sobolev inequality on an extremal function and to compare two
expressions for the transport displacement to the corresponding reweighted measure: a lower bound proportional to $\CLS$, forced by extremality, and
an upper bound of order $L$, coming from \eqref{reg:trace} and the
widths of the constraints.

\begin{proposition}\label{s6:Rbound}
Under (BH), $\CLS\le CL$.
\end{proposition}

\begin{proof}
If $\CLS=\CP$, we are done by Proposition~\ref{s6:Pbound}, so assume
$\CLS>\CP$.

We first produce an extremal function: we claim that there is a nonconstant $f\ge0$ with $\E f^2=1$ and
$\Ent(f^2)=2\CLS\E|\nabla f|^2$. To this end, we work on a fixed approximating domain, where $H^1$ embeds compactly in $L^{2+b}$ for some $0<b<1$. We take a maximizing sequence for $\Ent(f^2)/\E|\nabla f|^2$ with $\E f^2=1$, and we write $D=\E|\nabla f|^2$. If $D\to\infty$, the ratio tends to zero, since
$\Ent(f^2)\le\frac2b\log\E|f|^{2+b}=O(\log(2+D))$ by Jensen's inequality
and the Sobolev embedding. If $D\to0$, Taylor expansion of
$x\mapsto x^2\log x^2$ around $\E f$ gives
$\Ent(f^2)=2\Var f+O(D^{1+b/2})\le2\CP D+o(D)$, so the ratio is at most
about $2\CP<2\CLS$. Hence, $D$ stays in a compact subset of $(0,\infty)$,
and compactness gives a maximizer (a classical observation of Rothaus).
In the limit, the Euler--Lagrange equation is
\[
 \CLS\,\cL f=f\log f\qquad\text{with Neumann boundary condition},
\]
where $\cL$ is the generator of $\mu$. Sobolev iteration gives $C^2$
regularity, since $x\log x$ is locally H\"older and grows slower than any
$x^{1+b}$. Moreover, $f>0$: for $f_s=e^{-s\cL}f$, Jensen's inequality for
the convex function $x\log x$ gives $\partial_sf_s\le-f_s\log f_s/\CLS$,
hence $0<f_s\le f^{\exp(-s/\CLS)}$ for $s>0$ by positivity of the heat
kernel.

Next, we study the measure reweighted by the extremal function. To this end, let $d\rho=f^2d\mu$, $\mathbf w=\nabla\log f^2$,
$\cD_0=\cD(\rho\mid\mu)=\Ent(f^2)$, and $I_0=\E_\rho|\mathbf
w|^2=4\E|\nabla f|^2=2\cD_0/\CLS$. We need two facts: \begin{enumerate}[label=(\roman*)]
\item \emph{$\rho$ satisfies the log-Sobolev inequality with the same
  constant $\CLS$.} To see this, we write the inequality for the function $fg$ and use the Euler--Lagrange equation tested against $fg^2$, which says
  $2\CLS\E[\nabla f\cdot\nabla(fg^2)]=\E[f^2g^2\log f^2]$. Since
  $|\nabla(fg)|^2=\nabla f\cdot\nabla(fg^2)+f^2|\nabla g|^2$ and
  $\Ent_\mu(f^2g^2)=\Ent_\rho(g^2)+\E[f^2g^2\log f^2]$, the terms with $\log f$ cancel, and one is left with \[ \Ent_\rho(g^2)\le2\CLS\E_\rho|\nabla g|^2 . \]
\item \emph{$\E_\rho|D\mathbf w|^2\le(\CLS^{-1}+\omega)I_0$.} From
  $\cL\log f^2=\CLS^{-1}\log f^2+|\mathbf w|^2/2$, one gets, by
  differentiating, $\cL_\rho\mathbf w=(\CLS^{-1}\id+D^2\log p_\mu)\mathbf
  w$, where $\cL_\rho=\cL-\mathbf w\cdot\nabla$ is the generator of $\rho$
  (Neumann $W^{3,p}$ regularity justifies this). Pairing with $\mathbf w$ under $\rho$ as in Lemma~\ref{s6:bochner} then gives the claim; the boundary term has the right sign because $\mathbf w$ is tangent to the convex boundary, and
  $D^2\log p_\mu\le\omega\id$ by Lemma~\ref{s6:convex}.
\end{enumerate}
Let $b_i^2=\E_\rho\mathbf w_i^2$, so $\sum_ib_i^2=I_0$. Since $x\log x\ge
x\log M^2$ for $x\ge M^2$ and $x\log x\ge-1/e$, applied to $\mathbf
w_i^2/b_i^2$, and by (i) and (ii),
\begin{equation}\label{s6:wtail}
 2\log M\sum_i\E_\rho\big[\mathbf w_i^2\mathds{1}_{\{|\mathbf w_i|>Mb_i\}}\big]
 \le\sum_i\Ent_\rho(\mathbf w_i^2)+\frac{I_0}e\le CI_0 .
\end{equation}

Extremality forces a lower bound on the transport cost. To see this, let $\cT$ be the optimal map from $\mu$ to $\rho$ and $U=\cT-y$. Applying
the change of variables of Lemma~\ref{s6:ot} to the inverse map, bounding
the logarithm of the Jacobian by the divergence of $\cT^{-1}-\id$ and
integrating by parts against $\rho$ (the HWI argument of \cite{OV}),
\[
 \cD_0\le\E\big[\mathbf w(\cT)\cdot U\big]+\tfrac\omega2\E|U|^2 .
\]
Here, $\E|U|^2\le2\CLS\cD_0=\CLS^2I_0$, so the last term is
$\le\omega\CLS\cD_0\le\cD_0/4$. Next, we split $\mathbf w_i(\cT)U_i$ according to whether $|\mathbf w_i|\le Mb_i$. By Cauchy--Schwarz and \eqref{s6:wtail},
the large values contribute at most
$(CI_0/\log M)^{1/2}(\CLS^2I_0)^{1/2}=C\cD_0/\sqrt{\log M}\le\cD_0/4$ for a
large fixed $M$. Meanwhile, the remaining part is at most $M\sum_ib_i\E|U_i|$, so by
Cauchy--Schwarz,
\[
 \tfrac12\cD_0\le M\sqrt{I_0}\Big(\sum_i(\E|U_i|)^2\Big)^{1/2},
 \qquad\text{hence}\qquad c\,\CLS\,\cD_0\le\sum_i\big(\E|U_i|\big)^2 .
\]

Inequality \eqref{reg:trace} gives a matching upper bound. Here, the index $i$ runs over the last block and over the bonds. By
\eqref{reg:ot} (applied to $\mu$ and $\rho$), all three terms on its left
are at most $2\cD_0$.

Consider first the last block. The convexity remainder of the quadratic term
$|y_A|^2/2$ is $|U_A|^2/2$, so $\sum_{i\in A}(\E|U_i|)^2\le\E|U_A|^2\le4\cD_0$.

For the bonds, we write $\E|U_e|=a_e+\E[|U_e|\mathds{1}_{G_e^c}]$ with
$a_e=\int_{G_e}|U_e|\,d\mu$. Then,
$(\E|U_e|)^2\le2a_e^2+2\mu(G_e^c)\E U_e^2$, so
\[
 \sum_e(\E|U_e|)^2\le2|a|^2+2\eta\E|U|^2\le2|a|^2+4\eta\CLS\cD_0 .
\]
To bound $|a|$, we multiply inequality \eqref{reg:trace} (with
$\sigma=\mu$, $j=1$, $f=U_e$) by $a_e$ and sum over $e$:
\begin{equation}\label{s6:abound}
 |a|^2\le C_\eta\sum_ea_e\,\E\Big[\sum_{v\in\cV_e}|\partial_vU_e|+\eps^{-1}\mathds{1}_{\{s_e\in\Ieps\}}|U_e|\Big].
\end{equation}
(Since $U$ is only of bounded variation, $\partial_vU_e$ is a measure; the
inequality holds after mollifying in the compact region traversed by the
motions.) We bound the two kinds of terms.
\begin{itemize}
\item \emph{Terms near contact.} Let $s=s_e(y)\in\Ieps$ and let
  $r(U)=V(s+U)-V(s)-V'(s)U$ be the convexity remainder of the lower wall
  of $e$, so that $r(U_e)=\Delta_V$. Since $V''\ge c\eps^{-2}$ on
  $[\eps/4,2\eps/3]$, $r(U)\ge cU^2/\eps^2$ for $|U|\le\eps/12$. For larger $|U|$, on the other hand, $r$ is convex with $r(0)=0$, so $r(U)/|U|$ is nondecreasing and
  $r(U)\ge c|U|/\eps$. In both cases, $|U_e|/\eps\le
  C(\sqrt{\Delta_V}+\Delta_V)$. As $\sum_e\E\Delta_V\le2\cD_0$, these terms
  contribute at most $C|a|\sqrt{\cD_0}+C\max_ea_e\,\cD_0$ to the sum in
  \eqref{s6:abound}, by Cauchy--Schwarz.
\item \emph{Derivative terms.} Here, $\partial_vU_e=(Nv)_e+(D^s\cT\,v)_e$.
  We split $N=N_1+Q$, where $N_1$ has the eigenvalues of $N$ in $[-1,1]$ and
  $Q\ge0$ those above $1$ (recall $N\ge-\id$). Since $x-\log(1+x)\ge cx^2$ on $(-1,1]$ and $\ge cx$ for $x>1$, \eqref{reg:ot} gives
  $\E\|N_1\|_{\rm HS}^2\le C\cD_0$ and $\E\tr Q\le C\cD_0$; also $\int
  p_\mu\,d\tr D^s\cT\le2\cD_0$. For $N_1$, we extend $N_1$, $Q$ and the singular positive matrix measure $D^s\cT$ by zero on $\cY^\perp$, and we write $\mathbf e_e$ for the coordinate vector of $y_e$. Then, $|(N_1v)_e|=|\inner{N_1P_\cY\mathbf e_e}{v}|\le C_\eta|N_1P_\cY\mathbf e_e|$, and, since $\sum_e(P_\cY\mathbf e_e)\otimes(P_\cY\mathbf e_e)\preceq\id_\cY$, the sum over bonds of these squared norms is at most $\|N_1\|_{\rm HS}^2$. Hence, these terms contribute at most $C_\eta\sum_ea_e\E|N_1P_\cY\mathbf e_e|\le C_\eta|a|\,(\E\|N_1\|_{\rm HS}^2)^{1/2}\le C_\eta|a|\sqrt{\cD_0}$. For the nonnegative matrix $Q$, on the other hand, we have $2|(Qv)_e|\le Q_{ee}+v^*Qv$, and the families $\cV_e$ together satisfy $\sum_e\sum_{v\in\cV_e}vv^*\le C_\eta\id$: if $V$ is the matrix whose columns are the underlying site directions, bounded overlap of their supports gives $\|V\|\le C_\eta$, projecting away translations is contractive and $\|J\|\le C$, so $\sum_e\sum_{v\in\cV_e}vv^*=(JV)(JV)^*\preceq C_\eta\id$ (the vectors $v\in\cV_e$ themselves need not have bounded support). Hence, these terms contribute at
  most $C_\eta\max_ea_e\,\E\tr Q\le C_\eta\max_ea_e\,\cD_0$. The singular part $D^s\cT\ge0$ is treated in the same way as $Q$.
\end{itemize}
Thus, $|a|^2\le C_\eta(|a|\sqrt{\cD_0}+\max_ea_e\,\cD_0)$, hence
$|a|^2\le C_\eta(\cD_0+\max_ea_e\,\cD_0)$. Finally, $|U_e|\le CL$: under
both $\mu$ and $\rho$, the lower margin of $e$ takes values in $[0,CL]$,
because the upper walls confine the increments. Hence, $\max_ea_e\le CL$
and $|a|^2\le C_\eta L\cD_0$. Altogether,
\[
 \sum_i(\E|U_i|)^2\le C_\eta L\,\cD_0+4\eta\,\CLS\cD_0+4\cD_0 .
\]

Comparing the two bounds and choosing $\eta$ small, we obtain $\CLS\le CL$.
\end{proof}

It remains to remove the bootstrap hypothesis. As before, we work on a fixed approximating domain. For $0\le\tau\le1$, we add $\tau|Ju|^2/2$ to the energy, and let $\CLS(\tau)$ be the log-Sobolev
constant of the resulting centered law. This replaces $A$ by $A+\tau K$,
and since $|(Bu,(A+\tau K)^{1/2}u)|^2=(1+\tau)|y|^2$, it multiplies the
squared metric by $1+\tau\le2$. Moreover, hypotheses \ref{s6:H1}--\ref{s6:H4} hold for every $\tau$ with the same constants, so
Propositions~\ref{s6:Pbound} and~\ref{s6:Rbound} give a constant $C_0$,
independent of $\tau$, such that
\[
 \CLS(\tau)\le L^{3/2}\quad\Longrightarrow\quad\CLS(\tau)\le C_0L .
\]
Three facts finish the argument.
\begin{enumerate}[label=(\roman*)]
\item At $\tau=1$, the Hessian is bounded below by $1-\omega$ in the original metric, while the squared norm in the metric for $A+\tau K$ is twice the original squared norm. Hence, the Bakry--\'Emery criterion \cite{BE} gives $\CLS(1)\le2/(1-\omega)\le4$ (the boundary term has the favorable sign, as in \eqref{reg:boch}), which suffices for the continuity argument.
\item $\tau\mapsto\CLS(\tau)$ is continuous. Indeed, the centering field depends
  continuously on $\tau$, by coercivity and uniqueness in
  Lemma~\ref{s6:variational}; on the bounded domain, the densities for
  nearby values of $\tau$ therefore have ratio uniformly close to one, and
  the Holley--Stroock perturbation lemma \cite{HS} applies.
\item For $L$ large, $C_0L<L^{3/2}$.
\end{enumerate}
Let $\mathcal S=\{\tau\in[0,1]:\CLS(\tau)\le C_0L\}$. It contains $1$ by
(i), and it is closed by (ii). It is also open: if $\tau\in\mathcal S$,
then by (ii) and (iii) $\CLS<L^{3/2}$ near $\tau$, hence $\CLS\le C_0L$
near $\tau$. Since $[0,1]$ is connected, $\mathcal S=[0,1]$; in particular
$\CLS(0)\le C_0L$ without assuming (BH). The transport inequality in \eqref{reg:func} then follows by the Otto--Villani theorem, and the Poincar\'e
inequality by Proposition~\ref{s6:Pbound}, now that (BH) is known.

Finally, we pass from the approximating domains to the full domain. Since the constants are uniform in $m$, the inequalities hold for the limit measure, for smooth test functions. They extend to weighted Sobolev
functions by truncation, a cutoff near the boundary, and mollification,
because the density vanishes at the boundary faster than any power.
Moreover, inequality \eqref{reg:tiny} passes to the limit by convergence,
\eqref{reg:trace} holds directly (there is no exceptional set any more),
and \eqref{reg:ot} remains valid since $\log p_\mu(\cT)$ is integrable by
entropy duality and $\int\sqrt{p_\mu}<\infty$. This completes the proof of
Theorem~\ref{reg:main}(a).

\subsection{The remaining assertions of the theorem}\label{s6:variations}
With the functional inequalities proved, it remains to derive the probability and moment bounds of Theorem~\ref{reg:main}. We begin with a simple observation: every wall vanishes with probability at least $1/2$. For the lower walls, this follows from \eqref{reg:tiny} (with $r=\eps$); for the upper walls, the log-Sobolev inequality with $\CLS\le CL$ gives Gaussian concentration of $\ell_\alpha(D_eu)$ at scale $\sqrt L$, so leaving the flat region $\{\le L/2\}$ has probability at most $Ce^{-cL}$.

Let $\nu$ be $\mu$ conditioned on an event on which specified walls
$V_i$ exceed values $v_i>0$, and apply \eqref{reg:ot}. Wherever the wall
$V_i$ is flat at the starting point $y$, its convexity remainder is
$\Delta_{V_i}=V_i(\cT y)\ge v_i$. Hence,
$\sum_iv_i/2\le(1+C\omega\CLS)\cD_0$, that is, the event has probability at
most $e^{-c\sum v_i}$. For an upper wall, in particular, a fractional margin below $r$ means $C_\alpha\ge c/r$ when $0<r\le1/4$, which gives the bound $Ce^{-c/r}$ in Theorem~\ref{reg:main}(b) for these $r$; for larger $r$, the bound holds after the constant $C$ is increased. For lower walls, the bound $C\sqrt r$ is
\eqref{reg:tiny}. Finally, for mixed events on $n$ bonds, at least half of the bonds satisfy the same one of the two events; we apply \eqref{reg:tiny} or the bound $e^{-c\sum v_i}$ (with one upper wall chosen per bond) to these bonds, and we sum over the at most $C^n$ choices of bonds and walls. This
gives $(Cr^{1/4})^n$.

Next, we bound the moments of the derivatives of the walls. By
\eqref{s6:Vderiv}, $|V^{(j)}|\le C\eps^{-j}(1+V)^{2j}$, and the derivatives of $C_\alpha$ satisfy the bound stated after \eqref{s6:Vderiv}. By the previous paragraph, each wall has an
exponential tail, $\P(V(s_e)\ge v)\le e^{-cv}$, and each upper wall is
nonzero with probability at most $Ce^{-cL}$. Hence,
$\E|V^{(j)}(s_e)|^4\le C\eps^{-4j}\E(1+V)^{8j}\le C\eps^{-4j}$, and, by
Cauchy--Schwarz, $\E|C_\alpha^{(j)}|^4\le(\E\,{\rm poly}(C_\alpha))^{1/2}\P(C_\alpha\ne0)^{1/2}\le
Ce^{-cL}$. Moreover, at a point of the segment between two arguments $s,s'$,
convexity gives $V(\theta s+(1-\theta)s')\le\max(V(s),V(s'))$, and an upper
wall is nonzero there only if it is nonzero at one of the endpoints; so
the same bounds hold, for any coupling of $s$ and $s'$. This proves
Theorem~\ref{reg:main}(c).

\begin{lemma}\label{s6:firstderiv}
In the setting of Theorem~\ref{reg:main}, $F$ is $C^1$ and
$F'=-\E_\mu[\partial_PH_P]$. In particular, with $\lambda_e=F_{c_e}$,
\[
 c_0\le\lambda_e=\E[-V'(s_e)]\le C,\qquad|F_{q_\alpha}|\le Ce^{-cL},
 \qquad\|F_{p_T}\|\le Cw_T,
\]
where $p_T$ collects the offsets in $W_T$. Moreover, the margins have
exponential tails with rate $\lambda_e$:
\[
 \P(s_e\ge b)\le\exp\Big(-\frac{\lambda_e(b-\eps)}{1+C\omega\CLS}\Big)\quad(b\ge\eps),
 \qquad\text{hence}\qquad c_e\le\eps+\frac{1+C\omega\CLS}{\lambda_e} .
\]
\end{lemma}

\begin{proof}
The walls are smooth, the covariance is invertible, and the centering field is
therefore a $C^1$ function of $P$ by the implicit function theorem. By
the envelope theorem (the derivative of $\log Z$ in $h$ is $\E u=0$ at
$h_*$), $F'=-\E\,\partial_PH_P$. The bounds on $F_{q_\alpha}$ and $F_{p_T}$ then follow from Theorem~\ref{reg:main}(c) and the bound $w_T$ on
the derivatives of $W_T$.

For the lower bound on $\lambda_e$, we apply \eqref{reg:trace} to $f\equiv1$:
$1-\eta\le\mu(G_e)\le C_\eta\eps^{-1}\P(s_e\in\Ieps)$, so
$\P(s_e\in\Ieps)\ge c\eps$. Since $-V'\ge c/\eps$ on $\Ieps$ and $-V'\ge0$
everywhere, $\lambda_e\ge c_0$.

For the upper bound, let $\nu$ be $\mu$ conditioned on $\{s_e\ge b\}$
with $b\ge\eps$. Then, at a point where $s_e<\eps$, convexity of $V$ between
$s_e$ and $\eps$ (where $V=0$) gives
$\Delta_V\ge-V'(s_e)(s_e(\cT y)-\eps)\ge-V'(s_e)(b-\eps)$; where $s_e\ge\eps$
the same inequality holds trivially. Taking expectations in \eqref{reg:ot}, we obtain $\lambda_e(b-\eps)\le(1+C\omega\CLS)\cD_0$, that is, $\P(s_e\ge b)\le\exp(-\lambda_e(b-\eps)/(1+C\omega\CLS))$. Integrating over $b$, we find $c_e=\E s_e\le\eps+(1+C\omega\CLS)/\lambda_e$. Since $c_e\approx2$,
this gives $\lambda_e\le C$.
\end{proof}

\begin{remark}\label{s6:contactdensity}
Write the density of $s_e$ under $\mu$ as $p(s)=e^{-V(s)}q(s)$; thus $q$ is the marginal density of $s_e$ under the measure obtained from $\mu$ by removing the wall of $e$ from its density while keeping the original normalizing constant of $\mu$ (so $q$ need not be a probability density; renormalizing the wall-deleted law would change the identity below), and $q=p$ on $[\eps,\infty)$. Since $(e^{-V})'(s)=\eps^{-1}\phi'(s/\eps)$ is a
probability density on $[0,\eps]$,
\[
 \lambda_e=\E[-V'(s_e)]=\int_0^\eps\eps^{-1}\phi'(s/\eps)\,q(s)\,ds .
\]
Thus, $\lambda_e$ is the density of the gap $s_e$ \emph{at contact},
smoothed over the window $[0,\eps]$. In these terms, Lemma~\ref{s6:firstderiv} says that this contact density is bounded above and below, uniformly in the size of
the system.

As in Remark~\ref{s6:toy}, the simplest model shows why this is the right quantity. Let $s\ge0$ be a single gap with a hard wall at $0$ and no other constraint, and prescribe
its mean $\E s=c$. Its law of maximal entropy is exponential with mean $c$, so
\[
 F(c)=1+\log c,\qquad \lambda=F'(c)=\frac1c=\text{(density of }s\text{ at }0).
\]
In a one-dimensional gas of hard rods the gaps are, in the thermodynamic
limit, independent exponentials, and $1/c$ is the pressure (in units of
the temperature); so $\lambda$ is a pressure, the force with which the
hard core resists compression of the bond. Moreover,
\[
 F(c)+F'(c)h-F(c+h)=\frac hc-\log\Big(1+\frac hc\Big)
 \ \ge\ \frac14\min\Big(\frac{h^2}{c^2},\frac{|h|}c\Big)\qquad(h>-c),
\]
so $F$ lies below its tangent line by a quadratic amount for small changes
of the mean gap and by a linear amount for large ones. This is exactly the
form of Proposition~\ref{s6:global}. In these terms, the content of this section is that the coupled two-dimensional system, whose gaps are far from independent,
behaves in the same way, with constants independent of its size.
\end{remark}

\subsection{Transport on a complete torus}\label{a:R2}
Sections~\ref{sec:pressure} and~\ref{sec:exchange} use the theorem on a complete torus, where it takes a simpler form and yields a logarithmic bound on averages of the displacement. On a complete lattice torus, there are no fixed sites, and the orientations $Q_e$ of the bonds differ by $O(\delta)$ from a common rotation of $n_b$. By
Lemma~\ref{lem:shell}, $\sum_e|D_eu|^2\le C\sum_e|n_b\cdot D_eu|^2$
for ordinary lattice differences, and the error $C\delta\|Du\|$ made by using the actual orientations $Q_e$ is absorbed for small $\delta$. Hence, the ordinary
differences of the physical displacements are controlled by $y$, and
\eqref{reg:func} yields, in the range of Theorem~\ref{reg:main}, the
transport bound
\[
 \inf\E\|D(X-Y)\|^2\le CL\,\cD(\nu\mid\mu),
\]
the infimum being over couplings of $\nu$ and $\mu$, and $D$ denoting
ordinary differences of physical displacements.

\begin{lemma}\label{lem:R1}
On a complete torus whose period matrix has singular values comparable to
$s$, let $1\le h\le s$ and let $u_S$ be the average of $Q_iu_i$ over a set
$S$ of at least $h^2$ sites. Then,
\[
 \E_\mu|u_S|^2\le C\big(1+\log(s/h)\big).
\]
\end{lemma}

\begin{proof} We unfold the torus to a square of side comparable to $s$ that covers a period
with bounded multiplicity, using one representative per site when
centering. Since $\sum_iQ_iu_i=0$, Lemma~\ref{s6:kernel} applied to the
physical displacements $v_i=Q_iu_i$ writes $u_S$ as a linear function
$\sum_ek_e\cdot D_ev$ of the ordinary differences, with
$|k_e|\le C|S|^{-1}\sum_{x\in S}K(x,e)$. Next, we split $K$ into the part with
$\dist(x,e)\le h$ and the rest.
\begin{itemize}
\item Near part: its row and column sums are $O(h)$, so, by Schur's test,
  it has operator norm $O(h)$ on $\ell^2$; applied to the normalized
  indicator of $S$ it gives a coefficient vector of $\ell^2$ norm
  $O(h|S|^{-1/2})=O(1)$.
\item Far part: each row has squared $\ell^2$ norm
  $\sum_{h<r\le Cs}(1+r)^{-1}=O(1+\log(s/h))$, and an average of rows has
  at most the same norm.
\end{itemize}
Thus, $\|k\|_{\ell^2}^2\le C(1+\log(s/h))$. Since $\E u_S=0$, and since by
Lemma~\ref{lem:shell} a linear functional of the ordinary differences
with coefficient vector $k$ has dual norm $\le C\|k\|$ in the metric of
$y$, the Poincar\'e inequality of Theorem~\ref{reg:main} gives the claim.
\end{proof}

\subsection{Derivatives of the free energy}\label{a:R3}
The rest of the section concerns the dependence of the free energy $F$ on the parameters, which later sections vary in order to compare different mean positions. We first bound the first and second derivatives of $F$. Assume $|c_e-2|\le c_*$ and $|q_\alpha|\le L/4$, as in hypothesis~(iv) of Theorem~\ref{reg:main}; for \eqref{reg:velocity}, these bounds are imposed throughout the segment. For a change $x=(h,k,l)$ of the parameters $(c,q,p)$, we use the normalized norms
\[
 \|l_{\rm n}\|^2=\sum_T\sqrt{w_T}\,\|l_T\|^2,\qquad
 \|x_{\rm n}\|^2=\|h\|^2+L^{-2}\|k\|^2+\|l_{\rm n}\|^2 ,
\]
where $l_T$ collects the offsets in $W_T$. Correspondingly, normalized
derivatives $\nabla_{\rm n}F$ carry the factors $1$, $L$ and
$w_T^{-1/4}$ (terms with $w_T=0$ are omitted). By
Lemma~\ref{s6:firstderiv},
\[
 c_0\le\lambda_e=F_{c_e}(P)\le C,\qquad|F_{q_\alpha}(P)|\le Ce^{-cL},\qquad
 \|F_{p_T}(P)\|\le Cw_T .
\]

For the second derivatives, we vary the parameters linearly, $P+\tau x$, and we also allow the linear
maps $D_e$ to depend on $\tau$ (for instance through the orientations $Q_i$),
with first and second $\tau$-derivatives $\dot D_e,\ddot D_e$ whose norms
as maps from $\cY$ (that is, of $\dot D_eJ^{-1}$ and $\ddot D_eJ^{-1}$) are
at most $a_e$ and $a_e^2$. We write $|a|^2=\sum_ea_e^2$ and
$F''=\frac{d^2}{d\tau^2}F(P+\tau x)$.

\begin{proposition}\label{s6:curv}
Under these assumptions,
\begin{equation}\label{reg:hess}
 c|h|^2-C\big(\|l_{\rm n}\|^2+\eps^{-4}|a|^2\big)
 \le-F''\le C\eps^{-4}\big(\|x_{\rm n}\|^2+|a|^2\big).
\end{equation}
Moreover, with $\mathbf b=(\mathbf b_e)_e$, $\mathbf b_e=\eps^2\times$(the
derivative of $H_P$, quadratic term excluded, with respect to the
increment of the bond $e$, all increments treated as independent
variables),
\begin{equation}\label{reg:forces}
 \|\mathbf b_e\|_{L^4}\le C,\qquad\Cov(\mathbf b)\preceq C\id .
\end{equation}
Finally, suppose that the increment maps do not depend on the parameter ($a=0$), and let $\mu_s$ be the centered law at the parameters $P+sx$, viewed as a law on $\cY$ through the fixed coordinates $y=Ju$. Then, \begin{equation}\label{reg:velocity} W_2^2(\mu_0,\mu_s)\le Cs\int_0^s\big[-F''+C\|l_{\rm n}\|^2\big]\,d\tau . \end{equation} (For varying increment maps, the coordinates of different times would have to be compared, and coercivity at each time does not give such a comparison; we use \eqref{reg:velocity} only with fixed maps, while \eqref{reg:hess} allows varying ones.)
\end{proposition}

\begin{proof}

We begin with a formula for $F''$. To this end, we freeze the Jacobian at the differentiation point: at the parameter value $\tau_0$ where we differentiate, we use the fixed coordinates $y=J_{\tau_0}u$ for all $\tau$ near $\tau_0$, and we write the centering field as $\alpha\cdot y$, so that the $\tau$-dependence of $D_e$
appears as a $\tau$-dependence of the energy $H=H_\tau(y)$. Thus, with $dy$ the Euclidean measure on the range of $J_{\tau_0}$, $F(\tau)=\log\int e^{\alpha(\tau)\cdot y-H_\tau(y)}dy-\log\sqrt{\det(J_{\tau_0}^*J_{\tau_0})}$, where $\alpha(\tau)$ keeps the law centered; the last term, a determinant on the independent displacement coordinates, is constant in this differentiation. Since $\E y=0$,
\[
 F'=\E[\dot\alpha\cdot y-\dot H]=-\E\dot H .
\]
Put $f=\dot H-\dot\alpha\cdot y-\E\dot H$. Differentiating $\E y=0$ in
$\tau$ gives $\E[yf]=0$, and differentiating $F'=-\E\dot H$ gives
\[
 -F''=\E\ddot H-\Cov\big(\dot H,\dot H-\dot\alpha\cdot y\big)=\E\ddot H-\E f^2 ,
\]
because $\Cov(\dot\alpha\cdot y,f)=0$. To solve the associated Poisson equation, we approximate. Let $\mu_m$ be the centered law on $\Omega^{(m)}$, and solve the Neumann problem there for the operator of Lemma~\ref{s6:bochner} with $M=\id$, right-hand side $f_m=f-\E_{\mu_m}f$ and solution $g_m$ of mean zero. Since the graph is finite, the upper walls and the injectivity of $D$ make the domain bounded. Moreover, the centering fields converge, by exhaustion and the uniqueness in Lemma~\ref{s6:variational}, because the common ball about zero gives uniform coercivity of the log partition functions; thus, $d\mu_m/d\mu\to1$ uniformly on $\Omega^{(m)}$. By the wall moment bounds, $f$ and $\nabla f$ are in $L^2(\mu)$, so $\E_{\mu_m}f\to0$ and $\E_{\mu_m}f_m^2\to \E f^2$.

Poincaré's inequality, the energy identity and \eqref{reg:boch} bound $g_m,\nabla g_m,D^2g_m$ in $L^2(\mu_m)$ uniformly in $m$. We extend the three functions separately by zero and take weak limits along a subsequence in $L^2(\mu)$. Testing on compact subsets identifies the limits as $g,\nabla g,D^2g$. Restricting each fixed test function in the weighted Sobolev space to the approximating domains and passing to the limit gives
\[
\E[\nabla g\cdot\nabla\phi]=\E[f\phi],\qquad \E g=0 .
\]
Taking $\phi=g$ yields
\[
\E_{\mu_m}|\nabla g_m|^2=\E_{\mu_m}[f g_m]\longrightarrow \E[fg]=\E|\nabla g|^2.
\]
Thus, the extended gradients converge strongly in $L^2(\mu)$. To pass to the limit in the Bochner inequality of Lemma~\ref{s6:bochner}, in which we now keep the full Hessian, we add $\omega \E_{\mu_m}|\nabla g_m|^2$ to both sides, so that the left side involves the nonnegative form $\nabla^2H+\omega I\succeq0$. On the left, we then use lower semicontinuity on compact subsets, for the squared second derivatives and for this form; on the right, we use the strong convergence just proved. Exhausting the domain and subtracting $\omega \E|\nabla g|^2$ gives, for $U=-\nabla g$,
\[
\E[|DU|^2+\nabla^2H(U,U)]\le \E f^2.
\]
Testing the limiting equation with the coordinates and then with $f$, and using $\E[yf]=0$, gives $\E U=0$ and $\E[\nabla\dot H\cdot U]=-\E f^2$. Finally, adding $\E\ddot H+2\E[\nabla\dot H\cdot U]=\E\ddot H-2\E f^2$ to both sides,
\begin{equation}\label{s6:hessformula}
 \E\Big[|D_yU|^2+H''\big[(1,U),(1,U)\big]\Big]\le\E\ddot H-\E f^2=-F''\le\E\ddot H,
\end{equation}
where $H''[(1,U),(1,U)]=\ddot H+2\nabla\dot H\cdot U+\nabla^2H(U,U)$ is the
second derivative of $H$ in the joint variables (parameter, $y$) in the
direction $(1,U)$.

Next, we prove the bounds \eqref{reg:forces} on the forces. The fourth moments follow from Theorem~\ref{reg:main}(c) and
\eqref{eq:small}. For the covariance, we apply the Poincar\'e inequality to a linear combination $\sum_e\theta_e\cdot\mathbf b_e$; its gradient in $y$
involves $\eps^2V''$, $\eps^2C_\alpha''$ and $\eps^2\nabla^2W_T$, whose
$L^2$ norms have bounded row and column sums (locality of the walls and
\eqref{eq:small}), and $|Du|\le C|y|$. Then, Schur's test gives
$\Var(\sum\theta_e\cdot\mathbf b_e)\le C|\theta|^2$.

We now examine the terms of $H''$. Let $X=J^{-1}U$, so that $U_e=n_b\cdot D_eX$ is the stretch component of
$U$. Then, along the direction $(1,U)$, the increment of the bond $e$ changes at
first order by $\dot x_e+\dot D_eu+D_eX$ (where $\dot x_e$ collects the
parameter changes of $e$) and at second order by $2\dot D_eX+\ddot D_eu$.
The offsets of the seven individual walls of a bond can be varied independently, so we differentiate each scalar wall separately. We write one of the wall terms as $V(d+a\cdot D_eu)$, using $C_\alpha$ in place of $V$ for an upper wall, where $d$ is its own linearly varied offset and $a$ its projection vector. Its contribution to $H''[(1,U),(1,U)]$ is \[ V''\big(\dot d+a\cdot(\dot D_eu+D_eX)\big)^2+V'\,a\cdot\big(2\dot D_eX+\ddot D_eu\big), \] where $V'$ and $V''$ are evaluated at $d+a\cdot D_eu$. The terms with $2\dot D_eX$ are summed together with the corresponding first derivatives of the interactions before \eqref{reg:forces} is applied, since $\mathbf b$ in that bound includes the interactions. Next, we estimate the terms that involve $\dot D$ or $\ddot D$.
\begin{itemize}
\item The Poincar\'e inequality applied to linear forms and to their
  squares gives $\|\dot D_eu\|_4\le Ca_e$ and $\|\ddot D_eu\|_4\le Ca_e^2$.
  Hence, with Theorem~\ref{reg:main}(c) and H\"older's inequality, the terms $V'\,a\cdot\ddot D_eu$ cost at most $C\eps^{-2}a_e^2$ in
  expectation.
\item The cross terms of the walls and the interactions, summed together, are $2\eps^{-2}\inner{(\dot DJ^{-1})^*\mathbf b}{U}$. Since $\E U=0$, we may
  replace $\mathbf b$ by $\mathbf b-\E\mathbf b$, and then \eqref{reg:forces} gives \[ \E|(\dot DJ^{-1})^*(\mathbf b-\E\mathbf b)|^2\le C\|\dot DJ^{-1}\|_{\rm HS}^2\le C|a|^2. \] By Cauchy--Schwarz, for every $\theta>0$ these terms
  cost at most $\theta\E|U|^2+C_\theta\eps^{-4}|a|^2$.
\item The remaining terms of $\sum_TW_T$, namely the Hessians and the terms with $\ddot D_eu$ (the cross terms were included in the previous item), cost at most
  $C\omega\E|U|^2+C(\|l_{\rm n}\|^2+|a|^2)$, by \eqref{eq:small}.
\end{itemize}

The upper bound is now easy. By \eqref{s6:hessformula}, it suffices to bound $\E\ddot H$, which is the expression above with $X=0$. Indeed, the lower walls give $\E[V''(s_e)(h_e+n_b\cdot\dot D_eu)^2]+\E[V'(s_e)n_b\cdot\ddot D_eu]\le
C\eps^{-2}(h_e^2+a_e^2)$, the upper walls give at most
$Ce^{-cL}(k_\alpha^2+a_e^2)\le C(L^{-2}k_\alpha^2+a_e^2)$, and the $W_T$ give at
most $C(\|l_{\rm n}\|^2+|a|^2)$. Hence, $-F''\le\E\ddot H\le
C\eps^{-2}(\|x_{\rm n}\|^2+|a|^2)$, which is (stronger than) the right
side of \eqref{reg:hess}.

For the lower bound, we keep part of the curvature of the walls. In the lower wall of $e$, the quadratic term computed above is
$V''(s_e)(h_e+U_e+n_b\cdot\dot D_eu)^2\ge\frac12V''(s_e)(h_e+U_e)^2-V''(s_e)(n_b\cdot\dot
D_eu)^2$, and the subtracted term costs $C\eps^{-2}a_e^2$ by H\"older. The upper walls, by contrast, contribute nonnegative quadratic terms. By \eqref{s6:hessformula} and the computation of the terms of $H''$, for every $\theta>0$,
\begin{equation}\label{s6:lowerstep}
 -F''\ge\E|DU|^2+\tfrac12\sum_e\E\big[V''(s_e)(h_e+U_e)^2\big]
 -(\theta+C\omega)\E|U|^2-C_\theta\eps^{-4}|a|^2-C\|l_{\rm n}\|^2 .
\end{equation}
To bound the right side from below, we let $G_e$ be the sets of Lemma~\ref{s6:motion} for $\eta=1/8$ and apply \eqref{reg:trace} with
$\sigma=\mu$, $j=2$ and $f=h_e+U_e$. Since $\E U_e=0$,
\[
 |h|^2=\sum_e\big(\E[h_e+U_e]\big)^2
 \le2\sum_e\int_{G_e}(h_e+U_e)^2\,d\mu+2\eta\big(|h|^2+\E|U|^2\big).
\]
As in the proof of the localized Poincar\'e inequality in Proposition~\ref{s6:Pbound},
$\sum_e\sum_{v\in\cV_e}|\partial_vU_e|^2\le C|DU|^2$, and
$\eps^{-2}\le CV''(s_e)$ on $\Ieps$, so the integrals over $G_e$ sum to at most \[ C\,\E\Big[|DU|^2+\sum_eV''(s_e)(h_e+U_e)^2\Big]. \] Moreover, the Poincar\'e inequality, applied to the components of $U$ (which have mean zero), gives
$\E|U|^2\le\CP\E|DU|^2\le C\E|DU|^2$. Hence,
\[
 |h|^2+\E|U|^2\le C\,\E\Big[|DU|^2+\sum_eV''(s_e)(h_e+U_e)^2\Big].
\]
Choosing $\theta$ small in \eqref{s6:lowerstep} (and using $\omega=o(1)$),
we obtain the left side of \eqref{reg:hess} in the stronger form
\begin{equation}\label{s6:retain}
 -F''\ge c|h|^2+c\,\E|U|^2-C\big(\|l_{\rm n}\|^2+\eps^{-4}|a|^2\big).
\end{equation}

Finally, the law moves slowly along the interpolation. To see this, let $\varphi$ be a fixed test function. Differentiating as in the derivation of the formula for $F''$ and using the Poisson equation, $\frac d{d\tau}\E_\tau\varphi=-\E[\varphi
f]=\E[\nabla_y\varphi\cdot U]$, gradients being taken in the coordinates $y=Ju$, which do not depend on $\tau$ because the increment maps are fixed. Thus, the curve $\tau\mapsto\mu_\tau$ solves the continuity equation with velocity $U$. Moreover, Riesz representation in $L^2(d\mu_\tau\,d\tau)$ provides a measurable velocity with the same
integrated bound, and the continuity equation \cite[Theorem~3.29(B)]{AG}
gives $W_2(\mu_0,\mu_s)\le\int_0^s\|U\|_{L^2(\mu_\tau)}d\tau$. By
Cauchy--Schwarz and \eqref{s6:retain}, this is \eqref{reg:velocity}.
\end{proof}

\subsection{Finite changes of the margins}\label{s6:finite}
The derivative bounds control small changes of the parameters. Near defects, however, the lower margins change by large amounts, and for this, we need a global estimate, which we prove last. To measure finite changes, put $\psi(x)=\min(|x|^2,|x|)$ (quadratic for small, linear for large
arguments). The next estimate measures the gain from changing the lower
margins by arbitrary amounts. It allows $F'(P)$ to be replaced by any
vector $\sigma$ satisfying the same derivative bounds, which is how it is
used later.

\begin{proposition}\label{s6:global}
Let $P$ satisfy the hypotheses of Section~\ref{a:R3} with $|c_e-2|\le c_*/4$ and $|q_\alpha|\le L/8$, and let $\sigma$ satisfy the bounds of Lemma~\ref{s6:firstderiv}, in particular $\sigma_e\ge c_0$. For changes
$x=(h,k,l)$ with $c+h>0$ and $q+k<L$ coordinatewise and $|k_\alpha|\le6L$,
\begin{align}\label{eq:global}
 F(P+x)&\le F(P)+\sigma\cdot x-c\sum_e\psi(h_e)\\
 &\quad+C\Big(\|\nabla_{\rm n}F(P)-\sigma_{\rm n}\|^2+
 L^{-2}\|k\|^2+\sum_{T,i}\sqrt{w_T}\,\psi(l_{Ti})\Big),\notag
\end{align}
where $l_{Ti}$ are the individual shifts of the arguments of $W_T$, and
the subscript ${\rm n}$ indicates normalization.
\end{proposition}

In outline, for small $h$, this is a Taylor expansion with the curvature bound
\eqref{reg:hess}. For large $h_e$, however, the curvature estimate is not available
(it holds only near $c_e=2$), and the gain must be linear rather than
quadratic. The key input is then a transport argument: if the margin of
$e$ is increased to $c'_e\gg1$, the typical configuration of the target
law has $s_e\approx c'_e$, and moving the source law there costs, through
the convexity remainder of the wall, at least $\lambda_e\,c'_e$.

\begin{proof}
We write $c'_e=c_e+h_e$.

We begin with some reductions. First, an individual shift $|l_{Ti}|>1$ changes $F$ and $\sigma\cdot x$ by at
most $Cw_T|l_{Ti}|\le C\sqrt{w_T}\psi(l_{Ti})$, so such shifts may be
omitted; then $\|l_{\rm n}\|^2\le\sum\sqrt{w_T}\psi(l_{Ti})$. Next, we cap $c'_e$ at $C_1L$: beyond this value, the upper walls force $s_e\ge\eps$,
so $V(s_e)=0$ and $F$ no longer depends on $c'_e$, while the right side
of \eqref{eq:global} increases with $h_e$ at rate $\ge\sigma_e-c\ge c_0/2$
(for $c$ small). Finally, for a large fixed $A_0$, put
\[
 d_e=\max(c'_e-A_0,0),\qquad S=\{e:d_e>0\},\qquad\bar x=(h-d,k,l),
\]
so $x=\bar x+d$, and $\bar x$ changes each margin by at most $A_0$.

We move first by a short step, where the local estimates apply, and then by a long one. Let $Q=P+s\bar x$, with $s=\min\{c_*/(4A_0),1/96\}$. Since $|h_e-d_e|\le A_0$ and $|k_\alpha|\le6L$, throughout $[P,Q]$ we have $|c_e-2|\le c_*/2$ and $|q_\alpha|\le3L/16$, so the local estimates of Section~\ref{a:R3} hold there. Next, let $x'=P+x-Q$, $Q_\tau=Q+\tau x'$, and
\[
 B(\tau)=F(Q)+\tau F'(Q)x'-F(Q_\tau)\qquad(\text{the gap below the tangent line at }Q).
\]
A direct computation with $g(\theta)=F(P+\theta\bar x)$ gives the exact
identity
\begin{equation}\label{s6:decomposition}
 F(P)+\sigma\cdot x-F(P+x)=B(1)-\int_0^s(1-\theta)g''(\theta)\,d\theta
 +\sum_{e\in S}(\sigma_e-\lambda_e(Q))d_e+(\sigma-F'(P))\cdot\bar x .
\end{equation}

For the long step, we transport to conditional laws. To this end, we partition the target law $\mu_{P+x}$ according to the integer parts
$n_e=\lfloor s_e\rfloor$ of the margins $s_e=c'_e+B_eu$, $e\in S$. These cells are indexed by the possible values $i$ of the vector
$(n_e)_{e\in S}$; let $\pi_i$ be their probabilities, $\rho^{(i)}$ the
conditional laws, and $\operatorname{avg}_i$ the average with weights
$\pi_i$. Since $\E s_e=c'_e$ and the entropy of a nonnegative integer
variable with mean at most $m$ is at most $\log(1+m)+1$ (the geometric
law is extremal), subadditivity of entropy gives
\[
 \cH_{\rm part}=-\sum_i\pi_i\log\pi_i\le\sum_{e\in S}\big(\log(1+c'_e)+1\big).
\]
We transport $\mu_Q$ optimally to each $\rho^{(i)}$, we let $\rho^{(i)}_\tau$ be the point at time $\tau$ of the displacement interpolation, and we let
$\mathsf D=\operatorname{avg}_iW_2^2(\mu_Q,\rho^{(i)})$. We claim that
\begin{equation}\label{s6:mainineq}
 \operatorname{avg}_i\cD\big(\rho^{(i)}_\tau\mid\mu_{Q_\tau}\big)+B(\tau)+R_\tau\le\tau\mathsf M,
 \qquad\mathsf M=B(1)+\cH_{\rm part}+C\big(\|l_{\rm n}\|^2+\omega\mathsf D\big),
\end{equation}
where $R_\tau\ge0$ is the average over $i$ of the expected convexity gaps
of the walls along the interpolations. To see this, we apply \eqref{s6:gibbs} at the parameter $Q_\tau$ with $\nu=\rho^{(i)}_\tau$:
\[
 \cD\big(\rho^{(i)}_\tau\mid\mu_{Q_\tau}\big)=F(Q_\tau)-\Phi_{Q_\tau}\big(\rho^{(i)}_\tau\big)-h_*(Q_\tau)\cdot\E_{\rho^{(i)}_\tau}u .
\]
The mean of $\rho^{(i)}_\tau$, averaged over $i$, is
$(1-\tau)\E_{\mu_Q}u+\tau\E_{\mu_{P+x}}u=0$, so the last term averages to zero. Moreover, along each interpolation, the entropy is concave \cite{McCann}, and
the walls are convex functions of the parameters and the positions
jointly (their arguments are affine in both), while the $W_T$ are
semiconvex with defect bounded through \eqref{eq:small}. Hence,
\[
 \Phi_{Q_\tau}\big(\rho^{(i)}_\tau\big)\ge(1-\tau)\Phi_Q(\mu_Q)+\tau\Phi_{P+x}\big(\rho^{(i)}\big)
 +R^{(i)}_\tau-C\tau\big(\|l_{\rm n}\|^2+\omega W_2^2(\mu_Q,\rho^{(i)})\big).
\]
Finally, $\Phi_Q(\mu_Q)=F(Q)$ (a centered law realizes \eqref{eq:center}),
and, since the entropy of a mixture of laws with disjoint supports is the
average entropy plus the entropy of the weights,
$\operatorname{avg}_i\Phi_{P+x}(\rho^{(i)})=F(P+x)-\cH_{\rm part}$.
Averaging over $i$ and using
$F(Q_\tau)-(1-\tau)F(Q)-\tau F(P+x)=\tau B(1)-B(\tau)$ gives
\eqref{s6:mainineq}.

This produces a linear gain. To see this, we divide \eqref{s6:mainineq} by $\tau$ and let $\tau\downarrow0$; the
entropy term is nonnegative and $B(\tau)/\tau\to0$. As $\tau\downarrow0$,
the convexity gap of the lower wall of $e$, divided by $\tau$, tends to
the convexity remainder $V(s')-V(s)-V'(s)(s'-s)$, where $s$ and $s'$ are
the margins of $e$ at the source and at the target. Moreover, in a cell where $n_e=n$, we have $s'\ge n$. If $n\ge1$, convexity of $V$ at $\eps$ (as in
the proof of Lemma~\ref{s6:firstderiv}) bounds the remainder below by
$-V'(s)(n-\eps)$; if $n=0$, this bound is nonpositive and holds trivially.
By Fatou's lemma, and because all cells share the same source $\mu_Q$
(under which $\E[-V'(s_e)]=\lambda_e(Q)$),
\[
 \mathsf M\ \ge\ \sum_{e\in S}\lambda_e(Q)\big(\E n_e-\eps\big)\ \ge\ \sum_{e\in S}\lambda_e(Q)\big(c'_e-1-\eps\big).
\]

It remains to show that the error term $C\omega\mathsf D$ in $\mathsf M$ is
negligible. To this end, we take $\tau=c/L$, with $c>0$ fixed and so small that $\tau(C_1L+3)\le c_*/4$ and $6\tau\le1/16$. The cap on $c'_e$ and the bound on $k_\alpha$ then put all of $[Q,Q_\tau]$ in the range of Section~\ref{a:R3}.
\begin{itemize}
\item \emph{The laws $\mu_{Q_\theta}$ move slowly.} By Taylor's formula
  $B(\tau)=\int_0^\tau(\tau-\theta)(-F''(Q_\theta))\,d\theta$, and
  $-F''+C\|l_{\rm n}\|^2\ge0$ by \eqref{reg:hess}. Since $\tau-\theta\ge\tau/2$
  for $\theta\le\tau/2$, \eqref{reg:velocity} (the increment maps are fixed here) gives
  $W_2^2(\mu_Q,\mu_{Q_{\tau/2}})\le C\big(B(\tau)+\tau^2\|l_{\rm n}\|^2\big)\le
  C\big(\tau\mathsf M+\tau^2\|l_{\rm n}\|^2\big)$, using \eqref{s6:mainineq}
  at time $\tau$.
\item \emph{The interpolations move fast.} By \eqref{reg:hess}, $B(\theta)\ge-C\theta^2\|l_{\rm n}\|^2$ along the short segment, so \eqref{s6:mainineq} at time $\tau/2$ gives $\operatorname{avg}_i\cD\big(\rho^{(i)}_{\tau/2}\mid\mu_{Q_{\tau/2}}\big)\le\frac\tau2\mathsf M+C\tau^2\|l_{\rm n}\|^2$. At time $\tau/2$, each
  $\rho^{(i)}_{\tau/2}$ lies on the geodesic from $\mu_Q$ to $\rho^{(i)}$, so
  $\operatorname{avg}_iW_2^2(\mu_Q,\rho^{(i)}_{\tau/2})=\tau^2\mathsf D/4$.
\item \emph{The two are close.} By \eqref{reg:func} at $Q_{\tau/2}$ and the preceding entropy bound, \[ \operatorname{avg}_iW_2^2(\mu_{Q_{\tau/2}},\rho^{(i)}_{\tau/2})\le CL\operatorname{avg}_i\cD(\rho^{(i)}_{\tau/2}\mid\mu_{Q_{\tau/2}})\le CL\big(\tau\mathsf M+\tau^2\|l_{\rm n}\|^2\big). \]
\end{itemize}
By the triangle inequality through $\mu_{Q_{\tau/2}}$,
$\tau^2\mathsf D\le CL(\tau\mathsf M+\tau^2\|l_{\rm n}\|^2)$, that is,
$\mathsf D\le CL^2\mathsf M+CL\|l_{\rm n}\|^2$. Recall that
$\mathsf M=B(1)+\cH_{\rm part}+C\|l_{\rm n}\|^2+C\omega\mathsf D$. Since
$\omega L^2=o(1)$, the term $C\omega\mathsf D$ can be absorbed:
\[
 \mathsf M\le(1+o(1))\big(B(1)+\cH_{\rm part}+C\|l_{\rm n}\|^2\big),
 \qquad o(1)\le C\omega L^2 .
\]
Combining with the linear gain and writing $c'_e=d_e+A_0$ on $S$,
\[
 (1+o(1))\big(B(1)+\cH_{\rm part}+C\|l_{\rm n}\|^2\big)\ge\sum_{e\in S}\lambda_e(Q)\big(d_e+A_0-1-\eps\big).
\]
Here, $o(1)\cdot c'_e\le C\omega L^2\cdot C_1L=o(1)$, because $c'_e\le C_1L$
and $\omega L^3=o(1)$. Therefore, for $A_0$ large,
\[
 B(1)\ge\sum_{e\in S}\lambda_e(Q)\big(d_e+A_0/2\big)-\cH_{\rm part}-C\|l_{\rm n}\|^2 .
\]

To conclude, for $A_0$ large, $\log(1+c'_e)+1\le c_0A_0/2+c_0d_e/4$ when
$c'_e=A_0+d_e$, so $\cH_{\rm part}\le\sum_{e\in S}(c_0A_0/2+c_0d_e/4)$.
Since $\lambda_e(Q)\ge c_0$ and $\sigma_e\ge c_0$, the first and third
terms on the right of \eqref{s6:decomposition} add up to at least
$\frac34c_0\sum_Sd_e-C\|l_{\rm n}\|^2$. By \eqref{reg:hess}, the second
term is at least $\frac{cs}2|h-d|^2-Cs\|l_{\rm n}\|^2$. By Young's
inequality, the last term is at least
$-\frac{cs}4\|\bar x_{\rm n}\|^2-C\|\nabla_{\rm n}F(P)-\sigma_{\rm n}\|^2$,
and $\|\bar x_{\rm n}\|^2=|h-d|^2+L^{-2}\|k\|^2+\|l_{\rm n}\|^2$. Finally,
$\psi(h_e)\le C((h_e-d_e)^2+d_e)$ (if $d_e>0$ then $|h_e-d_e|\ge A_0-3\ge1$).
Combining these bounds gives \eqref{eq:global}.
\end{proof}

\section{Exchanging configurations across a strip}\label{tra:sec}

Two later arguments compare free energies of displacement integrals on two
\emph{different} domains: a domain with fixed sites is compared with a
large complete torus, to define the pressure and to bound the error of
a general domain, and the region of a possible replacement, with its
actual boundary condition, is compared with the same region inside a
perfect lattice torus. Both comparisons are made by \textbf{exchanging
configurations}. In each, one takes two random displacement fields $X$ and $Y$,
living on two domains that coincide near a strip, cuts both along the
strip and recombines them, so that each new field equals one old field
on one side of the strip and the other old field on the other side. The quantity to control, then, is the loss in the variational functional
$\Phi(\nu)=\mathsf h(\nu)-\E_\nu H$, entropy minus expected energy. By
the Gibbs variational principle, $\log\int e^{-H}\ge\Phi(\nu)$ for
every law $\nu$, with equality for $\nu\propto e^{-H}$. Hence, if
$\Phi(X')+\Phi(Y')$ is not much smaller than $\Phi(X)+\Phi(Y)$, the free energies of the two glued domains are bounded below by quantities
computed from the original laws.

Within this section, the strip exchange itself occupies Section~\ref{strip}. Before it, we collect three independent tools: a
Whitney-type covering of the free sites by squares whose size is
proportional to the distance to the fixed sites (Section~\ref{geom:cover}); a
discrete Korn inequality for increments expressed in slowly rotating
local orientations (Section~\ref{str:all}); and the replacement of the zero-mean
normalization on a torus by a Gaussian penalty on an average, which
allows parts of a torus configuration to be exchanged (Section~\ref{a:X1}).
At the end, Section~\ref{s7:torus} shows that the hypotheses of the strip
exchange hold with high probability under the torus law.

Throughout, $c,C$ are positive constants that may change from line to
line; they depend only on the fixed parameters ($p$, $A$, $M$, $\eta$
introduced below, and the constants of earlier sections), and $R$ is
taken sufficiently large. Moreover, we use graph distances, measured in bonds. Physical distance is bounded by a constant times graph distance; the reverse comparison holds inside the complete lattice neighborhoods of Section~\ref{tl:sec-continuation} and for the distance to the nearest fixed site. (It fails in general: two separated pieces of a crystal can be at finite physical distance and at infinite graph distance.)

\subsection{A Whitney covering of the free region}\label{geom:cover}
We first prepare three tools used in this section and the next. The first is a covering of the free sites by squares whose size grows with the distance to the fixed sites. To begin, consider a domain as in Section~\ref{geom:charts}: either a region with fixed
sites (the conditioned positions near centers failing the neighborhood
condition, and possibly a free boundary), or a complete lattice torus.
Let $N$ be its number of sites and $N_f$ its number of free sites.

Next, let $\mathcal E$ be the union of the centers failing the neighborhood
condition, the fixed layers around them, the prescribed centers of
physical covering disks, and the free boundary. On a complete torus,
where all of these are absent, let $\mathcal E=\{o\}$ for one
designated point $o$. Then, for each dyadic length $b=1,2,4,\dots$ up to the
diameter of the domain, we partition the plane into grid squares of side
$b$ and let $N_b$ be the number of these squares within distance $Cb$
of $\mathcal E$. Put
\begin{equation*}
 \mathfrak B_0=\sum_{b\ \mathrm{dyadic}}N_b .
\end{equation*}
(Here $b$ is a length, not a bond vector.) Replacing the constant $C$
in the definition of $N_b$ by a larger $C'$ multiplies $N_b$ by at most
$O(C'^2)$: every grid square within $C'b$ of $\mathcal E$ lies within
$C'b$ of a grid square meeting $\mathcal E$, which is counted in $N_b$,
and a grid square has only $O(C'^2)$ grid squares within distance $C'b$.
Thus, $\mathfrak B_0$ counts, over all scales, the squares that are close
to the exceptional set at their own scale. On a complete torus, $1\le N_b\le C$ for every $b$, so there $\mathfrak B_0$ is of order the logarithm of the diameter. Two versions of these counts are used. For Lemma~\ref{s7:whitney}, it suffices to take for $\mathcal E$ only the fixed layers, the bad centers and the free boundary (with one designated site on a complete torus); the distances $d_i$ and the construction of the squares are then exactly as below, and the bound in (v) remains true if $N_b$ is increased. In the count of physical graphs, on the other hand, we use the larger numbers obtained by also including the original covering centers in $\mathcal E$. The assertion $N_b=O(1)$ on a complete torus refers to the first version.

Finally, for a site $i$, let $d_i$ be its distance to the fixed sites, or to $o$
on a complete torus.

\begin{lemma}\label{s7:whitney}
There is $\eta_0>0$ such that, for $0<\eta\le\eta_0$, there is a family
$\mathcal S$ of lattice squares with the following properties.
\begin{enumerate}[label=(\roman*)]
\item Every free site, together with its incident bonds, lies in some
$S\in\mathcal S$.
\item Each $S\in\mathcal S$ has a side $r_S$ with $r_S\asymp1+\eta d_j$
for every site $j\in S$.
\item The concentric enlargement $S^+$ of $S$ by a fixed factor lies in
a complete lattice neighborhood in the sense of Section~\ref{geom:charts},
except when $r_S$ is bounded, in which case $S^+$ may contain fixed
sites (where displacements vanish).
\item Every point lies in at most $C$ of the enlarged squares $S^+$.
\item For each dyadic $b$, at most $C_\eta N_b$ squares have
$b\le r_S<2b$.
\end{enumerate}
\end{lemma}

\begin{proof}
We process the free sites in decreasing order of $d_i$, and select $i$ if
the ball $B(i,\eta d_i)$ is disjoint from the balls already selected.
For each selected $i$, let $S_i$ be the lattice square centered at $i$
of side $r_i=6\eta d_i+C_0$.

(i) Let $j$ be free. Either $j$ is selected, or $B(j,\eta d_j)$ meets a
selected ball $B(i,\eta d_i)$ with $d_i\ge d_j$. Then,
$\dist(i,j)\le2\eta d_i$, so $j$ and its neighbors lie in $S_i$ once
$C_0\ge4$.

(ii) For $j\in S_i$, $\dist(i,j)\le r_i$ and $d$ is $1$-Lipschitz, so
$|d_j-d_i|\le6\eta d_i+C_0$. For small $\eta$, this gives
$1+\eta d_j\asymp1+\eta d_i\asymp r_i$.

(iii) By Section~\ref{geom:charts}, a lattice neighborhood of radius $r$ can
be incomplete only within $C(1+r)$ of a fixed site. Moreover, the enlargement $S_i^+$ has radius $\le C(\eta d_i+C_0)$, which is smaller than
$d_i-C$ when $\eta$ is small and $d_i$ is large.

(iv) If $S_i^+$ and $S_j^+$ intersect, then $\dist(i,j)\le C(r_i+r_j)$,
so $d_i\asymp d_j$ by the argument of (ii), and hence $r_i\asymp r_j$. Moreover, the selected balls are disjoint and have radii comparable to these sides, so a packing
argument bounds the number of such $j$.

(v) If $b\le r_i<2b$ with $b$ large, then $d_i\asymp b/\eta$, so $S_i$
lies within $Cb/\eta$ of a fixed site and hence of $\mathcal E$. Each such square meets $O(1)$ grid squares of side $b$. To bound how many of them meet one grid square, we use the disjoint selected balls: for large $b$, each contains at least $cb^2$ sites, by the local lattice coordinates, and all these sites lie within physical distance $Cb$ of the grid square, so packing bounds the number of balls by a constant. For bounded $b$, we use their distinct centers. Finally, on a complete torus, the same argument applies with $o$ in place of the fixed sites.
\end{proof}

\subsection{Coercivity of the increment maps with varying orientations}\label{str:all}
The second tool verifies the coercivity hypothesis of Theorem~\ref{reg:main} when the orientations vary slowly. This hypothesis requires the full bond increments to be controlled by their components along the bonds,
\begin{equation}\label{s7:coerc}
 \textstyle\sum_e|D_eu|^2\le C\sum_e|n_b\cdot D_eu|^2 ,
\end{equation}
where $D_eu=Q_e^T(Q_ju_j-Q_iu_i)$ for $e=(i,j)$ (Section~\ref{a:R0}). With all rotations equal, this is Lemma~\ref{lem:shell}. Here, the orientations $Q_i$ vary slowly along the lattice, and we also need
\eqref{s7:coerc} along a one-parameter family of increment maps
joining ordinary lattice differences to $D$, because free energies are
later compared along this family.
Recall that Lemma~\ref{lem:shell} is a discrete Korn inequality: if no bond changes
length to first order, the gradient on each triangle is an infinitesimal
rotation, and the cancellation of signed areas between adjacent
triangles forces these rotations to vanish. As the proof below shows, slowly varying orientations do not destroy this mechanism.

To state the result, we identify $\R^2$ with $\mathbb C$, so that a rotation is multiplication by a unit complex number, and we use positively oriented lattice coordinates. Suppose that we are given rotations $U_i$ that differ by $O(\delta)$
between neighbors (constant on a complete torus) and angles $\theta_i$
with $|\theta_i|\le C\delta$, and we set $Q_i=U_ie^{\ii\theta_i}$, with
$Q_e$ the midpoint of $Q_i,Q_j$ on the shorter arc. For a bond
$e=(i,j)$, with $j-i=b$ in lattice coordinates, define angles $B_e$ and
$H_e$ by
\[
 U_j=U_i\,e^{2\ii B_e},\qquad H_e=\tfrac12(\theta_i+\theta_j),
 \qquad |B_e|,|H_e|\le C\delta .
\]
Then, $Q_e=U_ie^{\ii(B_e+H_e)}$ and
$D_eu=e^{-\ii H_e}\big(e^{\ii B_e}e^{\ii\theta_j}u_j
-e^{-\ii B_e}e^{\ii\theta_i}u_i\big)$. For $0\le\tau\le1$, put
\begin{equation*}
 y^\tau_e(u)=e^{-\ii\tau H_e}\big(e^{\ii\tau B_e}u_j-e^{-\ii\tau B_e}u_i\big).
\end{equation*}
At $\tau=0$ this is the ordinary difference $u_j-u_i$. At $\tau=1$,
\[
 y^1_e(e^{\ii\theta}u)=D_eu,\qquad (e^{\ii\theta}u)_i=e^{\ii\theta_i}u_i .
\]
The change of variables $u\mapsto e^{\ii\theta}u$ rotates each site
separately, so it preserves Lebesgue measure. On a complete torus,
where $U$ is constant and $B\equiv0$, it maps
$\{\sum_iQ_iu_i=0\}$ onto $\{\sum_iv_i=0\}$, isometrically. Hence, every
integral over displacements built from the increments $D_eu$ can be
written with $y^1_e$ instead.

\begin{lemma}\label{str:korn}
Let $0\le\tau\le1$ and $\|y\|^2=\sum_e|y^\tau_e(u)|^2$, the sum over
bonds with at least one free endpoint. Suppose that $u_i=0$ at fixed
sites, or that the domain is a complete torus. For $\delta$
sufficiently small:
\begin{enumerate}[label=(\alph*)]
\item $\|y\|^2\le C\sum_e|n_b\cdot y^\tau_e|^2$;
\item if there are fixed sites, then $|u_i|^2\le d_i\|y\|^2$ for every
site $i$, where $d_i$ is the distance from $i$ to the fixed sites.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) Since $|e^{\ii\tau B_e}u_j|=|u_j|$ and $|e^{-\ii\tau B_e}u_i|=|u_i|$,
we have $|y^\tau_e|\ge\big||u_j|-|u_i|\big|$. Summing along a shortest
path from $i$ to a fixed site and using Cauchy--Schwarz gives
$|u_i|\le\sum_{\rm path}|y^\tau_e|\le\sqrt{d_i}\,\|y\|$.

(a) We use two facts from the proof of Lemma~\ref{lem:shell}. First, for a real $2\times2$ matrix $A=S+W$ with $S$ symmetric and $W$
antisymmetric, one has $\det A=\det S+|W|^2/2$ and $|\det S|\le|S|^2/2$,
hence
\begin{equation}\label{s7:alg}
 \tfrac12|A|^2\le|\sym A|^2+\det A .
\end{equation}
For an elementary triangle with bond vectors $b_1,b_2,b_3$, the three
numbers $b_k^TAb_k$ determine $\sym A$ linearly, so
$|\sym A|^2\le C\sum_k|n_{b_k}\cdot Ab_k|^2$. Finally, if $v$ is affine on
a positively oriented triangle $T$ with vertices $i,j,k$, then
$|T|\det\nabla v=\frac12[\det(v_i,v_j)+\det(v_j,v_k)+\det(v_k,v_i)]$,
a sum of contributions of the oriented edges.

Next, we choose a gauge on each triangle. Around every elementary triangle, traversed positively, the three relative rotations multiply to
one, so the sum of the three angles $2B_e$ lies in $2\pi\Z$; since each
is $O(\delta)$, the sum is zero. Hence, for each elementary triangle $T$
with a free vertex, there are angles $\alpha^T_i$ at its three vertices
with $\alpha^T_j-\alpha^T_i=2\tau B_e$ along each edge $e=(i,j)$ of $T$
and $\alpha^T=0$ at one vertex; then $|\alpha^T|\le C\delta$. We then put $v^T_i=e^{\ii\alpha^T_i}u_i$ for the vertices of $T$. Since
$e^{\ii\alpha^T_j}=e^{\ii\alpha^T_i}e^{2\ii\tau B_e}$, a direct
computation gives, for each edge $e=(i,j)$ of $T$,
\begin{equation}\label{s7:gauge}
 v^T_j-v^T_i=e^{\ii\varphi_e}\,y^\tau_e,\qquad
 \varphi_e=\alpha^T_i+\tau(B_e+H_e)=O(\delta).
\end{equation}

The area terms then cancel. To see this, let $A_T$ be the gradient of the affine interpolant of $v^T$ on $T$. Every bond with a free endpoint lies in exactly two elementary triangles $T,T'$, which induce opposite
orientations on it. Both $\alpha^T$ and $\alpha^{T'}$ satisfy the same
equation along the bond, so
$\gamma=\alpha^T_i-\alpha^{T'}_i=\alpha^T_j-\alpha^{T'}_j$, and the two gauges differ on the bond by the common rotation $e^{\ii\gamma}$. As
$\det$ is invariant under a common rotation of its two arguments, the
edge contributions of $T$ and $T'$ cancel. Bonds with two fixed endpoints, on the other hand, contribute zero. Hence, $\sum_T|T|\det A_T=0$. On a complete torus, where $B\equiv0$, one may take $\alpha\equiv0$ globally, and the
cancellation is immediate.

To conclude, by \eqref{s7:gauge},
$|y^\tau_e|=|v^T_j-v^T_i|\le2|A_T|$ and
$|n_b\cdot(v^T_j-v^T_i)-n_b\cdot y^\tau_e|\le C\delta|y^\tau_e|$.
Summing \eqref{s7:alg} over the triangles and using the cancellation of the area terms,
\[
 \|y\|^2\le C\sum_T|T||A_T|^2\le C\sum_T|T||\sym A_T|^2
 \le C\sum_e\big(|n_b\cdot y^\tau_e|^2+\delta^2|y^\tau_e|^2\big),
\]
and the last term is absorbed for small $\delta$.
\end{proof}

We now verify the hypotheses of Theorem~\ref{reg:main}. To this end, we take $\tau=1$ and $v=e^{\ii\theta}u$. Then, $D_eu=y^1_e(v)$, so (a) is
\eqref{s7:coerc}. Moreover, the map $D$ is injective: if $Du=0$, then $v=0$ by (b),
since every component of free sites meets a fixed site
(Section~\ref{geom:charts}); on a complete torus $Du=0$ forces $v$ to be
constant, hence zero by the zero-mean condition. Finally, consider a
lattice ball of a fixed radius about a free site, inside the region
where the lattice coordinates and the rotations $U_i$ are defined. Every
cycle in it is a sum of boundaries of elementary triangles, so the choice of gauge extends to the ball: there are angles $\alpha_i$ on the ball, vanishing
at its center, with $\alpha_j-\alpha_i=2B_e$ and $|\alpha|\le C\delta$.
By \eqref{s7:gauge} with $\tau=1$, the orthonormal site coordinates
$e^{\ii\alpha_i}v_i$ satisfy
$D_eu=(I+O(\delta))(e^{\ii\alpha_j}v_j-e^{\ii\alpha_i}v_i)$ on the ball,
which is the hypothesis on locally flat coordinates in Theorem~\ref{reg:main}.

\subsection{Integrating over translations on a complete torus}\label{a:X1}
The third tool handles the translation mode of a complete torus. On a complete torus, the energy depends on $u$ only through the
increments, so it is invariant under translations, and
\eqref{eq:center} integrates over the zero-mean subspace. That
normalization is unsuitable for exchanges: replacing part of a torus
configuration by part of another destroys the zero mean. Instead, we
keep all displacements free and make translations integrable by a
Gaussian penalty on the average displacement of a fixed set of sites,
chosen far from where exchanges take place.

To set up notation, let the torus have $N$ sites, let $\mathcal U_0=\{u:\sum_iQ_iu_i=0\}$
carry Euclidean measure, let $\mathrm{pr}_0$ be the orthogonal
projection onto $\mathcal U_0$, and let $F(P)$, $h_*$ and $\mu$ be as in
\eqref{eq:center}. Extending $h_*$ by zero on translations means that
$h_*\in\mathcal U_0$. Next, fix a nonempty set $S_0$ of sites and let
$m_{S_0}(u)=|S_0|^{-1}\sum_{i\in S_0}Q_iu_i\in\R^2$, the average physical
displacement on $S_0$. Finally, define the probability measure $\mu_*$ on
$(\R^2)^N$ and its free energy by
\begin{equation*}
 \mu_*(du)\propto e^{h_*\cdot u-H_P(u)-|m_{S_0}(u)|^2/2}\,du ,\qquad
 F_*=\log\int e^{h_*\cdot u-H_P(u)-|m_{S_0}(u)|^2/2}\,du .
\end{equation*}

\begin{lemma}\label{s7:transl}
\begin{enumerate}[label=(\alph*)]
\item $F_*=F(P)+\log(2\pi N)$, whatever the choice of $S_0$.
\item Under $\mu_*$, $\mathrm{pr}_0u$ has law $\mu$, and $m_{S_0}(u)$ is
a standard Gaussian vector independent of $\mathrm{pr}_0u$. In
particular, $\mu_*$ is centered, and the increments have the same law
under $\mu_*$ as under $\mu$.
\item For every probability measure $\nu$ on $(\R^2)^N$,
$\cD((\mathrm{pr}_0)_\#\nu\mid\mu)\le\cD(\nu\mid\mu_*)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $a\in\R^2$, let $\mathcal T(a)\in(\R^2)^N$ be the translation of all
physical positions by $a$, that is, $\mathcal T(a)_i=Q_i^Ta$. Then, for $u^0\in\mathcal U_0$, we have
$\langle u^0,\mathcal T(a)\rangle=(\sum_iQ_iu^0_i)\cdot a=0$, and
$|\mathcal T(a)|^2=N|a|^2$. Hence, $(a,u^0)\mapsto\mathcal T(a)+u^0$ is a
linear bijection $\R^2\times\mathcal U_0\to(\R^2)^N$ with Jacobian $N$,
and $u^0=\mathrm{pr}_0u$. In these coordinates, $H_P$ and $h_*\cdot u$ depend only on $u^0$, while $m_{S_0}(u)=a+m_{S_0}(u^0)$. Since
$\int_{\R^2}e^{-|a+m_{S_0}(u^0)|^2/2}\,da=2\pi$, integrating out $a$
gives (a). The same factorization gives (b): the marginal law of $u^0$
is $\mu$, and, given $u^0$, the vector $a+m_{S_0}(u^0)$ is standard
Gaussian. Since $\mu$ is centered, $\E a=-m_{S_0}(\E u^0)=0$, so
$\E u=0$. Finally, part (c) is the data processing inequality for the map
$\mathrm{pr}_0$, which pushes $\mu_*$ forward to $\mu$.
\end{proof}

In the applications, $S_0$ consists of at least $cs^2$ unchanged sites
at distance at least $cs$ from the region of exchange, so the penalty
is not affected by exchanges. Taking $|S_0|\ge cR^2$ also keeps site
moments under control (Section~\ref{s7:torus}).

\subsection{The strip exchange}\label{strip}
With these tools, we come to the main construction of the section: exchanging two random configurations across a strip. We begin with the idea of the exchange, in an idealized setting.
Suppose first that $X$ and $Y$ were deterministic configurations on a
common graph, and that every energy term were a convex function of the
increments. For convex $U$ and $\lambda\in[0,1]$,
\[
 U\big((1-\lambda)x+\lambda y\big)+U\big((1-\lambda)y+\lambda x\big)
 \le U(x)+U(y).
\]
Hence, the fields $X'=(1-\lambda)X+\lambda Y$ and
$Y'=(1-\lambda)Y+\lambda X$ have total energy at most that of $X$ and
$Y$. If $\lambda$ increases from $0$ to $1$ across a strip, $X'$ equals
$X$ on one side and $Y$ on the other, and $Y'$ the reverse: this is an
exchange. However, letting $\lambda$ vary produces errors proportional to the
gradient of $\lambda$ times $w=Y-X$. Three features of the actual
problem complicate this picture.
First, $X$ and $Y$ are random, and $\Phi$ involves entropy. We therefore couple them so that $w$ is small on the strip (an optimal transport coupling) and show that the map $(X,Y)\mapsto(X',Y')$ is injective with nearly volume-preserving Jacobian (Lemma~\ref{s7:entropy}). Second, the walls are hard. Indeed, the wall potentials of Section~\ref{a:R0} are convex but have unbounded curvature near contact, so mixing errors must stay within half of the available margin. Therefore, $\lambda$ varies slowly where $Y$ is close to a wall, and extremely slowly near the edges of the strip, where margins are only known to be $\ge cR^{-p}$. Third, the interactions $W_T$ are not convex. They are small, and a little added convexity handles them.

The outcome of the construction (Proposition~\ref{s7:prop}) is that the loss in $\Phi$ is a
small multiple of the cost of coupling $X$ and $Y$ near the strip,
measured by the expected Dirichlet energy of $Y-X$, plus a term
controlled by the block averages of $X$ and $Y$, which the Dirichlet
energy does not see, and a negligible error. For illustration, Figure~\ref{s7:fig} shows the resulting profile of $\lambda$ across the strip.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(380,165)(-10,-30)
 \put(0,10){\line(1,0){360}}
 \put(-4,10){\makebox(0,0)[r]{\small$0$}}
 \put(-4,60){\makebox(0,0)[r]{\small$\tfrac12$}}
 \put(-4,110){\makebox(0,0)[r]{\small$1$}}
 \multiput(0,60)(8,0){45}{\line(1,0){2}}
 \multiput(0,110)(8,0){45}{\line(1,0){2}}
 \put(60,0){\line(0,1){125}}
 \put(300,0){\line(0,1){125}}
 \multiput(120,0)(0,8){16}{\line(0,1){4}}
 \multiput(240,0)(0,8){16}{\line(0,1){4}}
 \thicklines
 \put(0,10){\line(1,0){95}}
 \qbezier(95,10)(118,10)(120,60)
 \put(120,60){\line(1,0){120}}
 \qbezier(240,60)(242,110)(265,110)
 \put(265,110){\line(1,0){95}}
 \thinlines
 \qbezier[60](60,11)(116,11)(120,108)
 \qbezier[60](240,108)(244,11)(300,11)
 \multiput(120,108)(6,0){21}{\circle*{1.2}}
 \put(30,-8){\makebox(0,0){\small kept side}}
 \put(330,-8){\makebox(0,0){\small exchanged side}}
 \put(180,-8){\makebox(0,0){\small central band}}
 \put(60,-20){\makebox(0,0){\small$\partial\mathsf Q$}}
 \put(300,-20){\makebox(0,0){\small$\partial\mathsf Q$}}
 \put(120,-20){\makebox(0,0){\small$\bar d=s$}}
 \put(240,-20){\makebox(0,0){\small$\bar d=s$}}
 \put(30,140){\makebox(0,0){\small$X'=X$}}
 \put(330,140){\makebox(0,0){\small$X'=Y$}}
 \put(180,140){\makebox(0,0){\small$X'\approx\tfrac12(X+Y)$}}
 \put(180,48){\makebox(0,0){\small$\lambda$}}
 \put(180,120){\makebox(0,0){\small$\kappa$ (dotted)}}
\end{picture}
\caption{Schematic profile across the strip $\mathsf Q$ of width $4s$.
Solid: the exchange fraction $\lambda$, with $X'\approx(1-\lambda)X+\lambda Y$
and $Y'\approx(1-\lambda)Y+\lambda X$. Dotted: the weight
$\kappa=(\bar d/s)^{16p}$. Near the kept edge $\lambda\asymp\kappa^2$,
near the exchanged edge $1-\lambda\asymp\kappa^2$; both are
$\le R^{-14p}$ within $\sqrt R$ of $\partial\mathsf Q$, so the
configurations barely change there. The true transitions are far
steeper than drawn.}
\label{s7:fig}
\end{figure}

\subsubsection{Setting and hypotheses}\label{s7:setting}
We first fix the setting in which the exchange is performed and the hypotheses on the two laws. To begin, fix $R\ge L/2$ (in Section~\ref{sec:exchange}, $R$ is the length $s$
of the enclosure). Recall the geometry of Section~\ref{a:X2} at length $R$:
$\mathcal Q_0$ is the square annulus of lattice sup-radii $R/3$ and
$2R/3$, and $\mathcal Q_l$ is obtained from $\mathcal Q_{l-1}$ by adding
a strip of width $4s_l$ on each side, where $s_l=cR/(1+l)^2$ and
$1\le l\le J=13\lceil\log_2R\rceil$. As there, the strips are divided into nearly square blocks $B$ of side $\asymp s_l/N_0$, with
$N_0=\lceil L^{.65}\rceil$ (Lemma~\ref{lem:scales}).
(Section~\ref{sec:pressure} uses squares instead of square annuli, which changes nothing below.) We fix $l$ and write $s=s_l$ and $h=s/N_0$, and we let $\mathsf Q$ be one of the two strips of
$\mathcal Q_l\setminus\mathcal Q_{l-1}$ and designate one of its sides
as the \textbf{exchanged side}; the other is the \textbf{kept side}. (One may also use both strips at once;
the exchanged side is then the region between them, and everything
below applies to each strip.) We assume:

\begin{enumerate}[label=(\roman*)]
\item\label{s7:H1} \emph{Common structure.} $X$ is a random displacement
field on a domain $\mathcal D_X$ and $Y$ one on $\mathcal D_Y$. Within distance $cR$ of $\mathcal Q_l$, the two domains have the same sites,
bonds, lattice coordinates, rotations and constraint parameters, and the
same interaction terms $W_T$ of diameter $\le\sqrt R$. Moreover, there are no fixed sites or frozen bonds there, and displacements there are
expressed in common physical axes, $x_i=Q_iu_i$. Elsewhere, the domains are arbitrary; their numbers of sites may differ.
\item\label{s7:H2} \emph{Energy.} Near $\mathcal Q_l$, each energy has
the form
\[
 \textstyle H=\sum_eV(c_e+n_b\cdot D_ex)+\sum_\alpha C_\alpha(q_\alpha+\ell_\alpha(D_ex))
 +\sum_TW_T+\frac{m^2}2\sum_i|x_i|^2,\qquad 0\le m\le1,
\]
with the convex wall potentials $V,C_\alpha$ of Section~\ref{a:R0} and terms
$W_T$ obeying \eqref{eq:small}. (In Section~\ref{sec:pressure}, the increments in the first three sums are multiplied by
$\sqrt{1-m^2}\le1$. This changes nothing below, which only uses that
wall arguments are affine in the increments with coefficient vectors of
norm at most one.) Away from $\mathcal Q_l$, the terms are otherwise arbitrary, such as site constants and support restrictions, provided that each of them depends on variables wholly on one side and is retained or exchanged with them. Any Gaussian penalty as in Section~\ref{a:X1} depends only on retained sites. Interactions joining the two sides must satisfy \eqref{eq:small}, with the connecting paths included in $T$. When the two Hamiltonians remain fixed, as in Section~\ref{sec:pressure}, the terms on the exchanged side must agree, except for interactions of diameter greater than $\sqrt R$ in the exchanged square, which satisfy \eqref{eq:small} on both domains.
\item\label{s7:H3} \emph{Support.} Both laws have finite entropy and
expected energy, and are supported on configurations with
$|x_i|\le CR^{.04}$ for $i\in\mathsf Q$ (the site bound of
Section~\ref{a:X2}) and all margins $\ge cR^{-p}$ at the \textbf{crossing
bonds} of $\mathsf Q$, the bonds joining $\mathsf Q$ to its
complement. Moreover, the law of $Y$ is supported on the event \eqref{tra:path}
below.
\item\label{s7:H4} \emph{For the mean correction only.} Under the law
of $Y$, $\E f_i\ge c$ and $\E k_i^2\le C$ for $i\in\mathsf Q$, with
$f_i,k_i$ as defined below.
\end{enumerate}
Section~\ref{sec:exchange} arranges hypotheses \ref{s7:H1}--\ref{s7:H3} with $m=0$,
and Section~\ref{sec:pressure} arranges \ref{s7:H1}--\ref{s7:H4} with
the mass term. Lemma~\ref{s7:torus-lemma} verifies them for the torus
law.

\subsubsection{Weights, the norm \texorpdfstring{$K$}{K}, and the coupling}\label{s7:weights}
The exchange is carried out gradually across the strip, and only slightly near its edges. To quantify this, we introduce weights that vanish at the edges, a norm built from them, and the coupling of the two configurations that is optimal for this norm. For $i\in\mathsf Q$, let
\[
 \bar d_i=\min\{s,\max\{\sqrt R,\ \dist(i,\mathsf Q^c)\}\},\qquad
 \kappa_i=(\bar d_i/s)^{16p}\in(0,1],
\]
with $p$ from Section~\ref{a:X2}. Thus, $\kappa_i=1$ on the central band
$\{\dist(i,\mathsf Q^c)\ge s\}$ of width $2s$. Within $\sqrt R$ of
$\partial\mathsf Q$, $\kappa_i\le(\sqrt R/s)^{16p}\le R^{-7p}$, since
$s\ge cR/(\log R)^2$. Moreover, neighbors satisfy $\kappa_i/\kappa_j\in[\frac12,2]$
because $|\bar d_i-\bar d_j|\le1$ and $\bar d\ge\sqrt R$. Finally,
$\kappa_i/\bar d_i^2\le s^{-2}$.

Next, for fields $\zeta$ on $\mathsf Q$, real or complex, and a large fixed $M$, we define
\begin{equation*}
 \|\zeta\|_K^2=\sum_{ij\subset\mathsf Q}\min(\kappa_i,\kappa_j)|\zeta_j-\zeta_i|^2
 +\sum_{i\in\mathsf Q}\kappa_i\beta_i|\zeta_i|^2,\qquad
 \beta_i=m^2+h^{-2}+M\bar d_i^{-2},
\end{equation*}
the first sum over bonds of $\mathsf Q$. Let $|\zeta|_G$ be defined in the same way, with $\kappa$ replaced by $\kappa^3$. Then, $|\zeta|_G\le\|\zeta\|_K$,
and both are norms.

Thus, the coupling is measured in a norm in which the map
$\zeta\mapsto((1-2\lambda_i)\zeta_i)_i$ is a contraction, with a gain; this is
what makes the exchange map nearly volume preserving. For the plain Dirichlet norm, this fails: when the fraction $\lambda$ varies from site
to site, the map creates differences that the Dirichlet norm of $\zeta$ does
not control. The weight $\kappa$, by contrast, provides a gain at every site where the
fraction is not close to $0$ or $1$, and the site term with $M$ absorbs
the variation of $\lambda$, provided $\lambda$ changes slowly enough
from one site to the next. The site term with $h^{-2}$ has a different purpose: it makes the entropy cost smaller than the coupling cost by the
factor $N_0^{-2}=(h/s)^2$, at the price of a term involving block
averages.

Finally, among all couplings of the laws of $X|_{\mathsf Q}$ and $Y|_{\mathsf Q}$, we choose one minimizing
\[
 \mathcal A=\E\|w\|_K^2,\qquad w=Y-X\ \text{on }\mathsf Q .
\]
We complete it to a coupling of the full fields by sampling the rest of
$X$ from its conditional law given $X|_{\mathsf Q}$ and the rest of $Y$
from its conditional law given $Y|_{\mathsf Q}$, independently.

\subsubsection{Margins of \texorpdfstring{$Y$}{Y} and short-edge paths}\label{s7:margins}
Near a wall of $Y$, the exchange must slow down further. We now quantify how close $Y$ is to its walls, and show that it is rarely close along long paths. For a bond $e\subset\mathsf Q$, let $g_e=c_e+n_b\cdot D_eY$ be the lower
margin of $Y$ and $b_\alpha=L-q_\alpha-\ell_\alpha(D_eY)$ its six upper
margins. We then define the \textbf{length} of $e$ and its minimum around a site:
\begin{equation*}
 \rho_e=\min\Big\{1,\ g_e^2,\ \min_\alpha(2b_\alpha/L)^2\Big\},\qquad
 f_i=\min_{e\ni i,\,e\subset\mathsf Q}\rho_e .
\end{equation*}
A bond is short when $Y$ is close to one of its walls.

\begin{lemma}\label{s7:rho}
(a) $\rho_e$ and $f_i$ are $2$-Lipschitz functions of the increments of
$Y$ at $e$ and at $i$. (b) $\rho_e\le b$ for every margin $b$ of $e$.
(c) For each wall potential $\mathcal V$ of $e$, with argument
$\vartheta$ and margin $b$ at $Y$,
$\rho_e^2\sup_{|\vartheta'-\vartheta|\le b/2}|\mathcal V''(\vartheta')|\le C$.
\end{lemma}

\begin{proof}
(a) Each margin is affine in $D_eY$ with a coefficient vector of norm
at most one, and
$x\mapsto\min(1,x^2)$ is $2$-Lipschitz. (b) $\min(1,g^2)\le g$ and
$\min(1,(2b/L)^2)\le2b/L\le b$. (c) Near zero,
$\phi(x)\ge cx^2\phi'(x)$ and $|\phi''|\le C\phi'/x^2$, so
$|(\log\phi)''(x)|\le Cx^{-4}$ on $(0,1)$; also $(\log\phi)''=0$ on
$[1,\infty)$ (on $[\frac12,1)$ the bound holds because $\phi\ge\frac12$
there). Hence, for the lower wall $V(g)=-\log\phi(g/\eps)$, we have $|V''(g')|\le C\eps^2g'^{-4}\le16C\eps^2g^{-4}$ for $g'\ge g/2$, while
$\rho_e^2\le g^4$. Similarly, for an upper wall, as a function of its margin,
$C_\alpha=-\log\phi(2b/L)$ and $|C_\alpha''|\le CL^2b^{-4}$ at margins
$\ge b/2$, while $\rho_e^2\le16b^4/L^4$.
\end{proof}

Next, fix a large constant $A$. For $i\in\mathsf Q$, let $k_i-1$ be the largest $n\ge0$ for which there is a simple path $i=i_0,\dots,i_n$ in
$\mathsf Q$ of average length
$n^{-1}\sum_{\ell}\rho_{i_{\ell-1}i_\ell}\le1/A$. Here, the path with $n=0$ is allowed, so $k_i\ge1$.

\begin{lemma}\label{s7:paths}
Let $\mu$ be a law of displacements on a domain containing
$\mathsf Q$ without fixed sites there, for which the conclusions of
Theorem~\ref{reg:main} hold. If $A$ is large, then
$\mu(k_i>n)\le Ce^{-cn}$ for every $i\in\mathsf Q$ and $n$, and except
on an event of probability $O(R^{-600})$,
\begin{equation}\label{tra:path}
 \max_{i\in\mathsf Q}k_i\le C\log R,\qquad
 \sum_{i\in B}k_i^4\le C|B|\quad\text{for every block $B$ of \eqref{eq:test}.}
\end{equation}
\end{lemma}

\begin{proof}
We first consider one family of paths. Fix $n\ge1$ and starts $i^1,\dots,i^a$ at
pairwise distance $>5n$. Consider the event that, from each $i^q$, there
is a simple path with between $n$ and $2n$ steps and average length
$\le1/A$. On such a path, at least half of the bonds have
$\rho_e\le2/A$, so a lower margin, or an upper margin divided by $L$,
is below $r=(2/A)^{1/2}$. Taking every other such bond then yields a matching of $\ge n/4$ bonds. Moreover, paths from different starts are disjoint,
so we obtain $\ge na/4$ bonds with disjoint (free) endpoints, each with
a small margin. Theorem~\ref{reg:main} bounds the probability of any specified such family by $(Cr^c)^{na/4}$. Finally, there are at most $C^{na}$ choices of paths, matchings and margins, so the event has probability
$\le e^{-cna}$ once $A$ is large.

We first bound the maximum. Taking $a=1$ and summing over dyadic $n$ gives
$\mu(k_i>n)\le Ce^{-cn}$. Then, a union bound over the $O(R^2)$ sites gives
the first bound in \eqref{tra:path}.

Next, we turn to the blocks. Recall that a block has $|B|\ge R^{1/2}$ sites. For dyadic $n$ between a large constant $n_1$ and $C\log R$, let
$B_n=\{i\in B:n\le k_i-1<2n\}$. If $|B_n|>|B|n^{-5}$, a greedy choice
gives $a=\lceil c|B|n^{-7}\rceil$ points of $B_n$ at pairwise distance
$>5n$, because a ball of radius $5n$ has $O(n^2)$ sites. The
probability of this is at most
$\binom{|B|}{a}e^{-cna}\le e^{-cna/2}$, since
$\log\binom{|B|}a\le a\log(Cn^7)$, and $e^{-cna/2}$ is smaller than any
power of $R$. Finally, a union bound over $n$ and over the polynomially many blocks shows that, except with probability $O(R^{-600})$,
$|B_n|\le|B|n^{-5}$ for all $n$, and then
$\sum_Bk_i^4\le Cn_1^4|B|+\sum_n C n^4|B|n^{-5}\le C|B|$.
\end{proof}

\subsubsection{The interpolation profile}\label{s7:profilesec}
We can now define the fraction $\lambda_i$ that specifies how much of the exchange is carried out at each site. To define the profile, let $\sigma_i=s-\bar d_i$ if $i$ is nearer the exchanged edge of
$\mathsf Q$ and $\sigma_i=-(s-\bar d_i)$ if it is nearer the kept edge;
$\sigma_i=0$ on the central band, so the choice there is immaterial.
Thus, $\sigma$ rises from $-(s-\sqrt R)$ to $s-\sqrt R$ across $\mathsf Q$
and is $1$-Lipschitz. Next, let $\dist_\rho$ be the shortest-path distance in
$\mathsf Q$ with bond lengths $\rho_e$, and define the slowed height
\[
 \tilde\sigma_i=\min_{j\in\mathsf Q}\big(\sigma_j+A\dist_\rho(i,j)\big),
\]
which can change by at most $A\rho_e$ across a bond $e$. Then, for $v\in[-s,s]$, let
\[
 \lambda(v)=\tfrac12\Big(1+\operatorname{sgn}(v)\big(1-(1-|v|/s)^{32p}\big)\Big),
 \qquad\text{so}\quad
 \min(\lambda,1-\lambda)=\tfrac12(1-|v|/s)^{32p} ,
\]
an increasing $C^1$ function with $\lambda(0)=\frac12$ and
$\lambda'(v)=(16p/s)(1-|v|/s)^{32p-1}$. Set
\[
 \lambda_i=\lambda(\tilde\sigma_i),\qquad \lambda^0_i=\lambda(\sigma_i).
\]
Note that $\lambda_i$ depends on $Y$, through the lengths $\rho_e$,
while $\lambda^0_i$ is deterministic.

\begin{lemma}\label{s7:profile}
On the event \eqref{tra:path}, for $i\in\mathsf Q$ and neighbors $j$:
\begin{enumerate}[label=(\alph*)]
\item a minimizing path in the definition of $\tilde\sigma_i$ has at
most $k_i-1$ steps, and $0\le\sigma_i-\tilde\sigma_i\le k_i$;
\item the estimates
\begin{equation}\label{tra:slope}
 \min(\lambda_i,1-\lambda_i)\asymp\kappa_i^2,\qquad
 |\lambda_i-\lambda_j|\le C\rho_{ij}\kappa_i^2/\bar d_i,\qquad
 |\lambda_i-\lambda^0_i|\le Ck_i\kappa_i^2/\bar d_i
\end{equation}
hold;
\item if $\tilde Y$ is another configuration on \eqref{tra:path}, then \[ |\lambda_i(Y)-\lambda_i(\tilde Y)|\le C\max(k_i,\tilde k_i)\,\frac{\kappa_i^2}{\bar d_i}\,\max_e|D_e(Y-\tilde Y)|, \] the maximum being over the bonds of minimizing paths for $Y$ and for $\tilde Y$. In particular,
$\lambda_i$ is a Lipschitz function of $Y$, and where it is
differentiable, $|d\lambda_i[\zeta]|\le Ck_i(\kappa_i^2/\bar d_i)
\max_{e\in\pi_i}|D_e\zeta|$ for a minimizing path $\pi_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Taking $j=i$ gives $\tilde\sigma_i\le\sigma_i$. Let a minimizing path go from $i$ to $j$ in $n$ steps. Since $\sigma$ is $1$-Lipschitz,
$A\dist_\rho(i,j)\le\sigma_i-\sigma_j\le n$, so the path has average
length $\le1/A$ and $n\le k_i-1$. Also,
$\sigma_i-\tilde\sigma_i\le\sigma_i-\sigma_j\le n$.

(b) As $k_i\le C\log R$ is much smaller than $\bar d_i\ge\sqrt R$,
part (a) and a short case check show that $s-|v|=\bar d_i(1+o(1))$ for
every $v$ between $\tilde\sigma_i$ and $\sigma_i$, and for every $v$
between $\tilde\sigma_i$ and $\tilde\sigma_j$. Hence,
$\min(\lambda_i,1-\lambda_i)=\frac12(\bar d_i/s)^{32p}(1+o(1))$, and
$\lambda'(v)\le C(\bar d_i/s)^{32p-1}/s=C\kappa_i^2/\bar d_i$ on these
intervals. The second bound then follows from $|\tilde\sigma_i-\tilde\sigma_j|\le A\rho_{ij}$, the third from (a).

(c) Using a minimizing path $\tilde\pi$ for $\tilde Y$ as a competitor
for $Y$, $\tilde\sigma_i(Y)\le\tilde\sigma_i(\tilde Y)
+A\sum_{\tilde\pi}(\rho_e(Y)-\rho_e(\tilde Y))$, and the sum is at most
$2\tilde k_i\max_{\tilde\pi}|D_e(Y-\tilde Y)|$ by
Lemma~\ref{s7:rho}(a). Exchanging the roles and applying the bound on $\lambda'$ then gives the claim. Finally, Lipschitz functions are differentiable almost everywhere; where several minimizing paths tie, the derivatives
computed along them agree almost everywhere.
\end{proof}

Three requirements determine the choice of the exchange fraction $\lambda$. First, the contraction in $K$ needs
$|\lambda_i-\lambda_j|\lesssim\min(\lambda_i,1-\lambda_i)/\bar d_i$:
per step, $\lambda$ may change only by a small fraction of its distance
from $\{0,1\}$. For instance, powers of $\bar d/s$ have this property. Second, the
crossing bonds at the edges of $\mathsf Q$ have margins of only
$cR^{-p}$, so the configurations should hardly move there; the exponent
$32p$ makes $\lambda$ and $1-\lambda$ smaller than $R^{-14p}$ within
$\sqrt R$ of the kept and of the exchanged edge, respectively. Third, near a wall of $Y$, the energy has
curvature of order $\rho_e^{-2}$ (Lemma~\ref{s7:rho}(c)), so the mixing
error at a bond, which is proportional to $\lambda_j-\lambda_i$, must
also be proportional to $\rho_e$. Replacing $\sigma$ by $\tilde\sigma$
achieves this, since $\tilde\sigma$ changes by at most $A\rho_e$ across
$e$. The price, however, is that $\lambda$ depends on $Y$. Fortunately, the slowing shifts the height by at most $k_i$ (Lemma~\ref{s7:profile}(a)), and $k_i=O(\log R)$
by Lemma~\ref{s7:paths}.

\subsubsection{The exchange map}\label{s7:mapsec}

With the profile in hand, we define the exchange map. First, we choose deterministic vectors $\mathbf a_i\in\R^2$: either all zero, or,
under hypothesis \ref{s7:H4}, \[
 \mathbf a_i=\frac{\E[(\lambda_i-\lambda^0_i)w_i]}{\E f_i}.
\]
On $\mathsf Q$, we put \begin{equation*} Z_i=\lambda_iw_i-\mathbf a_if_i(Y),\qquad X'_i=X_i+Z_i,\qquad Y'_i=Y_i-Z_i .
\end{equation*}
Off $\mathsf Q$, let $X'$ equal $X$ on the kept side and $Y$ on the
exchanged side, and let $Y'$ equal $Y$ on the kept side and $X$ on the
exchanged side, together with the corresponding parts of the domains,
their reference measures and their energy terms. When $\mathbf a=0$,
simply $X'=(1-\lambda)X+\lambda Y$ and $Y'=(1-\lambda)Y+\lambda X$ on
$\mathsf Q$. In the comparison of boundary conditions
(Section~\ref{sec:exchange}), one takes $m=0$ and $\mathbf a=0$.

\begin{lemma}\label{s7:mean}
Under hypothesis \ref{s7:H4}, and with the mean correction $\mathbf a_i$ chosen as above, $|\mathbf a_i|^2\le C\kappa_i^4\bar d_i^{-2}\E|w_i|^2$ and $\E Z_i=\lambda^0_i\E w_i$. Thus, $\E X'_i=(1-\lambda^0_i)\E X_i+\lambda^0_i\E Y_i$ on $\mathsf Q$. (With $\mathbf a_i=0$, the identity fails in general: then $\E Z_i=\lambda^0_i\E w_i+\E[(\lambda_i-\lambda^0_i)w_i]$, which involves the covariance of $w_i$ with the random fraction $\lambda_i$.)
\end{lemma}

\begin{proof}
$\E Z_i=\E[\lambda_iw_i]-\E[(\lambda_i-\lambda^0_i)w_i]=\lambda^0_i\E w_i$.
By \eqref{tra:slope} and Cauchy--Schwarz, \[ |\mathbf a_i|\le C\,\frac{\kappa_i^2}{\bar d_i}\,(\E k_i^2)^{1/2}\,(\E|w_i|^2)^{1/2}. \]
\end{proof}

\subsubsection{The main estimate}\label{s7:mainsec}
We now state the main estimate of the section, which bounds the loss in the variational functional caused by the exchange. For a block $B\subset\mathsf Q$, let $X_B$ denote the average of $X$ over
$B$. Define
\begin{equation*}
 A_l=\min_{\text{couplings}}\E\big(\|Dw\|^2+m^2\|w\|^2\big)\ \text{on }\mathcal Q_l,
 \qquad
 S=\sum_{B\subset\mathsf Q}s^{-2}|B|\big(\E|X_B|^2+\E|Y_B|^2\big),
\end{equation*}
with the convention $S=0$ if $mh\ge1$.

\begin{proposition}\label{s7:prop}
Assume hypotheses \ref{s7:H1}--\ref{s7:H3}, and \ref{s7:H4} if $\mathbf a\ne0$.
Then, $X'$ and $Y'$ have finite energy on their glued domains (in
particular all their margins are positive), their margins at the crossing bonds of $\mathsf Q$ are at least
$\frac c2R^{-p}$, they differ from $X$ and $Y$, respectively, by at most
$R^{-13p}$ within $\sqrt R$ of the kept edge (and from $Y$ and $X$,
respectively, near the exchanged edge), and
\begin{equation}\label{tra:cost}
 \Phi(X)+\Phi(Y)-\Phi(X')-\Phi(Y')
 \le C\big[(\omega+N_0^{-2})A_l+S+R^{-24}\big].
\end{equation}
\end{proposition}

The proof occupies the next three subsections. We write \begin{equation*}
 \mathcal B=\E\sum_{i\in\mathsf Q}k_i^2\kappa_i^2|w_i|^2/\bar d_i^2 \end{equation*} for the expected error caused by the variation of $\lambda$. Since
$\Phi$ is entropy minus expected energy, \eqref{tra:cost} follows from
an entropy bound (Lemma~\ref{s7:entropy}), an energy bound
(Lemma~\ref{s7:energy}), and two comparisons of $\mathcal A$ and
$\mathcal B$ with $A_l$ and $S$ (Section~\ref{s7:total}).

The first lemma shows that the exchange loses little entropy.

\begin{lemma}\label{s7:entropy}
Under the hypotheses of Proposition~\ref{s7:prop}, with $\mathsf h(\cdot)$
denoting entropy as in Section~\ref{a:R0},
\[
 \mathsf h(X)+\mathsf h(Y)-\mathsf h(X')-\mathsf h(Y')\le C\mathcal B .
\]
\end{lemma}

To see why the lemma should hold, we write $U=\frac12(X+Y)$ and $G=\frac12w$, so that
$X=U-G$ and $Y=U+G$. If $\lambda$ were a constant and $\mathbf a=0$, then
$X'=U-(1-2\lambda)G$ and $Y'=U+(1-2\lambda)G$. Under the optimal coupling, $G$ is a function of $U$ whose derivative $\Gamma$ is symmetric with
$-I\le\Gamma\le I$, so the two Jacobians multiply to
$\det(I-(1-2\lambda)^2\Gamma^2)\ge\det(I-\Gamma^2)$. Hence,
$\mathsf h(X')+\mathsf h(Y')\ge\mathsf h(X)+\mathsf h(Y)$: mixing two
optimally coupled laws with a constant fraction loses no entropy. The proof below shows that this survives, up to $C\mathcal B$, when $\lambda$
varies across the strip and depends on $Y$. Specifically, the variation is handled by the norm $K$, in which multiplication by $1-2\lambda$ is still a
contraction; the dependence on $Y$ produces a correction $\mathcal F$
in the Jacobian, which costs $\mathcal B$.

\begin{proof}
We first reduce to the strip. To this end, we split $X=(X_{\rm k},X_{\mathsf Q},X_{\rm e})$
into its parts on the kept side, on $\mathsf Q$, and on the exchanged
side, and similarly for $Y$. Then,
$X'=(X_{\rm k},X'_{\mathsf Q},Y_{\rm e})$ and
$Y'=(Y_{\rm k},Y'_{\mathsf Q},X_{\rm e})$. Suppose, as we show below, that $X'_{\mathsf Q}$ determines $(X_{\mathsf Q},Y_{\mathsf Q})$, and so
does $Y'_{\mathsf Q}$. By the construction of the coupling, given $(X_{\mathsf Q},Y_{\mathsf Q})$, the outside parts of $X$ and of $Y$ are
independent, and the conditional law of the outside of $X$ depends on
$X_{\mathsf Q}$ only. The chain rule therefore gives
\[
 \mathsf h(X')=\mathsf h(X'_{\mathsf Q})+\mathsf h(X_{\rm k}\mid X_{\mathsf Q})+\mathsf h(Y_{\rm e}\mid Y_{\mathsf Q}),
\]
and similarly for $Y'$. On the other hand, by subadditivity,
$\mathsf h(X)\le \mathsf h(X_{\mathsf Q})+\mathsf h(X_{\rm k}\mid X_{\mathsf Q})+\mathsf h(X_{\rm e}\mid X_{\mathsf Q})$,
and similarly for $Y$. Subtracting, we see that all conditional terms cancel, so
\[
 \mathsf h(X)+\mathsf h(Y)-\mathsf h(X')-\mathsf h(Y')\le \mathsf h(X_{\mathsf Q})+\mathsf h(Y_{\mathsf Q})
 -\mathsf h(X'_{\mathsf Q})-\mathsf h(Y'_{\mathsf Q}).
\]
From now on, we work on $\mathsf Q$ and drop the subscript.

Next, we parametrize the coupling by the midpoint. We work in the Euclidean space of fields on $\mathsf Q$ with inner product
$\langle\cdot,\cdot\rangle_K$, and take all gradients with respect to
it. Since $X$ has a density, Brenier's theorem \cite{Brenier} gives a
convex $\varphi$ with $Y=\nabla\varphi(X)$.
Let $U=\frac12(X+Y)=\nabla\psi(X)$ with
$\psi=\frac12(\frac12\|\cdot\|_K^2+\varphi)$, which is
$\frac12$-strongly convex. Then, $X=\nabla\psi^*(U)$, where $\nabla\psi^*$
is $2$-Lipschitz, and
\[
 X=U-G(U),\qquad Y=U+G(U),\qquad G(U)=U-\nabla\psi^*(U)=\tfrac12w .
\]
Almost everywhere $G$ has derivative $\Gamma=I-D^2\psi^*$, a
$K$-symmetric operator with $-I\le\Gamma\le I$. Moreover, the law of $U$ has a density: for a null set $\mathcal N_0$,
$\P(U\in\mathcal N_0)=\P(X\in\nabla\psi^*(\mathcal N_0))=0$, because
the Lipschitz map $\nabla\psi^*$ maps null sets to null sets. In addition, the map $U\mapsto X$ is injective, with inverse $\nabla\psi$; since $Y$ also has
a density, the same construction with the roles of $X$ and $Y$ exchanged
shows that $U\mapsto Y$ is injective. Consequently, the area formula gives
\[
 \mathsf h(X)+\mathsf h(Y)=2\mathsf h(U)+\E\log\det(I-\Gamma^2).
\]
These terms are integrable because $p_U(U)=p_X(X)\det(I-\Gamma)$, the
support is bounded and the entropies are finite.

The new fields are also functions of $U$. Since $Z=2\lambda G-\mathbf af$,
\[
 X'=U-\Psi(U),\qquad Y'=U+\Psi(U),\qquad \Psi=\Sigma G+\mathbf af ,
\]
where $(\Sigma \zeta)_i=(1-2\lambda_i)\zeta_i$, $(\mathbf af)_i=\mathbf a_if_i$,
and $\lambda,f$ are evaluated at $Y=U+G(U)$. Differentiating, with
$dY=(I+\Gamma)\,dU$ and $d(1-2\lambda_i)=-2\,d\lambda_i$,
\begin{equation}\label{s7:newjac}
 D\Psi=\Gamma',\qquad \Gamma'=(\Sigma-\mathcal F)\Gamma-\mathcal F,
 \qquad (\mathcal F\zeta)_i=w_i\,d\lambda_i[\zeta]-\mathbf a_i\,df_i[\zeta].
\end{equation}

Two operator inequalities control the new Jacobians. To state them, we put \[ \mathcal N(\zeta)^2=\sum_i|(\mathcal F\zeta)_i|^2/\kappa_i . \] We claim that, for all (complex) fields $y,\zeta$:
\begin{align}
 2|\langle y,\Sigma \zeta\rangle_K|&\le\|y\|_K^2+\|\zeta\|_K^2-c_1(|y|_G^2+|\zeta|_G^2),
 \label{s7:contr}\\
 |\langle y,\mathcal F\zeta\rangle_K|&\le C|y|_G\,\mathcal N(\zeta),\qquad
 \mathcal N(\zeta)\le CR^{-.45}|\zeta|_G .\label{s7:small}
\end{align}
For \eqref{s7:contr}: $|1-2\lambda_i|=1-2\min(\lambda_i,1-\lambda_i)\le1-c\kappa_i^2$
by \eqref{tra:slope}. In the site terms, this factor directly gives the gain $-c\kappa_i^3\beta_i(|y_i|^2+|\zeta_i|^2)$. In a bond term,
$(\Sigma \zeta)_j-(\Sigma \zeta)_i=(1-2\lambda_i)(\zeta_j-\zeta_i)-2(\lambda_j-\lambda_i)\zeta_j$.
The first part then gives the gain on bonds, using that neighboring weights
are comparable. By \eqref{tra:slope} and $\rho\le1$, the second part
contributes at most
$C\kappa_i^3|y_j-y_i||\zeta_j|/\bar d_i\le\frac c4\kappa_i^3|y_j-y_i|^2
+C\kappa_i^3|\zeta_j|^2/\bar d_i^2$. Finally, the last term is absorbed by the gain
$cM\kappa_j^3|\zeta_j|^2/\bar d_j^2$ in the site terms once $M$ is large.

For \eqref{s7:small}, the first bound is Cauchy--Schwarz, writing
$\min(\kappa_i,\kappa_j)=\kappa^{3/2}\kappa^{-1/2}$ and using
$\beta_i\le C$. For the second bound, Lemma~\ref{s7:profile}(c) and
Lemma~\ref{s7:rho}(a) give
\[
 |(\mathcal F\zeta)_i|\le C\big(k_i\kappa_i^2|w_i|/\bar d_i+|\mathbf a_i|\big)
 \max_{e\in\pi_i\cup\{e\ni i\}}|D_e\zeta| .
\]
Here, $k_i\le C\log R$, $|w_i|\le CR^{.04}$ and $\bar d_i\ge\sqrt R$; by
Lemma~\ref{s7:mean} also $|\mathbf a_i|\le C\kappa_i^2R^{-.46}$. Each bond
lies in the paths of $O((\log R)^2)$ sites, and $\kappa$ changes by a
bounded factor along paths, so
$\mathcal N(\zeta)^2\le C(\log R)^4R^{-.92}|\zeta|_G^2$.

Combining, for $R$ large,
\begin{equation}\label{s7:contr2}
 2|\langle y,(\Sigma-\mathcal F)\zeta\rangle_K|
 \le\|y\|_K^2+\|\zeta\|_K^2-\tfrac{c_1}2(|y|_G^2+|\zeta|_G^2).
\end{equation}
The same bounds hold for finite differences: if $Y,\tilde Y$ are two admissible configurations, we replace $w_i\,d\lambda_i[\zeta]$ by
$\tilde w_i(\lambda_i(Y)-\lambda_i(\tilde Y))$ and $df_i[\zeta]$ by
$f_i(Y)-f_i(\tilde Y)$, and use Lemma~\ref{s7:profile}(c) with the
larger of $k_i,\tilde k_i$.

These inequalities first give injectivity. Indeed, suppose that $U_1\ne U_2$ in the support give the same $X'$. We put $y=U_1-U_2$ and $\zeta=G(U_1)-G(U_2)$, so
$\|\zeta\|_K\le\|y\|_K$ because $G$ is $1$-Lipschitz. Then, expanding $\Psi(U_1)-\Psi(U_2)$ as in \eqref{s7:newjac} gives
$y=\Sigma \zeta-\tilde{\mathcal F}(y+\zeta)$, where $\tilde{\mathcal F}$ is the finite-difference correction above. Finally, pairing with $y$ and using the finite-difference forms of \eqref{s7:contr} and \eqref{s7:small},
\[
 \|y\|_K^2\le\tfrac12(\|y\|_K^2+\|\zeta\|_K^2)-\tfrac{c_1}4(|y|_G^2+|\zeta|_G^2)
 \le\|y\|_K^2-\tfrac{c_1}4|y|_G^2 ,
\]
so $y=0$. The same argument applies to $Y'$, with the opposite sign.

They also allow us to compare the Jacobians. To this end, we fix $U$ and a $K$-orthonormal basis
$(y_k)$ of the complexified space in which $\Gamma'$ is upper triangular
(a Schur basis). Its diagonal entries $\xi_k=\langle y_k,\Gamma'y_k\rangle_K$
are the eigenvalues of $\Gamma'$, so
$|\det(I-\Gamma')\det(I+\Gamma')|=\prod_k|1-\xi_k^2|$. Let $r_k=\|\Gamma y_k\|_K\le1$. Applying \eqref{s7:contr2} to the unit vectors
$y_k$ and $\Gamma y_k/r_k$, and \eqref{s7:small} to the term
$\langle y_k,\mathcal Fy_k\rangle_K$,
\[
 |\xi_k|\le(1-c_2|y_k|_G^2)\,r_k+C|y_k|_G\,\mathcal N(y_k).
\]
If $r_k\ge\frac12$, the last term is at most $c_2r_k|y_k|_G^2$ by
\eqref{s7:small}, so $|\xi_k|\le r_k$. If $r_k<\frac12$, Young's
inequality gives $|\xi_k|^2\le r_k^2+C\mathcal N(y_k)^2$. In both cases,
\[
 \log|1-\xi_k^2|\ge\log(1-r_k^2)-C\mathcal N(y_k)^2 .
\]
Since $\langle y_k,(I-\Gamma^2)y_k\rangle_K=1-r_k^2$ and $I-\Gamma^2\ge0$,
Hadamard's inequality gives $\det(I-\Gamma^2)\le\prod_k(1-r_k^2)$. Hence,
\[
 \log\det(I-\Gamma^2)\le\log|\det(I-\Gamma'^2)|+C\sum_k\mathcal N(y_k)^2 .
\]

To conclude, the maps $U\mapsto X'$ and $U\mapsto Y'$ are
Lipschitz and injective on the support, with nonvanishing Jacobian
almost surely by the comparison of Jacobians. By the area formula \cite{AFP},
$\mathsf h(X')+\mathsf h(Y')=2\mathsf h(U)+\E\log|\det(I-\Gamma'^2)|$, and the same comparison shows that the new log Jacobians are integrable. Thus, the entropy loss on $\mathsf Q$
is at most $C\,\E\sum_k\mathcal N(y_k)^2$.

Finally, the sum $\sum_k\mathcal N(y_k)^2=\sum_i\kappa_i^{-1}\sum_k|(\mathcal Fy_k)_i|^2$
does not depend on the orthonormal basis: for each $i$, the inner sum is
the squared Hilbert--Schmidt norm of $\zeta\mapsto(\mathcal F\zeta)_i$. Indeed, a single increment $\zeta\mapsto D_e\zeta$ has dual norm $\le C\kappa_i^{-1/2}$ in $K$,
so, using the coefficient bound above,
\[
 \sum_k\mathcal N(y_k)^2\le C\sum_i\big(k_i^2\kappa_i^2|w_i|^2/\bar d_i^2
 +|\mathbf a_i|^2/\kappa_i^2\big).
\]
By Lemma~\ref{s7:mean}, $|\mathbf a_i|^2/\kappa_i^2\le C\kappa_i^2\E|w_i|^2/\bar d_i^2$,
and $k_i\ge1$, so the expectation is at most $C\mathcal B$.
\end{proof}

The energy is handled by convexity, up to errors caused by the variation of the exchange fraction and by the small interactions.

\begin{lemma}\label{s7:energy}
Under the hypotheses of Proposition~\ref{s7:prop},
\[
 \E\big[H(X')+H(Y')-H(X)-H(Y)\big]\le C(\omega\mathcal A+\mathcal B)+CR^{-24},
\]
and $X',Y'$ satisfy the finiteness and margin bounds stated in the
proposition.
\end{lemma}

\begin{proof} We begin with some bookkeeping, using the prescribed domains and reference measures on the respective sides. Terms supported entirely on the kept side are unchanged, and terms supported entirely on the exchanged side travel with the variables; both kinds therefore cancel in the difference of the energies before and after the exchange. In Section~\ref{sec:pressure}, the Hamiltonians stay on their respective domains, so this cancellation applies there to the common terms. In that setting, the remaining interactions wholly inside the exchanged square have diameter greater than $\sqrt R$, by hypothesis~\ref{s7:H2}; summing \eqref{eq:small} with $a=60$ over its $O(R^2)$ sites in both domains, we find that their total contribution in absolute value, before and after the exchange, is $O(R^2R^{-30})=O(R^{-28})$. Every other interaction joins the two sides and therefore meets the strip along its connecting paths. Terms meeting the strip and of diameter at most $\sqrt R$ are the same functions in both domains, by hypothesis \ref{s7:H1}. It remains to estimate these terms, in four groups, and the long interactions meeting the strip.

Consider first the wall potentials on bonds inside $\mathsf Q$. For a bond $e=(i,j)\subset\mathsf Q$, we write $D_eZ=\lambda_iD_ew+\xi_e$ with
$\xi_e=Q_e^T[(\lambda_j-\lambda_i)w_j-(\mathbf a_jf_j-\mathbf a_if_i)]$.
Since $f_i,f_j\le\rho_e$, \eqref{tra:slope} and Lemma~\ref{s7:mean} give
\begin{equation}\label{s7:zeta}
 |\xi_e|\le C\rho_e\big(\kappa_i^2|w_j|/\bar d_i+|\mathbf a_i|+|\mathbf a_j|\big)
 =o(\kappa_i^2\rho_e).
\end{equation}
Let $\mathcal V$ be a wall potential of $e$, and let
$\vartheta_X,\vartheta_Y$ be its arguments at $X,Y$; they are affine in
$D_eX,D_eY$ with the same coefficient vector, of norm at most one. Then, for some $|\delta_e|\le|\xi_e|$,
\[
 \vartheta_{X'}=(1-\lambda_i)\vartheta_X+\lambda_i\big(\vartheta_Y+\delta_e/\lambda_i\big),\qquad
 \vartheta_{Y'}=\lambda_i\vartheta_X+(1-\lambda_i)\big(\vartheta_Y-\delta_e/(1-\lambda_i)\big).
\]
By the convexity of $\mathcal V$ (allowing the value $+\infty$ beyond the wall),
\[
 \mathcal V(\vartheta_{X'})+\mathcal V(\vartheta_{Y'})\le\mathcal V(\vartheta_X)
 +\lambda_i\mathcal V(\vartheta_Y+\delta_e/\lambda_i)
 +(1-\lambda_i)\mathcal V(\vartheta_Y-\delta_e/(1-\lambda_i)).
\]
By \eqref{tra:slope} and \eqref{s7:zeta}, both perturbations of $\vartheta_Y$
are $o(\rho_e)$, hence within half the margin of $Y$ by
Lemma~\ref{s7:rho}(b). When we expand to second order around $\vartheta_Y$, the first order terms cancel, and Lemma~\ref{s7:rho}(c) bounds the remainder by
$C|\xi_e|^2/(\kappa_i^2\rho_e^2)$. In particular, the right side is
finite, so $X'$ and $Y'$ satisfy the constraint at $e$. By
\eqref{s7:zeta} and Lemma~\ref{s7:mean}, the expected sum of these
remainders is at most
$C\sum_i(\kappa_i^2\E|w_i|^2/\bar d_i^2+|\mathbf a_i|^2/\kappa_i^2)
\le C\mathcal B$.

For the mass term, the same computation with $\mathcal V=|\cdot|^2/2$,
which has no wall, and error $\pm\mathbf a_if_i$, costs at most
$Cm^2|\mathbf a_i|^2/\kappa_i^2$ per site, again $\le C\mathcal B$ in
total.

Next, the interactions $W_T\subset\mathsf Q$ of diameter at most $\sqrt R$ need not be convex, but $\|\nabla^2W_T\|\le w_T$, so
$\widetilde W_T=W_T+\frac{w_T}2|\cdot|^2$ is convex in the vector of
arguments of $W_T$, which are bond increments (their matrix arguments are
not affected). For them, we use one fraction $\lambda_T=\lambda_{i_T}$, $i_T\in T$, for
all arguments. Along paths of length $\le\sqrt R$ in $\mathsf Q$,
\eqref{tra:slope} gives $|\lambda_i-\lambda_T|\le C\kappa_i^2\sqrt R/\bar d_i
\le C\kappa_i^2$, so the errors become
$\xi^T_e=\xi_e+(\lambda_i-\lambda_T)D_ew$. Mixing $\widetilde W_T$ as for the wall potentials above,
with curvature $\le2w_T$ and no margin restriction, and then
subtracting the quadratic, whose change is at most
$Cw_T\sum_{e\in T}\big(\lambda_T(1-\lambda_T)|D_ew|^2+|\xi^T_e|^2/\kappa^2\big)$,
we get
\[
 W_T(X')+W_T(Y')-W_T(X)-W_T(Y)\le Cw_T\sum_{e\in T}\big(\kappa_e^2|D_ew|^2
 +\kappa_e^2|w_e|^2/\bar d_e^2+|\mathbf a_e|^2/\kappa_e^2\big),
\]
with all quantities evaluated at an endpoint of $e$. By
\eqref{eq:small}, every bond and site carries total weight
$\sum_{T}w_T|T|\le\omega$, so, after taking expectations, the sum over
$T$ is at most $C\omega(\mathcal A+\mathcal B)\le C(\omega\mathcal A+\mathcal B)$.

Within distance $\sqrt R$ of $\partial\mathsf Q$, we have
$\kappa_i\le R^{-7p}$, so by \eqref{tra:slope}
$\lambda_i\le C\kappa_i^2\le CR^{-14p}$ near the kept edge and
$1-\lambda_i\le CR^{-14p}$ near the exchanged edge. With the site bound
and Lemma~\ref{s7:mean}, $|Z_i|$ near the kept edge and $|w_i-Z_i|$ near
the exchanged edge are at most $CR^{-14p+.04}$, so $X'$ and $Y'$ differ
there from the configuration they continue by at most $R^{-13p}$. At a crossing bond, all margins of $X$ and $Y$ are $\ge cR^{-p}$, so those
of $X'$ and $Y'$ are $\ge\frac c2R^{-p}$. There, the wall potentials have derivative $\le CR^{2p+1}$, and there are $O(R)$ crossing bonds, so
these terms change by $O(R^{2-11p})$. Finally, interactions straddling $\partial\mathsf Q$ change by at most $Cw_T|T|R^{-13p}$ each. Both are
$\le R^{-24}$ since $p>2000$.

The long terms are negligible. By \eqref{eq:small} with $a=60$, the terms $W_T$
meeting $\mathsf Q$ with diameter $>\sqrt R$ have
$\sum_T\sqrt{w_T}\le R^{-30}$ per site. They may differ between the
domains, but each is bounded by $w_T$, so, with $O(R^2)$ sites, they
contribute $O(R^{-28})$.
\end{proof}

\subsubsection{Proof of the cost bound \texorpdfstring{\eqref{tra:cost}}{}}\label{s7:total}
It remains to bound the coupling costs in terms of $A_l$ and of the block averages. For this, we first need an estimate within a single block.

\begin{lemma}\label{s7:blocks}
Let $B$ be a block of side $\asymp h$ and $\zeta$ a field on $B$ with mean
$\bar \zeta_B$. Then,
$\sum_{i\in B}|\zeta_i|^2\le C(h^2\|D\zeta\|_B^2+|B||\bar \zeta_B|^2)$, and on the
event \eqref{tra:path} also
$\sum_{i\in B}k_i^2|\zeta_i|^2\le C(h^2\|D\zeta\|_B^2+|B||\bar \zeta_B|^2)$.
\end{lemma}

\begin{proof}
By Section~\ref{geom:kernel}, $|\zeta_i-\bar \zeta_B|\le C\sum_{e\subset B}|D_e\zeta|/(1+\dist(i,e))$.
This kernel has row and column $\ell^{4/3}$ norms $O(h^{1/2})$, so
Young's inequality for kernels gives
$\|\zeta-\bar \zeta_B\|_{\ell^4(B)}\le Ch^{1/2}\|D\zeta\|_B$. Hence,
$\|\zeta\|_{\ell^4(B)}^2\le Ch\|D\zeta\|_B^2+Ch|\bar \zeta_B|^2$. By Cauchy--Schwarz
and \eqref{tra:path},
$\sum_Bk_i^2|\zeta_i|^2\le(\sum_Bk_i^4)^{1/2}\|\zeta\|_4^2\le Ch\|\zeta\|_4^2$, and
$h^2\asymp|B|$. Finally, the first inequality is the case $k\equiv1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{s7:prop}]
The constraints and margin bounds were checked in
Lemma~\ref{s7:energy}. By Lemmas~\ref{s7:entropy} and~\ref{s7:energy},
the left side of \eqref{tra:cost} is at most
$C(\mathcal B+\omega\mathcal A+R^{-24})$. Two comparisons remain.

We now show that $\mathcal A\le C(A_l+N_0^2S)$. Indeed, restricting a minimizing coupling for $A_l$ to $\mathsf Q$ gives a competitor for $\mathcal A$. Since
$\kappa\le1$, $\kappa_i/\bar d_i^2\le s^{-2}$ and $h^{-2}=N_0^2s^{-2}\ge Ms^{-2}$,
\[
 \|w\|_K^2\le\|Dw\|^2+m^2\|w\|^2+2h^{-2}\sum_{i\in\mathsf Q}|w_i|^2 .
\]
If $mh\ge1$, the last term is at most $2m^2\|w\|^2$. Otherwise, we apply
Lemma~\ref{s7:blocks} on each block, together with
$|\bar w_B|^2\le2|X_B|^2+2|Y_B|^2$:
\[
 h^{-2}\sum_{i\in\mathsf Q}|w_i|^2\le C\|Dw\|^2+CN_0^2s^{-2}\sum_B|B|(|X_B|^2+|Y_B|^2).
\]
Taking expectations gives the claim.

Next, we show that $\mathcal B\le CN_0^{-2}\mathcal A$. Under the optimal coupling, put
$\zeta=\kappa^{1/2}w$. As $\kappa_i/\bar d_i^2\le s^{-2}$,
$\mathcal B\le s^{-2}\E\sum_B\sum_{i\in B}k_i^2|\zeta_i|^2$. Since
$|\kappa_i^{1/2}-\kappa_j^{1/2}|\le C\kappa_i^{1/2}/\bar d_i$ for
neighbors, $\|D\zeta\|^2\le C\|w\|_K^2$, and
$|B||\bar \zeta_B|^2\le\sum_B\kappa|w|^2\le h^2\|w\|_{K}^2$ on $B$.
Then, Lemma~\ref{s7:blocks} gives $\mathcal B\le C(h/s)^2\E\|w\|_K^2=CN_0^{-2}\mathcal A$.

Combining these bounds,
$\mathcal B+\omega\mathcal A\le C(N_0^{-2}+\omega)(A_l+N_0^2S)$, and
$\omega N_0^2=o(1)$ by Section~\ref{a:R0}. This is \eqref{tra:cost}.
\end{proof}

\subsection{The hypotheses on a torus}\label{s7:torus}

The last result verifies hypotheses \ref{s7:H3} and \ref{s7:H4} for the torus law
and bounds the term $S$ of \eqref{tra:cost} for it.

\begin{lemma}\label{s7:torus-lemma}
Consider a complete torus whose period matrix has singular values
$\asymp R$, with parameters in the range of Theorem~\ref{reg:main}, and
the law $\mu_*$ of Section~\ref{a:X1} with $|S_0|\ge cR^2$. Write
$x_i=Q_iu_i$.
\begin{enumerate}[label=(\alph*)]
\item $\E_{\mu_*}|x_i|^{2k}\le C_k(1+\log R)^k$ for each site and
$k\ge1$, and $\E_{\mu_*}|x_B|^2\le C(1+\log(R/h))$ for each block of
side $h$.
\item Except on an event of $\mu_*$-probability $O(R^{-600})$: the
bound \eqref{tra:path} holds on every strip, $|x_i|\le CR^{.04}$ on
$\mathcal Q_J$, and all margins at all crossing bonds of all the
square annuli and shifts of Section~\ref{a:X2} are $\ge cR^{-p}$.
\item The law $\mu_*$ conditioned on the event in (b) satisfies hypotheses \ref{s7:H3}--\ref{s7:H4}. If moreover $X$ satisfies \eqref{eq:test} and
$m=0$, then $S\le C(1+l)^CT$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{s7:transl}, we write $u=\mathcal T(a)+u^0$ with
$u^0=\mathrm{pr}_0u$ of law $\mu$. Then, $x_i=a+Q_iu^0_i$, and
$a=m_{S_0}(u)-m_{S_0}(u^0)$ with $m_{S_0}(u)$ standard Gaussian.
Moreover, Lemma~\ref{lem:R1} gives $\E_\mu|Q_iu^0_i|^2\le C(1+\log R)$ and, since
$|S_0|\ge cR^2$, $\E_\mu|m_{S_0}(u^0)|^2\le C$. Hence,
$\E|x_i|^2\le C(1+\log R)$. Higher moments then follow by applying the Poincar\'e inequality of
Theorem~\ref{reg:main} to successive powers of a linear functional,
which bounds its centered $2k$-th moment by $C_k$ times the $k$-th power
of its squared dual norm. Finally, block averages are treated in the same way,
using Lemma~\ref{lem:R1} with averages over $\asymp h^2$ sites.

(b) By (a) and Chebyshev with $k$ large,
$\mu_*(|x_i|>CR^{.04})\le C_k(\log R)^kR^{-.08k}$, which allows a union
bound over $O(R^3)$ sites and tests at total cost $O(R^{-600})$. Moreover, margins depend only on increments, whose law is the same as under $\mu$, and
Theorem~\ref{reg:main} gives probability $\le C\sqrt u$ for a margin
below $u$; with $u=cR^{-p}$ and $p>2000$, the union bound over all
crossing bonds costs $O(R^{-600})$. Finally, Lemma~\ref{s7:paths} handles \eqref{tra:path}.

(c) Conditioning on an event of probability $1-O(R^{-600})$ changes
expectations of quantities with bounded moments by a negligible amount.
To bound $\E f_i$ from below, we fix a small $t>0$. With probability at least $1/2$, all lower margins incident to $i$ exceed $t$ and all upper margins there exceed $tL$. Indeed, the degree is bounded, and Theorem~\ref{reg:main}(b) bounds the individual failure probabilities by $C\sqrt t$ and $Ce^{-c/t}$, respectively. Thus, $f_i\ge t^2$ on this event, by the definition of $f_i$ as a minimum of the lengths $\rho_e$. Conditioning on an event of probability $1-O(R^{-600})$ leaves its probability at least $1/3$ for large $R$, which gives $\E f_i\ge t^2/3$. Moreover, Lemma~\ref{s7:paths} gives $\E k_i^2\le C$. As for $S$, the strip has area $O(Rs)$, so, by (a), the $Y$ part of $S$ is at
most $Cs^{-2}Rs(1+\log(R/h))\le C(1+l)^2\log(N_0(1+l))$. The $X$ part is at most $(R/s)^2$ times the $O((1+l)^4)$ sums in \eqref{eq:test}, each
$\le T$. Finally, $\log N_0=o(T)$ by \eqref{eq:numeric}.
\end{proof}

\section{Choosing the lattice spacing}\label{sec:pressure}\label{a:R4}
The comparisons of the following sections measure the cost of a defect relative to a perfect crystal. This section constructs that reference: for each round, it computes the free energy per site of the crystal as a function of the lattice spacing, shows that the free energy of any domain without defects is this bulk value up to boundary terms, and fixes the spacing at which the pressure is maximal. Throughout this section, fix a round $j$ of the induction. At the start of round $j$, the density of a configuration is a product of three kinds of factors: a fugacity factor for each disk, the smoothed contact factors $r_e$ of
\eqref{eq:split}, and small many-body interactions $W_T$ left over from
earlier rounds. In this section, we freeze all of these factors and
study the simplest configuration they allow: a perfect triangular
crystal on a large torus, with every disk free to fluctuate about
its lattice site. Next, we define the free energy per site $f_j(\mu)$ of this
crystal at lattice spacing $2(1+\mu/\log z)$, and show that, on every domain
that occurs in the proof, the free energy of the displacement integral equals
$N_ff_j(\mu)$, where $N_f$ is the number of free sites, up to an error
proportional to a measure $\mathfrak B_0$ of the amount of boundary; the
derivatives with respect to the parameters are controlled in the same
way (Proposition~\ref{tra:flat}). We then choose the spacing that
maximizes the pressure. This maximizer $s_j$ is unique, close to one,
and nearly independent of $j$ (Proposition~\ref{s8:prop:max}), and it
is characterized by a first-order condition that balances entropy
against area.

This choice is what makes defects visibly costly later on. Indeed, lengthening a bond gives the disks more room to move, which raises the free volume;
it also uses up area, which at a given pressure costs weight. At the spacing that maximizes the pressure, the two effects balance to first
order. This is a force balance of virial type: the mean force carried by
a bond is balanced by the pressure. As a consequence, when the free
energy of a configuration with defects is compared with that of a
perfect crystal of the same area, all terms linear in the deformation of
the bonds cancel, and only definite costs remain.

Recall from \eqref{eq:center} that, with $u_i=0$ at fixed sites, or with
$\sum_iu_i=0$ on a complete torus,
\[
 F(P)=\min_h\log\int e^{h\cdot u-H_P(u)}\,du
     =\max_{\E_\nu u=0}\Phi(\nu),\qquad \Phi(\nu)=\HH(\nu)-\E_\nu H_P ,
\]
where $\HH$ is differential entropy. Here, the centering field $h_*$ is unique and makes the law $\mu_P\propto e^{h_*\cdot u-H_P}$ centered. Moreover, we repeatedly use the identity, valid for every law $\nu$ and every field
$h$,
\begin{equation}\label{s8:eq:gibbs}
 \log\int e^{h\cdot u-H}\,du=\Phi(\nu)+h\cdot\E_\nu u+\cD(\nu\mid\mu_h),
 \qquad \mu_h\propto e^{h\cdot u-H}.
\end{equation}

We use the following conventions. Squares are lattice squares, that is, sets of sites whose lattice coordinates lie in a square, as in Section~\ref{geom:cover}; side lengths are measured in lattice coordinates. The letter $R$ denotes the side of a comparison square, not the replacement radius $R_i$, and the letter $m\in[0,1]$ denotes the Gaussian mass parameter of Section~\ref{s8:sec:interp}, as in Section~\ref{strip}, unrelated to the gains $m_i$. We write $a_m=\sqrt{1-m^2}$; it should not be confused with the spacing parameter $a_j=1+s_j/\log z$, which always carries the round index $j$. The fixed numbers $m_\star=\sqrt3/2$ and $a_\star\in(0,1/2]$ separate the regimes of Lemma~\ref{s8:lem:along}. For a single domain, $n\ge2$ is its diameter; when two domains are compared, $n$ is the smaller of their diameters. Finally, the constants $c,C$ do not depend on $z$, $j$, $\mu$, $m$, the torus size $\ell$ or the domain.

\subsection{The crystal at spacing \texorpdfstring{$2(1+\mu/\log z)$}{2(1+mu/t)}}\label{s8:sec:setup}
We first describe the perfect crystal at a given spacing and the parameters of the displacement integral that represent it. In the coordinates $(\log z)^2\,dX$ per disk, the log fugacity is $\log z-2\log\log z$. Each auxiliary round $i<j$, and each
physical round $H\le i<j$, shifted it by the amount $\Delta\lambda_i\le0$
of \eqref{eq:coin}, which was introduced to make the cluster weights
positive. (Here $H$ is the index of the first physical round.) Hence the
log fugacity per site at round $j$ is
\begin{equation}\label{eq:Hj}
 H_j=\log z-2\log\log z+\sum_{H\le i<j}\Delta\lambda_i^\pr+
       \sum_{i<j}\Delta\lambda_i^\ar=\log z-2\log\log z+o_z(1).
\end{equation}
Indeed, at most $12H_*^{2(k-1)}$ walks of size $k$ start at a given root,
and $\log H_*=O(\log R_i)=o_z(m_i)$ by \eqref{eq:numeric}, so
$|\Delta\lambda_i|\le Ce^{-cm_i}$; summing over $i$ with \eqref{eq:tail}
gives $O(e^{-cm_0/2})=o_z(1)$, where $m_0=L^{1.7}$. The same summation,
applied to the bounds on the interactions created in each round, gives
\eqref{eq:small} (see Section~\ref{a:R0}).

Consider the torus $\Lambda/\ell\Lambda$, with $\ell$ larger than the
ranges of all interactions present at round $j$, and take all rotations
equal to the identity. We place disk $i$ at
\[
 X_i=\vartheta+(1+\mu/\log z)\,i+u_i/\log z .
\]
Thus, the lattice is dilated by the factor $1+\mu/\log z$, and $u_i$ is the
displacement of disk $i$ from its dilated site, in units of $1/\log z$.
Then, for a bond $e=(i,i+b)$, the scaled bond vector of \eqref{eq:split} is
$\zeta_e=(\log z)(D_eX-b)=\mu b+D_eu$, where $D_eu=u_{i+b}-u_i$. Since $n_b\cdot b=2$,
the lower margin is $n_b\cdot \zeta_e=2\mu+n_b\cdot D_eu$, and the upper
arguments are $\ell_\alpha(\zeta_e)=\mu\,n_d\cdot b+\ell_\alpha(D_eu)$. Therefore,
$-\log r_e$ consists of the terms of $H_P$ belonging to the bond $e$, with
the parameters
\begin{equation}\label{s8:eq:Pmu}
 c_e=2\mu,\qquad q_\alpha=\ell_\alpha(\mu b)=\mu\,n_d\cdot b,\qquad
 \text{vector offsets }\mu b,\qquad\text{matrix offsets }0 .
\end{equation}
The vector arguments of the $W_T$ are of the form $\zeta_e=\mu b+D_eu$, which
explains the vector offsets, and the matrix arguments
$(\log z)(Q_v^TQ_i-\id)$ vanish because all orientations are the identity. Finally, we write $P_\mu$ for the parameters \eqref{s8:eq:Pmu}; they depend affinely
on $\mu$.

Next, let $F_{\ell,j}(\mu)$ be the free energy \eqref{eq:center} on
$\Lambda/\ell\Lambda$ with the energy of round $j$ and parameters
$P_\mu$, not including the log fugacity $H_j$. On the torus, the centering field vanishes:
the energy and the constraint $\sum_iu_i=0$ are invariant under the
lattice translations of the torus, which permute the sites; the centering field is unique, hence translation invariant, hence constant; and a
constant field pairs to zero with a field of mean zero. Therefore,
\begin{equation}\label{s8:eq:Fell}
 F_{\ell,j}(\mu)=\log\int_{\sum_iu_i=0}e^{-H_{P_\mu}(u)}\,du .
\end{equation}
The total log weight of the fluctuating crystal is then about
$\ell^2H_j+F_{\ell,j}(\mu)$; this is the quantity bounded below in the
proof of Theorem~\ref{thm:main}.

Throughout, we keep $\mu$ in a closed interval $I_0$ about one, small enough that $2|\mu-1|\le c_*/4$ throughout $I_0$. Then, $|c_e-2|=2|\mu-1|\le c_*/4$ and $|q_\alpha|\le2\mu\le L/8$, so
Theorem~\ref{reg:main} and the estimates of Section~\ref{a:R3} apply, also on a
neighborhood of $I_0$. Moreover, at $u=0$, every wall potential vanishes:
$V(2\mu)=0$ because $2\mu\ge\eps$, and $C_\alpha(q_\alpha)=0$ because
$q_\alpha\le2\mu<L/2$.

Finally, we use the same parameters $P_\mu$ on every other domain occurring in the
proof (regions with fixed sites, and tori), with $D_eu=u_j-u_i$ the
ordinary difference in local lattice coordinates; rotated differences are
handled later by interpolation. Where two lattice coordinate systems overlap, they differ by an element of $\cP$. Moreover, the parameters $P_\mu$ are invariant under $\cP$, because they describe a dilation, which is the same in every
direction: if $g\in\cP$, then $n_{gb}\cdot gD_eu=n_b\cdot D_eu$,
$\mu\,n_{gd}\cdot gb=\mu\,n_d\cdot b$, and the offset $\mu b$ becomes
$\mu\,gb$, consistently with $\zeta_e\mapsto g\zeta_e$. Hence, the energy does not
depend on which coordinate system is used to write each term. This invariance is also
what lets us compare a general domain with a torus square by square in
Section~\ref{s8:sec:proofflat}, whatever the local numbering.

\subsection{The main estimate}\label{s8:sec:statement}

The main result of this section says that the free energy of a domain without defects is the bulk free energy per site times the number of free sites, up to a correction proportional to the amount of boundary, and that two domains which agree on a large square have nearly the same fluctuations inside it.

\begin{proposition}\label{tra:flat}
Fix $j$ and $\mu\in I_0$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Thermodynamic limit.} The limit
$f_j(\mu)=\lim_{\ell\to\infty}\ell^{-2}F_{\ell,j}(\mu)$ exists. For each
individual parameter (one $c_e$, one $q_\alpha$ or one offset of one
$W_T$), the derivative of $F_{\ell,j}$ at $P_\mu$ with respect to that
parameter converges as $\ell\to\infty$. By translation invariance, the
limit for a parameter depends only on the parameter up to lattice
translations. We collect these limits in a translation-invariant vector
$\sigma^0=\sigma^0(\mu)$.
\item \emph{General domains.} Let $F(P_\mu)$ be the free energy
\eqref{eq:center} on a domain of the kind considered in
Section~\ref{geom:cover}, with $N_f$ free sites, $\mathfrak B_0$ as in Section~\ref{geom:cover}, and ordinary lattice differences. Then,
\begin{equation}\label{s8:eq:flat-b}
 |F(P_\mu)-N_ff_j(\mu)|\le CL^2\mathfrak B_0,\qquad
 \|\nabla_{\rm n}F(P_\mu)-\sigma^0_{\rm n}\|^2\le C\eps^{-4}L^2\mathfrak B_0 .
\end{equation}
The gradient bound continues to hold when the gradient is augmented by the
derivatives, without normalization, with respect to rotating individual
increments $D_eu$ by an angle at fixed offsets.
\item \emph{Decoupling.} Suppose two such domains agree, in their
sites, increments, constraints and interactions, within distance $cR$ of
a square of side $R$ containing no fixed sites. Then, their centered laws
can be coupled so that $\E\|D(X-Y)\|^2\le CL^2$, where the norm runs over
the bonds in the concentric square of side $c'R$.
\end{enumerate}
\end{proposition} One point about part (b) should be noted. In the complete-torus case, we take $\Lambda/\ell\Lambda$ as in (a), and we use the vanishing of the angle derivatives by reflection only on these tori with constant orientations and in their limit, since a general period lattice need not have this symmetry: for basis vectors $b_1,b_2$ at $60^\circ$, for instance, reflection about $b_2$ sends $nb_1$ outside $\langle nb_1,2nb_2\rangle$.

Informally, part (b) says that the free energy is extensive with a boundary
correction: each free site contributes $f_j(\mu)$, up to an error
proportional to the amount of boundary measured by $\mathfrak B_0$. Here, the factor $L^2=(\log\log z)^{1/20}$ grows only very slowly. Similarly, the gradient bound says that the ``forces'' $\partial F/\partial c_e$, and the
other derivatives, agree with their bulk values $\sigma^0$ except near the
boundary. On the torus, the angle derivatives vanish by reflection symmetry, since a reflection in the line of a bond reverses the sense of
rotation of that bond.

Finally, part (c) says that the gradient field inside a square hardly depends on
the configuration outside it: the \emph{total} squared difference over
the inner square is $O(L^2)$, independently of $R$. This is the expected
behavior of a two-dimensional elastic medium, whose Dirichlet energy is
invariant under scaling.

\subsection{Outline of the proof of Proposition~\ref{tra:flat}}
\label{s8:sec:plan}

The free energy of a large domain is not obviously a sum of local
contributions, since it is the logarithm of a single integral over all
displacements at once. The proof makes it local in three steps.

The first step is to interpolate to a Gaussian (Section~\ref{s8:sec:interp}). Specifically, we deform the energy by weakening it while adding a growing Gaussian
confinement of each disk, so that, at the end of the deformation, the
integral is an explicit Gaussian one. Along the way, the derivative of
the free energy is a sum over sites of single-site variances.
Integrating along the deformation therefore writes $F(P)$ as an explicit
term plus a sum over sites of local quantities. The required estimates along the interpolation are collected in Sections~\ref{s8:sec:along} and~\ref{s8:sec:avg}.

The second step couples two domains that agree on a square (Section~\ref{s8:sec:coupling}). Using the exchange across a strip of
Section~\ref{tra:sec}, we glue the inside of one sample to the outside of
another, on a decreasing sequence of nested squares. Moreover, the transport inequality converts the small entropy cost of each gluing back into a
coupling on a slightly smaller square, and the coupling error contracts
by a factor four at each step. The result is a coupling under which the two fields are close in the central square. In
Section~\ref{s8:sec:compare}, this is then turned into a comparison of site variances,
and, at $m=0$, of derivatives.

The last step is bookkeeping (Section~\ref{s8:sec:proofflat}). Covering a general
domain by squares at all dyadic scales and comparing each square with a
large torus gives (b), with one $O(L^2)$ error per square. Similarly, comparing tori of two different sizes gives (a), and the coupling of the second step at $m=0$ is (c).

\subsection{Interpolation to a Gaussian}\label{s8:sec:interp}

We begin with the interpolation to a Gaussian. To this end, fix a domain, take the parameters $P=P_\mu$, and write $x$ for the
displacements of the free sites. For $0\le m\le1$, put $a_m=\sqrt{1-m^2}$ and
\begin{equation}\label{s8:eq:Hm}
 H^{(m)}(x)=H_P(a_mx)+\tfrac12m^2\|x\|^2,\qquad
 F^{(m)}=\min_h\log\int e^{h\cdot x-H^{(m)}(x)}\,dx .
\end{equation}
Write $\E_m$ for expectation under the corresponding centered law. With fixed sites, the integral is over the free sites, as before. On a complete
torus and $m>0$, we drop the constraint $\sum_ix_i=0$ and integrate over
all of $(\R^2)^N$: the mass term makes the integral finite, and the
average displacement becomes an independent Gaussian
variable. In particular, at $m=0$, we recover $F^{(0)}=F(P)$.

\begin{lemma}\label{s8:lem:interp}
\begin{enumerate}[label=(\roman*)]
\item $F^{(1)}=N_f\log(2\pi)-H_P(0)$, where $H_P(0)$ is the sum of the
interactions $W_T$ in the undisplaced lattice.
\item For $0<m<1$,
\begin{equation}\label{s8:eq:dFdm}
 \frac{d}{dm}F^{(m)}=\frac m{a_m^2}\sum_{i\ \rm free}\big(2-\E_m|x_i|^2\big).
\end{equation}
\item If the domain has fixed sites, then
\begin{equation}\label{s8:eq:Fint}
 F(P)=N_f\log(2\pi)-H_P(0)
 -\int_0^1\frac m{a_m^2}\sum_{i\ \rm free}\big(2-\E_m|x_i|^2\big)\,dm .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) At $m=1$, we have $a_m=0$, so the energy is the constant $H_P(0)$ plus
$\|x\|^2/2$; the wall potentials vanish at $u=0$, as noted in
Section~\ref{s8:sec:setup}. Moreover, the centering field is zero, and each free site contributes $\int_{\R^2}e^{-|x|^2/2}dx=2\pi$.

(ii) We substitute $u=a_mx$, so that $dx=a_m^{-2N_f}du$ and
\[
 F^{(m)}=-2N_f\log a_m+\min_{h'}\log\int
 e^{h'\cdot u-H_P(u)-\frac{m^2}{2a_m^2}\|u\|^2}\,du ,
\]
with $h'=h/a_m$. We then differentiate in $m$. Since the centering field is unique
and depends smoothly on $m$, the derivative of the minimum equals the
partial derivative at the minimizer, so the centering field does not
contribute. Using $da_m/dm=-m/a_m$ and
$\frac d{dm}\frac{m^2}{2a_m^2}=\frac m{a_m^4}$,
\[
 \frac d{dm}F^{(m)}=\frac{2N_fm}{a_m^2}-\frac m{a_m^4}\,\E_m\|u\|^2
 =\frac m{a_m^2}\Big(2N_f-\E_m\|x\|^2\Big).
\]

(iii) First, $m\mapsto F^{(m)}$ is continuous on $[0,1]$. At $m=0$, this
holds because the domain of integration is bounded: every free site is
joined to a fixed site by a path along which the increments are at most
$CL$. At $m=1$, it follows from dominated convergence, once we have an integrable majorant. On the fixed finite domain, \eqref{eq:small} gives $\sum_T|W_T|\le C\omega N$, including the terms on fixed sites. By Lemma~\ref{s8:lem:along}(iii) below,
\[
 |h_*\cdot x|\le Ca_m\sqrt{N_f}\,\|x\|\le\|x\|
\]
for $m$ sufficiently close to one. Since the wall potentials are nonnegative, $\exp(C\omega N+\|x\|-\|x\|^2/4)$ is therefore an integrable majorant of the integrand. Moreover, $h_*\to0$ and $H_P(a_mx)\to H_P(0)$ pointwise, which gives the continuity at one. Next, near $m=1$, Lemma~\ref{s8:lem:along}(iii) gives
$|2-\E_m|x_i|^2|\le Ca_m$, so \eqref{s8:eq:dFdm} is $O(N_f/a_m)$, which is
integrable since $\int_0^1dm/\sqrt{1-m^2}<\infty$. Finally, near $m=0$, the variances are bounded by the last part of Lemma~\ref{s8:lem:avg}.
It remains to integrate \eqref{s8:eq:dFdm} from $0$ to $1$ and use (i).
\end{proof}

Apart from the explicit term $H_P(0)$, the right side of \eqref{s8:eq:Fint}
is a sum over sites of local quantities. Moreover, two domains that look alike near a site have nearly equal variances there, so
their free energies differ only through the sites near which they differ.
On a complete torus, however, the variances blow up as $m\to0$, because of the
translation mode; this is dealt with in Section~\ref{s8:sec:proofflat}.

\subsection{Estimates along the interpolation}\label{s8:sec:along}

The interpolation passes from the hard-core regime ($m=0$) to an almost
Gaussian one ($m$ near $1$). Accordingly, different tools apply at the two ends, and the two ranges overlap.

\begin{lemma}\label{s8:lem:along}
Let $m_\star=\sqrt3/2$. There is a fixed $a_\star\in(0,1/2]$ such that the
following hold for the centered law of \eqref{s8:eq:Hm}, uniformly in the
domain.
\begin{enumerate}[label=(\roman*)]
\item \emph{(Away from the Gaussian end.)} If $a_m\ge a_\star$, the
Poincar\'e constant is at most $C$ and the quadratic transport constant
at most $CL$ in the metric $\|Dx\|^2+m^2\|x\|^2$, the small-margin bounds of Theorem~\ref{reg:main} hold, and $\sup_i|(h_*)_i|\le C$.
\item \emph{(Near-Gaussian regime.)} If $m\ge m_\star$, the Hessian
of $H^{(m)}$ is at least $\frac12\id$. Consequently, under every field, the Poincar\'e and transport constants are bounded in the Euclidean metric $\|x\|^2$, which is comparable to $\|Dx\|^2+m^2\|x\|^2$ in this range, and linear functions have Gaussian tails about their means. For the centered law, moreover, the probability that $k$ bonds with pairwise disjoint endpoints all have lower margins at most one is at most $e^{-ck/a_m^2}$, and each lower margin is below $r$ with probability at most $r$; upper margins are small with even smaller probability, by the Gaussian tails. (These absolute bounds on the margins do not hold under every field: a linear field can push a single gap arbitrarily close to zero.)
\item \emph{(Gaussian end.)} If $m\ge m_\star$, then
$|(h_*)_i|\le Ca_m$ and $|\E_m|x_i|^2-2|\le Ca_m$ for every site $i$.
\end{enumerate}
Since $\sqrt{1-a_\star^2}\ge m_\star$, the ranges in (i) and (ii) cover
$[0,1)$. In particular, for every $m\in[0,1)$, the centered law has
Poincar\'e constant $C$ and transport constant $CL$ in the metric
$\|Dx\|^2+m^2\|x\|^2$, and its centering field satisfies $\sup_i|(h_*)_i|\le C$.
\end{lemma}

\begin{proof}
(i) In the variable $u=a_mx$ the energy is $H_P(u)+u^*Au/2$ with
$A=(m^2/a_m^2)\id$, a quadratic term of norm at most $a_\star^{-2}$. Hence,
Theorem~\ref{reg:main} applies, in the metric
$|Ju|^2=|Bu|^2+|A^{1/2}u|^2=a_m^2|Bx|^2+m^2|x|^2$. Since
$a_\star\le a_m\le1$ and $|Bx|\le|Dx|\le C|Bx|$ (Lemma~\ref{str:korn}),
this metric is comparable to $\|Dx\|^2+m^2\|x\|^2$. Moreover, the proof of Theorem~\ref{reg:main} also bounds the centering field. On a complete torus with
$m>0$, the average $\bar x$ and the zero-mean part $x-\bar x$ are
independent, since $H_P$ depends only on differences and the mass term
splits as $m^2N|\bar x|^2+m^2\|x-\bar x\|^2$. Theorem~\ref{reg:main} then applies to the zero-mean part. The average, on the other hand, is Gaussian with covariance
$(m^2N)^{-1}\id$, which satisfies both inequalities with bounded
constants in the metric $m^2N|\bar x|^2$. Finally, the Poincar\'e inequality tensorizes, and the transport inequality for the product follows from the
chain rule for relative entropy, by coupling the averages first and the
conditional laws second.

(ii) The Hessian of $H^{(m)}$ is $a_m^2\nabla^2H_P(a_mx)+m^2\id$. The wall potentials are convex, because $\phi$ is log-concave (\cite{Prekopa}, as
in the proof of Theorem~\ref{reg:main}), and the Hessian of $\sum W_T$ is
bounded by $C\omega$ by \eqref{eq:small}. Hence, the Hessian is at least
$(m^2-Ca_m^2\omega)\id\ge(\frac34-C\omega)\id\ge\frac12\id$. Moreover, the domain where the energy is finite is convex, since it is cut out by affine
inequalities in $x$. The Brascamp--Lieb inequality \cite{BL} then gives
$\Var f\le2\E|\nabla f|^2$, and displacement convexity \cite{McCann} gives
$W_2^2(\nu,\mu)\le4\cD(\nu\mid\mu)$. Since a field is linear and does not change the Hessian, both bounds hold under every field. In this range
$\frac34\|x\|^2\le\|Dx\|^2+m^2\|x\|^2\le C\|x\|^2$. For linear $f$, the
second derivative in $\lambda$ of $\log\E e^{\lambda f}$ is a variance under the law reweighted by $e^{\lambda f}$, hence at most $2|\nabla f|^2$; so
$\log\E e^{\lambda(f-\E f)}\le\lambda^2|\nabla f|^2$, which gives Gaussian
tails.

For the margins, we use the centered law. Recall that the lower margin of $e$ is
$s_e=c_e+a_m\,n_b\cdot D_ex$, with mean $c_e=2\mu\ge3/2$ since the law is
centered. If $k$ bonds with pairwise disjoint endpoints all have
$s_e\le1$, the linear function $g=\sum_e(s_e-c_e)$ is at most $-k/2$,
while $|\nabla g|^2\le2ka_m^2$, with equality unless an endpoint is fixed. Then, the Gaussian tail gives probability at most
$e^{-k/(32a_m^2)}$. Upper margins, and mixtures of upper and lower margins, are handled in the same way, with signed sums.
Finally, $s_e>0$ almost surely, and its law is log-concave by
\cite{Prekopa}, so its survival function $S(r)=\P(s_e\ge r)$ is
log-concave with $S(0)=1$. Hence, $S(kr)\le S(r)^k$ and
\[
 1\le c_e=\E s_e=\int_0^\infty S\le\sum_{k\ge0}rS(kr)\le\frac r{1-S(r)},
\]
that is, $\P(s_e<r)\le r$.

(iii) If $a_m\ge a_\star$, part (i) gives $\sup_i|(h_*)_i|\le C$, and the variances
are at most $4$ by part (ii); so both bounds hold with the constant
$C/a_\star$. Now, let $a_m<a_\star$, and let $\chi$ be a smooth function of the positions of site $i$ and its neighbors, equal to one when all of
them satisfy $|x_k|\le c/a_m$, equal to zero when one of them has
$|x_k|\ge2c/a_m$, and with $|\nabla\chi|\le Ca_m$. On the support of
$\chi$, the actual increments $a_mD_ex$ at $i$ are at most $4c$, so the
incident lower margins exceed $2\mu-4c>\eps$ and the upper arguments stay
below $L/2$: the incident wall potentials vanish identically
there. Hence, on the support of $\chi$,
$\partial_{x_i}H^{(m)}=m^2x_i+O(a_m\omega)$. For a smooth $g$ that depends on the positions of $i$ and its neighbors and vanishes off the support of
$\chi$, integration by parts in $x_i$ gives
\[
 \E_m[\partial_{x_{i,k}}g]=\E_m\big[g\,(\partial_{x_{i,k}}H^{(m)}-(h_*)_{i,k})\big];
\]
there are no boundary terms, because the constraints that vary with $x_i$
are those of the incident bonds, which are inactive on the support of
$g$. By the Gaussian tails, the event that some $|x_k|\ge c/a_m$ has
probability $O(e^{-c'/a_m^2})$, which is at most $1/2$ once $a_\star$ is
small; so $\E_m\chi\ge1/2$.

First, take $g=\chi$. Then, the left side is $O(e^{-c'/a_m^2})$, since $\nabla\chi$
lives on that event. Also, $\E_m[\chi x_{i,k}]=-\E_m[(1-\chi)x_{i,k}]$ is
$O(e^{-c'/a_m^2})$, because the law is centered. This leaves
$|(h_*)_{i,k}|\le C(a_m\omega+e^{-c'/a_m^2})\le Ca_m$. Next, take
$g=\chi x_{i,k}$. This time, the left side is $\E_m\chi+O(e^{-c'/a_m^2})=1+O(e^{-c'/a_m^2})$, and the right side is
$m^2\E_m[x_{i,k}^2]+O(a_m)$. Since $m^2=1-a_m^2$, we get
$\E_m x_{i,k}^2=1+O(a_m)$, and summing over $k=1,2$ gives the claim.
\end{proof}

\subsection{Variance of block averages}\label{s8:sec:avg}

The comparison argument needs bounds on averages of the displacement over
blocks. In two dimensions, such averages fluctuate on a logarithmic scale,
and a mass $m$ cuts the logarithm off at length $1/m$.

\begin{lemma}\label{s8:lem:avg}
Let $n$ be the diameter of the domain and $1/n\le m<1$. Let $B$ be a set
of at least $h^2$ sites contained in a square of side at most $Ch$, with
$h\ge1$, and let $x_B$ be the average of the physical displacements over
$B$. Then,
\begin{equation}\label{s8:eq:avg}
 \E_m|x_B|^2\le C\big(1+\log^+(1/(mh))\big).
\end{equation}
If the domain has fixed sites, then $\E_m|x_i|^2\le C(1+\log n)$ for every
site $i$ and every $m\in[0,1)$.
\end{lemma}

\begin{proof}
The law is centered, so $\E_m|x_B|^2$ is a variance. By the Poincar\'e
inequality of Lemma~\ref{s8:lem:along}, the variance of a linear function
$\ell$ is at most $C\|\ell\|_*^2$, where
$\|\ell\|_*=\sup\{\ell(v):\|Dv\|^2+m^2\|v\|^2\le1\}$ is its dual norm. Thus,
it suffices to bound $\ell(v)=e\cdot v_B$ for a unit vector $e$.

If $mh\ge1$, we use the mass alone:
$|\ell(v)|\le|B|^{-1/2}\|v\|\le(mh)^{-1}\,m\|v\|\le1$.

If $mh<1$, let $K_m$ be a square of side about $1/m$ containing $B$. Because
$m\ge1/n$, on a torus this square covers the period with bounded
multiplicity. Here, displacements are written in local coordinates that may differ by elements of $\cP$, so we work with the scalar function $w=|v|$,
which is coordinate free and satisfies $\big||v_k|-|v_l|\big|\le|D_{kl}v|$.
We interpolate $w$ affinely on the physical triangles and extend it by zero elsewhere; this is continuous, since the endpoints of every exposed edge are fixed. We integrate along rays in the physical square $K_m$ as in \eqref{s6:kernelbound}, counting all edges of triangles meeting $K_m$, including the triangles cut by its boundary. The angles are bounded away from zero, the side lengths are bounded above and below, and $|w_i-w_j|\le|D_{ij}v|$, so \[ |w_k-\bar w_{K_m}|\le C\sum_e\frac{|D_ev|}{1+\dist(k,e)}\qquad(k\in K_m). \] Only a bounded enlargement of $K_m$ occurs in the sum, with bounded multiplicity on the torus.
Averaging over $k\in B$ and using $|e\cdot v_B|\le w_B$, we obtain
\[
 |\ell(v)|\le|\bar w_{K_m}|+C\sum_e\kappa_B(e)\,|D_ev|,\qquad
 \kappa_B(e)=\frac1{|B|}\sum_{k\in B}\frac1{1+\dist(k,e)} .
\]
First, $|\bar w_{K_m}|\le C|K_m|^{-1/2}\|v\|\le Cm\|v\|$, since
$|K_m|\asymp m^{-2}$. Second,
bonds within distance $h$ of $B$ have $\kappa_B(e)\le C/h$, and there are
$O(h^2)$ of them; bonds at distance between $r$ and $2r$, for dyadic $r$
from $h$ to $C/m$, have $\kappa_B(e)\le C/r$, and there are $O(r^2)$ of
them. Hence, $\sum_e\kappa_B(e)^2\le C(1+\log(1/(mh)))$, and Cauchy--Schwarz
gives $\|\ell\|_*^2\le C(1+\log(1/(mh)))$.

Finally, for the last statement, every site $i$ is within distance $n$ of a fixed
site $f$, where $w_f=0$. Using the kernel estimate, with the same convention, at $i$ and at $f$ in a square of side $Cn$,
$|w_i|\le C\sum_e|D_ev|\big((1+\dist(i,e))^{-1}+(1+\dist(f,e))^{-1}\big)$,
and the squared $\ell^2$ norm of this kernel is $O(1+\log n)$.
\end{proof}

\subsection{Coupling two domains that agree on a square}
\label{s8:sec:coupling}
We now come to the second step of the outline: two domains that agree on a square are coupled so that their displacement fields are close in the middle of the square. To compare two domains, let $X$ and $Y$ have the centered laws of \eqref{s8:eq:Hm}, at the same
$m$ and the same parameters $P_\mu$, on two domains that agree within
distance $cR$ of a square $K$ of side $R$. Here ``agree'' means that the
two domains have the same sites, lattice coordinates, constraints and
interactions of range at most $cR$ there, and that this neighborhood
contains no fixed sites. Next, let $n$ be the smaller of the two diameters, and
put
\[
 \mathfrak D_m=1+\log L+\log^+\!\big(1/(mR)\big)\quad(m>0),\qquad
 \mathfrak D_0=1+\log L .
\]
Let $K'$ be the concentric square of side $c'R$, and, for a field $w$, write
$\|Dw\|_{K'}^2$ and $\|w\|_{K'}^2$ for the sums over the bonds and sites
of $K'$.

\begin{lemma}\label{s8:lem:coupling}
Suppose $R\ge L$, and either $m=0$ or $\max(1/n,R^{-2})\le m<1$. Then, there
is a coupling of $X$ and $Y$ such that $w=X-Y$ satisfies
\begin{equation}\label{tra:decay}
 \E\big(\|Dw\|_{K'}^2+m^2\|w\|_{K'}^2\big)
 \le CL\,\mathfrak D_m\min\big(1,(N_0/(mR))^{12}\big),
\end{equation}
where the minimum is read as $1$ when $m=0$, and $N_0=\lceil L^{.65}\rceil$.
If $R<L$, independent samples give $\E\|Dw\|_{K'}^2\le CR^2$.
\end{lemma}

Note that the right side of \eqref{tra:decay} does not grow with $R$. Moreover, with a mass, it decays polynomially once $R$ exceeds the correlation length $1/m$ by
the factor $N_0$. For orientation, the proof is pictured in Figure~\ref{s8:fig}.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(140,80)
\put(0,76){\makebox(0,0)[l]{\small (a)}}
\put(6,60){\vector(1,0){124}}
\put(6,58.5){\line(0,1){3}}\put(6,56){\makebox(0,0)[t]{\scriptsize center}}
\put(16,58.5){\line(0,1){3}}\put(16,56){\makebox(0,0)[t]{\scriptsize $\partial K'$}}
\put(40,58.5){\line(0,1){3}}\put(40,56){\makebox(0,0)[t]{\scriptsize $\partial Q_0$}}
\put(56,58.5){\line(0,1){3}}\put(56,56){\makebox(0,0)[t]{\scriptsize $\partial Q_1$}}
\put(66,58.5){\line(0,1){3}}\put(66,56){\makebox(0,0)[t]{\scriptsize $\partial Q_2$}}
\put(74,58.5){\line(0,1){3}}\put(74,56){\makebox(0,0)[t]{\scriptsize $\partial Q_3$}}
\put(81,56){\makebox(0,0)[t]{\scriptsize $\cdots$}}
\put(88,58.5){\line(0,1){3}}\put(88,56){\makebox(0,0)[t]{\scriptsize $\partial Q_J$}}
\put(96,58.5){\line(0,1){3}}\put(108,58.5){\line(0,1){3}}
\put(96,62){\line(1,0){12}}\put(102,63.5){\makebox(0,0)[b]{\scriptsize band $\mathcal N$}}
\put(120,58.5){\line(0,1){3}}\put(120,56){\makebox(0,0)[t]{\scriptsize $\partial K$}}
\put(40,66){\line(1,0){48}}\put(40,65){\line(0,1){1}}\put(88,65){\line(0,1){1}}
\put(64,67.5){\makebox(0,0)[b]{\scriptsize strips $Q_l\setminus Q_{l-1}$ of width $4s_l$, \ $s_l=cR/(1+l)^2$}}
\put(88,50){\vector(-1,0){48}}
\put(64,48){\makebox(0,0)[t]{\scriptsize exchanges at $l=J,J-1,\dots,1$; the coupling error shrinks by a factor $4$ each time}}
\put(0,42){\makebox(0,0)[l]{\small (b)}}
\put(6,6){\vector(1,0){124}}
\put(6,6){\vector(0,1){30}}
\put(8,35){\makebox(0,0)[l]{\scriptsize $\lambda$}}
\put(4,26){\makebox(0,0)[r]{\scriptsize $1$}}
\put(4,6){\makebox(0,0)[r]{\scriptsize $0$}}
\put(6,26){\line(1,0){34}}
\qbezier(40,26)(55,26)(60,16)
\qbezier(60,16)(65,6)(80,6)
\put(80,6){\line(1,0){44}}
\multiput(40,6)(0,2){12}{\line(0,1){1}}
\multiput(80,6)(0,2){12}{\line(0,1){1}}
\put(40,3){\makebox(0,0)[t]{\scriptsize $\partial Q_{l-1}$}}
\put(80,3){\makebox(0,0)[t]{\scriptsize $\partial Q_l$}}
\multiput(44,5)(4,0){9}{\line(0,1){2}}
\put(23,29){\makebox(0,0)[b]{\scriptsize $X'=\tilde Y$,\ \ $Y'=\tilde X$}}
\put(60,29){\makebox(0,0)[b]{\scriptsize $X'=\tilde X+\lambda(\tilde Y-\tilde X)$}}
\put(102,9){\makebox(0,0)[b]{\scriptsize $X'=\tilde X$,\ \ $Y'=\tilde Y$}}
\put(62,18){\makebox(0,0)[l]{\scriptsize $\lambda_i$}}
\end{picture}
\caption{(a)~The squares used in the proof of Lemma~\ref{s8:lem:coupling},
along a ray from their common center (not to scale). The strips
$Q_l\setminus Q_{l-1}$ get thinner outward. (b)~One exchange: inside
$Q_{l-1}$ the two samples are swapped, outside $Q_l$ they are kept, and
across the strip the fraction $\lambda_i$ falls from one to zero. The
ticks under the strip mark its blocks, of side $h=s_l/N_0$. The formula
in the strip omits the small mean correction of Section~\ref{strip}.}
\label{s8:fig}
\end{figure}

\begin{proof}
The last statement holds because each increment has bounded second
moment and $K'$ has $O(R^2)$ bonds. Now, let $R\ge L$.

We begin with the geometry. We use the nested squares of Section~\ref{a:X2} at length $R/2$, with a single shift and without the inner
boundaries. Thus,
$Q_0\subset Q_1\subset\dots\subset Q_J$ are concentric squares; $Q_l$ is
obtained from $Q_{l-1}$ by adding a strip of width $4s_l$, where
$s_l=cR/(1+l)^2$; and $J=13\lceil\log_2R\rceil$. For small $c$, all of them lie in $K$, and $Q_0\supset K'$. Each strip is divided into blocks of side
about $h=s_l/N_0$. Next, for each $l$, let
\[
 A_l=\min\E\big(\|Dw\|_{Q_l}^2+m^2\|w\|_{Q_l}^2\big),
\]
the minimum over couplings of the two laws, conditioned as described below. The
aim is to show $A_{l-1}\le A_l/4+(\text{small})$, and to iterate from
$l=J$ down to $l=1$.

At zero mass, the two fields must first be aligned. Indeed, at $m=0$, the two fields may differ by a large common displacement, because in two dimensions the
displacements fluctuate on a logarithmic scale. We remove it as follows. Let $\mathcal N$ be a band of width $cR$ inside $K$ and outside $Q_J$. On
a complete torus, we first replace the constraint $\sum_ix_i=0$ by the
Gaussian penalty of Section~\ref{a:X1} on the average over $\mathcal N$. This
does not change the law of the increments, and, unlike the global
constraint, it is not affected when the configuration inside $Q_J$ is
changed. Before each exchange, we subtract from each site of $Q_l$
the average displacement of the same configuration over $\mathcal N$;
after the exchange, we add back the average over $\mathcal N$ of the
configuration whose exterior is kept. Thus, the interiors are exchanged
after a common translation that matches the band averages. Since the sites of $\mathcal N$ do not move, these maps are linear with determinant
one, and they change no increment
inside $Q_l$. After the subtraction, the displacements in $Q_J$ are small:
by the kernel estimate of Section~\ref{geom:kernel} on a square of side $CR$, as
in the proof of Lemma~\ref{lem:R1}, the average over a block of side $h$
in $Q_J$ differs from the band average by a variable of variance
$O(1+\log(R/h))$. For $m>0$, by contrast, no alignment is needed, because the mass
controls the averages (Lemma~\ref{s8:lem:avg}).

Next, we condition both laws on the events that the exchange requires. Recall that the exchange of Section~\ref{strip} requires the path bound \eqref{tra:path} for $Y$, the site bound $|x_i|\le CR^{.04}$ on $Q_J$, and crossing margins at least $cR^{-p}$ for both laws. We check that each of these events fails with probability $O(R^{-600})$. For the site bound, the moments of order $2k$ of the site displacements are at most $C_k(1+\log R)^k$: the second moments by Lemma~\ref{s8:lem:avg} with $h=1$ (since $m\ge R^{-2}$), or by the alignment when $m=0$, and the higher ones by the Poincar\'e inequality applied to successive powers; taking $k$ large and summing over the $O(R^2)$ sites gives $O(R^{-600})$. For the crossing margins, a lower margin below $cR^{-p}$ has probability $O(R^{-p/2})$ by the small-margin bounds of Lemma~\ref{s8:lem:along}, and $p>2000$. For an upper margin $b_\alpha=L-q_\alpha-\ell_\alpha(a_mD_ex)$, we need a bound that improves as the threshold decreases, since otherwise it would not survive the union bound, and we distinguish the two regimes of Lemma~\ref{s8:lem:along}. If $a_m\ge a_\star$, part~(i) of that lemma and Theorem~\ref{reg:main}(b) give
\[
 \P(b_\alpha\le u)\le C\exp(-cL/u),\qquad 0<u<L .
\]
If $a_m<a_\star$, part~(ii) gives log-concavity instead. In this case, $b_\alpha>0$ almost surely and $\E b_\alpha=L-q_\alpha\ge3L/4$, so the survival-function argument given for the lower margins in the proof of Lemma~\ref{s8:lem:along}(ii) yields
\[
 \P(b_\alpha\le u)\le u/(L-q_\alpha).
\]
At $u=cR^{-p}$, both bounds suffice for the same union bound as for the lower margins. Note that we test the crossing margins on the actual configuration, before the alignment.

The path bound is proved in Section~\ref{strip} from simultaneous small-margin bounds. Away from the Gaussian end, these are provided by Lemma~\ref{s8:lem:along}(i). In the near-Gaussian range, however, Lemma~\ref{s8:lem:along}(ii) does not give exactly the simultaneous bound of Theorem~\ref{reg:main}, and the path bound needs an exponential rate large enough to beat the number of paths, matchings and wall choices, so we argue directly. Let $C_1$ be such that the number of choices of paths of length between $n$ and $2n$ from $b$ specified separated starts, with their matchings and wall choices, is at most $C_1^{nb}$; here, the separation of the starts is measured in bond steps (equivalently, $5n$ is replaced by $10n$ in physical units). In the range $a_m<a_\star$, we take $r=(2/A)^{1/2}<1/4$; then each specified lower margin at most $r$, or upper margin divided by $L$ at most $r$, forces a deviation of at least $1/2$ in the appropriate direction. For $k$ matched bonds, the sum of these signed centered variables has squared gradient at most $2ka_m^2$, so, by the Gaussian tail in Lemma~\ref{s8:lem:along}(ii), the probability is at most $\exp(-k/(32a_m^2))$. Since $k\ge nb/4$, this beats the count once $a_\star$ is chosen with $1/(128a_\star^2)>\log C_1+1$ (decreasing it further for part~(iii) of that lemma if necessary). For $a_m\ge a_\star$, we apply part~(i), with the now fixed bound $a_\star^{-2}$ on the quadratic term, and then choose $A$ large. Finally, we check the two conditions for the mean correction. We fix a small $t>0$. With probability at least $1/2$, all lower margins incident to $i$ exceed $t$ and all upper margins there exceed $tL$. Indeed, the degree is bounded, and the individual failure probabilities are small. For $a_m\ge a_\star$, the small-margin bounds of Theorem~\ref{reg:main}(b), which hold by Lemma~\ref{s8:lem:along}(i), bound them by $C\sqrt t$ and $Ce^{-c/t}$, respectively; for $a_m<a_\star$, Lemma~\ref{s8:lem:along}(ii) and the preceding upper-margin estimate bound them by $t$ and $4t/3$. Thus, $f_i\ge t^2$ on this event, by the definition of $f_i$ as a minimum of the lengths $\rho_e$. Conditioning on an event of probability $1-O(R^{-600})$ leaves its probability at least $1/3$ for large $R$, which gives $\E f_i\ge t^2/3$. Moreover, integrating the path tail gives $\E k_i^2\le C$, and this bound survives the conditioning, since the conditioning event has probability at least $1/2$.

We write $\tilde X,\tilde Y$ for the conditioned laws. Then, $\cD(\tilde X\mid X)=-\log\P(\text{event})=O(R^{-600})$, and similarly for $Y$; by Cauchy--Schwarz and the bounded site moments, the means of $\tilde X$ and $\tilde Y$ are $O(R^{-290})$. At $m=0$, this applies to the aligned fields, from which the band average has been subtracted and which have bounded site moments in the square; no volume-uniform bound on the absolute means of the unaligned fields is available, but none is needed. Moreover, conditioning on an event of probability at least $1/2$ at most doubles second moments, so the moment bounds also hold for $\tilde X,\tilde Y$.

We now perform one exchange. To this end, we fix $1\le l\le J$ and apply the construction of Section~\ref{strip} to the strip $Q_l\setminus Q_{l-1}$. That is, we couple the two conditioned fields on the strip $Q_l\setminus Q_{l-1}$ so as to minimize the weighted Dirichlet cost in the norm $K$ of Section~\ref{strip}, complete the fields by conditionally independent sampling of the two complements given their respective strip values, and put
\[
 X'=X+Z,\qquad Y'=Y-Z,\qquad Z_i=\lambda_i(Y_i-X_i)-\mathbf a_if_i . \] (The minimum over the larger square $Q_l$ that defines $A_l$ is only an upper bound for the strip cost: a coupling optimal on that larger square need not have the conditional independence used in the entropy identities of Section~\ref{strip}. At $m=0$, we use the aligned strip coordinates, keeping each average on the band as part of its own exterior; the subtraction on $Q_l$ and the restoration are triangular maps of determinant one.)
The fraction $\lambda_i$ is $1$ inside $Q_{l-1}$ and $0$ outside $Q_l$,
and it changes across the strip more slowly across bonds whose margins in
$Y$ are small, so that the constraints survive (Figure~\ref{s8:fig}(b)).
Here, the small deterministic correction $\mathbf a_if_i$ keeps the means
unchanged. (The strip energies and margins involve $a_mDx$, while the coupling norms use $Dx$.) Since $\lambda$ is $1$ inside $Q_{l-1}$ and $0$ outside $Q_l$, the field $X'$ equals $\tilde X$ outside $Q_l$ and
$\tilde Y$ inside $Q_{l-1}$, and $Y'$ equals $\tilde Y$ outside $Q_l$ and
$\tilde X$ inside $Q_{l-1}$. Each is admissible for its own domain,
because the two domains agree near the strip. By \eqref{tra:cost},
\begin{equation}\label{s8:eq:onestep}
 \Phi(\tilde X)+\Phi(\tilde Y)-\Phi(X')-\Phi(Y')
 \le C\big[(\omega+N_0^{-2})A_l+S_l+R^{-24}\big],
\end{equation}
where $S_l$ is the block-average term of \eqref{tra:cost}: the sum of
$s_l^{-2}|B|\E|x_B|^2$ over the blocks $B$ of the strip and over both
laws.

Roughly, the cost comes from the variation of $\lambda$, whose gradient is
about $1/s_l$, multiplying $w=Y-X$; so it is of order
$s_l^{-2}\sum_{\rm strip}|w_i|^2$. Within a block of side $h$, moreover, the Poincar\'e inequality bounds the fluctuation of $w$ about its block
average by $h^2$ times the Dirichlet energy of $w$ in the block; this
gives $(h/s_l)^2A_l=N_0^{-2}A_l$. Finally, the block averages give $S_l$, and the interactions $W_T$ give $\omega A_l$. This is why the block side is
$h=s_l/N_0$ with $N_0=\lceil L^{.65}\rceil$: below, the cost is multiplied by the transport constant $L$, and $LN_0^{-2}\le L^{-0.3}$ is
small.

When $mh\ge1$, that is, when $ms_l\ge N_0$, the mass part of $A_l$ already
controls the block averages, and $S_l=0$ by convention. Otherwise, the
strip contains $O((1+l)^2N_0^2)$ blocks, each with weight
$s_l^{-2}|B|\asymp N_0^{-2}$, and each block average has second moment at
most $C(1+\log^+(1/(mh)))$, by Lemma~\ref{s8:lem:avg}, or, when $m=0$, at most $C(1+\log(R/h))$ by the alignment. Since
$\log(1/(mh))\le\log^+(1/(mR))+\log(N_0(1+l)^2/c)$, both are at most
$C(1+l)\mathfrak D_m$. Hence,
\begin{equation}\label{s8:eq:Sl}
 S_l\le C(1+l)^C\,\mathfrak D_m\,\mathds{1}\{ms_l<N_0\}.
\end{equation}

The entropy cost of the exchange is then converted into a coupling. First, the mean correction gives $\E Z_i=\lambda_i^0\E w_i$ in the notation of Section~\ref{strip}, and $\E w_i=O(R^{-290})$ by the conditioning (at $m=0$, for the aligned fields), so the changes of the means on $Q_l$ are $O(R^{-290})$; on a torus, the Gaussian penalty on the band average is used before the common translation is removed.
Next, let $h_*^X$ be the centering field of the law of $X$; it is bounded by
Lemma~\ref{s8:lem:along}. Applying \eqref{s8:eq:gibbs} to $X'$ and to
$\tilde X$ and subtracting,
\[
 \cD(X'\mid X)=\big[\Phi(\tilde X)-\Phi(X')\big]+\cD(\tilde X\mid X)
 +h_*^X\cdot(\E\tilde X-\E X'),
\]
and similarly for $Y$. The quantity that enters here is the change of mean $\E\tilde X-\E X'$ on $Q_l$; at $m=0$, it is the same for the aligned and the unaligned fields, because adding back the retained band average shifts both means by the same amount, which cancels. Moreover, only the $O(R^2)$ sites of $Q_l$ contribute to the last term, so it is $O(R^{2-290})$. Adding these bounds, and using \eqref{s8:eq:onestep}, we obtain
\[
 \cD(X'\mid X)+\cD(Y'\mid Y)\le C\big[(\omega+N_0^{-2})A_l+S_l+R^{-24}\big] .
\]
The field $Y'$ coincides with $\tilde X$ on $Q_{l-1}$, up to
a common translation when $m=0$, which does not affect increments. By the
transport inequality for the law of $Y$ (Lemma~\ref{s8:lem:along}), $Y'$
can be coupled with $Y$ at cost at most $CL\,\cD(Y'\mid Y)$ in the metric
$\|Dx\|^2+m^2\|x\|^2$. Likewise, $Y$ can be coupled with $\tilde Y$ at cost
$CL\,\cD(\tilde Y\mid Y)=O(LR^{-600})$. Finally, gluing these couplings and restricting to $Q_{l-1}$ gives a coupling of $\tilde X$ and $\tilde Y$
there, so
\[
 A_{l-1}\le CL\big[(\omega+N_0^{-2})A_l+S_l+R^{-24}\big].
\]
Since $L(\omega+N_0^{-2})=o_z(1)$, for large $z$ this becomes
\begin{equation}\label{s8:eq:recursion}
 A_{l-1}\le\tfrac14A_l+CL\big(S_l+R^{-24}\big).
\end{equation}

It remains to iterate. To start, with the independent coupling and the site bound, $A_J\le CR^2\cdot R^{.08}\le CR^3$. Iterating
\eqref{s8:eq:recursion} from $l=J$ down to $l=1$,
\[
 A_0\le4^{-J}A_J+CL\sum_{l=1}^J4^{1-l}\big(S_l+R^{-24}\big).
\]
Since $4^{-J}\le CR^{-26}$, the first term is at most $CR^{-23}$. If
$ms_l<N_0$, then $(1+l)^2>cmR/N_0$, so
$\mathds{1}\{ms_l<N_0\}\le C(1+l)^{24}\min(1,(N_0/(mR))^{12})$. Hence, with \eqref{s8:eq:Sl}, the sum over $l$ is at most
$C\mathfrak D_m\min(1,(N_0/(mR))^{12})\sum_l4^{-l}(1+l)^{C+24}$, and the
last sum is bounded. Moreover, the remaining terms $CR^{-23}+CLR^{-24}$ are absorbed,
because the minimum is at least $R^{-12}$. Finally, we remove the
conditioning by gluing with the couplings of $\tilde X$ with $X$ and of
$\tilde Y$ with $Y$, which cost $O(LR^{-600})$. Since $Q_0\supset K'$, this
proves \eqref{tra:decay}.
\end{proof}

Incidentally, with a mass, the proof gives more than \eqref{tra:decay}: the block term
vanishes on the outer strips, those with $ms_l\ge N_0$, so only strips
with $l\gtrsim(mR/N_0)^{1/2}$ contribute, and they come with the factor
$4^{-l}$.

\subsection{Comparing variances and gradients}\label{s8:sec:compare}
The coupling is now used to compare the two quantities that enter the free energy: the site variances along the interpolation and the derivatives of the free energy. We keep the setting of Section~\ref{s8:sec:coupling}. On fields supported in $K'$, let $\mathbb H_m=D^*D+m^2\id$, where $D$ runs only over bonds with both
endpoints in $K'$, so that $\inner w{\mathbb H_mw}=\|Dw\|_{K'}^2+m^2\|w\|_{K'}^2$.
Moreover, we write $\|\cdot\|_{\rm HS}$ for the Hilbert--Schmidt norm. The variance
differences in part (a) are what enters the interpolation formula
\eqref{s8:eq:Fint}, with the weight $m/a_m^2$.

\begin{lemma}\label{s8:lem:compare}
\begin{enumerate}[label=(\alph*)]
\item \emph{Variances.} Let $R\ge L$, $\max(1/n,R^{-2})\le m<1$, and
let $B$ be a set of sites of $K'$. Then,
\begin{equation}\label{s8:eq:varpoint}
 m^2\Big|\sum_{i\in B}\big(\E_m|X_i|^2-\E_m|Y_i|^2\big)\Big|
 \le C\big(\sqrt{mR}+mR\big)\sqrt{L\mathfrak D_m}\,
 \min\big(1,(N_0/(mR))^6\big).
\end{equation}
For every $R\ge1$ and every set $B$ of sites of $K'$,
\begin{equation}\label{s8:eq:varint}
 \int_{1/n}^1\frac m{a_m^2}\,
 \Big|\sum_{i\in B}\big(\E_m|X_i|^2-\E_m|Y_i|^2\big)\Big|\,dm\le CL^2 .
\end{equation}
\item \emph{Gradients at $m=0$.} Take $c'$ sufficiently small compared with $c$ in Section~\ref{s8:sec:coupling}. We compare the normalized derivatives at $P_\mu$ for the bonds of $K'$ and the common interactions $W_T$ with $T\subset K'$, and we include the unnormalized angle derivatives of Proposition~\ref{tra:flat}(b) for the bonds in the concentric square of half the side of $K'$. For their joint difference $\Delta$, every coupling satisfies \[ \|\Delta\|^2\le C\eps^{-4}\E\|Dw\|_{K'}^2+C(1+R)^{-4} ; \] the last term may be omitted if the angle derivatives are excluded.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We begin with the covariance bound. For $v$ supported in $K'$, the Poincar\'e
inequality of Lemma~\ref{s8:lem:along} gives $\Var\inner vX\le C\|\inner
v\cdot\|_*^2$, with the dual norm taken in the metric $\|Dx\|^2+m^2\|x\|^2$
of the whole domain. Moreover, dropping the bonds and sites outside $K'$ only decreases this metric, so it only increases the dual norm; hence
$\Var\inner vX\le C\inner v{\mathbb H_m^{-1}v}$. Next, let $\Pi_0$ be the projection onto constant fields on $K'$. Since $\mathbb H_m$ commutes with $\Pi_0$,
this gives $\Pi_0^\perp\Cov(X)\Pi_0^\perp\le
C\Pi_0^\perp\mathbb H_m^{-1}\Pi_0^\perp$. Recall that, for positive semidefinite matrices $0\le A\le B$, one has $\|A\|_{\rm HS}\le\|B\|_{\rm HS}$. The eigenvalues of $D^*D$ on $K'$ are comparable, by comparison of quadratic
forms, to those of the Neumann Laplacian on a square of side $R$, which
are of order $|k|^2/R^2$ for $k\in\Z_{\ge0}^2$. Hence,
\[
 \|\Pi_0^\perp\mathbb H_m^{-1}\|_{\rm HS}^2\le
 C\sum_{k\ne0}\big(m^2+|k|^2/R^2\big)^{-2}\le\frac{CR^4}{1+m^2R^2}
 \le\frac{CR^2}{m^2}.
\]
For the constant fields,
$\|\Pi_0\Cov(X)\Pi_0\|_{\rm HS}\le C|K'|\,\E|X_{K'}|^2$. If $mR\le1$, this
is at most $CR^2(1+\log(1/(mR)))\le CR/m$ by \eqref{s8:eq:avg}. If $mR>1$,
the mass alone gives $\E|X_{K'}|^2\le C/(m^2|K'|)$, hence the bound
$C/m^2\le CR/m$. Since
$\Cov X\le2\Pi_0\Cov(X)\Pi_0+2\Pi_0^\perp\Cov(X)\Pi_0^\perp$, $\|\Cov X\|_{\rm HS}\le CR/m$, and likewise for $Y$.
Also, $\|\mathbb H_m^{-1}\|_{\rm HS}\le Cm^{-2}+CR/m$.

We first compare the variances. To this end, we take the coupling of Lemma~\ref{s8:lem:coupling} and put $w=X-Y$. Then,
\[
 \sum_{i\in B}\big(\E|X_i|^2-\E|Y_i|^2\big)=\E\inner w{\mathds{1}_B(X+Y)}
 \le\big(\E\inner w{\mathbb H_mw}\big)^{1/2}
 \big(\E|\mathbb H_m^{-1/2}\mathds{1}_B(X+Y)|^2\big)^{1/2}.
\]
The first factor is bounded by \eqref{tra:decay}. For the second factor, since both laws are centered,
\[
 \E|\mathbb H_m^{-1/2}\mathds{1}_B(X+Y)|^2=\tr\big(\mathbb H_m^{-1}\mathds{1}_B
 \Cov(X+Y)\mathds{1}_B\big)\le\|\mathbb H_m^{-1}\|_{\rm HS}\,
 2\big(\|\Cov X\|_{\rm HS}+\|\Cov Y\|_{\rm HS}\big),
\]
using $\Cov(X+Y)\le2\Cov X+2\Cov Y$. This is at most
$C(R/m)(m^{-2}+R/m)$. Multiplying by $m^2$, and using
$m^2\sqrt{(R/m)(m^{-2}+R/m)}=\sqrt{mR+m^2R^2}$, gives
\eqref{s8:eq:varpoint}.

Next, we integrate in $m$. We write $\Sigma_B(m)$ for the sum in
\eqref{s8:eq:varint}. If $R<L$, Lemmas~\ref{s8:lem:along}(iii)
and~\ref{s8:lem:avg} give $|\Sigma_B(m)|\le C|B|(1+\log(1/m))$ for $m\le m_\star$ and $|\Sigma_B(m)|\le C|B|a_m$ for $m\ge m_\star$ (each bound on its own interval); the integral is then $O(R^2)=O(L^2)$. Now, let $R\ge L$; we split the range of integration into three parts.

On $[1/n,R^{-2})$, if this interval is nonempty, we use the crude bound
$|\Sigma_B|\le CR^2(1+\log(1/m))$ from \eqref{s8:eq:avg} with $h=1$. The resulting integral is at most $CR^2\cdot R^{-4}\log R=O(1)$.

Next, on $[\max(1/n,R^{-2}),m_\star]$, we have $a_m\ge1/2$, so the weight
$m/a_m^2$ is at most $4m$. Using \eqref{s8:eq:varpoint} and substituting $\tau=mR$, we obtain
\begin{align*}
 &\int\frac{dm}{m}\,C(\sqrt{mR}+mR)\sqrt{L\mathfrak D_m}\,
 \min\big(1,(N_0/(mR))^6\big)\\
 &\qquad\le C\sqrt L\int_0^\infty\big(\tau^{-1/2}+1\big)\,
 \big(1+\log L+\log^+(1/\tau)\big)^{1/2}\min\big(1,(N_0/\tau)^6\big)\,d\tau .
\end{align*}
The parts $\tau\le1$, $1\le\tau\le N_0$ and $\tau\ge N_0$ contribute
$O(\sqrt{\log L})$, $O(N_0\sqrt{\log L})$ and $O(N_0\sqrt{\log L})$
respectively. In total, this part is $O(L^{1/2}N_0\sqrt{\log L})=O(L^{1.15}\sqrt{\log L})$.

Finally, on $[m_\star,1)$, the weight $m/a_m^2$ is not integrable, so we combine
two bounds. Here, $mR\ge m_\star L\ge N_0$ and $\mathfrak D_m=1+\log L$, so
\eqref{s8:eq:varpoint} gives
$|\Sigma_B|\le\Sigma^*:=CR^{-5}N_0^6\sqrt{L\log L}$. On the other hand,
Lemma~\ref{s8:lem:along}(iii) for both laws gives $|\Sigma_B|\le
Ca_mR^2$. Substituting $a=a_m$, so that $m\,dm/a_m^2=-da/a$, we obtain
\[
 \int_{m_\star}^1\frac m{a_m^2}\,|\Sigma_B|\,dm
 \le\int_0^{1/2}\min\big(\Sigma^*,CaR^2\big)\,\frac{da}a
 \le\Sigma^*\Big(1+\log^+\frac{CR^2}{\Sigma^*}\Big)\le C\Sigma^*\log R .
\]
Since $R^{-5}\log R$ decreases and $R\ge L$, this is at most
$CL^{-5}\log L\cdot L^{3.9}\sqrt{L\log L}=CL^{-0.6}(\log L)^{3/2}$, which is
$o(1)$. Adding the three parts then proves \eqref{s8:eq:varint}.

(b) By centering, the centering field does not contribute to the derivatives of $F$:
$\partial F/\partial\theta=-\E[\partial H_P/\partial\theta]$ for every
parameter $\theta$. For $\theta=c_e$, for instance, this is $\E[-V'(s_e)]$, where
$s_e=c_e+n_b\cdot D_eu$, and under the coupling
\[
 \big|\E[V'(s_e^X)]-\E[V'(s_e^Y)]\big|\le
 \E\Big[\sup_{\rm segment}|V''|\cdot|D_ew|\Big]\le
 C\eps^{-2}\big(\E|D_ew|^2\big)^{1/2},
\]
by Cauchy--Schwarz and the $L^4$ bound of Theorem~\ref{reg:main} on $V''$
between coupled arguments. Similarly, the derivatives in $q_\alpha$, even after multiplication by $L$, satisfy the better bound with $CLe^{-cL}\le
C\eps^{-2}$. For the wall part of the energy, the angle derivative is $V'(s_e)n_b\cdot(\ii D_eu)$ plus the upper-wall terms. We subtract the two products under the coupling; the fourth moments of $D_eX$ and of the wall derivatives along the segment give the same bound $C\eps^{-2}(\E|D_ew|^2)^{1/2}$ by Hölder's inequality. For offsets of $W_T$ with $T\subset K'$, normalization by $w_T^{-1/4}$ gives a bound of $Cw_T^{3/4}$ times the sum of the root mean square differences of its bond arguments. The squares of these bounds sum to $O(\omega\E\|Dw\|_{K'}^2)$ by \eqref{eq:small}.

Next, we treat the interactions. Each occurrence of $D_eu$ as an argument $r$ of $W_T$ contributes
\[
 -\E[\nabla_r W_T\cdot \ii D_eu]
\]
to the angle derivative of $F$. We choose $b>0$ so small that, if $e$ lies in the smaller square and $\operatorname{diam}T\le bR$, then $W_T$ is common to the two domains and $T\subset K'$. For such terms, we subtract the two products and use the bounds on the first two derivatives of $W_T$ together with $\E|D_eY|^2\le C$, from \eqref{reg:func} and \eqref{s7:coerc}; this bounds the difference by
\[
 Cw_T\left[(\E|D_ew|^2)^{1/2}
 +\sum_{f\in T}(\E|D_fw|^2)^{1/2}\right],
\]
where $f$ runs over the bond arguments, with multiplicities. If $n_{Te}$ counts the occurrences of $e$, then $\sqrt{w_T}\sum_f n_{Tf}\le C(1+\operatorname{diam}T)^2$, by summing \eqref{eq:small} over the sites of $T$, and therefore $\sum_T n_{Te}w_T\sum_f n_{Tf}\le C$, by \eqref{eq:small} with exponent two; the same estimate holds for the column sums, by symmetry. By Schur's test, the sum of the squares over $e$ is therefore at most $C\E\|Dw\|_{K'}^2$. Finally, for terms of diameter greater than $bR$, we use the bound $Cw_T$ per occurrence on each domain separately; by \eqref{eq:small}, these terms sum to $O((1+R)^{-3})$ per angle, and squaring and summing over the $O((1+R)^2)$ bonds gives the additional error claimed.
\end{proof}

\subsection{Proof of Proposition~\ref{tra:flat}}\label{s8:sec:proofflat}
We can now assemble the proof of Proposition~\ref{tra:flat}, beginning with the complete torus. On $\Lambda/\ell\Lambda$, with $N=\ell^2$ sites, the formula of
Lemma~\ref{s8:lem:interp}(iii) must be modified because of the translation
mode. For $m>0$, we decompose $x=\bar x+x'$, where $\bar x$ is the average.
The map $(\bar x,x')\mapsto\bar x+x'$ has Jacobian $N$, and
$\int e^{-m^2N|\bar x|^2/2}d\bar x=2\pi/(m^2N)$, so
\[
 F^{(m)}=\log(2\pi/m^2)+G(m),\qquad
 G(m)=\log\int_{\sum x'=0}e^{-H_P(a_mx')-m^2\|x'\|^2/2}\,dx',
\]
and $G(0)=F_{\ell,j}(\mu)$. To compare $G(1/n)$ with $G(0)$, we substitute $u=a_mx'$. On the one hand, $G(m)\le G(0)-2(N-1)\log a_m=G(0)+O(1)$ for
$m=1/n$ and $n\asymp\ell$. On the other hand, \eqref{s8:eq:gibbs} applied
to the law at $m=0$ gives
$G(m)\ge G(0)-\frac{m^2}{2a_m^2}\E_0\|u\|^2\ge G(0)-C\log(2n)$, because
$\E_0|u_i|^2\le C\log\ell$ by Lemma~\ref{lem:R1}. Hence, with $n=\ell$,
\begin{equation}\label{s8:eq:torusformula}
 F_{\ell,j}(\mu)=N\log(2\pi)-H_P(0)-\log(2\pi n^2)
 -\int_{1/n}^1\frac m{a_m^2}\sum_i\big(2-\E_m|x_i|^2\big)\,dm
 +O(\log(2n)) .
\end{equation}

Part (a) is proved in three steps. We first treat the variances. Fix $m\in(0,1)$. By translation invariance, every site of
$\Lambda/\ell\Lambda$ has the same variance $\varrho_\ell(m)=\E_m|x_i|^2$.
Two tori of periods $\ell<\ell'$ agree on a square of side $R\asymp\ell$.
Applying \eqref{s8:eq:varpoint} with $B=K'$, $|B|\asymp R^2$, and dividing
by $|B|$, gives $|\varrho_\ell(m)-\varrho_{\ell'}(m)|\to0$ as
$\ell\to\infty$. Therefore, $\varrho(m)=\lim_\ell\varrho_\ell(m)$ exists. Moreover,
$|2-\varrho_\ell(m)|$ is at most $C(1+|\log m|)$ for $m\ge1/\ell$, by
\eqref{s8:eq:avg} with $h=1$, and at most $Ca_m$ for $m\ge m_\star$, by
Lemma~\ref{s8:lem:along}(iii).

We can now identify the free energy. To this end, we divide \eqref{s8:eq:torusformula} by $N$. For $\ell$
larger than the interaction ranges, $\bar W(\mu)=H_P(0)/N$, the
interaction energy per site of the undisplaced crystal, does not depend on
$\ell$. Moreover, the error terms are $O(\log\ell)/\ell^2$. By dominated convergence, with the integrable majorant $C\frac m{a_m^2}(1+|\log m|)$ on $[0,m_\star]$ and $C\frac m{a_m^2}\,a_m$ on $[m_\star,1)$ (the bound $O(a_m)$ holds near $m=1$, the bound $O(1+|\log m|)$ near $m=0$),
\begin{equation}\label{s8:eq:fj}
 \lim_{\ell\to\infty}\frac{F_{\ell,j}(\mu)}{\ell^2}=f_j(\mu):=\log(2\pi)-\bar W(\mu)
 -\int_0^1\frac m{a_m^2}\big(2-\varrho(m)\big)\,dm .
\end{equation}

The derivatives are handled in the same way. At $m=0$, we compare two tori with
Lemma~\ref{s8:lem:compare}(b) and \eqref{tra:decay}, which give
$\|\Delta\|^2\le C\eps^{-4}L^2$ on a square containing $\asymp R^2$ bonds.
By translation invariance, each parameter has the same derivative as its
translates. Hence, the difference for one parameter is at most
$(C\eps^{-4}L^2/R^2)^{1/2}\to0$, and the derivatives converge.

For part (b) on a domain with fixed sites, we cover the free sites and their incident bonds by the squares of
Section~\ref{geom:cover}, and assign each free site, each bond and each
interaction $W_T$ (say by its first site) to one square; the square
assigned to site $i$ has side $r_K\asymp1+\eta d_i$, where $d_i$ is the
distance to the fixed sites. Recall that there are $O(N_r)$ squares of side about $r$
at each dyadic scale, hence $O(\mathfrak B_0)$ squares in all. We call a square $K$ \textbf{large} if $\eta d_i$ exceeds a large constant there. Then, the fixed enlargement $K^+$ of a large square contains no fixed sites, and, on
it, the domain agrees with a large complete torus: it has the same lattice
coordinates up to an element of $\cP$, the same constraints because
$P_\mu$ is $\cP$-invariant (Section~\ref{s8:sec:setup}), and the same
interactions up to range $cr_K$. Moreover, we choose the enlargement $K^+$ in Lemma~\ref{s7:whitney} sufficiently large, decreasing $\eta$ if necessary, that the bonds assigned to a large square lie in the middle half of $K'$ for its comparison; here $R\asymp r_K$ is the side of $K^+$. By contrast, a square that is not large has bounded side and carries
$O(1)$ sites, bonds and interactions.

We subtract $N_ff_j(\mu)$, written with \eqref{s8:eq:fj}, from $F(P_\mu)$,
written with \eqref{s8:eq:Fint}. Three differences remain.
\begin{enumerate}
\item $H_P(0)-N_f\bar W(\mu)$. At the sites of a large square, only
interactions of diameter at least $cr_K$ can differ from their torus
values; by \eqref{eq:small}, with its polynomial weight in the diameter,
they contribute $O(r_K^2\cdot\omega r_K^{-2})=O(1)$ per square. A square that is not large contributes $O(1)$: the sum of the bounds for the interactions meeting a bounded square is bounded by \eqref{eq:small} summed over its sites, uniformly in the number of preceding rounds, and a term supported only on fixed sites is charged to one of them, with the same bound there. In all, this is $O(\mathfrak B_0)$.
\item The part of the $m$-integrals over $[0,1/n]$. There, the site variances are $O(1+\log n)$, by the last part of Lemma~\ref{s8:lem:avg}, and
$\varrho(m)=O(1+|\log m|)$. Since $N_f\le Cn^2$, this part is
$O(N_fn^{-2}\log(2n))=O(\log(2n))$, which is $O(\mathfrak B_0)$ because
$\mathfrak B_0\ge c\log n$.
\item The part over $[1/n,1]$. For a large square $K$, we compare $\sum_{i\in K}\E_m|x_i|^2$ with $|K|\,\varrho_\ell(m)$ on a large torus,
using \eqref{s8:eq:varint} with $R\asymp r_K$, and let $\ell\to\infty$;
this costs $O(L^2)$. For a square that is not large, we bound each of its $O(1)$ terms by $C(1+\log^+(1/m))$ for $m\le m_\star$ and by $Ca_m$ for $m\ge m_\star$, using
Lemmas~\ref{s8:lem:avg} and~\ref{s8:lem:along}(iii); this costs $O(1)$.
In all, this part is $O(L^2\mathfrak B_0)$.
\end{enumerate}
This proves the first bound in \eqref{s8:eq:flat-b}.

For the gradient, consider the parameters assigned to each square. For a
large square $K$, the parameters of the bonds of $K$ and of the
interactions $W_T$ assigned to $K$ with $T$ inside the concentric square
of side $c'R$ of $K^+$ are compared with a large torus by
Lemma~\ref{s8:lem:compare}(b) and \eqref{tra:decay} at $m=0$ (or the bound
$CR^2$ if $R<L$); they contribute $C\eps^{-4}L^2$ per square. The extra term of Lemma~\ref{s8:lem:compare}(b) is bounded per square, hence $O(\mathfrak B_0)$ in \eqref{s8:eq:flat-b}, and on the complete torus a bounded number of the smaller squares suffice. The other
parameters, namely those of squares that are not large and those of
interactions of diameter at least $cr_K$, are bounded individually, for
the domain and for the torus, by Section~\ref{a:R3}: a normalized derivative is
$O(1)$ for $c_e$ and $q_\alpha$ and $O(w_T^{3/4})$ for $W_T$, and an angle
derivative is $O(\eps^{-1}L)$. Their squares sum to $O(\eps^{-2}L^2)$ per
square, by \eqref{eq:small} for the interactions. Summing over the
$O(\mathfrak B_0)$ squares gives the second bound in \eqref{s8:eq:flat-b}.

The argument above uses the fixed sites, which pin the displacements and give the bound $O(1+\log n)$ on the site second moments for small $m$. On a complete torus, there is no fixed site; a designated point for counting squares does not pin anything, and at mass $m>0$ the translation mode contributes $2/(Nm^2)$ to every site variance, so the integral near $m=0$ cannot be bounded in this way. Instead, we subtract $N$ times \eqref{s8:eq:fj} from \eqref{s8:eq:torusformula}, with $n=\ell$: \begin{multline*} F_{\ell,j}(\mu)-Nf_j(\mu)=-\log(2\pi n^2)+O(\log(2n))+N\int_0^{1/n}\frac m{a_m^2}\big(2-\varrho(m)\big)\,dm\\ +\int_{1/n}^1\frac m{a_m^2}\sum_i\big(\E_m|x_i|^2-\varrho(m)\big)\,dm , \end{multline*} where $\varrho(m)$ is the infinite-volume site variance. Since $|2-\varrho(m)|\le C(1+|\log m|)$ for small $m$, the first integral is at most $CN\int_0^{1/n}m(1+|\log m|)\,dm=O(\log(2n))$. For the second, we partition the torus into a bounded number of sets, each contained in a comparison square of side comparable to $n$, we apply \eqref{s8:eq:varint} on each against a larger torus, and let the larger period tend to infinity; this gives $O(L^2)$. Hence, $|F_{\ell,j}(\mu)-Nf_j(\mu)|\le C(L^2+\log2\ell)$, which is the first bound in \eqref{s8:eq:flat-b} on a complete torus, where $\mathfrak B_0$ is of order $\log\ell$. The gradient bound on a torus is proved at $m=0$ as above, since only differences enter there and the translation mode plays no role. Finally, part (c) is \eqref{tra:decay} at $m=0$, since $CL\mathfrak D_0=CL(1+\log L)\le
CL^2$; for $R<L$, we use $CR^2\le CL^2$.\qed

\subsection{The pressure and the optimal spacing}\label{s8:sec:max}
With the free energy per site in hand, we define the pressure and choose the spacing that maximizes it. On a complete torus, only the designated point contributes to $\mathfrak B_0$, so $\mathfrak B_0=O(\log\ell)$, and
Proposition~\ref{tra:flat}(b) gives
\begin{equation}\label{eq:flat}
 F_{\ell,j}(\mu)=\ell^2f_j(\mu)+O(L^C\log\ell),\qquad
 p_j=\max_{\mu\in I_0}\frac{H_j+f_j(\mu)}{v_*(1+\mu/\log z)^2}.
\end{equation}
Here $H_j+f_j(\mu)$ is the log weight per site (log fugacity plus fluctuation free energy), and $v_*(1+\mu/\log z)^2$ is the area per site at spacing
$2(1+\mu/\log z)$, with $v_*=2\sqrt3$. Hence, the ratio is the log weight per unit
area of a crystal at that spacing, that is, its pressure in units of $kT$.
In other words, a large region of area $V$ filled with crystal at spacing $\mu$ has log
weight about $V$ times the ratio, and the crystal adopts the spacing that
maximizes it. Accordingly, we write $p_j(\mu)$ for the ratio, so that
$p_j=\max_{I_0}p_j(\mu)$.

Since $P_\mu$ is affine in $\mu$, the second derivative of $F_{\ell,j}$ is
the second derivative of $F$ in the direction $x=dP_\mu/d\mu$. In the
notation of Section~\ref{a:R3}, this direction has $h_e=2$, $k_\alpha=n_d\cdot b$
and vector offset changes $b$, and it does not change the coordinates, so
the terms with $a_e$ in \eqref{reg:hess} vanish. Then, \eqref{reg:hess}
gives $c|h|^2-C\|l_{\rm n}\|^2\le-F''_{\ell,j}\le C\eps^{-4}\|x_{\rm n}\|^2$,
with $|h|^2=12\ell^2$ and $\|l_{\rm n}\|^2\le C\omega\ell^2$. Hence,
\begin{equation}\label{s8:eq:concave}
 c\ell^2\le-F''_{\ell,j}(\mu)\le C\eps^{-4}\ell^2\qquad(\mu\in I_0).
\end{equation}
Thus, the functions $\ell^{-2}F_{\ell,j}$ are uniformly concave on $I_0$,
with uniformly bounded second derivatives. Their derivatives are therefore
equi-Lipschitz; by the Arzel\`a--Ascoli theorem, every subsequence has a
further subsequence along which they converge uniformly, and the limit
must be the derivative of $f_j$. Hence, $f_j$ is continuously
differentiable, $\ell^{-2}F'_{\ell,j}\to f'_j$, and
\begin{equation}\label{s8:eq:fconcave}
 f_j(\mu)\le f_j(s)+f'_j(s)(\mu-s)-c(\mu-s)^2\qquad(\mu,s\in I_0).
\end{equation}

\begin{proposition}\label{s8:prop:max}
The maximum in \eqref{eq:flat} is attained at a unique point $s_j$, which
lies in the interior of $I_0$. Moreover, $s_j\to1$ and $v_*p_j/\log z\to1$ as
$z\to\infty$, uniformly in $j$; for all $\mu\in I_0$,
\begin{equation}\label{s8:eq:quadratic}
 H_j+f_j(\mu)-p_jv_*(1+\mu/\log z)^2\le-c(\mu-s_j)^2 ;
\end{equation}
and for $i<j$,
\begin{equation}\label{eq:drift}
 |p_j-p_i|+|s_j-s_i|^2\le Ce^{-cm_i}.
\end{equation}
\end{proposition}

\begin{proof}
We first show that $|f_j|\le C$. To this end, we pin one site, $u_0=0$, instead of imposing
$\sum_iu_i=0$. Then, the map $u\mapsto u-\bar u$ from $\{u_0=0\}$ onto
$\{\sum_iu_i=0\}$ has Jacobian $\ell^{-2}$ for $\R^2$-valued fields, which
is negligible per site. For a lower bound, we restrict every other $u_i$ to
the disk $|u_i|\le1/4$. Then, $|D_eu|\le1/2$, the lower margins exceed
$2\mu-1/2>\eps$ and the upper arguments stay below $L/2$, so all wall
potentials vanish and $|\sum W_T|\le C\omega\ell^2$; this gives
$f_j\ge\log(\pi/16)-o_z(1)$. For an upper bound, we change variables to the increments along a spanning tree, which has unit Jacobian. By the
variational formula, $F_{\ell,j}$ is at most the entropy of the law plus
$C\omega\ell^2$. By subadditivity, the entropy is at most the sum of the
entropies of the tree increments. Each increment has variance $O(1)$ by
the Poincar\'e inequality \eqref{reg:func}, so its entropy is at most that
of a Gaussian with the same covariance, which is $O(1)$. Hence,
$f_j\le C$.

Next, we prove the scaling identity $\mu f'_j(\mu)=2+o_z(1)$. For $r$ near one, we substitute $u=rv$ in the integral \eqref{s8:eq:Fell} defining
$F_{\ell,j}(r\mu)$. Then, every argument of every potential in $H_{P_{r\mu}}(rv)$ is $r$ times the corresponding argument of
$H_{P_\mu}(v)$: for instance $2r\mu+n_b\cdot D_e(rv)=r(2\mu+n_b\cdot D_ev)$,
and $r\mu b+D_e(rv)=r(\mu b+D_ev)$. Moreover, the Jacobian is $r^{2(\ell^2-1)}$,
since the space of fields with mean zero has dimension $2(\ell^2-1)$.
Differentiating at $r=1$, we obtain
\[
 \mu F'_{\ell,j}(\mu)=2(\ell^2-1)-\E\Big[\sum_eV'(s_e)\,s_e
 +\sum_\alpha C'_\alpha(\rho_\alpha)\,\rho_\alpha
 +\sum_T\nabla W_T\cdot(\text{arguments})\Big],
\]
where $s_e=2\mu+n_b\cdot D_eu$ and $\rho_\alpha=q_\alpha+\ell_\alpha(D_eu)$.
The lower potentials vary only below $\eps$, and $V'\le0$, so
$0\le-\E[V'(s_e)s_e]\le\eps\,\E[-V'(s_e)]=\eps\lambda_e\le C\eps$. Similarly, the upper potentials satisfy $C'_\alpha\ge0$ and vanish unless $\rho_\alpha>L/2$,
and $\partial F/\partial q_\alpha=-\E[C'_\alpha(\rho_\alpha)]$; so
$0\le\E[C'_\alpha(\rho_\alpha)\rho_\alpha]\le L\,|\partial F/\partial
q_\alpha|\le CLe^{-cL}$. Finally, the interaction terms are $O(L\omega)$ per site,
since their arguments are $O(L)$. Dividing by $\ell^2$ and letting $\ell\to\infty$, we obtain
\[
 \mu f'_j(\mu)=2+O\big(\eps+Le^{-cL}+L\omega\big)=2+o_z(1)
\]
uniformly on $I_0$. Here, the $2$ is the dimension of space: if only the hard
cores were present, the room available to each disk, in units of
$1/\log z$, would be proportional to $\mu^2$.

This locates the maximizers. Since $H_j+f_j=\log z+O(\log\log z)$ by \eqref{eq:Hj} and the bound on $f_j$, the scaling identity gives
\[
 \frac d{d\mu}\log p_j(\mu)=\frac{f'_j(\mu)}{H_j+f_j(\mu)}-\frac2{\log z+\mu}
 =\frac2{\log z}\Big(\frac1\mu-1+o_z(1)\Big).
\]
Hence, for any fixed $\eta>0$ and large $z$, $p_j(\mu)$ is increasing on
$I_0\cap\{\mu\le1-\eta\}$ and decreasing on $I_0\cap\{\mu\ge1+\eta\}$.
Every maximizer therefore lies within $\eta$ of one, in the interior of
$I_0$. This also gives $v_*p_j/\log z=(\log z+O(\log\log z))/((\log z)(1+O(1/\log z)))\to1$.

Next, we prove uniqueness and the quadratic bound. To this end, let $s$ be a maximizer. As just shown, it is interior, so the derivative of $p_j(\mu)$ vanishes at $s$,
which means $f'_j(s)=2p_jv_*(1+s/\log z)/\log z$. We expand $(1+\mu/\log z)^2=(1+s/\log z)^2+2(1+s/\log z)(\mu-s)/\log z+(\mu-s)^2/(\log z)^2$, and use
\eqref{s8:eq:fconcave} and $H_j+f_j(s)=p_jv_*(1+s/\log z)^2$. Then, the constant and linear terms cancel, leaving
\[
 H_j+f_j(\mu)-p_jv_*(1+\mu/\log z)^2\le-c(\mu-s)^2-p_jv_*(\mu-s)^2/(\log z)^2
 \le-c(\mu-s)^2 .
\]
The left side is negative for $\mu\ne s$, so no other point attains the
maximum. Thus, the maximizer $s=s_j$ is unique, and \eqref{s8:eq:quadratic}
holds. (The same concavity also follows from \eqref{eq:global}
applied on the torus at $P=P_s$ with $\sigma=\nabla F(P_s)$, after
dividing by $\ell^2$.)

Finally, we prove stability in $j$. The energies at rounds $i$ and $j$ differ by the log-fugacity shifts $\Delta\lambda_l$ and by the interactions created in
rounds $i\le l<j$; by \eqref{eq:tail}, the latter change the energy by at
most $Ce^{-cm_i}$ per site, at every configuration. When two energies
differ everywhere by at most a given amount per site, the variational
formula \eqref{eq:center} shows that their free energies differ by at most
the same amount per site. Hence,
$|H_j+f_j(\mu)-H_i-f_i(\mu)|\le Ce^{-cm_i}$ uniformly on $I_0$, and so
$|p_j-p_i|\le Ce^{-cm_i}$. For the maximizers, by \eqref{s8:eq:quadratic} at $\mu=s_i$, and since $H_i+f_i(s_i)=p_iv_*(1+s_i/\log z)^2$,
\[
 c(s_i-s_j)^2\le p_jv_*(1+s_i/\log z)^2-H_j-f_j(s_i)
 \le(p_j-p_i)\,v_*(1+s_i/\log z)^2+Ce^{-cm_i}\le Ce^{-cm_i}. \qedhere
\]
\end{proof}

In what follows, we write $a_j=1+s_j/\log z$, so that the spacing at round $j$ is $2a_j$. Moreover, the first-order condition $f'_j(s_j)=2p_jv_*a_j/\log z$ obtained in the proof, together with
$v_*=2\sqrt3$, gives the \textbf{stationarity identity}
\begin{equation}\label{s8:eq:stationarity}
 \tfrac16f'_j(s_j)=\frac{2a_jp_j}{(\log z)\sqrt3}.
\end{equation}
This identity is what makes the linear change of the free energy cancel
the linear change of area when the cost of defects is computed.
To see what the two sides mean, note first that by
Proposition~\ref{tra:flat}(a) and the convergence of derivatives,
$f'_j(\mu)$ is the sum, per site, of the bulk derivatives $\sigma^0$
weighted by the rates $dP_\mu/d\mu$. Each site carries three bonds, and
the dilation increases each lower margin $c_e$ at rate $2$; the
derivatives in $q_\alpha$ and in the offsets of $W_T$ contribute
$O(e^{-cL}+\omega)$. Hence, $\tfrac16f'_j$ equals, up to
$O(e^{-cL}+\omega)$, the bulk value $\sigma^0_c=\lim\partial F/\partial
c_e$, the mean force carried by one bond. On the right side,
$(2a_j/\sqrt3)\,s_e/\log z$ is the area gained when one bond is lengthened
by $s_e/\log z$: each of the two adjacent Voronoi cells gains a strip along
their common side, of length $2a_j/\sqrt3$ and width $s_e/(2\log z)$. Therefore, $2a_jp_j/((\log z)\sqrt3)$ is the pressure
times the area per unit change of a bond. As a check of orders of
magnitude, $\mu f'_j\approx2$ and $s_j\approx1$ give
$\tfrac16f'_j\approx\frac13$, while $p_j\approx \log z/v_*$ gives
$2a_jp_j/((\log z)\sqrt3)\approx\frac13$.

\section{Changing the boundary condition}\label{sec:exchange}

This section proves Proposition~\ref{prop:exchange}, the step of the
induction at which the dependence on the boundary condition is removed: the cost of the defects enclosed by an enclosure, relative to a perfect lattice, is compared with the same cost when
the surroundings are a complete triangular lattice on a torus.

Throughout, fix a round $j$ of one of the two procedures and an enclosure centered at $v$,
with radii $r$, $s=10^5r$ and $4\cdot10^6s$ as in Section~\ref{sel:procedure}.
We write $m=m_j$ and $T=\rho m$. By Section~\ref{a:T2}, the induction needs the bound
\eqref{eq:single} in its integral form,
\begin{equation}\label{bc:goal}
 \int_{\cD_v}(1-\alpha)\,\bar\chi_{a_v}(X)\,w_{1,v}(X)\,dX
 \;\le\;e^{-.90\gamma m}\,Z_{0,v},
\end{equation}
uniformly in the retained configuration. Here, the left side is the weight of the old configurations in the replacement region, which contain the defects
enclosed by the enclosure, each weighted by its probability of passing the
tests. Similarly, the right side $Z_{0,v}=\int G_v w_{0,v}\,dY$ is the weight of the new
configurations, which have one disk at each lattice site of the disk of
radius $80s$ (see \eqref{eq:draw}). Both are integrals with the same boundary
condition, about which nothing is known beyond what the tests guarantee.
For orientation, Figure~\ref{bc:fig:radii} shows where the objects used in this section lie.

To estimate this ratio, we compare with the same two integrals for a boundary condition that is
completely understood, namely a complete triangular lattice on a torus. This
gives the four integrals of Table~\ref{bc:tab:four}. The subscripts may be
read as follows: \emph{o} for the old interior (before replacement),
\emph{i} for the ideal interior (after replacement), \emph{a} for the actual
boundary condition and \emph{r} for the reference boundary condition.
Heuristically, we want
\begin{equation}\label{bc:heuristic}
 \frac{Z_{oa}}{Z_{ia}}\;\lesssim\;e^{CT}\,\frac{Z_{or}}{Z_{ir}} ,
\end{equation}
that is, the relative cost of the defects depends little on the boundary
condition. Note that the right side involves only the reference boundary condition.
There, $\log Z_{ir}$ is the free energy of a complete torus, computed in
Section~\ref{sec:pressure}, and the variational functional of laws for
$Z_{or}$ is estimated in the next section, where the defects contribute
a large negative term. Since $T=\rho m$ with $\rho$ small, the factor $e^{CT}$
is affordable.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
 & actual boundary condition (\emph{a}) & reference: lattice torus (\emph{r})\\
\midrule
old interior (\emph{o}) & $Z_{oa}$: left side of \eqref{bc:goal}
 & $Z_{or}$: torus with the old interior\\
ideal interior (\emph{i}) & $Z_{ia}$: right side of \eqref{bc:goal}
 & $Z_{ir}$: complete torus, free energy $F_*$\\
\bottomrule
\end{tabular}
\caption{The four integrals of this section. The interior contains the
defects in the old configuration and is a perfect lattice in the ideal one.
Precise definitions are in Sections~\ref{a:O3} and~\ref{sec:coordinates}.}
\label{bc:tab:four}
\end{table}

Two ingredients are used. First, the nested square annuli $\mathcal Q_0\subset\mathcal Q_1\subset\dots\subset\mathcal Q_J$ of
Section~\ref{a:X2} surround the defects, and, on them, an old configuration that is erased is quantitatively close to a lattice (Section~\ref{ann:tests}).
Second, Section~\ref{tra:sec} provides an operation that takes laws for two different
integrals and exchanges their configurations on one side of a square
boundary, interpolating across a thin strip. Under this operation, the sum of the two variational functionals decreases by a controlled amount \eqref{tra:cost}. Thus, exchanging the interiors of a law for $Z_{oa}$ and a law for $Z_{ir}$ produces laws for
$Z_{ia}$ and $Z_{or}$, which is \eqref{bc:heuristic} in variational form. The
error of a single exchange, however, contains the transport distance between
the two laws on the annulus, which is not small a priori. Fortunately, a second exchange, followed by an average over the level $l$ of the annuli, removes this error
(Remark~\ref{bc:rem:why}).

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(432,200)(0,-26)
\put(0,0){\vector(1,0){405}}
\put(409,0){\makebox(0,0)[l]{\scriptsize radius}}
\put(0,-3){\line(0,1){6}}\put(0,-12){\makebox(0,0){\scriptsize $0$}}
\put(22,-3){\line(0,1){6}}\put(22,-12){\makebox(0,0){\scriptsize $s/80$}}
\put(44,-3){\line(0,1){6}}\put(44,-12){\makebox(0,0){\scriptsize $s/40$}}
\put(66,-3){\line(0,1){6}}\put(66,-12){\makebox(0,0){\scriptsize $s/20$}}
\put(96,-3){\line(0,1){6}}\put(96,-12){\makebox(0,0){\scriptsize $s/10$}}
\put(186,-3){\line(0,1){6}}\put(186,-12){\makebox(0,0){\scriptsize $4s$}}
\put(212,-3){\line(0,1){6}}\put(212,-12){\makebox(0,0){\scriptsize $5.5s$}}
\put(236,-3){\line(0,1){6}}\put(236,-12){\makebox(0,0){\scriptsize $6s$}}
\put(260,-3){\line(0,1){6}}\put(260,-12){\makebox(0,0){\scriptsize $8s$}}
\put(284,-3){\line(0,1){6}}\put(284,-12){\makebox(0,0){\scriptsize $12s$}}
\put(344,-3){\line(0,1){6}}\put(344,-12){\makebox(0,0){\scriptsize $80s$}}
\put(368,-3){\line(0,1){6}}\put(368,-12){\makebox(0,0){\scriptsize $88s$}}
\multiput(236,4)(0,8){20}{\line(0,1){4}}
\put(236,170){\makebox(0,0){\scriptsize $\Gamma$ (physical)}}
\put(0,145){\rule{66pt}{1.6pt}}
\put(0,150){\makebox(0,0)[bl]{\scriptsize defects, enclosed frozen sets, regions of
earlier tests}}
\put(96,125){\rule{90pt}{1.6pt}}
\put(96,130){\makebox(0,0)[bl]{\scriptsize annuli
$\mathcal Q_0\subset\dots\subset\mathcal Q_J$}}
\put(66,105){\rule{146pt}{1.6pt}}
\put(66,110){\makebox(0,0)[bl]{\scriptsize test band $D$ (physical)}}
\put(44,85){\rule{216pt}{1.6pt}}
\put(44,90){\makebox(0,0)[bl]{\scriptsize $D_{\rm ins}$: observed, free of
frozen sets (physical)}}
\put(22,65){\rule{262pt}{1.6pt}}
\put(22,70){\makebox(0,0)[bl]{\scriptsize $D_{\rm det}$ (physical)}}
\put(66,45){\rule{302pt}{1.6pt}}
\put(66,50){\makebox(0,0)[bl]{\scriptsize test band $D$ (auxiliary)}}
\put(0,25){\rule{344pt}{1.6pt}}
\put(0,30){\makebox(0,0)[bl]{\scriptsize replaced disk}}
\put(348,25){\makebox(0,0)[bl]{\scriptsize $G_v$ (aux.)}}
\end{picture}
\caption{Radial positions of the objects used in this section, measured from
the center of the enclosure (schematic, not to scale). The defects, the
enclosed frozen sets and the regions protected by earlier tests lie inside $s/20$.
The annuli of Section~\ref{a:X2} lie in $[s/10,4s]$, inside the band $D$ of the
physical test. The circle $\Gamma$ of Section~\ref{a:O3} lies near $6s$, inside the
observed region $D_{\rm ins}$. The replaced disk has radius $80s$, and in the
auxiliary procedure the bonds crossing its boundary carry the factor $G_v$.
Bands frozen \emph{physical} or \emph{auxiliary} occur only in that
procedure.}
\label{bc:fig:radii}
\end{figure}

The constructions of Sections~\ref{a:X2} and~\ref{strip} are stated at a general
length $R$. In this section, they are always applied at the length $s$ of the
tests of the enclosure, so that their error terms such as $R^{-24}$ read
$s^{-24}$ here. (The outer radius $4\cdot10^6s$ of the enclosure plays no role
below.) We write $s_l=cs/(1+l)^2$ for the width parameter of the strips at
level $l$ (Section~\ref{a:X2}); in Section~\ref{strip}, it is denoted $s$.

Each of the four integrals has the form $Z=\int e^{-H}$, with Lebesgue
measure in the scaled coordinates and counting measure for discrete
variables. Here, the site constants and factorials are included in $H$, and hard
constraints are included as $H=+\infty$. A \textbf{law for $Z$} is a probability measure on the variables of $Z$, carried by the set where the
integrand is positive, with finite entropy, expected energy and second
moment. As in Section~\ref{a:R0}, we put $\Phi(\nu)=\HH(\nu)-\E_\nu H$, entropy minus
expected energy, where $H$ is the energy of the integral for which $\nu$ is a
law. Then, the Gibbs variational principle gives
\begin{equation}\label{bc:gibbs}
 \Phi(\nu)\le\log Z\qquad\text{for every law $\nu$ for $Z$},
\end{equation}
with equality for $\nu\propto e^{-H}$. Thus, any law for an integral bounds
its logarithm from below. For brevity, we use the same letter for a random configuration and its law. Finally, the constants $c,C$ depend only on the fixed constants of the
construction, and not on $\rho$. As in Section~\ref{sec:twosequences}, $z$ is
taken large after $\rho$ has been fixed.

\subsection{The four integrals}\label{a:O3}

We return to the integral in \eqref{eq:single} at round $j$ and define the
four integrals of Table~\ref{bc:tab:four} precisely, beginning with the
simpler auxiliary case.

For auxiliary replacements, the graph of bonds is not changed. However, the old configuration contains frozen sets inside the enclosure: frozen bonds, which carry the factor $I_e(1-r_e)$ of
\eqref{eq:split}, or frozen sets from earlier rounds (Section~\ref{round:input}).
After the replacement, there are no frozen sets inside, and every bond carries $r_e$.
\begin{itemize}
\item $Z_{oa}$ is the left side of \eqref{bc:goal}: the integral over the old
positions in the replacement region, with all their factors and frozen sets and
with the erasure factor $(1-\alpha)\bar\chi_{a_v}$, given the actual boundary condition. This is the full numerator; in the exchange calculation, we write the tested weight as $fe^{-H_{oa}}$, with the erasure factor included once, in $f$.
\item $Z_{ia}$ is the integral over the new positions, with $r_e$ on every
bond, no frozen sets and the factor $G_v$, given the same boundary condition. Thus,
$Z_{ia}=Z_{0,v}$ as in \eqref{eq:draw}.
\item $Z_{or}$ and $Z_{ir}$ are integrals on a lattice torus, defined in
Section~\ref{sec:coordinates}. In $Z_{or}$, the old interior, with its frozen sets, is
surrounded by the torus. Finally, $Z_{ir}$ is the complete torus without frozen sets.
\end{itemize}

Two features complicate the physical case. First, the old and the new
configuration have different graphs inside the replacement region, and
possibly different numbers of disks. This is handled by exchanging entire
interiors (Section~\ref{sec:coordinates}). Second, and more seriously, the
erasure probability of a physical enclosure is computed from a sample of
the auxiliary procedure run through time $j$ (Section~\ref{ann:tests}). To handle the second, the results of Section~\ref{sec:obs} turn the left side of \eqref{bc:goal} into
an integral over the physical configuration together with a single
auxiliary run, and it is to this auxiliary integral that the comparison of
this section is applied, after its exterior has been fixed as follows.

Before the exterior is fixed, we specify which physical factors enter the auxiliary calculation. To this end, we first fix the retained physical positions beyond $80s$ (including the anchor $o$ just beyond $80s$), the current rotation, shift and translation cell, and a physical description of the old interior: the prescribed graph, the periodic images, the fixed positions, the physical frozen walks and the classes of the physical observations that will be used. At this point, we also choose the orientations and the arcs of rotations of Section~\ref{geom:frames}. For this deterministic choice of the reference positions, it suffices that one successful continuation exists in a part of positive weight; we do not condition on the particular continuation. The same constant orientation $Q$ is used from radius $s/80$ outward for the old and the new graph, and it is extended as a constant over the new disk. The earlier protections of the old calculation are confined to the core, while the new calculation has no earlier observations to protect. We then prepare the physical numerator, before \eqref{eq:multiround} is used, in four steps.
\begin{enumerate}
\item Unused physical survival probabilities are bounded by one, and each retained one is expanded by \eqref{cl:rej}. The current physical erasure factor is bounded by the rotation integral of the success probability times the stated prefactor. Lemma~\ref{lem:observations} is applied \emph{at fixed initial positions}, at the cost $e^{o_z(1)\Xi_\fr}$, and the resulting observations and the absence condition are put into the auxiliary integral; the current success, including the chosen part, is preserved.
\item For each selected physical walk of size $k$ in round $l$, the bound $4e^{-.87\gamma_\pr km_l}$ is taken out. For the physical terms $E_l[x]$, the bound $e^{2e^{-.85\gamma_\pr m_l}}$ is taken out only at the possible exceptional roots, that is, the roots close enough to the specified defects or to the boundary for the bulk calculation to differ; they are counted as in Section~\ref{sec:cost}, including the sites reserved for earlier corrections. The ordinary bulk factor $e^{-W}=1+U_\beta$ is kept. One can retain the exact residual ratio of each bounded factor to its bound, which lies in $[0,1]$, and the site shifts remain as constants. (Note that a physical odds $T_\sigma$ that depends on the initial positions cannot simply be evaluated after the auxiliary motion; this is why its bound is taken out first.)
\item At a genuine free boundary or at fixed sites, the bound $\exp(e^{-.85\gamma_\pr m_i})$ for an unexpanded physical factor is taken out \emph{before} the auxiliary motion, and the prescribed restriction is retained from time $i+1$; a restriction beginning then does not keep the arguments unchanged through time $i$. This bound is charged separately from the sum over attached components, and both costs are covered by a fixed increase of the constant in the reserve for $W_\partial$: for example, one reserves $2W_\partial$, uses at most $W_\partial$ here, and leaves the other $W_\partial$ for the final estimate of Section~\ref{sec:closure}. The artificial rim at $80s$ is dealt with below.
\item Initial cells for counting and additional initial domain restrictions may be carried as indicators. By \eqref{eq:pastlaw}, the conditional expectation of their product, together with any residual ratios, given the final variables, is a single function between zero and one; it is dropped for an upper bound before Proposition~\ref{cor:descend} is applied, unless its arguments have been proved to agree. The prescribed graph and periodic images, the fixed coordinates, the support conditions needed for an actual configuration, the protected observations and the absence event are kept. Note, however, that a count using an initial cell must still count the initial descriptions, and that a condition needed later on the \emph{mean} cannot be justified by an initial cell that has been dropped.
\end{enumerate}
Thus, the density to which \eqref{eq:multiround} is applied consists of the graph and the hard constraints, the split bond factors, the site constants and the indicated physical bulk factors. The old joint integral either includes the residual conditional expectation or is an upper bound with that expectation omitted; the inequality occurs exactly at step~4. By \eqref{eq:pastlaw}, every remaining initial factor that depends on a position subsequently changed is accounted for.

Next, we fix a convention at the outer rim, for both auxiliary calculations of this physical comparison. The prescribed physical sites outside $80s$ and their lists are retained as far as needed for the factors in \eqref{eq:forward}, and all crossing contacts are kept. For definiteness, auxiliary changes to sites at radius at least $70s$ are suppressed from time zero, in both calculations. These positions \emph{are integrated} where they were originally free; the suppression is a deterministic restriction, which changes neither the graph, nor its set of roots, nor the definition of which physical factors are available. Unexpanded physical factors meeting the outer rim are kept at their full value, and all their free arguments lie in this unchanged region, by \eqref{eq:separation}. Other available factors are expanded in the same way on both graphs, and the restriction is included in all reverse formulas; it can affect the auxiliary density there, which is kept in full. This convention concerns the \emph{choice of the joint auxiliary calculation} of Lemma~\ref{lem:observations} and of the auxiliary calculation appended to $Z_{0,v}$; it changes no physical transition. Indeed, before the long draws are restored in the proof of Lemma~\ref{lem:observations}, the current test uses $D_{\rm det}\subset\{|x|\le12s\}$ and the earlier tests use regions near the enclosed defects, so the added restriction lies outside every determining region, and the comparison of long draws uses the same uniform bounds. On the new side, one is free to append a probability kernel to the physical integral, and the stated convention selects that kernel at the outset. (By contrast, the restriction could not be added afterwards to a conditional density that had already been specified.)

Next, let $\Gamma$ be a circle about the center of the enclosure, of radius between $5.99s$ and $6.01s$ and different from all lattice distances, so that no site lies on it and the replacement of a configuration inside a circle described in Section~\ref{geom:charts} applies. We use the prescribed lattice numbering in the annulus $5.7s\le|x|\le6.3s$. As Figure~\ref{bc:fig:radii} shows, $\Gamma$ lies outside the band $D=[s/20,5.5s]$ of the physical test, inside the observed region $D_{\rm ins}=[s/40,8s]$, and well inside the replaced disk of radius $80s$. After $B$ is increased, every earlier small factor touching $\Gamma$, with all its possible arguments, fits inside this annulus, and so do the physical factors meeting $\Gamma$, with their neighborhoods $V_\beta$. No fixed site, earlier protection or change of the prescribed rotation occurs there, and the physical annulus is clean. Moreover, the success of the current test excludes auxiliary frozen sets on $[s/40,8s]$ at time $j$. Since the frozen sets contain the paths of their inspections, a surviving selected walk cannot have arguments on both sides of $\Gamma$, and there is no crossing selected physical factor or frozen bond; the same exclusion applies in each earlier evaluation $h_l$ of \eqref{eq:multiround}. As for the unselected walks, they have already contributed their constant per root. Consequently, in the collar, every auxiliary survival product is one and every auxiliary single-site factor is the bulk factor. Note, however, that this does \emph{not} exclude surviving auxiliary sets or selected physical factors in $8s<|x|<80s$.

On the new side, we keep only the configurations at auxiliary time $j$ with no surviving auxiliary frozen sets inside $\Gamma$ and with the same exclusions on the outer part of the observed annulus, up to $8s$, and we impose the same graph and collar compatibility. No numerical success test, translation-cell condition or earlier observation is imposed on this side. This is merely a restriction of a positive measure; in particular, no division by its probability is involved.

We write $u$ for the data inside $\Gamma$ and $e$ (for \textbf{exterior}) for the retained auxiliary data outside it, the prescribed physical boundary condition being understood. The measure $\lambda$ is chosen explicitly, as follows. Its reference measure outside the circle is the product of $(\log z)^2dX_x$ over the integrated sites and counting measure on the surviving exterior frozen sets, with the common numbering, together with the exterior support indicators. This reference measure is multiplied by the following factors of \eqref{eq:multiround}, retained at their full values.
\begin{itemize}
\item All exterior site constants, the shifts per exterior root, and all exterior bond factors.
\item All physical factors depending only on the exterior, with their surviving choices and restrictions; all unexpanded factors at the outer rim; and the products of the exterior survival probabilities, single-site factors and selected walk odds.
\item Any other restrictions common to the two calculations and involving exterior variables alone, including the common exclusion up to $8s$. Restrictions specific to the old calculation are kept in its inner integral, even when their values can be read from $e$.
\end{itemize}
\emph{Every} factor with possible arguments on both sides of $\Gamma$ is assigned to the inner integral, with its exterior arguments prescribed: for example, a term $W_T$ rooted outside $\Gamma$ whose range crosses it, the crossing factors $r_e$, and every admissibility test involving both sides. Site constants are assigned according to the side on which their site lies. These assignments are determined from the possible ranges in the common collar, and the existence of an admissible interior part is not part of the definition of $\lambda$.

Note that the division at $\Gamma$ is made only in the final density: no new restriction is imposed there in the earlier rounds. On the annulus, we use the common numbering, continued from the retained sites along paths that stay in the annulus. A physical factor crossing the outer rim, that is, the circle of radius $80s$, has all its variable arguments in the region where both appended procedures have forbidden motion from the start, so we keep such a factor at its full value. The other outer factors, as well as the rule at radius $70s$, are identical in the two calculations, and so are the boundary condition, the set of roots there, the directions and all the periodic images.

On the old side, the current successful observation excludes surviving auxiliary frozen sets throughout $D_{\mathrm{ins}}$. On the ideal side, we restrict to absence inside $\Gamma$ and on the rest of $D_{\mathrm{ins}}$. By \eqref{eq:separation}, a bounded-range term with arguments on both sides of $\Gamma$, including every query used to determine it, lies in $[5.7s,6.3s]$. We assign every such term to the inner integral (to the product $P_b$ defined below), even if its root lies outside the circle or its value happens to be one. We keep there the crossing bond factors and the list, neighborhood and exclusion checks that involve both sides. At the evaluations $h_l$, no earlier auxiliary class has a witness near the circle, and every single-site term there is the bulk one. Earlier protections, the prescribed absences for earlier observations and the sets $V_\beta$ of the surviving interior selections all lie farther in, and the current protection starts only at time $j$.

For an exterior walk of any length, we perform its ordered searches on the exterior data, and we stop as soon as the set of determining sites reaches the excluded layer; these searches include the computation of the balls defining $D_\sigma$, the searches for an absent neighbor and the paths used in computing its odds. If the search reaches the layer, the walk cannot be on the surviving exterior list. Otherwise, every answer is the same on the two graphs, since the first different answer would have needed a prior visit to the common layer. This identifies exactly the admissible surviving exterior lists, with their odds, in both directions. Note that such walks are not forced to be absent in a forward history: the weights of the walks that disappeared have already entered the activities in \eqref{eq:multiround}, and the common constant for all unselected walks is assigned per root. The same separation applies to a surviving physical choice with its connected set $V_\beta$, while the surviving sets in $8s<|x|<80s$ are still summed.

Similarly, every exterior factor of bounded range, including its possible restoration integral, uses identical data on its whole range, so, by the range calculation of Section~\ref{sec:round}, it is the same function at each exterior list. Factors and constraints that belong only to the old integral are kept in the inner product or in its multiplier, and initial restrictions that were bounded before the comparison keep the direction of that inequality. Consequently, the two integrals have the same exterior measure $\lambda$. This measure is $\sigma$-finite, as one sees by separating the countably many finite lists and restricting the coordinates and densities to bounded sets. Note that the construction never tests whether a compatible interior exists. Finally, the factorials match: the multinomial formula gives one factorial for each side, the exterior addresses cancel the exterior factorial, all multiplicities of the old interior stay in $d\mu_1$, and the complete ideal interior has one disk per address.

We evaluate the support indicators on the variables they actually use. Since these functions must be defined on all exterior data, we take the value zero for a failed local support check, and we use the same measurable convention on both sides for an undefined local expression. Similarly, where an intermediate coefficient is required to be bounded, we truncate its integral at the proved bounds, using zero for an undefined quotient; this has no effect at any compatible configuration. As verified below, the tests in the inner product that involve both sides, together with the inner and exterior support tests, suffice for compatibility. Therefore, these conventions never require us to decide whether an exterior admits an interior.

Finally, the physical factors in this exterior calculation are the same functions on both sides, before any auxiliary motion takes place. Indeed, the original physical annulus contains no bad centers, no physical frozen sets and no exceptional roots whose determining region reaches both the inner defects and this exterior, so the only terms there that could change are physical bulk terms on the common numbering. Consequently, both sides start with the same available factors. The lists of auxiliary selections with their times, together with their rules, are then identified as above, while the factors used to bound the old physical integrand before that identification stay outside the comparison.

Let $P_b(u,e)$ be the product of the factors that this allocation leaves in the inner integral, and let $d\mu_b(u)$ be its reference measure, with $b=1$ for the old interior and $b=0$ for the new one. Here, $u$ denotes the interior variables and $e$ the exterior data, and every constraint involving both sides of $\Gamma$ is included in $P_b$. On the new side, this inner product is very simple. Recall that there we restrict to the event that no frozen set lies inside $\Gamma$ or on the rest of $D_{\rm ins}$; we call this event the \textbf{new restriction}. On it, the interior is a piece of perfect lattice, so every single-site factor determined inside $\Gamma$, and every single-site factor whose arguments lie on both sides of $\Gamma$, takes its bulk value, that is, the value it has in a complete lattice. Moreover, no selection, no auxiliary survival factor with a defect and no unexpanded physical weight remains inside. Hence, the inner product consists only of the ideal site constants, the unfrozen bond factors, the bulk interactions and the compatibility indicators, and its integral is exactly the integral after the replacement with the boundary condition $e$:
\[
 Z_{ia}(e)=\int P_0(u,e)\,d\mu_0(u),
\]
with value zero if no compatible interior exists. On the old side, we put the observation and erasure weights, together with any retained residual expectation, into a factor $f_1$. Finally, we write $\nu_{\rm old}$ for the joint integral just constructed, with the physical bounds already taken out, and $\nu_0$ for the measure obtained by starting from $G_vw_{0,v}$ (with $G_v=1$ in the physical case) and carrying out the auxiliary rounds. Then, by Tonelli's theorem, for every bounded measurable $g\ge0$,
\begin{equation}\label{eq:extmeasure}
\begin{aligned}
 \int g(e)\,d\nu_{\rm old}&=\int g(e)\Big[\int f_1(u,e)P_1(u,e)\,d\mu_1(u)\Big]\lambda(de),\\
 \int g(e)Z_{ia}(e)\,\lambda(de)&=\int_{\text{new restriction}}g(e(\omega))\,\nu_0(d\omega)\ \le\ \int_{\text{compatible exterior}}g(e(\omega))\,\nu_0(d\omega).
\end{aligned}
\end{equation}
The first line expresses the allocation of the factors between the inner integral and $\lambda$. The second line holds because, by the computation of the exterior product above, integrating $\nu_0$ over the new restriction amounts to integrating the inner product $P_0$ against $\mu_0$ and then the exterior factors against $\lambda$; this step uses no normalization of the auxiliary procedure. Taking $g=1$ and using the normalization of the appended kernels, we obtain
\begin{equation}\label{eq:commonext}
 \int Z_{ia}(e)\,\lambda(de)\le Z_{0,v}.
\end{equation}

Note that, for a given $e$, the two inner integrals in \eqref{eq:extmeasure} can have different feasible interiors. It remains to check that the new configurations are admissible, so that the product on the new side is the correct one. To this end, we take a second circle just outside $\Gamma$, for instance with radius in $(6.1s,6.2s)$ and different from all lattice distances; the vertices determining its image are exterior data. The configuration in the layer through radius $6.3s$ has no frozen sets, and the orientation on this layer is $Q$. In the new inner integral, the whole disk inside this layer carries the complete numbering, and every contact with a free endpoint carries the factor $r_e$. Consequently, the increment estimate and the argument given above for the new disk yield the original tolerance throughout the inner disk and on every list that involves both sides. Moreover, the outer part of the layer has room for the separating circles of Section~\ref{sel:procedure}, and all the exterior tests beyond the layer are unchanged, including the physical ones at radius $80s$. Therefore, the new configurations are admissible whenever the inner and exterior conditions just described hold, and where the inner conditions cannot be met, the inner integral is simply zero. In particular, no exterior factor needs to test whether a compatible interior exists.

This argument applies to the actual configurations produced by the first exchange of Proposition~\ref{prop:exchange}: the strip has a complete layer on either side, its increments are $Qb+O(L/\log z)$ with positive lower margins, and all positions outside the change are retained. For an auxiliary exchange, the same reasoning applies on its strip and on the new disk, using the orientation test, with $G_v=1$ by the old erasure bounds at $80s$. On the reference side, the old core is left unchanged. Finally, any relaxation of a graph indicator in a variational upper bound is made only after these comparisons.

On the old side, any residual conditional expectation bounded by one is dropped before the descending comparison, unless it is known to agree on both sides. This is legitimate because of the way Proposition~\ref{cor:descend} acts here: the interior sets it inserts lie inside radius $s/40$, and the changes it makes miss the exterior, so $g(e)$ is an allowed multiplier. Since the domination holds for every such $g$, it gives the domination of the inner integrals for $\lambda$-almost every $e$, which is all we need. We then sum the resulting auxiliary descriptions at a fixed exterior, before using \eqref{eq:commonext} once for each physical description. A vanishing $Z_{ia}(e)$ causes no difficulty: if $Z_{ia}(e)=0$, then a positive contributing inner part would give $Z_{ia}(e)>0$ through the first exchange, so a ratio with a vanishing denominator never occurs. It therefore suffices to show that the inner integral is much smaller than $Z_{ia}(e)$ for each fixed admissible exterior $e$: integrating such a bound against $\lambda(de)$ and using \eqref{eq:extmeasure} gives \eqref{bc:goal}. Accordingly, \emph{for a physical replacement we fix $e$ for the rest of this section}: $Z_{oa}$ and $Z_{ia}$ denote the inner integrals at $e$, and ``the actual boundary condition'' means $e$.

Finally, we fix a convention for the factors with values between zero and one, so that each of them is counted exactly once. We write $Z_f=\int fe^{-H_{oa}}$, where the energy $H_{oa}$ includes the smooth bond weights, the bulk interactions, the site constants with the stated sign and any translation penalty. A conditioned frozen-bond weight is kept either as a constant or in $f$, but not in both. The old erasure, observation, support, failure and selected-margin conditions all belong to $f$, after any numerical prefactors have been extracted, whereas a common rim factor is stored in the two actual energies or in the common measure, and the ideal factor $G_v$ belongs to $Z_{ia}$ only. With this convention, if $X$ denotes the law normalized from $fe^{-H_{oa}}$, then
\[
 \log Z_f=\HH(X)-\E H_{oa}(X)+\E\log f(X)\le\HH(X)-\E H_{oa}(X).
\]
We keep the law supported on the events used for the displacement bounds even after this inequality; only the last expectation has been dropped. Note that a sum over alternatives in \eqref{cl:rej}, or the factor $\pi s\log z$, is not part of this argument. The torus integrals $Z_{or}$ and $Z_{ir}$, which complete the list of four, are defined in Section~\ref{sec:coordinates}.

\subsection{Coordinates common to the four integrals}\label{sec:coordinates}

To exchange configurations between the four integrals we need them to be
described in the same coordinates, with the same constraints, near the test
annuli. This subsection sets up the reference torus and verifies this
agreement.

For $Z_{ir}$, we use the complete lattice torus at spacing $2a_j$ with the
periods $a_jQn\Lambda$, $n\asymp s$ large, of Lemma~\ref{ann:success}; its
graph is $\Lambda/n\Lambda$. The integral $Z_{or}$ lives on the same torus
with the old interior: inside the inner boundary of $\mathcal Q_J$, its
variables, constraints, frozen sets and factors are those of $Z_{oa}$, and, from
there outwards, they are those of $Z_{ir}$. These two descriptions are
compatible on $\mathcal Q_J$ by Lemma~\ref{bc:lem:local} below. (For physical
replacements, the last assertion of Lemma~\ref{ann:success} shows directly
that the old graph continues to such a torus.)

The energy of the complete ideal torus is invariant under translations, and the Gaussian penalty of Section~\ref{a:X1} makes the translations integrable. We include this penalty in each of the two reference energies, those of $Z_{or}$ and $Z_{ir}$: half the squared norm of the average displacement over the same set $S_0$ of at least $cs^2$ unchanged exterior sites, at distance at least $cs$ from $\mathcal Q_J$. This term stays with the exterior in each exchange. On the complete ideal torus, Lemma~\ref{s7:transl} then separates the translation; when positions are prescribed on the old torus, the penalty is instead part of the definition of $Z_{or}$, and it is nonnegative. For physical replacements, the log fugacity $H_j$ of \eqref{eq:Hj} is included in the energy per
site, so that the site constants travel with
the configurations when disk numbers differ.

Next, let $\mu_*\propto e^{h_*\cdot u-H_{ir}}$ be the centered law for $Z_{ir}$, where the centering field $h_*$ is chosen as in \eqref{eq:center} so that $\mu_*$ is centered,
and is extended by zero on translations (Section~\ref{a:X1}). Let
$F_*=\log\int e^{h_*\cdot u-H_{ir}}$ be its free energy. By Section~\ref{a:X1},
$F_*-\log(2\pi N)$ is the centered free energy \eqref{eq:center} on the torus
of $N$ sites. Directly from the definitions of $\Phi$ and $\cD$, every law
$\nu$ for $Z_{ir}$ satisfies
\begin{equation}\label{bc:torusid}
 \Phi(\nu)=F_*-\cD(\nu\mid\mu_*)-h_*\cdot\E_\nu u .
\end{equation}
This is the identity of Section~\ref{a:R0} with $h=h_*$.

The increments $D_eu$ and the contact factors $r_e$ depend on the orientations $Q_i$ (Section~\ref{a:R0}). For a physical replacement, the rotation is the constant $Q$ beyond radius $s/80$ in the actual integrals, and we take it
constant on the whole torus. Translation symmetry then gives $h_*=0$, as in
Section~\ref{a:R4}, so $F_*=\log Z_{ir}$. For an auxiliary replacement, by contrast, the actual rotations vary slowly. On the torus, we copy them through radius $12s$ and set
them equal to $Q$ elsewhere. The centering field then need not vanish, but it is
negligible by Lemma~\ref{bc:lem:tilt} below.

As in Proposition~\ref{prop:exchange} below, we fix the rotation $Q$, the shift and the translation cell, hence the affine lattice $P_{\rm aff}$ of
Lemma~\ref{ann:success}. Near the annuli, we describe all four configurations
by their scaled displacements from $P_{\rm aff}$ in the common axes of $Q$,
\[
 x_i=(\log z)Q^T\big(X_i-P_{\rm aff}(i)\big).
\]
This change of variables subtracts the same point $P_{\rm aff}(i)$ from the
position of site $i$ in all four integrals, and it has unit Jacobian for the
measure $(\log z)^2\,dX$ per center. Note that the displacement $x$ differs from the centered displacement $v$ of the tests by $O(1/s)$, so the conditions of Section~\ref{a:X2}
hold for $x$ whenever the tests are passed, with slightly different constants
(proof of Lemma~\ref{ann:success}). The exchanges of Section~\ref{strip} operate in
these coordinates. After each exchange, we return to positions.

\begin{lemma}\label{bc:lem:local}
Let $\mathcal U$ be the set of sites within distance $cs$ of $\mathcal Q_J$,
for a sufficiently small constant $c$.
\begin{enumerate}
\item On $\mathcal U$, the four integrals have the same sites, the same scaled
coordinates, the same constraints of Section~\ref{a:R0} and the same terms $W_T$ of
diameter at most $\sqrt s$. Moreover, there are no fixed sites, no frozen sets and no regions protected by earlier tests in $\mathcal U$.
\item The terms $W_T$ of diameter greater than $\sqrt s$ that meet
$\mathcal U$ have total size $O(s^{-2})$.
\item In either of the two exchanges of Section~\ref{a:X3}, suppose that the two configurations on the respective sides of the join have the prescribed data there, and that the bonds throughout the complete layer out to distance $2cs$ from $\mathcal Q_J$ have increments $Qb+O(L/\log z)$ and positive lower margins. Then, all the neighbor lists and exclusion conditions at the join hold.
\item In the auxiliary case, $G_v$ depends only on the lower margins of the
bonds crossing radius $80s$, and it equals one wherever the erasure factor
of the enclosure is positive.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Section~\ref{a:X2} the lattice sup radii of all the annuli lie in
$[s/10,s]$. Since $\supnorm n\le|B_0n|\le4\supnorm n$, the annuli lie in
$[s/10,4s]$ about the center, so $\mathcal U$ lies in $[s/20+cs,5.5s]$ when
$c$ is small. On the other hand, the inner frozen sets and the regions of earlier
tests lie inside radius $s/20$ (Section~\ref{ann:tests} and the proof of
Lemma~\ref{ann:success}). For physical replacements, moreover, case~3 of
Section~\ref{ann:tests} excludes auxiliary frozen sets from $D_{\rm ins}\supset\mathcal U$.
This leaves a free layer of width at least $cs$ on either side of
$\mathcal U$, inside the clean annulus of the enclosure. Fixed sites do not
occur there either: for auxiliary replacements $\bar\chi=0$ when the tests
meet fixed sites (Section~\ref{ann:tests}), and, for physical replacements, the fixed
sites lie within $s/160$ (proof of Lemma~\ref{ann:success}). The rotations agree, moreover, by the choice made above. Finally, a term $W_T$ of diameter at most $\sqrt s$ meeting $\mathcal U$ lies within $cs+\sqrt s<2cs$ of $\mathcal Q_J$, where the
same agreement holds, so it is evaluated on identical local data in all four
integrals.

(2) By \eqref{eq:small} with $a=8$, the terms of diameter greater than
$\sqrt s$ containing a given site have total size at most $s^{-4}$, and
$\mathcal U$ has $O(s^2)$ sites.

(3) We take $c$ small enough for the preceding proof of (1) to apply out to distance $2cs$ from $\mathcal Q_J$. Every bounded path needed to determine a list at the join then stays in this layer, so the accumulated error along such a path is $O_{\ell_0}(L/\log z)=o(\delta)$, and the lists keep the original tolerance. Moreover, the retained layers on the two sides and the separation by the curves of Section~\ref{tl:sec-replace} exclude unlisted centers, as in the compatibility check of Section~\ref{a:O3}. Lemma~\ref{tl:lem-preserve} now reduces exclusion at the join to the bond inequalities. These hold because $Q_e^TD_eX=b+\zeta_e/\log z$ and $n_b\cdot b=2$, so that $|D_eX|\ge n_b\cdot Q_e^TD_eX=2+g_e/\log z>2$ when the lower margin $g_e$ is positive.

(4) By definition, $G_v=\prod_e\phi(4g_e/\alpha-1)$ over the bonds crossing
radius $80s$. Where the erasure factor is positive, every lower margin in
the auxiliary band $D=[s/20,88s]$ exceeds $12\alpha$ (Section~\ref{ann:tests}). For the bonds crossing radius $80s$, this gives $4g_e/\alpha-1>1$, so each factor
equals one.
\end{proof}

A connected set $T$ that meets both sides of a strip of some $\mathcal Q_l$
meets that strip, because no bond crosses a whole strip. If its diameter is
at most $\sqrt s$, it is covered by part~(1) of the lemma; otherwise it is
covered by part~(2). In the two exchanges below, the reference measures, constraints and site constants travel with the configurations, even for different disk numbers, and the long terms change the energy by $O(s^{-2})$. Outside the strips, the bonds of the layer of part~(3) carry the factor $r_e$ in each input, because the layer has no frozen sets, by the proof of part~(1); hence, their increments are $Qb+O(L/\log z)$, with positive lower margins. In the strips, the interpolation of Section~\ref{strip} keeps the same two properties. Therefore, part~(3) applies. The bonds crossing radius $80s$ stay fixed, and in the first exchange we require $G_v=1$ there under the input law with the actual boundary condition.

The frozen bonds $\widehat J\subset E_f$ remaining after Proposition~\ref{cor:descend} carry $I_e(1-r_e)$ instead of $r_e$. Their increments are therefore not controlled by the smooth wall potentials, and we fix them by conditioning before Proposition~\ref{prop:exchange} is applied. To set up coordinates for this, we fix the rotations before expanding \eqref{eq:split} (see Section~\ref{geom:frames}), and we choose a spanning forest of the graph of frozen bonds as follows. We start with the pairwise disjoint selected bonds of $J$, whose ends are free, and extend them to a spanning forest of the graph of free--free frozen bonds. In each connected component touching prescribed sites, we choose \emph{one} frozen bond to a prescribed site and use that site as the root; in each remaining component, we choose one free root. Free vertices that are isolated in this graph but have a frozen bond to a prescribed site are included in this procedure. Equivalently, the prescribed sites are identified with one another before the forest is completed, and on each retained bond the actual prescribed endpoint is used; for instance, on a path $p,x,q$ with $p$ and $q$ prescribed and $x$ free, only one of the two increments is independent.

In these coordinates, every frozen constraint that was not chosen, including the bonds to additional prescribed sites, is a function of the retained increments: its increment is determined by the path to the chosen root and by the prescribed positions. For a component with no prescribed endpoint, the free root position remains a variable. Proceeding from the roots to the leaves, we replace each nonroot free position by one scaled increment; with respect to the scaled volume measures, the matrix of this change of variables is triangular with orthogonal diagonal blocks, so its absolute determinant is one. Moreover, a free--free component with $n\ge2$ vertices has at most $3n$ bonds and retains $n-1\ge n/2$ of them, so at least $|J|/6$ independent bonds remain, including the selected ones. The extra bonds to prescribed sites cost at most $O(D)$ dimensions in the physical interior, which is covered by the allowance $CD\log\log z$; at the artificial clean boundary, there are no such surviving bonds. Finally, the frozen components lie inside radius $s/20$, so each exchange moves them as a block together with the interior.

\subsection{The centering field on the auxiliary torus}\label{str:torus}

This subsection concerns auxiliary replacements only; for physical ones
$h_*=0$. On the auxiliary torus, the copied orientations slightly break the symmetry, so the centering field $h_*$ need not vanish. We show that its effect is
negligible.

We put $Q_0=Q$. Recall that the auxiliary erasure requires $(\log z)|Q_x-Q|\le2r^{-1000}$ at
the sites concerned (Section~\ref{ann:tests}). Since $r=10^{-5}s$, all copied orientations satisfy $|Q_i-Q_0|\le Cs^{-1000}/\log z$. Next, let $F^{(0)}$ be the centered free energy \eqref{eq:center} on the same torus with every rotation equal to
$Q_0$ and every parameter at its lattice value. This is the symmetric torus
of Section~\ref{a:R4} at spacing $2a_j$, and its centering field vanishes.

\begin{lemma}\label{bc:lem:tilt}
In the auxiliary case:
\begin{enumerate}
\item $|F_*-\log(2\pi N)-F^{(0)}|\le Cs^{-998}$. Changing the rotations from
$Q_0$ to the copied ones, at fixed parameters, changes the normalized
gradient of the free energy by at most $C\eps^{-4}s^{-999}/\log z$.
\item $\|h_*\|_\infty\le Cs^{-14}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We pass from the symmetric torus to the actual one by two interpolations. The copied orientations enter the torus integral in two ways. First, they appear in the increments
$D_eu=Q_e^T(Q_ju_j-Q_iu_i)$. Second, they shift the parameters: with mean
positions $a_jQ_0i$, the scaled bond vector is
\[
 \zeta_e=(\log z)\big(Q_e^TD_eX-b\big)=(\log z)(a_j-1)b+(\log z)a_j(Q_e^TQ_0-I)b+D_eu .
\]
Hence, the vector offsets are shifted from their lattice values $(\log z)(a_j-1)b$ by
$(\log z)a_j(Q_e^TQ_0-I)b$, and the matrix arguments of the terms $W_T$ become
$(\log z)(Q_i^TQ_k-I)$ instead of zero. Accordingly, we pass from $F^{(0)}$ to $F_*-\log(2\pi N)$ in two stages. First, we deform the increments by the
interpolation of Section~\ref{str:all}, in which the angles $B_e$ vanish because the
reference rotation is constant. Then, we shift the parameters linearly.

Both interpolations are small. Indeed, the remaining angles $H_e$ of Section~\ref{str:all} are of order $s^{-1000}/\log z$ and vanish beyond radius $12s$, so their $\ell^2$ norm is
$O(s^{-999}/\log z)$. Similarly, the parameter shifts are $O(s^{-1000})$. Their components
along $n_b$, which are the changes of $c_e$, are only $O(s^{-2000}/\log z)$: if
$\varphi_e$ is the angle of $Q_e^TQ_0$, then
$n_b\cdot(Q_e^TQ_0-I)b=2(\cos\varphi_e-1)=O(\varphi_e^2)$.

This controls the values of the free energy. Along either interpolation, centering makes the
derivative of the centering field drop out, so $\dot F=-\E_\mu\dot H_P$ and
$|\dot F|\le\|\dot H_P\|_2$ (Section~\ref{a:R3}). By the derivative bounds of
Theorem~\ref{reg:main} for $V$ and $C_\alpha$, the bound $|Du|_\infty\le CL$ on
the support, the inequality $\eps^{-2}L\le \log z$ and \eqref{eq:small} for the
terms $W_T$, these sizes give $\|\dot H_P\|_2\le Cs^{-998}$.
Integrating over both interpolations then proves the first claim of~(1).

The gradient is controlled in the same way. Indeed, both bounds in \eqref{reg:hess} together bound the absolute value of the quadratic form; polarizing them along the first interpolation, with rescaled directions and row norms $a_e=|H_e|$, bounds the change of the normalized gradient by $C\eps^{-4}\|H\|_{\ell^2}\le C\eps^{-4}s^{-999}/\log z$.

It remains to bound the centering field. Differentiating the centering condition
$\E_\mu u=0$ along an interpolation gives
$\Cov(u)\,\dot h_*=\Cov(u,\dot H_P)$. Hence,
\[
 \Var(\dot h_*\cdot u)=\Cov(\dot h_*\cdot u,\dot H_P)
 \le\sqrt{\Var(\dot h_*\cdot u)\,\Var(\dot H_P)},
 \quad\text{so}\quad \Var(\dot h_*\cdot u)\le\Var(\dot H_P).
\]
We claim that $\Var(\dot h_*\cdot u)\ge c\|\dot h_*\|_\infty^2$. To prove the claim, let $i$ be a site with $|(\dot h_*)_i|=\|\dot h_*\|_\infty$, and let $\tau$ translate site
$i$ by a small fixed distance $\eta$ in the direction of $(\dot h_*)_i$,
projecting off translations. Since the centering field has no component along
translations, $\ell=\dot h_*\cdot u$ satisfies
$\ell\circ\tau=\ell+a$ with $a=\eta\|\dot h_*\|_\infty$. By the argument
preceding \eqref{reg:tiny}, on an event $G$ of probability at least $1/2$ the
walls incident to $i$ remain flat along this translation, and the density
ratio of $\mu$ under $\tau$ is bounded below by a constant $c_1\in(0,1]$. If
$\Var\ell<a^2/16$, then by Chebyshev's inequality the set
$A=G\cap\{|\ell-\E\ell|<a/2\}$ has probability at least $1/4$, and $\tau$ maps
it into $\{\ell-\E\ell\ge a/2\}$. That set therefore has probability at least
$c_1/4$, which gives $\Var\ell\ge c_1a^2/16$. In either case,
$\Var\ell\ge c_1a^2/16$, proving the claim.

Combining the two inequalities, $\|\dot h_*\|_\infty\le C\|\dot H_P\|_2\le
Cs^{-998}$. Integrating along the interpolations from the symmetric torus,
where $h_*=0$, gives~(2) with much room to spare.
\end{proof}

In summary, Lemma~\ref{bc:lem:tilt}(1) allows us to replace the constant-rotation
integral by $F_*-\log(2\pi N)$. Part~(2) is used in the proof of Proposition~\ref{prop:exchange} to control the centering field terms in
\eqref{bc:torusid}.

\subsection{Exchanging interiors}\label{a:X3}

We now carry out the comparison. It uses two exchanges, which serve different
purposes. The first exchange produces a configuration that is admissible after the
replacement with the actual boundary condition. The second, in turn, produces a configuration on the complete torus whose relative entropy bounds the
transport distance appearing in the error of the first.

By Lemma~\ref{s7:torus-lemma}, there is an
event $\mathcal G$ with $\mu_*(\mathcal G)\ge1-Cs^{-600}$ on which
\eqref{tra:path}, the site bound and margins at least $cs^{-p}$ at all
crossing bonds hold, for every shift. Let $Y$ have the law $\mu_*(\,\cdot\mid\mathcal G)$. It is a law for $Z_{ir}$, and
\begin{equation}\label{bc:DY}
 \cD(Y\mid\mu_*)=-\log\mu_*(\mathcal G)\le Cs^{-600}.
\end{equation}

We restate the result of Section~\ref{strip} in the form used here.
To this end, we write $S^-_k$ and $S^+_k$ for the inner and the outer strip of
$\mathcal Q_k\setminus\mathcal Q_{k-1}$.

\begin{lemma}\label{bc:lem:strip}
Let $1\le k\le J$. Let $\Sigma$ be either the outer strip $S^+_k$, in which
case $\mathcal R$ denotes the region enclosed by $\Sigma$, or both strips
$S^-_k\cup S^+_k$, in which case $\mathcal R=\mathcal Q_{k-1}$. We use the convention for the factor $f$ of Section~\ref{a:O3} and the graph and boundary compatibility of Sections~\ref{a:O3} and~\ref{sec:coordinates}. Let $U_1$ and $U_2$ be laws for $Z_1$ and $Z_2$, respectively, of finite entropy and expected energy; for $Z_{oa}$, the energy in $\Phi$ is $H_{oa}$, with the factor $f$ omitted. Let $Z_{1\leftarrow2}$ be the integral that agrees with $Z_2$ on $\mathcal R$ and with $Z_1$ elsewhere, and define $Z_{2\leftarrow1}$ symmetrically. We use the following two cases. \begin{itemize} \item For $\Sigma=S_k^+$, $(Z_1,Z_2)=(Z_{oa},Z_{ir})$ and $(Z_{1\leftarrow2},Z_{2\leftarrow1})=(Z_{ia},Z_{or})$. In the auxiliary case, we assume that under $U_1$ every lower margin crossing radius $80s$ is at least $\alpha/2$ almost surely; then $G_v=1$ on the resulting configuration with the actual boundary condition. \item For $\Sigma=S_k^-\cup S_k^+$, $(Z_1,Z_2)=(Z_{or},Z_{ir})$ and $(Z_{1\leftarrow2},Z_{2\leftarrow1})=(Z_{or},Z_{ir})$; only $\mathcal Q_{k-1}$ is exchanged across these strips, and neither integral contains $G_v$. \end{itemize} In both cases, assume that
\begin{enumerate}
\item $U_1$ and $U_2$ satisfy the site bound of Section~\ref{a:X2};
\item under $U_1$ and $U_2$, every bond crossing an edge of $\Sigma$ has
margin at least $cs^{-p}$;
\item $U_2$ satisfies \eqref{tra:path}.
\end{enumerate}
Then, there are laws $U_1'$ for $Z_{1\leftarrow2}$ and $U_2'$ for
$Z_{2\leftarrow1}$ with the following properties. The restriction of $U_1'$
to $\mathcal R$ has the same law as the restriction of $U_2$, and its
restriction to the complement of $\mathcal R\cup\Sigma$ has the same law as
that of $U_1$. The same holds for $U_2'$ with $U_1$ and $U_2$ interchanged.
Moreover,
\begin{equation}\label{bc:stripcost}
 \Phi(U_1)+\Phi(U_2)-\Phi(U_1')-\Phi(U_2')\le
 C\big[(\omega+N_0^{-2})A_k(U_1,U_2)+M_k(U_1,U_2)+s^{-2}\big].
\end{equation}
Here $A_k(U_1,U_2)$ is the minimum of $\E\|D(U_1-U_2)\|^2$ over couplings,
with the norm summed over the bonds of $\mathcal Q_k$. The block term
$M_k(U_1,U_2)$ is the sum of $s_k^{-2}|B|\,\E|(U_1)_B|^2$ and
$s_k^{-2}|B|\,\E|(U_2)_B|^2$ over the blocks $B$ of $\Sigma$, where the
subscript $B$ denotes the average over the block.
\end{lemma}

\begin{proof}
This is the construction of Section~\ref{strip} at length $s$, with Gaussian mass
$m=0$ and mean correction $\mathbf a_i=0$, as specified there for the
comparison of boundary conditions. Specifically, the restrictions of $U_1$ and $U_2$ to $\Sigma$ are coupled optimally for the norm $\|\cdot\|_K$, and the rest of the
two configurations is sampled conditionally independently. On $\Sigma$,
\[
 U_1'=U_1+\lambda(U_2-U_1),\qquad U_2'=U_2-\lambda(U_2-U_1),
\]
where the fraction $\lambda$ of Section~\ref{strip} is built from the margins of
$U_2$. It increases across $\Sigma$, from nearly zero at the edge away from
$\mathcal R$ to nearly one at the edge facing $\mathcal R$. On $\mathcal R$, the two configurations are exchanged, and elsewhere they are kept.
Moreover, Lemma~\ref{bc:lem:local} provides the agreement of the integrals near $\Sigma$
that Section~\ref{strip} requires. Then, \eqref{tra:cost} gives \eqref{bc:stripcost}
with $s^{-24}$ in place of $s^{-2}$, and the long terms of
Lemma~\ref{bc:lem:local}(2) change the energies by $O(s^{-2})$.
\end{proof}

Note that, at every site, $U_1'$ is a convex combination of $U_1$ and $U_2$, so it
satisfies the site bound whenever $U_1$ and $U_2$ do.

We can now state and prove the main estimate of this section.

\begin{proposition}\label{prop:exchange}
Fix an enclosure, a rotation $Q$, a successful shift and a translation cell, as
in Section~\ref{a:T2}; for a physical replacement, fix also the exterior $e$ of
Section~\ref{a:O3}. Let $0\le f\le1$ be such that $fe^{-H_{oa}}$ has bounded support
and finite positive mass $Z_f=\int fe^{-H_{oa}}$. Suppose that the normalized
law $X$, with density $fe^{-H_{oa}}/Z_f$, almost surely satisfies the
conditions of Section~\ref{a:X2} at length $s$ for the fixed shift: the site bound,
the block bounds \eqref{eq:test} and margins at least $cs^{-P_0}$ at all crossing bonds. Suppose also the graph and boundary compatibility of Sections~\ref{a:O3} and~\ref{sec:coordinates}, and, in the auxiliary case, that $f$ is supported where every lower margin crossing radius $80s$ is at least $\alpha/2$. (In our application, this follows from the $12\alpha$ test; the first exchange leaves that layer fixed, so that $G_v(X')=1$, while in the physical procedure $G_v=1$ identically.) Then, $Z_{ia}>0$, and there is a law $\Pi$ for $Z_{or}$ such
that
\begin{enumerate}
\item inside the inner boundary of $\mathcal Q_J$, the restriction of $\Pi$ has
the law of the restriction of $X$;
\item outside the outer boundary of $\mathcal Q_J$, the restriction of $\Pi$ has
the law of the restriction of $Y$;
\item with a constant $C$ that does not depend on $\rho$ (for $z$ large
depending on $\rho$),
\begin{equation}\label{eq:exchange}
 \log\frac{Z_f}{Z_{ia}}\;\le\;\Phi(X)-\log Z_{ia}\;\le\;\Phi(\Pi)-F_*+CT .
\end{equation}
\end{enumerate}
\end{proposition}

Thus, up to the factor $e^{CT}$, the weight of the old configurations
relative to $Z_{ia}$ is bounded by a quantity computed entirely with the
reference boundary condition. More precisely, the first part of \eqref{eq:exchange} is the variational form of the left side of \eqref{bc:heuristic}. Similarly, the right side is the variational form of $\log(Z_{or}/Z_{ir})$, and $\Pi$ keeps the interior
of $X$, including all its defects. Finally, the hypotheses on $X$ are exactly what the tests guarantee
(Lemma~\ref{ann:success}).

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llcccccc@{}}
\toprule
 & law for & In & $S^-_{l-1}$ & $\mathcal Q_{l-2}$ & $S^+_{l-1}$ & $S^+_l$
 & Out\\
\midrule
$X$ & $Z_{oa}$ & $X$ & $X$ & $X$ & $X$ & $X$ & $X$\\
$Y$ & $Z_{ir}$ & $Y$ & $Y$ & $Y$ & $Y$ & $Y$ & $Y$\\
\midrule
\multicolumn{8}{@{}l}{\emph{First exchange: $(X,Y)$ across $S^+_l$,
exchanging everything inside it}}\\
$X'$ & $Z_{ia}$ & $Y$ & $Y$ & $Y$ & $Y$ & $Y\!\rightsquigarrow\!X$ & $X$\\
$Y'$ & $Z_{or}$ & $X$ & $X$ & $X$ & $X$ & $X\!\rightsquigarrow\!Y$ & $Y$\\
\midrule
\multicolumn{8}{@{}l}{\emph{Second exchange: $(Y',\widehat Y)$ across
$S^\pm_{l-1}$, exchanging $\mathcal Q_{l-2}$}}\\
$\Pi_l$ & $Z_{or}$ & $X$ & $X\!\rightsquigarrow\!\widehat Y$ & $\widehat Y$
 & $\widehat Y\!\rightsquigarrow\!X$ & $X\!\rightsquigarrow\!Y$ & $Y$\\
$\widetilde Y_l$ & $Z_{ir}$ & $\widehat Y$ & $\widehat Y\!\rightsquigarrow\!X$
 & $X$ & $X\!\rightsquigarrow\!\widehat Y$ & $\widehat Y$ & $\widehat Y$\\
\bottomrule
\end{tabular}
\caption{The two exchanges in the proof of Proposition~\ref{prop:exchange},
showing, region by region from the center outward, which law each
configuration agrees with. ``In'' is the region enclosed by
$\mathcal Q_{l-1}$; it contains the defects and the inner strips of levels
$\ge l$. ``Out'' is everything outside $S^+_l$. An entry
$U\!\rightsquigarrow\!V$ denotes the interpolation of Section~\ref{strip}, from $U$
on the inner side to $V$ on the outer side. In column Out, $X$ stands for the
actual boundary condition and $Y,\widehat Y$ for the torus. The defects are
present exactly in the rows with $X$ in column In.}
\label{bc:tab:exchanges}
\end{table}

\begin{proof}
The first inequality is elementary. Since $X$ has density $fe^{-H_{oa}}/Z_f$,
\[
 \Phi(X)=\HH(X)-\E_XH_{oa}=\log Z_f-\E_X\log f\ge\log Z_f ,
\]
because $f\le1$. The rest of the proof concerns the second inequality. For orientation, we follow Table~\ref{bc:tab:exchanges} throughout.

We begin with the coupling costs. For $0\le k\le J$, let $A_k$ be the minimum of
$\E\|D(X-Y)\|^2$, summed over the bonds of $\mathcal Q_k$, over all couplings
of $X$ and $Y$. Note that $A_k$ is nondecreasing in $k$. Since both laws satisfy
the site bound $|x_i|\le Cs^{.04}$ on the $O(s^2)$ sites of $\mathcal Q_J$, we
have $A_J\le Cs^{2.08}$.

The first exchange produces a law for $Z_{ia}$. To this end, we fix $2\le l\le J$. We apply Lemma~\ref{bc:lem:strip} with $k=l$ to $(U_1,U_2)=(X,Y)$, with
$\Sigma=S^+_l$ and $\mathcal R$ the region enclosed by it. Its hypotheses hold: $X$ satisfies the site bound and has margins at least
$cs^{-P_0}\ge cs^{-p}$ by assumption, and $Y$ satisfies all three conditions
on $\mathcal G$. Exchanging the interiors turns the old interior with the
actual boundary condition, and the complete torus, into the ideal interior
with the actual boundary condition, and the old interior with the torus
outside. Hence, the lemma yields a law $X'$ for $Z_{ia}$ and a law $Y'$ for
$Z_{or}$ with
\begin{equation}\label{bc:first}
 \Phi(X)+\Phi(Y)-\Phi(X')-\Phi(Y')\le
 C\big[(\omega+N_0^{-2})A_l+M_l(X,Y)+s^{-2}\big].
\end{equation}
On the support of $f$, the old crossing margins satisfy the erasure bounds, and the law $X'$ agrees there with $X$; hence, by Lemma~\ref{bc:lem:local}(4), $G_v(X')=1$ almost surely in the auxiliary case, so the factor $G_v$ of $Z_{ia}$ costs nothing.
By \eqref{bc:gibbs}, $\log Z_{ia}\ge\Phi(X')$. Moreover, the right side of \eqref{bc:first} is finite, $\Phi(X)$ and $\Phi(Y)$ are finite, and
$\Phi(Y')\le\log Z_{or}<\infty$. Hence, $\Phi(X')>-\infty$, and in particular
$Z_{ia}>0$.

We record the properties of $Y'$ needed next. On the region enclosed by
$S^+_l$, which contains $\mathcal Q_{l-1}$, we have $Y'=X$ exactly. Moreover, the sites of $S^+_l$ within $\sqrt s$ of its inner edge are moved, relative to $X$, by
$O(s^{-2p})$ (Section~\ref{strip}). Therefore, the bonds crossing the outer boundary of
$\mathcal Q_{l-1}$ keep at least half their margin under $Y'$. Finally, $Y'$
satisfies the site bound, being a convex combination of $X$ and $Y$ at every
site.

The second exchange produces a law for $Z_{ir}$ that remembers the interior of $X$. Let $\widehat Y$ have the same law as $Y$.
We apply Lemma~\ref{bc:lem:strip} with $k=l-1$ to $(U_1,U_2)=(Y',\widehat Y)$,
with $\Sigma=S^-_{l-1}\cup S^+_{l-1}$ and $\mathcal R=\mathcal Q_{l-2}$. Its hypotheses hold by the properties of $Y'$ just recorded, because the edges of these strips are boundaries
of $\mathcal Q_{l-1}$ and $\mathcal Q_{l-2}$, where $Y'=X$ up to the small
movement just described. This exchange only swaps the contents of the annulus
$\mathcal Q_{l-2}$, on which $Z_{or}$ and $Z_{ir}$ agree by
Lemma~\ref{bc:lem:local}. It therefore yields a law $\Pi_l$ for $Z_{or}$, which
keeps the interior of $X$, and a law $\widetilde Y_l$ for $Z_{ir}$, which
coincides in law with $X$ on $\mathcal Q_{l-2}$. Since $Y'=X$ on
$\mathcal Q_{l-1}$ and $\widehat Y$ has the law of $Y$, we have
$A_{l-1}(Y',\widehat Y)=A_{l-1}\le A_l$ and
$M_{l-1}(Y',\widehat Y)=M_{l-1}(X,Y)$. Hence,
\begin{equation}\label{bc:second}
 \Phi(Y')+\Phi(\widehat Y)-\Phi(\Pi_l)-\Phi(\widetilde Y_l)\le
 C\big[(\omega+N_0^{-2})A_l+M_{l-1}(X,Y)+s^{-2}\big].
\end{equation}

Next, we bound the error terms. Since $N_0^{-2}\le L^{-1.3}$ and
$\omega=o_z(L^{-2})$ (Section~\ref{a:R0}), we have
$\omega+N_0^{-2}=o_z(1)/L$. By Lemma~\ref{s7:torus-lemma}(c), the block bounds \eqref{eq:test} for $X$ and the block second moments of $Y$
give $M_l(X,Y)+M_{l-1}(X,Y)\le C(1+l)^CT$. Since $T\ge1$ for large $z$, the
terms $s^{-2}$ can be absorbed. Altogether, the right sides of \eqref{bc:first} and \eqref{bc:second} together are therefore at most
$C(1+l)^CT+o_z(1)A_l/L$.

We now combine the two exchanges. First, we add \eqref{bc:first} and \eqref{bc:second}; the term $\Phi(Y')$ cancels. Next, we use $\Phi(X')\le\log Z_{ia}$, and apply \eqref{bc:torusid} to the three laws $Y$, $\widehat Y$ and
$\widetilde Y_l$ for $Z_{ir}$. Then, the terms $F_*$ combine to a single $-F_*$, and
\eqref{bc:DY} bounds $\cD(Y\mid\mu_*)=\cD(\widehat Y\mid\mu_*)$. Moreover, the centering field terms vanish for physical replacements, where the centering field itself vanishes. For auxiliary replacements, all three laws $Y$, $\widehat Y$ and $\widetilde Y_l$ satisfy $|u_i|\le Cs^{.04}$ on all of $\mathcal Q_J$, including both strips of the second exchange, by the site bounds and because the interpolated configurations are convex combinations of the inputs at every site. Outside $\mathcal Q_J$, all three restrictions have the same law, and there Lemma~\ref{s7:torus-lemma}(a) and $\mu_*(\mathcal G)\ge1/2$ give first absolute moments at most $C\sqrt{1+\log s}$. Since the torus has $O(s^2)$ sites and $\|h_*\|_\infty\le Cs^{-14}$ by Lemma~\ref{bc:lem:tilt}(2), the sum of the absolute values of the three centering field terms is at most
\[
 Cs^{-14}s^2\big(s^{.04}+\sqrt{1+\log s}\big)=O(s^{-1}).
\] Writing
\[
 \Delta_l=\Phi(X)-\log Z_{ia}+F_*-\Phi(\Pi_l),
\]
we obtain
\begin{equation}\label{bc:Delta}
 \Delta_l\le C(1+l)^CT+\frac{o_z(1)}{L}\,A_l-\cD(\widetilde Y_l\mid\mu_*).
\end{equation}
The last term has a favorable sign: it is the gain from the second exchange.

The gain from the second exchange controls the coupling cost. By Section~\ref{a:R2}, the
transport inequality \eqref{reg:func} gives
$\inf\E\|D(\nu-\mu_*)\|^2\le CL\,\cD(\nu\mid\mu_*)$ for every law $\nu$ for
$Z_{ir}$, the infimum being over couplings. (Translations do not affect
$\|D\cdot\|$, and projecting off translations does not increase relative
entropy, Section~\ref{a:X1}.) The restriction of $\widetilde Y_l$ to
$\mathcal Q_{l-2}$ has the law of the restriction of $X$, and restricting a
coupling to the bonds of $\mathcal Q_{l-2}$ does not increase its cost. The
triangle inequality through $\mu_*$ and \eqref{bc:DY} therefore give
\[
 A_{l-2}\le CL\big(\cD(\widetilde Y_l\mid\mu_*)+\cD(Y\mid\mu_*)\big)
 \le CL\big(\cD(\widetilde Y_l\mid\mu_*)+Cs^{-600}\big).
\]
Inserting this into \eqref{bc:Delta} gives, for some constant $C_1>0$,
\begin{equation}\label{bc:Delta2}
 \Delta_l\le C(1+l)^CT+\frac1L\Big(o_z(1)\,A_l-\frac{1}{C_1}A_{l-2}\Big)
 \qquad(2\le l\le J).
\end{equation}

It remains to match the levels: the positive term in \eqref{bc:Delta2} involves $A_l$, while the negative one involves $A_{l-2}$. To match them, we average over $l$ with the weights $\pi_l=2^{-l}/\sum_{k=2}^J2^{-k}$, $2\le l\le J$.
They satisfy $\pi_l\le4\cdot2^{-l}$ and $\pi_l=\pi_{l-2}/4$ for $l\ge4$.
Discarding the negative terms with $l=2,3$, we obtain
\[
 \sum_{l=2}^J\pi_lA_{l-2}\ge\sum_{l=4}^J\pi_lA_{l-2}
 =\frac14\sum_{k=2}^{J-2}\pi_kA_k .
\]
Hence,
\[
 \sum_{l=2}^J\pi_l\Delta_l\le CT\sum_{l=2}^J\pi_l(1+l)^C
 +\frac1L\Big(\sum_{l=2}^{J-2}\Big(o_z(1)-\frac1{4C_1}\Big)\pi_lA_l
 +o_z(1)\big(\pi_{J-1}A_{J-1}+\pi_JA_J\big)\Big).
\]
For $z$ large the first sum in the parentheses is nonpositive. By the bound on $A_J$, the remaining terms are at most $C2^{-J}A_J\le Cs^{-13}\cdot s^{2.08}$, because
$2^{-J}\le s^{-13}$ for $J=13\lceil\log_2 s\rceil$. Since also
$\sum_l\pi_l(1+l)^C\le C$, we get $\sum_l\pi_l\Delta_l\le CT+C\le 2CT$.

To conclude, we choose $l$ maximizing $\Phi(\Pi_l)$, that is,
minimizing $\Delta_l$, and put $\Pi=\Pi_l$. Then,
$\Delta_l\le\sum_k\pi_k\Delta_k\le 2CT$, which is the second inequality in
\eqref{eq:exchange}. Moreover, the region inside the inner boundary of $\mathcal Q_J$ is contained in the region enclosed by $\mathcal Q_{l-1}$, where $\Pi_l=Y'=X$.
Similarly, the region outside the outer boundary of $\mathcal Q_J$ lies outside $S^+_l$,
where $\Pi_l=Y'=Y$. By the restriction properties in
Lemma~\ref{bc:lem:strip}, this proves~(1) and~(2). Finally, the constants in the error bounds and in the averaging depend only on the fixed constants of the construction, provided $z$ is
large depending on $\rho$, which proves the claim about $C$.
\end{proof}

\begin{remark}\label{bc:rem:why}
The first exchange alone gives
$\Phi(X)-\log Z_{ia}\le\Phi(Y')-F_*+C(1+l)^CT+o_z(1)A_l/L$, with $Y'$ a law for
$Z_{or}$. This is the desired inequality except for the term $A_l/L$, which
measures how far $X$ is from a typical torus configuration on the annulus. However, the site bound only gives $A_l\le Cs^{2.08}$, which is far too large. The second exchange, by contrast, has a cost of the same form, but it also produces the complete-torus
law $\widetilde Y_l$, which contains the annulus $\mathcal Q_{l-2}$ of $X$. If
$X$ is atypical there, then $\widetilde Y_l$ has large relative entropy with
respect to $\mu_*$. By \eqref{bc:torusid}, this relative entropy enters
\eqref{bc:Delta} with a favorable sign, and, by the transport inequality, it
controls $A_{l-2}$. Finally, the mismatch of levels, $A_l$ against $A_{l-2}$, is resolved by the geometric average over $l$. This is the reason for providing
the tests with many nested annuli.
\end{remark}

\section{The integral at the mean positions}\label{sec:trial}

This section computes the free-energy cost of a defect. Specifically, the answer is Proposition~\ref{prop:absolute}: a law on configurations whose mean
positions are strained, or which contain bad centers or empty space, has
``entropy minus expected energy'' smaller than that of a perfect crystal of
the same area by a definite positive amount. Everything else in the section, then, is preparation for its proof.

At every round, the induction must show that
the configurations a replacement removes weigh exponentially less than the
ones it puts in their place. This is the Minlos--Sinai bound
\eqref{eq:single}. Section~\ref{sec:exchange} then reduces it to a variational problem. Recall that, for a probability density $\nu$ and an energy $H$, we write
$\Phi(\nu)=\HH(\nu)-\E_\nu H$ (entropy minus expected energy,
Section~\ref{a:R0}). Let $X$ be the normalized law of the configurations to be removed, restricted to one enclosure, rotation, shift and translation cell,
and let $Z_f$ be its total weight, as in Proposition~\ref{prop:exchange}.
That proposition constructs a law $\Pi$ on
configurations of a \emph{torus}: the region of the replacement, with its
old interior, continued periodically by a triangular lattice. This law $\Pi$ equals $X$ inside and a sample of the perfect torus outside, and
\begin{equation}\label{s10:fromexchange}
 \log\frac{Z_f}{Z_{ia}}\;\le\;\Phi(\Pi)-F_*+CT .
\end{equation}
Here $Z_{ia}$ is the integral after the replacement, $F_*$ is the free energy of the complete (defect-free) torus, and $T=\rho m_j$ is the test
threshold of Section~\ref{a:X2}, which is small compared with the gains below.
Similarly, the upper bound on the free energy of rhombi with free boundary needs
the same kind of estimate for a normalized restriction of the rhombus
integrand. This
section bounds the right-hand side of \eqref{s10:fromexchange}, and its
rhombus analogue.

To analyze it, let $Y=\E_\Pi X$ be the mean positions, and write each configuration as
$Y$ plus a fluctuation. A deformation of the mean positions has two
competing effects. On the one hand, lengthening a bond on average loosens its contact constraint, so the fluctuations have more room and the free volume
grows. By the stiffness estimate of Section~\ref{sec:displacements},
the free volume is concave in the bond lengths: its gain is at most
linear, with a definite correction that is quadratic for small
deformations and linear for large ones. On the other hand, the mean
positions still form a packing, so stretched bonds, bad centers and empty
space all use up area, which at pressure $p_j$ costs weight; the cost of
stretching is again linear to first order. However, the lattice spacing was chosen in Section~\ref{sec:pressure} so that these two linear effects
are identical. Thus, at the optimal spacing, stretching the bonds of a
triangular crystal gains exactly as much fluctuation entropy as it
costs in pressure--area work, to first order, and two kinds of cost remain. First, strain is penalized at second order, because the fluctuation entropy is strictly concave in the bond lengths. Second, bad centers and empty space are penalized directly, because they waste area without any entropy gain. Proposition~\ref{prop:absolute} makes this quantitative,
uniformly over all possible mean configurations, however non-uniform or
defective; in the auxiliary setting, the reference is the perfect torus,
and only the strain term appears.

One more point needs care. The smooth contact factors $r_e$ of \eqref{eq:split} are defined with the local orientations $Q_i$ of the lattice, which express physical displacements in lattice coordinates. Moreover, the expansion \eqref{eq:split}, and with it the freezing of bonds, happens \emph{before} the law $\Pi$ exists. Hence, the orientations may not
depend on $\Pi$ or on $Y$. They must be fixed in advance, from the graph,
the fixed positions and earlier observations, and still be good for every
mean configuration that can arise later. ``Good'' means two things: bond
vectors measured in these orientations must be controlled by the bond lengths,
and neighboring orientations must be close. Accordingly, Section~\ref{geom:frames} constructs such orientations.

\subsection{Setting and standing assumptions}\label{s10:setting}
We first collect the setting in which Proposition~\ref{prop:absolute} is stated, together with the results of earlier sections that its proof uses. The subscript $\beta\in\{\ar,\pr\}$ records which of two situations we are
in. Throughout, the graph of bonds, the periodic images, the fixed positions,
the surviving frozen sets and the orientations are fixed.

In the \textbf{auxiliary setting} ($\beta=\ar$), we are given a complete
lattice torus of $N$ sites, spacing $2a_j$ and rotation $Q_0$, coming from an
auxiliary replacement (Sections~\ref{sec:coordinates} and~\ref{str:torus}). In this setting, there are no bad centers and no fixed sites, and the area is exactly $V=Nv_*a_j^2$. Moreover, the orientations $Q_i$ are copied from the actual configuration and differ from $Q_0$
by $O(R^{-1000}/\log z)$ (Section~\ref{str:torus}).

In the \textbf{physical setting} ($\beta=\pr$), we are given either the \textbf{periodized replacement} obtained by continuing a physical replacement as in
Lemma~\ref{ann:success} (the old configuration, with its bad centers, inside,
and the affine lattice $P_{\rm aff}$, continued periodically, outside), or a
\emph{rhombus} with free boundary, spanned by equally scaled basis vectors,
as needed for the upper bound on the pressure. Here, there are fixed sites:
the bad centers, a layer of fixed width around them (Section~\ref{a:G2}), and, for
the rhombus, a layer along the free boundary. Moreover, errors of size $C_z\times(\text{free perimeter})$ are allowed throughout and are not
written.

In the auxiliary setting and on the periodized replacement, $\Pi$ is the law of Proposition~\ref{prop:exchange} for the
integral $Z_{or}$. On the rhombus, by contrast, it is the normalized restriction of the rhombus
integrand to one part of the decomposition used in
Proposition~\ref{prop:induct}. Two kinds of variables are held fixed or
restricted.
\begin{enumerate}[label=(\roman*)]
\item \emph{Frozen increments.} Let $\widehat J\subset E_f$ be the frozen
bonds that remain after Proposition~\ref{cor:descend}. Before Proposition~\ref{prop:exchange} is applied, we condition on the increments of the forest of Section~\ref{sec:coordinates}: in each free--free component, exactly one frozen bond to a prescribed site is retained if any exist, and otherwise one free root position is kept. The retained increments and the prescribed positions determine the increment of every frozen bond, so all frozen differences are fixed.
\item \emph{Restricted margins.} A set $I$ of margins, coming from the events of Section~\ref{a:M2} through which classes survive, is restricted to intervals of lengths $w_i<1$, $i\in I$. Moreover, the restriction is not changed by the exchange of Proposition~\ref{prop:exchange}. In addition, every selected margin has a free endpoint that is not an endpoint of a frozen bond, that is, it lies off the forest of conditioned frozen bonds, together with a unit displacement direction of this endpoint that changes the margin at unit speed and no other selected margin. (The endpoint may lie in a frozen walk set or in a set $V_\beta$ created after the observation; such sets carry factors but impose no equality constraint on positions.)

\end{enumerate}
Put
\[
 q=|\widehat J|+|I| .
\]

Next, let $\cJ$ be entropy minus expected energy of $\Pi$ in the \emph{remaining}
coordinates, that is, all coordinates except the tree increments of (i).
The energy consists of
\begin{itemize}
\item $-\log r_e$ on every unfrozen free bond;
\item the interactions $W_T$;
\item the Gaussian translation penalty of Section~\ref{a:X1}, when it is present;
\item in the physical setting, the term $-H_j$ per site, so that entropy minus energy contains $+NH_j$, consistent with \eqref{s10:reduced}. The same constant is included in $F_*$.
\end{itemize}
Frozen bonds carry no smooth potential: once their increments are fixed,
their factor $I_e(1-r_e)$ is a constant. Bonds in $E_p$ (both ends fixed), on the other hand, are hard constraints that hold on the support. In the auxiliary setting and on the periodized replacement, $\cJ$ is the
quantity $\Phi(\Pi)$ of \eqref{s10:fromexchange} for the conditional law. On the rhombus, finally, if $\Pi=fe^{-H}/Z$ with $0\le f\le1$, then
$\cJ=\log Z-\E_\Pi\log f\ge\log Z$, so an upper bound on $\cJ$ bounds the
restricted rhombus integral $Z$ (with equality when $f$ is an indicator).

The proof uses the following results, in the form stated here.
\begin{enumerate}
\item\label{s10:R-contact} \emph{Contact factors}, \eqref{eq:split}. For a
bond $e=(i,j)$ with lattice vector $b$ and a configuration $X$, put
\[
 \zeta_e=(\log z)\big(Q_e^TD_eX-b\big),\qquad g_e=n_b\cdot \zeta_e,\qquad
 r_e=\phi(g_e/\eps)\prod_{d\in\cS}\phi\big(2-2\,n_d\cdot \zeta_e/L\big),
\]
where $\phi$ is a smooth distribution function, $0$ on $(-\infty,0]$ and
$1$ on $[1,\infty)$. Moreover, exclusion across $e$ is the condition
$g_e\ge-|\zeta_e|^2/(4\log z)$. If $r_e>0$, then $g_e>0$ and $n_d\cdot \zeta_e<L$ for
all six $d$, so $|\zeta_e|\le2L/\sqrt3$. Unfrozen free bonds carry the
factor $r_e$; frozen ones carry $I_e(1-r_e)$.
\item\label{s10:R-packing} \emph{Area per disk}, Lemma~\ref{lem:packing}.
The Voronoi cell of a center $p$, intersected with the disk of radius
$2/\sqrt3$ about $p$, has area $v_*+u_p$ with
$u_p\ge c\sum_{2<|p-x|<2+\eta}(|p-x|-2)$; and
$\sum_{q\in B_{C_{\rm pk}}(p)}u_q\ge c\delta$ if $p$ is a bad center, for a constant $C_{\rm pk}$ depending only on $\ell_0$.
\item\label{s10:R-charts} \emph{Preservation of the triangulation},
Section~\ref{geom:charts}. For configurations with the given graph, the lattice
triangles keep disjoint interiors and the same union. In particular, the
set of points at distance $>4$ from all centers is the same for all of
them. Moreover, geometric rigidity \cite[Theorem~3.1]{FJM} holds on squares and disks
uniformly in their size.
\item\label{s10:R-derivs} \emph{The displacement integral}, Section~\ref{a:R0} and
Section~\ref{a:R3}. For displacements $u$ (with $u_i=0$ at fixed sites, or
$\sum_iQ_iu_i=0$ on a complete torus) and
$D_eu=Q_e^T(Q_ju_j-Q_iu_i)$, the energy with parameters $P$ is
\[
 H_P(u)=\sum_{e\in E_f}V\big(c_e+n_b\cdot D_eu\big)
 +\sum_\alpha C_\alpha\big(q_\alpha+\ell_\alpha(D_eu)\big)+\sum_TW_T ,
\]
where $\alpha=(e,d)$ runs over bonds $e\in E_f$ and the six $d\in\cS$,
$\ell_\alpha(\zeta)=n_d\cdot\zeta$, $V(s)=-\log\phi(s/\eps)$ and
$C_\alpha(r)=-\log\phi(2-2r/L)$. Moreover, the interactions $W_T$ take vector arguments $p+D_eu$ and matrix arguments, each with its own offset. Both
wall potentials are convex and monotone. Here, $V$ is nonincreasing, vanishes for $s\ge\eps$ and is $+\infty$ for $s\le0$. Similarly, $C_\alpha$ is nondecreasing, vanishes for $r\le L/2$ and is $+\infty$ for $r\ge L$. The centered free energy is given by the variational formula \eqref{eq:center}:
\begin{equation}\label{s10:variational}
 F(P)=\min_h\log\int e^{h\cdot u-H_P(u)}\,du
 =\max\big\{\HH(\nu)-\E_\nu H_P:\ \E_\nu u=0\big\}.
\end{equation}
Its derivatives satisfy
\[
 c_0\le F_{c_e}\le C,\qquad|F_{q_\alpha}|\le Ce^{-cL},\qquad
 \|F_{p_T}\|\le Cw_T .
\]
Normalized norms $\|\cdot\|_{\rm n}$ weight the three kinds of parameters
by $1$, $L^{-1}$, $w_T^{1/4}$, and derivatives by the dual factors $1$,
$L$, $w_T^{-1/4}$. We also use the curvature bound \eqref{reg:hess} and the
force bound \eqref{reg:forces}. Finally, the small interactions satisfy \eqref{eq:small}: for all fixed $a,b>0$,
$\sup_i\sum_{T\ni i}(1+\diam T)^a\sqrt{w_T}=o((\log\log z)^{-b})$.
\item\label{s10:R-global} \emph{Concavity estimate} \eqref{eq:global}. If
$c+h>0$ and $q+k<L$ coordinatewise, $|k_\alpha|\le6L$, and $\sigma$
satisfies the derivative bounds of item~\ref{s10:R-derivs}, then
\[
 F(P+x)\le F(P)+\sigma\cdot x-c\sum_e\psi(h_e)
 +C\Big(\|\nabla_{\rm n}F(P)-\sigma_{\rm n}\|^2+L^{-2}\|k\|^2
 +\sum_{T,i}\sqrt{w_T}\,\psi(l_{Ti})\Big),
\]
where $x=(h,k,l)$ changes the lower parameters $c_e$, the upper parameters
$q_\alpha$, and the offsets in the interactions $W_T$ (individual shifts
$l_{Ti}$).
\item\label{s10:R-squares} \emph{Covering squares}, Section~\ref{geom:cover}. The
free sites and their edges are covered by lattice squares $S$ of side
$r\asymp1+\eta d_i$ ($d_i$ = distance to the fixed sites), with fixed
enlargements $S^+$ of bounded overlap. Moreover, there are $O(N_r)$ squares per dyadic scale, so at most $C\mathfrak B_0$ squares in all.
\item\label{s10:R-interp} \emph{Interpolating the orientations}, Section~\ref{str:all}
and Lemma~\ref{str:korn}, recalled in Section~\ref{a:F2}.
\item\label{s10:R-flat} \emph{Free energy on general domains},
Proposition~\ref{tra:flat}. With ordinary lattice differences,
$|F(P)-N_ff_j(\mu)|+\eps^4\|\nabla_{\rm n}F(P)-\sigma^0_{\rm n}\|^2\le
CL^2\mathfrak B_0$, including derivatives that rotate individual increments.
\item\label{s10:R-pressure} \emph{Pressure and spacing},
Section~\ref{sec:pressure}. $p_j=\max_\mu(H_j+f_j(\mu))/(v_*(1+\mu/\log z)^2)$ is
attained at $\mu=s_j$, and stationarity gives
\begin{equation}\label{s10:stationary}
 \tfrac16 f_j'(s_j)=\frac{2a_jp_j}{\sqrt3\,\log z},\qquad
 p_jv_*a_j^2=H_j+f_j(s_j).
\end{equation}
Moreover, $v_*p_j/\log z\to1$, $|f_j|\le C$, and
$F_{\ell,j}(\mu)=\ell^2f_j(\mu)+O(L^C\log\ell)$ by \eqref{eq:flat}.
\item\label{s10:R-trans} \emph{Gaussian translation}, Section~\ref{a:X1}. On a
complete torus of $n$ sites, $F_*$ exceeds the centered free energy
\eqref{eq:center} by $\log(2\pi n)$.
\end{enumerate}

\subsection{Mean positions and how far they are from a lattice}\label{a:F1}

The cost of the defects is computed at the mean positions of the law $\Pi$. To this end, let $Y=\E_\Pi X$, computed in the fixed periodic images, and $a=a_j$. Moreover, the orientations $Q_i$ are fixed throughout. Their construction is postponed to
Section~\ref{geom:frames}; until then we use only that they are deterministic orientations, chosen before $\Pi$, with $Q_e$ the midpoint of the shorter arc
from $Q_i$ to $Q_j$.

\begin{lemma}\label{s10:means}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item On every unfrozen free bond $e$, $\Pi$-almost surely
$D_eX=Q_e(b+\zeta_e/\log z)$ with $|\zeta_e|\le2L/\sqrt3$ and $n_b\cdot \zeta_e>0$.
Consequently, $|D_eY-Q_eb|\le CL/\log z$ and $n_b\cdot Q_e^TD_eY>2$, so
$|D_eY|>2$.
\item Increments of frozen bonds, and positions of fixed sites, are the
same for $Y$ as for every configuration in the support of $\Pi$.
\item $Y$ satisfies the local fitting conditions of Section~\ref{a:G2} with tolerance $C\delta$ and the same coordinate systems. (This weaker conclusion, together with the unchanged neighborhoods of the bad centers, which are fixed, is all that is used for the mean configuration.) Its triangles are
positively oriented with disjoint interiors, and $Y$ is a packing.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The energy contains $-\log r_e$, so $r_e>0$ almost surely. By item~\ref{s10:R-contact}, $r_e>0$ forces $g_e=n_b\cdot \zeta_e>0$ (from the factor
$\phi(g_e/\eps)$) and $|\zeta_e|\le2L/\sqrt3$ (from the six upper factors).
Because the orientation $Q_e$ is deterministic, $X\mapsto n_b\cdot Q_e^TD_eX$ is
linear, and $n_b\cdot Q_e^TD_eX=2+n_b\cdot \zeta_e/\log z>2$ almost surely. Moreover, taking expectations preserves the strict inequality. Cauchy--Schwarz then gives
$|D_eY|\ge n_b\cdot Q_e^TD_eY>2$.

(b) These variables are fixed by the conditioning.

(c) As stated after Lemma~\ref{tl:lem-preserve}, the listed tests with tolerance $\delta$ are retained in the exact integral. Thus, the configurations satisfy the prescribed local fits, and for the mean we need only the tolerance $C\delta$. By (a) and (b), the increments of $Y$ differ from those
of any such configuration by $O(L/\log z)$ on unfrozen bonds and not at all
elsewhere. Since $L/\log z\ll\delta$, the conditions hold for $Y$ with tolerance
$C\delta$, and Section~\ref{geom:charts} gives the remaining assertions.
\end{proof}

This is the first place where it matters that the orientations are fixed in
advance: averaging preserves exclusion only because the constraint
$n_b\cdot Q_e^TD_eX>2$ is linear in $X$ for a deterministic $Q_e$.

\label{s10:def-deform} Next, for a bond $e=(i,j)$ with lattice vector $b$, put
\[
 s_e=(\log z)\big(|D_eY|-2a\big),\qquad d_e=(\log z)\big(Q_e^TD_eY-ab\big)\quad(e\in E_f).
\]
Thus, $s_e$ is the change in length and $d_e$ the change in the bond vector,
measured in the bond's orientation, both in units of $1/\log z$. Note that the quantity $s_e$ depends only on $Y$; $d_e$ depends also on the orientations.

These quantities are related by the following elementary inequalities.

\begin{lemma}\label{s10:elementary}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For $e\in E_f$, $s_e\ge n_b\cdot d_e$ and
$4a(s_e-n_b\cdot d_e)=(|d_e|^2-s_e^2)/\log z$.
\item For every bond, $s_e\ge-2s_j\ge-C$ and $|s_e|\le C\delta \log z$. For
$e\in E_f$, $|d_e|\le C\log z$, and $|d_e|\le CL$ if $e$ is not frozen.
\item $s_e^2/\log z\le C\delta\,\psi(s_e)$.
\item On every lattice triangle, $\log z\,e_Y\le C\max|s_e|$, the maximum being
over its three edges.
\item For $y,x\in\R$, $C\ge1$ and $h\ge1$: $\psi(Cx)\le C^2\psi(x)$;
$\psi(y+x)\le4(\psi(y)+\psi(x))$; $\min(h^2,x^2)\le h\,\psi(x)$;
$|x|\le1+\psi(x)$; $\psi$ is $2$-Lipschitz; the function $\Psi(x)=|x|-1+(1+|x|)^{-1}$ is convex and satisfies $\Psi\le\psi\le2\Psi$; and $\Psi(x_1+\dots+x_m)\le m\sum_l\Psi(x_l)$ for
$x_l\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $Q_e^TD_eY=ab+d_e/\log z$, $|b|=2$ and $n_b\cdot b=2$,
\[
 |D_eY|\ge n_b\cdot Q_e^TD_eY=2a+n_b\cdot d_e/\log z ,
\]
which is the inequality. Squaring both expressions for the length, we obtain
\[
 (2a+s_e/\log z)^2=|D_eY|^2=|ab+d_e/(\log z)|^2=4a^2+4a\,n_b\cdot d_e/\log z+|d_e|^2/(\log z)^2 .
\]
Expanding the left side and multiplying by $\log z$ gives the identity.

(ii) Exclusion $|D_eY|\ge2$ (Lemma~\ref{s10:means}) gives
$s_e\ge (\log z)(2-2a)=-2s_j$. Moreover, the fitting conditions give $|D_eY|=2+O(\delta)$, hence $|s_e|\le C\delta \log z$. Finally, all increments are bounded, so $|d_e|\le C\log z$, and Lemma~\ref{s10:means}(a) gives
$|d_e|\le|\zeta_e|_{\max}+2s_j\le CL$ on unfrozen bonds.

(iii) If $|s_e|\le1$, then $s_e^2/\log z\le\delta s_e^2$, because $\log z\ge1/\delta$.
If $|s_e|>1$, then $s_e^2/\log z\le|s_e|\cdot C\delta$ by (ii).

(iv) Let $b_1,b_2,b_3$ be the edge vectors of the triangle and
$G=(\nabla Y)^T\nabla Y$. Then, $b_k^TGb_k=|D_{e_k}Y|^2=4a^2+4as_k/\log z+s_k^2/(\log z)^2$.
Moreover, the three matrices $b_kb_k^T$ span the symmetric $2\times2$ matrices, so
these three numbers determine $G$ linearly, and $G=a^2I$ when all $s_k=0$.
Hence, $|G-a^2I|\le C\max|s_k|/\log z$. Finally, the triangle is positively oriented, so $\nabla Y=U\sqrt G$ with $U\in\mathrm{SO}(2)$, and
$e_Y\le|\sqrt G-aI|\le C|G-a^2I|$.

(v) These are elementary; we check the less obvious ones. For
$\psi(y+x)$ with $y,x\ge0$: if $y+x\le1$, use $(y+x)^2\le2y^2+2x^2$; if
$y\ge1$, then $y+x\le\psi(y)+\psi(x)+1\le2\psi(y)+\psi(x)$; if $y,x<1<y+x$,
then $\max(y,x)>1/2$ and $y+x\le2\max(y,x)\le4\max(y,x)^2$. Similarly, for $\min(h^2,x^2)\le h\psi(x)$, we treat $|x|\le1$, $1<|x|\le h$ and $|x|>h$
separately. Convexity of $\Psi(x)=|x|-1+(1+|x|)^{-1}$ is clear. Finally,
$\Psi(mx)\le m^2\Psi(x)$ for $m\ge1$, so by Jensen
$\Psi(\sum_lx_l)\le m^2\Psi(\frac1m\sum_lx_l)\le m\sum_l\Psi(x_l)$.
\end{proof}

The costs of the defects are measured by the following functionals. In the auxiliary setting, we put $D=\Xi_\fr=0$. Define
\begin{equation}\label{s10:costs}
 E_\ar=\sum_{E_f}\psi(s_e),\qquad
 E_\pr=E_\ar+\sum_{E_p}\psi(s_e)+\delta D\log z,\qquad
 E'=1+E_\beta+\Xi_\fr .
\end{equation}
Here, $E_\ar$ is the strain of the bonds with a free end. Similarly, $E_\pr$ adds the strain of the bonds between fixed sites and a cost $\delta\log z$ per bad center. Finally, $E'$ is the common scale of all error terms: an error of size $o_z(1)E'$ can always
be absorbed by the gain in Proposition~\ref{prop:absolute}.

\subsection{The main estimate}\label{s10:statement}

We can now state the bound on the variational functional at the mean positions.

\begin{proposition}\label{prop:absolute}
Under the standing assumptions of Section~\ref{s10:setting}, the auxiliary and
physical bounds are, respectively,
\begin{align}
 \cJ-F_*&\le C(1+q)-cE_\ar+\sum_{i\in I}\log w_i,\label{s10:abs-aux}\\
 \cJ-p_jV&\le C(1+q+\Xi_\fr+\mathfrak B)
 -c(E_\pr+V_\varnothing\log z)+\sum_{i\in I}\log w_i.\label{s10:abs-phys}
\end{align}
In physical replacements $F_*=p_jV+O(L^C\log R)$, by \eqref{eq:flat} and
Section~\ref{a:X1}, so \eqref{s10:abs-phys} also bounds $\cJ-F_*$ at this extra
cost.
\end{proposition}

In this bound, the negative terms are the costs of the defects at the mean positions:
strain, bad centers and empty area, together with a logarithmic gain for
each margin that was forced into a short interval. The positive term, in turn, is the price of the bookkeeping: one unit for each variable that was
conditioned on or restricted, one unit for each earlier observation
(each forces a constant orientation on its region), and a boundary error,
which is affordable in physical rounds because it is small compared with
the required gains there (Lemma~\ref{lem:scales}).

The proof, given in Section~\ref{s10:proof}, has four ingredients. First,
independent noise added to the fixed and restricted coordinates turns $\cJ$
into a functional on the full space, at a cost $O(q)$, and produces the
gain $\sum_I\log w_i$. Second, written in terms of fluctuations about $Y$,
the constraints look like those of a perfect lattice whose parameters are
shifted by an amount $x$ built from $s_e$, $d_e$ and the orientations, so that
the variational formula \eqref{eq:center} bounds the result by $F(P+x)$.
Third, the concavity estimate \eqref{eq:global} applies; it needs two
inputs, namely that the orientations control $d_e$ and their own variation
(Section~\ref{geom:frames}), and that $F(P)$ and its gradient are close to their
perfect-lattice values (Section~\ref{a:F2}). Fourth, the linear term turns out to
be $\frac16f_j'(s_j)\sum_es_e$, and subtracting $p_j/\log z$ times the area
bound of Section~\ref{geom:volume} cancels it by \eqref{s10:stationary}. On the auxiliary torus, the linear term is instead small, by
Lemma~\ref{geom:v2}.

\subsection{The area at the mean positions}\label{geom:volume}
The proof of Proposition~\ref{prop:absolute} combines an area estimate with the free-energy estimates of Sections~\ref{sec:displacements} and~\ref{sec:pressure}. We begin with the area. The next lemma is the ``area'' half of the mechanism: stretched bonds,
bad centers and empty space make the area exceed that of a perfect crystal
with the same number of sites.

\begin{lemma}\label{geom:v2}
Up to an error of $C\log z$ times the free perimeter,
\begin{equation}\label{eq:volume}
 (\log z)(V-v_*Na^2)\ge c(\log z)(\delta D+V_\varnothing)+
 \frac{2a}{\sqrt3}\sum_{E_f}s_e+c\sum_{E_p}\psi(s_e)
 -C\delta\sum_{E_f}\psi(s_e)-CD .
\end{equation}
On the auxiliary torus, in each of the three bond directions $b$,
\[
 0\le\sum_{e\parallel b}s_e\le C\delta E_\ar .
\]
\end{lemma}

Note that the coefficient $2a/\sqrt3$ is exact; this is what makes the cancellation
with \eqref{s10:stationary} possible. Moreover, only the bonds in $E_f$ carry a linear term. For bonds between fixed sites, a cruder bound suffices, since there
are only $O(D)$ of them.

\begin{proof}
We begin by assigning a cell to each center. To this end, fix a radius $C_1\ge\max(C_{\rm pk},\ell_0)$, with
$C_{\rm pk}$ from item~\ref{s10:R-packing} and $\ell_0$ the radius of the
neighborhood condition, and take the fixed layer around bad centers wider than
$C_1+4$ (possible by Section~\ref{a:G2}). We call a center \textbf{near} if it lies
within $C_1$ of a bad center and \textbf{regular} otherwise. A free site is then
farther than $C_1+4$ from every bad center, so every bond in $E_f$ joins two
regular sites. For a center $y$ of $Y$, let
\[
 \mathcal C_y=\mathrm{Vor}(y)\cap B(y,\rho_y),\qquad
 \rho_y=\begin{cases}2/\sqrt3,& y\text{ near},\\ 2a/\sqrt3,& y\text{ regular},
 \end{cases}
\]
where $\mathrm{Vor}(y)$ is the Voronoi cell of $y$ in the packing $Y$.
Recall that Voronoi cells are disjoint. Moreover, a cell of a regular site lies inside the six lattice triangles around it, since their union contains the disk whose radius is the inradius of the hexagon they form, which is at least $\sqrt3-C\delta>2a/\sqrt3$ (the actual bonds may be slightly shorter than $2a$, so the larger radius $\sqrt3a$ is not available). Similarly, a cell of a near site lies within $2/\sqrt3$ of a
fixed center. In both cases, the cell lies within distance four of a center,
and, by item~\ref{s10:R-charts}, the region at distance $>4$ from all centers is
the same for $Y$ as for the configurations it averages. Hence,
\begin{equation}\label{s10:cellsum}
 V\ge\sum_y|\mathcal C_y|+V_\varnothing ,
\end{equation}
up to a strip along a free boundary, which is the allowed perimeter error.
It remains to bound $(\log z)\sum_y(|\mathcal C_y|-v_*a^2)$ from below.

Consider first the cells of near centers. Since near centers and their neighbors are fixed, $Y$ coincides there with the original configuration, and item~\ref{s10:R-packing} applies: $|\mathcal C_y|=v_*+u_y$ with $u_y\ge0$. We split each $u_y$ in two halves. For the first halves, every center within $C_{\rm pk}$ of a bad center is near, so the second statement of item~\ref{s10:R-packing} involves only near
cells; since each center lies within $C_{\rm pk}$ of boundedly many
bad centers, the first halves sum to at least $c\delta D$. For the second
halves, recall that bonds join centers satisfying the neighborhood
condition, so every bond has length $2+O(\delta)<2+\eta$. The first statement of item~\ref{s10:R-packing} then shows that the second halves give at
least $c\sum(|D_eY|-2)_+$, summed over the bonds at near centers; all of
these bonds lie in $E_p$. Moreover, changing the reference area from $v_*$ to $v_*a^2$ costs $v_*(a^2-1)=O(1/\log z)$ per cell, and there are $O(D)$ near
cells. Finally, for a bond, $(\log z)(|D_eY|-2)_+=(s_e+2s_j)_+$. If $s_e\ge1$, this is at least
$s_e=\psi(s_e)$. If $s_e<1$, then $\psi(s_e)\le C$, because $s_e\ge-C$.
Either way, $c(s_e+2s_j)_+\ge c\psi(s_e)-C$. Altogether,
\begin{equation}\label{s10:near}
 (\log z)\sum_{y\text{ near}}\big(|\mathcal C_y|-v_*a^2\big)\ge
 c\delta D\log z+c\sum_{e\in E_p\text{ near}}\psi(s_e)-CD .
\end{equation}

Next, we treat the regular cells. To this end, let $y$ be regular, with six neighbors
$x_1,\dots,x_6$ at distances $l_k=2a+s_{e_k}/\log z$, and let $B$ be the disk of
radius $\rho=2a/\sqrt3$ about $y$. Moreover, any other center is at distance at least
$2\sqrt3\,a(1-C\delta)$, the next lattice distance up to the tolerance. Its
perpendicular bisector with $y$ is therefore at distance at least
$\sqrt3\,a(1-C\delta)>\rho$ from $y$, and misses $B$. Hence,
$\mathcal C_y=B\cap\bigcap_kH_k$, where $H_k$ is the half-plane of points
closer to $y$ than to $x_k$. Subtracting all six circular segments
$B\setminus H_k$, even where they overlap, gives
\[
 |\mathcal C_y|\ge|B|-\sum_{k=1}^6A(l_k/2),\qquad
 A(h)=\rho^2\arccos(h/\rho)-h\sqrt{\rho^2-h^2},
\]
where $A(h)$ is the area of the segment cut off by a chord at distance $h$
from the center. We need three facts about $A$, all direct computations
(see Figure~\ref{s10:fig}):
\begin{itemize}
\item $|B|-6A(a)=v_*a^2$. Indeed, $\arccos(a/\rho)=\pi/6$ and
$\sqrt{\rho^2-a^2}=a/\sqrt3$, so $6A(a)=\frac43\pi a^2-2\sqrt3a^2$, while
$|B|=\frac43\pi a^2$. (When the six chords are at distance $a$ and
$60^\circ$ apart, they bound the regular hexagon of area $2\sqrt3a^2$; but
the identity does not depend on the angles.)
\item $A'(h)=-2\sqrt{\rho^2-h^2}$, minus the chord length. Therefore,
$A'(a)=-2a/\sqrt3$: moving a chord outward by $dh$ adds the area of a thin
strip, chord length times $dh$.
\item $A''$ is bounded near $h=a$.
\end{itemize}
By Taylor's theorem,
$A(l_k/2)\le A(a)-\frac{a}{\sqrt3}(l_k-2a)+C(l_k-2a)^2$, and therefore
\begin{equation}\label{s10:regcell}
 (\log z)\big(|\mathcal C_y|-v_*a^2\big)\ge
 \frac{a}{\sqrt3}\sum_{k=1}^6s_{e_k}-\frac C{\log z}\sum_{k=1}^6s_{e_k}^2 .
\end{equation}

We now sum \eqref{s10:regcell} over regular sites. A bond in $E_f$ has two regular endpoints, so it appears twice, with total
coefficient $2a/\sqrt3$. By Lemma~\ref{s10:elementary}(iii), its quadratic
error is at most $C\delta\psi(s_e)$. By contrast, a bond in $E_p$ with at least one regular endpoint appears with coefficient $a/\sqrt3$ or $2a/\sqrt3$. Since
$s_e\ge-C$, the same argument as for the near cells gives a contribution of at least
$c\psi(s_e)-C$. Moreover, there are $O(D)$ such bonds. Adding \eqref{s10:near} and
\eqref{s10:cellsum} (multiplied by $\log z$) proves \eqref{eq:volume}.

It remains to treat the two tori. For the periodized replacement, Lemma~\ref{ann:success}(c) gives, by continuation, a packing with the prescribed graph, periods and fixed centers. In the exchanged configuration, the old interior retains its listed tests, while the exchange layers and the outer lattice have increments $Qb+O(L/\log z)$ with positive lower margins, by the construction of Section~\ref{sec:exchange}. Thus, (H) holds on every triangle, and exclusion holds on every bond. Lemma~\ref{tl:lem-preserve}(a), (d) and~(e) then shows that the exchanged configuration is a packing, with the same union of triangles and the same set of points farther than four from all centers as the continuation. For the mean, we use Lemma~\ref{s10:means} and apply Lemma~\ref{tl:lem-preserve} again. We can therefore apply \eqref{s10:cellsum} on the torus without a perimeter error.

On the auxiliary torus, $V=Nv_*a^2$ exactly, there are no
bad centers and no empty space, and every bond is in $E_f$. To bound the directional sums, fix a direction $b$. Then, the bonds parallel to $b$ form closed lattice lines, and summing $D_eY$
along a line gives its period vector. Summing over all lines,
$\sum_{e\parallel b}D_eY=NaQ_0b$. Since $|D_eY|\ge(Q_0n_b)\cdot D_eY$,
\[
 \sum_{e\parallel b}|D_eY|\ge(Q_0n_b)\cdot NaQ_0b=2aN,
 \qquad\text{that is,}\qquad\sum_{e\parallel b}s_e\ge0 .
\]
On the other hand, \eqref{eq:volume} with $V=Nv_*a^2$ reads
$0\ge\frac{2a}{\sqrt3}\sum_es_e-C\delta E_\ar$. Hence, the sum over all three
directions is at most $C\delta E_\ar$, and so is each directional sum,
since all three are nonnegative.
\end{proof}

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1cm}
\begin{picture}(7.6,6.6)(-3.8,-2.9)
\thinlines
\qbezier(2.4,0)(2.4,0.9941)(1.6971,1.6971)
\qbezier(1.6971,1.6971)(0.9941,2.4)(0,2.4)
\qbezier(0,2.4)(-0.9941,2.4)(-1.6971,1.6971)
\qbezier(-1.6971,1.6971)(-2.4,0.9941)(-2.4,0)
\qbezier(-2.4,0)(-2.4,-0.9941)(-1.6971,-1.6971)
\qbezier(-1.6971,-1.6971)(-0.9941,-2.4)(0,-2.4)
\qbezier(0,-2.4)(0.9941,-2.4)(1.6971,-1.6971)
\qbezier(1.6971,-1.6971)(2.4,-0.9941)(2.4,0)
\thicklines
\qbezier(2.4,0)(1.8,1.0392)(1.2,2.0785)
\qbezier(1.2,2.0785)(0,2.0785)(-1.2,2.0785)
\qbezier(-1.2,2.0785)(-1.8,1.0392)(-2.4,0)
\qbezier(-2.4,0)(-1.8,-1.0392)(-1.2,-2.0785)
\qbezier(-1.2,-2.0785)(0,-2.0785)(1.2,-2.0785)
\qbezier(1.2,-2.0785)(1.8,-1.0392)(2.4,0)
\thinlines
\put(0,0){\circle*{0.12}}
\put(-0.35,-0.35){$y$}
\qbezier[22](0,0)(0,1.04)(0,2.0785)
\put(-0.32,1.0){$a$}
\qbezier[26](0,0)(0.6,1.0392)(1.2,2.0785)
\put(0.72,0.72){$\rho$}
\qbezier[18](-0.81,2.2585)(0,2.2585)(0.81,2.2585)
\put(0.95,2.32){\small moved by $\tfrac12dl_k$}
\put(0,2.5){\vector(0,1){0.75}}
\put(0.12,3.05){\small towards $x_k$}
\put(-3.75,2.65){\small segment $B\setminus H_k$}
\qbezier(-2.0,2.55)(-1.2,2.35)(-0.45,2.2)
\put(2.55,-0.9){\small $B$, radius}
\put(2.55,-1.3){\small $\rho=2a/\sqrt3$}
\end{picture}
\caption{A regular cell (from the proof of Lemma~\ref{geom:v2}). The
disk $B$ about $y$, and the chords cut by the perpendicular bisectors of the
six bonds at $y$. When every bond has length $2a$ the chords are at distance
$a$ and bound a regular hexagon of area $v_*a^2$. Lengthening the bond to
$x_k$ by $dl_k$ moves its chord outward by $\frac12dl_k$, adding a strip of
area $\approx(\text{chord})\cdot\frac12dl_k=\frac{a}{\sqrt3}\,dl_k$. Each
bond is shared by two cells, which gives the coefficient $2a/\sqrt3$ in
\eqref{eq:volume}.}\label{s10:fig}
\end{figure}

\subsection{Choosing the orientations before freezing bonds}\label{geom:frames}
Next, we construct the orientations $Q_i$, which the area estimate above and the comparison below take as given. The orientations enter the energy through $D_eu=Q_e^T(Q_ju_j-Q_iu_i)$ and through
the matrix arguments $(\log z)(Q_i^TQ_k-I)$ of the interactions $W_T$. As
explained at the beginning of this section, they must be chosen from data available
before the expansion \eqref{eq:split}: the graph, the periodic images, the fixed positions and the prescribed observations. In return, they must satisfy,
for \emph{every} mean configuration $Y$ that can arise (with $E'$ computed
from that $Y$),
\begin{align}
 \sum_{E_f}\min(|d_e|^2,h^2)&\le ChE'\qquad(h\ge1),\label{eq:fixedstrain}\\
 \sum_{i\sim k}\psi((\log z)|Q_i-Q_k|)+
 \int\psi\big(\log z\,\dist(\nabla Y,a_j\mathrm O(2))\big)&\le CE',\label{eq:frames}
\end{align}
in common coordinates, with affine interpolation on lattice triangles. On
auxiliary tori, moreover, the $Q_i$ differ from the constant orientation $Q_0$ by
$O(R^{-1000}/\log z)$.

Informally, the first estimate says that the full bond vectors $d_e$,
measured in the orientations, are controlled by the strain. This matters because
the area (Lemma~\ref{geom:v2}) only sees the lengths $s_e$, while the upper
constraints and the $W_T$ see the vectors $d_e$. The truncation at $h$ is
needed because $d_e$ can be of order $\log z$ on a few bonds. Similarly, \eqref{eq:frames} says that the orientations vary slowly and that $Y$ is close to a similarity of
ratio $a_j$ in an integrated sense.

In this section, \eqref{eq:fixedstrain} controls the shifts of the upper
parameters and of the interaction offsets, and \eqref{eq:frames} controls
the matrix arguments of the interactions; both are used again when the
defects are summed.

\begin{proposition}\label{s10:frames}
There is a choice of orientations, depending only on the data above, for which
\eqref{eq:fixedstrain} and \eqref{eq:frames} hold for every $Y$ as in
Lemma~\ref{s10:means}.
\end{proposition}

The construction goes as follows. First, we pick a reference configuration $X$ of the sites that is nearly optimal for $\int\psi(e_X\log z)$. Next, we smooth it at the local scale $\eta d_i$ to obtain a configuration $Z$ and rotations $U_i$ that vary slowly. We then take $Q_i=U_i$, except on regions where earlier tests require a constant orientation. Finally, we compare the arbitrary mean $Y$ with $Z$. This difference is governed by an elliptic equation whose right-hand side is controlled by $e_Y+e_Z$. The proof
treats first the case with fixed sites, then the case without, and finally proves the two estimates.

\begin{proof}
We start from a reference configuration, that is, an assignment of a position to every site, interpolated affinely on lattice triangles. When there
are fixed sites, consider the configurations with the prescribed periodic images and fixed positions, with $e_X<C_0\delta$ everywhere, and, in replacements, with
$X=P_{\rm aff}$ beyond radius $5.6s$. This class is nonempty whenever the current part has positive weight: a successful test, continued as in Lemma~\ref{ann:success}(c), provides a feasible witness. (The initial physical configuration itself need not be affine beyond radius $5.6s$.) We choose $X$ in the class with
\[
 \int\psi(e_X\log z)\le1+\inf\int\psi((\log z)e_{X'}) ,
\]
and with rational values of the unconstrained coordinates. Because the constraint $e_X<C_0\delta$ is strict, such choices exist, and a fixed enumeration then makes $X$ a deterministic function of the prescribed data. The reference configuration and the arcs of rotations are fixed in this way before the joint auxiliary procedure is run; hence, two samples with the same prescribed data use the same orientations, even if they produce different means.

The reference configuration is as good as any mean: we claim
\begin{equation}\label{s10:Xgood}
 \int\psi(e_X\log z)\le CE'\qquad\text{for every admissible }Y .
\end{equation}
By Lemma~\ref{s10:means}(c), $e_Y\le C\delta$, so $Y$ belongs to the class of admissible configurations if $C_0$ is large, except that in replacements $Y$ need not equal
$P_{\rm aff}$ beyond $5.6s$. There, $\Pi$ is the torus law $\mu_*$
conditioned on an event of probability $1-O(s^{-600})$. The mean of $\mu_*$ is the affine lattice, and by Cauchy--Schwarz, Lemma~\ref{lem:R1} and the
Gaussian translation, the conditioning moves the means by at most
$C(\log z)^{-1}s^{-4}$. Resetting $Y$ to $P_{\rm aff}$ beyond $5.6s$ therefore
changes $\int\psi(e_Y\log z)$ by $O(1)$. (The annuli of
Proposition~\ref{prop:exchange} lie inside radius $5.5s$, so, beyond $5.6s$,
the law $\Pi$ is that of the torus sample.) It remains to bound
$\int\psi(e_Y\log z)$. On every lattice triangle,
Lemma~\ref{s10:elementary}(iv) and (v) give
$\psi(e_Y\log z)\le\psi(C\max_e|s_e|)\le C\sum_{e\subset\triangle}\psi(s_e)$,
the sum over the three edges. Each edge lies in $E_f$ or $E_p$ and belongs to at most two triangles. Summing the preceding upper bound over the triangles therefore gives
\[
 \int\psi(e_Y\log z)\le C\Big(E_\ar+\sum_{e\in E_p}\psi(s_e)\Big)\le CE' .
\]

Next, we smooth the reference configuration. We use the squares $S$ of side $r$ and their enlargements $S^+$ from item~\ref{s10:R-squares}, and put
\[
 b_S=\frac1{|S^+|}\int_{S^+}e_X ,
\]
the average deviation of $\nabla X$ from scaled rotations on $S^+$. We also fix a smooth radial probability density $f$ supported in the unit disk, and put
$f_\rho(x)=\rho^{-2}f(|x|/\rho)$ and $X_\rho=X*f_\rho$, the convolution
taken in lattice coordinates. At a site $i$, let $\rho_i=\eta d_i$.
\begin{itemize}
\item If $\rho_i\ge10$, put $Z_i=X_{\rho_i}(i)$ and let $U_i$ be the
rotation factor in the polar decomposition of $\nabla X_{\rho_i}(i)$.
\item If $\rho_i<10$, put $Z_i=X_i$. At a site with an incident physical triangle, let $U_i$ be the polar rotation of $\nabla X$ on one such triangle, chosen in a fixed order. A good site without such a triangle is fixed, and all six listed neighbors are fixed; then $U_i$ is the rotation sending the direction of its first listed nearest neighbor, in positively oriented lattice coordinates, to the direction of the corresponding fixed segment. A bad site has no bond and requires no rotation. \end{itemize} At the ends of a fixed--fixed bond, these choices agree to $O(\delta)$ in common axes. Indeed, a direction or triangle determined by fixed positions agrees to this accuracy with the original local fit. If the chosen triangle contains a free site, the fixed endpoint is within one step of a free site, and its entire incident star is present by the choice of $k_0$ in Lemma~\ref{tl:lem-fixed}; propagating along the triangles in this star to the fixed bond gives the same estimate, since the rotations of adjacent triangles agree on their common edge to $O(\delta)$.
We claim that on the triangles and edges incident to a site $i\in S$,
\begin{equation}\label{geom:polar}
 |\nabla Z-aU_i|+r|U_i-U_j|\le Cb_S .
\end{equation}

At bounded scales, the claim is elementary. When $r$ is bounded, adjacent triangles share an
edge, on which their affine maps agree. If $R_T$ denotes the rotation
factor on a triangle $T$, then $\nabla X|_T=aR_T+O(e_X|_T)$. Moreover, agreement along the common edge direction gives $|R_T-R_{T'}|\le C(e_X|_T+e_X|_{T'})$.
Chaining over the boundedly many triangles near $i$, we find that all quantities in
\eqref{geom:polar} are at most $C\sum_{T\subset S^+}e_X|_T\le C|S^+|\,b_S\le
Cb_S$. The same argument covers the transition between the two regimes,
where $\rho\approx10$: then $\nabla X_\rho$ is an average of $\nabla X$ over
boundedly many triangles, and, because $f$ is symmetric,
$X_\rho(j)-X_j=\int(X(j-y)-X(j)-\nabla X(j)\,y)f_\rho(y)\,dy$ is also at
most $C\sum_{T\subset S^+}e_X|_T$.

For large $r$, we apply geometric rigidity (item~\ref{s10:R-charts}) on $S^+$. It gives a rotation, which after rotating
physical coordinates we may take to be the identity, such that the
displacement $v=X-a\,\id$ satisfies
$\langle|\nabla v|^2\rangle_{S^+}\le C\langle e_X^2\rangle_{S^+}\le Cb_S$,
using $e_X\le C_0\delta$. Expanding
$(\nabla X)^T\nabla X=a^2I+2a\sym\nabla v+(\nabla v)^T\nabla v$, and using
$|(\nabla X)^T\nabla X-a^2I|\le Ce_X$, the strain $\Sigma=\sym\nabla v$
satisfies $|\Sigma|\le C(e_X+|\nabla v|^2)$. Hence,
\[
 \big\langle|\nabla v|^2+|\Sigma|\big\rangle_{S^+}\le Cb_S .
\]

It follows that the smoothed gradient is nearly a scaled rotation. Here, we use that the smoothing ball $B(i,\rho_i)$ lies in $S^+$ for $i\in S$, and that
$\rho_i\asymp r$; both hold by the choice of the fixed enlargement in
Section~\ref{geom:cover}. Since $f$ is radial, $(a\,\id)*f_\rho=a\,\id$, so
$\nabla X_\rho=aI+\nabla v*f_\rho$. Moreover, the kernel is bounded by $C\rho^{-2}$,
so the symmetric part of $\nabla v*f_\rho$ is at most
$C\langle|\Sigma|\rangle_{S^+}\le Cb_S$, and by Jensen
$|\nabla v*f_\rho|^2\le C\langle|\nabla v|^2\rangle_{S^+}\le Cb_S$. Finally, a matrix $aI+W$ with $W$ skew is within $C|W|^2$ of $a\,\mathrm{SO}(2)$.
Therefore, $\nabla X_\rho$ is within $Cb_S$ of $a\,\mathrm{SO}(2)$, and hence
within $Cb_S$ of $a$ times its own polar rotation factor.

Next, we bound the derivatives of the smoothing. The key identity expresses second
derivatives of $v$ through first derivatives of its strain:
\[
 \partial_{ij}v_k=\partial_i\Sigma_{jk}+\partial_j\Sigma_{ik}
 -\partial_k\Sigma_{ij}.
\]
(Here $v$ is only Lipschitz, so this holds in the sense of distributions;
$\Sigma$ is bounded.) Moving the outer derivative onto the kernel, the
spatial derivative of $\nabla X_\rho$ is bounded by
\[
 C\|\nabla f_\rho\|_\infty\int_{B_\rho}|\Sigma|
 \le\frac{C\langle|\Sigma|\rangle_{S^+}}{\rho}\le\frac{Cb_S}r .
\]
For the dependence on the radius, a direct computation gives
$\partial_\rho f_\rho=\rho\Delta g_\rho$, where
$g_\rho(x)=\rho^{-2}g(|x|/\rho)$, $g'(a)=-af(a)$ and $g$ has compact
support. Hence, $\partial_\rho X_\rho=\rho\,(\Delta v)*g_\rho$, since
$\Delta(a\,\id)=0$. Using $\Delta v_k=2\partial_j\Sigma_{jk}-\partial_k
\Sigma_{jj}$ and moving the derivatives onto $g_\rho$,
\[
 |\partial_\rho\nabla X_\rho|\le\rho\,C\rho^{-4}\!\int_{B_\rho}|\Sigma|
 \le\frac{Cb_S}r,\qquad
 |\partial_\rho X_\rho|\le\rho\,C\rho^{-3}\!\int_{B_\rho}|\Sigma|\le Cb_S .
\]

We can now prove \eqref{geom:polar}. First, the distance $d$ to the fixed sites is $1$-Lipschitz in graph distance, so $|\rho_i-\rho_j|\le\eta$ for neighbors.
By the bounds on the derivatives of the smoothing, $|\nabla X_{\rho_i}(i)-\nabla X_{\rho_j}(j)|\le Cb_S/r$. Next, the polar rotation factor is Lipschitz near $a\,\mathrm{SO}(2)$, so
$r|U_i-U_j|\le Cb_S$. For the first term, we write
\[
 Z_j-Z_i=\big[X_{\rho_i}(j)-X_{\rho_i}(i)\big]
 +\big[X_{\rho_j}(j)-X_{\rho_i}(j)\big].
\]
The first bracket is $\nabla X_{\rho_i}(i)(j-i)+O(b_S/r)$, and the second
is at most $\eta\,Cb_S$. Hence, $\nabla Z=\nabla X_{\rho_i}(i)+O(b_S)$ on
the triangle, and the near-rotation property of the smoothed gradient gives $|\nabla Z-aU_i|\le Cb_S$. This proves
\eqref{geom:polar}.

Consequently, a triangle with a free vertex satisfies \eqref{geom:polar} on a square covering that vertex and its incident bonds, while on all other triangles $Z=X$. Hence, $Z$ has positively oriented triangles, and, by item~\ref{s10:R-charts}, it preserves the triangulation. Moreover,
\[
 \int\psi(e_Z\log z)\le\int\psi(e_X\log z)+C\sum_Sr^2\psi(b_S\log z)\le CE' ;
\]
for the sum, we use Jensen's inequality for the convex function $\Psi\asymp\psi$, the bounded overlap of the enlarged squares $S^+$, and \eqref{s10:Xgood}. For later use, note also
\begin{equation}\label{s10:sumbS}
 \sum_Sr^2\psi(b_S\log z)\le CE' .
\end{equation}

We can now define the orientations. We put $Q_i=U_ie^{\ii\theta_i}$, with $\theta_i=0$
except in two kinds of regions where a constant orientation is required:
\begin{itemize}
\item the observation regions $D_{\rm det}$ of earlier physical tests,
enlarged by a margin. Those tests used a constant rotation
(Section~\ref{ann:tests}), so there we use any rotation within $1/(s\log z)$ of one of
the $U_i$ in the region;
\item in replacements, the region beyond radius $s/80$, where the current
test uses $Q_0$; there we set $Q_i=Q_0$.
\end{itemize}
At a bond, $Q_e$ is the midpoint of the shorter arc from $Q_i$ to $Q_j$. We
claim
\begin{equation}\label{geom:replace}
 \max_i|\theta_i|\le C\delta,\qquad\sum_i\psi(\theta_i\log z)\le CE' .
\end{equation}
We join each site of a region of scale $s$ to the site where its constant orientation was chosen, by a path of length $Cs$ inside the enlarged region. For the current replacement, we use an anchor in the affine part, where the entire smoothing ball is affine; when fixed sites exist, they lie in the core, the period is a fixed multiple of $s$, and $\eta$ can be chosen so small that a ball at a site well beyond $5.6s$ has this property. (The case without fixed sites is treated separately below.) All sites along the paths have $d_i\ge cs$. Since $d$ is $1$-Lipschitz and the paths have a common endpoint, the values of $d$ on their union are comparable. Hence, the squares used along these paths have comparable sides $r\ge c\eta s$, and only $O_\eta(1)$ such squares meet the region, by the disjoint smaller balls in the covering construction and packing in a neighborhood of diameter $O_\eta(r)$. We assign each bond of a path to an actual covering square containing its endpoint, where \eqref{geom:polar} has been proved, and sum the estimate over the bonds. This gives
\[
 |\theta_i|\le C_\eta\max_{S'}b_{S'}+\frac1{s\log z}\le C\delta .
\]
Summing over the $O(s^2)$ sites of the region, and using Lemma~\ref{s10:elementary}(v), the contribution of the region is at most $C_\eta s^2\sum_{S'}\psi(b_{S'}\log z)+C$. For a given square $S'$, all the regions using it lie within distance $C_\eta r_{S'}$ of it and have disjoint areas of order $s^2$, so $\sum s^2\le C_\eta r_{S'}^2$. Summing the areas first, and paying the additive constant once per observation, we obtain
\[
 \sum_i\psi(\theta_i\log z)\le C_\eta\sum_Sr^2\psi(b_S\log z)+C(\Xi_\fr+1).
\]
With \eqref{s10:sumbS}, this gives \eqref{geom:replace}. The argument uses \eqref{geom:polar} only on the squares where it was established, and it needs no upper bound of order $s$ on the distance to a fixed site.

On a torus without fixed sites, the construction is simpler: we take for $Z$ the affine configuration with gradient $aQ_0$, and $U_i=Q_0$; then
$e_Z=0$ and the quantities $b_S$ play no role (set $b_S=0$). In physical settings, $\theta_i\ne0$ only on earlier observation regions, where
$|\theta_i|\le1/(s\log z)$, so $(\log z)^2\sum_i\theta_i^2\le C\Xi_\fr$. In auxiliary comparisons, the orientations are copied and $(\log z)|\theta_i|\le CR^{-1000}$, so
$(\log z)^2\sum_i\theta_i^2\le CNR^{-2000}\le CR^{2-2000}$. In both cases,
$\sum_i\psi(\theta_i\log z)\le (\log z)^2\sum_i\theta_i^2\le CE'$.

It remains to prove the two estimates, beginning with \eqref{eq:frames}. First, for neighbors, $|Q_i-Q_k|\le|U_i-U_k|+|\theta_i|+|\theta_k|$. By \eqref{geom:polar},
$(\log z)|U_i-U_k|\le Cb_S\log z/r\le Cb_S\log z$ for a bond in $S$, and $S$ has $O(r^2)$ bonds. Therefore, the first sum in \eqref{eq:frames} is at most
$C\sum_Sr^2\psi(b_S\log z)+C\sum_i\psi(\theta_i\log z)\le CE'$ by \eqref{s10:sumbS}
and \eqref{geom:replace}. However, bonds between two fixed sites deep in the fixed layers are not covered by squares. There, we use the original neighbors:
neighboring orientations differ by $O(\delta)$, so each such bond costs at most
$\psi(C\delta\log z)\le C\delta\log z$, and there are $O(D)$ of them, for a total
$C\delta D\log z\le CE'$. Finally,
$\dist(\nabla Y,a\mathrm O(2))\le e_Y$, and we showed above that
$\int\psi(e_Y\log z)\le CE'$.

For \eqref{eq:fixedstrain}, we compare $Y$ with $Z$. On the image triangles of $Z$, define
\[
 \upsilon=\log z\,(Y-Z)\circ Z^{-1},
\]
and extend $\upsilon$ by zero across the fixed boundaries. This is consistent
because $Y=Z$ at fixed sites. On each image triangle, $\upsilon$ is affine, and
\[
 M:=\nabla(Y\circ Z^{-1})=\nabla Y(\nabla Z)^{-1}=I+\nabla\upsilon/\log z .
\]

The difference $\upsilon$ satisfies an elliptic equation. Indeed, in the plane, the cofactor $\cof M$ is linear in $M$, and $\cof M=M$ exactly when $M$ is a multiple of
a rotation. Put
\[
 W=\nabla\upsilon-\cof\nabla\upsilon=\log z\,(M-\cof M).
\]
The second equality uses linearity and $\cof I=I$. Since $\nabla Y$ is
within $e_Y$ of $a\mathrm{SO}(2)$ and $\nabla Z$ within $e_Z$, $M$ is within
$C(e_Y+e_Z)$ of a rotation, so
\[
 |W|\le C\log z\,(e_Y+e_Z).
\]
The rows of $\cof\nabla\upsilon$ are divergence free (Piola's identity, valid for
Lipschitz $\upsilon$), hence $\operatorname{div}W=\Delta\upsilon$ and
$\nabla\upsilon=\nabla\Delta^{-1}\operatorname{div}W$.

Hence, Calder\'on--Zygmund estimates control its gradient. Specifically, the operator $\nabla\Delta^{-1}\operatorname{div}$ is bounded on $L^2$ and of weak type
$(1,1)$ \cite{Stein}. We split $W=W_<+W_>$ according to whether $|W|\le1$. For
$h\ge1$,
\begin{align*}
 \int\min(h^2,|\nabla\upsilon|^2)&=\int_0^h2s\,\big|\{|\nabla\upsilon|>s\}\big|\,ds\\
 &\le\int_0^\infty2s\,\big|\{|\nabla\Delta^{-1}\operatorname{div}W_<|>s/2\}\big|\,ds
 +\int_0^h2s\,\frac Cs\|W_>\|_1\,ds\\
 &\le C\|W_<\|_2^2+Ch\|W_>\|_1\le Ch\int\psi(|W|).
\end{align*}
By Lemma~\ref{s10:elementary}(v) and the bounds on $\int\psi(e_Y\log z)$ and $\int\psi(e_Z\log z)$ obtained above,
$\int\psi(|W|)\le C\int\psi(e_Y\log z)+C\int\psi(e_Z\log z)\le CE'$. Hence,
\begin{equation}\label{s10:CZ}
 \int\min(h^2,|\nabla\upsilon|^2)\le ChE'\qquad(h\ge1).
\end{equation}
On a torus $\upsilon$ is periodic rather than compactly supported. We apply the same argument to $\chi_n\upsilon$, where $\chi_n$ is a smooth cutoff equal to one on
$B_n$, supported in $B_{2n}$, with $|\nabla\chi_n|\le C/n$. The extra term in $W$ is then $O(|\upsilon|/n)$. Finally, we divide by the number of periods in $B_n$, of order $n^2$, and let $n\to\infty$.

It remains to pass from $\upsilon$ to $d_e$. To this end, let $e=(i,j)$ be an edge in a square $S$,
with lattice vector $b$. Since $\upsilon$ is affine on the image triangle
containing the segment from $Z_i$ to $Z_j$,
$D_eY=(I+\nabla\upsilon/\log z)D_eZ$, and so
\[
 d_e=(\log z)\big(Q_e^TD_eZ-ab\big)+Q_e^T\nabla\upsilon\,D_eZ .
\]
The last term is at most $C|\nabla\upsilon|$. For the first term, $D_eZ=\nabla Z\,b$
with $\nabla Z=aU_i+O(b_S)$ by \eqref{geom:polar}. Also,
$|Q_e-U_i|\le|Q_i-Q_j|+|\theta_i|\le Cb_S/r+2|\theta_i|+|\theta_j|$. Hence,
\[
 |d_e|\le C\big(|\nabla\upsilon|+b_S\log z+(\log z)|\theta_i|+(\log z)|\theta_j|\big).
\]
Using $\min(h^2,(x_1+\dots+x_4)^2)\le16\sum_l\min(h^2,x_l^2)$ and
$\min(h^2,x^2)\le h\psi(x)$,
\[
 \sum_{E_f}\min(|d_e|^2,h^2)\le C\int\min(h^2,|\nabla\upsilon|^2)
 +Ch\Big(\sum_Sr^2\psi(b_S\log z)+\sum_i\psi(\theta_i\log z)\Big)\le ChE' ,
\]
by \eqref{s10:CZ}, \eqref{s10:sumbS} and \eqref{geom:replace}. (The image
triangles have area bounded below, so the integral dominates the sum over bonds.) Without fixed sites, we take $b_S=0$. This proves
\eqref{eq:fixedstrain} and completes the proof of
Proposition~\ref{s10:frames}.
\end{proof}

\subsection{Comparison with the complete lattice}\label{a:F2}
With the orientations fixed, we compare the free energy at the mean positions with that of the perfect crystal. Consider fluctuations $Q_iu_i/\log z$ about $Y$, and start from the
perfect-lattice parameters $P$ of Section~\ref{a:R4} with $\mu=s_j$:
\[
 c_e=2s_j,\qquad q_\alpha=\ell_\alpha(s_jb),\qquad
 \text{vector offsets }s_jb,\qquad\text{matrix offsets }0 .
\]
Let $F(P)$ be the centered free energy \eqref{eq:center} on the
\emph{actual} domain (actual graph, fixed sites, orientations of
Section~\ref{geom:frames}) at these parameters. Next, let $\sigma^0$ be the derivatives of the perfect-lattice free energy with constant orientations, and put
\[
 F_0=\begin{cases}N_ff_j(s_j)&\text{physical setting, with infinite-volume }\sigma^0,\
 \mathfrak B=(\log z)^{2/3}\mathfrak B_0,\\
 F_*-\log(2\pi N)&\text{auxiliary setting, with finite-volume }\sigma^0,\
 \mathfrak B=0.\end{cases}
\]

\begin{lemma}\label{s10:compare}
\begin{equation}\label{eq:fieldpressure}
 |F(P)-F_0|+\|\nabla_{\rm n}F(P)-\sigma^0_{\rm n}\|^2
 \le C(1+\mathfrak B)+o_z(1)E' .
\end{equation}
\end{lemma}

Proposition~\ref{tra:flat} already proves this when the
increments are ordinary lattice differences $u_j-u_i$, that is, when the
orientations are ignored. In general, however, the orientations twist the increments by small angles. We therefore interpolate from the untwisted to the twisted increments and show that the
twist changes $F$ and its gradient by little. The twist has two parts:
$H_e$, the deviation of $Q_i$ from the smooth orientations $U_i$ (nonzero only
near observation regions), and $B_e$, the rotation of $U$ across a bond.

\begin{proof}
We interpolate between ordinary and rotated differences. Recall Section~\ref{str:all}, writing $\tau$
for the interpolation parameter called $s$ there. In oriented lattice coordinates and complex notation, we write $Q_i=U_ie^{\ii\theta_i}$ with
$U_i$ from \eqref{geom:polar}, $U_j=U_ie^{2\ii B_e}$ on $e=(i,j)$ (so $B_e$
is half the angle between the neighboring rotations), and
$H_e=(\theta_i+\theta_j)/2$. Put
\[
 y_e(\tau)=e^{-\ii\tau H_e}\big(e^{\ii\tau B_e}u_j-e^{-\ii\tau B_e}u_i\big),
 \qquad0\le\tau\le1 .
\]
At $\tau=0$, $y_e=u_j-u_i$ is the ordinary difference. Since
$Q_e=U_ie^{\ii(B_e+H_e)}$, a direct computation shows that at $\tau=1$,
after the volume-preserving change of variables $u_i\mapsto e^{\ii\theta_i}u_i$,
$y_e=D_eu$. When fixed sites are present, we assign each edge to one of the squares of item~\ref{s10:R-squares}. Without fixed sites, $B_e=0$.

We measure the size of the twist by
\[
 \cE=\sum_eH_e^2+\sum_Sr^4\max_{e\in S}|B_e|^2 .
\]
We claim $\cE\le C\delta E'/\log z$. Since $|\theta_i|\le C\delta$ and
$\log z\ge1/\delta$, one has $\theta_i^2\le C\delta\psi(\theta_i\log z)/\log z$
(split according to whether $(\log z)|\theta_i|\le1$). Hence,
$\sum_eH_e^2\le C\delta\sum_i\psi(\theta_i\log z)/\log z\le C\delta E'/\log z$ by
\eqref{geom:replace}. Next, $|B_e|\le C|U_i-U_j|\le Cb_S/r$ by
\eqref{geom:polar}, so \[ r^4\max_S|B_e|^2\le Cr^2b_S^2\le C\delta r^2\psi(b_S\log z)/\log z, \] and \eqref{s10:sumbS} applies.

The second-order terms are controlled by \eqref{reg:hess}. Differentiating $y_e$ in $\tau$ produces
$-\ii H_ey_e$ and $\ii B_e(e^{\ii\tau B_e}u_j+e^{-\ii\tau B_e}u_i)$. By
Lemma~\ref{str:korn}, $|u_i|\le\sqrt{d_i}\,\|y\|$ with $d_i\le Cr$ on
$S$. Hence, the first two $\tau$-derivatives of the increment maps have row
norms at most $Ca_e$ and $Ca_e^2$ in the metric of Theorem~\ref{reg:main},
where
\[
 a_e=|H_e|+\sqrt r\,|B_e| ,\qquad\sum_ea_e^2\le C\cE .
\]
(The letter $a_e$ follows \eqref{reg:hess}; it is unrelated to $a=a_j$.)
Along the interpolation the parameters are fixed, so \eqref{reg:hess} gives
$|d^2F/d\tau^2|\le C\eps^{-4}\cE$. Moreover, polarizing the same bound gives
$\|\frac{d}{d\tau}\nabla_{\rm n}F\|\le C\eps^{-4}\sqrt{\cE}$. Integrating,
\[
 \Big|F|_{\tau=1}-F|_{\tau=0}-\frac{dF}{d\tau}\Big|_{\tau=0}\Big|
 +\big\|\nabla_{\rm n}F|_{\tau=1}-\nabla_{\rm n}F|_{\tau=0}\big\|^2
 \le C\eps^{-8}\cE=o_z(1)E' ,
\]
since $\eps^{-8}\delta/\log z=(\log z)^{1/8}\delta/\log z\to0$.

It remains to control the first-order term. By centering, the derivative of the centering field does not contribute, and $\frac{dF}{d\tau}|_{\tau=0}=
-\E[\nabla_yH\cdot\dot y(0)]$, where
$\dot y_e(0)=-\ii H_ey_e+\ii B_e(u_i+u_j)$. With $\partial_{\vartheta_e}$ defined by $y_e\mapsto e^{\ii\vartheta_e}y_e$ at fixed offsets, and $(A_Su)_e=\ii B_e(u_i+u_j)$ on the bonds assigned to $S$, we have \[ \frac{dF}{d\tau}\Big|_{\tau=0}=-\sum_eH_e\,\partial_{\vartheta_e}F-\sum_S\E\langle\nabla_yH,A_Su\rangle , \] and we bound the two terms in absolute value. First, on the tori $\Lambda/\ell\Lambda$ with constant orientations, and in their limit (Proposition~\ref{tra:flat}), reflection in the line
of the bond shows $\partial_{\vartheta_e}F=0$.
Moreover, Proposition~\ref{tra:flat} (item~\ref{s10:R-flat}) controls the deviation from
this value on the actual domain:
$\sum_e|\partial_{\vartheta_e}F|^2\le C\eps^{-4}L^2\mathfrak B_0$. By
Cauchy--Schwarz, the $H_e$ part is at most
$C\eps^{-2}L\sqrt{\cE\mathfrak B_0}$.

Second, for each square, $\E\langle\nabla_yH,A_Su\rangle=\E\langle A_S^*\nabla_yH,u\rangle$. Since $\E u=0$, this is a covariance. We expand in the orthonormal Neumann cosine basis $(\varphi_k)$ of the square:
\[
 \big|\E\langle A_S^*\nabla_yH,u\rangle\big|\le\sum_k
 \operatorname{sd}\big(\langle A_S^*\nabla_yH,\varphi_k\rangle\big)\,
 \operatorname{sd}\big(\langle u,\varphi_k\rangle\big).
\]
By \eqref{reg:forces}, $\Cov(\eps^2\nabla H)\preceq CI$, so the first
factor is at most $C\eps^{-2}\max_S|B_e|$. For the second factor, the Poincar\'e inequality of Theorem~\ref{reg:main} in the differences gives standard
deviation at most $Cr/|k|$ for a mode of frequency $k\ne0$ (its dual
norm with respect to the differences inside $S$ is $\lambda_k^{-1/2}$, with
Neumann eigenvalue $\lambda_k\asymp|k|^2/r^2$). Finally, the constant mode $\langle u,\varphi_0\rangle=r^{-1}\sum_{i\in S}u_i$ has standard deviation
at most $Cr^{3/2}$: by Lemma~\ref{str:korn}, $|u_i|\le\sqrt{d_i}\,\|y\|$
with $d_i\le Cr$, so its dual norm is at most $r^{-1}\cdot r^2\cdot
\sqrt{Cr}$. Summing over the $O(r^2)$ modes, using
$\sum_{0<|k|\lesssim r}r/|k|=O(r^2)$, gives $O(r^2)$. On squares of bounded size, the single-site bounds suffice. Hence, the $B_e$ part on $S$ is at most
$C\eps^{-2}r^2\max_S|B_e|$, and by Cauchy--Schwarz over the at most
$C\mathfrak B_0$ squares,
\[
 \sum_SC\eps^{-2}r^2\max_S|B_e|\le C\eps^{-2}
 \Big(\#\{S\}\Big)^{1/2}\Big(\sum_Sr^4\max_S|B_e|^2\Big)^{1/2}
 \le C\eps^{-2}\sqrt{\mathfrak B_0\cE} .
\]

We can now conclude in the physical setting. At $\tau=0$,
Proposition~\ref{tra:flat} gives $|F-N_ff_j(s_j)|\le CL^2\mathfrak B_0$ and
$\|\nabla_{\rm n}F-\sigma^0_{\rm n}\|^2\le C\eps^{-4}L^2\mathfrak B_0$.
Combining with the bounds on the second- and first-order terms, and using
$\eps^{-2}L\sqrt{\cE\mathfrak B_0}\le\eps^{-4}L^2\mathfrak B_0+\cE$,
\[
 |F(P)-F_0|+\|\nabla_{\rm n}F(P)-\sigma^0_{\rm n}\|^2\le
 C\eps^{-4}L^2\mathfrak B_0+o_z(1)E'\le C(\log z)^{2/3}\mathfrak B_0+o_z(1)E' ,
\]
because $\eps^{-4}L^2=(\log z)^{1/16}(\log\log z)^{1/20}\le (\log z)^{2/3}$. If there are no
free sites at all, $F(P)$ involves no integration and consists of
interaction terms at fixed positions; \eqref{eq:small} bounds them by a
constant times their number.

In the auxiliary setting, the orientations are the copied ones,
within $O(R^{-1000}/\log z)$ of $Q_0$, and the same orientations are used in $F_*$.
Let $F^{\rm c}(P)$ be the centered free energy on the torus with the
constant orientation $Q_0$ at the parameters $P$; this is the perfect-lattice
value, and $\sigma^0$ is its gradient. Section~\ref{str:torus} then compares $F^{\rm c}$ with the copied orientations through two interpolations: (i) from the copied orientations to $Q_0$, with $B_e=0$ and remaining angles of
$\ell^2$ norm $O(R^{-999}/\log z)$; and (ii) shifting the affine and matrix
arguments by the $O(R^{-1000})$ amounts $(\log z)a_j(Q_e^TQ_0-I)b$ and
$(\log z)(Q_i^TQ_k-I)$, which is how $F_*-\log(2\pi N)$ differs from the
copied-orientation integral at $P$ (item~\ref{s10:R-trans} accounts for the
$\log(2\pi N)$). Along both interpolations, $|\dot F|\le CR^{-998}$, so the values change by $O(R^{-998})$; applying this along (i) to $F(P)$, and along (i) and (ii) to $F_*-\log(2\pi N)$, gives $|F(P)-F_0|\le C$. For the gradient, only interpolation (i), at fixed parameters, is needed, since $\sigma^0$ is the gradient of $F^{\rm c}$ at the same parameters $P$. By Lemma~\ref{bc:lem:tilt}(1), it changes the normalized gradient by at most $C\eps^{-4}R^{-999}/\log z$, which tends to zero even after squaring, also in the early rounds, where $R$ is only a power of $L$ while $\eps^{-4}=(\log z)^{1/16}$. (The cruder bound $O(\eps^{-4}R^{-999})$, which would follow from polarization along the second interpolation, is not small in the early rounds and is not used.) Hence $\|\nabla_{\rm n}F(P)-\sigma^0_{\rm n}\|^2\le C$, and together these give \eqref{eq:fieldpressure} with $\mathfrak B=0$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:absolute}}\label{s10:proof}
We now combine these estimates into the proof of Proposition~\ref{prop:absolute}. We begin by restoring the dimensions removed by conditioning. The functional $\cJ$
lives on a lower-dimensional space. Indeed, frozen tree increments are fixed, and the margins in $I$ are confined to short intervals. We therefore build a law $\widetilde\Pi$ on the full space by adding independent noise (in units of
$1/\log z$).
\begin{itemize}
\item For each $i\in I$, we move the designated free endpoint of the margin
along the margin's normal direction by an independent variable $\xi_i$,
uniform on $[-1,1]$. This changes margin $i$ by $\xi_i$ and no other selected margin. These coordinates are free in the remaining integral: the only equality constraints come from the conditioning on the frozen tree increments, and no frozen bond is incident to the moved endpoint, while the factors of frozen walk sets and of the sets $V_\beta$ have been bounded by constants (Lemma~\ref{lem:prefix}) or removed (Proposition~\ref{cor:descend}) before this comparison. Moreover, the new law is tested only against the relaxed energy defined below. To compare entropies, write the remaining coordinates as
$(\alpha,V')$, where $\alpha_i$ is the coordinate along the $i$-th noise
direction and $V'$ collects the coordinates orthogonal to all of them; this
linear change of variables is the same before and after the noise, so its
Jacobian cancels. Given $V'$, the selected margins are translates of
$\alpha$, so conditionally on $V'$:
 \begin{itemize}
 \item before the noise, $\alpha$ lies in a box with sides $w_i$, so its
 conditional entropy is at most $\sum_I\log w_i$;
 \item after the noise, $\alpha+\xi$ has conditional entropy at least
 $\HH(\xi)=|I|\log2$, because $\HH(A+B)\ge\HH(A+B\mid A)=\HH(B)$ for
 independent $A,B$.
 \end{itemize}
The law of $V'$ does not change. Thus, the entropy increases by at least
$|I|\log2-\sum_I\log w_i\ge-\sum_I\log w_i$.
\item We move each nonroot \emph{free} vertex of the forest of Section~\ref{sec:coordinates} by an independent variable uniform on a centered unit square; no prescribed position moves. A uniform law on a set of area one has entropy $0$, and, conditionally on the remaining coordinates, the effect of these noises on the independent increments is a linear map with determinant of modulus one, by the triangular structure of that change of variables. Hence, the noise adds zero conditional entropy.
\end{itemize}
Consequently
\begin{equation}\label{s10:entropygain}
 \HH_{\rm rem}(\Pi)\le\HH(\widetilde\Pi)+\sum_{i\in I}\log w_i ,
\end{equation}
where $\HH_{\rm rem}$ is the entropy in the remaining coordinates. Moreover, the noise has mean zero, so $\widetilde\Pi$ still has mean $Y$. Finally, we call a bond \textbf{relaxed} if it is frozen, or has an endpoint that received noise.
Clearly, there are $O(q)$ relaxed bonds.

Next, we absorb the mean positions into the parameters.\label{a:F3}
Write $X=Y+Q_iu_i/\log z$, so that $u$ is centered. On a bond $e\in E_f$,
\[
 \zeta_e=(\log z)\big(Q_e^TD_eX-b\big)=d_e+s_jb+D_eu ,
\]
because $(\log z)(Q_e^TD_eY-b)=d_e+(\log z)(a-1)b=d_e+s_jb$. We compare this with the perfect lattice, where the same quantity is $s_jb+D_eu$. Therefore, the actual lower
argument is $g_e=2s_j+n_b\cdot d_e+n_b\cdot D_eu$, and the upper arguments
are $\ell_\alpha(\zeta_e)=\ell_\alpha(s_jb)+\ell_\alpha(d_e)+\ell_\alpha(D_eu)$. Accordingly, we define the parameter change $x=(h,k,l)$ as follows.
\begin{center} \begin{tabular}{lccc}
\toprule bond & change $h_e$ of $c_e$ & change $k_\alpha$ of $q_\alpha$ &
vector offsets in $W_T$\\
\midrule
unfrozen, not relaxed & $s_e$ & $\ell_\alpha(d_e)$ & $+d_e$\\
unfrozen, relaxed & $s_e+K$ & $\ell_\alpha(d_e)-4L$ & $+d_e$\\
frozen & $s_e+K$ & $-4L$ & $+d_e$\\
\bottomrule
\end{tabular}
\end{center}
Here $K$ is a large constant. In addition, the matrix argument of every
ordered pair $(i,k)$ in the $W_T$ is shifted by $(\log z)(Q_i^TQ_k-I)$. Next, let $H'=H_{P+x}$ be the energy of item~\ref{s10:R-derivs} at the parameters $P+x$,
as a function of $u$. We write $H_{\rm pen}$ for the Gaussian translation penalty, with $H_{\rm pen}=0$ when it is absent. The quantity
\[
 H+\mathds{1}_{\{\beta=\pr\}}NH_j-H_{\rm pen}
\]
is the sum of the unfrozen wall potentials and of the interactions $W_T$ in the original energy, on the given support, and we compare $H'$ with it term by term.
\begin{itemize}
\item \emph{Unfrozen, not relaxed.} The lower argument of $H'$ is
$2s_j+s_e+n_b\cdot D_eu$. By Lemma~\ref{s10:elementary}(i), this is at least
the actual argument $g_e=2s_j+n_b\cdot d_e+n_b\cdot D_eu$. Since $V$ is nonincreasing, the
lower potential does not increase. Moreover, the upper potentials and the vector arguments of $W_T$ are unchanged, exactly.
\item \emph{Relaxed.} All wall potentials of $H'$ on a relaxed bond vanish. Indeed, the noise changes $D_eu$ by $O(1)$. On an unfrozen relaxed bond, the lower argument of $H'$
is $K$ plus $2s_j+s_e+n_b\cdot D_eu$, which before the noise was at least
$g_e>0$; on a frozen bond, $D_eu=0$ before the noise and
$2s_j+s_e\ge0$. Either way, the lower argument is at least $K-C\ge\eps$,
where $V=0$. Each upper argument of $H'$ is the old one minus $4L$, plus
$O(1)$ from the noise. The old one is $\ell_\alpha(\zeta_e)<L$ on unfrozen bonds and $\ell_\alpha(s_jb)<L$ on frozen ones, so the new one is at most
$L+O(1)-4L<L/2$, where $C_\alpha=0$.
\item \emph{Interactions.} The noise changes each $W_T$ meeting it by at
most $2w_T$, a total $O(q\omega)$ by \eqref{eq:small}.
\end{itemize}
Hence,
\[
 \E_{\widetilde\Pi}H'\le\E_\Pi\big[H+\mathds{1}_{\{\beta=\pr\}}NH_j-H_{\rm pen}\big]+Cq .
\]
Combining this with \eqref{s10:entropygain}, we obtain
\[
 \cJ-\sum_{i\in I}\log w_i\le\mathds{1}_{\{\beta=\pr\}}NH_j+\HH(\widetilde\Pi)-\E_{\widetilde\Pi}H'-\E_\Pi H_{\rm pen}+Cq .
\]
With fixed sites, we may discard $-\E_\Pi H_{\rm pen}$; on a complete torus, we retain it until the translation has been integrated out.

This reduces the problem to bounding $F(P+x)$. Moreover, the law of $u$ under $\widetilde\Pi$ is centered, since $\E_\Pi u=0$ and the noise has mean zero.

If there are fixed sites, we discard the nonpositive term $-\E_\Pi H_{\rm pen}$, as just noted. Then, $u$ (with $u_i=0$ at fixed sites) is admissible in the variational
formula \eqref{s10:variational}, and $\HH(\widetilde\Pi)-\E H'\le F(P+x)$.

On a complete torus (in particular in the auxiliary setting), we write
$u_i=Q_i^Tv+u^0_i$, where $v=N^{-1}\sum_iQ_iu_i$ is the mean translation
and $\sum_iQ_iu^0_i=0$. Here, the translation direction is orthogonal to the subspace of the $u^0$, and has squared length $N$ per coordinate, so
$du=N\,dv\,du^0$ and $\HH(u)=\HH(u^0)+\HH(v\mid u^0)+\log N$. Moreover, let $S_0$ be the distant sites of Section~\ref{sec:coordinates}, write $m_{S_0}$ for the average over $S_0$, and put
\[
 b=\frac{\log z}{|S_0|}\sum_{i\in S_0}\big(Y_i-P_{\rm aff}(i)\big).
\]
In physical coordinates, the penalty after adding noise is $H_{\rm pen}=\frac12|b+v+m_{S_0}(u^0)|^2$. Its expectation increases by at most $Cq/|S_0|^2$, that is, $\E_{\widetilde\Pi}H_{\rm pen}\le\E_\Pi H_{\rm pen}+Cq/|S_0|^2$, since the added average is a sum of $O(q)$ independent centered bounded vectors divided by $|S_0|$, independent of the original configuration; this is absorbed by the term $O(q)$ in \eqref{s10:reduced}. Given $u^0$, translating $v$ by $b+m_{S_0}(u^0)$ preserves entropy, and comparison with the standard Gaussian on $\R^2$ gives
\[
 \HH(v\mid u^0)-\tfrac12\E|b+v+m_{S_0}(u^0)|^2\le\log(2\pi).
\]
The remaining energy $H'$ depends only on $u^0$, and, since $\E u^0=0$, \eqref{s10:variational} gives $\HH(u^0)-\E H'\le F(P+x)$.

Combining either case with \eqref{s10:entropygain} and the comparison of energies above,
\begin{equation}\label{s10:reduced}
 \cJ-\sum_{i\in I}\log w_i\le\mathds{1}_{\{\beta=\pr\}}NH_j
 +\mathds{1}_{\{N_f=N\}}\log(2\pi N)+F(P+x)+O(q+D).
\end{equation}

We now apply the concavity estimate. The hypotheses of \eqref{eq:global} hold; we check them separately on the three kinds of bonds in the table. On an unfrozen bond that is not relaxed, $c_e+h_e=2s_j+s_e=(\log z)(|D_eY|-2)>0$ by Lemma~\ref{s10:means}(a), and $q_\alpha+k_\alpha$ is the mean upper argument, which is $<L$. Moreover, an unfrozen bond carries $r_e$, so its increment lies in the hexagon of circumradius $2L/\sqrt3$, and so does the mean; hence $|d_e|\le2L$ and $|k_\alpha|\le|d_e|\le2L$. On an unfrozen relaxed bond, $c_e+h_e$ is larger by $K$, $q_\alpha+k_\alpha$ is smaller by $4L$, and $|k_\alpha|\le|d_e|+4L\le6L$. On a frozen bond, the bound $|d_e|\le2L$ is not available, but it is not needed: there $h_e=s_e+K$ with $s_e\ge-C$, so $c_e+h_e=2s_j+s_e+K>0$, and $k_\alpha=-4L$, so $q_\alpha+k_\alpha<L$ and $|k_\alpha|=4L$. Finally, $\sigma^0$ satisfies the derivative bounds. Applying \eqref{eq:global} with $\sigma=\sigma^0$, we obtain
\[
 F(P+x)\le F(P)+\sigma^0\cdot x-c\sum_{E_f}\psi(h_e)
 +C\Big(\|\nabla_{\rm n}F(P)-\sigma^0_{\rm n}\|^2+L^{-2}\|k\|^2
 +\sum_{T,i}\sqrt{w_T}\,\psi(l_{Ti})\Big).
\]

The error terms are bounded as follows.
\begin{enumerate}[label=(\alph*)]
\item By \eqref{eq:fieldpressure}, $F(P)\le F_0+C(1+\mathfrak B)+o_z(1)E'$
and $\|\nabla_{\rm n}F(P)-\sigma^0_{\rm n}\|^2\le C(1+\mathfrak B)+o_z(1)E'$.
\item \emph{Relaxed bonds.} Their extra parameter changes cost $O(q)$:
$\sigma^0_e\le C$ times $K$; since $|k_\alpha|\le6L$, each relaxed upper parameter contributes at most $36$ to $L^{-2}\|k\|^2$ and $O(Le^{-cL})$ to $\sigma^0\cdot x$; and
$\psi(s_e+K)\ge\psi(s_e)-2K$ since $\psi$ is $2$-Lipschitz. In particular,
$\sum_{E_f}\psi(h_e)\ge E_\ar-Cq$.
\item \emph{Three consequences of \eqref{eq:fixedstrain}.} We apply it with $h=CL$ and on dyadic scales $h=2^m\le C\log z$. Since $|d_e|\le CL$ on unfrozen
bonds and $|d_e|\le C\log z$ always,
\[
 L^{-2}\|k\|^2\le C\Big(q+\frac{E'}L\Big),\qquad
 \sum_{E_f}\psi(d_e)\le CE'\log\log z,\qquad
 \sum_{E_f}|d_e|^2\le C(\log z)E' .
\]
For the middle bound, $\psi(d)\le2^{1-m}\min(d^2,4^m)$ when
$2^{m-1}<|d|\le2^m$; sum over the $O(\log\log z)$ scales.
\item \emph{Interaction offsets.} For vector shifts,
$\sum_{T,i}\sqrt{w_T}\psi(l_{Ti})\le o((\log\log z)^{-2})\sum\psi(d_e)=
o_z(1)E'$ by \eqref{eq:small} with $b=2$, since each bond meets
$\sum_{T}\sqrt{w_T}=o((\log\log z)^{-2})$. On fixed bonds, the $\psi(d_e)$ add up to $O((\log z)D)$ before weighting; \eqref{eq:small} with $b>A'$ turns this
into $o(\delta (\log z)D)=o_z(1)E'$, because $\delta=(\log\log z)^{-A'}$. For a
matrix shift, $|(\log z)(Q_i^TQ_k-I)|=(\log z)|Q_i-Q_k|$. We bound it along a path joining $i$ to $k$; by Lemma~\ref{s10:elementary}(v), this loses only a factor
polynomial in the path length, which \eqref{eq:small} absorbs. Then,
\eqref{eq:frames} gives a total $o_z(1)E'$.
\end{enumerate}

It remains to identify the linear term. To this end, we split $\sigma^0\cdot x$ by type of parameter.
\begin{itemize}
\item \emph{Matrix offsets.} On the complete lattice, inversion about the midpoint of a pair $(i,k)$ exchanges the two ordered pairs and maps each interaction $W_T$ to a reflected or translated interaction $W_{T'}$, whose root is the image of the root of $W_T$. It acts on matrix arguments by conjugation with $-I$, that is, trivially. Hence, the derivative with respect to the argument of $(i,k)$ in $W_T$ equals the derivative with respect to the argument of $(k,i)$ in $W_{T'}$; both interactions are present on the complete lattice, and we pair these two terms. Call the common value $M$, with $|M|\le Cw_T$. Their joint contribution is
\[
 \big\langle M,\ (\log z)(Q_i^TQ_k+Q_k^TQ_i-2I)\big\rangle
 =-(\log z)\big\langle M,\ (Q_i-Q_k)^T(Q_i-Q_k)\big\rangle ,
\]
of size at most $Cw_T\,(\log z)|Q_i-Q_k|^2\le Cw_T\psi((\log z)|Q_i-Q_k|)$. Thus, the first order in the orientation differences cancels, and the remainder is
$o_z(1)E'$, as for the interaction offsets above. However, pairs present on the complete lattice but missing from the actual graph number $O((1+r)^CD)$ at range $r$
(Section~\ref{geom:charts}). Using $|x|\le1+\psi(x)$, completing them costs
$O(D)+o_z(1)E'$.
\item \emph{Upper parameters and vector offsets.} For each bond, we add up the derivatives of all parameters that move with its bond vector. By
reflection in the line of the bond, the sum is a vector $\kappa\,n_b$, the
same for every bond, with $|\kappa|\le C(e^{-cL}+\omega)=o_z(1)$. To
use this, every bond must carry the full shift $\ell_\alpha(d_e)$ of its
upper parameters. Relaxed unfrozen bonds already do (their extra $-4L$
was handled with the relaxed bonds above). On a frozen bond, adding $\ell_\alpha(d_e)$
changes $\sigma^0\cdot x$ by at most $Ce^{-cL}|d_e|\le Ce^{-cL}(1+\psi(d_e))$.
Summed over frozen bonds, this is at most $Cq+Ce^{-cL}E'\log\log z$ by
the consequences of \eqref{eq:fixedstrain} above, and $e^{-cL}\log\log z\to0$ because $L=(\log\log z)^{1/40}$. Near fixed sites, some vector offsets present on the complete lattice are missing from the actual graph; there are $O((1+r)^CD)$ of them at range $r$, and the range summation used for the missing pairs above bounds their contribution by $O(D)+o_z(1)E'$. The contribution is then $\kappa\sum_{E_f}n_b\cdot d_e$. Next, we replace $n_b\cdot d_e$ by $s_e$. By Lemma~\ref{s10:elementary}(i),
$|s_e-n_b\cdot d_e|\le(|d_e|^2+s_e^2)/(4a\log z)$; and $\sum|d_e|^2\le C(\log z)E'$ by
the consequences of \eqref{eq:fixedstrain} above, while $\sum s_e^2\le C\delta (\log z)E_\ar$ by
Lemma~\ref{s10:elementary}(iii). Hence, the error is at most
\[
 |\kappa|\sum_{E_f}\frac{|d_e|^2+s_e^2}{4a\log z}\le C|\kappa|\,E'=o_z(1)E' .
\]
\item \emph{Lower parameters.} All bonds of the complete lattice are
equivalent, so $\sigma^0_{c_e}=\lambda$ is the same for all of them.
\end{itemize}
Therefore, $\sigma^0\cdot x=(\lambda+\kappa)\sum_{E_f}s_e$ up to
$O(q+D)+o_z(1)E'$. In the physical setting, $\sigma^0$ is the infinite-volume gradient, and we identify $\lambda+\kappa$ there; on the auxiliary torus, $\sigma^0$ is the bounded finite-volume gradient, and the linear term is handled directly by Lemma~\ref{geom:v2} below, without this identification. To identify $\lambda+\kappa$ in the physical setting, we dilate the perfect lattice: changing $\mu$ moves every $c_e=2\mu$ at rate $2$ and every bond
vector $\mu b$ at rate $2$ in the direction $n_b$. Since there are three bonds per site, $f_j'(\mu)=3(2\lambda+2\kappa)$. Hence, up to the errors
above,
\begin{equation}\label{s10:linear}
 \sigma^0\cdot x=\tfrac16f_j'(s_j)\sum_{E_f}s_e .
\end{equation}

In the physical setting, the linear term cancels against the pressure. Collecting \eqref{s10:reduced}, the concavity bound, the error bounds and \eqref{s10:linear},
\[
 \cJ-\sum_I\log w_i\le NH_j+F_0+\tfrac16f_j'(s_j)\sum_{E_f}s_e
 -cE_\ar+C(1+q+D+\mathfrak B)+o_z(1)E' .
\]
The term $\mathds{1}_{\{N_f=N\}}\log(2\pi N)$ occurs only on a complete torus,
where $\mathfrak B_0\ge c\log N$ (Section~\ref{geom:cover}), so it is included
in $\mathfrak B$. By \eqref{s10:stationary}, and because there are $O(D)$
fixed sites and $|f_j|\le C$,
\[
 NH_j+F_0=N\big(H_j+f_j(s_j)\big)-(N-N_f)f_j(s_j)=p_jv_*Na^2+O(D).
\]
Next, we multiply \eqref{eq:volume} by $p_j/\log z$; this number lies between two positive constants, because $v_*p_j/\log z\to1$. By \eqref{s10:stationary}, the linear term
becomes $\frac{2ap_j}{\sqrt3\,\log z}\sum_{E_f}s_e=\frac16f_j'(s_j)\sum_{E_f}s_e$,
exactly the linear term above. Hence,
\[
 p_jV\ge p_jv_*Na^2+\tfrac16f_j'(s_j)\sum_{E_f}s_e
 +c\Big(\delta D\log z+V_\varnothing\log z+\sum_{E_p}\psi(s_e)\Big)
 -C\delta E_\ar-CD .
\]
Subtracting, we see that the linear terms cancel, leaving
\[
 \cJ-p_jV-\sum_I\log w_i\le-cE_\ar-c\Big(\delta D\log z+V_\varnothing\log z
 +\sum_{E_p}\psi(s_e)\Big)+C\delta E_\ar+C(1+q+D+\mathfrak B)+o_z(1)E' .
\]
Finally, we absorb the errors. First, $C\delta E_\ar\le\frac c2E_\ar$ since $\delta$ is small. Second, $CD\le\frac c2\delta D\log z$ since $(\log z)\delta\to\infty$. Third, $o_z(1)E'=o_z(1)(1+E_\pr+\Xi_\fr)$, which is at most
$\frac c4E_\pr+C(1+\Xi_\fr)$. This gives \eqref{s10:abs-phys}.

Finally, in the auxiliary setting, we have $D=0$, every site is free, and $E'=1+E_\ar$.
By \eqref{s10:reduced} and \eqref{eq:fieldpressure},
\[
 \cJ-\sum_I\log w_i\le\log(2\pi N)+F_*-\log(2\pi N)+\sigma^0\cdot x
 -cE_\ar+C(1+q)+o_z(1)E' .
\]
Here, $\sigma^0$ is the finite-volume derivative on the torus, and the
errors bounded above are $O(q)+o_z(1)E'$ because $D=\Xi_\fr=0$. All bonds of the torus are equivalent, so, as before, the linear term is
$(\lambda+\kappa)\sum_es_e$ with $|\lambda+\kappa|\le C$. (No cancellation
with the pressure is needed here, and none is available, since the
finite-volume derivative is not exactly $\frac16f_j'$.) Instead,
Lemma~\ref{geom:v2} shows that $\sum_es_e$ lies between $0$ and
$C\delta E_\ar$: on a torus of fixed periods, the bonds cannot all be
stretched. Hence, the linear term is at most $C\delta E_\ar$, which is absorbed
by $cE_\ar$, and \eqref{s10:abs-aux} follows.
\qed

\section{Summing over defects}\label{sec:cost}

To prove the single-replacement bound~\eqref{eq:single} at round $j$,
and, for free rhombi, the upper bound on their pressure, we split the
relevant integral according to a \textbf{description}
(Section~\ref{sd:def:description}) of the defects that are still
present at time~$j$ (centers failing the neighborhood condition, frozen
bonds, and frozen sets created by earlier rounds), together with the
history of how these defects were grouped from round to round. For a
fixed description, what remains is an integral over disk
displacements, which Propositions~\ref{prop:exchange}
and~\ref{prop:absolute} bound.

This section supplies the two remaining ingredients of what is, in
spirit, a Peierls argument. The first is energy: every description is assigned a \textbf{cost}, and the integrand contains small factors that pay for it. Specifically, the factors coming from surviving enclosures and from frozen bonds are made explicit in
Lemma~\ref{lem:failure}; the others are recalled below.
The second is entropy: the number of descriptions grows slowly enough
compared with these factors that the weights can be summed; for one
replacement, the sum is at most $e^{-.95\gamma m_j}$
(Proposition~\ref{sd:prop:sum}).

In this scheme, costs play the role that the length of a contour plays in the classical
Peierls argument. They are attached to the pieces of a description by
explicit rules (Section~\ref{sel:isolated}), and each kind of cost is paid for by a
factor of the integrand. For example, a bad center carries cost $m_H$, paid for by the area wasted near it: this area lowers the weight by a factor $z^{-c\delta}$, far smaller than $e^{-\gamma_\pr m_H}$. Similarly, in the auxiliary procedure, the frozen bonds are grouped into balls of cost $m_0$, each paid for by the
frozen bonds it contains: each of them has two disks almost touching or a
bond far from its lattice position, which is costly. Next, a frozen walk set created in round $i$ carries cost $0.70\,m_i$ per covering center, paid for by the small
probability with which the frozen set was selected, and a neighborhood $V_\beta$
created in round $i$ carries cost $2m_i$, paid for by the smallness of the
physical single-site factor that it replaced. Finally, an isolated component
accumulates cost $\Delta_i$ in round $i$, paid for by the small survival probability of the enclosing enclosure or, if its tests failed, by the cost of
that failure, and in two exceptional geometric situations by wasted area or
strain. In addition, each frozen bond carries a small factor of its own.
The payment itself, at rate
$1.1\gamma_b$ per unit of cost, is carried out in the next section. One structural fact drives the whole section
(Lemma~\ref{lem:localmass}):
\begin{quote}
\emph{At time $i$, near each site of a component of defects there is
either cost at least $m_i$ belonging to that component, or a point where the
component is attached to the boundary.}
\end{quote}
The mechanism behind it is simple. A small component that is far from everything else is enclosed by some enclosure of round $i$. Because the
component survives, that enclosure survived, and the (small) survival probability lets us raise the cost of the component from $m_i$ to
$m_{i+1}$. Meanwhile, the number of ways to place and connect defects at
scale $R_i$ grows only polynomially in $R_i$, which is negligible against
$e^{-cm_i}$ because $\log R_i=o_z(m_i)$ by~\eqref{eq:numeric}.

\subsection{Preliminaries}\label{sd:notation}
We recall the objects from earlier sections that appear below.
Throughout, $c,C$ denote
positive constants depending only on the geometric constants, which are
fixed first; $C_5$ and $C_7$ below are such constants, chosen large. Then,
$\gamma_b,\rho,\tau$ are chosen, and finally $B$ and $z$ are taken large,
in this order (Section~\ref{sec:twosequences}).

We recall the procedures, rounds and scales (Section~\ref{sec:twosequences}).
\begin{itemize}
\item $b\in\{\ar,\pr\}$ indicates the auxiliary or the physical procedure,
  and $\gamma=\gamma_b$, with $\gamma_\pr=5\gamma_\ar$. Rounds are indexed
  by $i$, and $j$ is the round under consideration. The auxiliary procedure
  starts at round $0$, the physical one at round $H$, the first index with
  $m_H\ge \delta^2\log z$. We write $i_0$ for the starting round, so $i_0=0$ or
  $i_0=H$.
\item Small parameters: $L=(\log\log z)^{1/40}$, $\eps=(\log z)^{-1/64}$ and
  $\delta=(\log\log z)^{-A'}$ (Section~\ref{sec:geometry}).
\item Costs: $m_0=L^{1.7}$ and $m_{i+1}=m_i+\Delta_i$, where
  $\Delta_i=(\tau-1)\min(m_i,\delta^2\log z)$ and $1<\tau<1.05$. Hence,
  $m_{i+1}\le\tau m_i<1.05\,m_i$, so
  \begin{equation}\label{sd:eq:mgrowth}
    m_{i+1}\le1.4\,m_i\qquad\text{and}\qquad m_{i+1}\le2m_i .
  \end{equation}
\item Radii: $r_i=r_i^b$, the length $s=10^5r_i$, and $R_i=4\cdot10^6s$.
  Thus, $R_i$ is a fixed multiple of $r_i$, and $R_i/R_{i-1}=B$ is large. By
  \eqref{eq:numeric}, $\log R_i=o_z(m_i)$: polynomial factors in $R_i$ are
  harmless against factors $e^{-cm_i}$.
\item $T=T_i=\rho m_i$ and $\alpha=e^{-T}$. Every survival probability
  is at least $\alpha$ (Section~\ref{ann:tests}).
\end{itemize}

The defects and frozen sets are the following.
\begin{itemize}
\item A \textbf{bad center} is a center failing the neighborhood condition of
  Section~\ref{a:G2}. Here, $D$ denotes the number of bad centers (Section~\ref{a:F1}).
\item A \textbf{frozen bond} is a bond on which the second term
  $I_e(1-r_e)$ of~\eqref{eq:split} was selected. $\widehat J$ is the set of
  frozen bonds remaining after Proposition~\ref{cor:descend}
  (Section~\ref{sec:coordinates}). On a frozen bond, the variable $\zeta_e=(\log z)(Q_e^TD_eX-b)$ is not confined by the smooth factor $r_e$.
\item A \textbf{frozen walk set} $D_\sigma$ created in round $l$ is a connected set
  covered by $k=|\sigma|\ge2$ balls of radius $CR_l$, whose centers (the
  \textbf{covering centers}) are successive points of a walk with steps
  $O(R_l)$ (Sections~\ref{round:input} and~\ref{a:S3}). Its selection odds satisfy
  $\alpha_k\le T_\sigma\le4\alpha_k$ with $\alpha_k=e^{-.87\gamma km_l}$.
\item $V_\beta$ is the $C_{\rm prop}R_l$-neighborhood of the set on which a
  physical factor $U_\beta$ of round $l$ depends; it is frozen at time
  $l+1$ when the summand $U_\beta$ is selected (Section~\ref{round:input},
  Proposition~\ref{cor:descend}).
\item A frozen set is erased only as a whole, by a replacement whose region
  encloses it entirely.
\end{itemize}

Enclosures and tests are defined in Sections~\ref{sel:procedure}--\ref{ann:tests}. Recall that an enclosure of round $i$ is an annulus of lattice radii $r_i$ and $R_i$ in
which every site is occupied and there are no frozen sets. For a \textbf{physical}
enclosure, the lattice coordinates of the annulus cannot be extended to a triangular lattice configuration without frozen sets of the whole disk; for an
\textbf{auxiliary} enclosure, they do extend throughout the disk, and a frozen set is
present inside. Moreover, enclosures of the same defects form a \textbf{class}; one enclosure per class is tried, and the class survives with probability
$d_\cA\ge\alpha$. Next, a test examines the centered displacement field $v$ on a band~$D$, namely $[s/20,5.5s]$ for a physical test and $[s/20,88s]$ for an
auxiliary one; a physical test observes the region
$D_{\rm ins}=[s/40,8s]$. Besides the survival with probability $\alpha$ that is built into every test, the enclosed defects survive if the tests fail, which happens for one of three reasons:
\begin{enumerate}
\item \emph{large displacements}: $|v_x|^2>s^{.08}/2$ at some site of the
  band, or the left side of~\eqref{eq:test} exceeds $T/2$ for some list of
  blocks;
\item \emph{small margins}: for every shift, some crossing bond has
  margin at most $2s^{-P_0}$, or (auxiliary procedure only) some margin in
  the band is at most $16\alpha$;
\item \emph{frozen sets} (physical procedure only): an auxiliary frozen set lies in the
  observation region.
\end{enumerate}

The mean positions and the strain are defined in Sections~\ref{a:F1}--\ref{geom:frames}.
\begin{itemize}
\item $Y=\E_\Pi X$ are the mean positions, and $a=a_j=1+s_j/\log z$ fixes the
  lattice spacing $2a_j$ at round $j$. Here, $s_j$ is the maximizer of
  Section~\ref{sec:pressure}; it is unrelated to the length $s=10^5r_i$.
\item For a bond $e$ with lattice vector $b$, in units of $1/\log z$:
  $s_e=(\log z)(|D_eY|-2a)$ is the change of length and $d_e=(\log z)(Q_e^TD_eY-ab)$ the
  change of the bond vector.
\item $\psi(x)=\min(|x|^2,|x|)$, and
  $E_\ar=\sum_{E_f}\psi(s_e)$, $E_\pr=E_\ar+\sum_{E_p}\psi(s_e)+\delta D\log z$,
  $E'=1+E_\beta+\Xi_\fr$ for $\beta=\ar,\pr$. Here, $\Xi_\fr$ counts physical
  observations, including the current erasure; in auxiliary comparisons
  $D=\Xi_\fr=0$.
\item $V_\varnothing$ is the area at distance greater than four from all
  centers (before averaging), and $e_Y=\dist(\nabla Y,a\,SO(2))$ for the
  affine interpolation of $Y$.
\item The strain bounds of Section~\ref{geom:frames}:
  \eqref{eq:fixedstrain} says $\sum_{E_f}\min(|d_e|^2,h^2)\le ChE'$ for
  $h\ge1$, and \eqref{eq:frames} bounds the differences of neighboring
  rotations and $\int\psi(\log z\,\dist(\nabla Y,a_jO(2)))$ by $CE'$.
\end{itemize}

Proposition~\ref{prop:absolute} is the input from Section~\ref{sec:trial}.
In it, the frozen increments are fixed, a set $I$ of margins is restricted
to intervals of widths $w_i<1$, and $q=|\widehat J|+|I|$. Relative to its
reference value ($F_*$ or $p_jV$), the logarithm of the integral is at most
$C(1+q+\dots)-cE_\beta+\sum_I\log w_i$. Thus, the integrand provides a
\textbf{strain penalty} $e^{-cE_\beta}$ and a \textbf{width gain}
$\prod_Iw_i$, and this section spends both.

Among the counting quantities, $\mathfrak B_0=\sum_bN_b$ is the sum over dyadic side lengths $b$ of the
number $N_b$ of grid squares within distance $Cb$ of a bad center, a fixed
layer, a prescribed covering center or the free boundary
(Section~\ref{geom:cover}). Finally, $E[v]$ and $W[v]$ are the single-site terms of
Section~\ref{a:S3}.

We write $\mathcal C$ for components of defects, and $\cA^\partial_i$
for the set of sites that represent the boundary vertex $\partial$ in
round $i$ of the auxiliary procedure (Section~\ref{sel:isolated}).

\subsection{Which defects are recorded}\label{sec:remaining}
The first task is to decide which defects a description records. As before, fix the round $j$. The integrals to be bounded are the integral
in~\eqref{eq:single} for one replacement, the partition function of a free rhombus, and the auxiliary
integrals that occur inside a physical one. Their integrand is the density
obtained by iterating Lemma~\ref{lem:prefix} over the rounds before $j$.

We record only the defects that \textbf{survive to time $j$}, that is, those
still present after the replacements of all rounds up to $j-1$.
Indeed, configurations in which a defect is erased at some round $i<j$ were already
resummed in that round (Proposition~\ref{prop:reverse} and
Lemma~\ref{lem:prefix}), so the erased defect leaves no trace other than the
factors produced by round $i$.

\label{sd:def:description} Accordingly, a \textbf{description} consists of the following data.
\begin{enumerate}
\item For each time $i\le j$, the frozen sets present at time $i$ that are still
  present at time $j$.
\item In the physical procedure, the locations of the bad centers and of the
  covering centers, each specified only up to a grid square of diameter less
  than $1/5$. Distinct centers are at distance at least two, so such a
  square contains at most one of them.
\item The bond graph up to isomorphism, the prescribed positions, and the current part of Section~\ref{a:T2} (an enclosure, a rotation, a shift and a translation cell). \end{enumerate} For the auxiliary procedure inside a physical integral, the frozen sets of item~1 are recorded only after the physical factors have been removed by Proposition~\ref{cor:descend}, which compares integrals after summing over the auxiliary descriptions that may change (Section~\ref{sec:closure}). The physical classes and their bands are determined in the original graph, before the joint auxiliary calculation is run.

The two kinds of grid squares are recorded on the physical configuration at time $j$, before the auxiliary procedure is run; when a site occurs several times in the list of covering centers, these occurrences are identified. Since a square of diameter less than $1/5$ contains at most one center, the squares, the fixed coordinates, the specified vertices and any retained numbering all refer to the same configuration. In particular, these squares impose no restriction on a position that the auxiliary procedure moves later; an initial restriction that is discarded is kept only in the conditional expectation of Section~\ref{a:O3}, or dropped for an upper bound. Finally, the auxiliary descriptions that may change in Proposition~\ref{cor:descend} are selected only after that comparison.

Descriptions are taken up to isomorphism, and we must say how the integrals over isomorphic data are counted. We use isomorphisms that preserve the lists, their orientations and changes of coordinates, the prescribed periodic images, and all distinctions already made, including the designated bad sites and covering centers with their squares; a list at a good site is recorded modulo the choice of its lattice axes. In a fixed enumeration, we take the first numbered representative of each finite set of such combinatorial data and transport the other data with it; this choice does not depend on whether a test is positive at the position being integrated. If $n$ names are free and the group of permutations preserving the data has order $a$, there are $n!/a$ numbered representatives, and relabeling the variables carries their integrals into one another. The unordered measure therefore gives the factor $1/a$, which we retain in identities and may omit for an upper bound. (At a retained boundary, the permutations fix its vertices pointwise. Equivalently, one can keep all numberings with their factorial throughout.) Note that the twelve actual choices at a starting disk, and the indices of walks, are still summed with their specified weights; there is no independent choice of twelve coordinate systems at each unfrozen site.

In the physical procedure, the grouping below is performed on recorded points rather than on actual positions: the centers of the recorded squares of the bad sites and of the covering centers of the walks, one point per occurrence, with repetitions allowed. The same points are used for the diameter test and for the locations of costs, with the same deterministic tie rule, while the whole set of each walk remains in the actual tests. The error made in this way is small. At the time of the joining and isolation decisions of round $i$, only sets of earlier rounds occur, so each site of such a set lies within $C(1+R_{i-1})$ of a recorded point of that set, by the definition of the covering balls and the bound on the physical length of a step; in round $H$, only the error of the grid occurs. Taking $B$ and then $z$ large, these errors are less than $r_i/10^5$. Consequently, an isolated component of diameter at most $r_i/200$ has all its actual sites within $r_i/190$ of any one of them, while all sites of the other components are farther than $(C_5-1)R_i$, so the proof below, which uses the annulus $[r_i/100,10R_i]$, is unchanged; we use $r_{i'}/190$ also in the nested case of the disjointness argument. Lemma~\ref{lem:localmass} in the physical procedure concerns these recorded points; to use it at another site of a set, we increase the constant in $w_i$ by the covering-radius constant, still choosing $B$ last. Finally, a connection of round $i$ costs only a choice within $CR_i$ of a recorded endpoint. We include the rooted walk indices in the count, with at most $12H_*^{2(k-1)}$ possibilities per walk of size $k$; this fits the logarithmic charges of Section~\ref{a:K3}, and it specifies all the intermediate paths, including repetitions.

Finally, we partition the integral by these original data first, using a fixed order for all discrete choices. If a restriction on an initial square is dropped later, the upper bound must still be summed over the original data, and the resulting enlarged integrals need not be disjoint.

\subsection{Grouping defects into components}\label{sel:isolated}
We now organize the recorded defects into \textbf{sets}, which are joined
into \textbf{components} as the rounds proceed, and we assign costs to them.
Given a description, the construction is deterministic.

A defect close to the boundary of the region cannot be enclosed by an enclosure, so it cannot be expected to accumulate cost through survival probabilities. We
therefore introduce a formal vertex $\partial$ and allow components to be
\textbf{attached} to it.
\begin{itemize}
\item In the physical procedure, $\partial$ stands for all free boundary
  squares.
\item In the auxiliary procedure, distances are graph distances. For each
  round $i$, let $\cA^\partial_i$ be the set of sites within graph distance
  $CR_i^\ar$ of a fixed site, a missing site, a missing bond, the free
  boundary, or an observation already protected at time $i$, together with
  the sites $x$ such that $(\log z)Q$ oscillates by more than $c(r_i^\ar)^{-1000}$
  within the lattice disk of radius $CR_i^\ar$ about $x$. Accordingly, in round $i$, $\partial$ stands for $\cA^\partial_i$.
\end{itemize}
In an auxiliary calculation inside a physical integral, the set $\cA^\partial_i$ must be taken somewhat larger. It contains the $CR_i^\ar$-neighborhoods of all genuine boundary restrictions in force in round $i$, in addition to those of the fixed sites, missing bonds, earlier or current protected observations and genuine free boundary. It also contains, from time zero, the endpoints of every bond meeting a fixed site; in particular, frozen bonds with a prescribed endpoint are assigned there from time zero, with the separate bound for such bonds in Lemma~\ref{lem:failure}. The condition on the oscillation of the orientations is retained. These enlargements do not change the counting. Indeed, an unexpanded boundary factor imposing a restriction has index $l<i$, so its entire set $V_\beta$, together with the neighborhood just added, lies within a larger fixed multiple of $R_i^\ar$ of a fixed site or the genuine boundary; and each observation at a time $h\le i$ has diameter $O(R_h^\ar)$ and contributes only $O((R_i^\ar)^2)$ sites. Since these sets are prescribed before the auxiliary summation, the estimate of $|\cA^\partial_i|$ in Section~\ref{a:K3} still holds with an enlarged constant. For a physical replacement, moreover, the suppression at $70s$ and all the surviving exterior selections left in the common measure are out of reach from the inner region: the latter miss the observed annulus through $8s$, the inner circle lies below $6.01s$, and all earlier neighborhoods fit in this gap by \eqref{eq:separation}. In particular, no artificial circle is counted in $\cA^\partial_i$.

For a single auxiliary replacement, we use the product obtained after Proposition~\ref{cor:descend}, and we restore the actual strip factors by \eqref{eq:fixcompare}. We must show that the defects of the old interior need no attachment to the boundary. Every recorded defect of the old interior lies within $2r^\ar_j$ of the center, and, once $B$ is increased in \eqref{eq:separation} to accommodate the constants of the following comparisons, the union of their required earlier neighborhoods lies inside radius $3r^\ar_j$, far from the added prescribed layer. In this region, no prescribed restriction of a round $i<j$ can be active, by persistence, and no selection whose index is at least $j$ can be pending, since either would forbid the current replacement. The earlier selections that survive in the interior have been treated in Proposition~\ref{cor:descend}: their sets $V_\beta$ count as ordinary frozen sets from their insertion times, with no previous restriction in this product. On the other hand, an earlier surviving selection in the exterior cannot reach the core, since $D_\beta\subset V_\beta$ and the annulus is clean. Moreover, since the comparison concerns $h_i$ in \eqref{eq:multiround}, a selection that was erased cannot cause a further exclusion. Finally, on positive erasure weight, $(\log z)\operatorname{osc}Q\le4(r^\ar_j)^{-1000}<c(r^\ar_i)^{-1000}$ there. Together, these facts show that no attachment is needed for these defects. The same proof works on the complete graph with reconstructed retained positions.

The construction starts with the initial sets, at time $i_0$.
\begin{itemize}
\item \emph{Physical procedure} ($i_0=H$). Each bad center is an initial set,
  of cost $m_H$.
\item \emph{Auxiliary procedure} ($i_0=0$). Let $J\subset\widehat J$ be the
  frozen bonds both of whose endpoints are free, and give each $e\in J$ a
  designated endpoint $x_e$. Of these, bonds with $x_e\in\cA^\partial_0$ are attached to $\partial$ directly. For the remaining bonds, we choose by a greedy algorithm a maximal family of pairwise disjoint balls $B_L(x_e)$
  of radius $L$. We assign each remaining bond $e$ to the first selected
  ball that meets $B_L(x_e)$ (one exists, by maximality), and give each
  selected center the cost $m_0$. Then, the bonds assigned to one selected ball form an initial set. Finally, let $n_L$ be the number of selected balls.
\end{itemize}
A bond $e$ assigned to the ball about $x_f$ has $|x_e-x_f|\le2L$, so
every initial set has diameter at most $CL$ and carries cost $m_{i_0}$.
We write $\cM_\ar$ and $\cM_\pr$ for the total costs in the two procedures
after all the operations below, and $\cM$ for either.

Each round $i_0\le i<j$ then performs three operations, in this order.
\begin{enumerate}[label=(\roman*)]
\item \emph{Joining.} Any two sets at distance at most $C_5R_i$ are
  joined, and a set at distance at most $C_5R_i$ from $\partial$ becomes
  attached. Here, distances are always measured between actual sites, also for
  sets that are already attached: attachment does not make two sets close to
  each other. Joins and attachments are never undone, so components only
  grow.
\item \emph{Adding.} Each frozen walk set $D_\sigma$ created in round $i$ and
  surviving to time $j$ is added as a new set, of cost $0.70\,m_i$ per
  covering center (counted with multiplicity). Each auxiliary $V_\beta$
  created in round $i$ and surviving to time $j$ is added as a new set, of
  cost $2m_i$. Covering radii and the steps between successive covering
  centers are $O(R_i)$ (Section~\ref{a:S3}, Proposition~\ref{cor:descend}). Since
  $k\ge2$, every new set carries cost at least $1.4\,m_i$ within distance
  $CR_i$ of each of its sites.
\item \emph{Gaining.} A component that is isolated in round $i$
  (Section~\ref{sd:def:isolated}) and has diameter at most $r_i/200$
  gains the cost $\Delta_i$, placed at one of its sites.
\end{enumerate}
Sets added in round $i$ take part in the joining from round $i+1$
on. Figure~\ref{sd:fig:rounds} illustrates one round.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
  \fill[gray!30] (-0.7,-2.4) rectangle (0,2.4);
  \draw[thick] (0,-2.4) -- (0,2.4);
  \node[rotate=90] at (-0.35,0) {boundary $\partial$};
  \fill (1.0,1.5) circle (2.2pt); \fill (1.25,1.65) circle (1.8pt);
  \draw[densely dashed] (0.92,1.5) -- (0,1.5);
  \node[align=left,anchor=west] at (1.55,1.55) {within $C_5R_i$ of $\partial$:\\ attached};
  \fill (1.6,-1.0) circle (2pt); \fill (1.8,-0.85) circle (1.6pt);
  \fill (3.2,-1.3) circle (2pt); \fill (3.35,-1.15) circle (1.6pt);
  \draw[thick] (1.8,-0.92) -- (3.15,-1.25);
  \node[align=center] at (2.5,-1.95) {within $C_5R_i$ of each other:\\ joined};
  \begin{scope}[shift={(8.3,0)}]
    \draw[densely dotted] (0,0) circle (2.25);
    \fill[gray!15,even odd rule] (0,0) circle (1.6) (0,0) circle (0.5);
    \draw (0,0) circle (1.6); \draw (0,0) circle (0.5);
    \fill (-0.06,0.1) circle (2pt); \fill (0.08,0.16) circle (1.5pt);
    \node[font=\scriptsize] at (0,-0.22) {$\mathcal C$};
    \node[font=\scriptsize] at (0,1.05) {no defects};
    \node[font=\scriptsize] at (-30:0.78) {$r_i$};
    \node at (205:1.9) {$R_i$};
    \node at (305:2.55) {$C_5R_i$};
  \end{scope}
  \node[align=left,anchor=west,text width=3.4cm] at (10.75,0)
    {isolated: the annulus is an enclosure of round $i$, which survived;
     $\mathcal C$ gains the cost $\Delta_i$};
\end{tikzpicture}
\caption{One round of the construction of Section~\ref{sel:isolated}
(schematic and not to scale: in fact $R_i/r_i=4\cdot10^{11}$, and $C_5$ is a
large constant). Sets within $C_5R_i$ of each other are joined, and sets
within $C_5R_i$ of $\partial$ become attached. A component that is neither
joined nor attached is isolated. If its diameter is at most $r_i/200$, the
clean annulus of radii $r_i$ and $R_i$ around it is an enclosure of round $i$.
Because the component survives, this enclosure survived, and the
component gains the cost $\Delta_i$ (Section~\ref{a:K2}).}
\label{sd:fig:rounds}
\end{figure}

The construction has the following properties.
\begin{itemize}
\item In~\eqref{eq:single}, the family of sets is nonempty, lies within
  $CR_j$ of the prescribed root (the center of the enclosure), and is not
  attached to $\partial$. This follows from Lemma~\ref{ann:success}, which
  places the enclosed defects near the center, and from $R_{j-1}=R_j/B$.
\item In an auxiliary sum inside a physical integral, components may be
  attached to $\partial$, and the family may be empty.
\end{itemize}

\subsection{How components accumulate cost}\label{a:K2}

\label{sd:def:isolated}
So far, costs are attached to defects when they first appear. This subsection explains how a component gains further cost as the rounds proceed, the mechanism that replaces the induction over the level of contours. A component is \textbf{isolated in round $i$} if, after the joining step of
round $i$, it is still a component by itself (it was not joined to any other
component) and it is not attached to $\partial$. Since attachments are never
undone, the second condition excludes attachments made in round $i$ and in
all earlier rounds.

Rule (iii) of Section~\ref{sel:isolated} gives an isolated component of diameter
at most $r_i/200$ the extra cost $\Delta_i$. The reason is this. Such a
component $\mathcal C$ is surrounded by a clean annulus, so round $i$ has an enclosure enclosing exactly the defects of $\mathcal C$. Since these defects
survive to time $j$, the enclosure survived, and its survival probability
is a factor of the integrand: it is the factor $d_\cA$ in the product $\cL$
of the representation in Lemma~\ref{lem:prefix}, for the class $\cA$ of
round-$i$ enclosures about $\mathcal C$. This factor is small, and it pays
for $\Delta_i$ (Lemma~\ref{lem:failure}). For this, distinct gains must use
distinct surviving classes,
so that no survival probability is used twice. We check this first for
the auxiliary procedure and then, in Lemma~\ref{ann:classes}, for the
physical one, where two exceptional situations must be paid for in
another way.

\begin{lemma}\label{sd:lem:auxisolated}
Let $\mathcal C$ be a component of the auxiliary procedure, formed with the sets present before the additions of round $i$, that is isolated in round $i$ and has diameter at most $r_i/200$, and let $x$ be a site of
$\mathcal C$. Then, every frozen set of $\mathcal C$ lies within distance $r_i$ of
$x$, no other frozen set recorded at time $i$ lies within distance $R_i$ of
$x$, and the
conditions of Section~\ref{ann:tests} on fixed sites and on the variation of the orientations hold in the lattice disk of radius $R_i$ about $x$, also after the
substitutions of Proposition~\ref{cor:descend}. Consequently, round $i$ has a
class of enclosures determined by the frozen sets of $\mathcal C$, the survival probability of this class occurs in the density, and distinct pairs $(\mathcal C,i)$ give distinct classes.
\end{lemma}

\begin{proof} Let $x$ be a site of a component as in the lemma, formed with the sets present \emph{before} the additions of round $i$. Its sites lie within graph distance $r^\ar_i/200$ of $x$ and hence within lattice distance $r^\ar_i/100$, since a step has length two. All other components are farther than $C_5 R^\ar_i$. On the complete enlarged disk, lattice distances of order $R^\ar_i$ can be traversed in at most $C R^\ar_i$ graph steps. Thus, the enclosure centered at $x$ exists. Every candidate of its class surrounds the same nonempty set, so its center is at distance $O(r^\ar_i)$ from $x$. The entire required inspection of \emph{each} such candidate fits in the enlarged disk, by taking the neighborhood constant and $C_5$ large. This inspection encounters no fixed site, missing bond or restriction, and it passes the orientation cutoff, so the only possible failures are the numerical ones of Section~\ref{ann:tests}. The factor $d_{\mathcal A}$ for this class occurs in $\mathcal L_i(h_i)$, and distinct such components give distinct factors. Hence, \eqref{cl:rej} applies to the average over the entire class. Note that the argument says nothing about which classes were encountered in the actual history.
\end{proof}

In the physical procedure, the enclosure is not located by an auxiliary frozen set, although the component may consist of physical frozen sets alone, and the lattice coordinates around $\mathcal C$ must be reconstructed from the disk positions. Moreover, two things can go wrong: the surrounding annulus may
be empty of disks, or the coordinates may fail to close up around the
annulus (a dislocation). The next lemma shows that each of these situations
is itself expensive, so it can pay for $\Delta_i$ in place of a survival probability.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
  \def\ri{0.85}\def\ro{2.6}
  \fill[blue!18] (-45:\ri) arc[start angle=-45,end angle=45,radius=\ri]
     -- (45:\ro) arc[start angle=45,end angle=-45,radius=\ro] -- cycle;
  \fill[red!18] (135:\ri) arc[start angle=135,end angle=225,radius=\ri]
     -- (225:\ro) arc[start angle=225,end angle=135,radius=\ro] -- cycle;
  \fill[violet!30] (45:\ri) arc[start angle=45,end angle=135,radius=\ri]
     -- (135:\ro) arc[start angle=135,end angle=45,radius=\ro] -- cycle;
  \fill[violet!30] (225:\ri) arc[start angle=225,end angle=315,radius=\ri]
     -- (315:\ro) arc[start angle=315,end angle=225,radius=\ro] -- cycle;
  \draw (0,0) circle (\ri); \draw (0,0) circle (\ro);
  \foreach \a in {45,135,225,315} \draw (\a:\ri) -- (\a:\ro);
  \node at (0:1.75) {$S_1$ only};
  \node at (180:1.75) {$S_2$ only};
  \node at (90:1.75) {$O_1$};
  \node at (270:1.75) {$O_2$};
  \draw[blue!70!black,thick,|-|] (-135:2.95) arc[start angle=-135,end angle=135,radius=2.95];
  \node[blue!70!black] at (0:3.35) {$S_1$};
  \draw[red!70!black,thick,|-|] (45:3.3) arc[start angle=45,end angle=315,radius=3.3];
  \node[red!70!black] at (180:3.7) {$S_2$};
  \fill (-0.06,0.08) circle (2pt); \fill (0.1,0.14) circle (1.5pt);
  \node[font=\scriptsize] at (0,-0.25) {$\mathcal C$};
  \node[align=left,anchor=west,text width=4.6cm] at (4.3,0.2)
   {Coordinate systems agree on $O_1$ (normalization).\\[3pt]
    On $O_2$ they differ by a lattice isometry $g$.\\[3pt]
    Rigidity: $g$ is a translation by $\tau\in\Lambda$.\\[3pt]
    $\tau=0$: an enclosure (case (a)).\\
    $\tau\ne0$: a dislocation, costing $\ge c\log z/\delta$ (case (c)).};
\end{tikzpicture}
\caption{The two-sector argument in the proof of Lemma~\ref{ann:classes}
(not to scale). The annulus $A'=\{r_i/20\le|y-x|\le4R_i\}$ is covered by the
sectors $S_1$ (angles $[-3\pi/4,3\pi/4]$) and $S_2$ (angles
$[\pi/4,7\pi/4]$), each of opening $3\pi/2$, which overlap in the two quarter
sectors $O_1$ and $O_2$. Each sector is simply connected and free of
bad centers, so it carries a single-valued lattice coordinate system.}
\label{sd:fig:sectors}
\end{figure}

\begin{lemma}\label{ann:classes}
Let $\mathcal C$ be a component of the physical procedure that is isolated
in round $i$ and has diameter at most $r_i/200$, and let $x$ be a site of
$\mathcal C$. Then, exactly one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Enclosure)} Round $i$ has an enclosure centered at the lattice
  site nearest to the rigid image of $x$; its class is determined by
  $\mathcal C$ and survived.
\item \emph{(Empty band)} No center lies within distance four of the
  annulus $[r_i/10,5R_i]$ about $x$. Then, the band $[R_i,2R_i]$ about $x$
  contributes at least $cR_i^2$ to $V_\varnothing$.
\item \emph{(Dislocation)} The annulus is occupied, but the lattice
  coordinates continued around it return translated by a nonzero lattice
  vector. Then, for every mean configuration $Y$, the integral
  $\int\psi(e_Y\log z)$ over the annulus $[r_i/20,4R_i]$ about $x$, which is
  part of the left side of~\eqref{eq:frames}, is at least $c\log z/\delta$.
\end{enumerate}
Distinct pairs $(\mathcal C,i)$ in case (a) give distinct classes, and the
bands used in cases (b) and (c) for distinct pairs are pairwise disjoint,
so their contributions to $V_\varnothing$ and to~\eqref{eq:frames} add up.
\end{lemma}

\begin{proof}
We first find a clean annulus. Note that $\mathcal C$ may consist of frozen sets alone, without any bad center (as for an enclosure that surrounds only a frozen walk set); the argument uses only that the annulus below is clean. The component $\mathcal C$ lies within $r_i/200$ of $x$. Moreover, every other component, and the free boundary, is farther than $C_5R_i$ from $\mathcal C$, since $\mathcal C$ was neither joined nor
attached. For $C_5$ and $B$ large, it follows that the annulus
$A=\{y:r_i/100\le|y-x|\le10R_i\}$ contains no boundary square, no bad center
and no frozen set.

Next, we show that the annulus is either occupied or empty. By Section~\ref{geom:charts}, away from
bad centers the set of points within distance four of some center is relatively
open and closed. The annulus $[r_i/10,5R_i]$ about $x$ is connected and lies
in $A$, so it is either entirely within distance four of centers
(\textbf{occupied}) or entirely farther than four from all centers. In the
second case, we are in case (b): the band $[R_i,2R_i]$, of area
$3\pi R_i^2$, consists of points counted in $V_\varnothing$.

Suppose now that the annulus is occupied. We put lattice coordinates on two overlapping sectors: let $A'=[r_i/20,4R_i]$ about $x$ (Figure~\ref{sd:fig:sectors}). To this end, we cover $A'$ by two opposite sectors
$S_1,S_2$ of opening angle $3\pi/2$; their intersection consists of two
sectors $O_1,O_2$ of opening angle $\pi/2$. Each $S_k$ is simply connected
and free of bad centers, so the inverse lattice coordinates continue to a
single-valued coordinate system on it (Section~\ref{geom:charts}). We normalize the two coordinate systems to agree on $O_1$. On $O_2$, they then differ by a lattice isometry $g$,
which is determined by the neighbor lists and the periodic images.

Geometric rigidity now compares the two coordinate systems. To this end, let $Y$ be any mean configuration, viewed as a map
from lattice coordinates to positions. On the image of each $S_k$, we choose a similarity $\Sigma_k$ of ratio $a_j$ that best approximates $Y$. By the
geometric rigidity theorem \cite[Theorem~3.1]{FJM} and the Poincar\'e
inequality, which apply uniformly on these sectors by scaling and
by~\eqref{geom:metric}, the root mean square error of this approximation is
at most $C\|e_Y\|_2$, where $\|e_Y\|_2$ is the $L^2$ norm over the annulus.
Both $O_1$ and $O_2$ contain disks of radius $cr_i$, and $R_i/r_i$ is a fixed
constant. Comparing the approximations on these disks therefore shows that
$\Sigma_1$ and $\Sigma_2$ differ by at most $C\|e_Y\|_2$ throughout, and
likewise $\Sigma_1$ and $\Sigma_2\circ g$.

It follows that $g$ is a translation. Moreover, the fitting conditions give $e_Y\le C\delta$ pointwise, hence $\|e_Y\|_2\le C\delta R_i$. Combining the two comparisons just made, the linear part of $g$ lies within $C\delta$ of
the identity. It belongs to the twelve-element group $\cP$, whose other
elements are at fixed positive distance from the identity, so, for small
$\delta$, the linear part is the identity and $g$ is translation by a vector
$\tau\in\Lambda$.

A nonzero translation is costly. If $\tau\neq0$, then $|\tau|\ge2$, so the physical translation has length at least $2a_j$, and the comparison of the two approximations gives $2a_j\le C\|e_Y\|_2$. Since $e_Y\le C\delta$ and $(\log z)\delta\ge1$,
we have $\psi(e_Y\log z)\ge e_Y^2\log z/(C\delta)$ pointwise. Integrating, we obtain $\int\psi(e_Y\log z)\ge \log z\|e_Y\|_2^2/(C\delta)\ge c\log z/\delta$. Finally,
\eqref{eq:frames} measures the distance of $\nabla Y$ to $a_jO(2)$ rather than
to $a_jSO(2)$; the two agree here, because $\nabla Y$ is within $C\delta$ of
$a_jSO(2)$ while the reflections $a_j(O(2)\setminus SO(2))$ are at distance at
least $ca_j$. This is case (c).

Otherwise, there is an enclosure. If $\tau=0$, the coordinates
are single-valued on $A'$. By~\eqref{geom:metric}, they are close to a rigid motion; let the center be the lattice site nearest the rigid image of $x$.
Moreover, the image of the inner boundary of $A'$ lies within $r_i/8$ of the center,
and the image of the outer boundary surrounds the lattice disk of radius
$3R_i$. Hence, the lattice annulus of radii $r_i$ and $R_i$ about the center
is clean, while the coordinates do not extend over the inside, which contains $\mathcal C$, to a triangular lattice configuration without frozen sets. This is an enclosure; its class is
determined by the defects of $\mathcal C$, and it survived because
$\mathcal C$ survives. This is case (a).

It remains to check distinctness and disjointness. To this end, let $(\mathcal C,i)$ and $(\mathcal C',i')$ be distinct isolated pairs, with sites $x,x'$ and
$i\le i'$. If $i=i'$, then $|x-x'|>C_5R_i>20R_i$, so the bands about $x$ and
$x'$ are disjoint and the enclosed defects differ. If $i<i'$ and
$\mathcal C\subset\mathcal C'$, then $|x-x'|\le r_{i'}/200$, and everything
used for $(\mathcal C,i)$ lies within $10R_i+r_{i'}/200<r_{i'}/100$ of $x'$,
inside the hole of the clean annulus of $(\mathcal C',i')$. If $i<i'$ and
$\mathcal C\not\subset\mathcal C'$, the component containing $\mathcal C$ at
round $i'$ is farther than $C_5R_{i'}$ from $\mathcal C'$, so the bands of
$(\mathcal C,i)$ lie beyond $10R_{i'}$ from $x'$. In all cases, the classes are distinct and the bands are disjoint.

A further point concerns cases (b) and (c): since the positions move, the bands must be identified in a fixed geometry. In case~(c), we distinguish the annulus of the original positions from its image at the mean. For a fixed description and a part of positive weight, we choose one realizing configuration for the geometric argument, continue the coordinates on its two sectors (taken slightly smaller inside the available clean annulus, to allow for rounding and whole triangles), and retain the corresponding sets of lattice triangles and their transitions. The overlapping coordinate domains, the two overlap disks of radius $cr_i$ and the returned isometry then belong to these fixed coordinates, and the mean map $Y$ is evaluated on the same triangles. The two rigidity estimates use these coordinate domains, with the integrals of $e_Y$ taken there; for a nonzero translation, they give $\|e_Y\|_2\ge c$ on that union, and, since $e_Y\le C\delta$,
\[
 \int\psi\big((\log z)e_Y\big)\ \ge\ \frac{c\log z}{\delta}\int e_Y^2\ \ge\ \frac{c'\log z}{\delta}.
\]
Different such bands use disjoint triangles in the realizing configuration, by the separation already proved, and the triangles keep their identities in the old interior preserved by the exchange; hence, the integrals over these disjoint sets of triangles can be summed. In particular, we never need to assume that a free covering center stays in its original small grid square after the auxiliary moves. For an empty band, similarly, we use the vacant area of the original geometry and the fixed exposed edges of Lemma~\ref{tl:lem-preserve}: a point farther than four from the original centers lies outside the union of their elementary triangles, that union is unchanged where its boundary is prescribed, and an empty subannulus at distance greater than four from the union, obtained by shrinking the band at each edge by a fixed constant, remains vacant. The same fixed geometry is used for the graph count and for its assignment to the descriptions.

For one physical replacement, we fix an original realization of the prescribed description before the auxiliary calculation, and we check that the estimates of $Y$ above can be carried out on it. In this realization, all enclosed frozen sites and bad centers lie within $1.05r_j$ of the center, and, when there are earlier rounds, all the annuli used above have outer radii at most $10R_{j-1}$. These annuli fit well inside the part of the original graph that is preserved on passing to the reference torus, since $10R_{j-1}\ll r_j$ and the numbered annulus of the current successful physical test begins far outside this central region. Moreover, the auxiliary calculation preserves all lists and periodic images, and both exchanges preserve the inner graph and all its triangles. Thus, the two sector maps and the lattice isometry obtained around the hole can be read on the original triangles, with a layer of whole triangles added to the sectors inside the available annulus; these maps give the domains for the estimates of $Y$ above, and their images in lattice coordinates are uniformly bi-Lipschitz on each sector, by \eqref{geom:metric}. In particular, the estimates do not require the original physical center of the annulus to occupy its original square at the mean.

For completeness, we check that the vacant area used for an empty band is also preserved in the passage to the reference torus. To this end, we compare any admissible placement of the enlarged integral with the original realization of that description. Both have the same graph, fixed coordinates and periodic images, and both satisfy~(H), so Lemma~\ref{tl:lem-preserve}(e) gives identical vacant sets before the exchange, even if no history starting in the original grid squares reaches this placement. It remains to see that the band stays away from the exchanges. In both configurations, the circles in the common numbered annulus at radii between $s/20$ and $s/10$ surround the whole central region in question, and their centers agree up to $O(\delta R_j+R_{j-1})$, by \eqref{geom:metric} and the unchanged outer layer of Section~\ref{a:O3}; for our choices of $B$ and $z$, this is much less than $s/1000$. Therefore, once a fixed width is removed from both ends, the empty band lies on the unchanged side of both exchanges, at distance greater than four from every new site, and it contributes at least $cR_i^2$. Finally, disjointness can be checked in the original realization, for all the bands at once.
\end{proof}

We can now prove the structural fact announced at the beginning of the
section. To state it, put $w_{i_0}=CL$ and $w_{i+1}=C_7R_i$, where $C_7$ is a large constant chosen
before $B$. Note that $w_i\le C_7R_i/B$, so $4w_i<r_i/200$ once $B$ is large.

\begin{lemma}\label{lem:localmass}
Let $i_0\le i\le j$ and let $y$ be a site of a set present at time $i$.
Then, the component of $y$ either has total cost at least $m_i$ located
within distance $w_i$ of $y$, or is attached to $\partial$ at a point within
distance $w_i$ of $y$.
\end{lemma}

\begin{proof}
We argue by induction on $i$.

For the base case $i=i_0$, note that initial sets have diameter at most $CL$ and carry
cost $m_{i_0}$: a bad center carries $m_H$ itself, and an auxiliary bond is
within $2L+2$ of a selected center of cost $m_0$, unless it is attached
directly.

For the induction step, assume the statement at time $i$, and let $y$ be a
site of a set present at time $i+1$, that is, after round $i$.

If $y$ belongs to a set added in round $i$, that set alone has cost at least
$1.4\,m_i\ge m_{i+1}$ within $CR_i\le w_{i+1}$ of $y$, by rule (ii) and
\eqref{sd:eq:mgrowth}.

Otherwise, $y$ belongs to a set that was already present at time $i$. We follow the connections of its component, each of length $O(R_i)$, starting from
$y$, and stop at the first of the following events:
\begin{enumerate}
\item an attachment to $\partial$ is reached;
\item a site of a different component of time $i$ is reached;
\item a site $y'$ with $|y'-y|>2w_i$ is reached.
\end{enumerate}
In the first case there is an attachment within $2w_i+O(R_i)\le w_{i+1}$ of $y$.
In the second and third cases, we apply the induction hypothesis at $y$ and at the
reached site $y'$. Moreover, in the second case, the two costs belong to different components
of time $i$, and, in the third, they lie in the disjoint balls $B_{w_i}(y)$ and
$B_{w_i}(y')$; either way they are disjoint, so the total is at least
$2m_i\ge m_{i+1}$, within $3w_i+O(R_i)\le w_{i+1}$ of $y$. (If the
hypothesis gives an attachment instead, at either end, that attachment lies
within $3w_i+O(R_i)\le w_{i+1}$ of $y$, and the conclusion holds.)

If none of these events occurs, the whole component of $y$ lies in
$B_{2w_i}(y)$, so it has diameter at most $4w_i<r_i/200$; it was not joined
to any other component, and it is not attached, since no attachment was
reached. Hence, it is isolated in round $i$ and gains $\Delta_i$ at one of its sites, within $2w_i$ of $y$. By
the induction hypothesis (whose attachment alternative is excluded), it already had cost at least $m_i$ within $w_i$ of $y$, so it now has at least
$m_i+\Delta_i=m_{i+1}$ within $w_{i+1}$ of $y$.
\end{proof}

\subsection{Preparations concerning surviving enclosures}\label{ann:failure}
Each gain of Section~\ref{a:K2} is paid for by a survival probability that is
retained in the integrand. Before estimating these probabilities in
Section~\ref{a:M2}, we collect the facts that make the estimate possible.

\begin{enumerate}
\item\label{sd:R1} \emph{Rotations.} By Section~\ref{ann:tests}, $1-\bar\chi$ is at most the
  average failure probability over any arc of rotations of length $2/(s\log z)$.
  We use the arc of rotations within $1/(s\log z)$ of the rotation $U$ chosen in
  Section~\ref{geom:frames}, and we fix it before the auxiliary replacements, as required for the orientations used in~\eqref{eq:split}.
\item\label{sd:R2} \emph{Earlier rotation tests succeed.} Sites where the rotations
  oscillate too much belong to $\cA^\partial_i$ (Section~\ref{sel:isolated}), and
  isolated components avoid them. Therefore, the rotation factors of the earlier
  auxiliary tests equal one.
\item\label{sd:R3} \emph{Observations persist.} Positions observed in a test are not
  changed by later replacements (Section~\ref{sec:obs}, Lemma~\ref{lem:prefix}),
  and the exchange of Proposition~\ref{prop:exchange} preserves the law
  inside. Hence, an event about observed positions at time $i$ is still an event
  about the configuration at time $j$.
\item\label{sd:R4} \emph{Free endpoints.} Every margin in question belongs to a bond with a free endpoint that is not an endpoint of a frozen bond, with a unit displacement direction that changes the margin at unit speed and no other selected margin. Indeed, the observation found no frozen set in its region, and no frozen bond is created later (Section~\ref{a:O2}). Moreover, in an earlier auxiliary survival factor evaluated on $h_i$, every final frozen bond is already present, and the clean test band excludes it as well. Frozen walk sets and sets $V_\beta$ created after the observation may cover the endpoint, but they impose no equality constraint on its coordinates.
\item\label{sd:R5} \emph{Disjoint neighborhoods.} Each shift has $O(s^2(1+\log s))$
  crossing bonds. Moreover, crossings for different shifts have disjoint neighborhoods of radius $40$ (Section~\ref{a:X2}), which contain the bonds affected by the endpoint motions, and so do crossings for different tests,
  by the separation of tests (Section~\ref{ann:tests}).
\item\label{sd:R6} \emph{A chain of squares.} We cover the band $D$ of the test by a fixed chain of lattice squares of side comparable to $s$, consecutive ones
  overlapping in at least $cs^2$ sites. Their union $D'$ lies in
  $D_{\rm ins}$ in the physical procedure and in $[s/40,96s]$ in the
  auxiliary one. On $D'$, the kernel estimate of Section~\ref{geom:kernel} holds
  relative to the mean over the band.
\item\label{sd:R7} \emph{From the test to the mean positions.} A test at time $i$ uses
  $u_x=\log z[Q^T(X_x-X_o)-a_i(x-o)]$. At the mean positions $Y$ of time $j>i$,
  the increment of the centered field $v$ along a bond $e$ with lattice
  vector $b$ is
  \[
   D_ev=(\log z)(Q^TD_eY-a_ib)=d_e+\eta_e,\qquad
   \eta_e=(\log z)(Q^T-Q_e^T)D_eY+(s_j-s_i)\,b,
  \]
  using $d_e=(\log z)(Q_e^TD_eY-a_jb)$ and $a_k=1+s_k/\log z$. The first term of
  $\eta_e$ vanishes in the physical procedure, where $Q_e=Q$, and is
  $O(s^{-1000})$ in the auxiliary one, where the rotations differ by
  $O(s^{-1000}/\log z)$. The second term is $O(e^{-cm_i})$ by~\eqref{eq:drift}.
  Since a band has $O(s^2)$ bonds and $\log s=o_z(m_i)$
  by~\eqref{eq:numeric},
  \begin{equation}\label{sd:eq:eta}
    \sum_{e\subset D'}|\eta_e|^2\le Cs^2\big(s^{-2000}+e^{-cm_i}\big)
    =o_z(m_i).
  \end{equation}
\end{enumerate}

\subsection{Costs of frozen sets and survival probabilities}\label{a:M2}

We can now bound the weights that pay for the costs, beginning with the retained survival probabilities. To this end, let $\cA$ be a class retained for a gain. Averaging over the enclosures of
the class and over the rotations of the arc in item~\ref{sd:R1}, and using
$\bar\chi\le1$,
\[
 d_\cA=1-(1-\alpha)\operatorname{avg}\bar\chi
 \le\alpha+\operatorname{avg}(1-\bar\chi)
 \le e^{-T}+\P(\text{case }1)+\P(\text{case }2)+\P(\text{case }3).
\]
For the smoothed auxiliary tests this still holds: each smooth factor
equals one up to the threshold of the corresponding case, so it is less than
one only on the event of that case, and the rotation factors equal one by item~\ref{sd:R2}. Next, we expand the product of the retained survival probabilities
accordingly: each retained survival probability is attributed to one of four terms, the
constant $e^{-T}$ or the probability of one of the three cases. We then estimate each term, for a fixed attribution.

Case~3 is paid for by auxiliary cost. For each surviving class attributed to case~3, an auxiliary frozen set lies in the
observation region of the test. We choose one frozen site per such test, in a fixed order. Then, the balls of radius $2w_i$ about the chosen sites (with $w_i$
of the auxiliary procedure) are pairwise disjoint and avoid the earlier
unavailable sites, by the separation of tests in Section~\ref{ann:tests}. The witnesses are selected after Proposition~\ref{cor:descend} has been applied, on the final surviving lists, with their correct times of selection. For each such test, we use the component construction of Section~\ref{sel:isolated} on the \emph{final survivors}, stopped just before the protection at time $i$. The earlier attachment sites and their enlargements by $C_5R_l+2w_i$, $l<i$, miss the witness, by the separation of tests and the constancy of the orientation on $D_{\rm det}$ (Section~\ref{ann:tests}). Thus, Lemma~\ref{lem:localmass} gives cost at least $m_i$ inside $B_{w_i}$ from final survivors. The observation protects the frozen set that it found, which therefore persists to time $j$ (Section~\ref{a:O2}); we do not need that it protects every other set in $B_{w_i}$. The larger balls for different witnesses are disjoint, and each cost is charged once. Hence,
\begin{equation}\label{sd:eq:case3}
 \sum_{\text{classes surviving in case 3}}m_i\;\le\;\cM_\ar .
\end{equation}

Each such class will use $.05\gamma_\ar m_i$ of this disjoint auxiliary cost, and it remains to check that these portions are indeed disjoint. Consider a physical test observed at time $i$ in case 3. After the substitutions, we read a witness on the final list, with insertion time at most $i$. This witness is still present at the end, because a protected site cannot lose its frozen set: an erasure would have to change the entire set. The descending comparison does not disturb it either. Indeed, in Proposition~\ref{cor:descend}, the union at the observation agrees when the insertion precedes or coincides with the observation, while for later insertions, the absence condition and separation leave the observation unchanged. To locate the cost, we use Lemma~\ref{lem:localmass} at time $i$, before the joins of that round. The earlier attachment sites, enlarged by $C_5 R^\ar_l+2w_i$ for $l<i$, miss the witness, by \eqref{eq:separation}, the separation of the determining regions, the constancy of the orientation there and the genuine boundary estimate above. Since the present observation is first protected at time $i$, the disjoint balls of radius $2w_i$ therefore supply the distinct portions of cost in \eqref{sd:eq:case3}.

The remaining terms are handled by the following lemma, which is the main
estimate of this section. It spends a fixed fraction of the strain penalty
and half of the width gain of Proposition~\ref{prop:absolute}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.62cm,y=0.62cm,font=\small,>=stealth]
  \begin{scope}
    \clip (-2.4,-1.3) rectangle (10.4,5.7);
    \foreach \i in {-7,...,11} \foreach \j in {-2,...,7}
      \fill[gray!50] ({\i+0.5*\j},{0.866*\j}) circle (1.3pt);
  \end{scope}
  \foreach \k in {0,...,6} \foreach \l in {0,...,5}
    \fill ({\k+0.5*\l},{0.866*\l}) circle (2.1pt);
  \draw[line width=2.2pt,red!70!black] (-1,0) -- (0,0);
  \node[red!70!black,above] at (-0.5,0.05) {$e$};
  \node[below] at (0,-0.1) {$p$};
  \node[below] at (-1,-0.1) {$p'$};
  \draw[->,very thick] (0,-0.75) -- (6,-0.75) node[midway,below] {direction $b_1$};
  \foreach \k in {0,3,6} \draw[->,thick] (\k,0) -- ++(2.5,4.33);
  \node[right] at (8.7,3.9) {direction $b_2$};
\end{tikzpicture}
\caption{Why a selected bond with a large increment is costly (proof of Lemma~\ref{lem:failure}; schematic, with $c'L=6$). The frozen bond $e=(p,p')$ has a large increment, so
$|v_p|\ge L/7$. Because the component of $v$ along a bond direction decreases
by at most a constant per step in that direction, $|v|$ stays of order $L$
along the path from $p$ in the direction $b_1$ (the bond direction closest to
$v_p$), and then along the paths in a second direction $b_2$. The black sites,
of which there are of order $L^2$, all have $|v|\ge L/112$, which forces
$\|v\|_2\ge cL^2$. (The direction $b_2$ may change from point to point of
the first path; there are at most four choices.)}
\label{sd:fig:paths}
\end{figure}

\begin{lemma}\label{lem:failure}
Fix a description and an attribution of the retained survival probabilities. Let the
sum $\sum T$ run over the surviving classes attributed to $e^{-T}$, to case 1 or to case 2, with $T=\rho m_i$ for a class surviving round $i$. Using a fixed
fraction of $E_\beta$ and half of the width gain $-\sum_I\log w_i$ in
Proposition~\ref{prop:absolute}, the negative logarithm of the weight,
after integrating out the frozen increments, is at least
\begin{equation}\label{eq:edgeweight}
 c\left(\sqrt{m_0}|J|+m_0 n_L+\sum T\right)
 -C(1+\Xi_{\rm fr}+D\log\log z).
\end{equation}
This already accounts for the error $C(1+q)$ of
Proposition~\ref{prop:absolute}, and it holds uniformly over the mean
positions compatible with the fixed frozen increments.
\end{lemma}

The three gains in~\eqref{eq:edgeweight} have the following sources:
$c\sqrt{m_0}$ for each frozen bond comes from integrating its increment
against the strain penalty; $c\,m_0$ for each selected ball
comes from the hard-core constraint on a frozen bond, or else from strain near it; and $cT$ for each surviving class comes from the constant
$e^{-T}$, from strain (case 1) or from the width gain (case 2).

\begin{proof}
We begin with a bound on the strain. To this end, we sum~\eqref{eq:fixedstrain} over dyadic
$h=2^k$, $k\ge0$, with weights $h^{-1.1}$. For $|d|\le1$, the left side
contributes $\sum_k2^{-1.1k}|d|^2\asymp|d|^2$; for $|d|>1$, it contributes
$\sum_{2^k<|d|}2^{0.9k}+\sum_{2^k\ge|d|}2^{-1.1k}|d|^2\asymp|d|^{.9}$. Meanwhile, the right side sums to $CE'\sum_k2^{-0.1k}=CE'$. Hence,
\begin{equation}\label{sd:eq:strain09}
 \sum_{E_f}\min\big(|d_e|^2,|d_e|^{.9}\big)\le CE'.
\end{equation}

Next, we localize the strain to the regions where the gains are made. Consider two kinds of
region $\Omega$. First, for each surviving class in case 1, let $\Omega$ be the region $D'$ of item~\ref{sd:R6}, with $v$ the centered displacement of the test. Second, for each selected ball (auxiliary procedure), let $\Omega$ be the square of side
$L/20$ centered at the selected center, with
$v_x=(\log z)(Q^TY_x-a_jx)$ minus its average over the square, $Q$ being the
rotation at the center. In both cases, $D_ev=d_e+\eta_e$. Here, in a band, $\eta_e$ is as in item~\ref{sd:R7}. In a square, on the other hand, $\eta_e=(\log z)(Q^T-Q_e^T)D_eY=O(L^{-10})$,
because the selected center is not in $\cA^\partial_0$, so $(\log z)Q$ oscillates
by less than $c(r_0^\ar)^{-1000}$ near it. Put
\begin{equation}\label{eq:aggregate}
 S_\Omega=\sum_{e\subset\Omega}\Big(\min\big(|d_e|^2,|d_e|^{.9}\big)+|\eta_e|^2\Big),
 \qquad
 \sum_\Omega S_\Omega\le CE'+o_z(1)\Big(n_L+\sum m_i\Big).
\end{equation}
The bound on the sum follows from~\eqref{sd:eq:strain09}, the bounded
overlap of the regions, \eqref{sd:eq:eta} for the bands, and
$O(L^2\cdot L^{-20})=o(1)$ for each square.

Strain controls displacement. We write $\varsigma$ for the side length of $\Omega$ ($\varsigma\asymp s$ for a band, $\varsigma=L/20$ for a
square). By Section~\ref{geom:kernel},
$|v(x)|\le C\sum_eK(x,e)|D_ev|$ with $K(x,e)=(1+\dist(x,e))^{-1}$; the rows
and columns of $K$ have sums $O(\varsigma)$ and sums of squares
$O(1+\log\varsigma)$. We split the increments as $D_ev=f_e+g_e$, where
\[
 f_e=d_e\mathds{1}\{|d_e|\le1\}+\eta_e,\qquad g_e=d_e\mathds{1}\{|d_e|>1\}.
\]
Then, $\sum_e|f_e|^2\le2S_\Omega$. Since the $\ell^{0.9}$ quasi-norm dominates
the $\ell^1$ norm,
\[
 \sum_e|g_e|\le\Big(\sum_{|d_e|>1}|d_e|^{.9}\Big)^{10/9}\le S_\Omega^{10/9}.
\] For $\|v\|_\infty$, we apply Cauchy--Schwarz to the $f$-part of each row and use $K\le1$ for the $g$-part. For $\|v\|_2$, Schur's test
(operator norm $O(\varsigma)$ on $\ell^2$) handles the $f$-part, and the
column sums of squares handle the $g$-part. This gives
\begin{equation}\label{sd:eq:vnorms}
 \|v\|_\infty\le C\big(\sqrt{S_\Omega\log\varsigma}+S_\Omega^{10/9}\big),
 \qquad
 \|v\|_2\le C\big(\varsigma\sqrt{S_\Omega}+S_\Omega^{10/9}\sqrt{\log\varsigma}\big).
\end{equation}

We can now show that case~1 costs $cT$. To replace the probability of case 1 by a restriction on the configuration, we specify how the test fails. If the site bound fails, we specify a site $x$, a coordinate and a sign such that the signed component of $v_x$ is at least $s^{.04}/2$. Otherwise, we specify a failing list of blocks and round its block averages $v_B$ to a unit mesh. Moreover, the number of specifications has logarithm
$O(N_0^2\log s)=o_z(m_i)$ by~\eqref{eq:numeric}, since each block average is
$O(s^{.04})$ when the site bound holds. The failure events themselves need not be convex (a condition $|v_x|>a$ is not), so we pass to convex supersets, which are inherited by the mean positions; the observed positions persist to time $j$ by item~\ref{sd:R3}. In the first case, the specified event is a closed half-space in $v_x$, so the mean satisfies $\|v\|_\infty\ge s^{.04}/2$. In the second case, consider the norm \[ \mathsf N(v)=\Big(s^{-2}\sum_B|B|\,|v_B|^2\Big)^{1/2} \] over the blocks of the list. Since the blocks are disjoint and their total size is $O(s^2)$, rounding the block averages to a unit mesh changes $\mathsf N$ by at most $C$. For each retained rounded cell of positive contribution, there is at least one failing configuration in that cell, or in its closure, with $\mathsf N(v)\ge\sqrt{T/2}$. Its distance in $\mathsf N$ from the center of the cell is at most $C$, and the mean of the law restricted to the cell belongs to the closed cell, which is convex. Hence, $\mathsf N$ at the mean is at least $\sqrt{T/2}-2C\ge c\sqrt T$, for large $z$; no convexity of the original failure event is used. Since the blocks are disjoint, $\|v\|_2^2\ge\sum_B|B||v_B|^2=s^2\mathsf N(v)^2\ge cs^2T$.
With $\varsigma\asymp s$, \eqref{sd:eq:vnorms} then forces
$S_\Omega\ge cT$ in either case, because $T=\rho m_i\le Cs^{.005}$ is much
smaller than $s^{.08}/\log s$ and than $(s^2T/\log s)^{9/20}$. The strain
penalty therefore provides $e^{-cT}$, which also pays for the
specifications.

Next, we show that a selected bond with a large increment costs $m_0$. To this end, let $e=(p,p')$ be the designated bond of a selected ball, with
$|\zeta_e|\ge L/3$, and let $\Omega$ be its square. We claim that
$S_\Omega\ge m_0$. Suppose, to the contrary, that $S_\Omega<m_0=L^{1.7}$. We derive a
contradiction in three steps (see Figure~\ref{sd:fig:paths}).

First, we show that $v$ is nearly monotone along bonds. Every bond $e'$ of $\Omega$ satisfies \[ \min(|d_{e'}|^2,|d_{e'}|^{.9})<L^{1.7}, \] hence $|d_{e'}|<L^{1.7/.9}<L^2$;
also $|\eta_{e'}|=O(L^{-10})$. Moreover, exclusion $|D_{e'}Y|\ge2$ holds at the mean positions (Section~\ref{a:F1}). Writing $D_{e'}Y=Q_{e'}(a_jb+d_{e'}/\log z)$, where $b$
is the lattice vector of $e'$, squaring, and using $a_j=1+s_j/\log z$, we get
$b\cdot d_{e'}\ge-C-|d_{e'}|^2/(2a_j\log z)\ge-C$. Hence,
\[
 b\cdot(v_{x+b}-v_x)\ge-C\qquad\text{for every bond $(x,x+b)$ of $\Omega$:}
\]
the component of $v$ along a bond direction decreases by at most $C$ per
step in that direction.

Second, we follow two straight paths. Since $\zeta_e=d_e+s_jb$, we have
$|D_ev|\ge L/3-C$, so one endpoint, say $p$, has $|v_p|\ge L/7$. We choose a bond vector $b_1$ within angle $\pi/6$ of $v_p$, so that
$b_1\cdot v_p\ge\sqrt3|v_p|$. By the first step, along the path $p+kb_1$,
$1\le k\le c'L$, the quantity $b_1\cdot v$ decreases by at most $Cc'L$; for
small $c'$, it stays above $L/14$, so $|v|\ge L/28$ on the path. At each point $p_1$ of this path, two or three of the six bond vectors lie within angle
$\pi/3$ of $v_{p_1}$, and $-b_1$ is not one of them because
$b_1\cdot v_{p_1}>0$. Hence, we can choose such a vector $b_2\ne\pm b_1$; it
satisfies $b_2\cdot v_{p_1}\ge|v_{p_1}|\ge L/28$. By the first step again, along the path $p_1+lb_2$, $1\le l\le c'L$, we keep $|v|\ge L/112$ for small $c'$.

Third, we count sites. All sites $q=p+kb_1+lb_2$ with
$1\le k,l\le c'L$ have $|v_q|\ge L/112$. Admittedly, the vector $b_2$ may depend on $k$, but it is one of four vectors, and, for a fixed $b_2$, the map $(k,l)\mapsto q$
is injective because $b_1$ and $b_2$ are linearly independent. Therefore, there are
at least $(c'L)^2/5$ distinct such sites. They lie in $\Omega$ when
$c'<1/160$, because $|q-p|\le4c'L$ and $p$ is within distance two of the
center of $\Omega$. Hence, $\|v\|_2\ge cL^2$. On the other hand, with
$\varsigma=L/20$ and $S_\Omega<L^{1.7}$, \eqref{sd:eq:vnorms} gives
$\|v\|_2\le C(L^{1.85}+L^{1.89}\sqrt{\log L})=o(L^2)$, a contradiction.

We now integrate the frozen increments. To begin, the selected bonds are disjoint, since their balls are. We extend them to the forest of independent frozen increments of Section~\ref{sec:coordinates}: a spanning forest of the graph of free--free frozen bonds, with one frozen bond to a prescribed site in each component touching prescribed sites. By the count of Section~\ref{sec:coordinates}, at least $|J|/6$ independent bonds remain, including the selected ones. The bonds to additional prescribed sites are kept as functions of these coordinates and cost at most $O(D)$ dimensions, which the allowance $CD\log\log z$ covers. On the forest edges, we change variables to the increments $\zeta_e$,
which has unit Jacobian; $\zeta_e=d_e+s_jb$ stays fixed during the exchange.
By~\eqref{sd:eq:strain09}, a fraction of the strain penalty provides the
factor $e^{-c|\zeta_e|^{.9}+C}$ on each forest edge. A frozen bond carries $I_e(1-r_e)>0$. If $|\zeta_e|<L/3$, then $n_d\cdot \zeta_e<L/2$ for every $d$, so all
upper factors $\phi(2-2n_d\cdot \zeta_e/L)$ in~\eqref{eq:split} equal one; then
$I_e=1$ and $r_e<1$ force $-L^2/(36\log z)\le g_e<\eps$, a strip of width
$O(\eps)$.
Hence,
\[
 \int_{|\zeta_e|<L/3}e^{-c|\zeta_e|^{.9}}\mathds{1}\{g_e\in[-L^2/(36\log z),\eps)\}\,d\zeta_e
 \le C\eps,
 \qquad
 \int_{|\zeta_e|\ge L/3}e^{-c|\zeta_e|^{.9}}\,d\zeta_e\le e^{-cL^{.9}} .
\]
Since $\log(1/\eps)=(\log\log z)/64=L^{40}/64$ and $L^{.9}\gg L^{.85}=\sqrt{m_0}$,
every forest edge gains at least $c\sqrt{m_0}$, which gives the term
$c\sqrt{m_0}|J|$ (the constants $e^{C}$ per edge are absorbed). A selected
bond gains more. Indeed, on $|\zeta_e|<L/3$, its integral gains
$\log(1/\eps)\gg m_0$; on $|\zeta_e|\ge L/3$, the previous argument gives $S_\Omega\ge m_0$ on its
square. This gives the term $c\,m_0n_L$. Finally, fixed fractions of~\eqref{eq:aggregate} and of the forest integrals are reserved for these
two gains, and each square is counted once.

The fixed sites cost little. Indeed, choices of subsets and integrations meeting the $O(D)$ fixed sites near bad centers cost at most $(\log z)^{O(D)}$, because
$|\zeta_e|\le C\log z$ there. This is the term $CD\log\log z$.

It remains to show that case~2 costs $cT$, paid by the width gain. To this end, for each surviving class attributed to case 2, we specify some margins and restrict them to
short intervals; these margins form the set $I$ of
Proposition~\ref{prop:absolute}. There are two possibilities.
\begin{enumerate}[label=(\alph*)]
\item \emph{Every shift has a crossing bond with a margin at most
  $2s^{-P_0}$.} We take the first $\lceil m_i/\log s\rceil$ shifts; there are enough, because $m_i/\log s\le s^{.1}$ by~\eqref{eq:numeric}. For each, we specify one such crossing and which of its margins is small (log count at most
  $4\log s$, by item~\ref{sd:R5}), and restrict that margin to $(0,2s^{-P_0}]$, of
  negative log width $P_0\log s-O(1)$. In total, we have log count
  $K\le4m_i(1+o(1))$ and width gain $G\ge P_0m_i(1-o(1))$.
\item \emph{Some margin in the band is at most $16\alpha$} (auxiliary
  procedure only). In this case, we specify one (log count $O(\log s)=o(T)$) and restrict it
  to $(0,16\alpha]$, of negative log width $T-O(1)$.
\end{enumerate}
In both cases $K\le(4/P_0+o(1))G$ and $G\ge(1-o(1))T$; in case (a), the latter holds because $P_0m_i\ge\rho m_i=T$.

By items~\ref{sd:R4} and~\ref{sd:R5}, the margins specified within one procedure have free endpoints that are not endpoints of frozen bonds, and disjoint neighborhoods, as
Proposition~\ref{prop:absolute} requires. However, margins specified in the physical and in the auxiliary procedure might interact, so we retain only those of
the procedure with the larger total width gain. Accordingly, let $G_{\rm tot}$ and $K_{\rm tot}$ be the totals over both procedures, and $G\ge G_{\rm tot}/2$ the
retained width gain. By assumption, the lemma may use half of the width gain, that is
$G/2$, and we split it into two equal parts.
\begin{itemize}
\item The first part, $G/4\ge G_{\rm tot}/8$, pays for all the counts,
  because $K_{\rm tot}\le(4/P_0+o(1))G_{\rm tot}<G_{\rm tot}/8$ when $P_0>32$.
  It also pays for the error $C|I|$, because each retained margin has width
  gain at least $\min(T,P_0\log s)-O(1)\gg1$.
\item The second part, $G/4\ge G_{\rm tot}/8$, is at least $(1/8-o(1))$ times
  the sum of $T$ over all classes surviving in case 2, in both procedures.
\end{itemize}

To conclude, the constant $e^{-T}$ gives $T$ directly. Here, the loss $C(1+\Xi_\fr)$ arises from $E'=1+E_\beta+\Xi_\fr$ when the penalty
$-cE_\beta$ is used against quantities bounded by $CE'$, and the term
$o_z(1)(n_L+\sum m_i)$ in~\eqref{eq:aggregate} is absorbed by the gains
$cm_0n_L+c\sum T$, since $T=\rho m_i$. Finally, the error $C(1+q)$ of Proposition~\ref{prop:absolute} is absorbed by the forest gains, which
dominate $|\widehat J|$ up to bounded-degree factors, and by the width gains,
which dominate $|I|$.
\end{proof}

\subsection{Counting graphs}\label{geom:graphs}
Besides energy, the summation needs entropy bounds: the number of descriptions must grow slowly with their cost. We begin with the bond graphs. In the physical procedure, the bond graph is part of a description. Away from
the bad centers, it is a deformed triangular lattice, so it is determined by
little information: local data near the defects, and how the lattice
numberings of different regions are glued together. The following lemma
makes this precise. Here, $K$ denotes a large fixed dyadic length, not a
component.

\begin{lemma}\label{sd:lem:graphs}
Given the grid squares containing the bad centers and the prescribed covering
centers, the logarithm of the number of possible graphs, with their neighbor
lists and periodic images, is at most $C\mathfrak B_0$.
\end{lemma}

\begin{proof} Throughout, we use the positions before the auxiliary motion. We first choose a disk in which to count. In a free rhombus, we take a disk containing the rhombus, with a margin comparable to its diameter, and we keep the empty exterior. For one replacement, with $s=10^5r_j$, we take the disk of radius $3s$ about the mean of the retained positions at lattice radii in $[80s,80s+r_j/10]$; by \eqref{geom:metric} and the symmetry of these lattice sites, this center differs from the original center by at most $C\delta R_j<r_j/100$, so all specified sites of the enclosed configuration lie within $2r_j$ of it. The original configuration is available on the disk of radius $20s$, and its exterior annulus, from radius $s/20$ to $20s$, carries the single numbering continued from the retained sites. Since the graph outside this core is already given, it remains to count the graph inside, including its match to that numbering.

Next, let $D_0$ be the set of centers of the specified small grid squares, with repetitions identified. If $D_0$ is empty, there is nothing to count: a free rhombus is then empty, by Lemma~\ref{tl:lem-fixed}(c), and, in a replacement without bad centers, the numbered annulus continues over the disk. Otherwise, we put $n=|D_0|$, so that $n\le CN_1$. Throughout the count, we use the dyadic numbers $N_b$ of Section~\ref{geom:cover} for the original positions, enlarging their fixed distance constant if necessary.

The count is organized by a Whitney decomposition of the complement of $D_0$. We fix a large constant $H_0$ and a dyadic integer $K$ much larger than $\ell_0$, and we take the maximal dyadic squares $Q$ of side $b\ge K$ with
\[
 \operatorname{dist}(Q,D_0)\ge H_0 b,
\]
retaining those whose fourfold enlargement meets our disk. By maximality, the distance to $D_0$ on $50Q$ is between $.9H_0b$ and $2.2H_0b$, and there are $O(N_b)$ retained squares of each side $b$. Squares whose fourfold enlargements meet have side ratios between $1/4$ and $4$, so each square has boundedly many such neighbors, and the squares cover all points of the disk at distance greater than $3H_0K$ from $D_0$. By Section~\ref{tl:sec-continuation}, each $50Q$ is either vacant or carries single-valued inverse lattice coordinates; in the replacement, all these squares fit within the available larger disk.

For each retained square, we write $x_Q$ for its center and put
\[
 D_Q=D_0\cap B_{100H_0b}(x_Q),
\]
the points of $D_0$ that $Q$ sees from a distance comparable to its own size. A square is easy to handle when $D_Q$ is small compared with $b$, so we remove $Q$, temporarily, if $\operatorname{diam} D_Q>H_0b/100$, and we first show that the removed squares cost little: the sum of $\log(2+b)$ over them is $O(\mathfrak B_0)$. To see this, we form nested maximal $u$-separated subsets of $D_0$, for dyadic $u$, extending the coarser choices on finer scales, and we let $n_u$ be their cardinalities; we also fix a power of two $A>1000H_0$. Two points witnessing the removal of $Q$ have distinct approximants at scale $b/A$, and at least one of these is absent at scale $Ab$; this lost point lies within $101H_0b$ of $x_Q$, and each point is counted only a bounded number of times at a fixed scale. Hence, the number of removals at scale $b$ is at most $C(n_{b/A}-n_{Ab})$. Summing with weights $\log(2+b)$ gives the assertion, by telescoping, since $n_b\le CN_b$ for $b\ge1$ and the finitely many small scales cost $O(n)$.

Next, among the remaining squares, we join the neighbors whose fourfold enlargements meet. Joined squares have the same set $D_Q$: a nearest point to either center lies in both sets, by the comparison of sides, and the small diameter then puts every member in both. Thus, each component of joined squares sees a common set, all of whose points lie close together. In a component, let $m$ and $M$ be the smallest and largest sides, and let $p$ be the lexicographically first point of the common set. Then, all the squares $50Q$ of the component lie in the annulus
\[
 H_0m/4<|x-p|<4H_0 M;
\]
the common set lies within $H_0m/100$ of $p$, and every other point of $D_0$ is farther than $90H_0M$. (In the replacement, $H_0M\le 4s$, so this annulus also fits in the original larger disk.) Consequently, throughout the annulus, either there are no particles or the inverse coordinates continue along paths. In the latter case, we fix the coordinates of the whole component by one choice: we start on the positive horizontal ray at radius $H_0m/3$, with a lattice coordinate at distance at most two from zero, continue to $x_Q$ by an arc of angle in $[0,2\pi)$ followed by a radial segment, and then continue throughout $50Q$. The resulting map $F_Q$ satisfies $|F_Q(x_Q)|\le Cb$, by the length of the path. We record the lattice isometry obtained after one positive turn, whose translation is $O(m)$, by the length of the starting circle; every transition on an overlap within the component then follows from this isometry and the winding numbers of the specified paths.

The cost of this record, $O(\log(2+m))$ per component, is summable. For $m\le100K$, it is bounded. Otherwise, we take a point of the disk in $4Q$ for a smallest square $Q$ of the component, and move toward $p$ until the distance to $p$ equals $H_0m/8$. The segment stays in the disk, and its distance to $D_0$ stays between $H_0m/10$ and $3H_0m$, so it crosses a chain of retained squares of sides comparable to $m$, ending at a smaller square. The first of these squares outside the component is a removed neighbor, and each removed square can pay in this way for only a bounded number of components; hence, these costs are covered by the cost of the removed squares.

Next, we specify vacancy or occupancy on each $50Q$. For each occupied removed square, we center its coordinates within distance two of zero at $x_Q$, and, on each occupied overlap of neighbors with a removed endpoint, we record the transition; its translation is $O(b)$, which is paid for by the removals. For a replacement, we also record the transitions to the retained numbering for the squares whose $4Q$ meets the physical annulus of radii $1.8s$ and $2.2s$ about the chosen center. There are boundedly many such squares, with sides comparable to $s$, and the translations are $O(s)$, so their total logarithmic cost is $O(\log(2+s))=O(\mathfrak B_0)$, since $n\ge1$.

It remains to show that these data determine the graph away from $D_0$. On each occupied square, we record $F_Q(x_Q)$ to accuracy $\eta b$ and the rotation of its rigid fit to accuracy $\eta$, with $\eta$ small; this costs a constant per square. Consider two realizations with identical data. By \eqref{geom:metric} on a disk in $50Q$, their coordinate maps on $10Q$ differ by at most $C(\eta+\delta)b$. Hence, a particle of the first realization in $2Q$ has a unique match in $4Q$ in the second, with the same lattice coordinate: indeed, by the distance estimate to its boundary and a degree argument, the image of $4Q$ under the second map contains the image of $2Q$ under the first. The displacement of the match is at most $C(\eta+\delta)b$. Moreover, matches on neighboring squares agree on overlaps, by the prescribed transitions, and the reverse matches undo them, using the extra margin between $Q$ and $2Q$.

Finally, near $D_0$, we record the occupied fine grid squares and the bounded lists, with their coordinate correspondences, within distance $30H_0K$ of $D_0$; this costs $O(n)$ in the logarithm. On the overlap at distances between $3H_0K$ and $10H_0K$ from $D_0$, the matching displacement above is smaller than $1/10$, once $\eta$ and then $\delta$ are chosen small after $K$ is fixed, so the matches agree with those given by the fine squares, by the separation of centers. We therefore use the fine squares up to distance $5H_0K$ and the continued coordinates farther out, so that every list is covered with a margin. In the replacement, the annulus of transitions contains the sites at lattice radii in $[1.9s,2.1s]$, by \eqref{geom:metric}; there, the matching is precisely by the retained lattice address, and we extend it outward by this address. Altogether, the data identify the graphs, the specified vertices and all lists, in both directions. The later continuation adds the prescribed lattice exterior, so the period increments follow as well, the entire change taking place inside one lift. The total logarithmic count is $O(\mathfrak B_0)$.
\end{proof}

This count is compatible with the covering estimate. That estimate, on the continued graph, needs only the fixed sites, the free boundary or, on a complete torus, one designated point, and the fixed sites near bad centers have not moved. The original numbers $N_b$ dominate the new count up to fixed constants, since prescribed covering centers can only increase it and one designated point costs $O(1)$ per scale; moreover, the side lengths of the reference torus and of the counted disk are comparable. Thus, the same $\mathfrak B_0$ serves both for the covering estimate and for the count just made. In particular, we never need to know that a free covering center remains in its original square.

\subsection{Summing over positions and graphs}\label{a:K3}
We now sum the weights over all descriptions. By Sections~\ref{a:K2}--\ref{a:M2}
and Section~\ref{sec:closure}, a description of total cost $\cM$ with frozen
bonds $J$ has weight at most $\exp(-\gamma\cM-c\sqrt{m_0}|J|)$, up to
factors accounted for separately. Recall that $\cA^\partial_i$ is the set of
sites that represent $\partial$ in round $i$ of the auxiliary procedure
(Section~\ref{sel:isolated}). Define
\begin{equation}\label{sd:eq:Wpartial}
 W_\partial=C|\cA^\partial_0|e^{-c\sqrt{m_0}}+C\sum_{i<j}|\cA^\partial_i|e^{-cm_i}. \end{equation} The second sum also pays for the boundary factors $1+U_\beta$ that stay in the weight (Section~\ref{round:input}): each site of $\cA^\partial_i$ carries at most one such factor per physical round, and its logarithm is at most $e^{-.85\gamma_\pr m_i}$.

Moreover, if $q_h$ observations are protected from time $h$, their contribution at round $i$ to $|\cA^\partial_i|$ is at most $C(R^\ar_i)^2\sum_{h\le i}q_h$, by packing and $s^\pr_h=10^5 C_* R^\ar_h$. Thus, their contribution to the second term of \eqref{sd:eq:Wpartial} is bounded by

\[
C\sum_h q_h\sum_{i\ge h}(R^\ar_i)^2e^{-c m_i}
\le C\sum_h q_h e^{-c m_h/2}
= o_z(1)\Xi_{\mathrm{fr}}.
\]

Two remarks complete this part of the count. First, for large $z$, no physical observation occurs at time zero, and the sets used in the count are fixed when the physical graph, the tests and the orientations are chosen, that is, before the auxiliary descriptions are summed. Second, the bound by the reserve is applied separately for each mean, with the same $W_\partial$ retained for the cancellation in that sum.

It remains to estimate $E[v]$ after the descending comparison. A changed factor that has been replaced by $e^{-W[v]}$ has zero correction. For any other factor, a difference from the complete-disk calculation requires a defect, a boundary or a restriction within $CR^\ar_i$, since outside these neighborhoods the defining integrals coincide. A restriction in the inner calculation has already been included in $\cA^\partial_i$ or excluded above, and an added $V_\beta$ is counted only from its insertion time. For the single auxiliary comparison, the strip factors have already been restored, so the artificial boundary costs nothing. Thus, the estimates \eqref{sd:eq:Wpartial}--\eqref{sd:eq:Wbound} apply without any additional term proportional to the length of either artificial circle.

On a given auxiliary graph, the sum requires one precaution. We fix the subset $\widehat J\setminus J$ of frozen bonds having a prescribed endpoint, and we keep these bonds in all tests and joins. The endpoints of all possible such bonds belong to $\cA^\partial_0$, independently of the subset. The middle bound below is uniform in the subset, and it counts the remaining discrete choices at fixed graph, prescribed positions, orientations and observations; in the physical count, the prescribed positions are integrated separately. (A sum over all lists of frozen bonds, as in Section~\ref{sd:def:description}, would violate the middle bound: a bond in $\widehat J\setminus J$ meets a prescribed site, is attached at time zero, and contributes neither to $n_L$ nor to $|J|$.)

\begin{proposition}\label{sd:prop:sum}
The sum of $\exp(-\gamma\cM-c\sqrt{m_0}|J|)$ over all descriptions,
including the positions of the defects and the graphs, has logarithm at most
\begin{equation}\label{sd:eq:sums}
 -.95\gamma m_j,\qquad
 Cne^{-cm_j}+W_\partial,\qquad
 CVe^{-cm_j}+C_z\big(A+V/R_j^2\big)
\end{equation}
for one replacement, for an auxiliary graph with $n$ sites, and for a rhombus
of area $V$ and perimeter $A$, respectively. Moreover,
\begin{equation}\label{sd:eq:Wbound}
 W_\partial\le o_z(1)E'+C_zA,
\end{equation}
and $\sum_v|E[v]|$ is bounded by a quantity of the same form as $W_\partial$
plus $o_z(1)(|J|+\cM_\pr+\cM_\ar)$.
\end{proposition}

The proof is an entropy count. Specifically, a description is encoded as a forest whose vertices are covering centers. Moreover, every vertex or step created in round $i$ has
$(CR_i)^{O(1)}$ possible positions, and this is paid for by the cost of
order $m_i$ that comes with it, because $\log R_i=o_z(m_i)$.

\begin{proof} We begin by encoding a description by a forest. First, we keep a forest with a formal boundary vertex $\partial$: the first attachment of each component to $\partial$ is recorded, and the initial attachments are counted separately. Next, we keep the connections in chronological order, but only those that join two distinct components; for the purpose of encoding positions, we omit redundant connections between components already connected through $\partial$, while the actual distance rule is retained for defining isolation. The kept connections form a spanning forest. In it, we represent each set by the tree of its successive covering
centers, with the grouped bonds of an initial auxiliary set as leaves.
Finally, a connection made in round $i$ is represented by an edge between nearby
centers, at distance at most $CR_i$.

Each vertex of the forest is charged for its location. A vertex or step of round $i$ has
$(CR_i)^{O(1)}$ possible positions relative to its predecessor, so its
logarithmic count is at most $C\log(CR_i)$. Here, we use $i_0$ for the initial sets and $j$ for the roots of trees not attached to $\partial$.

Connections and roots are charged as follows. It suffices to charge
$\log(CR_i)$ when a set is added in round $i$, and $\log B$ per component not
attached to $\partial$ in each later round. Indeed, by induction over the
rounds, every component not attached to $\partial$ carries an unused charge
of $\log(CR_{i'})$ in round $i'$, because
$\log(CR_{i'})=\log(CR_i)+(i'-i)\log B$. When a connection made in round $i'$
merges two components, the charge of one of them pays the $\log(CR_{i'})$
needed to locate the connection, and the merged component keeps the charge
of the other. Finally, at time $j$, the charge $\log(CR_j)$ of a component locates its root. When an unattached component first joins one already attached, its saved location charge pays for that connection. After the formal vertex is deleted, each remaining tree has one initial attachment or survives unattached to time $j$; the local cost bound of Lemma~\ref{lem:localmass} is applied just before that first attachment, with the initially attached bonds accounted for separately, so the same $m_i$ is never reserved at several later attachments. The round indices are encoded too, by reserving, for example, $2\log(CR_i)$ per recorded step, which increases the fixed constant in the location charges. Each connection reduces the number of components by one, so there are
at most as many connections as sets.

The per-round charge is paid as follows. In round $i$, a component not
attached to $\partial$ is either joined to another component or attached in
round $i$, or it is isolated (Section~\ref{sd:def:isolated}). Accordingly, we pay its charge $\log B$ for round $i$ as follows.
\begin{itemize}
\item \emph{Joined or attached in round $i$.} Each connection or attachment
  involves at most two components, so, over all rounds, there are at most
  twice as many such pairs (component, round) as sets. Their charges total at
  most $2\log B$ per set.
\item \emph{Isolated, of diameter at most $r_i/200$.} The component gains
  $\Delta_i\ge(\tau-1)m_0\gg\log B$.
\item \emph{Isolated, of diameter greater than $r_i/200$.} The number of
  such components is at most $200/r_i$ times the total length of their trees,
  covering radii included. Indeed, a step of length $O(R_l)$ created in round $l$ is present from round $l+1$ on, so it adds $O(R_l/r_i)$ to this number in each
  round $i>l$, and $\sum_{i>l}R_l/r_i\le C$ because $r_i$ grows by the factor
  $B$ per round. Hence, these charges amount to $O(\log B)$ per step.
\end{itemize}

Summing up, by Lemma~\ref{lem:scales}, all charges together
are $o_z(1)(\cM+\sqrt{m_0}|J|)$: a newly added set of round $i$ comes with cost at least $cm_i$, and $\log(CR_i)=o_z(m_i)$; the per-round charge $\log B$ of a continuing isolated component, which gains only $\Delta_i$ after the cap, is paid by that gain, since $\log B/\Delta_i\le\log B/((\tau-1)m_0)=o_z(1)$ and, for $i\ge H$, $(\log z)^{2/3}\log B/\Delta_i=\log B/((\tau-1)\delta^2(\log z)^{1/3})=o_z(1)$; the charges for connections are paid by the accumulated charges, as described above; and each leaf in $J$ costs $O(\log L)=o(\sqrt{m_0})$. In the physical procedure ($J=\varnothing$), the same holds even after multiplication by $(\log z)^{2/3}$, because
$(\log z)^{2/3}L^C\log s=o_z(m_i)$ for $i\ge H$.

Moreover, in the physical procedure, the same charges bound $\mathfrak B_0=\sum_bN_b$ up to constant factors and an
additive $O(A+V/R_j^2)$. Indeed, for $b\le R_j$, we remove the steps longer than $b$
and traverse the remaining trees twice; a path of length $l$ meets
$O(1+l/b)$ grid squares of side $b$, so a step of length $r$ is charged
$O(\min(1,r/b))$, and each removed step creates one extra root. Moreover, boundary squares add $O(1+A/b)$. Above $R_j$, we bound $N_b$ by $O(V/b^2)$, or by a
constant for one replacement. Summing over dyadic $b$ gives the claim. Hence,
the graph count of Lemma~\ref{sd:lem:graphs}, the term
$\mathfrak B=(\log z)^{2/3}\mathfrak B_0$ of Proposition~\ref{prop:absolute}, and
the factor $C(\log z)^2$ per prescribed position near bad centers (the factorials
cancel the numberings) are all absorbed.

We can now sum over the trees. First, we remove $\partial$ to obtain the individual trees. For a tree attached in round $i$, the component just before
the attachment has cost at least $m_i$ by Lemma~\ref{lem:localmass}, and we reserve $e^{-.95\gamma m_i}$ from its weight. For a tree that is never attached, we reserve $e^{-.95\gamma m_j}$, using Lemma~\ref{lem:localmass} at time $j$. Then, the remaining weights sum to at most one for each root and round. Indeed, an
ordered tree, including the types of its vertices and their division into
sets, is encoded by a sequence of parentheses and finitely many further
symbols, so the number of shapes is exponential in the size. Moreover, positions and traversals cost $(CR_i)^C$ per step, and the leftover weight still leaves a
factor $(CR_i)^{-2}$ per step to sum over the round indices.

This gives the three bounds. For one replacement, all trees are joined to
the prescribed root at scale $j$, which gives the bound $-.95\gamma m_j$. In the other integrals, however, there may be several trees. Then, the sum over families of trees is at most the product, over all possible single trees, of
$1+x+x^2+\dots=(1-x)^{-1}\le e^{2x}$, where $x\le1/2$ is the weight of the
tree; so its logarithm is at most twice the sum of the weights of single
trees. Moreover, roots have $n$ possible locations on an auxiliary graph and $O(V)$ in the physical procedure. Finally, trees attached to $\partial$ start at boundary squares or at $\cA^\partial_i$, and an initially attached bond of $J$ carries $e^{-c\sqrt{m_0}}$. Summing with
\eqref{eq:tail} gives~\eqref{sd:eq:sums}.

It remains to bound the size of the boundary sets and the single-site terms. To begin, excess oscillation forces a neighboring difference of $(\log z)Q$ of at least $c(R_i^\ar)^{-1001}$. By
\eqref{eq:frames}, such differences occur at no more than
$C(R_i^\ar)^{C}E'$ places, since $\psi$ of a difference of this size is at
least $c(R_i^\ar)^{-2002}$. Moreover, protected observations are counted in $\Xi_\fr$,
and hence in $E'$. Together with the boundary, this gives
$|\cA^\partial_i|\le C(R_i^\ar)^C(E'+A)$, and~\eqref{sd:eq:Wbound} follows
from~\eqref{eq:tail}.

Finally, consider the single-site term $E[v]$
of round $i$ in either procedure. It measures the discrepancy from the
complete lattice disk of radius $CR_i^b$ about $v$ (Section~\ref{a:S3}), and
$|E[v]|\le2e^{-.85\gamma m_i}$. Away from the boundary, $E[v]\ne0$ only if a
bad center, an initial frozen set or an earlier center lies within $CR_i^b$ of $v$.
Such a defect, created in round $l$, carries cost at least $cm_l$ (or, for a bond of $J$, the factor $e^{-c\sqrt{m_0}}$) and affects
$O((R_i^b)^2)$ sites in each round $i\ge l$; by~\eqref{eq:tail}, its total
contribution is $O(e^{-cm_l})$, which is $o_z(1)$ times its cost. Summing gives
$o_z(1)(|J|+\cM_\pr+\cM_\ar)$. Sites near the boundary give a term of the
same form as $W_\partial$. For one auxiliary replacement, only frozen sets and centers contribute.
\end{proof}

\section{Induction over the radii of replacement}\label{sec:closure}

Each round of replacements was constructed in Section~\ref{sec:round} under the
assumption that the single-replacement bound \eqref{eq:single} holds in that
round, and Sections~\ref{sec:displacements}--\ref{sec:cost} provided the
estimates needed to prove it. This section closes the induction. Notably, no new estimate is needed: the results of Sections~\ref{sec:twosequences}--\ref{sec:cost}
are combined in a fixed order, and we check that the gains they provide pay
for every cost, with a margin that is the same in every round.

\subsection{The induction hypothesis}\label{cl:hyp}
We first formulate the induction hypothesis precisely and record what it provides. Recall that the two replacement procedures run in rounds $j=0,1,2,\dots$. The
auxiliary procedure ($b=\ar$) is active in every round. The physical procedure ($b=\pr$), by contrast, is active from round $H$ on, where $H$ is the first
index with $m_H\ge \delta^2\log z$.
In round $j$, procedure $b$ looks for defects within radius $r_j^b$ that
are surrounded by an annulus clear out to radius $R_j^b$, and each
replacement must gain the factor $e^{-.90\gamma_bm_j}$. Recall from
Sections~\ref{sec:twosequences} and~\ref{ann:tests} that
\[
 m_0=L^{1.7},\qquad m_{j+1}=m_j+\Delta_j,\qquad
 \Delta_j=(\tau-1)\min(m_j,\delta^2\log z),\qquad T_j=\rho m_j ,
\]
and that every enclosure of round $j$ survives with probability at
least $e^{-T_j}$. Thus, $m_j$ grows geometrically until it reaches
$\delta^2\log z$ and linearly afterwards, while the radii grow geometrically,
$r_{j+1}^b=Br_j^b$.

The argument has to be organized round by round, for two reasons.
First, round $j$ is built on the density left by the rounds $i<j$. The description of this density in Section~\ref{round:input}, with the bounds stated there, was derived in Section~\ref{sec:round} from the single-replacement bound \eqref{eq:single} in each earlier round. The same description determines the interactions $W_T$ in all integrals over displacements, the log fugacity $H_j$ of \eqref{eq:Hj}, and hence the pressure $p_j$ and the lattice spacing $2a_j$ of Section~\ref{sec:pressure}, all of which round $j$ uses. Second, the proof of \eqref{eq:single} at round $j$ uses exactly these objects.

We therefore prove \eqref{eq:single} one round at a time. The point that requires care, however, is uniformity: the exponent $.90$ in \eqref{eq:single}, and
every other constant of the argument, must be the same in every round,
for otherwise the gains could deteriorate from round to round
(Remark~\ref{cl:rem-uniform}).

\label{cl:def}
For $j\ge0$, let $\mathrm{IH}(j)$ be the following statement. Let $i<j$
and let $b$ be a procedure active in round $i$. For every replacement
of round $i$ in procedure $b$, with center $v$, coordinate system $a_v$ and configuration $H$ after the replacement, and with $\cD_v$, $w_{1,v}$,
$w_{0,v}$ and $G_v$ as in Sections~\ref{a:C3}--\ref{a:T2},
\begin{equation}\label{cl:IH}
 \int_{\cD_v}\big(1-e^{-T_i}\big)\,\bar\chi_{a_v}(X)\,w_{1,v}(X)\,dX
 \;\le\; e^{-.90\gamma_bm_i}\,Z_{0,v},
 \qquad Z_{0,v}=\int G_v(Y)\,w_{0,v}(Y)\,dY .
\end{equation}
In the auxiliary assertion, the positions reconstructed in Lemma~\ref{lem:diff} are included. Two conventions concern the restrictions. First, in the actual procedure, we set the probability of erasure of a forbidden candidate to zero, while retaining that candidate in the class average; since this rule uses only prescribed data and set membership, its derivative with respect to the independent orientations is zero and the lower bound on the survival probability is unchanged, while on a permitted candidate the product identity and the change of variables are those of Section~\ref{a:C3}. Second, in the enlarged integral of \eqref{cl:IH}, we retain the restriction through radius $3R/4$, as in Section~\ref{a:T2}, so that the integrand is zero wherever it applies; a restriction beyond this radius may be dropped in passing to the upper bound.

In the auxiliary estimate, we allow fixed coordinates and any increasing family of prescribed forbidden sets, as above, but we allow the selected physical factors, with the stated conversion to $V_\beta$, only with the full expansion and timing of Section~\ref{round:input}. In a calculation stopped at a round $j$, the selections whose indices are at least $j$ can be held fixed. Indeed, if their restrictions are active at a permitted replacement, they miss all the sites inspected or changed there, so their unaltered weights belong to the common product, and an absent selection of this kind contributes one. Therefore, the new physical factors of round $j$ are not needed for the unobstructed auxiliary formulas of any round $l\le j$; they cannot enter a restoration integral until $l\ge j+1$. Applying this observation inductively to the earlier defining integrals, we see, in particular, that the shifts and bulk terms used to choose $a_j$ are already available. The same holds for the reconstructed arguments of Lemma~\ref{lem:diff}.

When we compare two runs, we may force specified walks to be absent, or copy their outcomes, as in Lemma~\ref{obs:longdef}. These changes are made only in computing probabilities, with the coefficients already constructed; the induction statement itself concerns the original density, with its ordinary walk draws. In particular, it makes no assertion about a restriction that expires without a corresponding frozen set.

Here, the left side of \eqref{cl:IH} is the total weight of the old
configurations in the region whose enclosure is erased; $Z_{0,v}$ is the
total weight of the defect-free configurations that may replace them.
Note that neither side involves the new positions $Y_v$, which are drawn afterwards
from \eqref{eq:draw}. Thus, inequality \eqref{cl:IH} is the integral form of
\eqref{eq:single} described in Section~\ref{a:T2}; since $0\le G_v\le1$, it
implies \eqref{eq:single}. Finally, the hypothesis $\mathrm{IH}(0)$ is empty: in
round $0$, the density contains only the fugacity and the contact
constraints.

Assume $\mathrm{IH}(j)$ and let $b$ be active in a round $i<j$. Then, the results of Section~\ref{sec:round} convert \eqref{cl:IH} at round $i$ into the
following statements, in which $\gamma=\gamma_b$ and $m=m_i$.
\begin{enumerate}[label=(\alph*)]
\item\label{cl:pa} The ratio \eqref{eq:AI} satisfies
$A(I)\le e^{-.895\gamma m|I|}$, and the partition function has the
polymer representation \eqref{eq:gas} (Proposition~\ref{prop:reverse},
which needs $C_0\rho\le.005\gamma$).
\item\label{cl:pb} In auxiliary rounds,
$\|\partial^\nu A(I)\|\le e^{-.885\gamma km}$ for $\nu=1,2$ and connected
$I$ of size $k$ (Lemma~\ref{lem:diff}, which needs $8\rho<.001\gamma$).
\item\label{cl:pc} The cluster expansion gives
$|\Phi_S|_*\le e^{-.88\gamma m|S|}$. Hence, the weights of the frozen sets
satisfy $\alpha_k\le T_\sigma\le4\alpha_k$ with
$\alpha_k=e^{-.87\gamma km}$, the single-site terms satisfy
$|W|,|E|/2\le e^{-.85\gamma m}$, and the log fugacity is shifted by
$\Delta\lambda$, as in \eqref{eq:coin} and Section~\ref{a:S3}.
\item\label{cl:pd} The joint density of the configuration and the frozen sets
after round $i$ is given by Lemma~\ref{lem:prefix}.
\end{enumerate}
Applying these statements for $i=0,1,\dots,j-1$ shows that the density
at the start of round $j$ has the form described in
Section~\ref{round:input}, with the bounds stated there. Three consequences
are used repeatedly.
\begin{itemize}
\item The interactions $W_T$ satisfy \eqref{eq:small} (Section~\ref{a:R0}).
Hence, Theorem~\ref{reg:main} and the other estimates of
Sections~\ref{sec:displacements}--\ref{sec:trial} apply to the integrals over displacements at time $j$.
\item The log fugacity per site is $H_j=\log z-2\log\log z+o_z(1)$, by
\eqref{eq:Hj}.
\item The function $f_j$, the pressure $p_j$ and the maximizer $s_j$ of
Section~\ref{sec:pressure} are defined, and round $j$ uses the spacing
$2a_j$ with $a_j=1+s_j/\log z$.
\end{itemize}
None of these objects depends on round $j$ itself, which is why round
$j$ can be set up before \eqref{eq:single} is known for it.
Schematically,
\[
 \mathrm{IH}(j)\;\Longrightarrow\;
 \begin{array}{c}\text{density at time $j$}\\
 \text{as in Section~\ref{round:input}}\end{array}
 \;\Longrightarrow\;
 \begin{array}{c}\text{Sections \ref{sec:displacements}--\ref{sec:cost}}\\ \text{apply at time $j$}\end{array}
 \;\Longrightarrow\;
 \begin{array}{c}\text{\eqref{cl:IH} at round $j$,}\\
 \text{that is, }\mathrm{IH}(j+1).\end{array}
\]

\begin{remark}\label{cl:rem-uniform}
The hypothesis $\mathrm{IH}(j)$ enters the proof at round $j$ only
through \ref{cl:pa}--\ref{cl:pd}. Moreover, the constants there ($.895$, $.885$,
$.88$, $.87$, $.85$) are fixed numbers obtained from the exponent $.90$
in \eqref{cl:IH} and from the choice of $\rho$. They do not depend on how
much better than $.90$ the earlier rounds actually were, so the losses
$.90\to.85$ occur afresh in each round instead of accumulating.
By contrast, quantities that depend on the round, such as powers of $R_i$ or
polynomials in $i$, enter only through sums of the form \eqref{eq:tail}
or as terms that are $o_z(m_i)$ by \eqref{eq:numeric}. It therefore
suffices to prove \eqref{cl:IH} at round $j$ with the same exponent
$.90$; the proof below gives a slightly better one.
\end{remark}

\subsection{Statement}\label{cl:statement}

The induction is carried by the following proposition.

\begin{proposition}\label{prop:induct}
The constants $\gamma_\ar$, $\gamma_\pr=5\gamma_\ar$, $\rho$, $\tau$ and $B$, and a threshold $z_0$, can be chosen before the induction starts and
independently of $j$, such that the following holds for all $z\ge z_0$
and all $j\ge0$. If $\mathrm{IH}(j)$ holds, then:
\begin{enumerate}[label=(\alph*)]
\item\label{cl:A} inequality \eqref{cl:IH} holds in round $j$ for every
procedure active in round $j$, including its version for reconstructed
retained positions; that is, $\mathrm{IH}(j+1)$ holds;
\item\label{cl:B} if $j\ge H$, then for rhombi $\Omega$ with free boundary
and bounded aspect ratio
\begin{equation}\label{eq:upper}
 \limsup_{|\Omega|\to\infty}|\Omega|^{-1}\log Z_\Omega^{\fr}
 \le p_j+C_z(R_j^\pr)^{-2}+C e^{-cm_j},
\end{equation}
where $C,c$ do not depend on $j$ and $C_z$ depends only on $z$.
\end{enumerate}
\end{proposition}

Since $\mathrm{IH}(0)$ holds trivially, induction on $j$ gives
\eqref{eq:single} in every round of both procedures, and
\eqref{eq:upper} for every $j\ge H$.

Informally, part~\ref{cl:A} is the Minlos--Sinai estimate of the introduction for
round $j$: the configurations that contain a defect inside a clear
annulus and whose enclosure is erased carry at most the fraction
$e^{-.90\gamma_bm_j}$ of the weight of the defect-free configurations
that replace them, uniformly in the boundary condition. Part~\ref{cl:B}, in turn, says that the pressure of the gas with free boundary exceeds the lattice
pressure $p_j$ of Section~\ref{sec:pressure} by an amount that tends to
zero as $j\to\infty$. In Section~\ref{sec:passage}, it is combined with the lower bound
supplied by the lattice integral \eqref{eq:flat}, to show that
conditioning a periodic gas on a nearly perfect lattice configuration
costs only $o(V)$ in relative entropy.

\subsection{The constants}\label{cl:constants}

The proof uses a fixed list of constants, chosen once and in the following
order, as announced in Section~\ref{sec:twosequences}. Each may depend on
those chosen before it, but none depends on $j$. Throughout, $c$ and $C$
denote constants supplied by Sections~\ref{sec:geometry}--\ref{sec:cost},
which are fixed before $\gamma_\ar$, $\rho$, $\tau$, $B$ and $z_0$.

First, we fix the geometric constants $\ell_0$, $A'$, $C_R$, $C_*$, $C_p$,
$C_{\rm prop}$, $C_5$, $C_7$ and $C'$, which fix the sizes of neighborhoods,
annuli and covering balls (Sections~\ref{sec:geometry}--\ref{sec:obs}
and~\ref{sec:cost}). Next, we choose the thresholds $P_0>32$ and $p>2000+P_0$ for
the crossing margins in the tests (Section~\ref{a:X2}); the bound $P_0>32$ is used
in case~2 of Lemma~\ref{lem:failure}. Then, the rates $\gamma_\ar$ and
$\gamma_\pr=5\gamma_\ar$ at which cost must be paid are fixed, small enough
that $1.1\gamma_\ar\le c$, where $c$ multiplies $m_0n_L$ in
\eqref{eq:edgeweight}. After that, we choose the parameter $\rho$, which makes every survival probability at least $e^{-T_j}$ with $T_j=\rho m_j$; it must satisfy $C_0\rho\le.005\gamma_\ar$ (Proposition~\ref{prop:reverse}),
$8\rho<.001\gamma_\ar$ (Lemma~\ref{lem:diff}) and $C\rho\le.01\gamma_\ar$,
which bounds the error $CT$ in \eqref{eq:exchange}. The growth factor
$\tau\in(1,1.05)$ of the required gains is then taken so close to one that
$2\gamma_\pr(\tau-1)\le\min(c\rho,.05\gamma_\ar)$, where $c\rho m_i$ is the
gain of a retained survival probability. Next, the ratio $B$ of successive radii is chosen large after all of the above, so that $\tau<B^{.005}$
(Lemma~\ref{lem:scales}) and $\sum_{l<i}CR_l<r_i/1000$
(Section~\ref{round:input}). Finally, the lower bound $z_0$ for $z$ is chosen large
after $B$, so that every $o_z(\cdot)$ below is small enough.

Note that the quantities $L=(\log\log z)^{1/40}$, $\eps=(\log z)^{-1/64}$,
$\delta=(\log\log z)^{-A'}$, $m_0=L^{1.7}$ and $N_0=\lceil L^{.65}\rceil$
depend on $z$ only. Three consequences of the choices are used
constantly.
\begin{itemize}
\item By \eqref{eq:numeric}, logarithms of polynomials in $R_i$, $L$ and
$N_0$ are $o_z(m_i)$. For $i\ge H$, even the larger quantity $(\log z)^{2/3}L^C\log s$ is $o_z(m_i)$.
\item By \eqref{eq:tail}, errors $(2+R_l)^Ce^{-cm_l}$ summed over the
rounds $l\ge i$ are $O(e^{-cm_i/2})$.
\item $\Delta_i\ge(\tau-1)m_0\to\infty$, so a cost $O(1)$ per round and
per component is $o_z(\Delta_i)$.
\end{itemize}

\subsection{Costs}\label{cl:accounting}

The proof of part~\ref{cl:A} bounds a sum over all configurations of
defects that can survive to round $j$. To this end, Section~\ref{sec:cost} organizes these defects into sets that carry costs. The proof then shows that every unit of cost is paid for by a small factor in the weight, and that
the number of configurations of a given cost is small.

In each round $i<j$, sets at distance less than $C_5R_i$ are joined, and
the connections are kept in later rounds; the connected families so
obtained are the \textbf{components}. Moreover, defects close to fixed or missing sites, missing bonds, the free boundary or observations protected
earlier are attached to a single vertex $\partial$
(Section~\ref{sel:isolated}). The costs are assigned as follows
(Sections~\ref{sel:isolated}--\ref{a:K2}).
\begin{enumerate}[label=(\roman*)]
\item\label{cl:M1} \emph{Initial costs.} In the physical procedure each
bad center, that is, each center failing the neighborhood condition of
Section~\ref{a:G2}, receives cost $m_H$ at round $H$. In the auxiliary procedure, let $J$ be the set of frozen bonds with two free endpoints.
Those not attached to $\partial$ are grouped around a maximal disjoint
family of balls of radius $L$, and each of the $n_L$ selected balls
receives cost $m_0$ at round $0$.
\item\label{cl:M2} \emph{Added sets.} In round $i$, each surviving frozen set
$D_\sigma$ with $|\sigma|=k$ receives cost $.70m_i$ for each of its $k$
covering centers, and each auxiliary frozen set $V_\beta$ produced from a
physical factor of round $i$ receives cost $2m_i$.
\item\label{cl:M3} \emph{Growth.} A component that is isolated in round
$i$, that is, separated from all other components and from $\partial$
and of diameter at most $r_i/200$, accumulates cost $\Delta_i$.
\end{enumerate}
We write $\cM_\ar$ and $\cM_\pr$ for the total auxiliary and physical
costs.

The growth rule \ref{cl:M3} replaces the induction over the level of
contours in \eqref{eq:PS}. Indeed, an isolated component is surrounded in round $i$ by an annulus free of other defects, hence by an enclosure of that
round (Section~\ref{a:K2}). If the component survives round $i$, that enclosure
survived, and the survival probability is a factor in the weight.
Moreover, distinct gains correspond to distinct surviving enclosures; in the physical
procedure, this holds up to two geometric exceptions that are paid for
separately (Lemma~\ref{ann:classes}). Each surviving class is worth at least $c\rho m_i$ in the negative logarithm of the weight, whereas the gain is
$\Delta_i\le(\tau-1)m_i$. Since $\tau-1$ is small compared with $\rho$, a
defect that survives round $i$ can be charged the larger required gain
$m_{i+1}$ in the next round. In this way, the required gain $m_i$ keeps
ahead of the logarithm of the number of possible positions, which is of
order $\log R_i$.

The bookkeeping rests on three facts.
\begin{enumerate}
\item\label{cl:P1} \emph{Payment.} For a fixed description of the
surviving defects, the gains collected in the proof pay for each unit of
cost of procedure $b$ at net rate at least $1.05\gamma_b$, and a term
$c\sqrt{m_0}\,|J|$ is left over, up to errors that are $o_z(1)$ per unit
of cost or are absorbed otherwise. This is verified in the proof of part~\ref{cl:A} (Section~\ref{cl:proofA}).
\item\label{cl:P2} \emph{Localization.} By Lemma~\ref{lem:localmass},
within distance $w_i$ of each of its sites a component has cost at least
$m_i$ at round $i$, unless it is attached to $\partial$. Moreover, a replacement in round $j$ encloses a nonempty family of defects within $CR_j$ of its
center, and this family avoids $\partial$ (Section~\ref{sel:isolated}). Hence,
the defects of a replacement carry cost at least $m_j$.
\item\label{cl:P3} \emph{Summation.} In Section~\ref{a:K3}, the weights
$\exp(-\gamma_\ar\cM_\ar-\gamma_\pr\cM_\pr-c\sqrt{m_0}\,|J|)$ are summed
over all descriptions. There, the number of descriptions (locations, graphs,
and shapes of the trees connecting the sets) costs only
$o_z(1)(\cM+\sqrt{m_0}\,|J|)$. Each tree keeps a factor
$e^{-.95\gamma_bm_i}$, where $i$ is the round in which it is attached to
$\partial$ ($i=j$ if it is not attached), and the rest of its weight pays
for the number of possible trees. On an auxiliary graph, the subset of frozen bonds with a prescribed endpoint is fixed in these sums, as in Section~\ref{a:K3}. The resulting bounds are \begin{equation}\label{cl:sums}
 \log\sum\le
 \begin{cases}
 -.95\gamma_bm_j & \text{for one replacement,}\\
 Cne^{-cm_j}+W_\partial & \text{for an auxiliary graph with $n$ sites,}\\
 CVe^{-cm_j}+C_z(A+V/R_j^2) & \text{for a rhombus of area $V$ and
 perimeter $A$,}
 \end{cases}
\end{equation}
where $W_\partial=C|\cA^\partial_0|e^{-c\sqrt{m_0}}+C\sum_{i<j}|\cA^\partial_i|e^{-cm_i}$
accounts for the attachments to $\partial$.
\end{enumerate}
The rate $1.05\gamma_b$ in item~\ref{cl:P1} exceeds the rate $\gamma_b$ in item~\ref{cl:P3}. Finally, the surplus absorbs every error that is $o_z(1)$ per unit of cost.

We note that the argument is not circular. At the start of round $j$, we use Proposition~\ref{prop:locality} only for the calculation of the proposed integrals, and the density identity of Proposition~\ref{prop:multiround} only through round $j-1$; the normalization at round $j$, on positive erasure weight, will follow from \eqref{cl:IH} itself. Moreover, in the physical test of this round, the auxiliary calculation ends at time $j$, before the draws of round $j$. Hence, neither assertion in part~(a) presupposes the other at the same round.

\subsection{Proof of part (a)}\label{cl:proofA}

We now prove part~\ref{cl:A}. To this end, fix the round $j$, a procedure $b$ active in round $j$, a replacement center $v$ with coordinate system $a_v$, and the configuration $H$ after the
replacement. All earlier rounds have been carried out, and, by
$\mathrm{IH}(j)$, their factors are as in Section~\ref{round:input}. We
abbreviate $m=m_j$, $\gamma=\gamma_b$, $T=T_j$ and $\alpha=e^{-T}$, and
we call
\[
 \mathcal W=\int_{\cD_v}(1-\alpha)\,\bar\chi_{a_v}(X)\,w_{1,v}(X)\,dX
\] the \textbf{erased weight}. We must show that
\begin{equation}\label{cl:goal}
 \mathcal W\le e^{-.90\gamma m}\,Z_{0,v}.
\end{equation}
We do not assume that $Z_{0,v}>0$, that is, that new positions $Y_v$
exist; positivity is obtained from the exchange with a lattice exterior wherever it is needed.

The erased weight is compared with $Z_{0,v}$ in three moves.
The first move is an exchange: by Proposition~\ref{prop:exchange}, the
free-energy cost of the old interior relative to the new one, computed
with the actual boundary condition, is at most the cost of the old
interior inside a perfect lattice torus, up to an error $CT$. This
removes the dependence on the boundary condition.
The second move is an evaluation: by Proposition~\ref{prop:absolute}, the
latter cost is at most minus a constant times the strain energy and the
empty area at the mean positions. Crucially, the terms linear in the strain cancel because the spacing $2a_j$ maximizes the pressure.
The third move is the accounting: every surviving defect leaves strain
energy (Lemma~\ref{lem:failure}), a small factor from an earlier round,
or a retained survival probability, and these pay for its cost. Summing over the
possible defects then gives $e^{-.95\gamma m}$, because the defects of a
replacement carry cost at least $m_j$. The rest of the proof brings the integral into the form that these results require.

These reductions are made in a fixed order, so that no step uses the estimate being proved and no comparison is made after a description that it could change has been fixed. First, only the rounds $l<j$ are used to construct the shifts, the pressure $p_j$ and the spacing of Section~\ref{sec:pressure}, the factors in \eqref{eq:multiround} and the conditional laws \eqref{eq:pastlaw}; the physical test of round $j$ stops at auxiliary time $j$, before any auxiliary replacement of round $j$. Second, for an auxiliary replacement, \eqref{eq:fixcompare} is used, with the old erasure kept as a multiplier; for a physical replacement, only the physical description and the current part are fixed, and the physical bounds and the joint calculation of \eqref{eq:extmeasure} are made first, so that at this stage only physical survival factors have been discarded or expanded. In both cases, Proposition~\ref{cor:descend} is then applied in decreasing order to the inner factors. Third, the majorizing integral is decomposed by the resulting auxiliary description into parts $\widetilde{\mathcal W}_{\pi,\mathfrak d}$; the bound is on the sum of the original contributions by the sum of the new ones, not on each original description separately. Fourth, the auxiliary survival probabilities are used as functions in \eqref{eq:multiround}: unused ones are dropped, retained ones are expanded, and the bounds for the surviving auxiliary walks and for the exceptional single-site factors are extracted; then the independent frozen increments are chosen, the selected margins are restricted, and, in the auxiliary case, the common strip factors of \eqref{eq:fixcompare} are recombined. Fifth, the two exchanges, the estimate at the mean positions, the integrated estimate for the frozen increments and the sum over descriptions are applied. The second exchange is between the two torus laws, so it involves no strip factor at radius $80s$, and in the physical calculation \eqref{eq:extmeasure} is used after the inner auxiliary descriptions have been summed.

We begin by splitting the erased weight into parts. By Lemma~\ref{ann:success}, on erasure we may fix the first shift for
which the test succeeds (for smoothed tests, the first shift of positive
weight) and round the average displacement $\bar u_D$ to a point of a
mesh of spacing $1/s$. In a physical replacement, we also fix the rotation
$Q$. Such a choice is a \textbf{part} $\pi$, and $\mathcal W$ is at most
the sum of the contributions $\mathcal W_\pi$ of the parts. There are at most $s^{.1}$ shifts, and at most $C(Ls^2)^2$ (auxiliary) or $C(s^2\log z)^2$
(physical) translation cells, so the logarithm of the number of parts is
$o_z(m)$ by \eqref{eq:numeric}. In the physical procedure, $\bar\chi=\min(1,\pi (\log z)s\int p_Q\,dQ)\le\pi (\log z)s\int p_Q\,dQ$, where $dQ$ is
the uniform probability on a component of $O(2)$. It therefore suffices
to bound, for each fixed $Q$, the integral with $\bar\chi$ replaced by
$p_Q$, at the price of the factor $\pi s\log z=e^{o_z(m)}$
(Lemma~\ref{lem:scales}). Finally, the enclosure itself is determined by $v$, $a_v$ and $H$ (Section~\ref{a:C3}).

Next, we describe the integrand and sort the configurations by the defects that survive. Iterating Lemma~\ref{lem:prefix} over the rounds $i<j$ writes the density,
and hence $w_{1,v}$, as a product of the following factors: the survival probabilities $d_\cA$ of the classes that survived earlier rounds; the
single-site factors $e^{-W[v]+E[v]}$ and the log-fugacity shifts; the weights
$T_\sigma$ of the selected frozen sets; on each bond, $r_e$ if it is not frozen and $I_e(1-r_e)$ if it is frozen (see \eqref{eq:split}); and the fugacity, the hard-core constraints and the local factors of the earlier
rounds. In auxiliary rounds, the term $-W[v]$ is one of the interactions
$W_T$ of the integrals over displacements, and, in physical rounds,
$e^{-W[v]}$ is the factor $1+U_\beta$ of Section~\ref{round:input}
(Section~\ref{a:S3}). The discrepancies $E[v]$ are estimated later, when the costs are paid for.

We sort the configurations according to the defects that survive to
time $j$. Here, a \textbf{description} $\mathfrak d$ consists of the data fixed in
Section~\ref{sec:remaining} (for physical replacements these include the graph up to isomorphism, the periodic images, the prescribed positions and the surviving
frozen sets), together with the sets, connections and costs of
Section~\ref{sel:isolated}. Then, $\mathcal W_\pi=\sum_{\mathfrak d}\mathcal
W_{\pi,\mathfrak d}$.

In $\mathcal W_{\pi,\mathfrak d}$, we bound by one every survival probability of the physical procedure except those belonging to the isolated components of Section~\ref{a:K2}, which are retained because they pay for the growth of rule~\ref{cl:M3}; these depend only on the physical data and the observations. The auxiliary density, by contrast, including the survival probabilities of the auxiliary procedure that are part of its transition law, is kept intact until the comparisons of Proposition~\ref{cor:descend} below have been made: bounding an auxiliary factor $d_\cA$ by one and then using the original transition law would require accounting for its inverse. For a retained class $\cA$ of round $i$, on the other hand, Section~\ref{a:M2} gives
\begin{equation}\label{cl:rej}
 d_\cA\le e^{-T_i}+P_1+P_2+P_3,
\end{equation}
where $P_k$ is the probability of the $k$-th way in which the tests can fail, listed in
Section~\ref{ann:tests} (failure of the site or block bounds; a small crossing
or interior margin; an auxiliary frozen set in the observed region), averaged
over the enclosures of the class and over the rotations. We then expand the product of the right sides of \eqref{cl:rej} over the retained classes.
Each retained survival probability then contributes either the number $e^{-T_i}$ or
the indicator of one of three events, a choice among four alternatives.
Here, the events refer to the configuration at the time of the corresponding
test, so the expansion is made on the original configuration, before any
auxiliary replacement is carried out and before the passage to mean positions. In physical integrals, the domain of integration,
the physical weight and the factors $1+U_\beta$ are not changed in this
step.

The physical tests are performed on auxiliary samples, and our next task is to bring them into a single auxiliary run and to fix the boundary condition. Consider first physical replacements. The current erasure factor $p_Q$ and each
retained physical survival probability are probabilities of events for
auxiliary samples started from the physical positions
(Section~\ref{ann:tests}). By Lemma~\ref{lem:observations}, the product of the
laws of these separated tests is at most $e^{o_z(1)}$ per test times the
law of the same observations in a single auxiliary procedure run through
time $j$, with the restriction stated in the lemma. Thus,
$\mathcal W_{\pi,\mathfrak d}$ is bounded by $e^{o_z(1)\Xi_\fr}$ times a
joint integral over the physical positions and one auxiliary procedure,
where $\Xi_\fr$ is the number of physical observations including the
current erasure. The surviving defects of this auxiliary procedure are sorted in the same way, but only after the physical factors have been removed below: Proposition~\ref{cor:descend} compares the integrals after summing over the auxiliary descriptions that may change, so the auxiliary description, its surviving frozen sets and its forest are fixed, and included in $\mathfrak d$, only once all the comparisons have been made.

Next, we fix, as in Section~\ref{a:O3}, the boundary condition $e$ outside a
disk inside the replaced region at auxiliary time $j$. Then, the joint integral becomes $\int\mathcal W_{\pi,\mathfrak d}(e)\,\lambda(de)$, where $\lambda$ consists of the factors and measures outside the disk, and identity~\eqref{eq:extmeasure}, through \eqref{eq:commonext}, gives
\[
 \int Z_{ia}(e)\,\lambda(de)\le Z_{0,v}.
\]
For each physical description, we sum the majorizing auxiliary integrals at fixed $e$. The comparison of this sum with the old integral holds for $\lambda$-almost every $e$, since it holds after integration against every bounded measurable $g\ge0$. Since the constants in the estimates below are uniform in $e$, we can then integrate the sum once against $\lambda$ and apply \eqref{eq:commonext}; this gives the required bound at the original prescribed physical positions, which were fixed before introducing $\lambda$.

For auxiliary replacements, by contrast, $Z_{ia}=Z_{0,v}$, and there is no
boundary condition to fix. As described at the end of Section~\ref{sec:obs}, the boundary sites of the region are held fixed, and the integral is compared with the prescribed-boundary procedure on the region (Section~\ref{obs:boundary}). By Proposition~\ref{prop:fixcompare}, the densities before and after the replacement are the prescribed-boundary ones times the factors $M_1$ and $M_0$ of \eqref{eq:fixcompare}, which take the same value on the data compared in Proposition~\ref{cor:descend}. By \eqref{eq:rimequal}, $M_1(X)=M_0(X')$ for the actual configurations of the first exchange, and the common strip weight is kept in both actual integrals. Hence, this comparison costs nothing in the final bound.

Next, we remove the physical single-site factors, before the auxiliary description is fixed. To this end, we apply Proposition~\ref{cor:descend} in decreasing order of the rounds $i<j$, each time after summing over the auxiliary descriptions that this step may change. At round $i$, the proposition replaces the surviving physical factors $G$ of that round by $1$ and freezes the sets $V=\bigcup_{\beta\in G}V_\beta$ at time $i+1$, adjusting the later factors as described there. In exchange, the old integral is at most the new one times
\[
 \exp\{C|G|e^{-cm_i}-.85\gamma_\pr m_i|G|\},
\]
so each factor yields the gain $.85\gamma_\pr m_i$, up to the negligible error $Ce^{-cm_i}$. Moreover, the new frozen sets $V_\beta$ are surviving defects, each of cost $2m_i$ by rule~\ref{cl:M2}.

Let us explain why the comparison of Proposition~\ref{cor:descend} applies here. Up to round $i$, the integrals before and after the removal are computed with their own transition kernels and their own initial summands, so they cannot be compared term by term. Instead, we sum over the lists internal to the changed region and couple the two calculations as in Proposition~\ref{cor:descend}. This coupling preserves the strip multiplier, and it preserves everything that the observations recorded. Indeed, an observation made at a time $h\le i$ keeps its data because of the absence condition and the separation of the observed regions, while for an observation at a time $h>i$ we attach the same later lists to both calculations. From the time of insertion onward, the two calculations then have the same frozen unions and the same observed positions outside them, so the later survival probabilities agree as well. Finally, we evaluate the remaining factors on these common variables, using part~(iii) of Proposition~\ref{cor:descend}; no later transition needs to be sampled. Once this has been done for all rounds $i<j$, no factor $U_\beta$ remains among the inner factors.

Only then do we decompose the \emph{majorizing} integral according to the resulting auxiliary description, writing $\widetilde{\mathcal W}_{\pi,\mathfrak d}$ for its parts. Note that we bound the sum of the original contributions by the sum of the new ones; we never compare an original bond list with the identical list at the end. At this point, the auxiliary survival probabilities enter for the first time, as functions in \eqref{eq:multiround}: the unused ones are dropped, the retained ones are expanded, and we extract the bounds for the surviving auxiliary walks and for the exceptional single-site factors. Since the survival event in this expansion is evaluated on $h_i$, whose tests use the final positions, we never need to claim that a newly identified auxiliary class was observed and protected at some earlier time.

Before comparing with a crystal, we freeze what the exchange must not touch. To this end, we condition on the surviving frozen sets and on the independent frozen increments of Section~\ref{sec:coordinates}, in which each component touching prescribed sites is rooted at one frozen bond to one prescribed site; this change of variables has unit Jacobian. In the auxiliary case, the common strip factors of \eqref{eq:fixcompare} are recombined with the comparison factors before the exchange (Section~\ref{obs:boundary}). In the integrand, we keep the
indicators of
(a)~the constraints $I_e(1-r_e)>0$ on the frozen bonds,
(b)~the events chosen in the expansion of the survival probabilities, at their observation times, and
(c)~the crossing margins required for erasure.
Moreover, the events of case~2 restrict a set $I$ of margins to intervals of widths
$w_i<1$ (not to be confused with the distances $w_i$ of
Lemma~\ref{lem:localmass}), which the exchange below leaves unchanged. Accordingly, we write $f$, $0\le f\le1$, for the product of all these restrictions,
$e^{-H_{oa}}$ for the remaining integrand as in
Proposition~\ref{prop:exchange}, and $Z_f=\int fe^{-H_{oa}}$, with the convention for factors between zero and one of Section~\ref{a:O3}.
By exhaustion, we may assume bounded support, densities and energies.

We can now exchange the exterior for a perfect lattice. If $Z_f=0$, there is nothing to prove, so let $Z_f>0$. Since the part $\pi$
includes erasure, the normalized law of $fe^{-H_{oa}}$ satisfies the
displacement conditions of Section~\ref{a:X2} (Lemma~\ref{ann:success}), and
Proposition~\ref{prop:exchange} applies. It gives $Z_{ia}>0$, and a law
$\Pi$ for the integral $Z_{or}$, equal to the normalized law inside the
innermost boundary of the strips and to the lattice torus outside the
outermost one, such that
\begin{equation}\label{cl:exch}
 \log Z_f-\log Z_{ia}\le\Phi(\Pi)-F_*+CT .
\end{equation}
Thus, the ratio of the old weight to the new one is bounded by the
free-energy cost of placing the old interior inside a perfect lattice
torus. Moreover, by Proposition~\ref{prop:exchange}(1), $\Pi$ preserves the joint law of the old interior inside the innermost boundary, including the conditioned increments, the earlier observations and the restricted margins used below. At a boundary that an exchange actually crosses, its output keeps at least half the margin of the input that it continues there. The current erasure test, the shift and the translation cell, however, are restrictions on $X$, and we do not impose them on $\Pi$. In auxiliary replacements, the graph does not change, so the site constants are the same in $Z_f$ and in $Z_{ia}$ and cancel. In physical replacements, by contrast, the log fugacity $H_j$ per site is part of
$\Phi$ and of $F_*$ (Section~\ref{sec:trial}). By the choice of $\rho$,
$CT=C\rho m\le.01\gamma_\ar m$.

The torus law is then evaluated at its mean positions. To this end, let $\cJ$ be entropy minus expected energy of $\Pi$ in the coordinates not
fixed by the conditioning, and put $q=|\widehat J|+|I|$. Applied by exhaustion,
Proposition~\ref{prop:absolute} gives in the auxiliary and the physical
case, respectively,
\begin{align}
 \cJ-F_*&\le C(1+q)-cE_\ar+\textstyle\sum_I\log w_i,\label{cl:abs-a}\\
 \cJ-F_*&\le C(1+q+\Xi_\fr+\mathfrak B)-c(E_\pr+V_\varnothing\log z)
 +\textstyle\sum_I\log w_i+O(L^C\log s).\label{cl:abs-p}
\end{align}
In \eqref{cl:abs-p} we used $F_*=p_jV+O(L^C\log R)$ with $R=s$, and
$L^C\log s=o_z(m)$ by \eqref{eq:numeric}. Here, the quantities $E_\ar$, $E_\pr$, $E'=1+E_b+\Xi_\fr$, $V_\varnothing$ and $\mathfrak B$ are
computed at the mean positions $Y=\E_\Pi X$ (Section~\ref{a:F1}). Recall that the mechanism behind Proposition~\ref{prop:absolute} is the choice of the spacing in
Section~\ref{sec:pressure}: at the maximizer $s_j$, the linear change of
the free energy cancels $p_j$ times the linear change of area. What remains, after the cancellation, is a strain energy $cE_b$, the empty area $V_\varnothing\log z$, and
the gains $\log w_i<0$ from the restricted margins.

We divide the gain $c(E_b+V_\varnothing\log z)$ into three fixed fractions:
\begin{enumerate}[label=(\roman*)]
\item the fraction used by Lemma~\ref{lem:failure} when the frozen increments are integrated;
\item in the physical case, a fraction of $cE_\pr\ge c\delta D\log z$, which
gives a gain $c\delta D\log z$, where $D$ is the number of bad centers;
\item a reserve $\mathcal R$ for the costs $W_\partial$ and
$\sum_v|E[v]|$ of Section~\ref{a:K3} and for the geometric exceptions of
Lemma~\ref{ann:classes}.
\end{enumerate}
The reserve is set aside now, before taking the supremum over the mean
positions, because these costs depend on $Y$ through $E'$.

It remains to integrate over the frozen increments, which the conditioning had fixed. For this, we use Lemma~\ref{lem:failure}. It uses fraction~(i) and half of the margin
gain $-\sum_I\log w_i$, and it already includes the cost $C(1+q)$; it shows that the negative logarithm of the weight is at least
\begin{equation}\label{cl:edge}
 c\Big(\sqrt{m_0}\,|J|+m_0n_L+\sum T_i\Big)-C(1+\Xi_\fr+D\log\log z),
\end{equation}
uniformly over the mean positions at fixed increments. Here, the sum runs over the retained survival probabilities whose alternative in the expansion is $e^{-T_i}$ (for
which the bound is trivial), case~1 or case~2, and $T_i=\rho m_i$. In the auxiliary procedure, $D=\Xi_\fr=0$.

We now collect the estimates. To this end, fix $\pi$, $\mathfrak d$ and, in the physical case, $e$, and put
$\ell=\log\big(\widetilde{\mathcal W}_{\pi,\mathfrak d}(e)/Z_{ia}(e)\big)$, where $\widetilde{\mathcal W}_{\pi,\mathfrak d}$ is the part of the majorizing integral with final description $\mathfrak d$. As before, quantities that depend on the mean positions are evaluated at the same $Y$, and the
resulting bound is uniform in $Y$. Then, the estimates obtained so far give
\begin{align}
 \ell\le{}& o_z(1)\,\Xi_\fr
   &&\text{(one auxiliary sample)}\notag\\
 &-\sum_{\beta\in G}\big(.85\gamma_\pr m_{i(\beta)}-Ce^{-cm_{i(\beta)}}\big)
   &&\text{(physical factors)}\notag\\
 &+\sum_\sigma\log T_\sigma+\sum_v|E[v]|
   &&\text{(surviving frozen sets)}\notag\\
 &+.01\gamma_\ar m
   &&\text{(exchange)}\notag\\
 &+C\mathfrak B+o_z(m)-c\,\delta D\log z-\mathcal R
   &&\text{(mean positions)}\notag\\
 &-c\Big(\sqrt{m_0}\,|J|+m_0n_L+\sum T_i\Big)+C\big(1+\Xi_\fr+D\log\log z\big)
   &&\text{(frozen increments).}\label{cl:ledger}
\end{align}
Here $G$ is the set of physical factors removed above, $i(\beta)$ is
the round of $\beta$, and $\sigma$ runs over the surviving frozen sets from
walks. In the auxiliary case, $\Xi_\fr=D=\mathfrak B=0$, the pressure error $o_z(m)$ is absent, and, by \eqref{eq:rimequal}, the comparison with a prescribed boundary contributes nothing.

Every unit of cost must now be paid for, at rate at least $1.1\gamma_b$, where $b$ is the procedure in which the cost arises, by the negative terms of \eqref{cl:ledger}.
To begin, a bad center carries cost $m_H<\tau \delta^2\log z$ and is paid for by the area it
wastes: the term $-c\delta D\log z$ from the mean positions, less the cost
$CD\log\log z$ of integrating near it, suffices because
$c\delta\log z-C\log\log z\ge1.1\gamma_\pr\tau \delta^2\log z$, as $\delta\to0$ and
$(\log z)\delta\gg\log\log z$. Next, a selected $L$-ball of the auxiliary procedure carries cost $m_0$ and is paid for by the term $-cm_0n_L$ from the integration of the
frozen increments, provided $c\ge1.1\gamma_\ar$. Similarly, a covering center of a surviving frozen walk set $D_\sigma$ of round $i$ carries cost $.70m_i$ and is paid
for by the freezing weight, $\log T_\sigma\le\log4-.87\gamma_bkm_i$ by
\ref{cl:pc}, since $.87>1.1\cdot.70=.77$. Likewise, a center of a frozen set $V_\beta$ carries cost $2m_i$ and is paid for by the removed physical factor, which contributed
$-(.85\gamma_\pr m_i-Ce^{-cm_i})$; this suffices since
$.85\gamma_\pr=4.25\gamma_\ar>2.2\gamma_\ar$. Finally, the growth
$\Delta_i\le(\tau-1)m_i$ of an isolated component is paid for by its retained survival probability, which contributes $-cT_i=-c\rho m_i$, or $.05\gamma_\ar m_i$ of
disjoint auxiliary cost in case~3; this suffices since
$\min(c\rho,.05\gamma_\ar)\ge2\gamma_\pr(\tau-1)$. Here, the payment exceeds
what is needed, because $2\gamma_\pr\ge1.1\gamma_b+.9\gamma_\ar$, and the
excess pays the costs of order one per surviving class. After these payments, the term $c\sqrt{m_0}|J|$ is left over.

It remains to absorb the positive terms of \eqref{cl:ledger}, together with the costs met in the summation below. Some of them are paid by the gains already collected, some are covered by the reserve $\mathcal R$, and the rest are kept in the final exponent.
\begin{itemize}
\item \emph{Paid by the gains.} The costs $o_z(1)\Xi_\fr$ and $C\Xi_\fr$, from the single auxiliary sample and from the integration of the frozen increments, are of order one per observation, that is, per retained survival probability and for the current erasure; the excess of the gains from survival probabilities pays for them, and a term $O(1)$ is kept. The errors $Ce^{-cm_i}$ made in removing the physical factors are $o_z(1)$ per frozen set $V_\beta$ and go into the surplus. The term $\log4$ per surviving frozen walk set is part of its payment, and the cost $CD\log\log z$, of order $\log\log z$ per bad center, is part of the payment for bad centers. The pressure errors $C\mathfrak B$ and $O(L^C\log s)$ are $o_z(1)\cM+o_z(m_j)$, plus $C_z(A+V/R_j^2)$ in rhombi; they go into the surplus, except that, in rhombi, the last part is kept and appears in \eqref{eq:upper}.
\item \emph{Covered by the reserve.} The discrepancies $\sum_v|E[v]|$ are $o_z(1)(E'+|J|+\cM)$, plus $C_zA$ in rhombi (Section~\ref{a:K3}); they are covered by the reserve $\mathcal R$, the surplus and $c\sqrt{m_0}|J|$. The boundary cost $W_\partial$ of the physical case is $o_z(1)E'$, plus $C_zA$ in rhombi; it is covered by the reserve and kept explicitly as $-W_\partial$. The geometric exceptions of Lemma~\ref{ann:classes} cost $O((\log z)\delta^2V_\varnothing/(R_H^\pr)^2+\delta^3E')$, which the reserve also covers.
\item \emph{Kept in the final exponent.} These are the constant $C$ from the integration of the frozen increments, the exchange error $CT\le.01\gamma_\ar m_j$, and the factor $e^{o_z(m_j)}$ contributed by the number of parts and by the rotation factor $\pi s\log z$.
\end{itemize}
Three of these payments need comment.

First, a retained survival probability in case~3 is paid by an auxiliary
frozen set found in the observed region. If we choose one frozen site per such test, the balls of radius $2w_i$ (Lemma~\ref{lem:localmass}) about these
sites are disjoint and miss the sites that were unavailable earlier
(Section~\ref{a:M2}). By Lemma~\ref{lem:localmass}, applied just before
protection, the sum of $m_i$ over these tests is therefore at most
$\cM_\ar$. Accordingly, we pay for each such class with $.05\gamma_\ar m_i$ out of the
payment of the auxiliary cost, which suffices by the choice of $\tau$;
the auxiliary cost is then paid at net rate at least $1.05\gamma_\ar$.

Second, an isolated physical component may fail to
give a distinct surviving class. This happens, by Lemma~\ref{ann:classes}, only if its band is empty, which contributes at least $cR_i^2$ to
$V_\varnothing$, or if two coordinate systems differ by a nonzero translation, which contributes at least $c\log z/\delta$ to the left side of
\eqref{eq:frames}. Moreover, the bands are disjoint, $R_i\ge R_H^\pr$, and the left
side of \eqref{eq:frames} is at most $CE'$. Hence, there are at most
$CV_\varnothing/(R_H^\pr)^2$ exceptions of the first kind and at most
$C\delta E'/\log z$ of the second. Each leaves unpaid at most
$1.1\gamma_\pr\Delta_i\le C\delta^2\log z$, for a total of
$O((\log z)\delta^2V_\varnothing/(R_H^\pr)^2+\delta^3E')$, which the reserve
covers.

Third, we explain the reserve $\mathcal R$. By Section~\ref{a:K3}, $W_\partial\le o_z(1)E'$ for one
replacement, which has no free boundary, and
$\sum_v|E[v]|\le o_z(1)(E'+|J|+\cM)$. Of these, the parts proportional to $E'$, and the geometric exceptions, are covered by $\mathcal R$; the rest is
covered by the surplus and by $c\sqrt{m_0}|J|$. However, we keep $-W_\partial$ explicitly, since it cancels when we sum over the auxiliary data.

It remains to sum over the subsets of frozen bonds with a prescribed endpoint, which were fixed in Section~\ref{a:K3}. By Lemma~\ref{tl:lem-fixed}(a) and bounded degree, there are at most $CD$ bonds meeting genuinely fixed sites. From the allowance $CD\log\log z$ in \eqref{eq:edgeweight}, we reserve $\log2$ per possible such bond for summing their subsets, increasing the constant if needed; this is the subset cost included in Section~\ref{a:K3}. For a fixed subset, we subtract this reserve from the exponent on the right of \eqref{cl:perdesc}, and from the corresponding bound for the rhombus, and we apply the middle bound of \eqref{cl:sums} at fixed subset, cancelling $W_\partial$ as before; summing over the subsets then consumes the reserve exactly once. The payment per bad center still suffices for large $z$, and no bond left in the common exterior measure is summed here. One more point concerns $W_\partial$. If the unexpanded physical boundary factors have been included in the quantity on the left of \eqref{cl:ledger}, then the term $+W_\partial$ appears on its right, for their bound, so the reserve for the genuine boundary must cover two uses of $W_\partial$: one for the original factors bounded before the auxiliary calculation, and one for the sum over attached components. Since increasing the constant in the use of \eqref{sd:eq:Wbound} by a factor of two still gives $o_z(1)E'$, together with an allowance $C_zA$ in a rhombus, we may, after paying for the first use, still retain $-W_\partial$ in \eqref{cl:perdesc}. Equivalently, we can exclude the original boundary prefactor from the left side of \eqref{cl:ledger} and multiply it back before \eqref{cl:perdesc}.

Altogether, for each part $\pi$ and each description $\mathfrak d$,
uniformly in $e$,
\begin{equation}\label{cl:perdesc}
\begin{split}
 \widetilde{\mathcal W}_{\pi,\mathfrak d}(e)\le Z_{ia}(e)\exp\Big\{&
 -1.05(\gamma_\ar\cM_\ar+\gamma_\pr\cM_\pr)-c\sqrt{m_0}\,|J|-W_\partial\\
 &+.01\gamma_\ar m+o_z(m)+o_z(1)\big(\cM+\sqrt{m_0}\,|J|\big)\Big\}.
\end{split}
\end{equation}
In the auxiliary case $\cM_\pr=0$, $W_\partial=0$ (for one auxiliary
replacement $\cA^\partial_i=\varnothing$ by Section~\ref{sel:isolated}),
$Z_{ia}(e)=Z_{0,v}$, and there is no $e$.

It remains to sum over the descriptions. Since $1.05\gamma_b-o_z(1)\ge\gamma_b$ and $c-o_z(1)\ge c/2$, the
exponent in \eqref{cl:perdesc} is at most
$-\gamma_\ar\cM_\ar-\gamma_\pr\cM_\pr-\tfrac c2\sqrt{m_0}|J|-W_\partial
+.01\gamma_\ar m+o_z(m)$. Here, the first three terms are the weight summed in
Section~\ref{a:K3}, with $c/2$ in place of $c$, and we sum it using
\eqref{cl:sums}. In the physical case, we proceed in three stages. First,
we sum over the auxiliary data. Here, the auxiliary graph inside the region has
$n\le C(R_j^\pr)^2$ sites, so this sum is at most
$\exp(Cne^{-cm}+W_\partial)$. Moreover, the factor $e^{W_\partial}$ cancels the term $-W_\partial$, and $Cne^{-cm}=o_z(1)$ by \eqref{eq:numeric}. Second,
we integrate over $e$, which by \eqref{eq:commonext} replaces $Z_{ia}(e)$
by $Z_{0,v}$. Third, we sum over the physical descriptions and obtain the
factor $e^{-.95\gamma_\pr m}$ by item~\ref{cl:P2} and \eqref{cl:sums}. In the auxiliary case, the sum over descriptions gives $e^{-.95\gamma_\ar m}$
directly. In both cases,
\[
 \mathcal W_\pi\le\sum_{\mathfrak d}\widetilde{\mathcal W}_{\pi,\mathfrak d}\le
 Z_{0,v}\exp\{-.95\gamma m+.01\gamma_\ar m+o_z(m)\}.
\]

Finally, summing over the parts multiplies this bound by $e^{o_z(m)}$, and, in the
physical case, the rotation factor $\pi s\log z$ from the splitting into parts contributes another
$e^{o_z(m)}$. Since $\gamma_\ar\le\gamma$,
\[
 \mathcal W\le Z_{0,v}\exp\{(-.94+o_z(1))\gamma m\}
 \le e^{-.90\gamma m}Z_{0,v}
\]
for $z\ge z_0$, which is \eqref{cl:goal}. Note that the right side does not involve $Y_v$, and \eqref{eq:single} follows since $G_v\le1$.

Concerning the retained positions, the argument used only the tests and the fixed boundary condition. In particular, on the support of erasure, the positions reconstructed in the proof of Lemma~\ref{lem:diff} satisfy
both (all margins in the band are at least $12\alpha$ there), so \eqref{cl:goal} holds for them as well.

Two further checks complete the proof of part~\ref{cl:A}. First, the early rounds need no special treatment. At $j=0$, the auxiliary graph and the initial bond factors are given, the products over past rounds are empty, and there is no boundary correction from a previous round; in particular, no selected physical factor has yet been converted or erased. In an auxiliary calculation for a later round, the pending selections already carry their prescribed restrictions, and their weights cancel on a permitted change, while a candidate excluded even in the enlarged integral contributes zero; otherwise, the interpolation gives the required support for the comparison, also for reconstructed arguments with positive erasure weight. At $j=1$, the only earlier density is the one calculated in Section~\ref{obs:boundary}, with all its absent choices included. At $j=H$, no selected physical factor has yet been converted, and in the calculation for the first physical round itself there are no physical factors at all; the first physical test and the joint integral use the auxiliary rounds $0,\ldots,H-1$. Finally, for $j>H$, a selection of index $j-1$ becomes frozen at time $j$, after the last previous draw and before the current test, so it is present in the current union and earns no survival gain for a round preceding its insertion.

Second, all constants are uniform in $j$. We first fix the constants for the searches, propagation, joining and covering, and then take $B$ large enough for all their enlargements in \eqref{eq:separation}. Along a branch of the dependence on preceding rounds, each scale contributes a bounded multiple of its radius, and, since the radii of the previous scales form a geometric progression, these contributions sum to a bounded multiple of the largest one; the walks are summed separately, as in \eqref{eq:tail} and Section~\ref{a:K3}. All polynomial factors from counting the inspections are absorbed as in \eqref{eq:numeric} and \eqref{eq:tail}, uniformly in $j$, using in particular $m_{i+1}-m_i\ge(\tau-1)m_0$. In \eqref{cl:perdesc}, the strip contributes no error, and the term $W_\partial$ arising in the sum cancels the remaining $-W_\partial$, with no artificial boundary included in it. Thus, after summation, the exponent is bounded by
\[
 -.95\gamma_b m_j+.01\gamma_{\mathrm{a}}m_j+o_z(m_j) \le -.90\gamma_b m_j
\]
with a single choice of $z_0$. (In part~(b), the genuine free boundary and the fixed sites remain in the count of Section~\ref{a:K3}, and there is no additional boundary from a prescribed comparison.) This completes the proof of part~\ref{cl:A}.

\subsection{Proof of part (b)}\label{cl:proofB}

Part~\ref{cl:B} is proved in the same way, with a rhombus in place of a replacement. Accordingly, let $j\ge H$, and let $\Omega$ be a rhombus with free boundary, of
bounded aspect ratio, area $V=|\Omega|$ and perimeter $A$. We use spacing $2a_j$, and the subsets of bonds meeting fixed sites are summed with the reserve described before \eqref{cl:perdesc}. The physical rounds $H,\ldots,j-1$ preserve the mass $Z_\Omega^{\mathrm{fr}}$ by the induction hypothesis and Section~\ref{sec:round}. We prepare the resulting density by the upper bounds of Section~\ref{a:O3}, apply Lemma~\ref{lem:observations} to the observations retained in each term, and append the auxiliary calculation through time $j$ once per term. Formula \eqref{eq:multiround} is an identity for this specified auxiliary input. Summing the resulting integrals with the prefactors already extracted gives an upper bound on $Z_\Omega^{\mathrm{fr}}$. Note that the empty configuration has weight one. Moreover, every nonempty finite packing has centers failing the neighborhood condition (Section~\ref{a:G2}), so every other
configuration has at least one surviving defect; defects near the free
boundary are attached to the vertex $\partial$, which represents the
boundary squares (Section~\ref{sel:isolated}).

We fix a description $\mathfrak d$. The reductions of Section~\ref{cl:proofA}, up to the conditioning, apply verbatim, except that there is no current erasure and no boundary condition to fix. In place of the exchange with a lattice exterior, we use
\eqref{eq:center} at zero field (Section~\ref{sec:R}): the logarithm of the
restricted integral $\int fe^{-H}$ over displacements equals the
functional of its normalized law plus the expectation of $\log f\le0$,
and hence is at most that functional. Moreover, Proposition~\ref{prop:absolute}, in its form for the normalized restriction in a nonempty rhombus, then gives
\[
 \cJ-p_jV\le C(1+q+\Xi_\fr+\mathfrak B)-c(E_\pr+V_\varnothing\log z)
 +\textstyle\sum_I\log w_i,
\]
up to an error $C_zA$. Finally, the rest of the argument, from the mean positions to the payment for the costs, applies with $Z_{ia}(e)$ replaced by
$e^{p_jV}$, without the exchange error and the parts, and with two changes in the absorption of the positive terms. By Section~\ref{a:K3}, $\mathfrak B_0$ is at most a
constant times the counting charges plus $O(A+V/R_j^2)$, so
$C\mathfrak B=C(\log z)^{2/3}\mathfrak B_0\le o_z(1)(\cM+\sqrt{m_0}|J|)
+C_z(A+V/R_j^2)$. Moreover, $W_\partial\le o_z(1)E'+C_zA$. Hence, the
weight of $\mathfrak d$ is at most
\[
 \exp\Big\{p_jV-1.05(\gamma_\ar\cM_\ar+\gamma_\pr\cM_\pr)-c\sqrt{m_0}\,|J|
 -W_\partial+o_z(1)\big(\cM+\sqrt{m_0}\,|J|\big)
 +C_z\big(A+V/R_j^2\big)\Big\}.
\]

We sum first over the auxiliary data, on an auxiliary graph with
$n\le C|\Omega|$ sites, and then over the physical descriptions, using
the last two cases of \eqref{cl:sums}; the factor $e^{W_\partial}$ again
cancels. Adding the empty configuration, we obtain
\[
 Z_\Omega^\fr\le1+\exp\big\{p_jV+CVe^{-cm_j}
 +C_z\big(A+V(R_j^\pr)^{-2}\big)\big\}.
\]
Since $p_j>0$ and $A=O(V^{1/2})$ for rhombi of bounded aspect ratio,
taking logarithms, dividing by $V$ and letting $V\to\infty$ at fixed $j$
gives \eqref{eq:upper}. This proves part~\ref{cl:B} and Proposition~\ref{prop:induct}.

\subsection{The next round}\label{cl:next}
Finally, we record how the proposition feeds the next round. By part~\ref{cl:A}, \eqref{eq:single} holds in round $j$ for every active
procedure. Then, Proposition~\ref{prop:reverse} and Lemmas~\ref{lem:diff} and~\ref{lem:prefix}, applied to round $j$, give the density at the
start of round $j+1$ in the form required in Section~\ref{round:input}. This is
the input for the next step of the induction, and also what Section~\ref{sec:passage}
uses when the replacements are undone.

\subsection{Remarks on the constants}\label{cl:remarks}
We end the section by explaining how the numerical constants fit together. Within one round, the exponent degrades in a fixed way. Specifically, the proof of part~\ref{cl:A} gives $-.95$ from the summation \eqref{cl:sums} and loses
at most $.01$ to the exchange error, so the final exponent is $-.94$. Of this, only $.90$ is passed on. In the next round, Proposition~\ref{prop:reverse}
loses $.005$ to the factor $D_I\le\alpha^{-C_0|I|}$, giving $.895$;
Lemma~\ref{lem:diff} loses a little more to the factor $\alpha^{-6}$ and
to polynomial factors in the derivative bounds, giving $.885$; the
cluster expansion gives $.88$; the shift in \eqref{eq:coin} gives $.87$
for the frozen sets; and the single-site terms are bounded with $.85$.

The costs of rule~\ref{cl:M2} are calibrated to these numbers. Indeed, every new set must carry cost at least $1.4m_i$, which is what the proof of
Lemma~\ref{lem:localmass} uses. For example, a frozen set $D_\sigma$ has $k\ge2$ covering centers, so $.70m_i$ per center suffices, and a frozen set $V_\beta$ has one
center and receives $2m_i$. Both can be paid at rate $1.1\gamma_b$:
$1.1\cdot.70=.77<.87$ for $T_\sigma\le4e^{-.87\gamma_bkm_i}$, and
$1.1\gamma_\ar\cdot2=2.2\gamma_\ar<4.25\gamma_\ar=.85\gamma_\pr$ for
$U_\beta\le e^{-.85\gamma_\pr m_i}$.

Bad centers are expensive: each costs of order $\delta\log z$, far more than
its cost $m_H<\tau \delta^2\log z$. The rate
$\gamma_\pr$ can therefore be larger than $\gamma_\ar$. In fact, a ratio $\gamma_\pr/\gamma_\ar$ above $2.2/.85\approx2.6$ is needed to pay for the frozen sets $V_\beta$, since a physical factor $U_\beta$, removed
by Proposition~\ref{cor:descend}, becomes an auxiliary frozen set $V_\beta$ of
cost $2m_i$ that must be paid at the auxiliary rate; we take
$\gamma_\pr=5\gamma_\ar$. On the other hand, the growth of a component is
paid at rate $2\gamma_\pr$, so the ratio must be fixed before $\tau$ is
chosen.

\subsection{The induction at its extreme rounds}\label{cl:extreme}
The constants of the argument are fixed once and for all, so the estimates above must hold uniformly in the round. Three regimes deserve a separate check: the first auxiliary round, where the gain $m_0$ is only a power of $L$; the first physical round $H$; and arbitrarily large rounds at fixed fugacity, where the radii grow geometrically while the gains grow only linearly.

Consider first the round $j=0$, where the required gain $m_0$ is smallest. There are no earlier brackets in \eqref{eq:multiround}, the product in \eqref{eq:fixcompare} is empty, and there are no earlier physical factors, auxiliary walk factors or survival factors. A contributing auxiliary enclosure contains a frozen bond: a prescribed endpoint inside the changed region is excluded, and a surviving frozen bond cannot cross the clean band. Thus, $J\ne\varnothing$, the disjoint-ball selection gives $n_L\ge1$, and the cost includes at least $m_0$. For an independent frozen increment with $|\zeta|<L/3$, exclusion and $1-r_e>0$ imply $-L^2/(36\log z)\le g_e<\eps$, so its integral against the strain bound is $O(\eps+L^2/\log z)=O(\eps)$; for $|\zeta|\ge L/3$, the tail gives $e^{-cL^{.9}}$, which pays $\sqrt{m_0}=L^{.85}$ per independent increment. The selected large increments require the separate local argument of Lemma~\ref{lem:failure}, since $.9<1.7$: under its contrary hypothesis, the kernel estimate there gives $\|v\|_2\le C(L^{1.85}+L^{17/9}\sqrt{\log L})=o(L^2)$, contradicting the two families of paths. Hence, the selected balls give $cm_0n_L$ after a fixed fraction is reserved for the other gains, while a small selected increment gives $\log(1/\eps)=L^{40}/64\gg m_0$ instead. When the two families of bands and the squares are combined, bounded overlap suffices. Finally, the logarithm of the number of auxiliary translation cells is $O(\log L+\log s)$, and $N_0^2\log s=O(L^{1.3}\log L)=o(m_0)$. At this round, no unrestricted loss of order $\log\log z$ can be afforded; this is why the gradient bound at fixed parameters in the proof of Lemma~\ref{s10:compare} and the exact identity \eqref{eq:rimequal} are needed. With them, the numerical margin is the same as in later rounds.

Consider next the round $H$, where the physical procedure starts and $\delta^2\log z\le m_H<\tau\delta^2\log z$. Up to time $H$, the auxiliary calculation has only earlier auxiliary factors: no selected physical factor, physical survival probability or physical walk has been created yet. Moreover, at this round, a physical enclosure must contain a bad center. Indeed, if it contained none, the occupied annulus and the continuation across the disk would give the full triangular lattice configuration, since no physical frozen sets exist yet to obstruct the extension; this contradicts the definition of a physical enclosure. (At later physical rounds, this argument cannot be reused as it stands, because a frozen walk alone can obstruct an extension without defects.) The costs at this round are therefore easy to pay: a fixed share of $c\delta D\log z$ covers $1.1\gamma_\pr m_HD+CD\log\log z$ for large $z$, and the errors from the physical graph cost at most $(\log z)^{2/3}L^C\log R_H=o(m_H)$ per initial charge of order $m_H$. Finally, the current test still uses \eqref{eq:extmeasure}, and summing over alternative auxiliary descriptions produces no factor in front of the physical denominator.

Finally, for arbitrarily large rounds at fixed fugacity, we write $u=j-H\ge0$. Then
\[
 m_j=m_H+u(\tau-1)\delta^2\log z,\qquad\log R_j\le C(\log\log z+u),\qquad\frac{\log s}{m_j}\le\frac{C\log\log z}{\delta^2\log z}.
\]
For any fixed power $C_1$ and any fixed $c>0$, we choose $z$ large after $B$, so that $c(\tau-1)\delta^2\log z>2C_1\log B$; this controls the geometric tail of $R_j^{C_1}e^{-cm_j}$ for every $u$. Before $H$, $m_j=\tau^jL^{1.7}$, and $\sup_j(\log L+j)/\tau^j=O(\log L+1)$. These estimates justify the uses of the tail bound \eqref{eq:tail} for $n\le C(R_j^\pr)^2$ and the counting losses of fixed powers. They would not absorb an additive cost proportional to the circumference of the artificial boundary, which is why the exact identity \eqref{eq:rimequal} is needed. The continuing charges of Section~\ref{a:K3} are paid by the gains $\Delta_i$, as shown there.

The rates in \eqref{cl:perdesc} are consistent with these regimes, as the following table records.
\begin{center}
\begin{tabular}{@{}p{5.4cm}p{5.4cm}p{4.4cm}@{}}
\toprule
Source & Available rate & Required rate\\
\midrule
Walk of size $k$, per $km_i$ & $.87\gamma_b$, up to $\log4$ per walk & $1.10\cdot.70\gamma_b=.77\gamma_b$\\
Surviving selected physical factor in the auxiliary integral, per $m_i$ & $.85\gamma_\pr=4.25\gamma_\ar$, up to the error in \eqref{eq:activation} & $2.20\gamma_\ar$\\
Growth by $\Delta_i$ & at least $2\gamma_\pr\Delta_i$, by the choice of $\tau$ & $1.10\gamma_b\Delta_i$ plus bounded costs\\
Case~3, disjoint earlier auxiliary costs & $.05\gamma_\ar m_i$ & at most $2\gamma_\pr(\tau-1)m_i$\\
Strip at radius $80s$ in \eqref{eq:fixcompare} & logarithmic change $0$ & none\\
\bottomrule
\end{tabular}
\end{center}
For case~3, the rate $.05\gamma_\ar$ is spent once from $1.10\gamma_\ar$, leaving $1.05\gamma_\ar$. The costs $\sum_iCe^{-cm_i}|G_i|$ of Proposition~\ref{cor:descend} are $o_z(1)\cM_\ar$, since each selection contributes $2m_i$. The fixed multiples of the genuine boundary costs are $o_z(1)E'$, up to the perimeter error for a rhombus; the physical exceptions are paid by the reserve described in Section~\ref{a:O3}, and one negative $W_\partial$ is retained for the auxiliary sum. The costs $O(1)$ per class, and the factor four for the alternatives of each retained class, are affordable, since $\inf_i\Delta_i\to\infty$, and in case~2 the strict inequality $P_0>32$ leaves room after an eighth of the gain in widths pays for the counts. After the $o_z(1)$ losses, this leaves the rate $\gamma_b$ for the sum over descriptions. The sum for one replacement gives $-.95\gamma_bm_j$, the exchange costs at most $.01\gamma_\ar m_j$, and the remaining losses from parts, rotations and the pressure comparison are $o_z(m_j)$, the physical rotation and pressure costs being absent before $H$. Hence,
\[
 \widetilde{\mathcal W}\ \le\ Z_{0,v}\exp\{-.95\gamma_bm_j+.01\gamma_\ar m_j+o_z(m_j)\}\ \le\ Z_{0,v}e^{-.90\gamma_bm_j},
\]
where the last inequality leaves $.04\gamma_bm_j$ in the worse of the two procedures. Note that no estimate on the size of an individual multiplier at radius $80s$ was used. For a rhombus, one passes to the limit of large area at fixed $j$ first; a term $C_zA$ then vanishes per unit area, and the remaining $C_z(R_j^\pr)^{-2}+Ce^{-cm_j}$ tends to zero, at fixed large $z$, as $j\to\infty$.

\section{Passage to a Gibbs measure}\label{sec:passage}

We now prove Theorem~\ref{thm:main} using Proposition~\ref{prop:induct}. By now, the analytic work has been done in Sections~\ref{sec:geometry}--\ref{sec:closure}. What remains, therefore, is to turn the bounds obtained there into an infinite-volume Gibbs measure. This step uses only
a few results from the earlier sections, collected as Facts~\ref{in:A}--\ref{in:D} below,
together with standard facts about relative entropy and about Gibbs
measures of hard-core systems.

As for conventions, the parameter $z$ is fixed throughout and as large
as the earlier sections require. The round index $j\ge H$, by contrast, varies and tends to infinity at the end of the argument. Moreover, constants $C,c,C',\dots$ are positive and independent of $z$, $j$ and $\ell$; a subscript, as in $C_z$
or $C_j$, indicates dependence on that parameter. As before, we write $o_z(1)$ for a quantity bounded in absolute value by a function of $z$ alone that tends
to zero as $z\to\infty$. Finally, we write $\E_\nu$ for expectation under a law $\nu$, and $\Pj,\Ej$ for probability and expectation under the joint law
introduced in Section~\ref{ss:event}.

The proof proceeds as follows.

First, for $j\ge H$, let $2a_j$ be the lattice spacing chosen in Section~\ref{sec:pressure}, and consider the hard-disk gas on the torus $\T_\ell=\R^2/(\ell a_j\Lambda)$. Note that a triangular arrangement of $N=\ell^2$ disks with spacing exactly $2a_j$, oriented like $\Lambda$, fits on $\T_\ell$ (Section~\ref{ss:event}).

Second, let $E$ be the event that, after the replacement procedures have been applied to the gas, the configuration is such an arrangement up to small displacements, with no defects and no frozen sets. On the one hand, the weight of $E$ is at least $e^{Vp_j-o(V)}$, where $V$ is the area of the torus, because $E$ contains the displacement integral whose free energy defines the pressure $p_j$ of Section~\ref{sec:pressure}. On the other hand, by the upper bound of Proposition~\ref{prop:induct}, the total weight of the gas is at most $e^{V(p_j+\kappa_j/2)+o(V)}$, where $\kappa_j\to0$ as $j\to\infty$. Hence, $\Pj(E)\ge e^{-\kappa_jV}$ once $\ell$ is large. All of the work of the earlier sections enters through this step: at the level of free energies, nearly all of the weight of the gas is carried by the aligned crystal (Section~\ref{ss:event}).

Third, let $Q_j$ be the law of the \emph{original} gas conditioned on $E$ and shifted by a uniform random translation. In particular, a sample of $Q_j$ agrees with the final crystal except inside the regions that were replaced. Each replacement is unlikely (Section~\ref{sec:round}), even given the outcome of all later rounds, so, on average, these regions cover a fraction $o_z(1)$ of the area. Therefore, the sixth angular moment of $Q_j$ is within $o_z(1)$ of its value $\rho_*$ for the crystal (Section~\ref{ss:order}).

Fourth, since $\Pj(E)\ge e^{-\kappa_jV}$, the relative entropy of $Q_j$ with respect to the periodic gas is at most $\kappa_jV$. Moreover, the torus contains of order $V$ separated copies of any fixed window. Conditionally on the complement of these copies, the hard-disk specification is a product over them, and relative entropy with respect to a product dominates the sum of the relative entropies of the marginals; since $Q_j$ is translation invariant, each copy carries relative entropy $O(\kappa_j)$. Consequently, for any fixed bounded region $U$ and any fixed square $\Delta\supset U^{+2}$, resampling $U$ according to the hard-disk specification changes the marginal of $Q_j$ on $\Delta$ by $O_\Delta(\sqrt{\kappa_j})$ in total variation (Section~\ref{ss:dlr}). The restriction to a fixed square is essential here: a small relative entropy per unit area does not control the total variation on the whole torus after a local resampling. This gives the DLR equation in the limit for each bounded local function, by taking $\Delta$ large enough to contain its region of dependence.

Finally, a compactness argument produces, as $j\to\infty$, a translation-invariant Gibbs measure whose normalized sixth moment has real part at least $1-o_z(1)$. The same compactness shows that the modulus of the moment attains its maximum $b(z)$ over translation-invariant Gibbs measures. Rotating a maximizer so that its moment is positive and averaging over rotations by multiples of $\pi/3$ gives the measure $\mu_z$ of Theorem~\ref{thm:main} (Sections~\ref{ss:compact}--\ref{ss:proof}).

Two features of the argument deserve comment. First, $Q_j$ is a
conditioned version of the original gas, not the law of the replaced
crystal. Indeed, only the original gas satisfies the DLR equations exactly, and
conditioning on an event of probability $e^{-o(V)}$ perturbs them only
slightly. The configurations produced by the replacements, by contrast, are used to estimate probabilities;
they are not the measure we construct. Second, the limit is taken along
$j\to\infty$. Indeed, for a fixed round $j$, Proposition~\ref{prop:induct} controls the total weight only up to an error $\kappa_jV$, which is
proportional to $V$; it is the decay $\kappa_j\to0$ that makes the
conditioning cheap per unit area.

\subsection{Preliminaries}\label{ss:inputs}
We begin by recalling the notions needed to state and verify the DLR equations, together with the results of earlier sections that the proof uses. A \textbf{configuration} is a locally finite subset $X$ of $\R^2$ (or of a
torus); it is a \textbf{packing} if any two of its points are at distance at
least $2$. As usual, configurations carry the $\sigma$-algebra generated by the
counting variables $X\mapsto\#(X\cap A)$. For a Borel set $A$,
$\mathcal F_A$ is the $\sigma$-algebra generated by the counting variables
of the Borel subsets of $A$; thus an $\mathcal F_A$-measurable function
depends on $X$ only through $X\cap A$. A function is \textbf{local} if it is
$\mathcal F_A$-measurable for some bounded $A$. Finally, we write $A^{+r}=\{x:\dist(x,A)\le r\}$, and $\nu_A$ for the law of $X\cap A$ under
a law $\nu$.

For a bounded Borel set $U$ and a configuration $\eta$ of
$\R^2\setminus U$, the hard-disk specification is
\begin{equation}\label{gm:spec}
 \gamma_U(dY\mid\eta)=\frac{\mathds{1}\{Y\text{ is a packing and }\dist(Y,\eta)\ge2\}}{Z_U(\eta)}\,\Pi_U(dY).
\end{equation}
Here $\Pi_U$ is the Poisson process of intensity $z$ on $U$,
$\dist(Y,\eta)$ is the smallest distance between a point of $Y$ and a point
of $\eta$ ($+\infty$ if either is empty), and $Z_U(\eta)$ is the total mass
of the numerator. When $\eta$ is a packing, the indicator equals
$\mathds{1}\{Y\cup\eta\text{ is a packing}\}$, so \eqref{gm:spec} is the
conditional law \eqref{eq:DLR}; writing it as above defines it for
every $\eta$. Two properties are used repeatedly. First,
$\gamma_U(\cdot\mid\eta)$ depends on $\eta$ only through $\eta\cap U^{+2}$.
Second, the empty configuration is always admissible, so
$Z_U(\eta)\ge\Pi_U(\{\varnothing\})=e^{-z|U|}$ and therefore
\begin{equation}\label{gm:dom}
 \gamma_U(\cdot\mid\eta)\le e^{z|U|}\,\Pi_U\qquad\text{for every configuration }\eta .
\end{equation}
For a law $\nu$ on configurations, $\nu\gamma_U$ denotes the law of
$(X\setminus U)\cup Y$, where $X\sim\nu$ and, given $X$,
$Y\sim\gamma_U(\cdot\mid X\setminus U)$. Equivalently,
$(\nu\gamma_U)(f)=\nu(\gamma_Uf)$ with
$(\gamma_Uf)(X)=\int f((X\setminus U)\cup Y)\,\gamma_U(dY\mid X\setminus U)$.
If $\Delta\supset U^{+2}$ and $f$ is $\mathcal F_\Delta$-measurable, then so
is $\gamma_Uf$.

\label{gm:def} With these kernels, a \textbf{Gibbs measure} at fugacity $z$ is a probability measure $\nu$ on
the packings of $\R^2$ such that $\nu\gamma_U=\nu$ for every bounded Borel
set $U$. Here, translation invariance means invariance under all translations of
$\R^2$. Finally, a sequence $\nu_n$ converges \textbf{locally} to $\nu$ if
$\nu_n(f)\to\nu(f)$ for every bounded local function $f$.

The same definitions apply on a torus, for sets $U$ such that $U^{+2}$ is
isometric to a subset of the plane. Note that local convergence is stronger than weak convergence of point processes. It lets us pass directly to the DLR equations for every bounded Borel region $U$ and every bounded local test function $f$, since $\gamma_Uf$ is again bounded and local.

Recall from Section~\ref{sec:intro} that
\[
 s_X(x)=\frac16\sum_{y\in X\setminus\{x\}}\chi(|y-x|)\Big(\frac{y-x}{|y-x|}\Big)^6,
\]
where points of the plane are identified with complex numbers and
$0\le\chi\le1$ equals one near $2$ and vanishes outside $(0,2.1)$. For a
packing $X$:
(i) $|s_X(x)|\le1$, because a center has at most six others within distance
$2.1$ (Section~\ref{sec:intro});
(ii) $s_X(x)$ depends only on the points of $X$ at distance less than $2.1$
from $x$;
(iii) $s_{X+y}(x+y)=s_X(x)$ and
$s_{R_\theta X}(R_\theta x)=e^{6\ii\theta}s_X(x)$.
Moreover, a packing has at most $|A^{+1}|/\pi$ points in any set $A$, since
the unit disks about them are disjoint and lie in $A^{+1}$.

\begin{lemma}\label{gm:moment}
Let $\nu$ be a translation-invariant law on packings of $\R^2$, and, for a bounded Borel set $A$ with $|A|>0$, put
\[
 \fm_A(\nu)=\frac1{\rho_*|A|}\,\E_\nu\sum_{x\in X\cap A}s_X(x).
\]
\begin{enumerate}[label=(\alph*)]
\item $\fm_A(\nu)$ does not depend on $A$. We denote it by $\fm(\nu)$.
\item $|\fm(\nu)|\le1$.
\item $\fm(R_\theta\nu)=e^{6\ii\theta}\fm(\nu)$, where $R_\theta\nu$ is
the law of $R_\theta X$.
\item If translation-invariant laws $\nu_n$ on packings converge locally to
a translation-invariant law $\nu$ on packings, then $\fm(\nu_n)\to\fm(\nu)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The set function $m(A)=\E_\nu\sum_{x\in X\cap A}s_X(x)$ is well defined for
bounded Borel $A$, since the sum has at most $|A^{+1}|/\pi$ terms of modulus
at most one. By dominated convergence, it is countably additive on the Borel
subsets of any bounded set, and, by (iii) and the invariance of $\nu$, it is
translation invariant. Hence, $m$ takes the same value on all half-open
squares of side $2^{-k}$; since $[0,1)^2$ is the disjoint union of $4^k$ of
them, this value is $4^{-k}m([0,1)^2)$. Thus, $m(A)=m([0,1)^2)\,|A|$ for every
dyadic square $A$, and then, by the $\pi$-$\lambda$ theorem applied to the
real and imaginary parts of $m$ on a large square, for every bounded Borel
set $A$. This proves (a).

For (b), let $R=2/\sqrt3$. By Lemma~\ref{lem:packing}, for each
center $x$ of a packing the Voronoi cell of $x$ intersected with the disk
$B(x,R)$ has area at least $v_*$. These sets are disjoint, and, for $x\in A$,
they lie in $A^{+R}$, so $\#(X\cap A)\le|A^{+R}|/v_*$. With $A=[0,n]^2$, this
gives $|m(A)|\le\E\#(X\cap A)\le\rho_*(n+2R)^2$. Dividing by $\rho_*n^2$ and
letting $n\to\infty$ yields (b). (This is the classical bound of Thue and
Fejes T\'oth on the density of disk packings.)

For (c), (iii) gives $m_{R_\theta\nu}(A)=e^{6\ii\theta}m_\nu(R_{-\theta}A)$,
and $|R_{-\theta}A|=|A|$, so (a) applies. For (d), take $A=[0,1]^2$. By
(ii), the function
$f(X)=\sum_{x\in X\cap A}s_X(x)\,\mathds{1}\{X\cap A^{+2.1}\text{ is a packing}\}$
is bounded and local, and it coincides with $\sum_{x\in X\cap A}s_X(x)$
almost surely under every law on packings.
\end{proof}

For probability measures $\nu,\mu$ on a standard Borel space,
$\cD(\nu\mid\mu)=\int\log(d\nu/d\mu)\,d\nu$ if $\nu\ll\mu$ and $+\infty$
otherwise. We use the following standard facts.

\begin{lemma}\label{gm:entropy}
\begin{enumerate}[label=(\alph*)]
\item If $\mu(A)>0$, then $\cD(\mu(\cdot\mid A)\mid\mu)=-\log\mu(A)$.
\item \textup{(Data processing.)} For a measurable map $\varphi$,
$\cD(\varphi_*\nu\mid\varphi_*\mu)\le\cD(\nu\mid\mu)$. Moreover,
$\cD(\nu\otimes\lambda\mid\mu\otimes\lambda)=\cD(\nu\mid\mu)$.
\item \textup{(Chain rule.)} If $\nu,\mu$ are laws of a pair $(\xi,\xi')$
with $\xi$-marginals $\nu^\xi,\mu^\xi$ and conditional laws
$\nu(\cdot\mid x),\mu(\cdot\mid x)$ of $\xi'$ given $\xi=x$, then
$\cD(\nu\mid\mu)=\cD(\nu^\xi\mid\mu^\xi)+\int\cD(\nu(\cdot\mid x)\mid\mu(\cdot\mid x))\,\nu^\xi(dx)$.
\item \textup{(Superadditivity.)} If $\mu=\mu_1\otimes\dots\otimes\mu_q$ and
$\nu_1,\dots,\nu_q$ are the marginals of $\nu$, then
$\cD(\nu\mid\mu)\ge\sum_k\cD(\nu_k\mid\mu_k)$.
\item \textup{(Pinsker.)}
$\sup\{|\nu(f)-\mu(f)|:\ |f|\le1\text{ measurable}\}\le\sqrt{2\,\cD(\nu\mid\mu)}$.
\end{enumerate}
\end{lemma}

Part (d) follows from (b) and (c) by induction on $q$; the other parts are
textbook facts.

We now collect the results used from earlier sections. Three of the four are stated now. The
fourth, which concerns the replacement procedures, is stated in
Section~\ref{ss:event}, after the relevant objects have been defined.

Let $\Lambda_\ell=\Lambda/\ell\Lambda$ be the lattice torus with $N=\ell^2$
sites. Its bonds are the $3N$ pairs $\{v,v+b\}$ with $b\in\cS$; we write a
bond as $e=(v,v+b)$ after choosing one of its two orientations, and every
quantity below is unchanged when the orientation is reversed (which
replaces $b$ by $-b$). For $u\in(\R^2)^{\Lambda_\ell}$, we put $D_eu=u_{v+b}-u_v$.
Moreover, let $\mathcal U_0=\{u\in(\R^2)^{\Lambda_\ell}:\sum_vu_v=0\}$, with the
Lebesgue measure $du$ induced by the Euclidean structure of
$(\R^2)^{\Lambda_\ell}$. Finally, for $b\in\cS$ and $\zeta\in\R^2$, let
\[
 r_b(\zeta)=\phi(n_b\cdot \zeta/\eps)\prod_{d\in\cS}\phi\big(2-2n_d\cdot \zeta/L\big)
\]
be the factor $r_e$ of \eqref{eq:split}, written as a function of
the bond variable $\zeta$.

\begin{fact}[Section~\ref{sec:pressure}]\label{in:A}
Let $j\ge H$. For $\mu$ in the closed interval of
Section~\ref{sec:pressure} and $\ell$ larger than the ranges of the
interactions of the rounds before $j$, put
\begin{equation}\label{gm:Fl}
 F_{\ell,j}(\mu)=\min_h\log\int_{\mathcal U_0}e^{h\cdot u-\mathcal H_{j,\mu}(u)}\,du,
 \qquad
 e^{-\mathcal H_{j,\mu}(u)}=\prod_er_b(\mu b+D_eu)\prod_Te^{-W_T(u)},
\end{equation}
where $e$ runs over the bonds of $\Lambda_\ell$ and $W_T$ over the
single-site terms of the auxiliary rounds before $j$ (Section~\ref{a:S3}).
This is \eqref{eq:center} with the parameters of
Section~\ref{sec:pressure}, which do not include the log fugacity
$H_j$; the energy $\mathcal H_{j,\mu}$ is invariant under the translations
of $\Lambda_\ell$. Then:
\begin{enumerate}
\item the limit $f_j(\mu)=\lim_{\ell\to\infty}\ell^{-2}F_{\ell,j}(\mu)$
exists (Proposition~\ref{tra:flat});
\item the maximizer $s_j$ in the definition \eqref{eq:flat} of
the pressure $p_j$ satisfies $|s_j|\le2$ (Proposition~\ref{s8:prop:max}); we put
$a_j=1+s_j/\log z$;
\item $p_j\,v_*a_j^2=H_j+f_j(s_j)$. This is the definition
\eqref{eq:flat} of $p_j$ as a maximum, which is attained at $s_j$.
\end{enumerate}
\end{fact}

Two elementary properties of $r_b$ will be used. Recall that $\phi(x)>0$ if
and only if $x>0$. If $r_b(\zeta)>0$, then $n_b\cdot \zeta>0$, and hence
\begin{equation}\label{gm:excl}
 |b+\zeta/(\log z)|^2=4+4n_b\cdot \zeta/\log z+|\zeta|^2/(\log z)^2>4 ;
\end{equation}
this is the statement in Section~\ref{sec:geometry} that $r_e>0$
implies exclusion. Also, if $r_b(\zeta)>0$ then $n_d\cdot \zeta<L$ for the six unit
vectors $n_d$, $d\in\cS$, so $\zeta$ lies in a regular hexagon of circumradius
$2L/\sqrt3$:
\begin{equation}\label{gm:hex}
 r_b(\zeta)>0\ \Longrightarrow\ |\zeta|<2L/\sqrt3 .
\end{equation}

\begin{fact}[Proposition~\ref{prop:induct}]\label{in:B}
For $j\ge H$,
\[
 \limsup_{|\Omega|\to\infty}|\Omega|^{-1}\log Z_\Omega^\fr
 \le p_j+C_z(R_j^\pr)^{-2}+Ce^{-cm_j},
\]
where $\Omega$ runs over rhombi spanned by equally scaled basis vectors of
$\Lambda$ (Section~\ref{a:F1}) and
$Z_\Omega^\fr=\sum_n\frac{z^n}{n!}\int_{\Omega^n}\mathds{1}\{\text{packing}\}\,dx$.
Moreover, $R_j^\pr\to\infty$ and $m_j\to\infty$ as $j\to\infty$ (Section~\ref{sec:gains}).
\end{fact}

\begin{fact}[Section~\ref{sec:twosequences}]\label{in:C}
\[
 \sum_{i\ge0}(1+R_i^\ar)^2e^{-.895\gamma_\ar m_i}
 +\sum_{i\ge H}(1+R_i^\pr)^2e^{-.895\gamma_\pr m_i}
 \ \le\ Ce^{-.44\gamma_\ar m_0}=o_z(1).
\]
This is \eqref{eq:tail} applied to each sum, together with
$m_H\ge m_0$, $\gamma_\pr=5\gamma_\ar$, and $m_0=L^{1.7}\to\infty$ as
$z\to\infty$.
\end{fact}

\subsection{The periodic gas and the crystal event}\label{ss:event}

We first set up the periodic gas from which the measures $Q_j$ are built. To this end, fix $j\ge H$ and an integer $\ell$, larger than required in
Fact~\ref{in:A} and large compared with the radii of all rounds before
$j$. With the basis $b_1=(2,0)$, $b_2=(1,\sqrt3)$ of $\Lambda$, put
\[
 \T_\ell=\R^2/(\ell a_j\Lambda),\qquad N=\ell^2,\qquad
 V=|\T_\ell|=Nv_*a_j^2,\qquad
 \Omega_\ell=\{\ell a_j(x_1b_1+x_2b_2):0\le x_1,x_2<1\}.
\]
The rhombus $\Omega_\ell$ is a fundamental domain of $\T_\ell$, of the kind
allowed in Fact~\ref{in:B}. We write $d_\T$ for the distance on $\T_\ell$.
Note that a triangular arrangement of $N$ points with spacing exactly $2a_j$,
oriented like $\Lambda$, fits on $\T_\ell$. Here, the spacing $2a_j$ is the one that maximizes the pressure in Section~\ref{sec:pressure}; this is
why the lower bound on the weight of the crystal in
Proposition~\ref{gm:weight} matches the upper bound of Fact~\ref{in:B} to
leading order in $V$.

Next, let $P_\ell$ be the hard-disk gas on $\T_\ell$ at fugacity $z$: on
$n$-point configurations, it has density proportional to
$\frac{z^n}{n!}\mathds{1}\{X\text{ is a packing of }\T_\ell\}$ with respect to
$dx_1\cdots dx_n$, and its normalizing constant is
\[
 Z_\ell=\sum_{n\ge0}\frac{z^n}{n!}\int_{\T_\ell^n}\mathds{1}\{\text{packing}\}\,dx .
\]
$P_\ell$ is invariant under the translations of $\T_\ell$. Since the
Poisson density factorizes over disjoint sets, $P_\ell$ satisfies the DLR
equations $P_\ell\gamma_U=P_\ell$ for every $U\subset\T_\ell$ such that
$U^{+2}$ is isometric to a planar set. More precisely, if $U_1,\dots,U_q$
are such sets at mutual distances at least $2$, then under $P_\ell$,
conditionally on $\eta=X\setminus\bigcup_kU_k$, the configurations
$X\cap U_1,\dots,X\cap U_q$ are independent with laws
$\gamma_{U_k}(\cdot\mid\eta)$; points in different $U_k$ are automatically
compatible.

For $\vartheta\in\T_\ell$ and $u\in\mathcal U_0$, define the numbered configuration
\begin{equation}\label{gm:iota}
 \iota(\vartheta,u)=(X_v)_{v\in\Lambda_\ell},\qquad X_v=\vartheta+a_jv+u_v/\log z\in\T_\ell .
\end{equation}
This is well defined because $v\mapsto a_jv$ maps $\ell\Lambda$ onto the
periods of $\T_\ell$. Moreover, for a numbered configuration $(X_v)$ and a bond
$e=(v,v+b)$, let $D_eX$ be the shortest representative of $X_{v+b}-X_v$ in
$\R^2$ and put $\zeta_e=(\log z)(D_eX-b)$; these are the quantities of Section~\ref{tl:sec-split} with
identity rotations. When $|D_eu|$ is small compared with $\log z$, the configuration $\iota(\vartheta,u)$ has $D_eX=a_jb+D_eu/\log z$, and hence
\begin{equation}\label{gm:ze}
 \zeta_e=s_jb+D_eu .
\end{equation}
Define
\[
 \mathfrak S_0=\{u\in\mathcal U_0:\ r_b(s_jb+D_eu)>0\ \text{for every bond }e\},\qquad
 \mathfrak S=\T_\ell\times\mathfrak S_0,\qquad
 \mathfrak A=\iota(\mathfrak S),
\]
and let $\mathcal C_j$ be the set of unordered configurations
$\{X_v:v\in\Lambda_\ell\}$ with $(X_v)\in\mathfrak A$. We call the elements of $\mathcal C_j$ \textbf{crystal configurations}. Since $\iota$ is a local
diffeomorphism and $\mathfrak S$ is open, $\mathfrak A$ is open and
$\mathcal C_j$ is a Borel set. Note that $e^{-\mathcal H_{j,s_j}(u)}=0$ for
$u\in\mathcal U_0\setminus\mathfrak S_0$.

A \textbf{numbering} of a configuration $X$ is a bijection $v\mapsto X_v$
from $\Lambda_\ell$ onto $X$ under which the bonds of $\Lambda_\ell$ are
exactly the pairs of points of $X$ at distance less than $2.1$. It has
\textbf{aligned periods} if, for $b\in\{b_1,b_2\}$ and every $v$, the shortest
representatives of the increments $X_{v+(k+1)b}-X_{v+kb}$, $0\le k<\ell$,
add up to $\ell a_jb$.

\begin{lemma}\label{gm:geom}
Let $z$ be large, let $(\vartheta,u)\in\mathfrak S$ and
$(X_v)=\iota(\vartheta,u)$, and write $d$ for the distance of the flat
torus $\R^2/\ell\Lambda$.
\begin{enumerate}[label=(\alph*)]
\item $|D_eu|\le2L$ for every bond, and
$|d_\T(X_v,X_w)-a_jd(v,w)|\le(2L/\log z)\,d(v,w)$ for all $v,w\in\Lambda_\ell$.
\item $X=\{X_v\}$ is a packing with $N$ points, and $v\mapsto X_v$ is a
numbering with aligned periods. For every bond, $\zeta_e=s_jb+D_eu$ and
$|D_eX|>2$; points $X_v,X_w$ with $d(v,w)\ge2\sqrt3$ are at distance at
least $3$. Moreover, the pairs at distance less than $\ell_0$ are exactly those with
$d(v,w)<\ell_0$, and every point satisfies the neighborhood condition of
Section~\ref{a:G2}.
\item $\operatorname{Re}s_X(X_v)\ge1-CL/\log z$ for every $v$.
\item The numbered configuration $(X_v)$ determines $(\vartheta,u)$; that
is, $\iota$ is injective on $\mathfrak S$.
\item If $(X'_v)\in\mathfrak A$ is a numbering of the same set $X$, then
there is $v_0\in\Lambda_\ell$ with $X'_v=X_{v+v_0}$ for all $v$.
Consequently, every $X\in\mathcal C_j$ has exactly $N$ numberings in
$\mathfrak A$, namely the $N$ translates of any one of them.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{gm:hex}, $|s_jb+D_eu|<2L/\sqrt3$, and $|s_jb|\le4$ by the bound on $s_j$ in Fact~\ref{in:A},
so $|D_eu|\le2L$ once $L\ge6$. Next, we extend $u$ periodically to $\Lambda$, fix a representative $\tilde\vartheta\in\R^2$ of $\vartheta$, and set
$\tilde X_v=\tilde\vartheta+a_jv+u_v/\log z$ for $v\in\Lambda$. These points form the periodic extension of $X$ to the plane, and $\tilde X_{v+\ell\lambda}=\tilde X_v+\ell a_j\lambda$
for $\lambda\in\Lambda$. In a triangular lattice of spacing $2$, two sites
$v,w$ are joined by a path of at most $|w-v|/\sqrt3$ bonds. Summing the
bound on $|D_eu|$ along such a path gives
\begin{equation}\label{gm:lift}
 |\tilde X_w-\tilde X_v-a_j(w-v)|\le\tfrac{2L}{\sqrt3\,\log z}|w-v|\le\tfrac{2L}{\log z}|w-v|
 \qquad(v,w\in\Lambda).
\end{equation}
Here, $d_\T(X_v,X_w)$ is the minimum of $|\tilde X_{w'}-\tilde X_v|$ over the representatives $w'\in\Lambda$ of $w$, and $d(v,w)$ is the minimum of $|w'-v|$; inserting a minimizer of either one into \eqref{gm:lift} gives the two
inequalities in (a).

(b) Since $a_j=1+O(1/\log z)$, part (a) gives
$d_\T(X_v,X_w)=d(v,w)(1+O(L/\log z))$. Bonds have $d(v,w)=2$, and all other pairs have $d(v,w)\ge2\sqrt3$; hence, for $z$ large, pairs at distance less
than $2.1$ are bonds, and all other pairs are at distance at least $3$.
For a bond, moreover, $\tilde X_{v+b}-\tilde X_v=a_jb+D_eu/\log z$ has length close to $2$,
and every other representative differs from it by a nonzero period, of
length at least $2\ell a_j$; so it is the shortest representative, and
\eqref{gm:ze} holds. Thus, $D_eX=b+\zeta_e/\log z$ with $r_b(\zeta_e)>0$, and the bond
has length greater than $2$ by \eqref{gm:excl}. Hence, $X$ is a packing, its
$N$ points are distinct, and $v\mapsto X_v$ is a numbering. Its periods are
aligned because $\tilde X_{v+\ell b}-\tilde X_v=\ell a_jb$. Next, the lattice distances form a discrete set that does not contain $\ell_0$
(Section~\ref{a:G2}); with relative errors $O(L/\log z)$, this shows, for $z$
large, that the pairs at distance less than $\ell_0$ are those with
$d(v,w)<\ell_0$. For such a pair, choosing the representative $w$ with
$|w-v|=d(v,w)$, \eqref{gm:lift} gives
$|\tilde X_w-\tilde X_v-(w-v)|\le(|s_j|+2L)\ell_0/\log z\le\delta$ for $z$ large,
since $\delta=(\log\log z)^{-A'}$ while $L/\log z=(\log\log z)^{1/40}/\log z$. This is the
neighborhood condition at $X_v$, with the isometry $x\mapsto\tilde X_v+x$.

(c) By (b), the only centers within distance $2.1$ of $X_v$ are its six
neighbors $X_{v+b}$, $b\in\cS$, at distance $2+O(L/\log z)$, where $\chi=1$
for $z$ large. Moreover, the vector $D_eX=a_jb+D_eu/\log z$ makes an angle at most $CL/\log z$
with $b$, and $(b/|b|)^6=1$ for $b\in\cS$. Each of the six terms in
$s_X(X_v)$ therefore has real part at least $\cos(6CL/\log z)\ge1-CL/\log z$, and so
does their average.

(d) By (b) the numbered configuration determines every $D_eX$, hence every
$D_eu=(\log z)(D_eX-a_jb)$. Since $\Lambda_\ell$ is connected, $u$ is determined
up to an additive constant, which $\sum_vu_v=0$ fixes; then
$\vartheta=X_0-u_0/\log z$.

(e) Let $\pi$ be the permutation of $\Lambda_\ell$ with $X'_v=X_{\pi(v)}$,
and write $(X'_v)=\iota(\vartheta',u')$. By (b), applied to both
numberings, $\pi$ maps bonds to bonds: for every $v$ and $b\in\cS$, there is
$b'\in\cS$ with $\pi(v+b)=\pi(v)+b'$. The shortest representative of $X'_{v+b}-X'_v=X_{\pi(v)+b'}-X_{\pi(v)}$ is then equal both to
$a_jb+D_eu'/\log z$ and to $a_jb'+D_{e'}u/\log z$, where $e'=(\pi(v),\pi(v)+b')$. By
(a), $a_j|b-b'|\le4L/\log z$; since distinct elements of $\cS$ are at distance
at least $2$, $b'=b$. Hence, $\pi(v+b)=\pi(v)+b$ for all $v$ and $b$, and
since $\Lambda_\ell$ is connected, $\pi(v)=v+\pi(0)$. Conversely, for every
$v_0$, the translate $(X_{v+v_0})_v=\iota(\vartheta+a_jv_0,u_{\cdot+v_0})$
lies in $\mathfrak A$, because $\mathfrak S_0$ is invariant under the
translations of $\Lambda_\ell$. These $N$ numberings are distinct because
the $X_v$ are distinct.
\end{proof}

Starting from a configuration $G$ on $\T_\ell$, we perform the physical rounds
$H\le i<j$ of Sections~\ref{sec:twosequences} and~\ref{sec:round}. The resulting state is the state at
\textbf{physical time $j$}. Starting from it, we then perform the auxiliary rounds
$0\le i<j$, with the factors $1+U_\beta$ of the physical rounds expanded as
in Section~\ref{round:input}. The result is the \textbf{final state}, and
its configuration $X_\fin$ is the configuration at \textbf{auxiliary time
$j$}. Here, a state consists of the configuration, its bond graph with lattice
coordinates and periodic images, the fixed sites, the frozen sets and the surviving
factors. Moreover, the auxiliary rounds use the identity as orientations in \eqref{eq:split} (the periods of $\T_\ell$ are
aligned with $\Lambda$); the variable attached to a bond $e$ there is then
the quantity $\zeta_e$ defined above.

Next, let $\Pj$ be the joint law of the original configuration $G\sim P_\ell$ and
of all the randomness used by the procedures, and let $\Ej$ be its
expectation. We call $Z_\ell\Pj(A)$ the \textbf{weight} of an event $A$. Since every round is a Markov kernel, by \eqref{eq:gas}, applied round by
round, the weight of an event concerning the state at a later stage can be
computed from the density of that state in the sense of Section~\ref{sec:round}.

\label{gm:E}We can now define the crystal event. Let $E$ be the event that the following hold.
\begin{enumerate}
\item At physical time $j$, there are exactly $N$ centers, all satisfying the neighborhood condition of Section~\ref{a:G2}, and there are no frozen sets. \item \emph{Choice of axes.} At physical time $j$, a center (the root) and one of its twelve coordinate systems are chosen uniformly at random, independently of everything else, and continued along the bond graph (Section~\ref{geom:charts}). The continuation gives the graph $\Lambda/\ell\Lambda$, with lifted periods $\ell a_jb$ for the two basis vectors $b$ of $\Lambda$. The auxiliary procedure is then run in these lattice coordinates, with identity orientations, and the choice is retained as part of its data. (If condition~1 fails, no choice of axes is made. If either of the first two conditions fails, we record the failure, leave the configuration unchanged throughout the auxiliary rounds, and take $I_k=\varnothing$ in each of them.) \item At auxiliary time $j$, there are no frozen sets and no surviving factors
$U_\beta$.
\item The configuration at auxiliary time $j$ is a crystal configuration:
$X_\fin\in\mathcal C_j$.
\end{enumerate}

The last fact concerns the replacement procedures. To state it, order the rounds as they are performed: first the physical rounds $H\le i<j$, then the auxiliary
rounds $0\le i<j$. For the $k$-th round, let $R_k$, $\gamma_k$ and $m_k$ be
the outer radius ($R_i^\ar$ or $R_i^\pr$), the rate ($\gamma_\ar$ or
$\gamma_\pr$) and the gain $m_i$, where $i$ is the index of the round in its
procedure. Moreover, let $I_k$ be the set of centers of the replacements made in round
$k$; it is a set of centers of the state after the round
(Section~\ref{a:C3}). Finally, let $\lambda_N(dX)=\frac1{N!}\prod_{k=1}^N(\log z)^2\,dx_k$
be the reference measure of Section~\ref{sec:round} on unordered $N$-point configurations.

\begin{fact}[Sections~\ref{sec:twosequences}--\ref{sec:obs}]\label{in:D}
\leavevmode
\begin{enumerate}
\item \emph{Weight of the crystal event.}
\[
 Z_\ell\,\Pj(E)\ \ge\ \frac1{12}\int_{\mathcal C_j}w\,d\lambda_N ,\qquad
 w(X)=e^{NH_j-\mathcal H_{j,s_j}(u)}\quad\text{if }X=\{X_v\}\text{ and }(X_v)=\iota(\vartheta,u)\in\mathfrak A .
\]
By Lemma~\ref{gm:geom}\,(e) and the translation invariance of $\mathcal H_{j,s_j}$, $w(X)$ does not depend on the choice of the numbering $(X_v)$. The factor $1/12$ is the probability that the choice of axes is compatible: a configuration in $\mathcal C_j$ has exactly $N$ numberings in $\mathfrak A$, one for each root with its aligned coordinate system, among the $12N$ equally likely choices. On a compatible choice with no surviving defects, formula~\eqref{eq:multiround} leaves the contact factors, the bulk single-site factors and the site constants: there is no earlier class in the evaluations on the unfrozen complete lattice, and all the terms $E$ vanish. Each of the $N$ compatible rooted choices contributes $1/(12N)$ times the resulting weight on the corresponding numbering, so the contribution on the unordered configuration space is at least $w(X)\lambda_N(dX)/12$, where $w(X)$ is the fugacity $e^{H_j}$ per disk times the factors $r_e$ and $e^{-W_T}$ that remain after all the expansions. The axes are chosen before the auxiliary procedure is run, not from the final positions, and a failed choice is an absorbing failure of $E$.
\item \emph{Replacements are unlikely, even in reverse.} For every round
$k$ and every center $v$ of the state after round $k$,
\[
 \Pj\big(v\in I_k\ \big|\ \text{state after round }k,\ \text{randomness used after round }k\big)
 \le2e^{-.895\gamma_km_k} .
\]
For the physical rounds, the assertion follows from Section~\ref{sec:cluster} and Lemma~\ref{lem:prefix}. For the auxiliary rounds, we must check that the density entering them has the form required in Section~\ref{sec:multiround}, and for this we compute the physical weight explicitly. Consider a physical output satisfying conditions~1 and~2, with its chosen numbering. In each earlier evaluation of \eqref{eq:multiround} on this output, the physical graph is complete and there are no frozen sets, so there are no physical classes, and the whole disk needed for each single-site calculation is available. Hence, $L_i=1$, and all the physical corrections $E[v]$ vanish. Therefore, on the numbered domain specified by the graph, the lists and the periods, the unnormalized physical weight has density
\[
 \frac1{12N}\exp\!\left[N\left(\log z-2\log\log z+\sum_{H\le i<j}\Delta\lambda_i^p\right)\right]\mathds{1}_{\{\mathrm{packing}\}}\prod_\beta(1+U_\beta)
\]
with respect to $\prod_v(\log z)^2\,dX_v$. Indeed, each compatible numbering specifies a root and axes with probability $1/(12N)$, and summing over the numberings absorbs the unordered factorial, by \eqref{gm:label}; the retained choice specifies the numbering, without retaining earlier positions. To see that the numbered domain carries no hidden multiplicity, we lift the positions to $\R^2$, indexed by $\Lambda$, by summing short bond increments from the root. The period around each elementary triangle is zero, since its perimeter is less than the shortest nonzero period, so the lifted differences are path independent on $\Lambda$, and condition~2 fixes their increments under the two period translations. Thus, the lifts are unique up to a common period, and choosing the root representative in a half-open fundamental domain uses translations of Jacobian one and introduces no multiplicity. Note that this calculation precedes any conditioning on the final crystal. Finally, the auxiliary procedure preserves the numbered domain, by Lemma~\ref{tl:lem-preserve} and the listed tests, so expanding the contact factors and the physical factors gives the initial density of Section~\ref{sec:multiround}, up to a constant. Hence, Section~\ref{sec:cluster} and Lemma~\ref{lem:prefix} apply at each auxiliary round on this branch. On the failure branch, by contrast, no auxiliary replacement occurs; the branch is retained, and later draws depend only on the present data and fresh randomness.
\item \emph{Locality.} A replacement centered at $v$ in round $k$ changes
the configuration only inside the disk $B(v,CR_k)$
(Sections~\ref{sel:procedure} and~\ref{a:C3}).
\item \emph{Measurability.} For every $k$, the event $E$ is measurable with respect to the state after round $k$ together with the randomness used after round $k$. Here, the root and the coordinate system chosen at physical time $j$ are part of the data. On the final configuration, which is an unfrozen crystal with the graph $\Lambda/\ell\Lambda$, the aligned period data and no fixed sites, these data certify the conditions required at physical time $j$. At an earlier physical time, the eventual choice is a function of the later independent draws and of the physical output; at an auxiliary time, the branch and the periodic images are retained in the data. This is the measurability needed in the conditional reverse estimate.
\end{enumerate}
\end{fact}

\begin{proposition}\label{gm:weight}
For $j\ge H$ and $\ell$ as above,
\[
 Z_\ell\,\Pj(E)\ \ge\ \frac{V(\log z)^2}{12}\,\exp\big\{NH_j+F_{\ell,j}(s_j)\big\}.
\]
\end{proposition}

\begin{proof}
By the weight bound in Fact~\ref{in:D} it suffices to evaluate $\int_{\mathcal C_j}w\,d\lambda_N$. We do
so in two steps and then compare the result with $F_{\ell,j}(s_j)$.

We first pass from unordered to numbered configurations. For an $N$-point configuration $X$, let $\Lab(X)$ be the set of its $N!$ numberings, that is,
of the bijections $\Lambda_\ell\to X$, regarded as points of
$\T_\ell^{\Lambda_\ell}$. By the definition of $\lambda_N$, for every Borel
function $h\ge0$ on $\T_\ell^{\Lambda_\ell}$,
\begin{equation}\label{gm:label}
 \int_{\T_\ell^{\Lambda_\ell}}h\prod_{v\in\Lambda_\ell}(\log z)^2\,dX_v
 =\int\lambda_N(dX)\sum_{\sigma\in\Lab(X)}h(\sigma);
\end{equation}
this is the familiar fact that the factor $1/N!$ in $\lambda_N$ compensates
for the $N!$ orderings of the points (configurations with two coinciding
points form a null set). We apply \eqref{gm:label} to $h(\sigma)=\mathds{1}_{\mathfrak A}(\sigma)\,w(\{\sigma_v\})$. By
Lemma~\ref{gm:geom}\,(e), a configuration $X\in\mathcal C_j$ has exactly $N$
numberings in $\mathfrak A$, and a configuration $X\notin\mathcal C_j$ has
none. Hence,
\[
 \int_{\mathcal C_j}w\,d\lambda_N=\frac1N\int_{\mathfrak A}w(\{X_v\})\prod_v(\log z)^2\,dX_v .
\]

Next, we change variables. The map $\iota$ is locally the affine map
$(\vartheta,u)\mapsto(\vartheta+a_jv+u_v/\log z)_v$, whose linear part is
$(\vartheta,u)\mapsto\vartheta\mathbf 1+u/\log z$. To compute its Jacobian, we decompose $(\R^2)^{\Lambda_\ell}$ orthogonally into the constant fields and $\mathcal U_0$. A constant field $\vartheta\mathbf 1$ has norm
$\sqrt N|\vartheta|$, so Lebesgue measure on the constants is
$N\,d\vartheta$; on $\mathcal U_0$, which has dimension $2N-2$, the map
$u\mapsto u/\log z$ multiplies Lebesgue measure by $(\log z)^{-2(N-1)}$. Therefore,
$\prod_vdX_v=N(\log z)^{-2(N-1)}\,d\vartheta\,du$, that is,
\[
 \prod_{v\in\Lambda_\ell}(\log z)^2\,dX_v=N(\log z)^2\,d\vartheta\,du .
\]
Since $\iota$ is injective on the open set $\mathfrak S$
(Lemma~\ref{gm:geom}\,(d)) and $e^{-\mathcal H_{j,s_j}}$ vanishes outside
$\mathfrak S_0$, we obtain
\[
 \int_{\mathcal C_j}w\,d\lambda_N
 =\frac1N\int_{\T_\ell}\int_{\mathfrak S_0}e^{NH_j-\mathcal H_{j,s_j}(u)}\,N(\log z)^2\,du\,d\vartheta
 =V(\log z)^2e^{NH_j}\int_{\mathcal U_0}e^{-\mathcal H_{j,s_j}(u)}\,du .
\]

It remains to identify the free energy. By \eqref{gm:Fl}, $F_{\ell,j}(s_j)$ is a minimum
over fields $h$, and $h=0$ is admissible; so
$\int_{\mathcal U_0}e^{-\mathcal H_{j,s_j}}\,du\ge e^{F_{\ell,j}(s_j)}$. (By the translation symmetry of $\Lambda_\ell$, the centering field is constant,
hence zero on $\mathcal U_0$, so this is in fact an equality.)
\end{proof}

Comparing this lower bound with the upper bound on the free energy of rhombi shows that conditioning on $E$ costs little.

\begin{corollary}\label{gm:cost}
For $j\ge H$ put $\kappa_j=2C_z(R_j^\pr)^{-2}+2Ce^{-cm_j}$, with the
constants of Fact~\ref{in:B}; thus $\kappa_j\to0$ as $j\to\infty$. For all
sufficiently large $\ell$ (depending on $j$), $-\log\Pj(E)\le\kappa_jV$.
\end{corollary}

\begin{proof} We identify $\T_\ell$ with its fundamental domain $\Omega_\ell$. Two points of $\Omega_\ell$ are at Euclidean distance at least their torus distance, so
every packing of $\T_\ell$ is a packing of $\Omega_\ell$ in the plane, and
$Z_\ell\le Z^\fr_{\Omega_\ell}$. By Fact~\ref{in:B}, since
$|\Omega_\ell|=V\to\infty$ as $\ell\to\infty$,
$\log Z_\ell\le V(p_j+\frac34\kappa_j)$ for all sufficiently large $\ell$.
On the other hand, Proposition~\ref{gm:weight} and Fact~\ref{in:A} give
\[
 \log\big(Z_\ell\Pj(E)\big)\ \ge\ \log(V(\log z)^2/12)+N\big(H_j+f_j(s_j)\big)+o(\ell^2)
 \ =\ \log(V(\log z)^2/12)+Vp_j+o(V)
\]
as $\ell\to\infty$, because $N=\ell^2$ and $Nv_*a_j^2=V$. Subtracting, we obtain $-\log\Pj(E)\le\frac34\kappa_jV+o(V)$, which is at most $\kappa_jV$ for
$\ell$ large.
\end{proof}

For each $j\ge H$, fix an integer $\ell(j)\ge j$ that satisfies the
requirements at the beginning of this subsection and is so large that
$-\log\Pj(E)\le\kappa_jV$. From now on, $\ell=\ell(j)$, and we write $V_j$,
$\Pj_j$, $E_j$ for the corresponding objects.

\label{gm:Qdef} Next, let $\vartheta_0$ be uniform on $\T_{\ell(j)}$ and independent of
everything else. Then, $Q_j$ is the law of the translated original configuration
$G+\vartheta_0$ under $\Pj_j(\cdot\mid E_j)\otimes\mathrm{Unif}(\T_{\ell(j)})$,
and $\widetilde Q_j$ is the law of its periodic extension to $\R^2$, that is, of
the $\ell(j)a_j\Lambda$-periodic configuration whose projection to
$\T_{\ell(j)}$ is $G+\vartheta_0$.

The measures $\widetilde Q_j$ inherit translation invariance from the uniform translation, and a small relative entropy from the cheapness of $E$.

\begin{lemma}\label{gm:Qprop}
\textup{(a)} $\widetilde Q_j$ is a translation-invariant law on packings of
$\R^2$. \textup{(b)} $\cD(Q_j\mid P_{\ell(j)})\le\kappa_jV_j$.
\end{lemma}

\begin{proof}
(a) Two distinct points of the periodic extension are either copies of the same point, at
distance at least $2\ell(j)a_j$, or lie above distinct points of the packing
$G+\vartheta_0$, at distance at least their torus distance. Moreover, $Q_j$ is invariant under the translations of $\T_{\ell(j)}$ because $\vartheta_0$ is
uniform and independent of $G$. Finally, a translation of $\R^2$ acts on periodic configurations through its image in $\T_{\ell(j)}$, so $\widetilde Q_j$ is
invariant under all translations of $\R^2$.
(b) By Lemma~\ref{gm:entropy}\,(a) and the choice of $\ell(j)$,
$\cD(\Pj_j(\cdot\mid E_j)\mid\Pj_j)=-\log\Pj_j(E_j)\le\kappa_jV_j$. Moreover, passing to the law of $G$ does not increase this, by Lemma~\ref{gm:entropy}\,(b).
Similarly, adjoining the independent variable $\vartheta_0$ does not change it, and the
map $(G,\vartheta_0)\mapsto G+\vartheta_0$ sends
$P_{\ell(j)}\otimes\mathrm{Unif}$ to $P_{\ell(j)}$, by the translation
invariance of the periodic gas. Finally, data processing for this map gives (b).
\end{proof}

When $j$ is large, a bounded set $A\subset\R^2$ can be identified with a
subset of $\T_{\ell(j)}$, and then $(\widetilde Q_j)_A=(Q_j)_A$. We use this
identification without further comment.

\subsection{Orientational order under \texorpdfstring{$Q_j$}{Q\_j}}\label{ss:order}
We now show that the measures $Q_j$ inherit the orientational order of the crystal event. Under $Q_j$, the configuration is the original gas, not the final crystal,
but the two differ only inside the replaced regions, which are few. Hence, the
order of the final crystal survives.

\begin{proposition}\label{gm:order}
There is $b_0(z)$, independent of $j$, with $b_0(z)\to1$ as $z\to\infty$,
such that $\operatorname{Re}\fm(\widetilde Q_j)\ge b_0(z)$ for every
$j\ge H$.
\end{proposition}

The idea is simple. On $E_j$, the final configuration is a nearly perfect crystal aligned with the torus, so its moment per unit area is nearly
$\rho_*$. Moreover, the original configuration differs from it only inside the regions that were replaced, and, by the bound on replacements and the measurability in Fact~\ref{in:D}, the expected area of
these regions, given $E_j$, is a small fraction of $V_j$.

\begin{proof}
We work under $\Pj_j(\cdot\mid E_j)$. Let $G$ be the original configuration
and $X_\fin$ the configuration at auxiliary time $j$, and write
$\Sigma(X)=\sum_{x\in X}s_X(x)$.

We first look at the final crystal. On $E_j$, $X_\fin\in\mathcal C_j$ by the last condition in the definition of $E$. Then, Lemma~\ref{gm:geom}\,(c), together with
$N=\rho_*Va_j^{-2}\ge\rho_*V(1-4/\log z)$ (by Fact~\ref{in:A}), gives
\begin{equation}\label{gm:final}
 \operatorname{Re}\Sigma(X_\fin)\ \ge\ N(1-CL/\log z)\ \ge\ \rho_*V(1-C'L/\log z)\qquad\text{on }E_j .
\end{equation}

Next, we compare the original configuration $G$ with $X_\fin$. Let $\mathcal W=\bigcup_k\bigcup_{v\in I_k}B(v,CR_k)$ be the union of the disks in the locality statement of Fact~\ref{in:D}. Every round changes the configuration only inside $\mathcal W$,
so $G$ and $X_\fin$ coincide outside $\mathcal W$. If $x\in G$ and
$\dist(x,\mathcal W)>2.1$, then $x\in X_\fin$ and $G$, $X_\fin$ have the
same points within distance $2.1$ of $x$, so $s_G(x)=s_{X_\fin}(x)$ by
(ii); the same holds with $G$ and $X_\fin$ exchanged. All other points, by contrast, lie in $\mathcal W^{+2.1}$. By (i) and the packing bound,
\begin{align}
 \big|\Sigma(G)-\Sigma(X_\fin)\big|
 &\le\#(G\cap\mathcal W^{+2.1})+\#(X_\fin\cap\mathcal W^{+2.1})\notag\\
 &\le\tfrac2\pi|\mathcal W^{+3.1}|
 \le2\sum_k\sum_{v\in I_k}(CR_k+3.1)^2 .\label{gm:compare}
\end{align}

It remains to show that few replacements occur, even given $E_j$. To this end, let $S_k$ be the state after round $k$ and $\omega_{>k}$ the randomness used afterwards. The state $S_k$ has at most $V/\pi$ centers, so the bound on replacements gives
$\Ej[\,|I_k|\mid S_k,\omega_{>k}]\le(2V/\pi)e^{-.895\gamma_km_k}$. By measurability, $\mathds{1}_{E_j}$ is a function of $(S_k,\omega_{>k})$. Therefore,
\[
 \Ej\big[\,|I_k|\,\mathds{1}_{E_j}\big]
 =\Ej\big[\mathds{1}_{E_j}\Ej[\,|I_k|\mid S_k,\omega_{>k}]\big]
 \le\tfrac{2V}\pi e^{-.895\gamma_km_k}\,\Pj_j(E_j),
\]
that is, $\Ej[\,|I_k|\mid E_j]\le(2V/\pi)e^{-.895\gamma_km_k}$. This is
the point at which conditioning on $E_j$ could have caused trouble: $E_j$
is an event about the future of each round, and the bound on replacements controls the past
given the future.

To conclude, note that each round corresponds to one index $i$ of one
of the two procedures, so by \eqref{gm:compare}, the last bound and
Fact~\ref{in:C},
\[
 \Ej\big[\,|\Sigma(G)-\Sigma(X_\fin)|\ \big|\ E_j\big]
 \le CV\Big(\sum_{i\ge0}(1+R_i^\ar)^2e^{-.895\gamma_\ar m_i}
 +\sum_{i\ge H}(1+R_i^\pr)^2e^{-.895\gamma_\pr m_i}\Big)
 \le CVe^{-.44\gamma_\ar m_0}.
\]
We apply Lemma~\ref{gm:moment}\,(a) to $\widetilde Q_j$, with $A$ a fundamental domain of the periods. Each point of $G+\vartheta_0$ has exactly one representative in $A$; the moment of a point of the periodic extension equals the moment
computed on the torus, as $2.1$ is small compared with the periods; and the
translation by $\vartheta_0$ does not change $\Sigma$, by (iii). Hence,
$\fm(\widetilde Q_j)=(\rho_*V)^{-1}\Ej[\Sigma(G)\mid E_j]$, and by
\eqref{gm:final} and the last display,
\[
 \operatorname{Re}\fm(\widetilde Q_j)\ \ge\ 1-CL/\log z-Ce^{-.44\gamma_\ar m_0}=:b_0(z).
\]
Since $L=(\log\log z)^{1/40}$ and $m_0=L^{1.7}$, $b_0(z)\to1$ as $z\to\infty$.
\end{proof}

\subsection{Approximate DLR equations}\label{ss:dlr}

The measures $\widetilde Q_j$ satisfy the DLR equations up to an error that vanishes as $j\to\infty$.

\begin{proposition}\label{gm:dlr}
Let $U\subset\R^2$ be a bounded Borel set and $\Delta$ a closed square
containing $U^{+2}$. There is $c_\Delta>0$, depending only on the side
length of $\Delta$, such that for all large $j$ and every
$\mathcal F_\Delta$-measurable $f$ with $|f|\le1$,
\[
 \big|\widetilde Q_j(f)-\widetilde Q_j(\gamma_Uf)\big|\ \le\ \sqrt{2\kappa_j/c_\Delta}\ .
\]
\end{proposition}

The mechanism is that relative entropy is additive over independent
pieces. Indeed, conditioning on $E_j$ costs at most $\kappa_jV_j$ in total, the
torus contains of order $V_j$ disjoint copies of $\Delta$, and, by
translation invariance, every copy pays the same share.

\begin{proof}
Write $\ell=\ell(j)$ and $V=V_j$, and let $j$ be so large that translates
of $\Delta$ embed isometrically in $\T_\ell$. We choose pairwise disjoint translates $\Delta_k=\Delta+x_k\subset\T_\ell$, $k=1,\dots,q$; this is
possible with $q\ge c_\Delta V$. We also put $U_k=U+x_k$. Since
$U_k^{+2}\subset\Delta_k$ and the $\Delta_k$ are disjoint, the sets $U_k$
are at mutual distance at least $2$.

Next, let $\eta=X\setminus\bigcup_kU_k$ and $Y_k=X\cap U_k$. Under $P_\ell$, given
$\eta$, the $Y_k$ are independent with laws $\gamma_{U_k}(\cdot\mid\eta)$
(Section~\ref{ss:event}). We write $Q_j^\eta$ for the law of $\eta$ under $Q_j$ and
$Q_j(\cdot\mid\eta)$ for the conditional law of $(Y_1,\dots,Y_q)$. By
Lemma~\ref{gm:Qprop}\,(b) and Lemma~\ref{gm:entropy}\,(c),(d),
\begin{align}
 \kappa_jV\ \ge\ \cD(Q_j\mid P_\ell)
 &\ge\int\cD\Big(Q_j(\cdot\mid\eta)\ \Big|\ \textstyle\bigotimes_k\gamma_{U_k}(\cdot\mid\eta)\Big)\,Q_j^\eta(d\eta)\notag\\
 &\ge\sum_{k=1}^q\int\cD\big(Q_j(Y_k\in\cdot\mid\eta)\ \big|\ \gamma_{U_k}(\cdot\mid\eta)\big)\,Q_j^\eta(d\eta).
 \label{gm:split}
\end{align}

We fix $k$ and compare the laws of the pair $(\eta,Y_k)$ under $Q_j$ and under
$Q_j\gamma_{U_k}$. Resampling $U_k$ does not change $\eta$, so both laws
have first marginal $Q_j^\eta$. Under $Q_j\gamma_{U_k}$, the conditional law
of $Y_k$ given $\eta$ is $\gamma_{U_k}(\cdot\mid\eta)$, because
$\gamma_{U_k}(\cdot\mid X\setminus U_k)$ depends only on
$X\cap(U_k^{+2}\setminus U_k)$, and this set meets no other $U_l$. By the
chain rule, the $k$-th term in \eqref{gm:split} is therefore the relative
entropy between the laws of $(\eta,Y_k)$ under $Q_j$ and under
$Q_j\gamma_{U_k}$. Finally, the configuration in $\Delta_k$ is the function
$(\eta\cap\Delta_k)\cup Y_k$ of this pair, so, by data processing, the $k$-th
term is at least $\cD\big((Q_j)_{\Delta_k}\mid(Q_j\gamma_{U_k})_{\Delta_k}\big)$.

Moreover, $Q_j$ is invariant under the translations of $\T_\ell$, and $\gamma_{U+x}$ is
the translate of $\gamma_U$, so this quantity does not depend on $k$. Hence,
\[
 \cD\big((Q_j)_\Delta\mid(Q_j\gamma_U)_\Delta\big)\ \le\ \frac{\kappa_jV}q\ \le\ \frac{\kappa_j}{c_\Delta}.
\]
For $\mathcal F_\Delta$-measurable $f$, we have $(Q_j\gamma_U)(f)=Q_j(\gamma_Uf)$,
and the claim follows from Pinsker's inequality,
Lemma~\ref{gm:entropy}\,(e).
\end{proof}

\subsection{Local compactness}\label{ss:compact}

The following lemma is used twice: to extract a Gibbs measure from the
$\widetilde Q_j$, and to show that the maximal modulus of the moment is
attained. Its only special feature is that it gives convergence for \emph{all} bounded local functions, which lets us pass directly to the DLR equations.

\begin{lemma}\label{gm:compact}
Let $\nu_n$ be translation-invariant laws on packings of $\R^2$. Suppose
that for every bounded Borel set $U$ and every closed square
$\Delta\supset U^{+2}$,
\[
 \delta_n(U,\Delta)=\sup\big\{|\nu_n(f)-\nu_n(\gamma_Uf)|:\ f\ \mathcal F_\Delta\text{-measurable},\ |f|\le1\big\}
 \ \longrightarrow\ 0 .
\]
Then, a subsequence of $(\nu_n)$ converges locally to a translation-invariant
Gibbs measure.
\end{lemma}

\begin{proof}
We begin with bounded densities. Let $K_m=[-m,m]^2$. Then, the law $(\nu_n\gamma_{K_m})_{K_m}$ is a mixture of the measures
$\gamma_{K_m}(\cdot\mid\eta)$, so, by \eqref{gm:dom}, it has a density
$g_{n,m}$ with respect to $\Pi_{K_m}$ satisfying
$0\le g_{n,m}\le e^{z|K_m|}$.

Next, we extract a limit by compactness. The finite configurations in $K_m$ form a standard Borel space, so $L^1(\Pi_{K_m})$ is separable. Hence, the ball of radius
$e^{z|K_m|}$ in $L^\infty(\Pi_{K_m})=L^1(\Pi_{K_m})^*$ is weak-$*$
compact and metrizable (Banach--Alaoglu). Then, a diagonal argument gives a subsequence $(n')$ along which $g_{n',m}\to g_m$ weak-$*$ for every $m$.

We then identify the limit. To this end, let $f$ be bounded and $\mathcal F_{K_m}$-measurable. Then, $f$ is $\mathcal F_{K_{m+2}}$-measurable
and $K_{m+2}\supset K_m^{+2}$, so the hypothesis gives
$\nu_n(f)-\nu_n(\gamma_{K_m}f)\to0$. Since $f$ depends only on the
configuration in $K_m$, $\nu_n(\gamma_{K_m}f)=\int fg_{n,m}\,d\Pi_{K_m}$.
Therefore,
\[
 \nu_{n'}(f)\ \longrightarrow\ \int fg_m\,d\Pi_{K_m}=:\mu_m(f).
\]
Each $\mu_m$ is a probability measure (take $f=1$ and $f\ge0$), and the
family is consistent: for $m<m'$ and $\mathcal F_{K_m}$-measurable $f$,
$\mu_{m'}(f)=\lim\nu_{n'}(f)=\mu_m(f)$. By the Kolmogorov extension theorem
for point processes, there is a law $\nu$ on locally finite configurations
with $\nu_{K_m}=\mu_m$ for all $m$. Thus, $\nu_{n'}(f)\to\nu(f)$ for every
bounded local $f$.

Finally, we check the properties of $\nu$. If $f$ is bounded and local and $x\in\R^2$,
then $X\mapsto f(X+x)$ is bounded and local, and
$\nu(f(\cdot+x))=\lim\nu_{n'}(f(\cdot+x))=\lim\nu_{n'}(f)=\nu(f)$; so $\nu$
is translation invariant. Moreover, the indicator that $X\cap K_m$ is a packing is a
bounded local function with $\nu_{n'}$-expectation one, so $\nu$ is
supported on packings. Finally, let $U$ be bounded Borel and $f$ bounded
and $\mathcal F_A$-measurable for some bounded $A$. We choose a closed square $\Delta\supset U^{+2}\cup A$. Both $f$ and $\gamma_Uf$ are bounded and
$\mathcal F_\Delta$-measurable, so
$\nu(f)-\nu(\gamma_Uf)=\lim\big(\nu_{n'}(f)-\nu_{n'}(\gamma_Uf)\big)=0$.
Since bounded local functions determine a law, $\nu\gamma_U=\nu$.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1.1}}\label{ss:proof}
We can now prove Theorem~\ref{thm:main}. We first produce a Gibbs measure with orientational order. By
Lemma~\ref{gm:Qprop}\,(a), the $\widetilde Q_j$ are translation-invariant
laws on packings. By Proposition~\ref{gm:dlr} and $\kappa_j\to0$, they
satisfy the hypothesis of Lemma~\ref{gm:compact}. Hence, a subsequence
converges locally to a translation-invariant Gibbs measure $\mu^{(z)}$. By
Lemma~\ref{gm:moment}\,(d) and Proposition~\ref{gm:order},
\[
 \operatorname{Re}\fm(\mu^{(z)})\ \ge\ b_0(z) .
\]

Next, we show that the maximal modulus is attained. To this end, let $\mathcal G_z$ be the set of translation-invariant Gibbs measures at fugacity $z$; it contains
$\mu^{(z)}$. We put $b(z)=\sup_{\nu\in\mathcal G_z}|\fm(\nu)|$. By
Lemma~\ref{gm:moment}\,(b) and the measure just constructed,
\[
 b_0(z)\ \le\ b(z)\ \le\ 1 .
\]
We take $\nu_n\in\mathcal G_z$ with $|\fm(\nu_n)|\to b(z)$. Moreover, Gibbs measures satisfy the hypothesis of Lemma~\ref{gm:compact} with $\delta_n\equiv0$, so
a subsequence converges locally to some $\nu\in\mathcal G_z$, and Lemma~\ref{gm:moment}\,(d) gives $|\fm(\nu)|=b(z)$.

We then symmetrize. To this end, we write $\fm(\nu)=b(z)e^{\ii\varphi}$. The Poisson process and the packing constraint are invariant under rotations:
if $Y\sim\gamma_U(\cdot\mid\eta)$, then
$R_\theta Y\sim\gamma_{R_\theta U}(\cdot\mid R_\theta\eta)$. Hence, rotations
map Gibbs measures to Gibbs measures. They also map translation-invariant
laws to translation-invariant laws, since rotating after a translation by
$x$ is the same as translating by $R_\theta x$ after rotating. Hence,
$\nu'=R_{-\varphi/6}\nu\in\mathcal G_z$, and $\fm(\nu')=b(z)$ by
Lemma~\ref{gm:moment}\,(c). Set
\[
 \mu_z=\frac16\sum_{k=0}^5R_{k\pi/3}\,\nu' .
\]
The DLR equations and translation invariance are preserved under convex
combinations, so $\mu_z\in\mathcal G_z$. By construction, $\mu_z$ is
invariant under $R_{\pi/3}$, and
$\fm(\mu_z)=\frac16\sum_ke^{2\pi\ii k}b(z)=b(z)$.

Finally, let $z$ be so large that $b_0(z)>0$, so that $b(z)>0$. For every $\theta$, $R_\theta\mu_z\in\mathcal G_z$ and
$\fm(R_\theta\mu_z)=b(z)e^{6\ii\theta}$. By Lemma~\ref{gm:moment}\,(a)
this means
\[
 \frac1{\rho_*}\,\E_{R_\theta\mu_z}\sum_{x\in X\cap U}s_X(x)=b(z)e^{6\ii\theta}
\]
for every unit square $U$, indeed for every bounded Borel set of unit area.
Since $b(z)>0$ and $\theta\mapsto e^{6\ii\theta}$ is injective on
$[0,\pi/3)$, the measures $R_\theta\mu_z$, $0\le\theta<\pi/3$, are pairwise
distinct. By definition, $b(z)$ is the largest modulus of the normalized
moment over translation-invariant Gibbs measures; it is attained, as
shown above, and $b(z)\to1$ because $b_0(z)\le b(z)\le1$ and $b_0(z)\to1$. This
proves Theorem~\ref{thm:main}.
\hfill$\qed$

\end{document}